\documentclass[11pt]{amsart}
\usepackage[a4paper,textwidth=155mm,textheight=244mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,booktabs,tabularx,longtable,placeins,enumitem,tikz}
\usetikzlibrary{positioning}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,bookmarksdepth=2]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F_3}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\cT}{\mathcal T}
\newcommand{\cO}{\mathcal O}
\newcommand{\et}{\'etale}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\NS}{\operatorname{NS}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\tr}{T}
\newcommand{\A}{\mathbb A}

\newcommand{\Sx}{S_{9}}
\newcommand{\Sy}{S_{16}}
\newcommand{\Sh}{S_{\rm H}}

\newcommand{\kk}{\kappa}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pone}{\mathbb P^1}
\newcommand{\pa}{p_{\mathrm a}}
\newcommand{\calR}{\mathcal R}

\DeclareMathOperator{\Pic}{Pic}
\definecolor{ink}{RGB}{31,57,82}
\definecolor{accent}{RGB}{139,64,38}
\hypersetup{
 pdftitle={Palka Negativity for Integral Homology Planes and Counterexamples in Rational Homology},
 pdfauthor={Ma Yicen},bookmarksnumbered=true
}
\title[Palka negativity and integral homology planes]{Palka Negativity for Integral Homology Planes and Counterexamples in Rational Homology}
\author{Ma Yicen}
\date{10 December 2026}
\begin{document}
\begin{abstract}
We study the half-boundary adjoint on smooth complex rational and integral homology planes. The marked dual Hesse arrangement gives a rational homology plane with big half-boundary adjoint, integral first homology $(\ZZ/3\ZZ)^3$, and automorphism group $\SL_2(\FF)$. We give further rational examples from punctured elliptic products and a nodal cubic pencil, and study their boundary models and logarithmic tangent cohomology through cyclic covers. For integral homology planes we prove a structure theorem for two-component plane boundaries and give exact tests for sections at critical thresholds of marked plane models and rational rulings. We present the computer-assisted ample-model argument with its cyclic-cover character obstruction, incidence lists and rank-zero certificates. The proof of integral vanishing combines this computation with the rank-zero one-section theorem, the exclusion of the matched marked configurations and the reduction from nonvanishing to bigness. The proofs of these inputs are included. Under the stated low-volume model hypotheses the volume bound is strengthened to $11/6$. We give a shorter non-big reduction and all-degree exclusions of rational and genus-one fibres in the specified rank-difference-one polar models. For the positive-genus models we give the trace-adjusted rank bound and finite cyclic monodromy decomposition, and prove simple connectivity and canonical-degree divisibility in the specified projective cover tower. The constant-unit theorem yields the characteristic-zero assertion of Ford's conjecture. A dimension-raising construction preserves the full half-adjoint section ring.
\end{abstract}
\maketitle
\pdfbookmark[1]{Contents}{volume-contents}
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}

Let $S$ be a smooth connected complex surface. It is a rational or integral homology plane as $H_i(S,\QQ)$ or $H_i(S,\ZZ)$ vanishes for all $i>0$. Write $(X,D)$ for a smooth projective completion with reduced simple normal crossings boundary. Put $A_X=2K_X+D$. The rational-homology formulation of Palka's Negativity Conjecture \cite[Conjecture~1.2]{Pelka} asks that $H^0(X,mA_X)=0$ for every positive integer $m$. The conjecture for complements of rational cuspidal plane curves has its own plane-curve hypotheses \cite[Conjecture~1.1]{PalkaPelka}.

The rational and integral cases differ at the level of the boundary lattice. Over $\QQ$ the boundary spans, but over $\ZZ$ its index measures the first homology of the complement. Section~\ref{hesse} computes this index directly in the marked dual Hesse surface. Sections~\ref{examples} and~\ref{cubics} develop the other rational families. Their boundary degrees and rational fibre punctures can be controlled by numerical anticanonical subdivisors, which also give a cyclic-cover classification in Section~\ref{triple-cover}.

For the integral case, Section~\ref{sec:effective-tests} gives the plane-degree and section tests. Its final subsections treat the two-component boundary, the plane valuation criterion and the exact dimensions for rational rulings. Section~\ref{sec:integral-main} contains the ample-model argument with its arithmetic certificates and separate earlier inputs. Theorem~\ref{integral} assembles the integral vanishing proof. Appendices~\ref{app:m03}--\ref{app:m06} give the supporting geometric and finite arguments. Section~\ref{sec:nonbig-short} gives the short route from nonvanishing to bigness. Within the specified polar models, Section~\ref{sec:alternate} gives the trace and monodromy computations, the restrictions on elliptic covers and the rank-zero local obstructions. Sections~\ref{sec:circle-branch} and~\ref{sec:elliptic-all-degrees} give the all-degree exclusions for rational and genus-one general fibres under their respective retained hypotheses. The constant-unit theorem and Ford's polynomial assertion are in Section~\ref{sec:units-no-q}. The dimension-raising theorem appears in Section~\ref{sec:all-dimensions}. Appendix~\ref{app:volume} records the endpoint calculations underlying the conditional $11/6$ bound.

\section{Boundary lattices, plane degrees and rational fibers}\label{tools}

We recall two facts and give a criterion for excluding low-degree
plane models. Smooth rational homology planes are rational and affine
(see \cite[Introduction]{Pelka} and the references there). On a log
smooth completion, $D$ is a connected tree of rational curves and its
classes form a rational basis of $H^2(X,\QQ)$. Indeed
$H_i(S)\simeq H^{4-i}(X,D)$ by compactly supported duality.
The sequence of the pair over $\QQ$ gives connectedness, $H^1(D)=0$
and an isomorphism $H^2(X)\to H^2(D)$. Integration on each component
identifies the last map with intersection against the boundary classes.

Let $G_D$ denote their Gram matrix. The integral sequence and
unimodularity of the intersection form of the rational surface give
\begin{equation}\label{det}
 |H_1(S,\ZZ)|^2=|\det G_D|,\qquad H_i(S,\ZZ)=0\quad(i\ge2).
\end{equation}
In fact $H_2(S,\ZZ)$ and $H_1(S,\ZZ)$ are the kernel and cokernel of
the square integral restriction matrix. Its determinant in absolute
value is the index of the lattice generated by the boundary. Transposition preserves Smith factors, so the finite cokernel has the invariant factors of $\Pic(X)/\langle[C]:C\subset D\rangle$. Conversely, on a rational surface a connected rational boundary tree of full rank with exactly $\rho(X)$ components gives a rational homology plane by the same sequence. Every
rational linear combination with strictly positive coefficients on
all components is big. To see this, express an ample class in the
boundary basis and subtract a sufficiently small positive multiple of
it, leaving an effective numerical class.

On a rational surface $\chi(T_X)=2K_X^2-10$ by Riemann--Roch.
The quotient by $T_X(-\log D)$ is the sum of the normal sheaves of
the components. Using $\#D=\rk\NS(X)=10-K_X^2$ and adjunction gives
\[
 \chi(T_X(-\log D))=K_X^2+K_X\cdot D .
\]
Since $D$
is a connected rational tree, $(K_X+D)\cdot D=-2$ by adjunction.
In particular
\begin{equation}\label{numerics}
 \chi(T_X(-\log D))=(K_X+D)^2+2 .
\end{equation}

\begin{lemma}\label{degree}
Let $L$ be a nonempty reduced simple normal crossing divisor on a smooth
projective surface $X$, with $L\equiv-qK_X$ and $q\ge2$. Under any
birational map to $\PP^2$ the sum of the degrees of the images of its
components is at least $3q$, counting a contracted component as zero.
For a morphism the sum is exactly $3q$.
\end{lemma}
\begin{proof}
Under a point blowup $u$ with exceptional divisor $E$, the strict
transform satisfies $L'+qK_{X'}=u^*(L+qK_X)+(q-m)E$ up to linear
equivalence, where the multiplicity $m$ at the center is at most two.
The same holds at every subsequent blowup. On a resolution
$X\leftarrow W\xrightarrow{v}\PP^2$ the strict transform $L_W$ thus
satisfies $L_W+qK_W\equiv F$ with $F\ge0$ exceptional over $X$.
Intersect with $v^*[\mathrm{line}]$, a nef class of canonical degree
$-3$. The projection formula proves the bound, and one can take
$W=X$ for a morphism.
\end{proof}

In particular, if $L$ has $r$ components, some plane image has degree
at least $\lceil 3q/r\rceil$. This criterion applies to each of the
elliptic quotients $\Sx,\Sy$ with $r=q$.

\begin{proposition}\label{ruling}
Under the numerical hypotheses of Lemma~\ref{degree}, suppose $L$
is contained in the boundary $D$ of a smooth completion of $S$.
If $S$ admits a morphism to a smooth curve whose general fiber is
$\PP^1$ minus $k$ distinct points, then $k\ge 2q$.
For the marked dual Hesse surface $\Sh$ the least possible $k$ is six.
\end{proposition}
\begin{proof}
Complete the base and resolve the rational map from $X$ by point
blowups over the boundary. On the resulting surface $W$ a general
complete fiber $F$ is a smooth rational curve of square zero. It is
nef and $K_W\cdot F=-2$ by adjunction. As in Lemma~\ref{degree},
$L_W+qK_W$ is numerically an effective exceptional divisor.
Consequently $L_W\cdot F\ge2q$. A general fiber misses the nodes
and the vertical boundary components, and meets every horizontal
component transversely in characteristic zero. All the $L_W\cdot F$
points thus contribute distinct punctures.

For $\Sh$, the nine strict transforms have sum $L\sim-3K_X$
by Section~\ref{hesse}, giving at least six. The pencil of lines
through a triple point off the marked line realizes six. Its general
line meets the three lines through the center only at that center,
whose exceptional curve belongs to the completion but is not a
boundary component. It meets the other six lines at distinct
unblown points and avoids the four marked exceptional curves.
\end{proof}

In \cite[Section 11, assertion (B)]{Palka} the proposed general
fiber is $\CC$ with three points deleted, hence $\PP^1$ with four
punctures. The lower bound applies to $\Sh$ and $\Sx$ with $q=3$. It concerns
an additional property beyond Conjectures 1.1 and 1.2 of \cite{Pelka}.

\subsection{A plane criterion in terms of multiplicities}\label{crem}
Let \(B\) be a reduced plane curve of degree \(e\) with strict-transform multiplicities at all proper and infinitely near points at most \(q\), and assume \(e\ge3q\). Its total image degree under any plane Cremona map is at least \(e\). Indeed for a map of degree \(d\) and base multiplicities \(r_i\), intersecting the pulled-back line class with the canonical class gives \(\sum_i r_i=3d-3\). Thus
\[
\deg(\phi_*B)\ \ge\ ed-q(3d-3)=(e-3q)d+3q\ \ge e .
\]
If \(B\) has \(r\) components and \(e>2r\), retaining their strict transforms in a boundary excludes a lines-and-conics plane model. This numerical test is independent of how the other boundary components are chosen.

\section{The marked dual Hesse surface}\label{hesse}
\begin{theorem}\label{thm:main}
There exists a smooth affine complex surface $S$ with minimal log smooth
completion $(X,D)$ such that
\begin{align*}
H_1(S,\ZZ)&\simeq(\ZZ/3\ZZ)^3,\qquad H_i(S,\ZZ)=0\quad(i\ge2),\\
\overline\kappa(S)&=\kappa(K_X+D/2)=2,\\
\Aut_{\CC}(S)&\simeq\SL_2(\FF),\\
\bigl(h^0(X,\cT),h^1(X,\cT),h^2(X,\cT)\bigr)&=(0,0,2),
\qquad \cT=T_X(-\log D).
\end{align*}
\end{theorem}

The logarithmic tangent cohomology refutes the strong rigidity assertion
\cite[Conjecture 1.1(b)]{Pelka} in the rational homology setting. It also
refutes numerical rigidity, which predicts $\chi(X,T_X(-\log D))=0$
\cite[Introduction and Lemma 10.1(d)]{Pelka}. In the example
$K_X^2=9-12=-3$ and $K_XD=9-4=5$ by adjunction, in agreement with
$\chi(X,T_X(-\log D))=K_X(K_X+D)=2$. The first logarithmic tangent
cohomology vanishes.

The torsion in $H_1(S,\ZZ)$ places the example outside the class of
integral homology planes. The group $H_1(S,\ZZ)$ is noncyclic, whereas
the first homology of the complement of an irreducible plane curve is
cyclic. Palka's earlier formulation for rational cuspidal plane curves
\cite[Conjecture 4.7]{Palka15preprint} consequently lies outside the
scope of this example.

The dual Hesse arrangement is classical \cite{AD}. There is a broad
literature on homology planes and tree resolutions obtained from line
arrangements \cite{tD,tDP,Aguilar}. Palka also used the dual Hesse arrangement
to construct a singular rational homology plane whose smooth locus has
Kodaira dimension zero \cite[Theorem 1.4 and Section 5]{Palka11}.
Here the construction and all the invariants in Theorem~\ref{thm:main} are
computed directly from the marked arrangement. In Section~\ref{sec:unique}
we identify which markings can give rational homology planes and establish
a uniqueness result for a class of line-arrangement completions.

\subsection{Construction and integral homology}

Fix a primitive cube root of unity $\omega$. In $\PP^2$ with homogeneous
coordinates $[x:y:z]$, put
\[
 A_i=\{x=\omega^i y\},\qquad
 B_j=\{y=\omega^j z\},\qquad
 C_k=\{z=\omega^k x\},
 \qquad i,j,k\in\FF .
\]
The three coordinate vertices and the nine points
$[\omega^{i+j}:\omega^j:1]$ are the twelve ordinary triple points. The latter
lie on $A_i$, $B_j$ and $C_{-i-j}$. These triples account for every pair of
lines, and each line contains four triple points.

Blow up all twelve triple points once, with map $\pi:X\to\PP^2$. Let $H$ be
the pullback of the line class and $E_p$ the exceptional curve over $p$.
Write $C$ for the strict transform of the marked line $B_0$ and $T$ for the
sum of the other eight strict transforms. Put
\[
 E=\sum_{p\in B_0} E_p,\qquad U=\sum_{p\notin B_0} E_p,\qquad
 D=C+T+E,\qquad S=X\setminus D,
\]
where the sums range over the twelve triple points. Every line other than
$B_0$ meets it at exactly one triple point. Thus the nine strict transforms
are disjoint $(-3)$-curves and $D$ has the dual tree shown in
Figure~\ref{fig:tree}. The boundary is simple normal crossing. It has no
contractible boundary $(-1)$-curve whose contraction preserves simple
normal crossings, since each such curve meets three other components at
distinct points. Hence the completion is minimal log smooth.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=1cm, y=1cm,
  v/.style={draw=blue!32!black,fill=blue!4,rounded corners=2pt,
    minimum width=8mm, minimum height=6mm,inner sep=1pt,font=\small},
  edge/.style={draw=black!65,line width=.5pt}]
\node[v,fill=blue!12] (c) at (0,0) {$-3$};
\node[above=1pt of c, font=\small] {$C$};
\foreach \j/\pos in {1/-3.0,2/-1.0,3/1.0,4/3.0} {
  \node[v] (e\j) at (\pos,-1.0) {$-1$};
  \node[v] (l\j) at (\pos-.47,-2.0) {$-3$};
  \node[v] (r\j) at (\pos+.47,-2.0) {$-3$};
  \draw[edge] (c) -- (e\j);
  \draw[edge] (l\j) -- (e\j) -- (r\j);
}
\end{tikzpicture}
\caption{The dual tree of $D$. Vertices are labelled by self-intersection.
The four middle vertices form $E$, and the eight tips form $T$.}
\label{fig:tree}
\end{figure}

In the basis $H,(E_p)_p$, the Gram matrix of $H^2(X,\ZZ)$ is
$J=\operatorname{diag}(1,-1,\ldots,-1)$. Let $B$ be the matrix with rows the
classes of the thirteen boundary components in this basis. The boundary
intersection matrix is $G=BJB^{\mathsf T}$. Taking the Schur complement of
the eight tips changes the diagonal entries of the middle vertices from
$-1$ to $-1+2/3$. Eliminating those four vertices changes the final
diagonal entry from $-3$ to $-3+12$. Hence
\begin{equation}\label{eq:det}
 \det G=(-3)^8(-1/3)^4\cdot 9=729,\qquad |\det B|=27.
\end{equation}

Compactly supported Poincar\'e duality identifies $H_i(S,\ZZ)$ with
$H^{4-i}(X,D;\ZZ)$. Since $D$ is a connected tree of rational curves,
$H^1(D,\ZZ)=0$ and $H^2(D,\ZZ)\simeq \ZZ^{13}$ by restriction to the
components. The long exact sequence, using $H^1(X,\ZZ)=H^3(X,\ZZ)=0$, gives
\[
0\longrightarrow H_2(S,\ZZ)\longrightarrow \ZZ^{13}
 \xrightarrow{\,BJ\,}\ZZ^{13}\longrightarrow H_1(S,\ZZ)\longrightarrow0 .
\]
Connectedness of $X$ and $D$ gives $H^0(X,D;\ZZ)=H^1(X,D;\ZZ)=0$, so the
higher homology vanishes as well. Equation~\eqref{eq:det} now gives
$H_2(S,\ZZ)=0$ and $|H_1(S,\ZZ)|=27$.

To recover the group structure, eliminate the four generators for the
components of $E$ using the corresponding columns of $BJ$. The remaining
generators are the nine lines. Their sum is zero, and the three generators
through each unmarked triple point have sum zero. Give $B_j,A_i,C_k$
the labels $(0,j),(1,i),(-1,k)\in\FF^2$, respectively. Every triple
has label sum zero, including the triples within each family. Mapping the
generator of label $(a,b)$ to $(1,a,b)$ therefore respects the relations
and surjects onto $\FF^3$. This map is an isomorphism by the order
calculation.

\subsection{A counterexample to the Palka negativity conjecture}
\label{sec:negativity}

\begin{theorem}\label{thm:negativity}
For the marked dual Hesse completion $(X,D)$, the divisor
$K_X+\tfrac12D$ is big. In particular
$\kappa(K_X+\tfrac12D)=2$, refuting \cite[Conjecture 1.2]{Pelka}.
\end{theorem}

\begin{proof}
In $\operatorname{Pic}(X)$ one has
\[
 K_X\sim-3H+E+U,\qquad C+T\sim9H-3E-3U,\qquad
 M:=2K_X+D\sim3H-U.
\]
Forms of degree $3m$ in three variables have dimension
$\binom{3m+2}{2}$. Vanishing to order at least $m$ at each of the eight
points off $B_0$ imposes at most $8\binom{m+1}{2}$ linear conditions. Their
pullbacks yield sections of $mM$, so
\[
 h^0(X,mM)\ge\binom{3m+2}{2}-8\binom{m+1}{2}
 =\frac{m^2+m+2}{2}.
\]
The quadratic growth in $m$ proves that $M$ is big. Since $M$ is
twice $K_X+\tfrac12D$, this gives the asserted Iitaka dimension.
\end{proof}

Adding the effective divisor $D$ to $M$ gives $2(K_X+D)$ big, so
$\overline\kappa(S)=2$.

The effective divisor $A=8C+3T+12E$ has intersection numbers $24$, $3$ and
$2$ with $C$, each tip and each component of $E$, respectively. It has square
$360$. Every other irreducible curve meets the boundary since the boundary
classes span the numerical divisor lattice over $\QQ$ by
\eqref{eq:det}, and a curve cannot have zero intersection with every
divisor on a projective surface. Therefore $A$ is ample by the
Nakai--Moishezon criterion, and $S$ is affine.

\begin{proposition}\label{prop:volume}
For rational $0\le t\le1$, the divisor $K_X+tD$ has Iitaka dimension
$-\infty$ for $t<1/3$, dimension $0$ for $t=1/3$, and dimension $2$ for
$t>1/3$. Its volume is
\[
 \vol(K_X+tD)=
 \begin{cases}
 0 & 0\le t\le 1/3,\\[2pt]
 (3t-1)^2 & 1/3\le t\le 1/2,\\[2pt]
 (11t^2-2t-1)/3 & 1/2\le t\le 1 .
 \end{cases}
\]
\end{proposition}

\begin{proof}
We have $K_X+tD\sim_\QQ (t-1/3)(C+T)+tE$. Its intersection with the
nef class $H$ is negative for $t<1/3$. At $t=1/3$, the divisor is
$\QQ$-linearly equivalent to $E/3$, whose integral multiples have only
the fixed exceptional part by intersection with each component of $E$.
For $t>1/3$ the displayed class dominates a positive rational multiple
of $A$, and is big.

For $1/3\le t\le 1/2$ the positive and negative parts of its Zariski
decomposition are numerically
\[
 P=(3t-1)\bigl((C+T)/3+E\bigr),\qquad N=(1-2t)E .
\]
The class in parentheses is nef, has square $1$, and is orthogonal to $E$.
For $1/2\le t\le 1$ the two parts are
\[
 P=(t-1/3)C+(t/3)T+tE,\qquad N=((2t-1)/3)T .
\]
Here $P$ has intersection $1+t$ with $C$, $(2t-1)/3$ with each
component of $E$, and zero with each component of $T$. In both ranges
the positive part has nonnegative coefficients along $D$, hence also
intersects curves outside $D$ nonnegatively. The nonzero negative parts
have negative definite support. The asserted volumes follow from
$\vol(K_X+tD)=P^2$ for the pseudoeffective range.
\end{proof}

\subsection{The automorphism group}

Write $F$ and $R$ for the projectivities on column vectors given by
\[
 F=\begin{pmatrix}
  1&1&1\\1&\omega&\omega^2\\1&\omega^2&\omega
 \end{pmatrix},
 \qquad R=\operatorname{diag}(\omega,1,1).
\]
Using the labels above, direct substitution of the line equations gives
$F(a,b)=(-b,a)$ and $R(a,b)=(a,b+a)$. For example, $F$ sends $A_0$ to
$B_1$, $B_1$ to $C_0$ and $C_0$ to $B_2$. Both transformations preserve
the arrangement and fix the label of $B_0$. They lift to $(X,D)$ and
restrict to $S$. Also $F^2$ is the projective interchange of $y$ and $z$,
so $F$ has order four. The products $F^iR^j$ with $0\le i<4$ and
$0\le j<3$ are distinct, since the two cyclic subgroups have trivial
intersection. This already exceeds the conjectured bound. The two label
actions generate $\SL_2(\FF)$ by elementary matrices, since conjugating
the lower transvection by $F$ gives an upper transvection.

For the exact group, every automorphism of $S$ extends to $(X,D)$ by
\cite[Lemma 2.1]{Pelka}. The unique vertex of valence four and the four
vertices of valence three determine $C$ and $E$. Any automorphism preserves
$C+E=\pi^*B_0$, so its complete linear system descends the automorphism
to a projectivity preserving the nine lines and the marked line. Conversely
such projectivities lift to the pair. The action on the labels is faithful,
since fixing the nine lines individually fixes the three coordinate
vertices and $[1:1:1]$, which form a projective frame.

A triple of distinct labels has sum zero exactly when its three lines
are concurrent. A permutation $f$ preserving triples and fixing $0$
therefore satisfies $f(-u)=-f(u)$, by using $(0,u,-u)$ for $u\ne0$.
Applying the rule to $(u,v,-u-v)$ gives $f(u+v)=f(u)+f(v)$ for $u\ne v$.
The equality for $u=v$ follows from $2u=-u$. Thus the full group embeds
in $\GL_2(\FF)$. The image contains $\SL_2(\FF)$, which has index two.
If the image were larger, it would contain $(a,b)\mapsto(a,-b)$.
A projectivity realizing that permutation would preserve each of the
three families, hence fix the three coordinate vertices. It would also
fix $A_0$ and $B_0$, hence $[1:1:1]$. As it fixes a projective frame it
would act trivially, which is impossible. This completes the group
calculation.

\subsection{Logarithmic tangent cohomology}

The differential of the blowup and the normal projections along the
boundary give the following exact sequences on $X$.
\begin{align}
0&\longrightarrow T_X\longrightarrow \pi^*T_{\PP^2}
  \longrightarrow\bigoplus_p \cO_{E_p}(1)\longrightarrow0,
  \label{eq:blowup}\\
0&\longrightarrow \cT\longrightarrow T_X
  \longrightarrow\bigoplus_{\Gamma\subset D} \cO_\Gamma(\Gamma)
  \longrightarrow0.
  \label{eq:normal}
\end{align}
The summands are sheaves supported on the indicated curves, and $\Gamma$
runs over the irreducible components of $D$. At a point of $E_p$ the
quotient of $\pi^*T_{\PP^2}$ is the quotient of $T_p\PP^2$ by the line
represented by that point of $E_p=\PP(T_p\PP^2)$. For \eqref{eq:normal},
normal projections at a crossing are independent in local coordinates.

The Euler sequence gives $h^0(\PP^2,T_{\PP^2})=8$ and vanishing in
higher degrees. Pullback to $X$ preserves those groups because
$R\pi_*\cO_X=\cO_{\PP^2}$. It follows that
\[
 \chi(X,\cT)=8-2\cdot12-9(1-3)-4(1-1)=2.
\]
The map on global sections in \eqref{eq:blowup} is evaluation at the
twelve points, under the isomorphism
$T_p\PP^2\simeq H^0(E_p,\cO_{E_p}(1))$. Its kernel is zero since the
twelve points contain a projective frame. Consequently $H^1(X,T_X)$
is the space of twelve point velocities modulo projective vector fields,
and $H^0(X,\cT)=0$.

We identify the kernel of the map from $H^1(X,T_X)$ to the cohomology of
the normal sheaves in \eqref{eq:normal}. For an arrangement line $L$,
write $Z_L$ for the divisor of its four triple points. Its strict
transform is isomorphic to $L$, with normal bundle
$N_{L/\PP^2}(-Z_L)$. The normal component of a point velocity at $p\in L$
defines an element of $N_{L/\PP^2}|_p$. From \eqref{eq:blowup}, followed by
the normal projection, the induced class is the connecting image in
\[
 0\longrightarrow N_{L/\PP^2}(-Z_L)\longrightarrow N_{L/\PP^2}
 \longrightarrow\bigoplus_{p\in Z_L} N_{L/\PP^2}|_p
 \longrightarrow0.
\]
Indeed, along the strict transform in the chart
$(s,t)\mapsto(s,st)$ with the line given by $t=0$, the normal map
multiplies by $s$. The quotient at $s=0$ is the normal direction to $L$.
Naturality of the connecting map gives the assertion. Its kernel consists
of normal velocities arising from sections of $N_{L/\PP^2}=\cO_L(1)$,
that is, from first-order motions of the line. The exceptional normal
bundles are $\cO_{\PP^1}(-1)$, with zero cohomology. Since all normal
bundles in \eqref{eq:normal} have zero global sections, $H^1(X,\cT)$
is the space of incidence-preserving velocities modulo projectivities.

Use projective vector fields to set the velocities of the three
coordinate vertices to zero. Each family of lines then has a fixed
vertex. Let $\alpha_i,\beta_j,\gamma_k$ be the relative changes in the
slopes of the three families. The incidence at the point where $A_i$,
$B_j$ and $C_{-i-j}$ meet forces
$\alpha_i+\beta_j+\gamma_{-i-j}=0$. Summing over $j$ with $i$ fixed
shows that $\alpha_i$ is constant. The other two families are constant
by summing over the analogous index, so the three constants have sum
zero. These changes are the changes induced by a diagonal projective
vector field. Subtracting it fixes all lines, and their intersections
then have zero velocity. Hence $h^1(X,\cT)=0$ and the Euler characteristic
gives $h^2(X,\cT)=2$.

\subsection{Completions from arrangements without double points}
\label{sec:unique}

\begin{theorem}\label{thm:unique}
Suppose $\rho:Y\to\PP^2$ is a composition of point blowups, $D_Y$ is a
reduced simple normal crossing divisor, and the image of its
nonexceptional components is an arrangement of distinct lines.
Assume that the lines are not all concurrent and that the arrangement
has no ordinary double points. If $Y\setminus D_Y$ is a rational
homology plane, it is isomorphic to the surface in Theorem~\ref{thm:main}.
\end{theorem}

\begin{proof}
Let $n$ count the lines, $t_r$ the points of multiplicity $r$,
and $t=\sum_r t_r$. If $\rho$ consists of $N$ blowups, then
$H^2(Y,\QQ)$ has dimension $N+1$. Compactly supported duality and the
pair sequence show $D_Y$ is connected, $H^1(D_Y,\QQ)=0$, and
$H^2(Y,\QQ)\to H^2(D_Y,\QQ)$ is an isomorphism. Thus its dual graph
is a tree and exactly $n-1$ exceptional components are omitted
from $D_Y$.

Each multiple point must be blown up at least once. Order the initial
blowups at these $t$ distinct points first. Let $s$ be the number of
their exceptional curves whose final strict transforms are omitted
from the boundary, and let $I$ be the set of points whose curves are
retained. At this stage the graph of the retained curves has
$n+|I|$ vertices and $\sum_{p\in I} r_p$ edges, where $r_p$ is the number
of lines through $p$. Its first Betti number is at least
$\sum_{p\in I}(r_p-1)-n+1$. Each subsequent blowup retaining its
exceptional curve either subdivides an edge, adds a leaf, or adds an
isolated vertex. Each blowup omitting its exceptional curve can lower
the first Betti number by at most one. The final graph is a tree and
there are $n-1-s$ later omissions. Therefore
\begin{equation}\label{eq:bound-t}
 2(t-s)\le\sum_{p\in I}(r_p-1)\le 2(n-1)-s,
 \qquad 2t\le 3(n-1).
\end{equation}

There are no points of multiplicity $n$ or $n-1$. The former is excluded
by hypothesis, and in the latter case the remaining line would meet the
pencil in ordinary double points. Thus Hirzebruch's inequality in the
form of \cite[Theorem 2.2]{Liana} gives
\[
 \tfrac34 t_3\ge n+\sum_{r\ge5}(r-4)t_r.
\]
Combining with \eqref{eq:bound-t} and the count
$\sum_r r(r-1)t_r=n(n-1)$ gives
\[
 \sum_{r\ge4}(8r-26)t_r\le n-9,\qquad
 (n-9)(n-1)\le\sum_{r\ge4}(r-3)(r+2)t_r .
\]
For $4\le r\le n$, $(r-3)(r+2)<(n-1)(8r-26)$. Hence $t_r=0$ for
$r\ge4$, and the two inequalities then force $n=9$. It follows that
$t=12$, all points are triple, and \eqref{eq:bound-t} forces $s=8$.
All later exceptional curves belong to the boundary. If one of these
blowups took place off the boundary at that stage, an isolated
component would be added that could never reconnect with the other
components. Thus all later blowups take place on the boundary and
preserve the open complement.

To identify the line arrangement, choose the three lines through a
triple point as the first family. Exactly nine of the other triples
have a line in that family, since each line lies in four triples and
no pair occurs twice. Each remaining line meets those three lines
at three different points. The last two triples therefore partition
the other six lines into two further families. Any two lines from
different families meet on a line of the third family. The three family
vertices are noncollinear. Otherwise their common line could be put at
infinity and, in affine coordinates, the three families would have
equations $x\in A$, $y\in B$, and $x+y\in C'$, for three sets of size
three. The incidence $A+B\subseteq C'$ would make $B$ invariant under a
nonzero translation, which is impossible. Place the family vertices
at the coordinate vertices. The corresponding slope sets
$A,B,C'\subset\CC^*$ now satisfy $AB\subseteq(C')^{-1}$. Diagonal scaling
makes $1\in A\cap B$. It follows that $A=B=(C')^{-1}$, a three-element
set closed under multiplication, hence the cube roots of unity.
This is the dual Hesse arrangement used above.

Finally, in the labelling by $\FF^2$, the twelve triples are the twelve
affine lines, arranged in four parallel classes. If some parallel class
contained no retained point, then the three omitted triples in that
class would give three relations whose sum is the sum of all nine line
generators. This would make the square relation matrix from the homology
presentation singular over $\QQ$. The four retained points thus
correspond to one affine line in each parallel class. The four affine
lines must be concurrent, since three forming a triangle would give a
cycle in the boundary graph. Their common label marks a line of the
original arrangement, and the retained curves are exactly the four
over that line. Coordinate permutations and diagonal transformations
act transitively on the nine lines, yielding the claimed isomorphism.
\end{proof}

\subsection{Earlier bounds from boundary orbits}\label{sec:koras-orbits}

A companion note \cite{OrbitBounds} studies finite subgroups $G$ of the automorphism group of a rational homology plane of log general type. On the minimal SNC completion, let $P$ be the positive part in the Zariski decomposition of $K_X+D$. Call a boundary component positive branching if it meets at least three other components and has positive intersection with $P$. Let $b$ count those components and $k$ their $G$-orbits. The boundary-orbit calculation records the following estimates:
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Boundary-orbit case & Recorded bound on $|G|$\\
\midrule
$k\ge4$ & $6$\\
$k=3$ & $10$\\
$k=2$ & $47$\\
$k=1$ and $b\ge2$ & $94$\\
$b=1$ & $252$\\
\bottomrule
\end{tabular}
\end{center}
The uniform estimate $252$ in that note combines its quotient-volume inequalities with a separate calculation for a unique positive branching component. In the single-branching case the three finite indices on the quotient are enumerated using Riemann--Hurwitz, the negative continued fractions of the terminal chains and the square boundary determinant. The recorded final numerical tuple is $(2,3,13)$ with quotient action of order one on the branching curve. The kernel estimate in the note also excludes that tuple for orders above $252$. The attachment contains the geometric assumptions used in the quotient calculation and the exact enumerator. These are results recorded in the earlier working note and require separate verification. The explicit group of the Hesse surface in Section~\ref{hesse} gives $24$.

\section{The two elliptic product quotients}\label{examples}

\begin{theorem}\label{product}
Let $S$ be a smooth rational homology plane of log general type. If
$S$ has a finite \et\ cover isomorphic to a product of two smooth connected
curves, it is isomorphic to exactly one of $\Sx,\Sy$ constructed in
Section~\ref{examples}. Both satisfy
\[
 \kappa(K_X+D/2)=2,\qquad
 (h^0,h^1,h^2)(X,T_X(-\log D))=(0,0,1)
\]
on their minimal completions. Their automorphism groups are
$(\ZZ/3)^2$ and $(\ZZ/2)^2$, respectively. For each surface and every
birational map $X\dashrightarrow\PP^2$, some boundary component has
image of degree at least three.
\end{theorem}

The construction is a version for punctured curves of the projective product-quotient construction studied in \cite{Cat}. We first exhibit the surfaces and calculate their invariants, and then prove that every finite \'etale product cover in the theorem reduces to one of these two models.

Suppose a finite group $G$ acts faithfully on each of two elliptic
curves $E_1,E_2$. Remove one orbit $P_i$ on each factor, writing
$U_i=E_i\setminus P_i$. Assume that both complete quotient curves are
rational and that the action on $U_1\times U_2$ is free. The quotient
$S$ is smooth and affine. It is a rational homology plane precisely if
\begin{equation}\label{eproduct}
 |P_1|\,|P_2|=|G|.
\end{equation}
Indeed $H^1(U_i,\QQ)^G=H^1(U_i/G,\QQ)=0$ since $U_i/G\simeq\A^1$.
For a finite group the rational cohomology of a quotient is the
invariant cohomology, also in the branched case (by equivariant
triangulation and averaging). K\"unneth gives $H^1(S,\QQ)=0$ and
vanishing in degrees above two. Now apply multiplicativity of the
Euler characteristic for the free action.

\subsection{The Eisenstein curve}
Let $\omega$ be a primitive cube root of unity, put
$E=\CC/\ZZ[\omega]$, and choose $0\ne p\in\ker(1-\omega)$ on $E$.
On $E^2$ take
\[
 g(x,y)=(\omega x,\omega^{-1}y),\qquad
 b(x,y)=(\omega x+p,\omega y+p).
\]
They commute and generate $G\simeq(\ZZ/3)^2$. Remove
$P_1=\ker(1-\omega)$ from the first factor and
$P_2=\{y:(1-\omega)y=p\}$ from the second. Both sets are orbits of
size three. The four order-three subgroups are generated by $g,b,gb,g^{-1}b$.
The last two act by a nonzero translation on one factor. Any point
fixed by $g$ has first coordinate in $P_1$, and any point fixed by $b$
has second coordinate in $P_2$. The complete factor quotients are
rational by Riemann--Hurwitz. Thus
\[
 \Sx=\big((E\setminus P_1)\times(E\setminus P_2)\big)/G
\]
is a smooth rational homology plane.

\subsection{The Gaussian curve}\label{gauss}
Put $E=\CC/\ZZ[i]$, $p=1/2$, $p'=i/2$ and $\epsilon=p+p'$ on $E$.
Write $T_v$ for translation by $v$, $r(z)=iz$, and
\[
 G=E[2]\rtimes\langle r\rangle,\qquad a=T_p,\qquad a'=T_{p'}.
\]
Thus $r$ exchanges $a$ and $a'$ by conjugation. The group has order
$16$. Set $P=\{z:(1-i)z\in\{p,p'\}\}$, a single orbit of size four.
Consider the automorphisms $\phi_\pm$ of $G$ defined by
\begin{equation}\label{phi}
 \phi_\pm(a)=ar^2,\qquad \phi_\pm(r)=ar^{\pm1}.
\end{equation}
They send $a'$ to $a'r^2$ and preserve the defining relations
$a^2=(a')^2=r^4=1$, $[a,a']=1$, $rar^{-1}=a'$ and
$ra'r^{-1}=a$. The identity $\phi_-\phi_+=\operatorname{Ad}(r)$
also verifies invertibility.

The complete factor quotient is rational. Its branch orders are
$4,4,2$, with inertia represented by $r,ar,ar^2$ respectively.
Indeed $T_vr$ has two fixed points for any $v\in E[2]$. The four
order-four stabilizers split into two conjugate pairs according as
$v\in\{0,\epsilon\}$ or $v\in\{p,p'\}$. The second pair belongs
to $P$. The involutions with derivative $-1$ and shifts $p,p'$
give the remaining orbit of size eight. All other nontrivial
stabilizers are subgroups of these cyclic groups.

Use the graph action $h\cdot(x,y)=(h x,\phi_+(h)y)$.
It is free on $(E\setminus P)^2$ since $\phi_+(r)=ar$ and
$\phi_+(ar^2)=a'$ take the two interior inertia classes to a
puncture stabilizer and to a translation. The nontrivial powers of
the puncture stabilizers fix only punctures, as follows from
$(ar)^2=T_\epsilon r^2$ and its four fixed points. By
\eqref{eproduct}, $\Sy=(E\setminus P)^2/G$ is a smooth rational
homology plane.

\subsection{Minimal boundaries, negativity and automorphisms}\label{boundary}

Take the minimal resolution $X\to Y=(E\times E)/G$. Include in $D$
all exceptional curves and the strict transforms $V,H$ of the images
of $P_1\times E$ and $E\times P_2$, respectively. The two factor
actions are faithful, so the quotient is unramified in codimension one.
All singularities lie on the two boundary images. The corner set
$P_1\times P_2$ is a single free orbit. In the first example this
uses $\langle g\rangle\cap\langle b\rangle=1$, and in the second it
uses $\phi_+(ar)=r^3$ and the disjointness, away from the identity,
of the two classes of order-four subgroups. Thus $V$ and $H$ meet
once transversely at a smooth point.

The normalizations of the two boundary images are quotients of $E$
by the puncture stabilizers on the opposite factors. They are
rational. Singularities along each arise at the branch points of that
elliptic quotient, with orders $(3,3,3)$ or $(4,4,2)$. Along $V$ the
two local characters are inverse, since the stabilizer is generated,
up to conjugacy, by $g$ or by $(ar,r^3)$. Along $H$ they are equal,
since the generators there are $b$ or $(r,ar)$. At order two the
two types coincide. The Hirzebruch--Jung resolution at order $d$ for
inverse characters is a chain of $d-1$ curves of square $-2$. For
equal characters the resolution is one curve of square $-d$. The
image of a coordinate axis meets the terminal component transversely
on the resolution. These statements also follow from the continued
fractions $d/(d-1)=[2,\ldots,2]$ and $d/1=[d]$.

The boundary images on $Y$ have rational self-intersection zero,
by pullback to disjoint translates in the product. An inverse-character
chain contributes $(d-1)/d$ to the correction from the strict transform
to the rational pullback, and a scalar singularity contributes $1/d$.
These numbers are the first diagonal entries of the inverses of the
negatives of the corresponding chain matrices. Hence $V^2=-2$,
$H^2=-1$ in both cases. They both have valence four, so the pairs
are minimal log smooth. Figure~\ref{fig} depicts the two trees.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.72cm,y=.68cm,
  n/.style={circle,draw=blue!35!black,fill=blue!4,minimum size=5.4mm,
            inner sep=0pt,font=\scriptsize},
  core/.style={n,fill=blue!14},
  t/.style={n,fill=teal!20},
  e/.style={line width=.5pt,black!65}]
\foreach \j/\x/\b/\a in {9/0/2/3,16/10/3/4}{
\begin{scope}[shift={(\x,0)}]
\node[core] (V) at (-.75,0) {$-2$};
\node[core] (H) at (.75,0) {$-1$};
\draw[e] (V)--(H);
\node[above=2pt of V] {$V$};
\node[above=2pt of H] {$H$};
\foreach \k in {-1,0,1}{
\pgfmathtruncatemacro{\len}{\j==16 && \k==0 ? 1 : \b}
\foreach \i in {1,...,\len}{
  \node[n] (V\k-\i) at (-.9-1.1*\i,\k) {$-2$};
  \ifnum\i=1\draw[e] (V)--(V\k-\i);\else
  \pgfmathtruncatemacro{\pre}{\i-1}
  \draw[e] (V\k-\pre)--(V\k-\i);\fi}
\pgfmathtruncatemacro{\val}{\j==16 && \k==0 ? 2 : \a}
\ifnum\val=2\node[n] (h\k) at (2,\k) {$-2$};\else
\node[t] (h\k) at (2,\k) {$-\val$};\fi
\draw[e] (H)--(h\k);}
\node at (-.35,-1.96) {$S_{\j}$};
\end{scope}}
\end{tikzpicture}
\caption{Self-intersections in the minimal boundaries. The tips of
square $-3$ or $-4$ make up the divisor $L$.}\label{fig}
\end{figure}

The canonical class of $Y$ is numerically trivial by finite pullback.
Resolving an inverse-character singularity has discrepancy zero. For a
scalar singularity with exceptional curve $L_i$ of square $-d$, adjunction
gives discrepancy $-(d-2)/d$. Thus for $\Sx$ the sum $L$ of the three
$(-3)$-tips satisfies $L\equiv-3K_X$. For $\Sy$ the sum of the two
$(-4)$-tips satisfies $L\equiv-2K_X$. Lemma~\ref{degree} gives the
plane-degree obstruction. A birational morphism would send the three
tips to curves of total degree $9$ or the two tips to curves of total
degree $6$, respectively. Neither total can be reached using only
points, lines and conics.

For $\Sx$, $2K_X+D\equiv D-2L/3$ is big by the positive coefficient
criterion in Section~\ref{tools}. For $\Sy$, $2K_X+D\equiv D-L$.
Give $V,H$ weight one, the two length-three arms weights
$3/4,1/2,1/4$ outwards from $V$, the two single $(-2)$-tips weight
$1/2$, and the $(-4)$-tips weight zero. This divisor has square
$3/2$ and is nef by direct intersection with the boundary and
effectivity elsewhere. It is big and dominated by $D-L$.
This proves bigness in both cases and also $\overline\kappa=2$.

Eliminating all arms in the Gram matrix leaves the matrix with
diagonal zero and off-diagonal one. Each arm has absolute determinant
its branch order. Hence the two absolute determinants are $27^2$
and $32^2$, respectively. By \eqref{det} these distinguish the surfaces.
For $\Sx,\Sy$, the pairs $(K_X^2,K_X\cdot D)$ are $(-1,2)$ and $(-2,3)$, respectively. Formula~\eqref{numerics} gives $\chi(X,T)=1$ and $(K_X+D)^2=-1$ for both.

By \cite[Lemma 2.1]{Pelka} every automorphism extends to $(X,D)$.
This group is finite. Indeed it preserves an ample class obtained
by summing the orbit of an ample integral class, since the boundary
basis is permuted. Numerical equivalence agrees with linear equivalence
on $X$. Thus the group is algebraic of finite type, by a projective
embedding and preservation of $D$. A nonzero element in its Lie algebra
would give a nonconstant entire curve in $S$ by exponentiation. Every
entire map lifts to the universal cover, a bidisk, so is constant.
In particular $h^0(T_X(-\log D))=0$, and the Euler characteristic
forces $h^2\ge1$.

The group preserves $V,H$ individually. Restriction to them is
faithful, since an element fixing both pointwise has identity derivative
at their transverse intersection and finite order, hence is the
identity by local linearization. On either component the image is a
finite subgroup of the affine group fixing the common node at infinity.
Such a group is cyclic by translating its common finite fixed point to
zero. It permutes the three attaching points faithfully, so has order
at most three. In the Gaussian case one point is distinguished by
its arm type, giving order at most two. Conversely the center of $G$,
acting on just one factor, commutes with the graph action and acts
faithfully on the quotient. Its order is nine or four, with center
$G$ or $\langle T_\epsilon,r^2\rangle$, respectively. Both upper
bounds are attained. This proves all the assertions about the
individual automorphism groups.

It remains to distinguish infinitesimal rigidity from the nonvanishing
of the obstruction space. Put $A=E_1\times E_2$ and
$B=(P_1\times E_2)\cup(E_1\times P_2)$. Pull back sections on $X$
away from the exceptional curves, via the \'etale part of $A\to Y$.
The complement of its domain in $A$ is finite, so sections extend
there since the target sheaf is locally free. By Serre duality this
gives an injection
\[
 H^2(X,T_X(-\log D))^*\lhook\joinrel\longrightarrow
 H^0(A,\Omega_A^1(\log B)\otimes K_A)^G .
\]
Write $\rho_i$ for the character on the invariant differential of
$E_i$ and $\delta_K=\rho_1\rho_2$ for the character on $H^0(K_A)$.
By the product decomposition the space on the right is the
$G$-invariant part of
$\bigoplus_i H^0(E_i,K_{E_i}(P_i))\otimes\delta_K$.
For each summand before twisting, the residue theorem gives an exact
sequence whose subspace is the character $\rho_i$ of the holomorphic
forms and whose quotient is the sum-zero subspace of the permutation
representation on $P_i$. Indeed the residues sum to zero and the
codimension-one image follows from Riemann--Roch. Because
$\delta_K$ is nontrivial, the twisted residue subspace has one
invariant exactly when $\delta_K$ restricts trivially to the
stabilizer of a puncture, by transitivity and Frobenius reciprocity.

For $\Sx$ we have $\delta_K(g)=1$ and $\delta_K(b)=\omega^2$.
The two puncture stabilizers are $\langle g\rangle,\langle b\rangle$.
Neither $\rho_i\delta_K$ is trivial, by evaluation on $g$. For $\Sy$
we have $\delta_K(a)=\delta_K(r)=-1$. The stabilizers in the common
group are conjugate to $\langle ar\rangle,\langle r\rangle$.
Neither $\rho_i\delta_K$ is trivial, by evaluation on $r$. In each
example the upper bound on $h^2$ is therefore one. Together with
$h^0=0$ and $\chi=1$ this gives $h^1=0$, $h^2=1$. No inference of
an actual obstructed deformation is made from the nonzero
obstruction space.

\subsection{The integral homology groups}\label{product-hom}

The integral computation gives the
invariant factors of $H_1(\Sx,\ZZ)$ and $H_1(\Sy,\ZZ)$ as $(3,3,3)$
and $(4,8)$, respectively. The following presentation specifies the calculation in \texttt{homology.py}. Each orbifold factor group is the free product of two cyclic
inertia groups, since its quotient is a once-punctured sphere with two
cone points. In their direct product, given by four power relations
and four cross-factor commutation relations, the fundamental group of
$S$ is the inverse image of the diagonal under the two quotient
homomorphisms to $G$, with the second action expressed in the
coordinates of the first. To see this, use the action on the product
of the universal covering disks. This inverse image acts freely
there with quotient $S$. Its cosets are indexed by $G$, with action
$(l,r)\cdot z=lzr^{-1}$. Lifting the presentation complex to these
cosets, collapsing a spanning tree, and taking the Smith form of
the cellular relation matrix computes the claimed factors. Their
products also follow from the boundary intersection determinants
without any group calculation.

\subsection{Classification of finite product covers}\label{productclass}

\subsection{Reduction of product covers to branch orders}\label{reduction}

We now prove exhaustiveness. Suppose $U_1\times U_2\to S$ is any
finite \et\ product cover as in Theorem~\ref{product}. Both curves are
affine by affineness of $S$, and $e(U_1)e(U_2)$ equals the cover degree.
The only positive Euler characteristic case would give two affine
lines and degree one, impossible in log general type. Both curves are
therefore hyperbolic. Their analytic universal covers are disks.

We may replace the product cover by a Galois product cover. Indeed
the universal cover of $S$ is a bidisk, and its holomorphic
automorphisms preserve the factors up to permutation. The normal
core of the finite-index subgroup $\pi_1(U_1)\times\pi_1(U_2)$ in the
deck group is an intersection of finitely many conjugates, each a
product subgroup. The core is therefore a product of finite-index
subgroups of the two curve groups. The corresponding finite
coverings are algebraic by Riemann existence. This gives a product
on which the finite deck group $\Gamma$ acts freely, possibly
interchanging the two factors. The algebraic action respects the
analytic splitting by the bidisk automorphism description.

Denote the factor-preserving subgroup by $G$ and put
$\delta=[\Gamma:G]\in\{1,2\}$. The kernels on the two factors act
freely on the opposite factors and commute. Their product is normal
in $\Gamma$ and quotienting by it again gives a product of affine
curves with a free action of the residual group. The two residual
factor actions of its factor-preserving subgroup are faithful.
Indeed a map inducing the identity on a curve quotient belongs to
the corresponding curve deck group. Reuse the letters $G,\Gamma,U_i$
after this reduction. The reduced curves are still hyperbolic.

Write $n=|G|$. Since $H^1(S,\QQ)=0$, each $H^1(U_i,\QQ)^G=0$.
For $\delta=2$ this follows because the residual involution exchanges
the two invariant summands, whose diagonal gives the full invariants.
Thus $U_i/G\simeq\A^1$, so the removed set in the completion of
each $U_i$ is a single orbit. Let $s=(m_1,\ldots,m_k)$ list the
interior branch orders of the first quotient in nondecreasing order,
and let $t$ be the list for the second. Set
\[
 w(s)=k-1-\sum_j 1/m_j,\qquad M_s=\max_j m_j .
\]
Riemann--Hurwitz gives $e(U_1)=-n w(s)$ and similarly for $U_2$.
Freeness on the product implies
\begin{equation}\label{arith}
 n w(s)w(t)=\delta,\qquad ab\mid n\quad(a\in s,\ b\in t).
\end{equation}
Indeed for every two interior orbits of sizes $n/a,n/b$, the
product orbit set has size divisible by $n$. Equivalently for
freeness, the unions of all conjugates of the interior inertia
subgroups on the two sides intersect only in the identity.
On each side $G$ is generated by the branch monodromies of the
interior points, with puncture monodromy the inverse of their product
in a suitable order.

One has $w(s)>0$, $w(s)\ge1/6$ and $w(s)M_s\ge1/2$, by considering
$k=2$ and $k\ge3$ separately. Thus $n\le36\delta$. If $\delta=1$,
\eqref{arith} gives $w(s)M_s\le2$ and likewise for $t$.
If $\delta=2$, then $s=t$ and $w(s)M_s\le\sqrt2$.
In particular $k\le4$ and $M_s\le6$ in either case, by
$w(s)\ge k/2-1$ and $w(s)\ge 1/2-1/M_s$.
The full list with $0<w(s)M_s\le2$ is
\[
 23,\ 24,\ 25,\ 26,\ 33,\ 34,\ 44,\ 222,\ 223,\ 2222 ,
\]
where consecutive digits give the entries. Substituting in
\eqref{arith} gives Table~\ref{table}, up to interchanging factors.
\begin{table}[htbp]
\centering
\caption{Possible orders and interior signatures. Mixed means that
some elements exchange the factors.}\label{table}
\small
\begin{tabular}{rrr@{\qquad}rrr@{\qquad}rr}
\toprule
\multicolumn{6}{c}{Factor preserving, $\delta=1$}
 &\multicolumn{2}{c}{Mixed, $\delta=2$}\\
\cmidrule(lr){1-6}\cmidrule(lr){7-8}
$n$&$s$&$t$&$n$&$s$&$t$&$n$&$s=t$\\
\midrule
4&222&222&12&24&33&8&222\\
6&33&222&16&24&24&18&33\\
8&24&222&18&23&33&32&24\\
9&33&33&24&23&24&72&23\\
12&23&222&36&23&23&&\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Groups and elliptic curve actions}\label{groups}

\begin{lemma}\label{36}
A group of order $36$ cannot be generated by two elements of orders
dividing $2,3$, respectively.
\end{lemma}
\begin{proof}
If the Sylow $3$-subgroup is normal, the quotient of order four
would be generated by a single involution. Otherwise there are four
Sylow $3$-subgroups. Conjugation on them has transitive image
containing an element of order three, since an involution alone
cannot act transitively. Its order divides $36$ and $24$ and is
a multiple of $12$, hence the image is $A_4$. The kernel has order
three and is central, as $A_4$ has no quotient of order two. The
preimage of the normal Klein four group is a direct product of this
kernel with a Sylow $2$-subgroup, so the latter is characteristic
in that preimage and normal in the whole group. The quotient of
order nine would then be generated by a single element of order
dividing three.
\end{proof}

\subsubsection{Exclusions for factor-preserving actions}
For $n=4$, each generating system of involutions must use at least
two distinct ones, and there are at most three. For $n=6,18$, the
Sylow $3$-subgroup is normal, precluding generation by elements of
order three. For $n=8$, generation by involutions and the presence
of order four require the dihedral group of order eight. Generation
by involutions requires both reflection classes, and generation by
elements of orders two and four requires one reflection. These
requirements violate disjointness of interior inertia.

For $n=12$, a normal Sylow $3$-subgroup precludes generation by
orders $2,3$ or $3,3$. Otherwise the conjugation action on the
four Sylow $3$-subgroups gives $A_4$ (the kernel has order dividing
three and cannot contain all four subgroups). This group has no
element of order four and is not generated by involutions.
For $n=24$, normality of the Sylow $3$-subgroup again contradicts
generation by orders $2,3$. Otherwise the transitive action on four
such subgroups has image $A_4$ or $S_4$ by the generation condition.
The image $A_4$ cannot be generated by elements of orders dividing
two and four. In $S_4$ the involution paired with a $3$-cycle is a
transposition by parity. The disjoint involution paired with a
$4$-cycle must therefore be a double transposition. Such a pair
does not generate $S_4$ since its image modulo the normal Klein
four group is cyclic. Lemma~\ref{36} excludes $n=36$.

\subsubsection{Order nine}
Each generating pair has two elements of order three, so $G\simeq
(\ZZ/3)^2$. The two generators on either side are independent.
Their product has order three, giving three punctures and a curve of
genus one, since $e(U_i)=-3$. The presence of a fixed-point
automorphism of order three gives the Eisenstein elliptic curve.
There are four subgroups of order three. On either side two are
interior inertia, one is puncture inertia and one is the kernel
of the derivative character, acting by translations. The interior
sets are complementary by freeness. Thus the two puncture subgroups
are distinct, as are the two translation subgroups. On each puncture
subgroup both derivative characters are nontrivial.
The characters are independent, so on one puncture subgroup they
are equal and on the other inverse. Exchange factors if necessary
so the first puncture subgroup has inverse characters.

Choose a generator $g$ of this subgroup and place its fixed points
at the origins on the two factors, obtaining derivatives
$(\omega,\omega^{-1})$. Choose the generator $b$ of the other
puncture subgroup with derivatives $(\omega,\omega)$. Commutation
forces its two shifts to be in $\ker(1-\omega)$ and faithfulness
forces both to be nonzero. Changing signs independently on the
curves makes them both $p$. The punctures on each factor are
exactly the fixed points of its puncture subgroup. This gives $\Sx$.

\subsubsection{Order sixteen}\label{sixteen}
An element of order eight in $G$ would generate an index-two
cyclic subgroup. All elements of order four would then square to
its unique involution, contradicting disjointness. This also rules
out order sixteen. If $d$ is the puncture order, Riemann--Hurwitz
gives $2g-2=4-16/d$ for the complete factor, hence $d=4$ and
$g=1$. The interior order-four element has a fixed point and
identifies the curve with the Gaussian elliptic curve. Normalize
its stabilizer to $\langle r\rangle$ by a choice of origin and
generator. The translation kernel has order four and is $i$-stable.
It cannot be cyclic since no unit modulo four squares to $-1$.
Thus it is $E[2]$. The remaining order-four orbit is the deleted one,
exactly as in Section~\ref{gauss}.

It remains to identify the graph between two copies of $G$. For an
isomorphism $\theta$ defining a free graph action, $\theta(r)$ belongs
to the puncture class, hence equals $T_v r^{\pm1}$ with $v=p,p'$.
The noncentral involution $ar^2$ belongs to interior inertia.
Its image must be a noncentral translation since the puncture squares
are central and all other nontranslation involutions belong to
interior inertia. Thus $\theta(a)$ is $T_w r^2$ with $w=p,p'$.
Conjugating in the second factor by $r$ can set $w=p$.
Conjugation by $a$ then switches the shifts $p,p'$ of
$\theta(r)$ without changing $\theta(a)$. We obtain $\phi_+$ or
$\phi_-$ of \eqref{phi}. Interchanging the factors inverts the
isomorphism and $\phi_-\phi_+=\operatorname{Ad}(r)$, so both
give $\Sy$.

\subsection{Exclusion of mixed actions}\label{mixed}

Suppose $\delta=2$ and let $\alpha$ be conjugation on $G$ by an
element exchanging the factors. The two actions are related by
$\alpha$ up to identifications of the curves. In particular
$\alpha^2$ is inner. A mixed involution on a product has a fixed
graph and is impossible here.

\begin{lemma}\label{involution}
In the mixed case $G$ has a central involution $u$ fixed by
$\alpha$. On either curve its fixed set equals the puncture set.
\end{lemma}
\begin{proof}
Compactify both curves, then take the quotient of their product
by $\Gamma$. All vertical and horizontal puncture curves have a
single irreducible image, since punctures form one orbit on each
side. At every pair of punctures the stabilizer must contain an
element exchanging the axes. Otherwise the stabilizer is
factor-preserving, cyclic and faithful on both tangent lines.
The two local branches of the same global boundary curve are
then distinct. On a log resolution they are joined by a chain
of exceptional curves, giving a cycle in the dual graph. This
follows from the cyclic quotient resolution with its two coordinate
axes. In the smooth case one simply blows up the node. The cycle
contradicts the tree property in Section~\ref{tools}.

A stabilizing mixed element has even order, and its square must
have even order as well, since otherwise an odd power is a mixed
involution. Thus the two puncture stabilizers in $G$ share an
involution. They are cyclic. Varying one puncture at a time
shows that the same involution $u$ lies in all the puncture
stabilizers on both sides. This characterization gives centrality
and $\alpha(u)=u$. If it fixed an interior point on one side,
the exchange would give an interior fixed point on the other,
contradicting freeness.
\end{proof}

Order $18$ again fails because the Sylow $3$-subgroup is normal.
Order $72$ fails by applying Lemma~\ref{36} to $G/\langle u\rangle$.
For order $8$ the only groups generated by involutions are
the dihedral and elementary abelian groups. The dihedral case
would require both actions to use both reflection classes.
In the elementary abelian case each interior triple is a basis.
Since $(\alpha-1)^2=0$ on $\mathbb F_2^3$, the fixed space has
dimension at least two. Two disjoint bases interchanged by
$\alpha$ would require six nonfixed elements, but there are
at most four.

It remains to treat order $32$. Write the interior generators
as $x,y$ of orders $2,4$ and let $d$ be the order of $xy$.
Then $2g-2=8-32/d$, so $d\ge4$. An element of order $16$ would
force all order-four squares to coincide by the index-two
argument of Section~\ref{sixteen}. Order $32$ would also give
an element of order $16$. Thus $d=4$ or $8$.

If $d=4$, the curve has genus one. The derivative group has order
four, since $y$ has order four and fixes a point. The translation
kernel therefore has order eight. Since $u$ fixes a point,
its derivative is $-1$. Centrality would force every translation
in the group to have order dividing two, an impossibility.

If $d=8$, the curve has genus three, with four punctures. Taking
the quotient by $u$ gives an elliptic curve by Riemann--Hurwitz
and Lemma~\ref{involution}. The group $\bar G=G/\langle u\rangle$
acts faithfully on this curve. The interior inertia orders remain
$2,4$ since $u$ fixes no interior points. Puncture inertia now
has order four. As in Section~\ref{sixteen}, this elliptic action
identifies $\bar G$ with $E[2]\rtimes\langle r\rangle$ on the
Gaussian curve. Every order-four element of $\bar G$ is conjugate
to $\bar y^{\pm1}$ or to $(\overline{xy})^{\pm1}$. All lifts of
the first type have order four, and all lifts of the second have
order eight, since two lifts differ by the central involution.
As $\alpha$ preserves $u$, the image of $\alpha(y)$ in $\bar G$
must have order four and be of the first type. Thus $\alpha(y)^2$
is conjugate to $y^2$ in $G$, again contradicting disjoint
interior inertia. This completes Theorem~\ref{product}.

\section{Reduced anticanonical multiples and the triple cover}\label{triple-cover}
The divisor that gave the plane-degree obstruction in Section~\ref{tools} imposes strong restrictions on the completion. We first determine which positive multiples can occur. We then classify the triple-cover case.

\begin{proposition}\label{pos}
Let $(X,D)$ complete a smooth rational homology plane of log general type. If $0<J\le D$ is reduced and $J\equiv-qK_X$ for a real $q>0$, then $q=2$ or $q=3$.
\end{proposition}
\begin{proof}
Write $c$ for the number of connected components of the forest $J$. Then $(K_X+J)\cdot J=-2c$, so $q(q-1)K_X^2=-2c$. The value $q=1$ is impossible. If $q>1$, we have $K_X^2<0$. A rational surface with negative canonical square cannot be minimal, so contains a $(-1)$-curve $E$. Consequently $q=J\cdot E$ is an integer. For a component $C\subset J$ of valence $v$ in $J$, adjunction yields
\begin{equation}\label{adj}
 C^2=-2+\frac{v-2}{q-1}.
\end{equation}
A tree of more than one vertex has a tip of valence one, forcing $q=2$. If all vertices are isolated, integrality in \eqref{adj} gives $q=2$ or $3$.

Suppose $0<q<1$. Since $q(1-q)\le1/4$ and $K_X^2\le9$, we must have $c=1$ and $K_X^2\in\{8,9\}$. If $J=D$, then $K_X+D\equiv-(1-q)J/q$ cannot be big. Otherwise $\rho(X)=10-K_X^2$ and the boundary basis property force $\rho(X)=2$, $K_X^2=8$, $q=1/2$, and $D=J+B$ with its two components meeting once. Now $K_X\cdot B=-2$, so $B^2=0$ by adjunction. The nef curve $B$ satisfies $(K_X+D)\cdot B=-1$, excluding log general type.
\end{proof}

\begin{theorem}\label{anti}
Let $(X,D)$ be a minimal log smooth completion of a smooth rational
homology plane. If a nonzero reduced subdivisor $L\le D$ satisfies
$L\equiv -qK_X$ numerically for a real number $q>2$, then $q=3$.
There are exactly two isomorphism classes of such open surfaces.
Three components of $L$ give $\Sx$ and nine give the marked dual Hesse
surface $\Sh$. In this class the sharp upper bound on the automorphism
group order is $24$.
\end{theorem}

For Theorem~\ref{anti} no assumption on the log Kodaira dimension is needed. Write $m=\#L$. Formula~\eqref{adj} is valid for every $q>2$. A tip of valence one would have nonintegral self-intersection. Thus the $m$ components are disjoint, and substituting $v=0$ forces $q=3$ and $C^2=-3$. On a rational surface we now have $L\sim-3K_X$. Also
$K_X+D/2\equiv (D-L)/2+L/6$ is big by Section~\ref{tools}.
The same positive coefficient argument works for $K_X+tD$ when
$t>1/3$.

Take the cyclic triple cover $f:W\to X$ defined by the cube root
$\cO_X(-K_X)$ of $\cO_X(L)$. It is connected and smooth, since
branching is simple in the equation $z^3=s_L$ along disjoint
smooth curves. The reduced ramification divisor $R$ has $m$
disjoint $(-1)$-curves, by $f^*L=3R$. The tautological root
section gives $R\sim-f^*K_X$, so $K_W\sim R$. Contract $R$ to
get a smooth projective surface $Z$ with $K_Z\sim0$. The deck
transformation $\tau$ on $Z$ has precisely $m$ fixed points.
Using $K_X^2=-m/3$ and $e(X)=12+m/3$ gives
\[
 e(Z)=3e(X)-2e(L)-m=36-4m.
\]
By the Enriques--Kodaira classification, $Z$ is an abelian surface
or a K3 surface. Thus $m=9$ or $3$. The number of components of
$D-L$ is $10-2m/3$. For such a component $B$, adjunction gives
\begin{equation}\label{meet}
 L\cdot B=3(B^2+2).
\end{equation}
Whenever $B$ meets $L$ three times, its preimage defines a smooth
elliptic curve on $Z$. Indeed the preimage on $W$ is a connected
cyclic triple cover branched at three points, and meets the
three different ramification curves transversely. Smoothness is
preserved under their contraction.

\subsection{The abelian case}\label{abelian}
No rational boundary curve $B$ can be disjoint from $L$, since
its preimage would give rational curves on an abelian surface.
The four curves of $D-L$ therefore have at least twelve edges to
the nine curves of $L$. The tree has exactly twelve edges, so
each of the four has three neighbours in $L$, square $-1$ and
no other neighbours.

Project the four classes orthogonally off the span of $L$ in
$\NS(X)_\QQ$. They remain independent, and each has square
$-1+3/3=0$. By the Hodge index theorem two independent isotropic
vectors in a space of signature $(1,3)$ cannot be orthogonal.
Hence every two of the four curves share a neighbour in $L$.
They all share one such neighbour, since otherwise the dual
graph contains a cycle. Their four elliptic lifts on $Z$ pass
through its contracted point and meet pairwise transversely
there, with no other intersections.

Use the common point as origin. Elliptic curves through it are
subgroups, and addition from the product of any two of them to
$Z$ is an isomorphism, since their intersection has order one.
The other two curves are graphs of isomorphisms by the same
intersection calculation. Normalize one graph to the diagonal.
The deck transformation acts by a scalar primitive cube root
on both factors, since it preserves the axes and the diagonal
and has order three. Thus both factors are isomorphic to the
Eisenstein curve. The last graph has slope a unit $\lambda$ of
$\ZZ[\omega]$ with $1-\lambda$ a unit too. The only choices are
$-\omega$ and $-\omega^2$, interchanged by swapping factors.
This uniquely determines the open quotient, obtained by
deleting the four elliptic curves and dividing by the scalar
order-three group. Indeed every contracted point lies on the
deleted union by connectedness of the boundary.

Conversely, Section~\ref{hesse} constructs a surface with nine disjoint $(-3)$-curves whose sum is $-3K_X$. Its uniqueness in the abelian case therefore identifies the open surface above with $\Sh$. The group and cohomology calculations there apply without further choices.

\subsection{The K3 case}\label{k3}
There are three curves in $L$ and eight further components.
By \eqref{meet} a further component either meets all three or
is a $(-2)$-curve disjoint from them. The tree property forces
exactly one component $B$ meeting all three. The seven $(-2)$-curves
form a forest, each connected piece of which attaches once to
$B$. On $Z$ the lift of $B$ is a smooth elliptic curve $B^*$
through all three fixed points. The forest lifts to three
disjoint copies since each piece is simply connected and avoids
the branch locus.

The forest matrix is negative semidefinite and singular. Indeed,
a positive direction would give three orthogonal positive
directions on $Z$. Negative definiteness would give 21
independent negative directions, impossible on a projective
K3 surface of Picard rank at most 20. Thus some connected
piece has singular matrix. In each copy its kernel contains a
strictly positive integral vector by Perron--Frobenius applied
to the adjacency matrix. The corresponding divisors are nef
of square zero, since their intersections with their own
components are zero and all remaining intersections are
nonnegative. They are numerically proportional by the Hodge
index theorem.

A nonzero nef isotropic class on a K3 surface gives a genus-one
fibration by taking its primitive part \cite[Chapter 2,
Proposition 3.10]{Huy}. All three divisors define the same
fibration $h:Z\to\PP^1$. Each connected support is a full
fiber support since no other vertical component can meet it.
Every curve of the forest is vertical. The fibration has no
multiple fibers by primitivity of the fiber class, and $\tau$
permutes the three indicated fibers.

We spell out the Euler characteristic restriction. In a singular
fiber containing $l\ge1$ of the 21 selected components, the Euler
number is at least $l+1$. For a Kodaira additive fiber its Euler
number exceeds the number of components by one. In a multiplicative
fiber the Euler number equals the number of components and a
forest of smooth rational curves with simple crossings cannot
include the full cycle. These are the usual Kodaira fiber counts
\cite{SS}. Since $e(Z)=24$, exactly three fibers contain all 21
curves, and there are no other singular fibers. Each of the
three pieces is therefore the whole seven-vertex forest. The
Kodaira types with these full tree supports are $IV^*$ and
$I_2^*$, with affine diagrams $E_6$ and $D_6$, respectively.

The action on the base has order three and permutes the singular
fibers transitively. The two fixed base points thus have smooth
fibers. An order-three automorphism of a smooth elliptic curve
with isolated fixed points has exactly three of them, and a
nontrivial translation has none. Since $\tau$ has precisely
three fixed points in total, they lie on the same smooth fiber.
Hence $B^*$ has degree at least three over the base. In each
singular fiber it meets a single component transversely once,
because the forest is connected and the original boundary is
a tree. Its degree thus equals the multiplicity of that
component. The maximum for $I_2^*$ is two, and for $IV^*$
it is three, attained only by the central component. This
forces three $IV^*$ fibers with $B^*$ meeting their centers.

Contract the nine disjoint pairs of outer components of these
fibers, producing a normal surface $\bar Z$ with nine $A_2$
points. By Barth's theorem \cite{Barth}, there is a torus $T$
with a cyclic quotient map of degree three to $\bar Z$, branched
exactly over the nine points. The torus is projective by finite
pullback. The inverse image of each central rational curve is
a single elliptic curve. Indeed on its normalization the
cover has degree three and branches over at most three points,
so its genus is at most one if connected. A disconnected
cyclic cover would have a rational component, impossible
on a torus. Genus zero is excluded for the same reason.
The image of its elliptic normalization is a translate of
an elliptic subgroup, hence is smooth.

On the other hand $B^*$ avoids the contracted pairs, and its
inverse image is three disjoint elliptic curves. If connected,
it would be an invariant elliptic translate with a free
order-three deck transformation. The latter would be a
translation on that curve, giving eigenvalue one in the
linear part on the torus. This is impossible because the
deck transformation has nonempty isolated fixed locus.

The three elliptic lifts of the central components are disjoint
and hence parallel. The three lifts of $B^*$ are likewise
parallel. Any two from opposite families meet once
transversely, by the unramified covering near the intersection
and the degree-one maps of the lifts of $B^*$. Their
subgroups therefore give product coordinates on $T$. Removing
the six curves gives a product of two thrice-punctured elliptic
curves. The triple cover of $\bar Z$ and the original triple
cover of $X$ restrict in succession to finite \et\ covers
over $S$. All modifications are over the boundary, including
the three contractions to points on $B^*$. Theorem~\ref{product}
now applies. The dual graph of $D$ is the one for $\Sx$ in
Figure~\ref{fig}, with absolute determinant $729$, so the
order of $H_1$ distinguishes $\Sx$ from $\Sy$. This finishes
Theorem~\ref{anti}.

\section{Bicanonical boundaries and K3 double covers}\label{doubleclassification}
The double cover of a rational surface branched along a smooth antibicanonical divisor occurs in the theory of Coble surfaces \cite{coble}. In the presence of the remaining rational-tree boundary, the Picard rank of the covering K3 becomes maximal. This also determines the tangent cohomology and bounds the number of isomorphism classes.

\begin{theorem}\label{thm:double}
Let \((X,D)\) be a log smooth completion of a smooth rational homology plane. Suppose \(0<L\le D\) is reduced and \(L\equiv-2K_X\). The number \(m\) of irreducible components of \(L\) satisfies \(2\le m\le6\). Blowing up the nodes of \(L\) and taking the double cover branched along its strict transform gives a smooth K3 surface of Picard rank \(20\). Furthermore
\[
\kk(K_X+D/2)=2,\qquad (h^0,h^1,h^2)(T_X(-\log D))=(0,0,1).
\]
There are finitely many isomorphism classes of triples \((X,D,L)\) with this property.
\end{theorem}

We use the rational-tree and basis properties of Section~\ref{tools}. On a smooth projective rational surface, numerical and linear equivalence of integral divisors agree.

Blow up all nodes of \(L\), using the full reduced transform of \(D\) as boundary \(\Delta\) on \(Y\). The strict transform \(M\) of \(L\) still satisfies \(M\sim-2K_Y\), because every center has multiplicity two on \(L\). Its \(m\) components are disjoint rational curves, each of square \(-4\) by adjunction. Consequently \(K_Y^2=-m\) and \(\rho(Y)=10+m\). There are exactly ten components of \(\Delta-M\). For any such component \(B\), set
\begin{equation}\label{eq:s}
s(B)=M\cdot B=2(B^2+2).
\end{equation}
It is even and nonnegative. Write \(k\) for the number with \(s=0\) and \(p=10-k\) for those meeting \(M\). Connectivity implies \(p\ge1\).

Let \(\pi:Z\to Y\) be the double cover defined by the square root \(\mathcal O_Y(-K_Y)\) of \(\mathcal O_Y(M)\). It is smooth and connected because its branch divisor is nonempty, reduced and smooth. The double cover formulas give \(K_Z\sim0\) and \(\pi_*\mathcal O_Z=\mathcal O_Y\oplus\mathcal O_Y(K_Y)\), so \(H^1(\mathcal O_Z)=0\). It is a projective K3 surface, of Picard rank at most \(h^{1,1}=20\) \cite{Huy}.

\subsection{The number of edges}
The tree \(\Delta\) has \(m+9\) edges. The \(p\) positive values of \(s\) account for at least \(2p\) distinct edges to \(M\). The \(k\) zero components form a forest. A piece with \(r\) vertices has \(r-1\) internal edges and attaches at least once to a positive component. These account for at least \(k\) further edges. Thus
\begin{equation}\label{eq:edge}
m+9\ \ge\ 2p+k=10+p,\qquad k\ge11-m.
\end{equation}

\subsection{Independent divisor classes}
Each connected piece of the zero forest is simply connected and avoids the branch locus. It lifts to two disjoint copies. For each vertex \(i\) write \(\delta_i=[B_i^+]-[B_i^-]\), labelling the two copies consistently on each piece. Its Gram matrix with the other differences is twice the Gram matrix of the zero forest. Each \(\delta_i\) is anti-invariant, hence orthogonal to the pullback of an ample class from \(Y\). Their span is negative definite by the Hodge index theorem and is orthogonal to \(\pi^*\NS(Y)\). The rank of the forest matrix is therefore at most \(20-(10+m)=10-m\).

Each connected block of that matrix is its adjacency matrix minus \(2I\), by \eqref{eq:s}. A singular block has corank one because its top adjacency eigenvalue is two and is simple by Perron--Frobenius. It has at least five vertices, since every tree on at most four vertices is a path or the three-armed star on four vertices and has spectral radius below two. As \(p\ge1\), there are at most nine zero vertices, allowing at most one singular block. Hence
\[
k-1\ \le\ \operatorname{rank}(\delta_i\cdot\delta_j)\ \le\ 10-m .
\]
Both inequalities and \eqref{eq:edge} are equalities. Exactly one singular block occurs, \(k=11-m\), \(p=m-1\), and \(2\le m\le6\). Equality in the edge count gives \(s=2\) on each positive component, with each zero piece attached exactly once. Together the pullback classes and the differences span rank twenty. In particular \(\rho(Z)=20\).

\subsection{Infinitesimal rigidity}\label{logrig}
Put \(\Gamma=(\pi^{-1}\Delta)_{\rm red}\). Its components are smooth rational \((-2)\)-curves. Indeed each branch component lifts to a single ramification curve. A positive component is a \((-1)\)-curve by \eqref{eq:s} and lifts to a double cover branched at two distinct points. Each zero component splits into two \((-2)\)-curves. The crossings are simple also upstairs. There are \(m+p+2k=21\) curves. Their classes contain the pullbacks and differences just exhibited in their rational span. Consequently they span \(H^1(Z,\Omega_Z^1)\) over \(\CC\).

Use the residue sequence
\[
0\to\Omega_Z^1\to\Omega_Z^1(\log\Gamma)\to\bigoplus_{C\subset\Gamma}\mathcal O_C\to0 .
\]
The connecting map on global sections sends \(1_C\) to \(c_1(\mathcal O_Z(C))\), as seen from the logarithmic derivatives of local defining equations. It is onto \(H^1(\Omega_Z^1)\). Since \(H^1(\mathcal O_C)=0\) for each \(C\), this gives \(H^1(\Omega_Z^1(\log\Gamma))=0\). Serre duality and \(K_Z\sim0\) give \(H^1(T_Z(-\log\Gamma))=0\). Also \(H^0(T_Z)=0\).

In local coordinates \(x=z^2,y=w\) at a branch component, \(z\partial_z\) maps to \(2x\partial_x\), and the second coordinate is unchanged, with its logarithmic vector field if another boundary component is present. Thus \(T_Y(-\log\Delta)=(\pi_*T_Z(-\log\Gamma))^{\iota}\) for the deck involution. Finite pushforward and the invariant direct summand give \(h^0=h^1=0\) downstairs. Blowing up a boundary node with full reduced boundary pulls back the logarithmic tangent bundle, as follows in the two blowup charts. Since a point blowup has no higher direct images of its structure sheaf, all logarithmic tangent cohomology groups are unchanged on passing between \(X\) and \(Y\).

By \eqref{numerics}, or directly by the normal sequence and Riemann--Roch, \(\chi(T_Y(-\log\Delta))=K_Y\cdot(K_Y+\Delta)\), also \cite[Lemma~10.1(c)]{Pelka}. Here \(K_Y\cdot\Delta=2m-p=m+1\) and \(K_Y^2=-m\). Hence \(h^2=1\). To see bigness, choose a positive integral kernel vector on the unique singular zero piece, giving an effective divisor \(Z_0\) of square zero. It meets its attaching \((-1)\)-curve \(B\) positively. For small positive rational \(\epsilon\), \(Z_0+\epsilon B\) is effective with positive square, and therefore big by Riemann--Roch. A sufficiently small positive multiple is dominated by \(\Delta-M\sim2K_Y+\Delta\). Pushing down through the node blowups preserves this bigness on \(X\).

\subsection{Finiteness of the marked triples}
The weighted graph on \(Y\) has \(10+m\le16\) vertices and weights in \(\{-4,-2,-1\}\), so only finitely many such labelled graphs arise. Fix one which occurs and let \(G_\Delta\) be its Gram matrix. It has one positive eigenvalue by the boundary basis property and Hodge index. Its off-diagonal entries are nonnegative and its graph is connected. By applying Perron--Frobenius after a scalar diagonal shift, there is a positive vector with \(G_\Delta v>0\) entrywise. Approximation and scaling yield positive integer coefficients for a divisor \(H=\sum v_i\Delta_i\) with \(H\cdot\Delta_i>0\) for all \(i\). Any other curve has nonnegative intersection with every boundary component and positive intersection with at least one, since the boundary spans the numerical classes. Thus \(H\) is ample by the surface Nakai criterion, and \(H^2,K_Y\cdot H,H\cdot\Delta_i\) depend only on the graph and the chosen coefficients.

The polarized surfaces have a fixed Hilbert polynomial. Matsusaka's boundedness theorem \cite{matsusaka} gives a common very ample multiple and a finite-type family of complete projective embeddings. Marking the finitely many boundary curves of fixed degree and genus uses Hilbert schemes of fixed polynomials in the same projective space. Smoothness and the relative SNC condition give the corresponding locally closed incidence strata. At a point under consideration the tangent space to abstract locally trivial deformations of the marked pair is \(H^1(T_Y(-\log\Delta))=0\) \cite{FZ}. Smooth boundary components with transverse intersections form a locally trivial pair to first order in these strata (local crossing coordinates lift). Since \(H^1(\mathcal O_Y)=0\), a trivial first-order deformation of the pair has no choice of infinitesimal polarization. Varying its complete embedding amounts to a projective change of basis. The smooth projective-linear orbit has the entire Zariski tangent space of the stratum there. The dimension of this orbit bounds the local dimension below, and the tangent dimension bounds it above. Equality makes the local ring regular and the orbit open in a neighbourhood of the point. There are only finitely many disjoint open orbits in a finite-type stratum. This proves finiteness on \(Y\). Recovering \(X\) amounts to contracting a subset of boundary components introduced at nodes. There are finitely many choices. This completes Theorem~\ref{thm:double}.

\section{Two nodal cubics and an infinite family}\label{cubics}

\begin{theorem}\label{thm:cubic}
For every \(a,b\ge2\) there is a smooth rational homology plane \(U_{a,b}\) with minimal log smooth completion \((X,D)\). It satisfies
\[
H_1(U_{a,b},\ZZ)\simeq\ZZ/a\oplus\ZZ/b,\qquad H_i(U_{a,b},\ZZ)=0\quad (i\ge2).
\]
Two specified boundary curves have plane images of total degree at least six under every birational map \(X\dashrightarrow\PP^2\), with a point counted as degree zero. One birational morphism has boundary images consisting of a line and two cubics. Every rational ruling has at least five punctures on its general fiber, and one has exactly five. Moreover
\[
\kk(K_X+D/2)=2,\qquad (h^0,h^1,h^2)(T_X(-\log D))=(0,0,1).
\]
The unweighted core graph is independent of \(a,b\).
\end{theorem}

Fixing $a=2$ and letting $b$ vary gives infinitely many pairwise nonisomorphic surfaces. Towers obtained by changes along a boundary already appear in \cite{TD92,Pelka}. Here the same two curves continue to obstruct a lines-and-conics model at every stage.

\subsection{The two cubics and the boundary at infinity}
In coordinates \([x:y:z]\), put
\[
G=y^2z-x^3+3xz^2,\qquad C_t=\{G=t z^3\},\qquad \ell=\{z=0\}.
\]
The fibers \(C_+=C_2\), \(C_-=C_{-2}\) have affine equations \(y^2=(x-1)^2(x+2)\) and \(y^2=(x+1)^2(x-2)\). Each is an irreducible rational cubic with a single ordinary node at \((1,0)\), respectively \((-1,0)\). Their only intersection is \(P=[0:1:0]\). In the chart \(y=1\), with coordinates \(u=x,v=z\), their branches are smooth, transverse to the \(v\)-axis, and satisfy
\[
v-u^3+3uv^2-tv^3=0,\qquad v=u^3-3u^7+tu^9+O(u^{10}).
\]
In particular they have contact three with \(\ell\) and mutual contact nine. Equivalently the local intersection ideal for the pencil is \((G,z^3)\) of colength nine.

\begin{lemma}\label{lem:uniqueness}
Up to an affine change of coordinates, \(C_+,C_-\) are the only unordered pair of irreducible nodal plane cubics that are disjoint on the affine plane, each with its node in the affine plane and only one point on the line at infinity.
\end{lemma}
\begin{proof}
Bézout forces the two points at infinity to coincide, say at \(P\). It is smooth on both cubics. The second cubic and the cube of the line at infinity cut out the same Cartier divisor \(9P\) on the first cubic. Their sections are proportional there since their ratio is a global unit on an integral projective curve. Their cubic equations therefore span a pencil containing \(z^3\). Put \(P=[0:1:0]\). The equation at \(z=0\) is a nonzero multiple of \(x^3\), and smoothness at \(P\) forces a nonzero \(y^2z\) term. Completing the square in \(y\), translating \(x\) and rescaling put the entire pencil in the form \(y^2=x^3+A x+t\). Having two nodal fibers forces \(A\ne0\), and a further scaling sets \(A=-3\). The two critical values are then exactly \(t=\pm2\).
\end{proof}

Blow up their successive common points nine times to obtain \(R\to\PP^2\). Both cubics have multiplicity one at each center. The fiber class is \(F=3h-e_1-\cdots-e_9=-K_R\), where \(h\) and the \(e_i\) denote total pullback classes. The reduced inverse image \(I\) of \(\ell\) has components \(\ell',E_1,\ldots,E_9\). The first three centers lie on the strict transforms of \(\ell\). After the third blowup the branch meets \(E_3\) away from its two intersections with older components. Each subsequent center is a smooth point of the most recent exceptional curve. Hence \((\ell')^2=E_1^2=\cdots=E_8^2=-2\) and \(E_9^2=-1\). The two cubics now meet \(E_9\) transversely in distinct smooth points of \(I\), and miss its other components.

Next blow up each affine node once, obtaining \(X_0\), and leave the two new exceptional curves outside the boundary. Denote the strict cubics by \(L_+,L_-\), the resulting boundary by \(D_0=I+L_++L_-\), and \(L=L_++L_-\). The two curves are disjoint \((-4)\)-curves. Multiplicity two at each node gives the key identity
\begin{equation}\label{eq:seed}
L\sim-2K_{X_0}.
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.67cm,every node/.style={font=\small},dot/.style={circle,fill=ink,inner sep=1.9pt},special/.style={circle,fill=accent,inner sep=2.3pt}]
\draw[ink,semithick] (0,0)--(8,0) (2,0)--(2,1.25) (8,0)--(9,0.95) (8,0)--(9,-0.95);
\foreach \i in {0,1,2,3,4,5,6,7}{\node[dot] at (\i,0){};}
\node[special] at (8,0){};\node[dot] at (2,1.25){};\node[special] at (9,0.95){};\node[special] at (9,-0.95){};
\foreach \i/\s in {0/1,1/2,2/3,3/4,4/5,5/6,6/7,7/8,8/9}{\node[below] at (\i,-0.07){$E_{\s}$};}
\node[above] at (2,1.25){$\ell'$};\node[right] at (9.05,0.95){$L_+$};\node[right] at (9.05,-0.95){$L_-$};
\end{tikzpicture}
\caption{\label{fig:cubics}The boundary of \(U_{2,2}\). The only boundary \((-1)\)-curve is \(E_9\), which has three neighbours. Each \(L_\pm\) has square \(-4\). Every other component has square \(-2\).}
\end{figure}

\subsubsection*{The two parameters}
At the positive node make \(a-2\) further blowups. Choose one of the two points where the strict cubic meets the first exceptional curve. Blow up there, and each time thereafter blow up the intersection of the cubic with the newest exceptional curve. Include every exceptional curve over this node except the last in the boundary. If \(a=2\) only the initial node blowup is made and its exceptional curve is omitted. Make the same construction at the negative node with \(b-2\) further blowups. Either branch choice works in the assertions. Call the result \((X,D)\), and set \(U_{a,b}=X\setminus D\).

On the positive side a chain of \(a-2\) curves of square \(-2\) attaches to \(L_+\), whose square is now \(-(a+2)\). The first retained curve meets the cubic at the unchosen branch. Later blowups occur away from earlier exceptional curves. The negative side has the analogous chain. Thus \(D\) is a connected rational SNC tree. Its only \((-1)\)-curve, \(E_9\), has valence three, proving minimality. On either side the entire twig ending beyond the cubic becomes one vertex in the core graph. All other vertices and edges are unchanged. This uses the core graph of \cite[\S2A]{Pelka}, which retains the internal chain between branching vertices.

\subsection{Homology, plane models and rational rulings}
To apply the integral criterion of Section~\ref{tools}, compute the boundary lattice in a blowup basis. The ten components of \(I\) give an integral basis of the pullback of \(\Pic(R)\), with classes \(h-e_1-e_2-e_3,\ e_i-e_{i+1}\ (1\le i\le8),\ e_9\). Write \(s_0,\ldots,s_{a-2}\) for the total exceptional classes over the positive node. The retained exceptionals have classes \(s_j-s_{j+1}\). The cubic has class \(F-2s_0-\sum_{j=1}^{a-2}s_j\). Thus the only surviving generator from that node has relation \(a s_0=0\). The negative node contributes an independent generator of order \(b\). These are all generators and relations. There are as many boundary components as the Picard rank, so the kernel vanishes. This proves the integral and rational homology claims.

\subsubsection*{The plane degree bound}
Let \(W\to X_0\) be any sequence of point blowups and \(L_W\) the strict transform of \(L\). Equation~\eqref{eq:seed} implies
\begin{equation}\label{eq:effective}
L_W+2K_W\sim A,\qquad A\ge0\ \text{exceptional over }X_0 .
\end{equation}
Indeed a blowup of a point of multiplicity \(d\) on the current strict transform changes the left hand side into its pullback plus \((2-d)E\). Here even \(d\le1\), since the two components are smooth and disjoint on \(X_0\). Resolving a birational map \(X\dashrightarrow\PP^2\) gives such a \(W\) with a morphism \(v:W\to\PP^2\). For the nef pullback \(M=v^*[\mathrm{line}]\), the canonical intersection is \(K_W\cdot M=-3\). Hence
\[
\deg v_*L_W=L_W\cdot M=6+A\cdot M\ \ge6 .
\]
Noncontracted prime curves have degree one over their images under a birational morphism. The original blowdown to \(\PP^2\) maps the two distinguished components to the original cubics, and the only other image curve is \(\ell\). The minimum possible maximal degree is therefore three, including if arbitrary birational maps are allowed.

The multiplicity criterion of Section~\ref{crem} gives a second proof. The union of the two cubics has degree six and strict-transform multiplicities at most two, including at all infinitely near base points.

On \(X_0\), the complete system \(|-2K_{X_0}|\) consists only of \(L\), since negative intersection forces each of its two disjoint \((-4)\)-components to be fixed. At the first further blowup the center has multiplicity one on this unique divisor, whereas a section of \(-2K\) on the blowup would require multiplicity at least two. Later blowups cannot restore such a section, by pushforward. Thus \(|-2K_X|=\varnothing\) throughout the family except at \(a=b=2\).

\subsubsection*{Bigness and the fiber bound}
On \(X\), \(2K_X+D\) is equivalent to an effective divisor containing \(I\), by \eqref{eq:effective}. Some positive integral multiple of \(I\) dominates the total pullback of \(\ell\), a big divisor. This proves that \(K_X+D/2\), and consequently \(K_X+D\), are big.

For a rational ruling of \(U_{a,b}\), complete the base and resolve its map by blowups over \(D\). A general complete fiber \(B\) is nef, smooth rational and has \(B^2=0\). Adjunction gives \(K_W\cdot B=-2\), so \eqref{eq:effective} gives \(L_W\cdot B\ge4\). The full inverse image of \(\ell\) is boundary and meets \(B\), since the moving curve \(B\) has a positive-degree image in the original plane. Its support shares no component with \(L_W\). A general fiber avoids boundary nodes and meets horizontal components transversely in characteristic zero. These give at least five distinct punctures. Conversely the affine coordinate \(x\) on \(U_{a,b}\) gives a ruling. A general affine vertical line meets each cubic at two distinct points, misses both nodes and has one point at infinity. Its fiber is exactly five-punctured.

\subsection{Cohomology along the cubic family}
On \(X_0\), \eqref{eq:seed} gives \((0,0,1)\) by Theorem~\ref{thm:double}. At a further blowup center let \(A\) be the newest exceptional curve outside the boundary. It is a \((-1)\)-curve and \(D+A\) is SNC, also when \(A\) meets a single component twice. The quotient of \(T_X(-\log D)\) by \(T_X(-\log(D+A))\) is \(N_{A/X}=\mathcal O_{\PP^1}(-1)\), which has no cohomology. Now blow up the chosen node of \(D+A\) with full boundary and then remove the newest \((-1)\)-curve from that boundary. The two operations preserve logarithmic tangent cohomology by the logarithmic pullback and normal sequence proved in Section~\ref{logrig}. Induction proves the last cohomology assertion in Theorem~\ref{thm:cubic}.

\section{Infinitesimal rigidity for plane line arrangements}\label{sec:incidence}
We now address the $H^1$ assertion by a different method. Throughout this section $S$ is a smooth rational homology plane of log general type, $(X,D)$ its minimal log smooth completion, and $\pi:X\to\PP^2$ a birational morphism. The hypotheses on this morphism are essential. Write $B=(\pi_*D)_{\rm red}$. A point of multiplicity $r$ in an ordinary arrangement has $r$ smooth branches with distinct tangents.

\begin{theorem}\label{th:lines}
Suppose $B$ is a union of $n$ distinct lines. Then $H^1(X,T_X(-\log D))=0$ if any one of the following conditions holds.
\begin{enumerate}
\item No point is on four of the lines.
\item There are at most four lines outside a pencil of concurrent lines.
\item $n\le 9$.
\end{enumerate}
\end{theorem}

The theorem applies without a hypothesis on the sign of $K_X+D/2$. The nine-line dual Hesse example has $h^1=0$ and $h^2=2$. It illustrates why a proof for the first group need not give vanishing for the second. For the moduli spaces of the underlying nine-line arrangements, see Ye \cite{Ye}. The incidence count below imposes the additional topology of the open surface. The cohomology comparison also applies to smooth conics when all intersections are ordinary.

\subsection{From the boundary to first-order incidences}
\begin{proposition}\label{prop:line-transfer}
Suppose the $n$ components of $B$ are smooth rational plane curves and all their intersections are ordinary. Let $W\to\PP^2$ blow up every point where at least three components meet, and let $\Delta$ be the full reduced inverse image of $B$. Then
\[
 H^i(X,T_X(-\log D))\simeq H^i(W,T_W(-\log\Delta))\quad (i=0,1,2).
\]
For every intersection point $p$ of $B$, let $r_p$ be its multiplicity. Let $O$ consist of the points with $r_p\ge3$ whose first exceptional curve is absent from $D$. Then
\begin{equation}\label{eq:rig-count}
 \sum_p(r_p-1)=2(n-1)+\sum_{p\in O}(r_p-2).
\end{equation}
The first cohomology group is the space of simultaneous first-order motions of the curves and their multiple points preserving those incidences, modulo infinitesimal projectivities.
\end{proposition}
\begin{proof}
Every proper multiple point with $r_p\ge3$ must be blown up to get an SNC boundary. These first blowups can be ordered first because they are over distinct points. The morphism therefore factors through $W$. There is no blowup over $\PP^2\setminus B$. Any boundary there would be disconnected from the rest of $D$, and otherwise a complete exceptional curve would be contained in the affine surface $S$.

On $W$ the full transform is SNC. A later blowup at a smooth point of the full transform would start a tree of exceptional curves meeting the rest of the full graph along just one edge. Subsequent subdivisions or blowups at smooth points preserve this property over that center. Connectedness of $D$ implies that any omitted vertex in this tree meets $D$ in at most one point. Its part in $S$ would be a complete rational curve or a closed affine line. Affineness excludes the former, and the theorem of Miyanishi and Tsunoda excludes the latter \cite{MT}. If every vertex over the center is retained, the last blowup over it gives a boundary $(-1)$-curve of valence at most two, contradicting minimality. Its two neighbours, when present, are distinct branches arising in an SNC blowup. It follows that every blowup after $W$ subdivides an edge of the full graph.

Over each edge of $\Delta$ the new vertices form a chain. An omitted interior vertex must have both neighbours in $D$, by the same affine-line argument. If two vertices of the chain were omitted, the retained segment between successive omissions would be disconnected from the rest of $D$. This argument includes an omitted original endpoint adjacent to a chain with an interior omission. Where blowups do occur the last exceptional is a $(-1)$-curve of valence two in the full graph, so minimality forces it to be omitted. Hence exactly one interior vertex is omitted on each subdivided edge, and both original endpoints are retained. An omitted exceptional over an original multiple point consequently remains a $(-1)$-curve. All omitted exceptionals are disjoint.

Let $\Delta_X$ be the full reduced transform on $X$. Restoring an omitted curve $E$ to the boundary gives a logarithmic normal sequence with quotient $N_{E/X}=\mathcal O_{\PP^1}(-1)$, by normal projection. This sheaf has no cohomology. Blowing up a boundary node with the full reduced transform pulls back the logarithmic tangent bundle. The two local charts verify this directly, and $R\pi_*\mathcal O=\mathcal O$ for a point blowup. These operations give the asserted isomorphisms.

The full graph on $W$ has first Betti number $\sum_p(r_p-1)-n+1$, unchanged by subdivision. There are exactly $n-1$ omitted exceptionals because $D$ has $\rho(X)$ components. Removing the disjoint omitted vertices leaves a connected tree, decreasing the first Betti number by the sum of their valences minus one per vertex. Those valences are two or, for $p\in O$, precisely $r_p$. This proves \eqref{eq:rig-count}.

For the tangent-space interpretation, write $N_i=N_{B_i/\PP^2}$ and let $Z_i$ be the reduced divisor of the blown-up points on $B_i$. The normal bundle of its strict transform is $N_i(-Z_i)$, and the marked exceptional normal bundles are $\mathcal O(-1)$. The blowup tangent sequence identifies motions of the centers with their tangent vectors modulo projective vector fields, since $H^1(T_{\PP^2})=0$. The logarithmic normal sequence, together with $0\to N_i(-Z_i)\to N_i\to N_i|_{Z_i}\to0$, identifies the motions of the pair with vectors $v_p\in T_p\PP^2$ and curve velocities $u_i\in H^0(N_i)$ satisfying $u_i(p)=v_p\bmod T_p B_i$ for all incidences, modulo the diagonal action of projective vector fields. The local normal comparison is the multiplication by a local point parameter in the blowup chart, as in Section~\ref{hesse}. This description includes lines with nonnegative self-intersection after blowing up.
\end{proof}

We use a second test. If $H^0(X,k(2K_X+D))\ne0$ for some $k>0$, its pushforward divisor on the plane has degree $k(n-6)$ for a line arrangement. At each point with $r_p\ge3$ its multiplicity is at least
\begin{equation}\label{eq:rig-adjoint}
 k(r_p-3+\mathbf{1}_{p\in O}).
\end{equation}
Indeed on the first blowup the class of $2K+D$ is $(n-6)H-\sum_p(r_p-3+\mathbf{1}_{p\in O})E_p$ after pushing down from $X$. An effective exceptional component in the pushforward to this blowup can only raise the required plane multiplicity. In degree zero the effective plane divisor is zero and cannot meet a positive demand in \eqref{eq:rig-adjoint}. If the test excludes all positive $k$, then $\kappa(K_X+D/2)=-\infty$. Pe{\l}ka's Theorem~1.3 \cite{Pelka} then gives $H^1(X,T_X(-\log D))=0$.

\subsection{Only double and triple points}
Write $t_j$ for the number of $j$-fold points. In the absence of quadruple and higher points,
\begin{equation}\label{eq:rig-triples}
 t_2+3t_3=\binom n2,\qquad |O|=\frac{(n-1)(n-4)}2-t_3,\qquad
 0\le |O|\le\min(t_3,n-1).
\end{equation}
Also $n(n-1)=\sum_p r_p(r_p-1)\le3\sum_p(r_p-1)\le9(n-1)$. Thus $n\le9$ if $n>1$. Equality forces every intersection to be triple. Theorem~\ref{thm:unique} identifies the surface in that case, and Section~\ref{hesse} gives $h^1=0$.

For $n<6$ the adjoint test has negative degree. For $n=6$ a section would have degree zero and force $O$ to be empty. Formula~\eqref{eq:rig-triples} then requires five triples, but each of six lines can contain at most two, allowing at most four. Thus the negativity theorem applies.

For $n=7$ there are five, six or seven triples. In the five-triple case four must be omitted. The four points cannot all be collinear. An arrangement line through four triples would need at least eight other lines. A line outside the arrangement through four triples would require twelve distinct arrangement lines. By \eqref{eq:rig-adjoint}, a degree $k$ divisor would have multiplicity $k$ at four points including three noncollinear ones. This is impossible, since a degree $k$ curve of multiplicity $k$ at two distinct points is their joining line with multiplicity $k$. With seven triples there are no double points, excluded for $n=7$ by the counting proof of Theorem~\ref{thm:unique}.

With six triples the three double points represent a triangle in the graph on the seven line labels. Indeed the double degrees are even, and a simple graph with three edges and even degrees is a triangle. Its three line labels are distinguished. Each belongs to two triples and no triple can contain two distinguished labels. The remaining four lines are therefore in general position, and each distinguished line joins two opposite intersections of those four. An ordered quadruple in general position is a projective frame in the dual plane. The frame and the three joins are rigid to first order by Proposition~\ref{prop:line-transfer}.

For $n=8$, \eqref{eq:rig-triples} and the bound of three triples per line give $t_3=7$ or $8$. With seven triples all seven omitted exceptionals are the first ones over the triples. The tree on the eight line vertices consists of the seven ordinary double intersections. Every vertex has odd degree $7-2s$, where $s$ is its number of triples. Since the sum of the tree degrees is $14$, at least five vertices are leaves. Each corresponding line passes through three omitted triples. Suppose that a plane divisor of degree $2k$ satisfied \eqref{eq:rig-adjoint}. If the coefficient of such a leaf line is $x<k$, intersecting the remaining divisor with the line gives $2k-x\ge3(k-x)$, so $x\ge k/2$. The same lower bound holds for $x\ge k$. Five distinct lines would already use degree at least $5k/2>2k$. This proves negativity in this case.

With eight triples the four doubles form a perfect matching. Every line is in three triples. Adjoin a ninth formal label and complete each matched pair to a triple using that label. This gives a Steiner triple system on nine labels. To see its form, fix a triple. The two triples disjoint from it partition the six remaining labels, since each outside label belongs to exactly three triples meeting the given triple. Disjointness thus partitions the triples into parallel classes of three. Choosing two classes as rows and columns identifies the labels with a $3\times3$ grid, and the six remaining triples are precisely the six permutation transversals. This is the affine plane on $\mathbb F_3^2$.

Label the eight dual points row by row with $0,\ldots,7$, omitting $(2,2)$. The triples are $012$, $036$, $057$, $147$, $156$, $237$, $246$, and $345$. Put the four frame points $P_0,P_1,P_3,P_4$ at $(1,0,0)$, $(0,1,0)$, $(0,0,1)$, and $(1,1,1)$. Put $P_2=(1,t,0)$. The two prescribed joins for each successive point give
\[
 P_6=(1-t,0,-t),\quad P_5=(1-t,1-t,-t),\quad P_7=(1,t,1).
\]
The remaining incidence $057$ gives $t^2-t+1=0$. Both roots are simple over $\CC$. The same equations hold over $\CC[\varepsilon]/(\varepsilon^2)$ in the indicated frame, forcing the velocity of $t$ to vanish. Proposition~\ref{prop:line-transfer} proves the assertion for all line arrangements with at most triple points.

\subsection{At most four lines outside a pencil}
Choose a point $P$ of maximum multiplicity $m$, with $k=n-m$ exterior lines. We may assume $m\ge4$. In this subsection $N>0$ denotes the multiple of $2K_X+D$ used in the adjoint test, reserving $k$ for the number of lines. A putative effective plane divisor has degree $N(m+k-6)$ and multiplicity at least $N(m-3+\mathbf{1}_{P\in O})$ at $P$. This proves negativity for $k\le2$. For $k=3$ the point $P$ must be retained and every component of the adjoint divisor must be a line through $P$. For $k=4$ the same conclusion about the components holds if $P$ is omitted. Here we use that a plane curve of degree equal to its multiplicity at one point is a union of lines through that point.

For clarity, the incidence count in these small pencils can be recovered as follows. Let $Q$ run over the intersection points of just the exterior lines, let $j_Q$ be their exterior multiplicity, and call $Q$ hit if it lies on a pencil line. Formula~\eqref{eq:rig-count} requires total contribution
\begin{equation}\label{eq:rig-pencil}
 R=(m-1)+mk+\sum_Q(j_Q-1)-\sum_{Q\ {\rm hit}}(j_Q-1)-2(n-1)
   =\sum_{p\in O}(r_p-2).
\end{equation}
A hit merges $j_Q$ intersections with one pencil line at $Q$, explaining the subtraction.

For $k=3$, suppose first that the exterior lines form a triangle with $s$ hit vertices. Then $R=2m-2-s$. Only the $s$ triples can contribute because $P$ is retained. Thus $m=4$, $s=3$, and all three are omitted. The adjoint has degree $N$ and needs multiplicity $N$ at the three noncollinear vertices, which is impossible. If the exterior lines are concurrent at $Q$, put $u=1$ when $Q$ is hit and $0$ otherwise. Then $R=2m-3-2u>1+u$, the maximum contribution at $Q$. This exhausts the three-line case.

Suppose $k=4$ and the exterior lines are in general position, with $s$ of their six vertices hit. Then $R=3m-1-s$. If $P$ is retained the available contribution is at most $s$, so $m=4$, $s=6$. To cover six vertices with four pencil lines, $P$ must lie on at least two of the three lines joining opposite vertices. No three of these joining lines are concurrent over $\CC$. For instance, fix the four exterior lines at $x=0,y=0,z=0,x+y+z=0$. The three joining lines have coefficient rows $(-1,-1,0),(1,0,1),(0,1,1)$ of determinant $2$. Thus $P$ is fixed by two joins, two pairs of vertices are covered, and the two remaining pencil lines are fixed by the remaining singleton vertices. This construction from the four-line frame works over the dual numbers and gives $H^1=0$.

If $P$ is omitted, $a=2m+1-s$ hit triples must also be omitted. Two of these cannot lie on a single pencil line. They would use all four exterior lines on that pencil line, and its only other intersection point would be $P$. All its neighbours in the fully resolved graph would be omitted original exceptionals. The chain description in Proposition~\ref{prop:line-transfer} then disconnects the strict line from $D$. Hence the $a$ required points lie in distinct directions through $P$. Since $a\ge2m-5>m-2$, the adjoint divisor, a union of lines through $P$ of degree $N(m-2)$, cannot supply multiplicity $N$ in each direction.

Next suppose three exterior lines meet at $Q$ and the fourth meets them at three distinct points $T_1,T_2,T_3$. Let $s$ count hit points among the $T_i$ and let $u$ indicate whether $Q$ is hit. Now $R=3m-2-2u-s$. If $u=0$, the available contribution is at most $(m-2)+1+s$, which is insufficient for $m\ge4$ and $s\le3$. For $u=1$ and $P$ retained, the bound $R\le2+s$ forces $m=4$, $s=3$, with $Q$ and all three $T_i$ omitted. The putative degree $2N$ divisor has multiplicity $2N$ at $Q$ and must supply multiplicity $N$ in each of three distinct directions from $Q$, again impossible.

If $u=1$ and $P$ is omitted, the adjoint is a union of lines through $P$. When $Q$ is retained, the number of omitted $T_i$ is $2m-2-s\le s$, forcing $m=4$, $s=3$. These three points are in distinct directions from $P$, exceeding the available degree $2N$. When $Q$ is omitted, its quadruple point consumes at least $2N$ on $PQ$ and $2m-4-s$ omitted $T_i$ each consume $N$ in distinct other directions. The required degree is at least $N(2m-2-s)>N(m-2)$. Here no line $QT_i$ contains $P$, and the $T_i$ are collinear on a line avoiding $P$.

Finally, if all four exterior lines are concurrent at $Q$, then $R=3m-4-3u$, while the contributions at $P,Q$ total at most $m+u$. For $u=0$ this is impossible. For $u=1$ the inequality requires $m\le4$ while $Q$ is five-fold, contradicting the maximality of $m$. This finishes the pencil assertion. If $n\le8$, either all points have multiplicity at most three or a maximum pencil leaves at most four exterior lines. For the third assertion it remains to consider $n=9$ and maximum multiplicity four.

\subsection{A nine-line test beyond the preceding bounds}
Assume now that four lines pass through $P$ and the other five lines are in general position. Let $s$ of the ten exterior vertices be hit. Each pencil line covers at most two such vertices, and any two on the same pencil line use disjoint exterior pairs, so $s\le8$. In \eqref{eq:rig-pencil} we have $R=17-s$. The maximum available contribution is $2+s$, or only $s$ if $P$ is retained. It follows that $P$ is omitted and $s=8$. The four pencil lines are therefore four distinct joins of pairs of disjoint exterior intersections, using eight different vertices in total.

Label the exterior lines from zero to four and normalize their coefficient rows to $(1,0,0)$, $(0,1,0)$, $(0,0,1)$, $(1,1,1)$, and $(a,b,1)$. Let $ij|kl$ denote the line joining the intersections $ij$ and $kl$. There are fifteen choices. Up to relabelling, the possible four joins and necessary concurrence equations are
\[
\begin{array}{ll}
 01|23,\ 02|13,\ 03|14,\ 04|12 & a=2,\quad b=-1,\\
 01|23,\ 02|14,\ 03|24,\ 04|13 & a+b=1,\quad b^2-3b+1=0 .
\end{array}
\]
Here is a reproducible enumeration. Form all four-element subsets of the fifteen joins, retaining those using eight distinct exterior pairs. There are $90$. For each subset apply the $120$ permutations of the five labels and take the lexicographically least sorted representation. The two rows above have $60$ and $30$ labelled members. For each row take the $3\times3$ minors of the four join coordinates obtained by cross products. Two of the first-row minors are $2-a$ and $b+1$. In the second row they include $a+b-1$ and $-a-b^2+2b$, giving the displayed quadratic. All roots are simple. Thus the exterior configuration has no tangent velocity once the frame is fixed, and intersecting two joins fixes $P$. Proposition~\ref{prop:line-transfer} gives infinitesimal rigidity in this case.

\subsection{Completion of the nine-line argument}
Only maximum multiplicity four remains for $n=9$, by the preceding subsections. Write $h=t_4\ge1$ and let $a_j$ count omitted original $j$-fold points. The pair count and \eqref{eq:rig-count} give
\begin{equation}\label{eq:nine-budget}
 a_3+2a_4=20-t_3-3h,\qquad 2t_3+5h\ge20.
\end{equation}

If $h=1$, the five exterior lines have only double points and possibly $e$ ordinary triples. No exterior triple is hit by a pencil line, as it would become a second quadruple point. Thus $8\le t_3\le e+(10-3e)$, which forces $e\le1$. The case $e=0$ was treated just above. With $e=1$, label the concurrent exterior lines $0,1,2$. All seven exterior double points must be hit. The point $34$ cannot share a pencil line with another exterior double point, because each other one lies on $3$ or $4$. The other six must be covered in three pairs, matching $i3$ to $j4$ with $i\ne j$. There are just the two derangements of three indices. Fix coefficient rows of the exterior lines in order at
\[
 (1,0,0),\ (0,1,0),\ (1,t,0),\ (0,0,1),\ (1,1,1).
\]
The determinants of the three required join rows are respectively $-(t^2-t+1)$ and $t^2-t+1$, using the orderings in the source check. Both have simple roots. Two of the joins fix $P$ and the singleton $34$ determines the last pencil line. The tangent space modulo projectivities vanishes.

Consider two quadruple points $P,Q$. Their joining line must belong to the arrangement. Otherwise their two sets of four lines are disjoint, leaving one line. In affine coordinates with $PQ$ at infinity the eight lines form a $4\times4$ grid. A further triple occurs only if the ninth line crosses a grid vertex, at most four times. There is no third quadruple point. This contradicts \eqref{eq:nine-budget} for $h=2$.

First take $h=2$. Put the arrangement line $PQ$ at infinity. In the affine plane there are three vertical lines, three horizontal lines and two additional nonvertical, nonhorizontal lines $B,C$. Their sets of grid vertices are disjoint, since a common grid vertex would be a third quadruple point. Every triple occurs on $B$ or $C$, including their intersection if it lies on another arrangement line. Equation~\eqref{eq:nine-budget} gives $t_3\ge5$.

If $t_3=5$, both quadruples and all five triples are omitted. All five triples are finite. Indeed, if $B$ and $C$ were parallel, the line $PQ$ would meet the rest only at $P,Q$ and the omitted point $B\cap C$ on $PQ$. Its strict transform would be disconnected by Proposition~\ref{prop:line-transfer}. An adjoint divisor of degree $3N$ would have multiplicity $2N$ at both $P$ and $Q$, forcing $PQ$ with coefficient at least $N$ by B\'ezout. After subtracting $N\cdot PQ$ and passing through the two pencils to $\PP^1\times\PP^1$, one obtains an effective divisor of bidegree $(N,N)$ with multiplicity at least $N$ at the five finite triples. More explicitly, on the blowup of $P,Q$ the effective residual class is $2NH-NE_P-NE_Q$, with any excess exceptional multiplicities included. This is the pullback of $(N,N)$, and the contraction affects none of those five points. The images of $B,C$ have bidegree $(1,1)$. At least three of the five points belong to one of them, say $B$. If the residual divisor contained $B$ with coefficient $x<N$, its remainder would meet $B$ in degree $2(N-x)$ while requiring multiplicity at least $N-x$ at three points there. Thus it consists entirely of $NB$. But an arrangement line cannot contain five triple points among nine lines, since that would require ten other lines. This excludes the adjoint, and Pe{\l}ka's result applies.

If $t_3\ge6$, at least five distinct grid vertices lie on $B\cup C$, since only $B\cap C$ can supply a triple off the grid. One of the two lines, say $B$, contains a complete matching of three vertices. Choose separate affine coordinates in the two directions so that $B$ is $y=x$ and the two sets of grid coordinates both equal $A=\{0,1,t\}$. The other line is the graph $y=f(x)$ of an invertible affine map. If it contains three grid vertices, it permutes $A$ without a fixed element and hence acts as a three-cycle. Relabel so $0\mapsto1\mapsto t\mapsto0$. Then $f(x)=(t-1)x+1$ and $t^2-t+1=0$. If it contains exactly two grid vertices, at least one more triple is required from $B\cap C$. A finite point of $y=x$ on a grid line is a grid vertex, which would give a quadruple point. So $B,C$ are parallel and $f$ is a nonzero translation. Two arrows $x\mapsto x+d$ inside a three-element set in characteristic zero form a path of two edges. The set is an arithmetic progression, with normalized third coordinate in $\{-1,\tfrac12,2\}$. The progression is imposed by a linear equation on its labelled points. Both cases have zero first-order motion in the chosen frame.

If $h\ge3$, choose three quadruple points. They are not collinear, since even an arrangement line through three would use at least nine other lines. Each joining line belongs to the arrangement, as proved above. The three sides of the resulting triangle, together with two further lines through each vertex, exhaust all nine lines. Thus $h=3$, and all other triples are interior intersections of one further line from each of the three families. There are at most four, and \eqref{eq:nine-budget} requires at least three. With three such triples all three quadruples and two interior triples must be omitted. A degree $3N$ divisor with multiplicity $2N$ at each triangle vertex contains each side with multiplicity at least $N$. This uses its entire degree and supplies no multiplicity at the two omitted interior points. Negativity follows.

With four interior triples, use slopes $a_i,b_j,c_k\in\CC^*$ in coordinates with the three vertices at the coordinate points. The concurrency rule is $a_i b_j c_k=1$. The four matches form the order-two Latin square. Relabel the slopes so that the matched index triples are $000,011,101,110$. Dividing by the $000$ equation shows that the ratios $A=a_1/a_0,B=b_1/b_0,C=c_1/c_0$ satisfy $BC=AC=AB=1$. They are all $-1$, the simple nontrivial root of $A^2=1$. A diagonal projectivity fixes the two initial slope normalizations, and $a_0 b_0 c_0=1$ determines the third. This proves infinitesimal rigidity in the last case and completes Theorem~\ref{th:lines}.

\section{Linear and low-degree plane boundaries}\label{sec:integral}
A smooth integral homology plane satisfies $H_i(S,\ZZ)=0$ for every $i>0$. In this section a plane model is a birational morphism from a log smooth completion to $\PP^2$. The degree of its plane divisor is the \emph{sum} of the degrees of the noncontracted boundary components.

\begin{theorem}\label{th:integral-lines}
Let $S$ be a smooth complex integral homology plane. If some plane model has a reduced plane divisor consisting of lines, then for every log smooth completion $(X,D)$ and every $m\ge1$,
\[
 H^0\!\left(X,\mathcal O_X\bigl(m(2K_X+D)\bigr)\right)=0 .
\]
\end{theorem}
The classification input is tom Dieck's list of linear plane divisors of \emph{integral} homology planes \cite{tD}, also described in \cite[\S5]{Aguilar}. We give the half-canonical calculation for every marking and every expansion weight. We first record two facts about the scope of the calculation.

\begin{proposition}\label{prop:integral-section}
On an integral homology plane the classes of the boundary components form a $\ZZ$-basis of $\Pic(X)$. Every effective member of $|m(2K_X+D)|$, $m>0$, must have a component meeting $S$. If a nonzero section exists, there is a nonconstant regular function $f$ on $S$ whose general fiber has positive genus on each connected component after smooth completion.
\end{proposition}
\begin{proof}
The basis assertion follows from \eqref{det} and the integral restriction matrix. Write $K_X\sim\sum a_iD_i$ with $a_i\in\ZZ$. Some $a_i<0$ because $X$ is rational and $h^0(K_X)=0$. A boundary-supported member of the indicated system would have coefficients $m(2a_i+1)$, including a negative one. Choose a rational two-form $\omega$ with divisor $\sum a_iD_i$. It trivializes the canonical bundle on $S$. A section restricts there to $f\omega^{\otimes 2m}$ for a regular function $f$, which must be nonconstant by the preceding assertion.

Resolve the map $f:X\dashrightarrow\PP^1$ by point blowups over $D$ and take the reduced inverse image as boundary. Over a boundary point on $r=1$ or $2$ branches, the new $2K+D$ equals the pullback plus $(3-r)E$. Thus the section extends. Along a boundary component horizontal for $f$, the order of $f$ is zero. The section inequality gives $2\operatorname{ord}_E(\omega)+1\ge0$, hence $\operatorname{ord}_E(\omega)\ge0$. On a general smooth fiber the differential $df$ is a local generator in the base direction. Dividing $\omega$ by $df$ in relative differentials therefore gives a regular one-form, also at each horizontal puncture. It is nonzero on each component because $\omega$ is nowhere zero on $S$. This proves the genus claim.
\end{proof}

\subsection{A bound on the total plane degree}
We also obtain a sign test which allows singular plane curves and uses only rational homology.

\begin{theorem}\label{th:sextic}
Let $(X,D)$ complete a smooth complex rational homology plane. Suppose $\pi:X\to Y$ is a birational morphism to a smooth projective rational surface and its reduced boundary image $B=(\pi_*D)_{\rm red}$ is linearly equivalent to $-2K_Y$. Then $\kappa(K_X+D/2)=-\infty$. In particular this negativity holds for every plane model of total boundary degree at most six. The threshold is sharp among rational homology planes.
\end{theorem}
\begin{proof}
Suppose a positive multiple of $2K_X+D$ has a section. We may arrange that the strict transforms of $B$ together with the full exceptional divisor are SNC. The exceptional divisor alone is already SNC. Any further resolution centers needed lie on the boundary, where the blowup formula in Proposition~\ref{prop:integral-section} preserves the section and the open surface.

For an exceptional prime $E$, write $a_E=\operatorname{ord}_E(K_X-\pi^*K_Y)$, $m_E=\operatorname{ord}_E\pi^*B$, and $b_E=\mathbf1_{E\subset D}$. There is an exceptional representative
\[
  2K_X+D\ \sim\ \sum_E (2a_E-m_E+b_E)E .
\]
Every effective member of a multiple pushes down to an effective divisor linearly equivalent to zero, hence is exceptional. The exceptional prime classes are independent. It follows that $2a_E-m_E+b_E\ge0$ for all $E$ and that $2a_E-m_E=-1$ forces $E\subset D$.

The discrepancies of $(Y,B/2)$ on this log resolution are at least $-1/2$ and its branch coefficients are $1/2$, so the pair is klt. Form the double cover $V\to Y$ with branch $B$ and root bundle $\mathcal O_Y(-K_Y)$. It is connected because $B$ is nonempty and reduced. It is normal and Gorenstein, with trivial canonical bundle. The discrepancy formula under a finite cover \cite[Proposition 5.20]{KM} gives klt singularities on $V$, hence Du Val singularities. Its minimal resolution $Z$ has $K_Z\sim0$ and $h^1(\mathcal O_Z)=0$, by rationality of the singularities and $\mathcal O_Y\oplus\mathcal O_Y(K_Y)$ for the direct image of $\mathcal O_V$. Thus $Z$ is a K3 surface.

Put $r=\rho(Y)$, let $n$ be the number of irreducible components of $B$, and let $r_p$ denote the number of analytic branches at a singular point $p$ of $B$. The double-plane germs $w^2=f(x,y)$ are Du Val, so $B$ has simple plane curve singularities. The rank of the exceptional root lattice is their total Milnor number $\mu$, since suspension by $w^2$ preserves the Milnor number. This lattice is orthogonal to the pullback of $\NS(Y)$, which has rank $r$ and nondegenerate intersection form. The complex K3 bound gives
\begin{equation}\label{eq:six-upper}
  \mu+r\le20 .
\end{equation}
For the double-plane lattice description see also \cite[\S2]{AkyolD}.

We now count cycles in the resolved boundary image. Its components downstairs have rational normalizations. Over each singular point join the branch ends through the exceptional tree, pruning all twigs which lead to no branch. For an unblown ordinary node just connect its two ends. Attach all ends to the vertices of the corresponding irreducible curves, allowing two ends with the same label. Each local tree on $r_p$ ends contributes $r_p-1$ to the edge count after contracting interior edges. The resulting connected graph has cycle rank
\[
  \beta=1-n+\sum_p(r_p-1).
\]
For a one-branch germ the local tree contributes no cycles.

We claim every exceptional vertex of degree three in a pruned tree is retained in $D$. Among the simple plane curve germs only $D_{2j}$, $j\ge2$, has three branches, and none has more. In coordinates its equation is $x(y^2-x^{2j-2})=0$. Blowing up the common point separates the transverse branch from the other two when $j>2$. Following the two branches $y=\pm x^{j-1}$ takes $j-1$ blowups in all. Along these successive exceptional primes the pairs $(a_E,m_E)$ are $(i,2i+1)$ for $1\le i\le j-1$. The first pair is $(1,3)$ and each later center lies on one exceptional and the two strict branches. The last exceptional is the vertex joining the three branch directions, also when $j=2$. It has $2a_E-m_E=-1$, so it is retained. Extra blowups subdivide edges or add pruned twigs and preserve this vertex.

There are exactly $n-r$ omitted exceptional primes: $D$ has $\rho(X)$ components, of which $n$ are nonexceptional, while $\pi$ has $\rho(X)-r$ exceptional primes. Deleting all omissions leaves the pruned graph inside the boundary tree, hence acyclic. Deleting a vertex of degree at most two decreases cycle rank by at most one, even when the deletion disconnects the graph. The claim now yields $\beta\le n-r$.

Adjunction gives $p_a(B)=1+K_Y^2$. The normalization formula gives $\sum\delta_p=p_a(B)+n-1$. Using $\mu_p=2\delta_p-r_p+1$ we obtain
\[
  \mu=2K_Y^2+2n-\sum_p(r_p-1)
       \ \ge\ 2K_Y^2+r+1=21-r,
\]
where $K_Y^2+r=10$ on a smooth rational surface. This contradicts \eqref{eq:six-upper}.

On the plane a sextic is antibicanonical. Below degree six the pushforward of $m(2K_X+D)$ has negative degree. Finally the plane divisor in Theorem~\ref{thm:cubic} consists of the line at infinity and two cubics, of total degree seven, and its half-boundary divisor is big.
\end{proof}

\subsection{The linear plane divisors}
We prove Theorem~\ref{th:integral-lines}. It suffices to consider log general type, since $D$ is big by Section~\ref{tools} and $2(K_X+D)=(2K_X+D)+D$. We can contract superfluous boundary $(-1)$-curves exceptional over the plane until there are none. These contractions preserve the plane model and the section spaces by the blowup formula and pushforward. Proposition~\ref{prop:line-transfer} and \eqref{eq:rig-adjoint} apply on this relatively minimal model: the only superfluous curves excluded in their proofs are exceptional over the plane. A hypothetical member on the plane has degree $m(n-6)$ and prescribed multiplicities at the omitted original multiple points. Later expansions can only strengthen these necessary conditions. In particular they cannot reconnect pieces separated by omissions.

Use the arrangements $L(1,k+1)$ and $L(2),\ldots,L(7)$ in \cite[\S5.2]{Aguilar}. A pencil of $k$ lines with one transverse line, $L(1,k+1)$, has degree below six or multiplicity demand at least $m(k-3)$ at the pencil point, greater than the available $m(k-5)$. For $L(2),L(3)$ there are respectively four and five lines. In $L(4)$ there are seven lines, three doubles and six triples. Formula~\eqref{eq:rig-count} requires three omitted triples. An effective divisor of degree $m$ and multiplicity $m$ at these three points forces them onto one line. If this were an external line, it would require nine different arrangement lines. An arrangement line through all three meets its other six lines only at the omitted triples. Its strict transform would be isolated from the boundary. This excludes $L(4)$.

The two nine-line arrangements $L(5),L(6)$ have the line at infinity, three verticals and three horizontals, together with two oblique lines. Let $P,Q$ be the vertical and horizontal points at infinity. For $L(5)$ the grid coordinates are $\{0,1,2\}$ on both axes and the obliques are $y=x,\ y=x+1$. For $L(6)$ the grid coordinates on both axes are $\{0,1,t\}$ with $t^2-t+1=0$. The obliques are $y=x$ and $y=(t-1)x+1$. The latter map permutes $0,1,t$ cyclically. These incidences also give the two grids in Section~\ref{sec:incidence}. Both planes have six doubles, six triples and two quadruples. Thus $a_3+2a_4=8$, where $a_i$ counts omitted $i$-fold points.

If only one quadruple is omitted, all six triples are omitted. In $L(5)$ the line $y=x$ meets all other lines at omitted triples, including the point at infinity of the obliques, disconnecting the boundary. For $L(6)$ all six triples are finite. In a meridian presentation, the row of an omitted triple is the sum of its three line meridians. Summing the three rows on each oblique and subtracting gives $3(e_8-e_9)$, with $e_8,e_9$ the oblique meridians. The six distinct rows are dependent modulo three. To see that the dependence survives all expansions, start with $n$ line meridians and the single projective relation that their sum is zero. Reinstating an omitted exceptional in the open surface kills its meridian, giving one further row per omission. This follows also from the relative homology sequence for adjoining smooth divisors, or from \cite[\S5.1]{Aguilar}. The resulting matrix has $n$ rows and $n$ columns. Hence its cokernel modulo three is nonzero, contradicting integral acyclicity.

If both quadruples are omitted, four triples are omitted. They are all finite because otherwise the line at infinity in $L(5)$ would be isolated. A plane member of degree $3m$ with multiplicity $2m$ at $P,Q$ must contain at least $m$ copies of $PQ$ by B\'ezout. After subtracting them, the pencils through $P,Q$ give an effective divisor of bidegree $(m,m)$ on $\PP^1\times\PP^1$ with multiplicity at least $m$ at the four selected grid points. Indeed $2H-E_P-E_Q$ on the blowup of $P,Q$ is the pullback of $(1,1)$ and all four points are away from the contracted line.

View the four grid points as edges between their row and column labels. If three are disjoint edges, the three corresponding pairs determine the graph of a projectivity of $\PP^1$, a smooth $(1,1)$-curve $C$. The fourth point repeats an $x$-coordinate and does not lie on $C$. If $C$ occurs with coefficient $u<m$, its residue meets $C$ in $2(m-u)$ but requires at least $3(m-u)$. Thus the whole divisor must be $mC$, which misses the fourth point.

Otherwise the four edges are covered by two vertices, by the bipartite matching theorem. Every grid row and column contains at most two selected points. If the cover uses a row and a column, each contains two selected points away from their mutual intersection. In the full arrangement those two grid lines then meet the rest only at the omitted quadruples and omitted triples. Their one common ordinary intersection cannot connect them to the rest. If the cover uses two rows, their four points occupy at least three columns: the finite triples on the two obliques form a six-edge cycle for $L(6)$ and a five-edge path for $L(5)$, neither containing a four-cycle. Each of the two row fibers must occur with coefficient at least $m/2$, by intersecting its residue with that fiber at the two required points. They exhaust the entire row degree, with coefficient exactly $m/2$ each. At least three column fibers would now be needed with coefficient $m/2$ each, exceeding the column degree. The column case follows by interchanging factors.

Finally, $L(7)$ has the line at infinity, four vertical lines $V_i$ at $x=i$ for $0\le i\le3$, three horizontal lines $H_j$ at $y=j$ for $0\le j\le2$, and $y=x,\ y=x-1$. There are eight doubles, seven triples, a quadruple $Q$ and a quintuple $P$. Equation~\eqref{eq:rig-count} reads $a_3+2a_4+3a_5=11$. It forces omission of $P,Q$ and six triples. The seventh triple must be the oblique point at infinity to keep $PQ$ connected. Blow up $P,Q$ and the six finite triples. The required class on this model is
\[
 A=4H-3E_P-2E_Q-\sum_{s} E_s .
\]
Consider the following effective divisor on that blowup, with tildes denoting strict transforms:
\[
 N=3\widetilde V_0+\widetilde V_1+\widetilde V_2+3\widetilde V_3
       +2\widetilde H_0+\widetilde H_1+2\widetilde H_2 .
\]
It has degree $13$ and multiplicities $8,5$ at $P,Q$. Its six remaining multiplicities are $(5,3,2,2,3,5)$, at the sites $((0,0),(1,0),(1,1),\allowbreak(2,1),(2,2),(3,2))$, respectively. Its intersections with the four vertical strict transforms are all zero, and with the three horizontal strict transforms they are $0,4,0$. All other irreducible curves have nonnegative intersection with the displayed effective divisor. Thus $N$ is nef and
\[
    N\cdot A=13\cdot4-8\cdot3-5\cdot2-(5+3+2+2+3+5)=-2 .
\]
No positive multiple of $A$ is effective. This finishes the proof of Theorem~\ref{th:integral-lines}.\hfill$\square$

The two theorems place independent restrictions on an integral counterexample. Every plane model would have total degree at least seven and would contain a nonlinear component. The rational examples of total degree seven have $H_1(U_{a,b},\ZZ)=\ZZ/a\oplus\ZZ/b$, with both factors nontrivial. There are integral homology planes without a linear plane divisor, including a surface of tom Dieck discussed in \cite[\S11]{Palka}. The existence of an unrestricted integral example with a nonzero section, or a proof of vanishing for all such surfaces, remains open in this work.

\section{Effective tests and restrictions on plane models}\label{sec:effective-tests}

We use $P_m=h^0(X,mA_X)$, $V=\vol(A_X)$ and
\[
 \tau=\inf\{t\ge0:K_X+tD\ \text{is pseudoeffective}\}.
\]
Here a marked plane model specifies both the reduced plane boundary and which exceptional primes belong to the boundary of the completion. The following results use the calculations identified in the accompanying manuscripts. In particular the higher-degree plane tests make assertions about a specified marking.

\subsection{Fixed multiples and volume}
The sixth-multiple test \cite[Theorem~1]{M08} identifies pseudoeffectivity of $A_X$ with $P_6>0$ for smooth integral homology planes. It treats Iitaka dimensions zero and one directly. In the rational case, bigness still implies $P_6>0$. If $A_X$ is pseudoeffective and $P_6=0$, then $\kappa(A_X)=0$, $P_4=1$, and $\Pic(S)$ has an element of exact order four. Thus $P_{12}>0$ detects pseudoeffectivity in the rational case. Under bigness and pseudoeffectivity of $K_X+4D/11$, the volume estimate in \cite[Corollary~2]{M08} gives $V\ge1/42$.

Under bigness, the refinements distinguish two separate inputs. Pseudoeffectivity of $K_X+5D/13$ implies $P_2>0$ by \cite[Theorem~1]{M09}. Pseudoeffectivity of $K_X+4D/11$ gives $P_3>0$ by \cite[Theorem~1]{M10} and $V>3/4$ by \cite[Theorem~1]{M09}. The integral lattice and the Riemann--Roch formula on the resolved ample model sharpen that last bound to $1\le V<12$ with Picard rank at most $94$, under the hypotheses in \cite[Theorem~1]{M11}.

Using the birational and threshold inputs of \cite[Theorem~1]{M12}, a nonzero $P_m$ forces
\begin{equation}\label{eq:first-volume}
 1\le P_1\le4,\qquad 5/4\le V<12,\qquad \rho(T)\le18 .
\end{equation}
Here $T$ is the minimal resolution of the ample model. At $V=5/4$ the calculation requires $P_1=1$, $P_2=4$, $\tau=4/11$ and fractional indices $(2,2,2,4)$. It leaves two boundary matrices at that endpoint. The section count $P_1$ in this result is taken on the completion of $S$. Section~\ref{sec:tree} uses a separate one-section input for $2K_T+\Delta$ on the resolved model.

The later low-volume calculations use the birational, threshold and lattice hypotheses in \cite{MarkedCurves,DoublePlanes,NineQuartic}. They successively raise the lower bound from $5/4$ to $3/2$ and then $7/4$. The endpoint argument in Appendix~\ref{app:volume} excludes the nine remaining quartic markings at $7/4$ and the four profiles at $9/5$. With these inputs, Theorem~\ref{thm:volume-186} gives
\[
 \bigl(\exists m\ge1:P_m>0\bigr)\ \Longrightarrow\ \frac{11}{6}\le V<12 .
\]
The seven records at the new endpoint are numerical candidates. Their geometric realizability is left open in that calculation.

\subsection{Plane degrees and thresholds}
The extended plane-model work \cite[Sections~17--32]{Extended} includes the following conclusions. Its reduced plane degree is the sum of the degrees of the distinct boundary image components.
\begin{itemize}
 \item An integral homology plane with a marked plane boundary of degree at most eight has $P_m=0$ in every positive degree. The same conclusion applies to plane boundaries with only ADE singularities in arbitrary degree. The octic argument uses the ordered branch contacts, determinant tests on the cuts in the resolution, residue equations on the normalization, and final polynomial exclusions.
 \item A four- or five-punctured rational ruling forces integral negativity. The five-puncture calculation treats horizontal multisections and varying moduli. The ruling computation also gives a finite critical-index test on rulings with at least six punctures.
 \item For an integral counterexample, the threshold calculation gives $\tau\le4/11$ and bigness of $8K_X+3D$. Above $1/3$ it leaves precisely $4/11$ and $6/17$ as possible thresholds. In both cases a nonic model is required, with a proper quadruple point followed by a point of strict multiplicity at least three on its first exceptional, and the ruling has six punctures.
 \item The possible volume functions $t\mapsto\vol(K_X+tD)$ on $[0,1/2]$ form a finite set. A possible counterexample has a plane model of bounded total degree. The general degree bound is uncomputed. With proper multiplicities at most four the degree bound is $29$. This boundedness calculation also gives finiteness of the unweighted boundary core graphs in the integral case of log general type.
\end{itemize}
The last two points refer to the exclusions and boundedness assertions of the extended manuscript, independent of the final ample-model implication in Section~\ref{sec:integral-main}. The local nonic criterion in \cite[Theorem~2]{M10} rules out an irreducible octic plus a line when the union has successive strict multiplicities $4,4,3$ at the proper center and the next two centers along the line.

For a separate model in the rational case, \cite[Theorem~1]{M13} treats a simply singular reduced curve $B$ on $T=\PP^2$ or $\mathbb F_e$. If $B$ is connected, its components have rational normalizations, their classes span $\NS(T)_{\QQ}$ and $e(B)\ge\rho(T)+1$, then
\[
 H^0(T,m(2K_T+B))=0\qquad (m\ge1).
\]
When $B$ is the reduced pushforward of the boundary of a completion, this already rules out a section on that completion by birational pushforward.

In the toric criterion of \cite[Section~14]{Extended}, the integral boundary image on a smooth projective toric surface consists of invariant curves and closures of translates of one-dimensional subtori. Write a translate on the dense torus as $\chi^u=c$ with primitive character $u$. Negativity holds if there are at most two character directions up to sign, at most three translates, or no triple site in the dense torus. It also holds for the configuration $x=a_i$, $y=1$ and $y=x^d$ with distinct $a_i\in\CC^*$ and $d\ge1$. These tests allow arbitrary degree in a plane compactification.

\subsection{Polynomial conditions on a fixed marking}
The critical-adjoint theorem of \cite[Section~32]{Extended} gives the following finite test. Write $\tau=q/p$ in lowest terms on a putative integral counterexample. The asserted bounds and the first critical section are
\[
 1\le q\le6,\qquad
 11q/4\le p\le qd/3,\qquad
 p\le2d-1,\qquad H^0(X,pK_X+qD)\ne0 ,
\]
where $d$ is the marked plane degree. These bounds turn a geometric obstruction into a finite-dimensional computation. Indeed for a morphism $\pi:X\to\PP^2$ let $a_E$ be the relative canonical coefficient, $b_E=1$ when $E\subset D$ and $b_E=0$ otherwise, and $\nu_E(B)$ the order of the plane boundary. The identity
\[
 pK_X+qD\sim
 \pi^*(pK_{\PP^2}+qB)+\sum_E (pa_E-q\nu_E(B)+qb_E)E
\]
identifies $H^0(X,pK_X+qD)$ with the space of homogeneous forms of degree $qd-3p$ satisfying
\begin{equation}\label{eq:plane-test}
 \nu_E(F)+pa_E-q\nu_E(B)+qb_E\ge0\qquad\text{for all exceptional primes }E .
\end{equation}
An effective exceptional correction gives sufficient as well as necessary inequalities, since the strict transform of the effective plane divisor is already effective. This argument uses the actual divisorial valuations of the given marking. The inequalities are linear jet conditions, rather than an enumeration of the plane curves themselves.

In degree nine the test reduces to the three systems
\[
 |3K_X+D|,\qquad |17K_X+6D|,\qquad |11K_X+4D|.
\]
Set $c_E=3a_E-\nu_E(B)+b_E$. The first system tests $c_E\ge0$ at every exceptional prime. The other two are spaces of plane cubics satisfying $\nu_E(F)+q c_E\ge a_E$, with $q=6,4$, respectively. This gives the constant and two cubic tests of \cite[Corollary~32.3]{Extended}. Equation~\eqref{eq:first-volume}, when its inputs are used, gives instead the single first-multiple test \eqref{eq:plane-test} with $(p,q)=(2,1)$.

\subsection{Integral realizability of marked plane boundaries}\label{sec:marked-plane-det}
A distinct use of the integral structure is the determinant test for permissible markings \cite[Section~22]{Extended}. In the relatively minimal model over a resolved plane divisor, take the matrix $B$ whose columns are the retained curve classes in the blowup basis. Omitting an exceptional over a retained crossing between columns $i$ and $j$ adds an equation in the omitted coordinate with row $u e_i+v e_j$, where $u,v$ are positive and coprime. The cuts must leave a tree. The square matrix obtained by appending these rows must have determinant $\pm1$. This is the integral basis criterion of Section~\ref{tools} in those coordinates. It controls the homology marking and complements the adjoint inequalities \eqref{eq:plane-test}.

After fixing the marked resolution and the cuts, write the appended row over each cut as $x_p e_i+y_p e_j$. The determinant is either identically zero or homogeneous of degree one in every pair $(x_p,y_p)$. The criterion below decides which of these determinants can be made a unit at positive integers. The finite collection of geometric strata uses the qualitative degree bound from \cite[Theorem~22.2]{Extended}.
Integer representation problems for homogeneous multilinear polynomials have also been studied in \cite{BFmulti}. The determinant here has degree one in each disjoint pair of variables, and its inputs must be strictly positive.

\begin{theorem}\label{th:positive-weights}
Let $F\in\ZZ[x_1,y_1,\ldots,x_k,y_k]$ be homogeneous of degree one in each pair. There are strictly positive integer values with $|F|=1$ if and only if $F$ is nonzero, its integer coefficients have gcd one, and every primitive irreducible factor over $\QQ$ is either a signed coordinate variable or has coefficients of both signs. Factors are normalized in $\ZZ[x_i,y_i]$ up to a sign. For $k=0$ the condition is $F=\pm1$. Every successful assignment automatically has $\gcd(x_i,y_i)=1$ for each $i$.
\end{theorem}
\begin{proof}
The minimum and maximum degrees in a given pair add under multiplication in an integral domain. Every factor is therefore homogeneous in that pair. Since the total degree in the pair is one, exactly one factor uses it. The variable pairs of distinct factors are disjoint. By Gauss's lemma it suffices to solve the primitive irreducible case. A same-sign factor has, at positive integer inputs, absolute value at least the sum of its absolute coefficients. To attain one it must be a signed monomial with coefficient one, and irreducibility makes this a single variable. Such a factor is attained by assigning it one.

Let $G$ be a primitive irreducible mixed-sign factor. A nonzero coefficient is the value at a corner where exactly one variable of each pair is one and the other is zero. Perturb a positive-coefficient corner and a negative-coefficient corner into the strictly positive orthant. Replace the pairs of the first tuple one at a time by those of the second. The two perturbations can be chosen so that all the intermediate values are nonzero: each value is a nonzero polynomial in the two tuples and only finitely many must be avoided. In at least one replacement the sign changes. Write the corresponding pair as $x,y$, and $G=xA(z)+yB(z)$ in the remaining variables $z$. On a nonempty open cone of strictly positive $z$ we have $A(z)B(z)<0$. Here scaling all the $z$ preserves the sign condition by homogeneity. Also $A,B$ are relatively prime over $\QQ$ by irreducibility. When they are constants, they are coprime integers of opposite signs and positive B\'ezout coefficients with $|G|=1$ exist by translating an integer solution along its kernel.

Assume there are other pairs, so $z$ has $n\ge2$ coordinates. Choose an integral corner $u$ at which $A,B$ do not both vanish, and set $d=\gcd(A(u),B(u))>0$. For every prime $p\mid d$, some coefficient of $G$ is nonzero modulo $p$ by primitivity. A corner $u_p$ of the remaining pairs therefore makes at least one of $A(u_p),B(u_p)$ nonzero modulo $p$. Prescribe the direction vector $v\equiv u_p-u\pmod p$ for all such primes.

The common zero set of $A,B$ in $\mathbb A^n_{\CC}$ has codimension at least two, since they have no common factor. It misses $u$. Its image under projection from $u$ has closure of dimension at most $n-2$ in $\PP^{n-1}$. Choose an integral $v$ satisfying the congruences, in the positive sign cone just found, outside those exceptional directions. Such vectors exist: a full-rank lattice translate has directions dense in every real open cone, by rounding large multiples of any interior vector in the prescribed residue class; a proper complex algebraic subset cannot contain a real open cone. Hence the polynomials
\[
               A(u+sv),\quad B(u+sv)\quad\text{in }\QQ[s]
\]
have no common complex root. Clearing denominators in their B\'ezout identity yields a nonzero integer $L$ in their ideal in $\ZZ[s]$. Every common prime divisor at an integral argument must divide $L$. For each prime $p\mid L$ choose $s\equiv0\pmod p$ if $p\nmid d$, and $s\equiv1\pmod p$ if $p\mid d$. The choices of $u$ and $v$ ensure in both cases that simultaneous divisibility by $p$ fails. The Chinese remainder theorem gives arbitrarily large positive $s$ satisfying these conditions. Then $z=u+sv$ is strictly positive, $A(z),B(z)$ are coprime, and their signs are opposite since their leading terms along the line are the nonzero values at $v$ times the same power of $s$.

Finally solve $A(z)x+B(z)y=1$ over $\ZZ$ and add sufficiently many copies of the positive kernel vector $(|B(z)|,|A(z)|)$ to get $x,y>0$. This constructs a solution for every mixed-sign factor. Combining the solutions on the disjoint pairs proves sufficiency. A common divisor of the entries of any pair divides every term of $F$, which proves automatic primitivity of the resulting weights.
\end{proof}

\begin{corollary}\label{cor:finite-signs}
For each fixed matrix and list of crossings in the marked determinant criterion in Section~\ref{sec:marked-plane-det}, integral realizability is decided by factoring one explicit polynomial over $\QQ$ and checking coefficient signs. In particular the existence of an integral counterexample is equivalent to a positive answer for at least one of finitely many curve-resolution strata, retained subboundaries and edge choices with big half-adjoint, tested by this rule.
\end{corollary}
\begin{proof}
Use independent variables $x_p,y_p$ for the last rows of the determinant in the marked determinant criterion in Section~\ref{sec:marked-plane-det}. Expansion by rows is homogeneous of degree one in each pair unless the determinant vanishes identically. Apply Theorem~\ref{th:positive-weights} and use both directions of the geometric construction. This removes the unbounded search over coprime weights for each fixed input. The degree bound and all of its strata have not been made explicit, so the reduction does not determine the truth of unrestricted negativity.
\end{proof}

\subsection{The octic elimination and the nonic endpoint}\label{sec:octic-consolidated}

\begin{theorem}\label{thm:octics-consolidated}
With the plane-model and threshold inputs of \cite[Sections~18, 29 and~30]{Extended}, a smooth integral homology plane with marked reduced plane boundary of degree at most eight satisfies $P_m=0$ for every $m\ge1$. The same calculations leave $4/11$ and $6/17$ as the only possible thresholds above $1/3$ for an integral counterexample.
\end{theorem}

Degrees through seven are treated by \cite[Theorem~18.1]{Extended}. For degree eight, the earlier reductions leave the four degree lists below. The degree-zero pushforward of $8K_X+3D$ provides the exceptional-coefficient criterion
\[
  8a_E-3\nu_E(B)+3b_E\ge0
\]
from \cite[Corollary~29.3]{Extended}. The test applies to the actual exceptional marking. Denote the component degrees by $d_i$ and the branch count by $W=\sum_P(r_P-1)$. Assign local pair intersections to branch ends and subtract them from the $d_i d_j$ budgets when the labels differ. For two ends of the same label, subtract the intersection and the individual branch defects from that component's plane genus budget. These budgets are exhausted by B\'ezout and the genus formula. The local bounds, including repeated branch labels and the multiplicity-three cusp list, are given in \cite[Section~31.1]{Extended}.

Ordered branch contacts determine each embedded resolution. One then chooses the omitted primes using the connectedness, median and cycle conditions of \cite[Sections~29--30]{Extended}. Subdivision of an edge introduces positive coprime weights on its endpoint valuation rows. The determinant must admit value $\pm1$, as discussed in Section~\ref{sec:marked-plane-det}. In particular a common coefficient divisor greater than one, or coefficients all of one weak sign with total absolute value greater than one, excludes the marking. The even and odd vertices of the double cover contribute a further rank test. The log orbifold inequality bounds the resolved total-transform defect by $24-4n+W$ for $n$ boundary components, with a strict bound when the full graph has a tip.

For each surviving marking, take the rational normalization of a component $C$, with one parameter for each of its local branches. If $c_i$ is its conductor order at branch $i$ and $h_{iA}$ is the local order of the equation of an auxiliary curve $A$ there, adjunction gives differentials with orders
\[
 b_i=\sum_A u_Ah_{iA}-c_i,qquad
 \sum_Au_A\deg A=\deg C-3.
\]
When the denominator is regular and nonzero at a prescribed comparison site, the sum of these residues over the branches at the site vanishes. The polynomial normalizations and exact Gr\"obner tests implement these necessary conditions. The recorded census is
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Component degrees & Coarse & Incidence & Marked resolution & Residues & Plane equations\\
\midrule
$(1,1,6)$   & $2465$ & $25$ & $22$ & $2$ & $0$\\
$(1,2,5)$   & $940$  & $12$ & $8$  & $5$ & $0$\\
$(1,3,4)$   & $68$   & $3$  & $2$  & $1$ & $0$\\
$(1,1,1,5)$ & $2650$ & $16$ & $9$  & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The next two parts reproduce the final plane equations of \cite[Sections~31.2--31.3]{Extended}. The earlier companion calculation supplies the coverage of the finite lists.

\subsubsection{Two sextic profiles}

The two lines miss each other's contacts with the sextic. The first, $L$, passes through a $(2,5)$ cusp to order five and has one other simple intersection. The other, $M$, meets two smooth ends at one point $U$ to order three on each. Their mutual order is $b=5$ or $8$. For $b=5$ there is also a private $(2,7)$ cusp. For $b=8$ there is none. These descriptions and the five quintic profiles and one quartic profile below are compared with the exact branch lists by the verifier.

Take $M$ as line at infinity, $L$ as $y=0$, and $x$ from a line through $U$ different from $M$. Put the two ends at $0,\infty$ and the $(2,5)$ cusp at $1$. Translation of $x$ and scaling give
\[
 y=\frac{(t-1)^5(t-h)}{t^3},\qquad
 x=t^2+A t+B/t+C/t^2,\qquad h\ne0,1 .
\]
Indeed $x$ has pole order two at each end and $y$ has order three. Near $U$ put $v=x/y$, $w=1/y$. Each branch is a graph $w=f_i(v)$ of order three. If their contact is $b$, compatible cube roots give $f_0^{1/3}-f_\infty^{1/3}=O(v^{b-2})$. Inverting these parameters gives $x_0(z)-x_\infty(z)=O(z^{b-5})$ in $z=y^{-1/3}$. Choose the root at infinity with leading term $1/t$ and at zero with leading term $t/k$, $k^3=h$. This allows all three choices at zero.

For $j\ne0$ the coefficient of $z^j$ in $x$ is $\operatorname{Res}(z^{-j}\,dx)/j$, and the constant coefficient is $\operatorname{Res}(x\,dz/z)$. Equality in degrees $-2,-1$ and $x'(1)=0$ give
\[
 C=k^2,\quad
 A=-\frac{2(k^4+k^3-k^2+4k+1)}{3k},\quad
 B=-\frac{2(k^4+4k^3-k^2+k+1)}{3k}.
\]
The three equations are nonsingular for $k(k^3-1)\ne0$. For $b=8$, the additional equalities in degrees $0,1,2$ have gcd one after removal of factors of $k(k^3-1)$. In fact the first two already contradict each other. With the degree-zero polynomial taken as $(k+1)(k^4+2k^3+5k^2+2k+1)$, the degree-one polynomial, normalized to leading coefficient two, has remainder $48k^4+127k^3+126k^2+55k+18$ modulo it. Their resultant is $882090$.

For $b=5$ the private cusp parameter is a root of
\[
                 H(t)=3t^2+(2-2h)t-3h,
       \qquad y'(t)=(t-1)^4 H(t)/t^4 .
\]
It avoids $0,1,h,\infty$. The order of $y-y(t)$ there is at most three. The semigroup $\langle2,7\rangle$ of this cusp forces order two. Write $x_i=x^{(i)}(t)/i!$, $y_i=y^{(i)}(t)/i!$. A germ without odd term below degree seven in the uniformizer $\sqrt{y-y(t)}$ requires
\[
 x_1=0,\qquad x_3y_2-x_2y_3=0,\qquad
 (x_5y_2-x_2y_5)y_2-2(x_4y_2-x_2y_4)y_3=0 .
\]
This follows by fitting the coefficients of $1,y-y(t),(y-y(t))^2$ through order five. Remove factors nonzero on the indicated domain and take the three $t$-resultants with $H$. Their gcd in the normalization used by the checker is $9k^3(k-1)^7$. This excludes the two sextics.

\subsubsection{Five quintic profiles and one quartic}

In four quintic profiles the boundary line is the full order-five tangent at a $(2,5)$ cusp. The conic is tangent to that line at a different point. Take this line as infinity, with cusp parameter infinity. Affine coordinates can be chosen so that the conic is $x=y^2$, with $x$ a polynomial of degree three and $y$ a monic polynomial of degree five. In fact the square of the linear part of $y$ is the homogeneous quadratic part of the conic. It does not vanish at the cusp at infinity. An independent linear coordinate vanishing there has pole order three, and completion of the square puts the conic in the stated form. Thus $f=y^2-x$ is monic of degree ten. The monic $y$ is uniquely determined by matching powers ten through five in $y^2$ and $f$. In addition $[t^4](y^2-f)=0$.

In the first row of the following table $0,1$ and $v,w$ are two pairs at equal plane points. In the other rows $0,1$ map to the same point and $v$ is an affine cusp. All displayed parameters are distinct. Roots of $f$ include multiplicity.
\[
\begin{array}{c|l}
 f(t)&\text{necessary conditions besides the fourth coefficient}\\ \hline
 t^2(t-1)^5(t-v)(t-w)^2 & y(0)=y(1),\quad y(v)=y(w)\\
 t(t-1)^2(t-v)^7         & y(0)=y(1),\quad y'(v)=0\\
 t(t-1)^3(t-v)^6         & y(0)=y(1),\quad y'(v)=0\\
 t^3(t-1)^5(t-v)^2       & y(0)=y(1),\quad y'(v)=0
\end{array}
\]
For the first row the three equations, after removing nonzero factors, are
\[
 21v^2-28vw+14v-12w+5=0,\quad 5v-8w+3=0,\quad 7v+1=0 .
\]
They are inconsistent. In the second row the value difference is $-35v^4/128$. In the third row the cusp condition is $8v-3=0$ and the fourth-coefficient numerator is $64v^3-72v^2+36v-7$. In the fourth row the coefficient and value equations give $12v=5$ and $8v=3$. This excludes all four.

In the fifth profile the boundary line is tangent to the conic at $P$. It meets the quintic at $P$ and $T$ to orders two and three. The conic has order three at $P$, order five at a $(2,5)$ cusp $R$ and simple contact with each of two smooth quintic ends having mutual order four at $U$. In the plane with this line at infinity use $x=y^2$ for the conic, $P=[1:0:0]$, $T=[0:1:0]$. The translations of the parabola act transitively on the other directions at infinity, so these choices are compatible. Put the parameters of $P,T,R$ at $0,\infty,1$. At $P$, $x$ has a pole of order two and $y$ a simple pole. Indeed $1/x$ has order two, and contact three with the conic forces $y/x$ to have order one. At $T$, $y$ has pole order three and $x$ at most two. Set $h=t^2-St+T_0$, with roots the two distinct parameters of $U$, and scale $y$ to be monic at infinity. Then
\[
 f=y^2-x=h(t)(t-1)^5/t,\qquad y=Y(t)+a/t,\qquad a=Y'(1),
\]
where the monic cubic $Y$ is found by matching $Y^2$ with $f$ in degrees six through three. In particular $a=T_0/2-(S-1)^2/8\ne0$. The conic equation $f$ is a common uniformizer at both ends over $U$. Mutual contact four requires equality at the two roots of $h$ for each of
\[
             y,\quad \frac{dy}{df},\quad \frac{d^2y}{df^2}.
\]
For each rational expression $N/D$ reduce $N,D$ modulo $h$ to $n_1t+n_0,d_1t+d_0$. The equation is $n_1d_0-n_0d_1=0$. The first gives $3S^2 T_0+S^2-10ST_0-2S-4T_0^2+11T_0+1=0$. Adjoining an inverse of $aT_0(S^2-4T_0)(1-S+T_0)$ to all three equations gives the unit ideal over $\QQ$. Denominators here can vanish only at a pole or at a zero of $f'$ at the chosen ends. The stated distinctness excludes both. This finishes the quintics.

For the remaining profile of degrees $(1,3,4)$ the cubic is cuspidal. The line is a flex tangent of the cubic and has contact four with the quartic at that flex. In the affine plane the quartic has a $(2,5)$ cusp of contact five with the cubic at $R$. One further point $U$ of the cubic has two quartic ends meeting it to orders one and three. Write the cubic as $(x,y)=(t^2,t^3)$, with its flex at infinity, its cusp at zero and $R$ at one. If $h$ is the parameter of $U$, the quartic restriction is $(t-1)^5(t-h)^4$ after scaling. Vanishing of its linear coefficient gives $h=-4/5$. Lift each monomial $t^k$ to $x^iy^j$ with $2i+3j=k$, $i+j\le4$, choosing the least $j$. Every lift is
\[
                   F=F_0+(y^2-x^3)(\alpha x+\beta y+\gamma).
\]
As in \cite[Section~30]{Extended}, the contact-five cusp forces $F_y(t^2,t^3)$ to vanish to order at least three at one, and the double point forces its value at $h$ to vanish. These four linear equations have coefficient rank three and augmented determinant $332563968/9765625$ with the right-hand side as last column. Thus the final profile is impossible. This proves the vanishing in Theorem~\ref{thm:octics-consolidated}, using \cite[Theorem~18.1]{Extended} in lower degrees and boundary blowup invariance for all completions.

\subsubsection{The nonic models}
By \cite[Theorem~29.1]{Extended}, $\tau=3/8$ would give an octic model. After the octic exclusions, the threshold list of \cite[Proposition~29.2 and Theorem~31.1]{Extended} leaves $4/11$ and $6/17$ above $1/3$. This proves the threshold part of Theorem~\ref{thm:octics-consolidated}. The earlier threshold classification gives a six-punctured rational ruling at both values. The $\mathbb F_2$ case at $4/11$ has a triple point away from its negative section. An elementary transformation there followed by contraction to the plane gives the required degree-nine model \cite[Lemma~31.2]{Extended}. In the remaining cases the del Pezzo model already yields such a plane model. The valuation argument in \cite[Section~31.4]{Extended} forces a proper quadruple point with a successor of strict multiplicity at least three.

A separate application in \cite[Section~33]{Extended} excludes the boundary consisting of a rational unicuspidal octic and a line, including the case where the line passes through the cusp. In that latter case the threshold and multiplicity bounds force the cusp pair $(3,22)$. The seven successive triple centres yield a nodal cubic transformation identifying the octic with the specified Orevkov model. Its line-intersection condition contradicts the integral two-component marking. The argument is distinct from the final eight profiles of the degree-eight census.

\subsection{Intersection sites and two-component plane boundaries}
\label{sec:two-component-boundaries}

The plane image in this subsection has a marking supplied by an actual
log smooth completion. For each exceptional prime $E$, write
$v_E(B_i)=\operatorname{ord}_E\pi^*B_i$. An exceptional prime is omitted
when it is outside the boundary.

\begin{lemma}[A common set of exceptional sites]
\label{lem:uncut-sites}
Let $B=\sum_{i=1}^s B_i$ be the reduced plane boundary image of a
smooth rational homology plane. There is a set $P$ of at most $s-1$
proper points such that for every nonempty subset
$I\subseteq\{1,\ldots,s\}$ one has
\[
 \sum_{p\notin P}\max\{r_p(I)-1,0\}\le |I|-1,
\]
where $r_p(I)$ counts the analytic branches of $\sum_{i\in I}B_i$ at
$p$. In particular any two components of $B$ meet in at most $s$
proper points.
\end{lemma}

\begin{proof}
Resolve the full transform of $B$ by boundary blowups and take $P$
to be the images of the omitted exceptional primes. There are
$s-1$ such primes because the boundary has $\rho(X)$ components
and the plane morphism has $\rho(X)-1$ exceptional primes. The
exceptional primes all lie over $B$. Indeed, by connectedness the
boundary image has no isolated point, and a complete exceptional
curve missing $D$ cannot lie in the affine surface $S$.

For a given $I$, keep its strict-transform vertices and the local
resolution trees over sites $p\notin P$ where $r_p(I)\ge2$. Blow up
a transverse double point as needed to represent it by such a
tree. Every vertex of each local tree is retained. Contracting the
local trees in this subgraph of the boundary yields a forest,
with $|I|$ strict-transform vertices and one vertex for each site.
The latter vertex has $r_p(I)$ incident edges, counted by branches.
The edge bound for a forest proves the inequality. For a pair of
components there is at most one intersection outside $P$.
\end{proof}

\begin{proposition}[The primitive function for two plane components]
\label{prop:two-image}
Suppose a smooth integral homology plane $S$ has reduced plane
boundary image $B_1+B_2$ of component degrees $d_1,d_2$.
Let $k$ be the number of proper intersection points of $B_1$ and
$B_2$, and let $b$ be the sum of $r_{i,p}-1$ over the points of
each $B_i$, with $r_{i,p}$ its number of local analytic branches.
Then $1\le k\le2$ and all multibranch germs of the individual curves,
if any, occur at a single common point. After taking its inverse if
necessary, the plane function
\[
                         h=B_1^{d_2}/B_2^{d_1},
\]
with $B_i$ in this formula denoting a defining form, restricts to
a primitive regular function on $S$. Its zero fibre is smooth,
reduced and isomorphic to $\PP^1$ minus exactly $k+b$ points.
If $S$ is of log general type, then $k+b\ge2$. In that case,
if both plane curves are locally irreducible everywhere, they
meet at exactly two proper points and the zero fibre is $\CC^*$.
\end{proposition}

\begin{proof}
This is the two-component criterion of
\cite[Proposition~15.3]{Extended}. There is a single omitted prime
$E$, over some proper point $p$. The preceding lemma and B\'ezout
give the bounds on $k$, and the singleton case puts any multibranch
germ of either component over $p$.

The classes of the boundary components are an integral basis.
In the Picard group modulo the retained exceptional classes the
change-of-basis matrix for the two strict transforms has rows
$(d_1,d_2)$ and $(-v_E(B_1),-v_E(B_2))$, using the pullback of a
line and the class of the strict prime $E$ as basis. This basis
comes from the triangular change from total exceptional classes
to strict exceptional classes. Thus
\[
                   \big|d_2v_E(B_1)-d_1v_E(B_2)\big|=1.
\]
If a multibranch germ over $p$ were on $B_1$ alone, then
$v_E(B_2)=0$ and $v_E(B_1)\ge\operatorname{mult}_p B_1\ge2$,
contradicting the equality. The argument for $B_2$ is symmetric.

The plane morphism identifies $S\setminus E$ with
$\PP^2\setminus(B_1\cup B_2)$. Let $t$ be the number of points of
$D\cap E$. The normalizations of $B_i$ are rational, so
$\chi_c(B_1\cup B_2)=4-b-k$. Additivity and the fact that $E$ is
a smooth exceptional rational curve give
\[
              1=3-(4-b-k)+(2-t),
\]
whence $t=k+b$. Log general type gives $t\ge2$ by affineness and
the absence of a closed affine line
\cite[Lemma~2.3]{Pelka}. The order of $h$ at $E$ is $\pm1$ by the
determinant equality. After inversion it is positive. All other
divisorial zeros and poles belong to $D$, so normality of $S$
gives regularity and $h^{-1}(0)=E\cap S$ with multiplicity one.

For primitivity, resolve the completed pencil by boundary blowups
and take its Stein factorization through a smooth projective curve
$C$. The curve $C$ is rational since the completed surface is
rational. The image of $S$ omits every pole of the finite map
$C\to\PP^1$. It can omit at most one point of $C$, because a
rational function on $C$ with simple zero and pole at two omitted
points would give a nonconstant unit on $S$. Such units are excluded
by the independence of the boundary classes. Therefore the image
is $\A^1$ and the finite map restricts to a polynomial on that
line. Every finite root has nonempty inverse image in $S$. Since
the zero fibre of $h$ is irreducible and reduced, that polynomial
has one simple root, so it has degree one.
\end{proof}

\subsection{A valuation criterion in arbitrary plane degree}\label{sec:isolated-multiplicities}
We give the local criterion of \cite[Proposition~31.3]{Extended} for the plane lower bound on $\tau$ to be attained.

\begin{proposition}\label{prop:isolated-large}
Let a log smooth completion of an integral homology plane have a plane model of reduced degree $d\ge\max(7,3m)$ for an integer $m\ge2$. Suppose the strict multiplicities at proper points are at most $m+1$, the first exceptional over every proper point of multiplicity $m+1$ is retained, and each point of the strict transform above such a point after its first blowup has multiplicity at most $m-1$. Then $\tau=3/d$ and $h^0(X,j(dK_X+3D))=1$ for $j\ge1$ on a completion dominating the model. In particular $H^0(X,d(2K_X+D))\ne0$.
\end{proposition}
\begin{proof}
Write $R_E=\nu_E(B)-m a_E$. If $s_E$ is the strict multiplicity at the center creating $E$, the recurrence is
\[
                R_E=s_E-m+\sum_{P\text{ exceptional parent of }E}R_P .
\]
Over a proper point of multiplicity at most $m$ all $R_E\le0$. Over a point of multiplicity $m+1$ the first exceptional has $R_E=1$. Every later center there has $s_E\le m-1$. In the induction at most one parent can be that first exceptional and all other parents have value at most zero. This proves $R_E\le0$ at every later exceptional, including satellites. Consequently $R_E\le b_E$ for every $E$. The class $dK_X+3D$ has plane degree zero and its prime-exceptional coefficients
\[
                  (d-3m)a_E+3(b_E-R_E)
\]
are nonnegative. Its unique effective representative and all multiples are therefore exceptional. Pushing forward $K_X+tD$ requires $t\ge3/d$ for pseudoeffectivity. Finally $d(2K_X+D)=2(dK_X+3D)+(d-6)D$.
\end{proof}

\subsection{Rational rulings at their fibre threshold}\label{sec:exact-ruling-threshold}
We give the dimension formula from \cite[Proposition~32.2]{Extended}.

\begin{proposition}\label{prop:arbitrary-ruling-index}
Suppose a rational ruling on a smooth complex integral homology plane has $N\ge6$ punctures. Write
\[
       p=N/\gcd(N,2),\qquad q=2/\gcd(N,2),\qquad r=\lfloor N/2\rfloor.
\]
There exists a relatively minimal ruled model $Y=\mathbb F_e$ on which the reduced horizontal boundary $H\sim N\Sigma+bF$ has proper multiplicity at most $r$. Let $k$ be the number of selected fibres in its reduced boundary image, and put $T=q(b+k)-p(e+2)$. On such a model there are $j$ selected fibres with a positive order requirement for the critical system, of which $\eta\in\{0,1\}$ have a half-integral requirement. Explicitly, for every $m\ge1$,
\begin{equation}\label{eq:critical-ruling-dimension}
 h^0(X,m(pK+qD))=
      \max\{0,1+m(T-j)+\eta\lfloor m/2\rfloor\}.
\end{equation}
In particular a positive multiple has a section if and only if $T\ge j$, and in that case $pK+qD$ itself has a section and $\tau=2/N$. For $N=5$ the corresponding result is given in \cite[Section~28]{Extended}.
\end{proposition}

\begin{proof}
Contract a smooth model of the completed rational ruling to a relatively minimal ruled surface over $\PP^1$. The base is rational since the surface is rational. At any point of horizontal multiplicity $h>N/2$, an elementary transformation lowers $H^2$ by $h^2-(N-h)^2>0$. On every such model,
\[
   K_Y\cdot H=-H^2/N-2N,\qquad 2p_a(H)-2=(1-1/N)H^2-2N.
\]
The arithmetic genus of the reduced horizontal divisor with $s$ rational components is at least $1-s$, by normalization. Thus these transformations terminate. A common boundary refinement dominates the resulting model: if the selected center has not been blown up by the current morphism, it has a unique preimage, lying on a horizontal boundary component, which can be blown up. Subsequent strict horizontal multiplicities are also at most $r$. Write $X$ for a refinement dominating $Y$. The dimensions for the original completion agree with those here. At a boundary blowup, if $s$ boundary branches pass through the center, the relative coefficient of $pK+qD$ is $p+q(1-s)\ge0$. Pushforward across these blowups therefore preserves the section spaces in every positive degree.

On $Y$ the critical adjoint is linearly equivalent to $TF$, since $qN=2p$. The strict fibre over a selected point $t$ starts with $(u,R,b_v)=(1,0,1)$. For any exceptional prime $E$ over $t$ use
\[
 u_E=\nu_E(F_t),\qquad R_E=p a_E-q\nu_E(H),\qquad b_E=\mathbf1_{E\subset D}.
\]
If the center has strict horizontal multiplicity $h$ and its one or two vertical parents have indices $i$, the blowup formulas give
\begin{equation}\label{eq:critical-parents}
                  u_E=\sum_i u_i,\qquad R_E=p-qh+\sum_i R_i.
\end{equation}
Here the relative canonical coefficient on the strict fibre is zero. Thus $R_E\ge0$ even over an unselected fibre. Such fibres impose no condition. For a selected fibre include its strict component in the following minimum:
\[
        \lambda_t=q-\min_{v\text{ over }t}\frac{R_v+q b_v}{u_v}.
\]
The strict fibre gives $\lambda_t\ge0$. A section on $Y$ is a binary form on the base. Pulling it back on $X$ shows that its required order at $t$ is $\lceil m\lambda_t\rceil$. Therefore the dimension is
\begin{equation}\label{eq:critical-rounding}
         \max\left\{0,1+mT-\sum_t\lceil m\lambda_t\rceil\right\}.
\end{equation}
This remains valid if $T<0$.

We determine which minima can lower the initial value $q$. For a new value smaller than both parental values (or smaller than its unique parent's value), it is necessary that
\begin{equation}\label{eq:critical-improvement}
            p-qh+q b_E < q\sum_i b_i .
\end{equation}
Indeed the reverse inequality gives at least the $u_i$-weighted mean of the parental ratios. A global minimum strictly below $q$ is first attained at a center satisfying \eqref{eq:critical-improvement}. This forces $h\ge r-1$. For every horizontal component $H_i$ of degree $d_i$ over the base, the new exceptional meets its strict transform with multiplicity $h_i$ in total, where $h_i$ is its multiplicity at the center. Intersection with the whole fibre gives $d_i\ge u_E h_i$ and $N\ge u_E h$. Equality in the last relation with $u_E>1$ would make every $d_i$ divisible by $u_E$. The $d_i$ are relatively prime: a primitive fibre pairs with the integral boundary basis, and all vertical pairings vanish. This also follows from the first row of the unimodular matrix below.

For even $N=2r$, $q=1$. At $h=r$ the weight of a new minimum is one. At $h=r-1$ it is at most two: the only additional possibility $r=3,u_E=3$ gives the excluded equality. Consequently $\lambda_t\in\{0,1/2,1\}$. If it is $1/2$, the first minimum has $u_E=2,h=r-1,R_E=1,b_E=0$. In fact $h=r$ at weight two is excluded, and \eqref{eq:critical-improvement} requires two retained weight-one parents with $R_i=0$. These cannot both be exceptional. In that case the younger was created on the older alone and had strict multiplicity $r$, since its $R$ is zero. The current multiplicity $r-1$ at their intersection is also proximate to the center creating the older exceptional. The two multiplicities would sum to more than $r$, contrary to the intersection of the strict horizontal curve with that older exceptional just after its creation. Thus the parents are the strict fibre and the first exceptional over a proper point of it. The two strict multiplicities along the fibre are $r,r-1$.

Write $m_0,m_1$ for their horizontal multiplicity vectors and $d=(d_i)$. Their componentwise difference is nonnegative, of sum one. The vector $v=m_0+m_1$ is at most $d$ by intersection along the strict fibre, and has sum $N-1$. Thus for unit vectors $e_j,e_l$,
\[
          v=d-e_j=2m_1+e_l,\qquad d\equiv e_j+e_l\pmod2 .
\]
The indices are different since $d$ is primitive. On the smooth model, quotient the Picard group by the retained strict exceptional classes. The pullbacks of $\Sigma,F$ and the omitted exceptional primes give a basis; the horizontal classes and selected fibres give another basis, since the boundary on $X$ is an integral basis. In the change-of-basis matrix the horizontal degree row is $(d,0)$, and the row of an omitted prime records its valuations on horizontals and selected fibres, up to sign. All rows are independent modulo every prime. The exceptional giving the half requirement has row $(e_l,0)$ modulo two, since its vertical weight is two. The two odd positions of $d$ are fixed. Two half requirements would either yield equal rows or two rows summing to $(d,0)$ modulo two. Both are impossible.

For odd $N=2r+1$, $q=2$ and every new residual has increment $p-qh\ge1$. Exceptional primes of weight one have $R\ge1$ and those of weight two have $R\ge2$: the first creation of a weight-two ancestor uses two weight-one parents, at least one exceptional. At $h\ge r-1$ a possible weight greater than two is limited to $(N,h,u_E)=(7,2,3)$ after excluding equalities. A new minimum there below two requires two parents by \eqref{eq:critical-improvement}, of weights one and two. The increment is three. If both parents are exceptional then $R_E\ge1+2+3=6$. Otherwise the strict fibre is the weight-one parent and a positive requirement forces $R=2$ on the weight-two parent. Its creation had to use the strict fibre and its first exceptional with residual one, and both strict multiplicities were three. The additional multiplicity two on the strict fibre would use $3+3+2>7$ intersections. This excludes weight three.

At weights one and two the possible positive costs are now $1$ and $1/2$. A half requires $u_E=2,R_E=3,b_E=0$. If its two parents had weight one, the strict fibre and its first exceptional would give an even residual (two odd increments). Two exceptional parents would give $R_E\ge1+2+1=4$: the younger was created on the older. Hence there is just one parent of weight two and residual two. As above, it came from the strict fibre and the first exceptional. All three strict multiplicities are $r$, the last one on the weight-two exceptional away from the other vertical components. The three multiplicity vectors are equal to some vector $v$, since component multiplicities cannot increase and their sum is constant. Following the strict fibre through the first two centers gives $d_i\ge2v_i$ for every $i$, with total difference one. Hence $d=2v+e_j$ for its uniquely determined odd position $j$. The omitted row has horizontal part $3v$ and even vertical entries. Every half would give the same row modulo two. Thus there is at most one in this case also.

If $j$ fibres have positive cost and $\eta$ of them have cost $1/2$, substitution in \eqref{eq:critical-rounding} gives \eqref{eq:critical-ruling-dimension}. A section in some degree implies $T\ge j-\eta/2$, and integrality gives $T\ge j$. Conversely this inequality gives a section in degree one. Intersection with a general rational fibre gives $\tau\ge2/N$, and the exhibited section gives the reverse inequality.
\end{proof}

\FloatBarrier
\section{The integral ample-model argument}\label{sec:integral-main}
This section incorporates the full main argument of the 19-page working version \cite{MainRecord}. The proof consists of the geometric reduction, the exact finite exclusions, and the supporting arguments in Appendices~\ref{app:m03}--\ref{app:m06}. The coverage argument is in Section~\ref{sec:graphs}. The accompanying verifiers check the finite calculations.
\subsection{From the ample model to disjoint punctured lines}\label{sec:red}
All surfaces are complex. A smooth affine integral homology plane $S$
is connected and has $H_i(S,\mathbb Z)=0$ for $i>0$. It
is rational. Affineness and rationality also follow from integral acyclicity for a smooth complex algebraic surface, by the results cited in \cite[Introduction]{Pelka}. For a smooth projective completion $(X_0,D_0)$ with
simple normal crossings (SNC) boundary, $D_0$ is a connected tree of
smooth rational curves giving an integral basis of $\operatorname{Pic}(X_0)$.
Indeed the relative homology sequence and duality give
$H_2(D_0,\mathbb Z)\simeq H_2(X_0,\mathbb Z)$ and $H_1(D_0,\mathbb Z)=0$,
as well as connectedness. Rationality identifies the classes with
the Picard lattice. In particular $\operatorname{Pic}(S)=0$ and
all units of $S$ are constant.

\begin{theorem}\label{main}
If $2K_{X_0}+D_0$ is big, the morphism to the ample model of
$(X_0,D_0/2)$ contracts no curve meeting $S$.
\end{theorem}
Theorem~\ref{main} is a computer-assisted assertion. Its proof
occupies Sections~\ref{sec:red}--\ref{sec:cert}. It uses no
result from the earlier finite calculations in the source package.

\subsubsection{Minimal resolution}
Assume bigness. By the log surface minimal model program and abundance
for klt surfaces \cite{Fujino}, the model map $\varphi:X_0\to Y$ is a birational
morphism with $B_Y=\varphi_*D_0$, $(Y,B_Y/2)$ klt,
$L=2K_Y+B_Y$ ample and $\mathbb Q$-Cartier, and
\[
           2K_{X_0}+D_0-\varphi^*L\ge0
                 \quad\text{exceptional}.
\]
Use compatible canonical divisors. Factor $\varphi$ as
$X_0\xrightarrow{\mu} T\xrightarrow{\tau}Y$, where $\tau$ is the
minimal resolution. Put $\Delta=\mu_*D_0$ and $K=K_T$.

Every exceptional fibre over a point meets $D_0$ by affineness.
Its image lies on $B_Y$, since the boundary is connected and at
least one component survives by generation of the Picard group.
The same reasoning applies to $\mu$ and $\Delta$.
On each exceptional block of $\tau$ let $M$ be the negative
intersection matrix, $b_i=M_{ii}-2$, and $v_i$ the intersection
with the strict transform of $B_Y$. The minimal resolution of a
klt surface singularity has a negative definite tree of smooth
rational curves of weights at least two. Writing $\tau^*L$ as
$2K$ plus the strict transform and coefficients $\beta$ on the
block gives
\[
 M\beta=v+2b,\qquad
 c^tMc=2-\sum v_i-\sum b_i-c^t(v+2b),\qquad c=\mathbf 1-\beta .
\]
The inverse has strictly positive entries and $v\ne0$. Pushing
effectivity down to $T$ shows every exceptional component occurs
in $\Delta$, with $0<\beta_i\le1$. Thus, including the surviving
components with coefficient one, we have
\begin{equation}\label{theta}
          \Theta=\tau^*L=2K+\sum_{i=1}^n\beta_i B_i,
          \qquad \Delta=\sum_{i=1}^n B_i .
\end{equation}
For $c\ne0$ the second identity forces $b=0$ and $\sum v_i=1$,
so the block has one ordinary transverse attachment. Near those
blocks $\Delta$ is SNC, and elsewhere the half-boundary pair on
$T$ is crepant over the klt pair. Thus $(T,\Delta/2)$ is klt.
Its curve singularities are simple by the double cover criterion.
Locally the double cover branched over the reduced curve is
Gorenstein klt, hence Du Val, giving the plane types $A,D,E$.

\subsubsection{Curves lost from the open surface}
Since $2K_{X_0}+D_0$ is big, $S$ is of log general type. We use
Gurjar--Miyanishi's exclusion of contractible curves
\cite{GM,Pe}. Every $\mu$-exceptional curve outside $D_0$ is
a smooth rational curve meeting $D_0$ in at least two distinct
points. The same holds for any further refinement obtained by
blowing up boundary points, using the strict transform of the curve.

Here are the local details of the count of exits. Refine over
a point $p\in\Delta$ to an SNC total transform of $\Delta$,
blowing up only on $D_0$ or its total transform. This is possible
because outside $D_0$ the exceptional locus of a morphism between
smooth surfaces is already SNC. The exceptional tree over $p$
has one marked end for each strict analytic branch of $\Delta$.
After removing the vertices outside the boundary, each remaining
connected piece has an exit to such a branch by connectedness
of the boundary. Two distinct boundary contacts of a removed
vertex therefore use distinct marked ends. An edge between two
removed vertices in $S$ would require at least four ends by
cutting that edge. There are at most three.

If a removed vertex had three contacts it would be the unique
trivalent vertex of the subtree joining the three ends. The
three branches in this case are smooth, with contact orders
$1,1,z$ for $z\ge1$. All three have coefficient one in
\eqref{theta}, since fractional blocks meet only simple points.
Blowing up the triple produces crepant coefficient
$1+1+1-2=1$ in the convention of \eqref{theta}. While two
branches remain together they meet the newest exceptional at a
triple, again with new coefficient one. The separating trivalent
vertex thus has coefficient one. Extra blowups only subdivide
the connecting subtree or add twigs. Effectivity of the original
discrepancy requires coefficient at most zero on a removed
vertex, a contradiction. We conclude that
\begin{equation}\label{open}
 U=T\setminus\Delta
   =S\setminus\coprod_{\alpha=1}^r E_\alpha^\circ,\qquad
 E_\alpha^\circ\simeq\mathbb C^*,\qquad e(U)=1 .
\end{equation}
Here all further blowups used for the argument preserve $S$.
Every fibre contracted by $\mu$ maps into $\Delta$, so the
display is an isomorphism of open surfaces.

On a common SNC refinement the boundary of $U$ is the original
boundary tree after refinements, with each closure $E_\alpha$
joining two points of the tree. It has first Betti number $r$.
On any other SNC completion, blowups add leaves or subdivide
edges. Thus the incidence graph of $\Delta$, with a vertex for
each multibranch point and an edge per analytic branch, has
first Betti number $r$ as well. Indeed the embedded exceptional
tree at each singularity connects its marked ends without adding
a cycle. All component normalizations are rational. Writing
$\rho$ for the Picard number gives
\[
              n=\rho(T)+r,\qquad K^2=10+r-n .
\]
The classes generate the Picard group integrally, with the
$r$ relations given by the divisors of functions $g_\alpha$
satisfying $\operatorname{div}_S(g_\alpha)=E_\alpha^\circ$.
This follows from the divisor sequence for $U$, factoriality
of $S$, and its constant units. A basis of relations remains
a basis of the radical of the boundary pairing modulo every
prime, since the ambient Picard pairing is unimodular.

\subsection{Orders on the cycles}\label{cycle}
We henceforth suppose $r\ge1$. We first prove that a single
omitted curve forces opposite orders without any hypothesis on
the genus of its pencil or on a rational two-form.

\begin{lemma}\label{two}
Let $g$ have the single smooth reduced zero
$E^\circ\simeq\mathbb C^*$ on $S$. On a log smooth
completion of $S\setminus E^\circ$, the unique boundary cycle
contains orders of both strict signs, with greatest common
divisor one.
\end{lemma}
\begin{proof}
Resolve $g$ over $\mathbb P^1$ on a genuine completion of $S$
with boundary tree $D$ and $D+E$ SNC. The proper fibres are
connected. In fact the intermediate curve of Stein factorization
is rational by rationality of the surface. The finite map from
that curve has just one point over infinity, since the image
of $S$ misses those points and $S$ has only constant units.
In an affine coordinate the intermediate function takes every
finite value for the same reason. A polynomial with just one
simple zero has degree one.

Each horizontal boundary component meets both connected full
fibres $F_0,F_\infty$. With two such components the cycle must
use both fibres, and three would give at least two cycles.
Suppose there is just one horizontal component $O$.
The multiplicities at infinity have gcd one. Otherwise a local
base parameter would have a holomorphic $p$-th root near the
fibre for some prime $p$. Indeed a plumbing neighbourhood
retracts to a tree of rational curves and is simply connected.
Local roots exist since all multiplicities are divisible by $p$,
and their ratios are locally constant roots of unity. A global
root separates a nearby complete fibre into $p$ nonempty pieces
by properness and the open mapping theorem. This contradicts
connectedness. The class $[F_\infty]$ is therefore primitive in
the integral basis $D$. By unimodularity the gcd of its pairings
with $D$ is one, so $O$ is a section.

A sole section cannot be on a cycle, since the rest of such a
cycle is vertical and would meet the section twice in the same
fibre. Thus the cycle containing $E$ lies in $F_0$. The section
meets another multiplicity-one component $C$ there. Let $m_i$
be fibre multiplicities and $M$ the negative intersection
matrix of $F_0$. The basis $D$ gives an integral class pairing
to one with $C$ and zero with all other members of $D$. Its
fibre degree is zero, so its expansion has no $O$ term and it
pairs to $-1$ with $E$ by $F_0\sim F_\infty$. Restricting the
expansion to $F_0$ and giving $E$ coefficient zero gives
\[
                       Mx=e_E-e_C,\qquad x\in\mathbb Z^{\#F_0}.
\]
Set $t_i=x_i/m_i$. Since $Mm=0$, summing the integers
$m_jx_i-m_ix_j=m_im_j(t_i-t_j)$ over incident edges gives
$m_i(Mx)_i$. The maximum of the $t_i$ occurs only at $E$.
Indeed a maximum away from $E$ propagates along the connected
graph $F_{0,\mathrm{red}}-E$ to $C$, where the sum is negative.
Deletion leaves it connected since $E$ has exactly two edges
and lies on the cycle. At $E$ the two positive integers must
sum to one, an impossibility.

Finally the order at $E$ is one. On a common refinement a cycle
edge subdivision inserts the sum of the endpoint orders.
This preserves the gcd and the occurrence of both signs in
both directions.
\end{proof}

For several disjoint curves each fundamental cycle through
$E_\alpha$ and the original tree has both signs for $g_\alpha$,
by forgetting the other curves. Every simple cycle uses some
$E_\alpha$, carrying the vector of orders $e_\alpha$.
Consequently no simple cycle can have all order vectors on a
single closed ray, including the zero ray. Otherwise on a common
refinement the cycle could use only one $E_\alpha$, contradicting
the preceding assertion. Moreover the space of relations modulo
any prime restricts injectively to the union of the cycles.
Vanishing there persists upon subdivision and would give
vanishing at every $E_\alpha$.

In particular we can omit a two-branch point with both branches
on the same global component. Its cycle has orders on one ray
by the total transform rule. The same applies to three branches
all on one component. We retain triples in which precisely two
branches coincide globally. All arguments about orders on a
singular boundary use the embedded resolution of that boundary.

\subsection{The adjoint and the exceptional chains}\label{sec:adjoint-num}
\subsubsection{Numerical identities}
Write
\[
 A=2K+\Delta,\quad a=h^0(A),\quad h=h^0(K+A),\quad
 G=p_a(\Delta),\quad V=\Theta^2.
\]
Weights are negatives of self-intersections.
The arithmetic genus $G$ of the connected reduced boundary
is at least $r$. We classify the exceptional blocks from the
equations of Section~\ref{sec:red}. In the fractional case
the whole block is a tree of weight two with a single transverse exit.
Among the simply laced finite Dynkin trees, a marked column
$M^{-1}v\le\mathbf 1$ is possible only for an end of an $A$
chain, the middle of $A_3$, or the long end of $D$ (up to
symmetry). This follows by the inverse Cartan diagonals
$i(l+1-i)/(l+1)$ on $A_l$, $1,\dots,l-2,l/4,l/4$ on
$D_l$ and diagonals greater than one on the $E$ diagrams.
The last two marked possibilities have two free leaves of
weight two at one vertex. Their rows agree modulo two,
giving a relation supported off the cycles, impossible
by Section~\ref{cycle}. A fractional chain of length
$b$ therefore has coefficients $b/(b+1),\ldots,1/(b+1)$
from the attachment to its free end. If $c=0$, internal
valence plus external contact at a vertex equals $2-b_i$.
Thus integral blocks are chains of type $[3,2^{q-1}]$ from
the free tip, or weight-two chains with one attachment at
each end, counting the two contacts together for length one.

Let $d_i=AB_i$, $p_i=p_a(B_i)$, $w_i=-B_i^2$ and
$m_i=\sum_{j\ne i}B_iB_j$. Then
\begin{equation}\label{eq:weight}
 w_i=d_i+4-4p_i-m_i.
\end{equation}
On a fractional block $d_i=-1$ at its tip and zero elsewhere.
Integral blocks have degree zero. Surviving curves have $d_i>0$.
If $f_i$ is the list of lengths of fractional chains at a survivor, then
\begin{equation}\label{eq:degrees}
 \theta_i=\Theta B_i=d_i-\sum_{b\in f_i}\frac1{b+1}>0,
 \qquad \phi=\sum_i\sum_{b\in f_i}\frac b{b+1}.
\end{equation}

The fractional support is SNC and meets the remaining
boundary transversely at smooth points. Kawamata--Viehweg
vanishing applies to $K+\lceil\Theta\rceil=K+A$, and to
$A=K+\Theta/2+\sum(1-\beta_i/2)B_i$ with the displayed
klt boundary. Consequently Riemann--Roch gives
\[
 AK=\Theta K=h-a,\qquad A^2=a+h-2,\qquad V=a+h-2+\phi .
\]
The correction follows by squaring $A-\Theta$, supported on
the fractional chains, where $K$ has degree zero.
Using $K^2=10+r-n$, adjunction for $\Delta$ gives
\begin{equation}\label{eq:rank}
 n+G=10+r+2a-h,\qquad
 A\Delta=3a-h-2,\qquad \Theta\Delta=3a-h-2+\phi .
\end{equation}

If $k$ components survive and there are $l$ fractional chains,
\[
  k\ge r+1,\qquad \sum_{i\text{ surviving}}d_i=3a-h-2+l.
\]
Indeed the exceptional classes are independent and $\rho(Y)\ge1$.
Hodge index gives
\begin{equation}\label{hodge}
 (a-h)^2\ge V(G+h-2a),\qquad \theta_i^2\ge -V w_i,
 \qquad K^2=G+h-2a .
\end{equation}
When $a=0$, positivity of $\Theta\Delta$ gives $V>2h$,
contradicting $K^2\ge h+1$ and \eqref{hodge}.
If $a=1$ and $h\ge2$, then $V>2(h-1)$ and $K^2\ge h-1$, again
impossible. If $a=h=1$, we would have $K\Theta=0$, $K^2\ge0$,
forcing $K\equiv0$ on a rational surface. Hence $a=1$ forces
$h=0$ and $\phi>1$.

\subsection{Changing coefficients on branch curves}\label{sec:change-coeff}
Let $\pi:X\to T$ be the minimal embedded resolution with
reduced total divisor $B$. This is an SNC rational boundary with graph genus $r$.
At successive centres the reduced total boundary has multiplicity
two or three. Its arithmetic genus drops by zero or one,
respectively, by adjunction after a blowup. Thus there are
$G-r$ centres of multiplicity three. Consequently
\[
 (K_X+B)^2=(K+\Delta)^2-(G-r)=a+r-2.
\]
Also $2K_X+B=\pi^*\Theta+R$ with $R\ge0$. Indeed the
crepant coefficient over a centre for $2K$ is the sum of the
coefficients with multiplicities minus two, always at most one.
Thus $K_X+B$ is big. On the strict transform of a surviving
component the divisor $2K_X+B$ is positive in degree, since
$R$ omits it. All other vertices have weight at least two
except the last exceptional fork over each nonnodal point,
which has weight one and valence three. Hence every vertex
of valence at most two has weight at least two, by
$(2K_X+B)C=-C^2+\operatorname{val}(C)-4$.
There must be a vertex of valence at least three, since a cycle
of these weights has negative semidefinite intersection matrix.
More generally each simple cycle has at least two distinct branch
vertices. Otherwise the remaining cycle string has weights at least
two. Its order vectors are nonnegative multiples of the single
branch vector, by the nonnegative inverse of the negative
intersection matrix of the string. This contradicts
Section~\ref{cycle}. Hence no link returns to the same branch.
The number of branches is at least $r+1$ since all other
vertices have negative definite intersection matrix.

\subsubsection{Simultaneous chain contraction}
Contract every string of vertices of valence at most two.
These are terminal twigs or links between branch vertices.
They are disjoint and negative definite. Here and below any
subcollection of such strings, or terminal substrings, can
also be contracted projectively. Indeed for their reduced
union $E$, add positive rational multiples of its components
to an ample divisor $H_0$ to get $P_0$ orthogonal to $E$,
using the nonnegative inverse of each negative intersection
matrix. For sufficiently divisible large $m$,
$mP_0-E-K_X$ is nef and big. Off $E$ it is ample plus
an effective sum supported on $E$, and on a component of
$E$ its degree is two minus its valence in $E$.
Kawamata--Viehweg vanishing makes restriction of $|mP_0|$
to $E$ surjective. A line bundle of multidegree zero on a
rational tree is trivial. Off $E$ the subsystem from $|mH_0|$
separates points, so Stein factorization gives the asserted
contraction to a normal projective surface.

Write $Y'$ for the result of contracting all strings and
$C_i$ for the remaining curves. Put $P=K_{Y'}+\sum C_i$,
and $M$ for the negative intersection matrix of the full graph
on $X$. Index the branch vertices by $I$ and the others by $J$.
Set $b_v=\operatorname{val}(v)-2$ and
\begin{align*}
 N&=M_{JJ}^{-1},& H&=M_{II}-M_{IJ}NM_{JI},\\
 L'&=b_I-M_{IJ}Nb_J,& q&=a+r-2+b_J^tNb_J .
\end{align*}
By orthogonal projection $H=-(C_i C_j)$, $L'_i=PC_i$,
$q=P^2$, and $b_J^tNb_J$ is the sum of inverse diagonal
entries at the free tips. Write $I_0^*$ for this sum.
A twig of determinant $p$ adds $-1/p$ to the branch entry of
$L'$ in addition to $b_i$, by the inverse corner formula.
A link of determinant $p$ contributes $1/p$ to $C_i C_j$,
including $p=1$ for a direct edge.

\begin{lemma}\label{lem:lower}
Suppose $q>0$ and let $0\le u_i\le1$ be rational numbers.
Put
\[
 p_0=u^tL',\qquad r_0=-\sum_{i<j}H_{ij}u_i u_j,
 \qquad D_u=P-\sum_i u_i C_i .
\]
If $q-p_0>0$ and $q-2p_0-u^tHu>0$, then
\begin{equation}\label{eq:orb}
              q-2p_0-u^tHu\le3(1-p_0+r_0).
\end{equation}
\end{lemma}
\begin{proof}
The pushforward $P$ is big and of positive square. The two
hypotheses are $PD_u>0$ and $D_u^2>0$. On pulling back to a
resolution, $D_u$ belongs to the same component of the positive
cone as $P$, hence is big by Riemann--Roch.

The marked quotient singularities are cyclic of order $p$
by the Hirzebruch--Jung description. Opposite end curvettes
have local intersection $1/p$, by the same corner formula.
On the local degree-$p$ uniformizing cover, unramified off the
origin, their pullbacks have intersection one by the projection
formula. They are smooth and transverse. For one curvette add
an auxiliary opposite one, meeting the exceptional curve at a
different point when the length is one. This proves log
canonicity and gives local orbifold values $u_i/p$ at a twig
and $u_i u_j/p$ at a link, by
\cite[Theorem 0.1 and Proposition 9.3.1]{Langer}.
A direct edge has the usual product value.
The complement contributes one. The punctured branch curves
give $\sum_i u_i(2-\operatorname{val}(i))$. Adding the twig
and link terms yields $1-p_0+r_0$. The formula extends to
coefficient zero by the same stratification.
Langer's inequality applies since a multiple of $D_u$ is
effective. This proves \eqref{eq:orb}.
\end{proof}

\subsubsection{Bounds usable before the graph is complete}
We record an auxiliary version, valid without a positivity assumption on $q$. Select disjoint terminal strings with weights at
least two and any subset of the final exceptional forks.
Contract just those strings and lower the selected forks by
$1/2$. The forks are disjoint since they come from different
points. Bigness follows before pushforward from
$2(K_X+B)=\pi^*\Theta+R+B$.
Apply the same orbifold computation, retaining all other
curves with coefficient one. Each selected fork contributes
$1/4$ to the left of the bound below. A selected string
with negative matrix $M_0$ of size $l$, ordered from its tip,
contributes
\[
 (M_0^{-1})_{11}
 +\begin{cases}
 -1/(2\det M_0)+(M_0^{-1})_{ll}/4,
             &\text{if attached to a selected fork},\\
 0,          &\text{otherwise}.
 \end{cases}
\]
Indeed the fork has $b_i=1$ and weight one, giving
$1/2-1/4$ before the string corrections. If the total
contribution is $I_0$, this gives
\begin{equation}\label{eq:cost}
                            a+r+I_0\le5.
\end{equation}
In particular, a bare tip of weight $w$ contributes $1/w$
or $3/(4w)$ if adjacent to a selected fork.

A fractional chain is a terminal string. Extending a string
can only increase the free-end inverse diagonal by the Schur
formula. Thus $\phi\le I_0^*$. With no change in coefficients
we get $q\le3$. Equality is impossible. At a branch vertex on
a cycle, at most $\operatorname{val}(i)-2$ twigs contribute
to $L'_i$, each subtracting at most $1/2$. Hence $L'_i>0$.
A small positive change at this one vertex in \eqref{eq:orb}
would give $3\ge q+u_iL'_i-u_i^2H_{ii}>3$. We obtain
\begin{equation}\label{strict}
             a+r\le4,\qquad \phi<5-a-r.
\end{equation}
If $r\ge3$ the only possibility is $a=1$, contradicting
$\phi>1$. For $r=2$ we have $a\le2$.

When $a=2$, \eqref{hodge} gives
$(h-2)^2\ge(h+\phi)(h+r-4)$ whenever $h+r\ge4$.
For $r=1$ this excludes $h>4$ and forces $\phi=0$ at $h=4$,
contradicting $\Theta\Delta>0$. For $r=2$ it excludes
$h>2$, and $h=2$ forces $K\equiv0$, again impossible.

\subsection{A short obstruction at three sections}
\label{sec:r14links3}
Suppose $r=1$. On the minimal embedded resolution use
$N=\# B$, $w_i=-B_i^2$, and in this section only write $d_i$
for valence, with parallel edges counted separately.
Let $b$ count branch vertices, $L$ count tips and $f$ count
nonnodal points on $T$.

\begin{theorem}
The rank-difference-one model cannot have $a=3$.
\end{theorem}
\begin{proof}
Assume $a=3$. Then $(K_X+B)^2=2$,
$\sum_i w_i=3N-9$ and $N\le16+2f$. Indeed $K_X^2=11-N$
and $(K_X+B)B=0$. The last bound follows from
$n+p_a(\Delta)=17-h$ and the fact that the number of
embedded blowups at each nonnodal point exceeds its local
genus contribution $\delta-\#\text{branches}+1$ by at most
two, while the incidence cycle contributes one further unit
to $p_a(\Delta)$.

\emph{Counting branches.}
The unicyclic graph satisfies
$\sum_{d_i\ge3}(d_i-2)=L$, so $L\ge b\ge2$.
Every branch vertex has weight at least $5-d_i$, except
possibly the $f$ final trivalent exceptional forks of weight
one. Indeed this is immediate for weight at least two, and
on a surviving strict transform it follows from the
positivity of $(2K_X+B)B_i$.
Thus $S=\sum_{\mathrm{tips}}w_i$ satisfies
\[
 S\le N-9+3L-b+f\le 7+3L-b+3f .
\]
Inequality \eqref{eq:cost} with the bare tips, first without and
then with the final forks, implies
\[
 L^2\le S,\qquad
 \frac f4+\frac{3L^2}{4S}\le1.
\]
In particular $f\le3$. If $b\ge4$, then $L\ge4$ and
$S\le3+3L+3f$. For $f\ge2$ the second inequality fails
already at $f=2,L=4$, and also for $f=3,L\ge4$.
For $f=0,1$ the first inequality leaves only $L=4,f=1$,
with $S\le18$. At most two tips meet the single fork. Weighted
Cauchy--Schwarz now gives the impossible estimate
\[
 1\ge \frac14+\frac{(2+\sqrt3)^2}{S}>1.
\]
Thus $2\le b\le3$.

\emph{The diagonal obstruction.}
Contract all terminal strings and links of valence-two
vertices. Write $H$ for the Schur complement in $M$,
$I=I_0^*$ for the sum of the inverse diagonals at the free tips
of the terminal strings, and $q=2+I$ for the square of
the pushed-down log canonical class. Then $0<I\le1$.
At each branch define
\[
 L_i'=d_i-2-\sum_{\text{twigs at }i}\frac1{p},
\]
with $p$ the determinant of the twig. Each summand $1/p$
is at most its twig's contribution to $I$. In fact
$L_i'>1-I$, since equality requires a trivalent vertex
carrying every twig. Such a vertex could have at most two
twigs, thus $L=b=2$, when each of the two branch vertices
lies on the cycle and has its own twig.

Suppose $H_{ii}\le0$. Choose a rational number
$1-I<p_0<\min(L_i',q/2)$ and lower the coefficient at
this one vertex by $u_i=p_0/L_i'$. The resulting log
class has positive square $q-2p_0-H_{ii}u_i^2$ and
positive intersection $q-p_0$ with the starting class.
The orbifold inequality yields
\[
                 3\ge q+p_0-H_{ii}u_i^2>3,
\]
since there is no self-link. Parallel links between distinct
vertices cause no correction when just one coefficient is
lowered. This proves $H_{ii}>0$ for every $i$.

On the other hand $H$ has inertia $(b-2,1,1)$ in the order
positive, negative, zero. Indeed the boundary spans the
Picard group with exactly one relation, and all contracted
strings have positive definite negative intersection matrices.
When $b=2$ this is immediately impossible. When $b=3$ the
form modulo its radical has signature $(1,1)$. Among three
vectors of positive norm two belong to the same component
of the positive cone, giving strictly positive mutual pairing.
All off-diagonal entries of $H$ are nonpositive, a contradiction.
\end{proof}

\subsection{An eigenspace inequality for dyadic covers}\label{cover}
For this section assume $r=1$ and use $g$ from
Lemma~\ref{two}. On the embedded resolution write
$D_g=\operatorname{div}_X(g)=\sum v_i C_i$, where $C_i$ are
the components of $B$. Orders may have either sign.
\begin{theorem}\label{rrtest}
For $m=2^s$, $0<j<m$ and $t=j/m$, put
$e_t=\chi(\mathcal O_X(\lfloor tD_g\rfloor))$. Then
\[
                    e_t\ge0,\qquad e_t+e_{1-t}\le1.
\]
\end{theorem}
\begin{proof}
Consider the smooth affine surface $S_m=\{z^m=g\}$ over $S$.
The branch curve $E^\circ$ is smooth and reduced. The complement
$U$ has $H_1(U,\mathbb Z)=\mathbb Z$ generated by a meridian
$\delta$, by the Thom sequence and acyclicity of $S$.
The map to $\mathbb Z$ induced by $g$ splits on $\delta$.
Writing $\Pi$ for its kernel on fundamental groups we have
$\pi_1(U)=\Pi\rtimes\langle\delta\rangle$.
Let $T_0$ act by conjugation on $W=H_1(\Pi,\mathbb F_2)$.
The abelianization just computed implies
$(T_0-1)W=W$. For the connected unramified cover of $U$
the group is $\Pi\rtimes\langle\delta^m\rangle$ and
$T_0^m-1=(T_0-1)^m$ is again surjective. Its mod-two first
homology is generated by the lifted meridian $\delta^m$,
which bounds after filling in the ramification curve.
Thus $H_1(S_m,\mathbb F_2)=0$, and $H^1(S_m,\mathbb C)=0$.

A smooth affine complex surface has the homotopy type of a CW
complex of real dimension at most two by Andreotti--Frankel.
Each nontrivial deck character occurs in $H^2(S_m,\mathbb C)$
with multiplicity one. Indeed the Euler representation on the
unramified part is $e(U)=1$ copy of the regular representation
by lifting cells from a finite CW model. The Thom terms from the
removed curve have trivial action because the deck group fixes it
pointwise and preserves the normal orientation. Only degree two
can contribute to a nontrivial character.

Normalize $X$ in the extension. Take a smooth equivariant
projective completion of $S_m$ and resolve the rational map from it
to this normalization by point blowups, obtaining $X_m$.
This can be done equivariantly by resolving whole orbits of
indeterminacy points. Thus $X_m$ contains an open set isomorphic
to $S_m$ minus finitely many points. Removing these points
changes neither $H^1$ nor $H^2$.

Locally on $X$ the equation is a root of a monomial in two SNC
parameters times a unit. After extracting the unit analytically,
normalization is locally a disjoint union of toric surface
charts, with at worst cyclic quotient singularities. These
are rational. For a function $f z^j$, nonnegative valuation in
codimension one means
$\operatorname{div}(f)+\lfloor jD_g/m\rfloor\ge0$.
Normality, finite pushforward and rational singularities therefore
identify the $j$-character of $H^i(X_m,\mathcal O_{X_m})$
with $H^i(X,\mathcal O_X(\lfloor jD_g/m\rfloor))$.
The projective $H^1$ injects into that of the open set and vanishes.
Since global functions are constant, $e_t$ is the dimension of
the $j$-character of $H^{0,2}(X_m)$.

The kernel of restriction in degree two is spanned by boundary
divisor classes, by cohomology with supports in degree two.
It has type $(1,1)$. Hence the direct sum of types $(0,2)$ and
$(2,0)$ injects. In the $j$-character these dimensions are
$e_t$ and $e_{1-t}$ by conjugation. Their sum is at most one.
\end{proof}
With $w_i=-C_i^2$ and $x_i=\lfloor tv_i\rfloor$, Riemann--Roch
now gives the exact integer test
\begin{equation}\label{chi}
 e_t=1+\tfrac12\sum_i x_i
       \left(\sum_{j\sim i} x_j-w_i x_i-w_i+2\right).
\end{equation}
Each edge is counted with its multiplicity. The test is invariant
under changing the generator to its inverse, which interchanges
the two characters up to a principal divisor.

\subsection*{A witness that first appears at denominator 128}
For a concrete check take record \texttt{1.0.166.1} of the
trace, numbering vertices from zero. The weight vector, kernel
generator and unordered edges of its resolution are
\[
\begin{aligned}
 w&=(2,3,3,2,2,2,2,2,3,3,1,1,2),\\
 v&=(-20,2,24,-15,-10,-5,1,12,-9,8,-27,52,26),\\
 \mathcal E&=\{(1,0),(3,0),(4,3),(5,4),(6,1),(7,2),(9,2),\\
 &\hspace{24pt}(10,8),(10,0),(10,1),(11,1),(11,2),(12,11)\}.
\end{aligned}
\]
At $t=23/128$ and $1-t=105/128$ the two rounded columns are
\[
\begin{aligned}
 &(-4,0,4,-3,-2,-1,0,2,-2,1,-5,9,4),\\
 &(-17,1,19,-13,-9,-5,0,9,-8,6,-23,42,21).
\end{aligned}
\]
Both divisors have square $-1$ and canonical degree $-1$.
Thus each Euler characteristic is one. Their sum exceeds the
single dimension available in Theorem~\ref{rrtest}.

\subsubsection{What survives with rational homology}
The covering obstruction admits a version independent of the
order of the torsion. It applies even if a reduced equation
for the missing curve is unavailable.

\begin{proposition}\label{goodprimes}
Let $S'$ be a smooth affine complex $\mathbb Q$-homology plane
and $E'\simeq\mathbb C^*$ a smooth closed curve in it.
Suppose $\operatorname{div}_{S'} f=dE'$ with $d>0$.
On any smooth projective SNC completion of $S'\setminus E'$
write $D_f=\operatorname{div}(f)$ and use the Euler
characteristics of Theorem~\ref{rrtest} with $D_f$.
Both inequalities hold at $j/p^s$ in $(0,1)$ for every prime
$p\nmid d$ for which $S'$ is $\mathbb F_p$-acyclic.
They therefore hold on every open interval of constancy of
the two rounded divisors.
\end{proposition}
\begin{proof}
Put $U'=S'\setminus E'$. By the Thom sequence its first
homology over $\mathbb F_p$ is one-dimensional and a positive
meridian maps to $d$ under the winding homomorphism induced
by $f$. If the image on fundamental groups is $b\mathbb Z$,
then $b\mid d$. Divide by $b$ to obtain a split surjection
to $\mathbb Z$. With the notation of Theorem~\ref{rrtest}
over $\mathbb F_p$, the coinvariants of $W$ vanish.
For $m=p^s$ the subgroup for the root cover is the inverse
image of $m\mathbb Z$ since $p\nmid b$. Its first homology
over $\mathbb F_p$ has dimension one by
$T_0^m-1=(T_0-1)^m$. The lifted $m$-fold meridian spans it,
as its coordinate in $m\mathbb Z$ relative to the generator
$m$ is $d/b$, a unit modulo $p$.

In the normalization above $S'$, the local model along $E'$
is the normalization of $z^m=x^d$ times a smooth parameter,
after a local unit is removed. Since $\gcd(m,d)=1$ it is smooth,
totally ramified and kills the lifted meridian. This gives
the same vanishing of first cohomology as before. The remaining
Euler representation and projective Hodge argument applies
verbatim since $e(U')=1$. Only finitely many primes are
excluded by finite generation of integral homology and the
universal coefficient theorem. The allowed fractions are dense,
which proves the interval statement.
\end{proof}

In particular, the interval test is unchanged if all principal
orders are multiplied by an integer $b>0$. On writing $bt=k+s$
with $0<s<1$, the first rounded divisor changes from that
at $s$ by $kD_f$ and its partner changes from that at $1-s$
by $(b-k-1)D_f$. These are principal changes. A failing open
interval is thus preserved in both directions.

For the 906 records passing the integral cycle and lattice tests,
\texttt{chambers.py} partitions $(0,1/2)$ at the fractions
$i/|v_j|$ for nonzero orders and checks midpoints until the
first violation. Exactly the same 895 records fail on open
intervals. In the example above the pair is $(1,1)$ throughout
$(9/52,5/27)$. Thus these violations persist for arbitrary
positive multiples of the exhibited orders. This does not make
the input list exhaustive in the rational homology setting.

\subsection{Exhausting the incidence graphs}\label{sec:graphs}
Only $a=1,2$ and $r=1,2$ remain. Each fractional chain
contributes at least $1/2$ to $\phi$. Thus \eqref{strict} and
the sum of surviving degrees give the following ranges.
\[
\begin{array}{cc|c|cc}
r&a&h&l\text{ at most}&k\text{ at most}\\\hline
1&1&0&5&6\\
1&2&0,1,2,3&3&7-h\\
2&1&0&3&4\\
2&2&0,1&1&5-h
\end{array}
\]
All counts in this and the next section count records. Repeated
isomorphism types after decoration are allowed.

\subsubsection{Incidence before decorations}
Suppress the terminal chains. An integral two-ended chain
meeting two distinct survivors at ordinary contacts represents
a two-vertex edge. At a multibranch point use one edge with
two or three entries, counting analytic branches. Some local
pieces involving exceptional curves are decorations rather
than edges, detailed below. An ordinary return to the very
same survivor, including a two-ended chain attached to it at
different points, would give a cycle with all order vectors on
one ray. For a chain this follows by solving the chain system
with nonnegative inverse. This also rules out a triple with
two branches on the same survivor and the third on a single
weight-two block having both contacts there. Such a block
has the same order vector as that survivor. A triple of
surviving branches with two equal entries and one distinct
entry is retained.

Thus for $m$ edges on $k$ survivors we need connected incidence
graphs with
\[
       \sum_e(|e|-1)=k-1+r,\qquad
       \#\{\text{three-entry edges}\}=k-1+r-m .
\]
For $r=1$ remove one incidence on the cycle from a triple if
possible, keeping two distinct entries. For a doubled entry
remove one of its occurrences. Otherwise remove a two-entry
cycle edge. This gives an incidence tree. Every such tree
can be built from one vertex by attaching one or two leaves
on a new edge, by reversing deletion of a furthest edge.
The program adds back all possibilities. Rooted trees are
identified by sorted lists of child groups. The unicyclic
bipartite graph is coded by its cyclic list of vertex types
and rooted decorations up to rotation and reversal.
For $r=2$ the smaller ranges allow all multisets of pairs and
triples and every permutation of the vertex set.
The resulting numbers are
\[
 \begin{array}{c|rrrrrr}
 k&2&3&4&5&6&7\\\hline
 r=1&2&5&17&51&173&567\\
 r=2& &15&66&300&&
 \end{array}
\]
For each core distribute fractional lengths and positive degrees,
ordering the pairs of degree and list only when the transposition
of the two vertices preserves the entire edge multiset.

\subsubsection{The local list}
At a singularity let $z$ equal the delta invariant minus the
number of branches plus one. It contributes to $G-r$. A piece
using $b$ additional integral exceptional vertices thus spends
$z+b$ from the total
\begin{equation}\label{spend}
        10+2a-h-k-\sum_i\sum_{x\in f_i}x .
\end{equation}
The following costs are lower bounds in \eqref{eq:cost}, in
addition to $\phi$. Unspecified analytic branches are smooth.
All lengths are positive unless the empty link is specified.
\begin{enumerate}
\item At a single survivor take an arbitrary multiset of
integral tails of length $b$ and cost $b/(2b+1)$, and
unibranch defects of genus $z\ge1$ and cost $7/8$.
Also allowed is one weight-two exceptional meeting this
survivor at one point with contact two and intrinsic survivor
genus $z-1\ge0$, of cost $5/8$. A two-vertex exceptional
chain can meet the survivor at the common node of the chain,
an ordinary triple with $z=1$ and cost $1/4$. These last
pieces too may be repeated at different points.
\item A two-entry edge may be a node or an ordinary chain
of weight two, with $z=0$. Other options are a tangency of
order $z+1\ge2$, or a transverse branch meeting a cusp of
genus $z-1\ge1$ with intersection two, both costing $5/8$.
Type $E_7$ has intersection three with an ordinary cusp,
$z=3$ and cost $1/2$. A single weight-two exceptional
through both survivors can instead meet each with contact
one while they meet each other with contact $z\ge1$.
Its cost is $1/4$.
\item A three-entry edge has local intersections $1,1,z$
with $z\ge1$, cost $1/4$. Choose all possible transverse
branches. Add any internal pairwise contact on the same
component to its arithmetic genus.
\end{enumerate}
This is exhaustive by the simple plane curve list and the
external contacts of the exceptional chains. With two contacts
at one point and length at least two, both ends must occur
there. Nonadjacent members cannot meet, leaving length two
and the ordinary triple above. A one-contact tip or a
fractional block uses a smooth simple attachment. The terminal
chains in these charges are disjoint. Ordinary unmarked
survivors with $p_i=0$, $m_i=1$ and no fractional tail are
also charged $1/(d_i+3)$ as single tips. Their unique contact
is ordinary.

Two terminal blocks at one survivor must have coprime
determinants. A common prime gives a nonzero kernel vector on
each chain modulo that prime, with nonzero attaching coordinate
by the recurrence. A combination cancels at the survivor and
is supported off the cycles, contrary to Section~\ref{cycle}.
This applies to the determinants $b+1$ and $2b+1$ of fractional
and integral tails of length $b$.

\subsubsection{Embedded resolution data}
For reproducibility we specify the local replacements. Each
nonnodal singularity contributes a final trivalent fork of
weight one. Strings below are listed from the fork outward.
A leg ending on a strict transform is a connecting string.
Their descriptions follow by successive point blowups, adding
one to each old exceptional weight at a centre, and the
square of the total local multiplicity to a strict weight.
\begin{itemize}
\item At a triple $1,1,z$, connect the transverse branch
through $[2^{z-1}]$ and the other two directly. The strict
increments are $1,z,z$. Repeated global branches require
adding twice their shared contact as well.
\item For a contact $s\ge2$ between smooth branches add a
free string $[2^{s-1}]$, with both strict increments $s$.
\item A cusp $A_{2j}$ contributes $[2]$ and $[3,2^{j-1}]$
and strict increment $4j+2$. With a transverse extra branch
continue the latter string to that branch, of increment one.
At $E_7$ the free leg is $[3]$, the connecting leg to the
smooth branch is $[2]$, and increments are six on the cusp
and two on the smooth branch.
\item The unibranch types $E_6,E_8$ have free strings
$[4],[2,2]$ and $[3],[2,3]$, with increments $12,15$
respectively. They are tried in addition to $A_{2j}$ for
$j=3,4$.
\end{itemize}
These strings give the stated costs by taking the fork with
its free legs, or just a bare tip when that suffices. For
instance a weight-two tip together with its fork costs
$3/8+1/4$, and at $A_2$ the additional weight-three tip gives
$7/8$. The resolution also verifies the blowup count used at
three sections. In each case the number of new vertices is
at most $z+2$. The principal orders pull back by addition with
multiplicity at every centre. The program checks the resulting
kernel equation on the whole resolved graph.

\subsubsection{Lattice filters}
Let $M=-(B_iB_j)$ on $T$, $b_i=2p_i-2+M_{ii}$ and
\[
                 \widehat M=\begin{pmatrix}M&b\\
                      b^t&n-10-r\end{pmatrix}.
\]
The last row and column use $-K$ in the negative pairing.
Both matrices have rank $n-r$. We test the vanishing of their
determinants, also after deleting the same one survivor when
$r=2$. There exists a nonsingular principal matrix obtained
by deleting $r$ survivors from $M$, since the exceptional
classes are independent. Its bordered determinant must vanish.
Use also \eqref{hodge}, positivity and the cost bounds. The
first determinant is prefiltered modulo $1009$ by the Schur
complement on the survivors. The small chain determinants are
invertible modulo this prime. For a chain of length $b$
the diagonal correction is $b/(b+1)$ for weight two and
$(2b-1)/(2b+1)$ for an integral tail, with the corner
$1/(b+1)$ for a two-ended weight-two chain.

When $r=1$, let $v$ be a primitive integral null vector.
Unimodularity of the lattice generated by the boundary implies
$\operatorname{adj}(M)=-vv^t$, by passing to a basis completing
$v$. One nonzero coordinate suffices to check it by a minor.
We then resolve all allowed types separately, imposing
Lemma~\ref{two}. No pencil degree or genus filter is applied.

\subsection{The remaining positive rank differences}\label{sec:cert}
Here is the result of the integer and rational tests. A
lattice record at rank difference one passes the primitive
minor test. A resolved record includes all analytic choices
before the cycle test. The last three columns partition the
records passing the cycle test.
\begin{center}
\small
\begin{tabular}{@{}ccrrrrrrr@{}}
\toprule
$a$&$h$&Generated&Lattice&Resolved&Cycle&Dyadic&Adjunction&Orbifold\\
\midrule
1&0&679&436&456&331&323&6&2\\
2&0&4277&982&1005&562&559&1&2\\
2&1&605&97&97&5&5&0&0\\
2&2&69&31&31&8&8&0&0\\
2&3&0&0&0&0&0&0&0\\
\midrule
&&5630&1546&1589&906&895&7&4\\
\bottomrule
\end{tabular}
\end{center}
We use only the dyadic parameters of denominator at most $256$
in Theorem~\ref{rrtest}. The largest first witness denominator
is $128$. The residual adjunction test is particularly short.

\begin{lemma}
There is no irreducible component $C$ on $T$ satisfying
$p_a(C)=1$, $C^2=K^2+1$ and $\Theta C=a-h$.
\end{lemma}
\begin{proof}
Rationality and the adjunction sequence yield
$h^0(K+C)=h^0(\omega_C)=1$. But $\Theta(K+C)=0$, so the
effective divisor is entirely exceptional for $\tau$. All
exceptional components have nonnegative canonical degree,
whereas $K(K+C)=K^2-C^2=-1$.
\end{proof}

For $r=2$ we have three generated records at $(a,h)=(1,0)$,
five at $(2,0)$ and none at $(2,1)$. We apply the orbifold
inequality directly to all eight. There is no need for any
cyclic cover or maximal minor test in this case.

\subsubsection{Explicit orbifold witnesses}
Order branch vertices by increasing resolved index. At rank
difference one the two nontrivial vectors, for $q=7/3,8/3$
respectively, are
\[
 (1/10,2/5,1/8,4/5,1),\qquad
 (3/14,1/7,13/56,1,1).
\]
At rank difference two it suffices to lower a single
coefficient by $1/2$ in each row with $q\le3$. The vertices
are numbered $1,0,8$ for $q=35/12,5/2,11/4$ respectively
in the full resolved graph, starting at zero. Use $u=0$ for
$q>3$. The last column is $D_u^2-3(1-p_0+r_0)$.
\begin{center}
\begin{tabular}{@{}cccrrr@{}}
\toprule
$r$&Count&$q$&$PD_u$&$D_u^2$&Excess\\
\midrule
1&1&$7/3$&$13/15$&$23/96$&$29/2400$\\
1&1&$8/3$&$8/7$&$8851/23520$&$10729/23520$\\
1&1&$91/30$&$91/30$&$91/30$&$1/30$\\
1&1&$199/60$&$199/60$&$199/60$&$19/60$\\
2&1&$35/12$&$13/6$&$31/24$&$13/24$\\
2&1&$5/2$&$5/3$&$25/24$&$13/24$\\
2&1&$19/6$&$19/6$&$19/6$&$1/6$\\
2&1&$11/4$&$19/8$&$97/48$&$7/48$\\
2&4&$23/6$&$23/6$&$23/6$&$5/6$\\
\bottomrule
\end{tabular}
\end{center}
Every excess is positive, contradicting \eqref{eq:orb}.
This completes the proof of Theorem~\ref{main}.

\begin{remark}
The proof of the positive rank exclusion starting at \eqref{open}
also applies directly to the model \eqref{theta} with all the
stated minimal resolution and klt conditions. In this formulation
it uses neither the original discrepancy nor a separated polar
decomposition. The integer maximum argument in Lemma~\ref{two}
is what permits this strengthening.
\end{remark}

\subsection{The tree case and the integrated supporting proofs}\label{sec:tree}
Return to the original ample model under the assumption of
bigness. By Theorem~\ref{main} the rank difference is zero.
We distinguish the following two earlier inputs from the new
calculation.
\begin{enumerate}[label=(\Alph*)]
\item The one-section bound in Theorem~\ref{m03:thm:one} on a
rational completion with integral Picard basis and klt
half-boundary ample model gives $a=1$. The proof in Appendix~\ref{app:m03} includes the separate exclusions of $a=2,3,4$.
\item We use six specific geometric impossibilities of
Sections~\ref{m04:sec:six} and~\ref{m04:sec:ell} and the final plane quintic calculation of Theorem~\ref{m05:thm:r11-quintic}. We apply those arguments to
explicitly matched configurations. No general deduction of
mixed signs, global canonical generator, or classification of
separated models is needed.
\end{enumerate}
The hypotheses of (A) follow from Section~\ref{sec:red} and
\eqref{open} with $r=0$. In particular the boundary on $T$
has integral basis and a tree incidence graph. We give
a direct exhaustion for $a=1$ under just these model conditions.

\subsubsection{Bounds and enumeration}
Use the formulas of Sections~\ref{sec:adjoint-num}, \ref{sec:change-coeff} and~\ref{sec:graphs} with $r=0$ and
the following changes. In the absence of a radical the tail
coprimality test is immediate from unimodularity. The coefficients
of $K$ in the boundary basis are integers. At least one surviving
coefficient is negative. Otherwise on an exceptional block
the coefficient vector is $M^{-1}(v_K-b)$, where $v_K$ collects
the outside coefficients with their contact multiplicities.
This is at least $-M^{-1}b\ge-\beta/2$, hence nonnegative by
integrality. This would make $K$ effective. At a negative survivor
the coefficient of $\Theta$ is negative too, so another survivor
is required by $\Theta^2>0$. Proportionality of $K$ and $\Theta$
would have positive ratio and make $K$ big. Therefore Hodge
index in \eqref{hodge} is strict for $K$.
Now $V>2h-2$ follows from $\Theta\Delta>0$, and $K^2\ge h-2$.
For $h\ge3$ this contradicts
$(h-1)^2\le 2(h-1)(h-2)$. Thus $0\le h\le2$.
Also $k+l\le n\le12-h$ and $k\le1-h+l$ give $2\le k\le6$.

The graph is a tree, so all genuine edge entries are distinct.
The same local list applies, with $G$ starting at zero.
On the embedded resolution $(K_X+B)^2=a-2=-1$.
Use $a+I_0\le5$ from the partial contraction calculation,
and only the weak bound $\phi\le4$. For the full contraction
$q=-1+b_J^tM_{JJ}^{-1}b_J$, and we check $q>0$ whenever we
use Lemma~\ref{lem:lower}. The proof there is unchanged.
The boundary has a branch vertex since otherwise it is a
chain of weights at least two. We impose $\det M=-1$ and
$\det\widehat M=0$ on $T$.

The program \texttt{zero.cpp} gives 114 records at $h=0$
and none at $h=1,2$. For this section number records from
zero in increasing order of $k$ and then in emission order.
Use $C_i$ for the original component $B_i$ on $T$.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Test & Records excluded\\
\midrule
Integral class with square and canonical degree $-1$ & 79\\
Rational orbifold vector & 5\\
Matched configurations of \cite{Mixed} & 7\\
Plane quintic of \cite{Zeros} & 1\\
Plane curves on a cuspidal anticanonical model & 22\\
\bottomrule
\end{tabular}
\end{center}
For the first test the supplied class $J$ has
$J^2=KJ=-1$ and $\Theta J=0$. Since $\Theta(K-J)=-1$,
Riemann--Roch forces an effective representative. Its support
is exceptional, contradicting $KJ=-1$. The 79 witnesses include
32 transported from \cite{Mixed}. For the five orbifold records
all local variants have an exact witness as in
Section~\ref{sec:cert}.

\subsubsection{Identification of the imported configurations}
The actual identification of the seven records is
\[
\begin{array}{c|rrrrrrr}
 \text{record here}&23&24&33&86&96&112&113\\
 \text{record of \cite{Mixed}}&20&21&22&29&29&28&31 .
\end{array}
\]
The permutations in \texttt{tree.txt} send the current indices
to those of the earlier table. The verifier compares the entire
intersection matrix, arithmetic genera and $\Theta$-degrees.
In these seven records the incidence tree makes each triangle
an ordinary triple. The only singular component, when present,
has a single ordinary cusp away from the other contacts.
Record 113 has a tangency of order two between smooth curves.
Thus these are precisely the six geometric cases of
\cite{Mixed}, including their analytic markings. The arguments
begin with the contraction of the indicated $(-1)$-curve and
use the displayed configurations on the rational surface.

For record 28 the notation of the last quintic argument of
\cite{Zeros} is obtained by setting
\[
   (X,E,V,W,u,B_1,B_2,B_3,B_4)=
   (C_0,C_7,C_3,C_8,C_1,C_6,C_5,C_2,C_4).
\]
In particular $K=-2X-E-V-W$, the three curves $E,X,u$ have
an ordinary triple, $u^2=5$ and $u$ has a separate $A_4$ cusp.
The four-vertex chain meets $u$ at $B_3$. These are the
starting data of the proof in
\texttt{sections/quintic.tex} of that manuscript. The successive
contractions of $X,V,W$ lead to the cuspidal anticanonical
curve of degree four there, and then to the excluded quintic.

\subsection{Twenty-two cases with a cuspidal anticanonical curve}\label{sec:tree-cubics}
The two lists of row labels used in this subsection are
\[
\begin{array}{c|l}
 \mathrm{I}&38,\ 51,\ 52,\ 81,\ 83,\ 106,\ 107,\ 108,\ 109,\ 110,\ 111\\
 \mathrm{II}&17,\ 20,\ 21,\ 39,\ 40,\ 41,\ 42,\ 45,\ 46,\ 47,\ 48 .
\end{array}
\]
Number the $n$ components from zero. In all cases the component
$Q$ of index zero (index two in rows $110,111$) is an ordinary
cuspidal curve of arithmetic genus one with $Q=-K$ and
$Q^2=10-n=1$ or $2$. In particular $Q$ is nef.
In list I all remaining components are smooth rational curves.
Apart from the $(-2)$-curves there is either a single curve
$F=C_1$ of square zero or a pair $A,B$ of $(-1)$-curves.
In the latter case both meet $Q$ at the same smooth point.
In list II the only other component besides the $(-2)$-curves
is another ordinary cuspidal curve $C_1$ of arithmetic genus
one with $C_1^2=C_1 Q=e=11-n$. In particular $C_1$ is nef.
Define $\lambda$ on the boundary basis to be one on the
component or components other than $Q$ and the $(-2)$-curves,
and zero elsewhere.

Since $\operatorname{Pic}^0(Q)\simeq\mathbb G_a$, there is
a unique line bundle $\sigma$ of degree one on $Q$ with
$\sigma^{\otimes Q^2}=\mathcal O_Q(Q)$. Consider
\[
  \delta(v)=\mathcal O_Q(v)\otimes\sigma^{-vQ}
    \in\operatorname{Pic}^0(Q).
\]
Since the marked $(-2)$-curves miss $Q$ and $A,B$ have the
same restriction, $\delta(v)=\lambda(v)\eta$ for a fixed $\eta$.
A root means a class $r$ with $r^2=-2$ and $Qr=0$.
If $\delta(r)=0$, at least one of $r,-r$ is effective.
Indeed, assuming $-r$ is not effective, the divisor $K+r$
has zero second cohomology by duality, zero sections by its
negative $Q$-degree and Euler characteristic zero. Thus the
constant section on $Q$ lifts to $\mathcal O_T(r)$.

The file \texttt{cubics.py} verifies the following facts.
For each row we specify a basis $H,E_1,\ldots,E_{n-1}$,
encoded by its intersections with the ordered boundary.
The Gram matrix is $\operatorname{diag}(1,-1,\ldots,-1)$
and $Q=3H-\sum E_i$. Up to sign all roots are
\[
 E_i-E_j,\quad H-\sum_{i\in I_3}E_i,\quad
 2H-\sum_{i\in I_6}E_i,\quad 3H-\sum E_i-E_j ,
\]
where $|I_b|=b$ and the last type occurs only for $n=9$. Indeed for $r=dH-\sum m_i E_i$ one has
$\sum m_i=3d$, $\sum m_i^2=d^2+2$. Taking $d\ge0$, Cauchy's
inequality gives $d\le4$. For $d=4$ the minimum sum of
squares with sum twelve is at least twenty, impossible. For $d=1,2$
all entries are zeros and ones, and for $d=3$ precisely one
entry is two and seven are ones. The case $d=0$ is immediate.
The verifier makes two checks for each row.
\begin{enumerate}
\item A root $r$ is found for which neither sign can be
effective. Either $\Theta r=0$ with a nonzero coefficient
on a surviving component, or, in list II, $(\Theta r)(C_1r)<0$.
Indeed, every effective divisor orthogonal to $\Theta$ is
supported on $\tau$-exceptional components, and the two
divisors in the second test are nef. Thus $\eta\ne0$.
\item Every root with $\lambda(r)=0$ and $Hr<0$ has only
nonpositive boundary coefficients.
\end{enumerate}
These tests show $H$ is nef. Curves of nonnegative square
pair positively with $H$ by the positive cone and $HQ=3$.
By adjunction a negative curve is either a $(-1)$-curve or
a $(-2)$-curve disjoint from $Q$. In the first case write
its class as $dH-\sum m_iE_i$. Then
$(3d-1)^2\le8(d^2+1)$, so the only possible negative
degree is $-1$. This would give $\sum m_i=-4$ and
$\sum m_i^2=2$, impossible. In the second case
$\lambda(r)=0$ since $\mathbb G_a$ has no torsion. The second
check excludes negative $H$-degree by intersection with an
ample class.

Riemann--Roch gives $h^0(H)\ge3$. Write $H=M+Z$ for the
moving and fixed parts. Then $HM=1$ by nefness and Hodge
index, since $M^2\ge0$ and $M$ is nonzero. The moving system
cannot be composed with a pencil, since after resolving its
base points the degree on the base would be at least two,
contradicting $HM=1$. Consequently
$1\le M^2=1+Z^2\le1$, forcing $Z=0$ by $HZ=0$.
The map has no base points and its degree times the degree
of its image is one. This gives a birational morphism to
$\mathbb P^2$. The $n-1$ total exceptional classes of its
point blowups are exactly the $E_i$, up to order, since
the only vectors in $H^\perp$ of square $-1$ are
$\pm E_i$ and the sign is determined by $QE_i=1$.
The formula for $Q$ shows that all blowups take place at
smooth points of its successive transforms with multiplicity
one. Its image is therefore again a cuspidal cubic, identified
with $Q$.

Use coordinates $[x:y:z]=[t:t^3:1]$ on the smooth locus of the
cubic, with flex at $t=0$. In this parametrization a divisor
supported on smooth points has additive coordinate equal to the
sum of the parameters with multiplicities after subtracting
its degree times the flex. Indeed, on the normalization the local
ring at the cusp has completed form
$\mathbb C[[t^{-2},t^{-3}]]$, and a rational function with
degree-zero divisor away from the cusp descends as a unit there
exactly when the coefficient of $t^{-1}$ in its expansion
vanishes. For a product of powers of $t-t_i$ of total exponent
zero this gives the asserted sum rule. By rescaling $t$ normalize
$\eta$ to six. Since a line section has additive coordinate
zero, the coordinate of $\sigma$ is
$-u=-2\lambda(H)$. Thus $E_j$ restricts at the point with
parameter $t_j=6\lambda(E_j)-u$.

\medskip
\noindent\emph{List I.}
For the single $F$ use the pair $(C_1,C_2)$, except in
rows $107,109$ where we use $(C_1,C_2,C_8)$. Otherwise use
$(A,B)$. In the supplied bases each pair maps to a line
and a conic, and each triple to three lines. Their intersection
conditions require tangency in the first case and concurrence
in the second. The multiplicities $C_iE_j$ are zeros or ones
with disjoint supports across the marked curves, so no
contraction alters their mutual contacts.

For a marked curve of plane degree $b$, start the list of
parameters with $t_j$ for every $C_iE_j=1$, counting repeated
points. This records the exceptional contribution to the
intersection with the cubic. For each of $A,B$ add $6-u$.
For $F$ tangent to $Q$ at a smooth point add $3-u$ twice.
The other possibility for $F$, in rows $38,52,108,109$, is
a line through the cusp. Its equation is $x-t_jz=0$ for
the single listed $t_j$. In all other cases the list has
length $3b$, sum zero, and specifies the restriction of the
equation as $\prod(t-t_j)$ with the added entries included.
The monomials $x^iy^jz^{b-i-j}$ give distinct powers
$t^{i+3j}$ for $b=1,2$, hence specify the equation uniquely.
The script computes the discriminant of the binary quadratic
on the line, or the determinant of the three linear equations.
All eleven values are nonzero, a contradiction in every row.

\medskip
\noindent\emph{List II.}
In these rows $C_1$ maps to a second cubic. For the rest of
the proof use $C_1$ for this image as well. All multiplicities
$C_1E_j$ are zero or one, and the cusp cannot be over a centre
of the blowups, since the strict transform of a curve smooth
at a centre remains smooth over that point. The list of
parameters $t_j$ with $C_1E_j=1$ has length $9-e$.
At the remaining contact of multiplicity $e$ there are two
possibilities.
\begin{enumerate}
\item In rows $17,21,40,42,46,48$ the cusp of $C_1$ meets the
smooth locus of $Q$. Its parameter is $p=6/e-u$ by the sum
rule. It is distinct from the centres. Append $e$ copies of
$p$ to the list.
\item In rows $20,39,41,45,47$ the smooth locus of $C_1$
meets the cusp of $Q$. The remaining $e$ intersections
are at infinity on the normalization. Leave the list unchanged.
The cusp of $C_1$ lies outside $Q$.
\end{enumerate}
Let $f(t)$ be the monic polynomial with the listed roots,
including repetitions. Choose the cubic $P$ restricting to
$f(t)$ using the monomials $x^iy^jz^{3-i-j}$ with $i\le2$.
The script verifies this restriction directly. Since the
defining cubic of $Q$ is $Q_0=yz^2-x^3$, the only possibilities
for the equation of $C_1$ up to scaling are
\[
                       D=P+cQ_0 .
\]
In the first case set $z=1$. The equation $D_y(p,p^3)=0$
determines $c$. In all six rows the affine Hessian determinant
at $(p,p^3)$ is nonzero, impossible for a cusp.
In the second case the script checks the chart $z=1$, then
the locus $z=0$ in the chart $x=1$, covering the complement
of $Q$. For the two affine variables $s,t$ in the chart,
compute the ideal over $\mathbb Q$ generated by
\[
 D,\quad D_s,\quad D_t,\quad D_{ss}D_{tt}-D_{st}^2,
 \quad w Q_0-1
\]
in the variables $s,t,c,w$, adjoining $z$ to the generators
on the second chart after taking derivatives. Both
Gr\"obner bases reduce to $\{1\}$ in all five rows. Thus no
member has a cusp off $Q$. This finishes the two lists.

\subsection{Integral negativity}\label{scope}

\begin{theorem}[Palka negativity for integral homology planes]\label{integral}
Let \(S\) be a smooth complex integral homology plane and let \((X_0,D_0)\)
be a log smooth projective completion. Then for every \(m\ge1\),
\[
                  H^0(X_0,m(2K_{X_0}+D_0))=0 .
\]
\end{theorem}
\begin{proof}
Suppose a positive multiple has a section. Theorem~\ref{m06:th:zero-exclusion}
makes \(2K_{X_0}+D_0\) big. Sections~\ref{sec:red}--\ref{sec:cert}
prove Theorem~\ref{main}, so the ample-model morphism contracts no
curve meeting \(S\). On the minimal resolution the rank difference is
zero and the boundary satisfies the hypotheses of
Theorem~\ref{m03:thm:one}, as verified in Section~\ref{sec:tree}.
That theorem gives \(h^0(T,2K_T+\Delta)=1\).

Section~\ref{sec:tree} exhausts the one-section tree records and
matches the geometric cases to the configurations in
Sections~\ref{m04:sec:six} and~\ref{m04:sec:ell} and to the marked
quintic in Theorem~\ref{m05:thm:r11-quintic}.
The tree exclusions, including the cuspidal anticanonical cases in
Section~\ref{sec:tree-cubics}, contradict bigness.
\end{proof}

\subsubsection{Reproduction and review}
Run \texttt{bash rebuild.sh} from the source directory for the
positive rank differences and \texttt{bash rb0.sh} for the
tree calculation. The generators use C++17 signed-integer
arithmetic with undefined-behaviour checking. The common
scale $720720$ is divisible by all fractional-chain denominators
in the ranges used. The charge $b/(2b+1)$ for an integral
tail is rounded down at this scale, which can only retain
additional candidates. Determinants after modular filtering
use fraction-free elimination. Python verification uses
integers, rational numbers and exact polynomials. The
record encoding, order and standalone commands are in the README.
For every emitted record \texttt{check\_records.py} recomputes the
rank after adjoining both $-K$ and $-\Theta$ to the negative
intersection pairing. This checks individual records independently
of the determinant shortcut in the generators.
\begin{itemize}
\item For the geometric reduction, check the three-exit argument,
the integrality of the current at a multiplicity-one component,
and the injection of Hodge types after deleting the boundary.
\item For the computation, check the completeness of the local
list, especially a repeated branch at a triple and the attachment
of a single exceptional component with two contacts.
The dyadic trace, exact Schur complements and plane equations
are reproducible without a numerical tolerance.
\item For the earlier results, the one-section proof is in Appendix~\ref{app:m03}, with its data in \texttt{dependencies/}. The next two nested directories
contain \cite{Mixed} and \cite{Zeros}. The separate directory
\texttt{nonbig/} contains the manuscript and computations
for Iitaka dimensions zero and one. Older notes inside the
archives provide background only.
\end{itemize}

\section{Nonvanishing, bigness and critical rational pencils}\label{sec:nonbig-short}

This section develops the shorter proof of the non-big reduction from \cite[Theorems~3 and~6]{CriticalPencils}. It uses the four-point ruled-model reductions of \cite[Section~19]{Nonbig}. We write $A=2K_X+D$ on a log smooth completion of an integral homology plane.

\subsection{Excluding Iitaka dimension zero}

\begin{theorem}\label{thm:nonbig-zero}
An integral homology plane has $\kappa(A)\ne0$.
\end{theorem}
\begin{proof}
If the open surface has log Kodaira dimension less than two, the structure theorem \cite[Proposition~2.2]{Pelka} gives a rational ruling with at most three punctures in its general fibre. The half-adjoint has negative degree on that movable fibre. We can therefore work in log general type, where the surface contains no closed affine line \cite[Lemma~2.3]{Pelka}.

Suppose $\kappa(A)=0$. The log surface programme and abundance \cite{Fujino} give a morphism to a klt pair $(Y,B/2)$ with $K_Y+B/2\sim_{\QQ}0$. The boundary image $B$ is connected and nonempty since its components generate $\operatorname{Cl}(Y)$ by pushforward of the integral boundary basis. A singular point off $B$ would have a complete exceptional fibre in the affine open surface. Thus every exceptional block on the minimal resolution $\tau:T\to Y$ meets the strict transform $\widetilde B$.

On such a block let $M=(-E_iE_j)$, $s_i=-E_i^2-2$ and $v_i=\widetilde B E_i$. The minimal exceptional block of the klt singularity is an SNC rational tree, with $s_i\ge0$. If
\[
 K_T+\widetilde B/2-\tau^*(K_Y+B/2)=\sum_i d_iE_i ,
\]
intersection with the curves gives $M d=-s-v/2$. Positivity of the inverse on each connected block and nonzero $v$ give $d_i<0$. The ample-model discrepancy comparison on $X$ implies that all these primes are boundary primes and that $d_i\ge-1/2$. Put $c_i=1+2d_i$ and $u_i=1-c_i$. The reduced boundary image $D_T$ on $T$ satisfies
\[
 2K_T+D_T\sim_{\QQ}\sum_i c_iE_i,\qquad
 0\le c_i<1,\qquad Mu=2s+v.
\]
Writing $\mathbf1$ for the all-ones vector, the tree identity $\mathbf1^{\mathsf T}M\mathbf1=2+\sum_i s_i$ gives
\[
 c^{\mathsf T}Mc
 \le \mathbf1^{\mathsf T}M\mathbf1-\mathbf1^{\mathsf T}Mu
 =2-\sum_i s_i-\sum_i v_i.
\]
If a block contains a positive $c_i$, it therefore consists of $(-2)$-curves and has exactly one transverse attachment to a smooth branch of $\widetilde B$. Above such a block, the full transform together with this outside branch is a tree with a single exit. An omitted exceptional prime there can meet the connected retained boundary in at most one point. Its open part would be a complete rational curve or a closed affine line on $S$. Both are impossible.

Consequently the pullback of every $E_i$ with $c_i>0$ is supported on $D$. The integral class obtained by pulling back $2K_T+D_T$ to $X$ now has coefficient $c_i$ on the strict transform of each such $E_i$ in the $\ZZ$-basis given by $D$. This contradicts $0<c_i<1$. All $c_i$ vanish. The Picard group of $T$ is torsion-free, so $D_T\sim-2K_T$. The vanishing theorem for a boundary image linearly equivalent to $-2K_T$ (Theorem~\ref{th:sextic}) gives the final contradiction.
\end{proof}

\subsection{Four-point rulings and Iitaka dimension one}

\begin{theorem}\label{thm:short-bigness}
Using the ruled-model inputs specified in \cite[Sections~5--6]{CriticalPencils} and \cite[Section~19]{Nonbig}, a section of any positive multiple of $A$ forces $A$ to be big.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:nonbig-zero}, it remains to exclude $\kappa(A)=1$. A semiample model in that case gives a ruling, with general complete fibre $F$ of zero adjoint degree. Affineness gives $DF>0$. From $AF=4g(F)-4+DF=0$, the fibre is rational with four boundary points. The base is rational, and by Tsen's theorem the generic fibre has a rational point. The integral boundary basis then forces the positive horizontal degrees to have greatest common divisor one. The only partitions of four are therefore four sections, a bisection with two sections, or a trisection with a section.

We recall the common growth test. On the normalized ruled model $Y$ with reduced image $B$, the system has fibre degree $m(e+k-4)$, with $e$ the horizontal parameter in each model below and $k$ the number of selected vertical fibres. An omitted exceptional over a selected fibre can impose a positive minimum vanishing order on that fibre in the pushforward. If these orders exhaust the degree, the pushed-forward effective divisor is unique in each degree. Birational pushforward is injective on these linear systems, so dimension one requires that the sum of the minimum orders be strictly less than the available fibre degree. The omission count is the number of components of $B$ minus $\rho(Y)=2$. The boundary is a tree after those omissions, so the local cycle losses must account for the original cycle rank. An ordinary omission removes at most one cycle and an omitted three-ended median at most two.

\smallskip\noindent\emph{Four sections.}
Separate the first three by elementary transformations at their collisions and normalize them to $0,1,\infty$ on the trivial bundle. Let $\lambda:\PP^1\to\PP^1$ be the fourth section, of degree $e$. If $\lambda$ is nonconstant, put $s=\#\lambda^{-1}\{0,1,\infty\}$ and let $v$ of these values lie over selected fibres. Riemann--Hurwitz gives $s\ge e+2$. The cycle rank is $s+3k-v-3$. With $k+2$ omissions and $U$ three-ended medians, this rank is at most $k+2+U$. Every median imposes order $m$ at its selected fibre, so growth requires $U<e+k-4$. Hence $s+k-v<e+1$, contrary to $s\ge e+2$. For constant $\lambda$, four disjoint sections give $3k-3\le k+2$, so $k\le2$ and the pushforward degree is negative.

\smallskip\noindent\emph{A bisection and two sections.}
Use the normalization of \cite[Theorem~19.7]{Nonbig}. On its rational normalization the bisection has a deck involution $\iota$. Separate the two sections as zero and infinity. Normalize the bisection coordinate $g$ by elementary transformations so that it is a section of a line bundle of base degree $e$ pulled back to the normalization, does not vanish at both members of an unramified pair, and vanishes to order at most one at a ramification point.

Let $n_0$ count unramified pairs containing a zero, $b_0$ unramified pairs of equal values, and $a$ the ramified zeros. Let $a_s$ count ramified zeros on selected fibres and $k_o$ the selected fibres away from these collision and ramification sites. If $U$ counts omitted three-ended medians and $U_f$ those at ramified zeros, the branch count and $k+1$ omissions yield
\[
 n_0+b_0+(a-a_s)+k_o+k-3\le U .
\]
At an unramified contact of order $q$, the median has discrepancy, boundary order and fibre order $(q,2q+1,1)$. At a ramified zero the corresponding triple is $(2,5,2)$. The condition on the omitted prime gives minimum fibre orders $m$ and $m/2$, respectively. Growth thus requires $U-U_f/2<e+k-4$, giving
\begin{equation}\label{eq:short-bis-growth}
 n_0+b_0+(a-a_s)+k_o<e-1+U_f/2,\qquad U_f\le2.
\end{equation}
If $g/\iota^*g$ is nonconstant, it has degree $2e-a$. Over $0$ and $\infty$ there are $n_0$ distinct preimages each and over $1$ there are $2b_0+2-a$. Riemann--Hurwitz gives $n_0+b_0\ge e$, contradicting \eqref{eq:short-bis-growth}. In the constant case the ratio is $-1$ since $+1$ would make the image a section. It forces simple zeros at the two ramification points and no others. Thus $e=1$ and $n_0=b_0=0$. Positive degree demands $k\ge4$, so $k_o\ge2$ and \eqref{eq:short-bis-growth} again fails.

\smallskip\noindent\emph{A trisection and a section.}
Put the section at infinity and use the mean of the three branches as affine origin. On the resulting ruled surface the trisection has equation $z^3+pz+q=0$ with $p\in H^0(\PP^1,M^2)$, $q\in H^0(\PP^1,M^3)$ and $e=\deg M\ge0$. Irreducibility gives $q\ne0$. At a point with $\operatorname{ord}p\ge2$ and $\operatorname{ord}q\ge3$, the transformation $z=tz'$ removes the common orders. Each step reduces discriminant degree by six, so we take a model with no such point.

Put $\mathcal D=4p^3+27q^2$. At a zero of $\mathcal D$ where $p$ is a unit, call the even- and odd-order counts $N_e,N_o$. They give two local unramified branches or one ramified branch of the quadratic factor, respectively. The possible order pairs at common zeros of $p,q$ and their counts are
\[
 (\ge1,1)\quad(x),\qquad (1,\ge2)\quad(y),\qquad (\ge2,2)\quad(w).
\]
The first and last are totally ramified. At the middle type one branch is transverse and the other is ramified of order two. The rational normalization gives the ramification identity
\[
 N_o+y+2x+2w=4.
\]
If $J=4p^3/\mathcal D$ is nonconstant, its degree is $6e-2x-3y-4w$. The numbers of distinct preimages of $0,1,\infty$ are bounded respectively by $2e-y-w$, $3e-x-y-2w$, $N_e+N_o$. Riemann--Hurwitz therefore gives
\begin{equation}\label{eq:short-tri-rh}
 e\le N_e+N_o+x+y+w-2.
\end{equation}

Each $N_e$ or $y$ site lies on a selected boundary fibre. Otherwise its two branches on a single global curve yield a local cycle, forcing an omission along the path between the branches. On such an omitted exceptional the trisection equation has order at least two. A function defining the reduced open part of this exceptional has divisor downstairs supported on $B$ since $S$ is factorial. At this site only the trisection occurs in $B$, so its order on that exceptional cannot be one.

Write $d_b=3-\#(C^\nu\to\PP^1)^{-1}(b)$ for a selected fibre, where $C^\nu$ is the normalization of the trisection. The cycle rank is $3k-1-\sum_b d_b$. There are $k$ omissions. Three-ended medians occur only at selected $N_e$ and $y$ sites. For $i$ and $j$ omitted medians of these types, respectively, the cycle rank is at most $k+i+j$. Their costs are $m$ and $m/2$ since at a $y$ median the discrepancy, trisection order and fibre order are $(2,3,2)$. Growth therefore requires $i+j/2<e+k-4$, which implies
\[
 3<e-k+\sum_b d_b+j/2 .
\]
Every $N_e$ site is selected and contributes $-1$ to $\sum_b(d_b-1)$. The only positive contributions there are at totally ramified sites, at most $x+w$. Using \eqref{eq:short-tri-rh} and the ramification identity gives $3<2+j/2$. But even two omitted $y$ medians are impossible. On two such medians the orders of every function with divisor supported on $B$ downstairs are congruent modulo two to its trisection coefficient, from the orders $(3,2)$. Factoring the prime divisor of one omitted curve on $S$ would give orders one and zero at the two medians. This is a contradiction.

If $J$ is constant with $p,q$ both nonzero, then $p^3/q^2$ is a nonzero constant and $z=(q/p)v$ splits the cubic over the base field. If $p=0$, the cover is cyclic with totally ramified values at the zeros of $q$. The normalized orders are one and two. Riemann--Hurwitz gives exactly two such values, so $3e\le4$ and $e=1$. The trisection is locally unibranch and there are no three-ended medians. Its cycle rank $3k-1-2k_r$ is at most $k$, where $k_r\le2$ counts selected ramification values. Then $k\le2$, which is incompatible with growth of degree $e+k-4$.
\end{proof}

\subsection{A six-puncture criterion and a nef test}

\begin{proposition}\label{prop:short-critical-six}
Let $F$ be a general fibre of a rational ruling on an integral homology plane. Suppose that a horizontal boundary $(-1)$-curve $C$ satisfies $(D-C)C=2$ and $(D-C)F\le4$. Then $H^0(X,mA)=0$ for every $m>0$. In particular the criterion covers a six-punctured ruling with such a bisection.
\end{proposition}
\begin{proof}
Adjunction gives $AC=-1$. Any effective representative of $mA$ contains $mC$, and $L=A-C$ satisfies $LC=0$ and $LF\le0$. If $LF<0$, nefness of $F$ excludes nonvanishing. At equality every representative of $mL$ is vertical and misses $C$. The ratio of two sections descends to the base. A nonconstant base function has a full fibre of zeros, which meets $C$. Thus every nonempty system $|mL|$ has dimension zero, forcing $\kappa(A)=0$ if any $mA$ has a section. Theorem~\ref{thm:nonbig-zero} excludes it.
\end{proof}

More generally, let $C_i$ have negative definite Gram matrix $G$ and solve $G\gamma=(AC_i)_i$ with $\gamma_i\ge0$. Put $N=\sum_i\gamma_iC_i$. The inverse of $G$ is entrywise nonpositive, so every effective representative of $mA$ contains $mN$ as a rational subdivisor. Indeed, after writing it as $\sum b_i C_i+E_0$, intersection with $C_i$ gives $G(b-m\gamma)=-(E_0C_i)_i$. For multiples clearing denominators, stripping off $mN$ preserves all sections. If a nonzero nef class $F$ satisfies $F(A-N)\le0$, then $A-N$ cannot be big by Kodaira's lemma. Theorem~\ref{thm:short-bigness} now gives vanishing in all degrees under its stated four-point inputs. This recovers the negative-definite fixed-part criterion of \cite[Proposition~2 and Section~6]{CriticalPencils}.

\section{Punctured lines, residues and polar fibrations}\label{sec:alternate}

There are additional reductions available before the ample-model computation. The polar model in this section is the separated model studied in the cited notes, with its positive and negative boundary blocks and its specified completion. Its hypotheses are stronger than the hypotheses of an arbitrary ample model.

\subsection{Residues and the first adjoint}
Choose a nowhere-vanishing algebraic two-form $\omega$ on an integral homology plane and write $w_i=1+\operatorname{ord}_{D_i}(\omega)$. The separated completion in \cite{M14} has a connected positive tree. A joining curve between it and a negative block has weight zero and neighbors of weights $u$ and $-u$ with $u$ positive and odd. In a suitable coordinate on the joining curve the residue has the form $c z^{-u-1}\,dz$. The restriction of regular functions to the corresponding jets forms a self-dual subalgebra for the residue pairing. This framework describes the kernel of the first-adjoint restriction map.

For a rational homology plane of log general type, the effective anticanonical obstruction in \cite{M15} rules out bigness of $A_X$ when the completion has an effective anticanonical divisor. In the integral separated model, the same note relates the germs of the contracted negative blocks to complementary normal orders. It distinguishes freedom to attain prescribed finite jets with unrestricted positive poles from the vanishing criterion using a fixed pole budget.

To describe the pole system, let $R$ be the reduced positive tree and $P=\sum_{w_i>0}(w_i-1)D_i$ the zero divisor of $\omega$. Subtracting $R$ from the positive weight divisor leaves the degree-one space in \cite{M16}. If its image is a curve and a joining curve has $u>1$, the permitted polynomials come from one parameter whose restriction to that curve has degree two. In the non-big case the parameter gives a rational fibration and the construction contracts an explicit vertical divisor to an anticanonical model. A separate localization calculation under the same separated hypotheses places the unique rank-one cycle through two bridges and one negative block. If there are $s$ negative blocks and $H$ is the positive nef part in that calculation, it gives $p_a(\lceil H\rceil)\ge s$ \cite{M22}. The additional rank-one analysis in \cite{M23} gives two horizontal power covers of degrees $1,d$. With rational general fiber the finite defect yields a binomial plane morphism, and $d\ge4$.

\subsection{Primitive functions and their pole budgets}
There is a separate pencil test for a primitive regular function $h:S\to\A^1$ on an integral homology plane, with connected complete general fiber of genus $g>0$. Resolve it to $X\to\PP^1$ and assume that the two-form $\omega$ has no horizontal pole. For a component $C$ of a scheme fiber $F_t$ write $l_C$ for its multiplicity, $a_C=\operatorname{ord}_C(\omega)$ and $b_C=\mathbf1_{C\subset D}$. The relevant corrections are
\[
 k_t=\min_{C\subset F_t}\Big\lfloor \frac{a_C}{l_C}\Big\rfloor,
 \qquad \epsilon_t=\min_{C\subset F_t}\frac{a_C+b_C/2}{l_C}-k_t .
\]
In \cite[Section~19]{Extended} the projectivized relative differential along the pencil gives a map to $\PP^{g-1}$ of degree $\delta=-1-\sum_t k_t$. A section of the form $Q(h)\omega^{\otimes 2m}$ for a polynomial $Q$ and some $m>0$ exists if and only if $\sum_t\epsilon_t\ge1+\delta$. Here each $\epsilon_t$ belongs to $[0,1)$, so at least $2+\delta$ fibers have positive correction. Their boundary includes nonreduced cycles with nonzero first structure-sheaf cohomology. For a contributing genus-one pencil the same work requires nonconstant $j$ and infinite cyclic restriction of the vertical Picard classes to each finite polar fiber thickening. This gives necessary conditions on a single primitive witness before the more restrictive separated model is imposed.

\subsection{Several punctured lines and character pencils}
Let $E_i$ be disjoint smooth closed copies of $\CC^*$ on $S$ and take their reduced equations $f_i$ when $S$ is integral. They are principal by the boundary basis argument. The logarithmic differentials $df_i/f_i$ on their complement have independent residue vectors along the omitted curves. Their exterior products distinguish a pencil from the generically two-dimensional case. The four-curve argument of \cite{M17} gives half-adjoint vanishing on an integral plane containing four such curves, and the three-curve argument of \cite{M18} gives it on a rational homology plane containing three. In the birational-net branch of the latter argument, the boundary in the net contains four lines in general position and the allowed extra lines are constrained by the valuations along the six paths between them.

For two curves the map
\[
 (f_1,f_2):S\setminus(E_1\cup E_2)\longrightarrow(\CC^*)^2
\]
gives a second reduction. Using the ruling and three-curve results as inputs, the surviving finite case must have full symmetric geometric monodromy and nonzero cross windings \cite{M19}. The nonfinite case has equal absolute windings and a single torus translate as its locus of nonproperness. The sharper character-pencil analysis in \cite{M20} treats the nonfinite case, the zero-winding cases and the finite cubic case. It leaves the symmetric finite case of degree at least four, with rational general fiber or an elliptic pencil of constant $j=0$ in the specified reduction. The comparison of the two pencils gives vanishing under the low-puncture ruling and earlier two-pencil hypotheses \cite{M21}. This route and the dyadic character inequality of Section~\ref{cover} use distinct geometric inputs.

\subsection{Cyclic units and finite trace}
The root-cover unit theorem (Theorem~\ref{thm:units-no-q} and \cite{M24,M25}) concerns a cyclic cover cut out by $z^d=f$ for a smooth connected reduced zero divisor. For a smooth quasi-projective base with constant units, $H^2(S,\mathbb C)=0$ and $\Pic(S)[d]=0$, the cover again has only constant units. Reciprocal unit characters give logarithmic one-forms and an equivariant pencil. Branching on the base of the pencil forces a second multiple fiber, incompatible with the reduced connected ramification and the Picard hypothesis. Section~\ref{sec:elliptic-all-degrees} uses independence of the split horizontal sections in the Mordell--Weil group to exclude the genus-one model in every degree.

\subsection{Boundary sections and the constant trace in arbitrary genus}
\label{sec:higher-genus-trace}

The argument in \cite[Sections~5--7]{M25} uses the following positive-genus model. Let \(S\) be a smooth affine rational integral homology
plane, let \(g:S\to\mathbb A^1_t\) be a morphism, and suppose that
\(\operatorname{div}_S(g)\) is a smooth reduced irreducible curve
\(E^\circ\simeq\mathbb C^*\). Retain a smooth projective completion
\(f:X\to\mathbb P^1_t\) with connected fibres and the following properties:
\begin{enumerate}
\item The proper generic fibre has genus \(G\ge1\). Every finite affine
fibre of \(g\) is irreducible and reduced.
\item The horizontal boundary consists of a section \(O\) and a rational
multisection \(C\) of degree \(d\). The normalization of \(C\) maps to the
base by \(t=z^d\). The whole fibre at infinity is boundary.
\item There is exactly one \(a\in\mathbb C^*\) with
\(b_1(F_{a,\mathrm{red}})=2G-1\). For every other nonzero finite value,
\(b_1(F_{c,\mathrm{red}})=2G\).
\item On the rational first homology of a smooth proper fibre, the local
monodromy \(T_a\) satisfies
\(\operatorname{rank}(T_a-I)=1\), \((T_a-I)^2=0\).
All other nonzero finite local monodromies are the identity.
\end{enumerate}
These are the positive-genus inputs recorded in
\cite[Sections~5--7]{M25}, using the models in
\cite{AllDegreeCircle,M23}. The genus $G$ can be any positive integer
subject to the listed inputs.

The base hypotheses of Theorem~\ref{thm:units-no-q} hold here.
Indeed, the homology sequence of the completion and its boundary,
together with Poincare--Lefschetz duality and acyclicity of \(S\),
identifies the free group on boundary components with
\(H_2(X,\mathbb Z)\). Since \(X\) is rational, the divisor cycle-class
map identifies \(\operatorname{Pic}(X)\) with this group. The divisor
sequence of the open immersion therefore gives
\(\mathcal O(S)^*=\mathbb C^*\) and \(\operatorname{Pic}(S)=0\).
Also \(H^2(S,\mathbb C)=0\) by acyclicity.

Form the smooth connected affine cyclic cover
\[
 U_d=\{(s,z)\in S\times\mathbb A^1:z^d=g(s)\},
 \qquad \sigma(s,z)=(s,\zeta_dz).
\]
Choose an equivariant smooth projective completion
\(f_d:X_d\to\mathbb P^1_z\), resolving the map and its boundary.
Its proper generic fibre has Jacobian \(J_d\) over
\(K_d=\mathbb C(z)\). The boundary contains the pulled-back section \(O_d\)
and \(d\) distinct sections \(Q_0,\ldots,Q_{d-1}\), cyclically permuted
by \(\sigma\). Throughout this section we use
\[
                         \mathcal O(U_d)^*=\mathbb C^*.
\tag{HG-U}
\]
Theorem~\ref{thm:units-no-q} supplies this input from its stated base
hypotheses. The restriction on the irregularity comes from the
monodromy calculation below.

\begin{lemma}[Boundary orbit injection]
\label{lem:hg-boundary-orbit}
The points
\[
                  P_j=[Q_j-O_d]\in J_d(K_d),
                  \qquad 0\le j<d,
\]
are linearly independent modulo torsion. Consequently their rational
span \(B_d\) is the regular rational representation of
\(\langle\sigma\rangle\):
\[
 B_d\simeq\mathbb Q[T]/(T^d-1),\qquad \sigma\leftrightarrow T.
\]
\end{lemma}
\begin{proof}
The divisor map for the open immersion \(U_d\subset X_d\) has kernel
\(\mathcal O(U_d)^*/\mathbb C^*=0\). Thus the classes of all irreducible
boundary components are integrally independent in \(\operatorname{Pic}(X_d)\).

Every vertical prime divisor class is generated by the vertical boundary
classes. Indeed, a vertical component meeting \(U_d\) is the unique affine
component of its fibre, with multiplicity one. Subtracting the other
components from the complete fibre expresses its class by the boundary
components and the whole fibre class. The latter is represented by the
complete boundary fibre at infinity.

Suppose that \(\sum_j a_jP_j\) is torsion. Multiplying by its order, it
suffices to treat an exact integral relation. The corresponding
degree-zero horizontal divisor
\[
                       \sum_j a_jQ_j-\Bigl(\sum_j a_j\Bigr)O_d
\]
is principal on the generic fibre. A rational function giving that
principal divisor belongs to \(\mathbb C(X_d)\); after subtracting its
divisor on \(X_d\), the difference is vertical. The preceding paragraph
expresses its divisor class by vertical boundary components. Independence
of all boundary classes then forces every \(a_j=0\).
The cyclic permutation of the \(Q_j\), together with stability of \(O_d\),
identifies their rational span with the regular representation.
\end{proof}

Let \((A_d,\iota_d)\) be the \(K_d/\mathbb C\)-trace of \(J_d\).
Write
\[
 \operatorname{MW}_d
   =J_d(K_d)/\iota_d A_d(\mathbb C),\qquad
 r_d^{\mathrm{LN}}=\operatorname{rank}_{\mathbb Z}\operatorname{MW}_d .
\]
The superscript records the Lang--N\'eron quotient by the constant
points of the trace.
Functoriality of the trace gives an automorphism \(\tau_d\) of \(A_d\)
compatible with the semilinear deck action on \(J_d\), with \(\tau_d^d=I\).
Let \(m_d(T)\) be the monic minimal polynomial of \(\tau_d\) on
\(H_1(A_d,\mathbb Q)\), and set
\[
                         s_d=\deg m_d.
\]
When \(A_d=0\), use the convention \(m_d=1\), \(s_d=0\).

\begin{proposition}[The trace-adjusted rank bound]
\label{prop:hg-trace-adjusted-rank}
Put \(q_d=h^1(X_d,\mathcal O_{X_d})\). Then
\[
                r_d^{\mathrm{LN}}\ge d-s_d\ge d-2q_d .
\]
Moreover \(m_d\mid T^d-1\). Since the original total surface \(X\) is
rational, \(T-1\) does not divide \(m_d\), and therefore
\[
                         s_d\le d-1,\qquad r_d^{\mathrm{LN}}\ge1.
\]
\end{proposition}
\begin{proof}
By the fixed-part and generalized Shioda--Tate theorem over
\(\mathbb P^1\), the trace \(A_d\) is isomorphic to
\(\operatorname{Pic}^0(X_d)\); see \cite[Proposition~2.5]{Ulmer}.
In particular \(\dim A_d=q_d\).
Since \(\tau_d^d=I\), its minimal polynomial is squarefree and divides
\(T^d-1\); its degree is at most \(2q_d\).

A complex abelian-variety endomorphism is detected on rational first
homology. Thus \(m_d(\tau_d)=0\) as an endomorphism of \(A_d\), and the
same polynomial annihilates its constant points and their image in
\(J_d(K_d)\otimes_{\mathbb Z}\mathbb Q\).
The kernel of the map from \(B_d\) to
\(\operatorname{MW}_d\otimes_{\mathbb Z}\mathbb Q\) is consequently
contained in \(\ker m_d(\sigma)\).
On the regular module \(\mathbb Q[T]/(T^d-1)\), that kernel has dimension
\(\deg m_d=s_d\): over \(\mathbb C\), every \(d\)-th root of unity occurs
once. This proves the asserted rank bound.

For the absence of the eigenvalue one, suppose that the connected fixed
abelian subvariety \(A_d^{\tau_d,0}\) were nonzero. Its trace morphism is
deck-invariant, hence descends along \(K_d/\mathbb C(t)\) to a nonzero
constant abelian subvariety of the original Jacobian. The trace of that
Jacobian is \(\operatorname{Pic}^0(X)=0\), again by
\cite[Proposition~2.5]{Ulmer}, since \(X\) is rational. This is a
contradiction. In characteristic zero, the fixed subspace on rational
homology is the homology of the connected fixed abelian subvariety.
Hence \(1\) is not an eigenvalue of \(\tau_d\).
\end{proof}

\subsection{An Euler--Hodge constraint}
\label{sec:higher-genus-hodge}

Write
\[
 p_{g,d}=h^2(X_d,\mathcal O_{X_d}),\qquad
 b_0=b_1(F_{0,\mathrm{red}}),\qquad
 b_\infty=b_1(F_{\infty,\mathrm{red}}),
 \qquad
 R_d=\sum_v\bigl(\#\operatorname{Irr}F_v-1\bigr).
\]
All fibres in these definitions belong to \(f_d\), and all Betti numbers
are taken with rational coefficients.

\begin{theorem}[The Euler--Hodge bounds]
\label{thm:hg-hodge-budget}
Under the retained inputs above,
\[
 d-s_d\ \le\ r_d^{\mathrm{LN}}
 \ \le\ d+4q_d-2p_{g,d}-b_0-b_\infty .
\]
Each endpoint satisfies \(b_0,b_\infty\ge2q_d\). In particular
\[
 \boxed{\quad
 2p_{g,d}+b_0+b_\infty-4q_d\le s_d\le2q_d,\qquad
 p_{g,d}\le q_d,\qquad \chi(\mathcal O_{X_d})\le1 .
 \quad}
\]
If \(q_d=0\), these constraints force
\[
 p_{g,d}=0,\qquad b_0=b_\infty=0,\qquad r_d^{\mathrm{LN}}=d.
\]
\end{theorem}
\begin{proof}
For a connected reduced projective complex curve \(D\), the top
homology has one generator per irreducible component. Hence
\[
 e(D)=1-b_1(D)+\#\operatorname{Irr}D.
\]
Nonreduced structure does not change the underlying topological space.
The Euler formula for a proper fibration over \(\mathbb P^1\) gives
\[
 e(X_d)=4-4G+
 \sum_v\left(e(F_{v,\mathrm{red}})-(2-2G)\right).
\]
After subtracting \(R_d\), each fibre contributes \(2G-b_1(F_{v,\mathrm{red}})\).
The \(d\) inverse images of \(a\) are unramified base changes, so each has
defect one. All other nonzero finite fibres have defect zero. Thus
\[
                         e(X_d)-R_d=4+d-b_0-b_\infty.
\tag{HG-E}
\]
This calculation does not require a relatively minimal model:
a vertical blowup increases both \(e(X_d)\) and \(R_d\) by one.

The generalized Shioda--Tate formula \cite[Proposition~2.5]{Ulmer} yields
\[
                \rho(X_d)=2+R_d+r_d^{\mathrm{LN}}.
\]
Since
\[
 h^{1,1}(X_d)=e(X_d)-2+4q_d-2p_{g,d}
 \quad\hbox{and}\quad \rho(X_d)\le h^{1,1}(X_d),
\]
equation \textup{(HG-E)} gives
\[
                r_d^{\mathrm{LN}}
                  \le d+4q_d-2p_{g,d}-b_0-b_\infty.
\]
For every fibre of a connected projective fibration there is an exact
sequence
\[
 0\longrightarrow H^1(\mathbb P^1,\mathbb Q)
 \longrightarrow H^1(X_d,\mathbb Q)
 \longrightarrow H^1(F_{v,\mathrm{red}},\mathbb Q);
\]
see \cite[Proposition~2.2]{PT}. Thus \(b_0,b_\infty\ge2q_d\).
Combining these facts with Proposition~\ref{prop:hg-trace-adjusted-rank}
gives
\[
 2p_{g,d}+b_0+b_\infty-4q_d\le s_d\le2q_d.
\]
The left side is at least \(2p_{g,d}\), proving \(p_{g,d}\le q_d\).
The assertions about \(\chi\) and the case \(q_d=0\) follow at once.
\end{proof}

\subsection{A single vanishing cycle and the finite monodromy summand}
\label{sec:higher-genus-finite-spectrum}

Fix a smooth proper fibre and put
\[
 V=H_1(F,\mathbb Q),\qquad A=T_0,\qquad T=T_a .
\]
Write \(\langle\ ,\ \rangle\) for the nondegenerate symplectic
intersection form. A nonidentity symplectic operator with
\(\operatorname{rank}(T-I)=1\), \((T-I)^2=0\), has the form
\[
                  T(v)=v+c\langle v,\delta\rangle\delta
\tag{HG-T}
\]
for a nonzero \(\delta\in V\) and \(c\in\mathbb Q^*\).
Here \(\mathbb Q\delta=\operatorname{im}(T-I)\); preservation of the
symplectic form makes the defining linear functional a nonzero
multiple of \(\langle\,\cdot\,,\delta\rangle\).
Define
\[
                  W=\operatorname{span}_{\mathbb Q}
                     \{A^k\delta:k\in\mathbb Z\}.
\]
Let \(\Gamma\) be the monodromy image on \(V\). The retained triviality
of other nonzero finite local monodromies, together with the product
relation on the punctured base, gives \(\Gamma=\langle A,T\rangle\).

The next statements apply to every positive covering degree \(n\).
Let \(X_n\) be a smooth projective model of \(t=z^n\),
and write \(q_n=h^1(X_n,\mathcal O_{X_n})\).
The preceding Hodge constraint uses the particular
degree \(d\) that splits the horizontal multisection.

\begin{proposition}[Exact invariant-cycle formula]
\label{prop:hg-exact-invariant-cycles}
For every \(n\ge1\),
\[
 \boxed{\qquad
 2q_n=\dim_{\mathbb Q}
       \bigl(\ker(A^n-I)\cap W^\perp\bigr).
 \qquad}
\]
In particular, if \(W=V\), then \(q_n=0\) for every \(n\).
\end{proposition}
\begin{proof}
The subgroup associated with \(t=z^n\) is generated, at the level of
the cohomological monodromy image, by
\[
 A^n,\qquad A^jTA^{-j}\quad(0\le j<n).
\]
Additional generators from other nonzero finite values act trivially.
By \textup{(HG-T)}, a vector fixed by these generators satisfies
\[
 A^nv=v,\qquad
 \langle v,A^j\delta\rangle=0\quad(0\le j<n).
\]
The first equality extends the orthogonality to every integral \(j\),
using invariance of the symplectic form. Thus the fixed subspace is
exactly \(\ker(A^n-I)\cap W^\perp\).

The global invariant-cycle theorem identifies this subspace with the
image of \(H^1(X_n,\mathbb Q)\) in the cohomology of a general fibre,
using the symplectic identification with homology. The kernel of
restriction is \(H^1(\mathbb P^1,\mathbb Q)=0\).
For these facts see \cite[Section~4.1]{DeligneHodgeII} and
\cite[Proposition~2.2 and its proof]{PT}. Its dimension is therefore
\(b_1(X_n)=2q_n\).
\end{proof}

\begin{theorem}[Finite cyclic complement]
\label{thm:hg-finite-complement}
There is a symplectic \(\Gamma\)-invariant direct sum
\[
                         V=W\oplus U,\qquad U=W^\perp,
\]
on which \(T|_U=I\) and \(A|_U\) has finite order.
The operator \(A|_U\) has no eigenvalue one. In particular
\[
                    \dim U\le2G-2,\qquad q_n\le G-1
                    \quad\hbox{for every }n\ge1.
\]
Let \(\Phi_m\) denote the \(m\)-th cyclotomic polynomial and write
\[
                 \det(xI-A|_U)=\prod_{m\ge2}\Phi_m(x)^{e_m},
\]
where \(x\) is an indeterminate and only finitely many \(e_m\) are nonzero.
Then
\[
 2q_n=\sum_{\substack{m\mid n\\m\ge2}}e_m\varphi(m),
 \qquad
 s_n=\sum_{\substack{m\mid n\\e_m>0}}\varphi(m),
\]
where \(s_n\) is the minimal-polynomial degree of the deck action on
the trace of the degree-\(n\) base change, with value zero for zero trace.
\end{theorem}
\begin{proof}
The subspace \(W\) is invariant under both \(A\) and \(T\), hence under
\(\Gamma\). The rational geometric monodromy representation is
semisimple by \cite[Theorem~4.2.6, with Proposition~4.2.5]{DeligneHodgeII}.
Choose a \(\Gamma\)-stable complement \(U\) to \(W\).
For \(u\in U\) one has
\[
                (T-I)u\in U\cap\mathbb Q\delta\subset U\cap W=0.
\]
Equation \textup{(HG-T)} therefore gives \(U\subset\delta^\perp\).
Since \(U\) is \(A\)-stable, it is orthogonal to every \(A^k\delta\).
Thus \(U\subset W^\perp\). Their dimensions agree, so
\(U=W^\perp\), and the direct sum is symplectic.

On \(U\), the entire monodromy group is generated by \(A|_U\).
Semisimplicity therefore makes \(A|_U\) diagonalizable over \(\mathbb C\).
Each of its eigenlines is a complex rank-one local subsystem of the
geometric variation. By
\cite[Corollary~4.2.8(iii)(b)]{DeligneHodgeII}, a positive tensor power
of such a rank-one subsystem is trivial. Consequently each eigenvalue
of \(A|_U\) is a root of unity. There are finitely many eigenvalues,
so \(A|_U\) has finite order.

If \(u\in U\) were fixed by \(A\), it would also be fixed by \(T\).
It would then be a global invariant of the original fibration.
But \(H^1(X,\mathbb Q)=0\), since \(X\) is rational, so the global
invariant-cycle theorem gives \(u=0\). Thus the cyclotomic factor
\(\Phi_1\) is absent.

The nonzero vector \(\delta\) belongs to the symplectic space \(W\).
Therefore \(\dim W\) is an even positive integer, at least two,
which proves \(\dim U\le2G-2\).
Proposition~\ref{prop:hg-exact-invariant-cycles} now reads
\[
                     2q_n=\dim\ker(A^n-I)|_U.
\]
Finite order and rationality decompose \(U\) into cyclotomic factors;
the kernel consists precisely of the factors whose order divides \(n\).
This proves the formula for \(q_n\).

Finally, the trace is \(\operatorname{Pic}^0(X_n)\).
Its rational first homology is dual to that of \(X_n\).
On global invariant cycles, the deck generator is induced by \(A\),
up to replacing the generator by its inverse. Duality and inversion
do not change the set or multiplicity of cyclotomic factors.
The minimal polynomial consequently contains \(\Phi_m\) once for each
\(m\mid n\) with \(e_m>0\), proving the formula for \(s_n\).
\end{proof}

\begin{corollary}[A genus bound for the trace correction]
\label{cor:hg-explicit-genus-bound}
For the splitting degree \(d\),
\[
 s_d\le\min\{d-1,\,2G-2\},\qquad
 r_d^{\mathrm{LN}}\ge\max\{1,\,d-2G+2\},\qquad
 p_{g,d}\le q_d\le G-1.
\]
If the unique vanishing cycle is cyclic for \(T_0\), namely \(W=V\),
then
\[
 p_{g,d}=q_d=0,\qquad b_0=b_\infty=0,\qquad r_d^{\mathrm{LN}}=d.
\]
\end{corollary}
\begin{proof}
Combine Theorem~\ref{thm:hg-finite-complement},
Proposition~\ref{prop:hg-trace-adjusted-rank}, and
Theorem~\ref{thm:hg-hodge-budget}.
\end{proof}

The possibility \(W\ne V\) remains for retained high-genus
configurations. In that case the finite summand \(U\) accounts for
the possible irregularity. The case \(p_g=q=0\) in genus
\(G\ge2\) still requires a geometric argument.

\subsection{Consequences for intermediate covers}
For prime powers the Alexander-module calculation \cite{M26} gives vanishing of first mod-$p$ homology on a root cover of a mod-$p$ acyclic base. In the retained higher-genus model this excludes prime-power cyclotomic summands from the finite trace. If $d$ is the horizontal splitting degree, the resulting rank lower bound is
\[
 \beta(d)=1+\sum_{p\mid d}(p^{v_p(d)}-1).
\]
For original fiber genus $G\ge2$ and excess fiber-component count $R$ on the relatively minimal matching cover, the same analysis gives $d+R\le5G+4$, or $d+R\le4G+4$ for prime-power $d$.

The comparison of intermediate covers in \cite{M27,M28} extends the rank test to all $n\mid d$, with $p_g(X_n)\le q(X_n)$. Equality on the matching cover forces Picard maximality and a squarefree cyclic spectrum in the cases treated there. The intermediate-cover inequality excludes Kodaira dimension zero in the retained model, and comparison with the Albanese action excludes the higher-irregularity general-type alternatives. Boundary independence over a complete Albanese base removes the remaining general-type irregularity-one case under the hypotheses of \cite{M29}.

\subsection{Elliptic covers and actual boundary lattices}
The properly elliptic calculations restrict multiple fibers and deck degrees. The initial degree list $\{2,3,4,5,6,8,9\}$ of \cite{M30} is sharpened in \cite{M31,M32} to $\{2,3,4,5,6,8\}$ by the fixed-fiber and Hodge-line arguments. The degree-eight case carries the additional quotient and Jacobian restrictions in \cite{M32,M33}. Finally, in the retained genus-two model the analysis in \cite{M34} gives rationality of every divisor-degree cover. In particular the last properly elliptic case is tested against incompatible Mordell--Weil rank bounds after a cubic base change, while the general-type and irrational-ruled alternatives use different obstructions.

For the independent rank-zero polar model, a global canonical generator is an additional hypothesis. The actual boundary classes then give the relevant $E_8$ root basis in the arithmetic-genus-one case and determine the possible Mordell--Weil lattices. Common primitive additive specialization and explicit Weierstrass equations exclude the negative Kodaira types IV, III and II in \cite{M29,M30,M31,M32,M33}. Under the retained hypotheses, the separate logarithmic inequality and interpolation argument confines the positive boundary to arithmetic genus two or three, with reduced negative canonical cycle of square $-2$ or $-3$ \cite{M34}. These conclusions concern the specified polar models. The rank-zero treatment in Section~\ref{sec:tree} instead uses the listed one-section and configuration inputs.

\subsection{A simply connected completion and the two multiple fibres}
\label{sec:r10-simply-connected}

In the cyclic-cover part we retain the hypotheses of
\cite[Section~1.1, especially (C2)--(C4)]{M30}.
Write $n\mid d$ and $\kappa(X_n)\ge0$. The smooth projective
completion $X_n$ carries the original pencil
$f_n:X_n\to\mathbb P^1_z$ with connected fibres, general genus
$G\ge2$, and a section $O_n$ pulled back from the boundary section.
The two endpoint fibres, with reduced structure, have first
Betti number zero. These assertions about the endpoint fibres refer to their reduced topology. The generator
$\sigma$ acts on the original base by $z\mapsto\zeta_n z$.
The Iitaka fibration in the properly elliptic case will be denoted
by $\pi:Z\to B$, where $Z$ is the smooth absolute minimal model.

\begin{lemma}[One endpoint suffices]
\label{lem:r10-tree-section}
Let $f:X\to\mathbb P^1$ be a surjective morphism from a smooth
connected projective complex surface, with connected fibres and
a section. If one reduced fibre has first Betti number zero, then
$\pi_1^{\mathrm{top}}(X)=1$.
\end{lemma}

\begin{proof}
We may blow up points of the fibre until its reduced total transform
is a simple normal crossings divisor. The section lifts by properness.
A point blowup replaces a point on the reduced fibre by a projective
line. Collapsing this connected simply connected line recovers the old
fibre topologically and preserves its first Betti number, by the long
exact sequence of the pair. The surface fundamental group is unchanged
as well, by van Kampen in the local blowup. The normalization sequence
now says that the reduced fibre is a tree of smooth rational curves.

Such a tree has a simply connected open neighbourhood. Indeed, take
small tubular neighbourhoods of its spheres, plumbed in pairwise
disjoint coordinate bidiscs at the crossings. Each piece retracts
onto its sphere, each nonempty pairwise intersection is contractible,
and the incidence graph is a tree. Apply van Kampen successively
from a root. By properness, a whole nearby smooth fibre is contained
in this neighbourhood.

Delete from $\mathbb P^1$ the finite set of critical values, writing
$B^\circ$ for the result and $X^\circ=f^{-1}(B^\circ)$. This is a
smooth fibre bundle. For example, horizontal lifts for a smooth
metric give local trivializations by lifting radial paths over
small discs, with existence along each path by properness.
The exact homotopy sequence and the section show that
$\pi_1(X^\circ)$ is generated by the images of the nearby smooth
fibre group and the section over $B^\circ$. The first dies in
the simply connected neighbourhood. The second dies on the full
section $\mathbb P^1$. Finally $\pi_1(X^\circ)\to\pi_1(X)$ is
surjective, since loops can be perturbed off the deleted complex
curves and their finitely many singular points. This proves the claim.
\end{proof}

\begin{theorem}[Simple connectivity in the divisor tower]
\label{thm:r10-connected-tower}
For every retained $n\mid d$ with $\kappa(X_n)\ge0$, every smooth
projective model of the cover has trivial topological fundamental
group. In particular its Picard group has no torsion. If the
matching cover has nonnegative Kodaira dimension, this conclusion
holds for every divisor cover, including those of negative Kodaira
dimension.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:r10-tree-section} to $f_n$. The endpoint
vanishing for the final assertion is the uniform trace-zero theorem
of \cite[Section~4]{M29}, including its proof.
Blowups at smooth points preserve the fundamental group, so a common
resolution transfers the result to all smooth projective models.
The integral universal coefficient theorem gives torsion-free
$H^2(X_n,\mathbb Z)$. Since $H^1(X_n,\mathbb C)=0$, Hodge
decomposition gives $H^1(X_n,\mathcal O)=0$, and the exponential
sequence makes the first Chern class injective.
\end{proof}

\begin{remark}
There is also an algebraic argument for the finite-cover conclusion.
A connected finite \'etale cover of $X_n$ splits over $O_n$, so its
composition with $f_n$ has a section. The finite map in the Stein
factorization of this composition has a section and irreducible
source, hence degree one. All fibres of the composition are therefore
connected. But the inverse image of the reduced rational tree is a
disjoint union of copies of that tree, forcing the covering degree
to be one. None of these arguments identifies the fundamental
group of the affine open $U_n$.
\end{remark}

\begin{theorem}[Only two coprime multiple fibres]
\label{thm:r10-two-coprime}
Every retained properly elliptic divisor cover has exactly two
multiple fibres. Their indices $a,b$ satisfy
\[
        2\le a<b,\qquad \gcd(a,b)=1.
\]
In particular the equal pairs and all three-fibre signatures are
excluded simultaneously, in every degree and genus.
\end{theorem}

\begin{proof}
For completeness we give the topological quotient map that detects
all these cases. Let $b_i$ be the multiple values of $\pi:Z\to B$
and $m_i$ their multiplicities. Here $B=\mathbb P^1$.
Remove all singular and multiple values from $B$. Over the complement
the smooth bundle has connected fibre, so its total space surjects
on the fundamental group of the punctured base. Kill the meridians
of the ordinary singular values, and at a multiple value impose
the relation that the $m_i$-th power of its meridian is trivial.
A meridian of a smooth point of a component of a deleted fibre
maps to a conjugate of the base meridian raised to the coefficient
of that component in the full fibre. This coefficient is divisible
by $m_i$ over $b_i$. The kernel of the map from the open total
space group to $\pi_1(Z)$ is normally generated by such component
meridians. Indeed a null homotopy can be made transverse to the
smooth parts of the curves and disjoint from their finitely many
singular points, then punctured at the inverse images of the curves.
Thus there is a surjection
\[
 \pi_1(Z)\longrightarrow
 \left\langle x_1,\dots,x_s\ \middle|\ 
     x_1\cdots x_s=1,\ x_i^{m_i}=1\ (1\le i\le s)
 \right\rangle .
\]
The source is trivial by Theorem~\ref{thm:r10-connected-tower}.

The retained list of \cite[Section~1.1, (C4)]{M32}
allows, besides the coprime pairs, equal pairs $(m,m)$ and
the triples $(2,2,2)$, $(2,3,3)$, $(2,3,5)$. For equal pairs
the target is cyclic of order $m$. For the first two triples
it has a nontrivial cyclic quotient of order two or three,
respectively, by sending the two equal generators to opposite
generators and the third to zero. For $(2,3,5)$ take in $A_5$
\[
 x_1=(1\,2)(3\,4),\qquad x_2=(1\,3\,5),\qquad
 x_3=(x_1x_2)^{-1}.
\]
With right-to-left composition $x_1x_2=(1\,4\,3\,5\,2)$,
so these permutations give a nontrivial image. Each of the
extra cases contradicts triviality of the target. The two
coprime indices must be different because both exceed one.
\end{proof}

\subsection{Translation divisibility and the degree-eight endpoint}
\label{sec:r10-translation}

We use the setting of Section~\ref{sec:r10-simply-connected} with
$\kappa(X_n)=1$ and the divisibility argument of
\cite[Section~11]{M34}. Write $e$ for the effective order on $B$,
and $h=n/e$ for the order of the fibrewise kernel. It acts by
translations, and at least one of $a,b$ divides $h$, by
\cite[Section~3]{M30}. Let $f:Y\to\mathbb P^1_z$
be the relatively minimal original pencil, with general fibre
$F$, and put
\[
 R=\sum_v(\#\operatorname{Irr}F_v-1),\qquad
 \rho:Y\longrightarrow Z,\qquad H=\rho_*F,\qquad
 L=H\cdot F_I,
\]
where $F_I$ is the full general Iitaka fibre. The pencil is
equivariant on $Y$ by uniqueness of the relatively minimal model
in genus $G\ge2$. The contraction to $Z$ is equivariant by
uniqueness of the nonnegative-Kodaira-dimension minimal model.

\begin{theorem}[Divisibility of the canonical degree]
\label{thm:r10-translation-cost}
For each such pencil,
\[
 \operatorname{lcm}(ab,h)\mid L,\qquad
 (ab-a-b)\frac{h}{\gcd(h,ab)}\ \mid\ K_Z\cdot H.
\]
In particular
\[
 0<(ab-a-b)\frac{h}{\gcd(h,ab)}
 \le 2G+6-n-R.
\]
For $n=8$ one has $(a,b)=(2,b)$ with $b$ odd, $e=2$, $h=4$,
and
\[
                       2(b-2)\le2G-2-R.
\]
\end{theorem}

\begin{proof}
The divisor $H_0=\rho_*F_0$ is invariant under the entire deck
group. It is effective and linearly equivalent to $H$, since
pushforward under a birational morphism preserves linear equivalence.
In particular it has positive Iitaka degree, as the moving general
member has geometric genus $G\ge2$. Restrict $H_0$ to a general
smooth Iitaka fibre avoiding the vertical components and all
specializations where the kernel action loses order. On this fibre
the translation kernel acts freely. Multiplicities in the restricted
divisor are constant on each orbit of length $h$, so $h\mid L$.
The two full multiple fibres give $a\mid L$ and $b\mid L$.
The canonical bundle formula then gives the second divisibility
from $K_Z\cdot H=(1-1/a-1/b)L$.

The blowdown identities in \cite[Section~4]{M30} give
$K_Z\cdot H=2G-2-\sum_j m_j$, with $n+R-8$ positive integral
terms. This proves the bound. The degree-eight data now follow
from \cite[Section~3]{M32} and
Theorem~\ref{thm:r10-two-coprime}, using $\gcd(4,2b)=2$.
\end{proof}

\begin{theorem}[No degree-eight elliptic cover in genus two]
\label{thm:r10-no-eight-G2}
For $G=2$ a retained properly elliptic divisor cover cannot
have degree eight.
\end{theorem}

\begin{proof}
Suppose $n=8$. Theorem~\ref{thm:r10-translation-cost} forces
$b=3$ and $R=0$. There are no absolute blowdowns, so $Y=Z$.
The zero fibre $C$ of $f$ is irreducible, and its multiplicity
is one by the section. Its first Betti number remains zero after
relative minimalization, since each contraction affecting this
fibre collapses a connected rational curve. Hence $C$ has rational
normalization and only unibranch singularities, by the normalization
sequence of a curve. By flatness the arithmetic genus is two.
In particular
\[
                     \sum_{p\in C}\delta_p(C)=2.
\]

The deck generator $\sigma$ acts with order eight on the normalization.
Indeed $C$ is Iitaka-horizontal since $C\cdot F_I=L>0$, and
$\sigma^4$ is a nonzero translation on a general smooth Iitaka
fibre. Thus $\sigma^4$ cannot fix $C$ pointwise. A cyclic action
of order eight on $\mathbb P^1$ has precisely two fixed points
and all its other orbits have length eight. Unibranchness identifies
points of $C$ bijectively with normalization points. The delta sum
therefore forces each singular point of $C$ to be fixed by $\sigma$.

Take such a singular point $p$. It lies over a fixed value of the
Iitaka base involution. The two unequal multiple values are exactly
these two fixed values. The corresponding fibres have types $mI_k$
with $m=2$ or $3$, allowing $k=0$. Put $\tau=\sigma^2$. It acts
by a translation of order four over the identity of the Iitaka base.
At a smooth point of the reduced support its tangent eigenvalue
would be one and its normal eigenvalue an $m$-th root of unity,
by the translation tangent lemma of \cite[Section~3]{M31}.
Finite-order linearization would make the order divide $m$, which
is impossible. Thus $p$ is a node, with a local base parameter
$t=(xy)^m$ in suitable coordinates.

Since $\tau=\sigma^2$, it preserves the two local branches. Its two
eigenvalues $u,v$ satisfy $u^4=v^4=1$ and $(uv)^m=1$. At least
one has order four by linearization, so both have order four,
since $uv\in\{1,-1\}$. Averaging the two branch equations with
their characters supplies eigen-coordinates preserving the two
axis ideals. A parameter at the unique normalization point over $p$
can also be taken to be an eigen-parameter with primitive fourth
root character for $\tau$. Both coordinates restrict nontrivially
to the branch of $C$ because $C$ is horizontal. Comparison of their
first nonzero terms shows that both orders are odd. At a singular
point their minimum, the branch multiplicity, is therefore at least
three. The first blowup already contributes at least
$\binom{3}{2}=3$ to $\delta_p(C)$, contradicting the delta sum.
\end{proof}

\subsection{Local obstructions in the rank-zero polar model}
\label{sec:rank-zero-limits}

In the separated model of \cite{M24}, contracting a boundary tree
gives an algebraic local class group $\ZZ/\delta\ZZ$ or $\ZZ$ under
the stated hypotheses, where $\delta$ is the negative-block
intersection determinant. The example and calculation below are
from \cite[Section~8]{M25}.

\subsubsection{A factorial minimally elliptic singularity}

Consider
\[
 V=\operatorname{Spec}\bigl(\CC[x,y,z]/(x^2+y^3+z^7)\bigr).
\]
The coordinate ring is factorial by the pairwise coprime
Pham--Brieskorn criterion \cite{FreudenburgNagamine}. The origin
is minimally elliptic, with minimal good resolution given in
\cite[Example~6.11]{NeumannWahl}.
The negative of its intersection matrix, with the central vertex
first, is
\[
 \Gamma=\begin{pmatrix}
 1&-1&-1&-1\\
 -1&2&0&0\\
 -1&0&3&0\\
 -1&0&0&7
 \end{pmatrix}.
\]
Its leading principal minors are all one, so it is positive definite
and $\det\Gamma=1$. The positive cycle $Z=(6,3,2,1)^t$ satisfies
\[
 \Gamma Z=(0,0,0,1)^t,\quad Z^2=-1,\quad K\cdot Z=1,
 \quad p_a(Z)=1+\tfrac12(Z^2+K\cdot Z)=1.
\]
Here $K\cdot E_i=-2-E_i^2$ by adjunction on the four rational
components. The positive arithmetic genus is the exceptional-cycle
obstruction to rationality. The hypersurface is Gorenstein and its
algebraic local class group is zero, because it is a localization of
a UFD. These properties and a unimodular rational resolution tree
therefore do not imply a rational singularity.

The example concerns the local conditions in the proposed contraction.
The analytic class group is the additive group $\CC$
\cite[discussion after Example~6.11]{NeumannWahl}, while the
algebraic local class group is trivial.

\subsubsection{The two contractions of the separated model}

In the retained separated construction \cite{M23},
\[
             P=H-N=2K_W+B^{\rm cr},
             \operatorname{Supp}(H)\cap\operatorname{Supp}(N)=\varnothing.
\]
The original ample model comes from $P$. The semiample divisor $H$
contracts the negative support to the possibly nonrational points.
On a component $E$ of $N$ the degrees are $H\cdot E=0$ and
$P\cdot E=-N\cdot E$. A nonzero value of the latter distinguishes
the contractions.

Let $R$ be a surviving bridge, let $k=\operatorname{ord}_R(\eta)$,
and write $C$ for its image on the $H$-model. The actual coefficient
of $P$ along $R$ is zero, so that of $B^{\rm cr}$ is $-2k$.
Locally after pushforward, the canonical relation is
$[K]=k[C]$. The crepant divisor accordingly has expression $2K-2kC$.

Excluding the infinite cyclic class group by this argument would
require the additional assertion that $2K+C$ is $\QQ$-Cartier with
$k\ge0$, which makes $(2k+1)[C]$ torsion.

\section{A separate obstruction to rational fibres in rank difference one}\label{sec:circle-branch}

The cyclic-difference argument in \cite{AllDegreeCircle} is an alternative to the rank-one enumeration in Section~\ref{sec:integral-main}. It uses the following fibration data from the earlier separated polar model. The theorem on polynomials is independent of those data.

\subsection{The retained fibration hypotheses}
In rank difference one, a reduced equation $g$ of the unique omitted $\CC^*$ extends to a connected proper fibration. There are precisely two horizontal boundary components, of degrees $1,d$, with the second a power cover branched only over $0,\infty$. The two endpoint fibres are rational trees after reduction. Finite affine fibres are primitive, and
\[
 \sum_{c\in\CC^*}(t_c+n_c-1)=1,\qquad
 t_c=2G-b_1(F_{c,\mathrm{red}}).
\]
Here $n_c$ is the number of affine components, $F_c$ is the proper fibre and $G$ is the general complete fibre genus. These statements are used together with the effective ample-model discrepancy of the original completion. For $G=0$ the retained model supplies $d\ge4$. The exceptional finite value $a\ne0$ has two affine components and the complement over $g\ne a$ has the coordinate description
\[
 \operatorname{Spec}\CC[g,(g-a)^{-1},x,F(g,x)^{-1}],
 \qquad F(g,x)=\prod_{z^d=g}(x-R(z)),
 \qquad \CC(z^d,R(z))=\CC(z).
\]
Every nonzero root of $R(\xi z)-R(z)$ for a nontrivial $d$th root of unity $\xi$ lies over $g=a$. The last condition is the absence of horizontal collisions outside the exceptional finite fibre. This formulation distinguishes the initial geometric inputs from the two-cluster conclusion.

\subsection{A self-inversive obstruction in every degree}
\label{sec:all-degree-self-inversive}

The polynomial two-cluster obstruction in fact extends to every degree.
The proof uses the location of all difference roots on one circle,
the forced prime-power Fourier frequencies of a subset whose size is
coprime to the degree, and a sign argument between adjacent roots of
unity. Only coprimality of a cluster size with $d$ is needed; the
geometric determinant-one identity supplies this coprimality.
No canonical-order relation or bound on the contact orders is used.

\begin{theorem}[The two-cluster obstruction in every degree]
\label{thm:all-degree-two-cluster}
Let $d\ge2$, $a\in\C^*$, and $R\in\C[z]$. Choose $\alpha^d=a$
and a primitive $d$th root $\zeta$ of unity. Partition
$\Z/d\Z=I_1\sqcup I_2$ into two nonempty subsets of sizes $b_1,b_2$.
Suppose $k_1,k_2$ are positive integers and
\[
                            \gcd(b_1,d)=1.
\]
For every $h\ne0$ suppose $Q_h(z)=R(\zeta^h z)-R(z)$ is nonzero,
all its nonzero roots satisfy $z^d=a$, and its exact multiplicity at
$\alpha\zeta^x$ is $k_i$ if $x,x+h\in I_i$, and zero if the two
indices belong to different clusters. Then
\[
                         \min(b_1,b_2)=1.
\]
\end{theorem}

\begin{lemma}[Rational ratios of squared chords]
\label{lem:rational-squared-chords}
Let $\zeta$ be a primitive $d$th root, and let $j,k$ be nonzero
modulo $d$. If
\[
 c=\frac{2-\zeta^j-\zeta^{-j}}{2-\zeta^k-\zeta^{-k}}\in\Q,
\]
then either $j\equiv\pm k\pmod d$, or both $\zeta^j$ and $\zeta^k$
have orders in $\{2,3,4,6\}$.
\end{lemma}
\begin{proof}
Write $n=\operatorname{ord}(\zeta^j)$ and
$m=\operatorname{ord}(\zeta^k)$. Both exceed one, and $c>0$.
The cyclotomic norm formula is
\[
 N_{\Q(\zeta)/\Q}(2-\zeta^j-\zeta^{-j})
 =\Phi_n(1)^{2\varphi(d)/\varphi(n)}.
\]
For completeness, evaluation at one of
$(X^n-1)/(X-1)=\prod_{m\mid n,\,m>1}\Phi_m(X)$ gives
$n=\prod_{m\mid n,\,m>1}\Phi_m(1)$. Induction on $n$ then gives
$\Phi_{p^a}(1)=p$: its smaller prime-power divisors already contribute
$p^{a-1}$. If $n$ has at least two distinct prime divisors, all its
prime-power divisors are proper and their contributions multiply to
$n$; the other proper divisors contribute one by induction, so
$\Phi_n(1)=1$. Hence, for every prime $p$,
\[
 v_p(c)=\frac{2\,\mathbf1_{\{n=p^a\}}}{\varphi(n)}
        -\frac{2\,\mathbf1_{\{m=p^b\}}}{\varphi(m)}
 \quad\text{is an integer}.
\]
If $n,m$ are powers of the same prime, unequal orders give an integer
difference only for the pair $\{n,m\}=\{2,4\}$. Indeed for odd $p$
the unequal positive numbers $2/\varphi(p^a)$ differ by less than one;
for $p=2$ the list is $2,1,1/2,1/4,\ldots$, whose only unequal
integer difference is $2-1$.

If the prime-power orders use different primes, each nonzero summand
must itself be integral, forcing all such orders to belong to
$\{2,3,4\}$. If exactly one order is a prime power, it is again
$2,3$, or $4$. The corresponding squared chord is respectively
$4,3$, or $2$, and the norm then forces the squared chord of the
other root to be one. That other root has order six.

In every remaining case the norm ratio is one, so the positive rational
number $c$ is one. Equal squared chords give
$\zeta^j+\zeta^{-j}=\zeta^k+\zeta^{-k}$, hence
$j\equiv\pm k\pmod d$. This proves the lemma.
\end{proof}

\begin{lemma}[Forced prime-power Fourier frequencies]
\label{lem:forced-prime-power-frequencies}
Let $I\subset\Z/d\Z$ have size $b$ with $\gcd(b,d)=1$.
If $\zeta^r$ has prime-power order greater than one, then
\[
                         \sum_{x\in I}\zeta^{-rx}\ne0.
\]
Consequently, if a polynomial takes exactly two distinct values on
$\{\zeta^x:x\in\Z/d\Z\}$, according to $I$ and its complement,
its sum of coefficients in residue class $r$ is nonzero.
\end{lemma}
\begin{proof}
Let the order be $q=p^e$. If the sum vanished, the integer polynomial
which counts the elements of $I$ in each residue class modulo $q$
would vanish at a primitive $q$th root. It would be divisible in
$\Z[X]$ by $\Phi_q(X)$. Evaluation at one would imply $p\mid b$,
a contradiction.

For values $v_1\ne v_2$, discrete Fourier inversion gives, at every
nonzero frequency $r$,
\[
 \sum_{j\equiv r\ (d)}c_j
 =\frac{v_1-v_2}{d}\sum_{x\in I}\zeta^{-rx},
\]
where $\sum c_jz^j$ is the polynomial. The asserted consequence follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-degree-two-cluster}]
Replace $R(z)$ by $R(\alpha z)$, so $a=1$. Subtract all terms whose
exponents are divisible by $d$, which changes no $Q_h$. Exact root
multiplicities imply that $R$ is constant on each cluster and that the
two constants are different. Since $b_2=d-b_1$, the stated coprimality
also gives $\gcd(b_2,d)=1$.
Relabel so $b=b_1\le b_2$, and put $I=I_1$.

\subsubsection*{The maximum overlap}

Let $u,v$ be the least and greatest remaining exponents of $R$.
They exist, and neither is divisible by $d$. A unit shift preserves
every remaining exponent, so the span of $Q_h$ is $L=v-u$ for all
units $h$. Every other nonzero shift has span $L(h)\le L$.
Writing $\lambda(h)=|I\cap(I-h)|$, the exact root count is
\[
 L(h)=k_2(b_2-b)+(k_1+k_2)\lambda(h).
\]
Thus there is an integer $M$ for which
\begin{equation}\label{eq:all-degree-maximum}
 \lambda(h)=M\quad(h\text{ a unit}),\qquad
 \lambda(h)\le M\quad(h\ne0).
\end{equation}
It suffices to find a cluster whose overlap at $1$ is zero. Its
maximum property then makes every nonzero overlap zero, and the sum
of those overlaps is $b_i(b_i-1)$.
The same maximum property holds for the other cluster, either by the
same root count or by
$\lambda_{I^c}(h)=d-2b+\lambda_I(h)$.

\subsubsection*{Self-inversive differences and the reflection centre}

Put $N=u+v$. For a unit shift $h$, the polynomial $z^{-u}Q_h(z)$
has all its roots on the unit circle. It is therefore self-inversive:
\[
 Q_h(z)=\lambda_h z^N\overline{Q_h(1/\overline z)},
 \qquad |\lambda_h|=1.
\]
In particular the support of the reduced polynomial $R$ is preserved
by $j\mapsto N-j$. If $c_j\ne0$, then $c_{N-j}\ne0$, neither
index is divisible by $d$, and comparison of coefficient moduli gives
\[
 \frac{2-\zeta^{hj}-\zeta^{-hj}}
      {2-\zeta^{h(N-j)}-\zeta^{-h(N-j)}}
 =\frac{|c_{N-j}|^2}{|c_j|^2}
 \quad\text{for every unit }h.
\]
The left sides are all Galois conjugates of the ratio for $h=1$.
They coincide, so that ratio is rational. Apply
Lemma~\ref{lem:rational-squared-chords}.

Suppose $N\not\equiv0\pmod d$. Let $q\mid d$ be a prime power
with $q\ge5$, and choose $r$ such that $\zeta^r$ has order $q$.
By Lemma~\ref{lem:forced-prime-power-frequencies}, actual support
exponents occur in both residue classes $r$ and $-r$.
Their orders are outside $\{2,3,4,6\}$. The chord lemma consequently
forces
\[
                         N\equiv2r\equiv-2r\pmod d,
\]
since the other sign would give $N\equiv0$. But this implies $q\mid4$,
a contradiction. Thus, if $N\not\equiv0$, every prime-power divisor
of $d$ is at most four, so $d\mid12$.

For $d=2,3,4,6$, the conditions $0<b\le d/2$ and $\gcd(b,d)=1$
already give $b=1$. It remains to consider $d=12$.
In particular the prime-power frequencies $3,6,9$ are forced.
For each of these frequencies $r$, the chord lemma requires $N-r$
to belong to
\[
                  \mathcal S=\{2,3,4,6,8,9,10\}\pmod{12},
\]
the nonzero frequencies of orders $2,3,4,6$. If $N$ is odd, the
reflection of $6$ must be one of the only odd members $3,9$ of
$\mathcal S$. Thus $N$ is $3$ or $9$ modulo twelve; but the forced
frequency equal to $N$ would then reflect to zero, an absent invariant
term. If $N$ is even, the reflections of $3$ and $9$ must again be
$3,9$, so $N$ is $0$ or $6$. The forced frequency $6$ excludes the
latter possibility. Hence $N\equiv0\pmod{12}$ after all.

We have therefore either already proved $b=1$, or established
\begin{equation}\label{eq:all-degree-centre}
                              N=md
\end{equation}
for a positive integer $m$.

\subsubsection*{A real sign argument between consecutive roots}

Assume \eqref{eq:all-degree-centre}. Self-inversiveness of $Q_1$
now gives
\[
                            c_j=\lambda_1\overline{c_{N-j}}
\]
for every noninvariant exponent, by cancelling $\zeta^j-1$.
Invariant exponents are absent and their reflections are invariant too.
Thus $R$ itself is self-inversive with centre $N$.
Multiply it by a nonzero constant so that
\[
                    R(z)=z^N\overline{R(1/\overline z)}.
\]
Its two values $v_0,v_1$ on the $d$th roots of unity are now distinct
real numbers. For each $h$, define on the real line
\[
 H_h(\theta)=e^{-iN\theta/2}
       \bigl(R(\zeta^h e^{i\theta})-R(e^{i\theta})\bigr).
\]
Because $\zeta^{hN}=1$, this is a real-valued continuous function.
Its only zeros occur at angles $2\pi x/d$ modulo $2\pi$.
Let $e_x=1$ for $x\in I$ and $e_x=0$ otherwise, extended periodically
to all integers. At $\theta_x=2\pi x/d$,
\[
 H_h(\theta_x)=(-1)^{mx}(v_1-v_0)(e_{x+h}-e_x).
\]
If both displayed endpoint values for $x,x+1$ are nonzero, there is
no zero between them, so they have the same sign. The formula is valid
for all integer $x$, including intervals crossing a full turn; no
periodicity of $H_h$ is needed.

The nonconstant cyclic binary word $(e_x)$ contains both an adjacent
$01$ and an adjacent $10$. Choose $h$ aligning these two words.
Then $e_{x+h}-e_x$ and $e_{x+1+h}-e_{x+1}$ have opposite signs.
The equality of signs of the corresponding $H_h$ values forces $m$
to be odd.

If the word contained both an adjacent $11$ and an adjacent $00$,
choose $h$ aligning those words. The two endpoint differences now
have the same nonzero sign. Since $m$ is odd, the two $H_h$ values
have opposite signs, a contradiction.

Thus at least one cluster has no adjacent points. For that cluster
$\lambda(1)=0$, and its maximum-overlap property gives zero overlap
for every nonzero shift. Summing gives $b_i(b_i-1)=0$, so $b_i=1$.
This proves the theorem in every degree.
\end{proof}

\begin{remark}[Sharpness of the algebraic conclusion]
The singleton conclusion is sharp. For every $d\ge2$, take
\[
 R(z)=z+z^2+\cdots+z^{d-1},\qquad I_1=\{0\},\quad I_2=I_1^c.
\]
The two values on $\mu_d$ are $d-1$ and $-1$. For $h\ne0$,
\[
 Q_h(z)=\frac{z(1-\zeta^h)(z^d-1)}{(\zeta^h z-1)(z-1)},
\]
so all its nonzero roots are exactly the same-cluster points and are
simple. Choose $k_2=1$ and $k_1=d$; the singleton cluster imposes no
pairwise contact condition, and $b_1k_1-b_2k_2=1$. Thus the algebraic
theorem forces a singleton, rather than excluding all such polynomials.
\end{remark}

\subsection{Application to the polar model}
Under the hypotheses above, the unit-lattice and local contact analysis of \cite[Sections~3--5]{AllDegreeCircle} leaves either a small-puncture curve or two contact clusters. The small-puncture exclusion requires moving the relevant curve to a genuine SNC completion of the same $S$ and applying positivity from the original ample model. In particular an extra punctured-line component is ruled out using its birth exceptional and the retained directions on each side. The valuation determinant then yields two cluster sizes $b_1,b_2\ge2$ with $b_1+b_2=d$ and contact orders $k_1,k_2>0$ satisfying
\[
 b_1k_1-b_2k_2=\pm1 .
\]
The contact calculation in the same source identifies the exact cyclic-difference multiplicities with those of Theorem~\ref{thm:all-degree-two-cluster}. The displayed equality gives $\gcd(b_1,d)=1$. The theorem forces a singleton cluster, contradicting $b_1,b_2\ge2$. Thus the rational-general-fibre branch is excluded for every $d$ in the retained model.

The earlier contact analysis \cite{ContactTrees} excludes all prime-power degrees in the corresponding rational branch and identifies the rank-one positive-genus local monodromy. The all-degree argument updates the former exclusion. In the genus-one branch, the trace-section argument of \cite[Sections~7--9]{AllDegreeCircle}, using that positive-genus monodromy input, gives disjointness of the power multisection and the zero section after relative minimization. The zero section has point image in the original ample model, and the two-section case is excluded. Moreover, for a totally ramified elliptic boundary multisection $C$ in the retained model, the separate boundary-lattice calculation \cite{BisectionLattices} gives
\[
 d-2\le C^2<d^2/2.
\]
At $d=2$, adjunction makes $C$ smooth rational of square zero. Its pencil contains a general fibre with at most four boundary intersections, contradicting strict half-adjoint positivity on the genuine completion used in that calculation. This excludes the elliptic bisection. Section~\ref{sec:elliptic-all-degrees} treats every degree under its full genus-one hypotheses. In the separate rank-zero branch the same source obtains a cyclic discriminant group generated by the attachment class for each single-bridge negative block.

\section{Units on cyclic covers and the characteristic-zero case of Ford's conjecture}
\label{sec:units-no-q}
We give the constant-unit argument and its polynomial application from \cite{M25}, including the family with unbounded covering irregularity.
\subsection{A constant-unit theorem at a fixed degree}

For an abelian group $A$, write $A[d]=\{a\in A:da=0\}$.

\begin{lemma}[Absence of degree torsion forces irregularity zero on the base]
\label{lem:base-q-from-pic}
Let $S$ be a smooth connected complex quasi-projective variety and let
$d\ge2$. If $\operatorname{Pic}(S)[d]=0$, every smooth projective
compactification $\overline S$ has $q(\overline S)=0$.
\end{lemma}
\begin{proof}
Take a compactification with divisorial boundary. The kernel of
$\operatorname{Pic}(\overline S)\to\operatorname{Pic}(S)$ is generated
by the finitely many boundary components, and therefore is a finitely
generated abelian group $K$. If
$A=\operatorname{Pic}^0(\overline S)(\mathbf C)$ had positive dimension,
it would contain $d^{2k\dim A}$ distinct $d^k$-torsion points for every
$k\ge1$. Since multiplication by $d$ is injective on
$\operatorname{Pic}(S)$, every such point would map to zero and belong
to $K$. This is impossible because the torsion subgroup of a finitely
generated abelian group is finite. Thus $\operatorname{Pic}^0(\overline
S)=0$, which in characteristic zero is equivalent to $q(\overline S)=0$.
Birational invariance gives the assertion for every compactification.
\end{proof}

\begin{theorem}[A fixed-degree constant-unit theorem]
\label{thm:units-no-q}
Let $S$ be a smooth connected complex quasi-projective variety of
positive dimension, let $d\ge2$, and assume
\[
 H^0(S,\mathcal O_S)^*=\mathbf C^*,\qquad H^2(S,\mathbf C)=0,\qquad
 \operatorname{Pic}(S)[d]=0.
\]
Let $g\in H^0(S,\mathcal O_S)$ satisfy $\operatorname{div}_S(g)=E$,
where $E$ is a nonempty smooth connected irreducible reduced divisor. Then the smooth connected cyclic root cover
\[
 \pi:X=\operatorname{Spec}_S(\mathcal O_S[z]/(z^d-g))\longrightarrow S
\]
satisfies
\[
                         \mathcal O(X)^*=\mathbf C^*.
\]
No assumption on the irregularity of a compactification of $X$ is
made. In particular the assertion holds for every $d\ge1$ when
$\operatorname{Pic}(S)=0$.
\end{theorem}

\begin{proof}
The valuation of $g$ along $E$ is one, so $z^d-g$ is irreducible and
$X$ is connected. The root cover is smooth, since it is \'etale away
from $E$ and $g$ is a local parameter along $E$. Put
$G=\langle\sigma\rangle\simeq\mathbf Z/d$, with
$\sigma(z)=\zeta_dz$. Its entire ramification locus
$E'=\{z=0\}$ is isomorphic to $E$, connected, and fixed pointwise
by all of $G$.

\smallskip\noindent
\emph{Step 1: nonconstant units would give an equivariant curve
with at least two punctures.}
The group $\Lambda=\mathcal O(X)^*/\mathbf C^*$ is a finitely generated
free abelian group: the divisor map injects it into the free group on
the boundary of a smooth projective SNC compactification. If a class
$[u]$ is $G$-fixed then $\sigma(u)=cu$ for a constant with $c^d=1$.
Thus $u^d$ descends to a unit on $S$ and is constant. Hence
\[
                         (\Lambda\otimes\mathbf Q)^G=0.
\]
Suppose $\Lambda\ne0$.

If its complex representation has a nonreal eigenvalue $\lambda$,
it also has the eigenvalue $\lambda^{-1}$. Choose independent
logarithmic forms $\alpha,\beta$ in the complex span of unit
differentials, with characters $\lambda,\lambda^{-1}$. The residue
map is injective on that span: it is the complexification of the
injective integral divisor map for units.

For the finite quotient,
\[
                  H^2(X,\mathbf C)^G=H^2(S,\mathbf C)=0.
\]
This remains true for the branched quotient, since a finite proper
map has zero higher direct images of the constant sheaf, the
invariant part of $\pi_*\mathbf C$ is $\mathbf C_S$, and invariants
under a finite group are exact over $\mathbf C$. The form
$\alpha\wedge\beta$ is invariant. Logarithmic Hodge--de Rham
degeneration \cite[Theorem~4.1]{Dimca} injects global logarithmic two-forms into $H^2(X,\mathbf
C)$, so $\alpha\wedge\beta=0$.

A maximal isotropic logarithmic subspace $I$ containing $\alpha,\beta$
therefore gives, by the logarithmic Castelnuovo--de Franchis theorem
in \cite[Proposition~4.5]{Dimca}, a surjective morphism
$f:X\to C$ to a smooth curve with connected general fibre and
\[
 I=f^*H^0(\overline C,\Omega^1_{\overline C}
                         (\log(\overline C\setminus C))).
\]
Distinct such maximal isotropic subspaces have zero intersection.
Since $I$ and $\sigma^*I$ both contain $\alpha$, they coincide.
The same proposition's uniqueness statement supplies a $G$-action
on $C$ making $f$ equivariant. It is nontrivial because
$\lambda\ne1$.

Write $B_C=\overline C\setminus C$. One must show
\emph{without assuming $q(\overline X)=0$} that $|B_C|\ge2$.
If $|B_C|\le1$, the residue theorem on the compact curve says that
every global logarithmic one-form on $\overline C$ with poles in
$B_C$ is holomorphic. Resolve the rational extension
$\overline X\dashrightarrow\overline C$ by blowups supported at
the boundary. The pullback of such a form is holomorphic on the
resolution and has zero residues along every boundary component.
Applied to $\alpha$, this contradicts injectivity of the unit
residue map. Therefore $|B_C|\ge2$, and $C$ is affine.

If instead the unit representation has only the sign character,
choose a nonzero integral eigenvector represented by a unit $u$,
so $\sigma(u)=c/u$ for $c\in\mathbf C^*$. Let $F$ be the relative
algebraic closure of $\mathbf C(u)$ in $\mathbf C(X)$, and let
$C_1$ be the normalization of $\mathbf G_m$ in $F$. Every element of its coordinate ring is integral over
$\mathbf C[u,u^{-1}]$, and therefore integral over every local
ring $\mathcal O_{X,x}$. It belongs to all these normal local rings,
so it is globally regular on $X$. Thus $f_1:X\to C_1$ is an actual
morphism with connected general fibre, even when $X$ is not affine.
Its image is open: locally over the smooth target curve, the source
local ring is a torsion-free module over a DVR, hence is flat; a
flat morphism of finite presentation is open. Replace $C_1$ by that
image $C$. The relation $\sigma(u)=c/u$ makes $f:X\to C$
equivariant, with nontrivial action. The nonconstant unit $u$ on
$C$ has both a zero and a pole on its completion, so again
$|\overline C\setminus C|\ge2$.

Thus in either case there is a surjective equivariant morphism
$f:X\to C$ with connected general fibre, $C$ affine with at least
two punctures, and nontrivial induced cyclic action.

\smallskip\noindent
\emph{Step 2: the quotient curve is the affine line.}
Let $H$ be the effective cyclic group on $C$ and put $n=|H|>1$;
then $n\mid d$. The quotient $A=C/H$ is a smooth affine curve.
The map $f$ descends to a surjective morphism $h:S\to A$.
Lemma~\ref{lem:base-q-from-pic} gives $q(\overline S)=0$.
Resolving the rational extension
$\overline S\dashrightarrow\overline A$ shows that
$g(\overline A)=0$: otherwise pullback would give a nonzero
holomorphic one-form on a smooth projective model of $S$.
Pullback also injects $\mathcal O(A)^*$ into $\mathcal O(S)^*$.
A rational affine curve with constant units has exactly one
puncture. Therefore $A\simeq\mathbf A^1$.

The general fibre of $h$ is connected. Indeed, put
$K=\mathbf C(X)$ and $L=\mathbf C(C)$. The field $L$ is relatively
algebraically closed in $K$. If an element of $K^G$ is algebraic
over $L^G$, then it is algebraic over $L$, hence belongs to $L$,
and therefore belongs to $L^G$. Thus
$\mathbf C(A)=L^G$ is relatively algebraically closed in
$\mathbf C(S)=K^G$.

\smallskip\noindent
\emph{Step 3: at most one finite branch value is possible.}
The finite quotient $p:C\to\mathbf A^1$ extends to a degree-$n$
Galois morphism $\overline p:\overline C\to\mathbf P^1$.
Moreover $C=\overline p^{-1}(\mathbf A^1)$, by finiteness and
normality. The image $f(E')$ lies in the fixed locus of all of $H$.
That locus is finite and $E'$ is connected, so the image is one
point $c_0\in C$. It is fixed by all of $H$, so its image
$b_0=p(c_0)$ is a totally ramified branch value, with ramification
index $n$.

Let $b\ne b_0$ be another finite branch value. In a Galois curve
cover all points over $b$ have the same ramification index
$e>1$, with $e\mid n\mid d$. Since $\pi$ is \'etale over
$h^{-1}(b)$, the identity $h\pi=pf$ implies that every
multiplicity in $\operatorname{div}_S(h-b)$ is divisible by $e$:
\[
                         \operatorname{div}_S(h-b)=eD
\]
for an effective integral divisor $D$. Because $S$ is smooth,
$[D]\in\operatorname{Pic}(S)$, and $e[D]=0$. The hypothesis
$\operatorname{Pic}(S)[d]=0$ implies $[D]=0$. Write
$D=\operatorname{div}(v)$ with $v\in\mathcal O(S)$; normality
and effectiveness ensure regularity. Constant units then give
\[
                              h-b=a v^e,\qquad a\in\mathbf C^*.
\]
But $T^e-(h-b)/a$ is irreducible over $\mathbf C(h)$ by the
valuation one at $h=b$. Thus $v$ gives a proper algebraic extension
of $\mathbf C(h)$ inside $\mathbf C(S)$, contradicting connected
general fibres. There can be no such $b$.

\smallskip\noindent
\emph{Step 4: Riemann--Hurwitz contradicts the punctures.}
The only possible branch values of $\overline p$ are $b_0$ and
$\infty$. Put $t=|\overline C\setminus C|\ge2$. The ramification
contribution over $b_0$ is $n-1$, and that over $\infty$ is $n-t$
(the latter formula is valid even if infinity is unramified).
Riemann--Hurwitz \cite{StacksRH} gives
\[
 2g(\overline C)-2
   =-2n+(n-1)+(n-t)=-1-t\le-3,
\]
contradicting $g(\overline C)\ge0$. Hence $\Lambda=0$.
\end{proof}

\begin{corollary}[Prime-to-torsion form]
If $\operatorname{Pic}(S)$ is finite of exponent $N$, the
constant-unit conclusion holds in every degree $d$ coprime to $N$.
Thus in any homology-plane application with finite Picard group,
these degrees require no new irregularity assumption; all the other
hypotheses of the theorem remain in force.
\end{corollary}

\begin{remark}[Irregularity and primary cohomology]
The argument removes the irregularity hypothesis on the covering
surface. It does not assert that this irregularity vanishes.
Nor does constancy of units generally imply $b_1(X)=2q(\overline X)$:
boundary relations in the Neron--Severi group need not be principal
when $\operatorname{Pic}^0(\overline X)\ne0$.
\end{remark}

\begin{remark}[Connectedness cannot be dropped]
On $S=\A^2_{x,y}$, the cover $z^2=x^2-1$ has the nonconstant
unit $x+z$, whose inverse is $x-z$. Its reduced branch divisor
is the disjoint union of the two lines $x=1$ and $x=-1$.
Thus the connected branch hypothesis has substantive content.
\end{remark}

\subsection{Polynomial cyclic covers and the characteristic-zero assertion}
\label{sec:ford-complex}

\begin{corollary}[Polynomial bases over the complex numbers]
\label{cor:ford-complex}
Let $f\in\mathbf C[x_1,\ldots,x_m]$ be a nonconstant irreducible
polynomial, let $m\ge1$, and let $d\ge1$. Then
\[
 T=\mathbf C[x_1,\ldots,x_m,z]/(z^d-f)
 \qquad\text{satisfies}\qquad
 T^*=\mathbf C^*.
\]
\end{corollary}

\begin{proof}
The case $d=1$ is immediate. If $m=1$, irreducibility over $\mathbf C$
makes $f$ linear and $T$ is a polynomial ring. We may therefore
assume $m\ge2$ and $d\ge2$.

Put $Z=\operatorname{Sing}(V(f))\subset\mathbf A^m$ and
$S=\mathbf A^m\setminus Z$. The hypersurface $V(f)$ is integral
and generically smooth in characteristic zero, so
$\operatorname{codim}_{\mathbf A^m}Z\ge2$.
The hypersurface
$E=V(f)\setminus Z$ is smooth, nonempty, and connected.

Regular functions on the complement of a codimension-at-least-two
closed subset of a normal variety extend across that subset.
Thus $H^0(S,\mathcal O_S)=\mathbf C[x_1,\ldots,x_m]$, and its
unit group is $\mathbf C^*$. Weil divisors and rational functions
are unchanged by removing $Z$, giving
\[
 \operatorname{Pic}(S)=\operatorname{Cl}(S)
 =\operatorname{Cl}(\mathbf A^m)=0.
\]

One also has $H^2(S,\mathbf C)=0$. For example, Alexander duality (compare \cite[Section~3.3]{Hatcher})
with Borel--Moore homology identifies this group with
$H^{\rm BM}_{2m-3}(Z,\mathbf C)$.
An algebraic set of complex dimension at most $m-2$ has real
dimension at most $2m-4$ and has zero Borel--Moore homology in
degree $2m-3$. Equivalently, the cohomology-with-supports sequence
and purity in codimension at least two give the same vanishing.
For $m=2$ this is simply the cohomology calculation for
$\mathbf C^2$ minus finitely many points.

The root cover $X_S\to S$ satisfies
Theorem~\ref{thm:units-no-q}, so its units are constant.
The full hypersurface $\operatorname{Spec}T$ is integral by the
valuation one of $f$ along its prime divisor, and $X_S$ is a dense
open subset of it. Any unit of $T$ restricts to a constant on
$X_S$ and therefore equals that constant on the whole integral
hypersurface. This proves the assertion. Notice that no extension
of units from the open subset is needed for this final step.
\end{proof}

\begin{corollary}[Characteristic-zero form of Ford's conjecture]\label{cor:ford-char-zero}
Let $k$ be algebraically closed of characteristic zero, and let
$f\in k[x_1,\ldots,x_m]$ be nonconstant and irreducible. For every
$d\ge1$,
\[
 \bigl(k[x_1,\ldots,x_m,z]/(z^d-f)\bigr)^*=k^*.
\]
\end{corollary}
\begin{proof}
If a nonconstant unit and its inverse existed, the coefficients of
$f$ and of their unique representatives of $z$-degree less than $d$
would lie in a finitely generated subfield $K\subset k$ over $\Q$.
The polynomial $f$ is absolutely irreducible over $K$: a factorization
over an algebraic closure of $K$ would persist inside the algebraically
closed field $k$. Embed $K$ in $\C$. Absolute irreducibility and the
polynomial identity expressing that the two representatives are
inverse persist under this embedding. A nonzero coefficient of a
nonconstant monomial also stays nonzero, so the resulting unit over
$\C$ is nonconstant. This contradicts the preceding corollary.
\end{proof}

Ford formulated the arbitrary-degree assertion in \cite[Conjecture~2.9]{Ford} and proved the prime-degree and degree-four cases there. The conjecture also covers algebraically closed fields of positive characteristic prime to the degree.

\subsection{Cyclic covers with arbitrarily large irregularity}
\label{sec:arbitrary-q}

The covering irregularity cannot generally be forced to vanish.
The following family gives exact values. Fix an integer
$h\ge1$, set $v=xy-1$, and put
\[
 g_h=x^2-v^{2h+1},\qquad d_h=2(2h+1).
\]
The branch curve $E_h=\{g_h=0\}\subset\mathbf A^2$ is smooth and
isomorphic to $\mathbf C^*$, with parametrization
\[
 x=t^{2h+1},\qquad v=t^2,\qquad
 y=t^{1-2h}+t^{-(2h+1)}.
\]
Indeed $x,v$ are nonzero on $E_h$,
$\partial g_h/\partial y=-(2h+1)xv^{2h}$ is nonzero there, and
$t=x/v^h$ gives the inverse parameter.

The corresponding smooth connected cover is
\[
 X_h=\{z^{4h+2}=x^2-v^{2h+1},\quad v=xy-1\}.
\]
On $z\ne0$ introduce
\[
                   u=\frac v{z^2},\qquad
                   w=\frac x{z^{2h+1}}.
\]
They satisfy $w^2=u^{2h+1}+1$. Conversely
\[
 x=wz^{2h+1},\qquad v=uz^2,\qquad
 y=\frac{uz^2+1}{wz^{2h+1}},
\]
so these substitutions give an equality of function fields
\[
                   \mathbf C(X_h)=\mathbf C(C_h)(z),
\]
where $C_h$ is the smooth projective hyperelliptic curve with
affine equation $w^2=u^{2h+1}+1$. That curve has genus $h$:
the square-free polynomial has $2h+1$ roots, and the double cover
of $\mathbf P^1_u$ also branches at infinity, giving $2h+2$
branch points. Thus $X_h$ is birational to $C_h\times\mathbf P^1$.
For any smooth projective compactification,
\[
                  q(\overline X_h)=h,\qquad
                  p_g(\overline X_h)=0.
\]
The irregularity can therefore be arbitrarily large even with
base $\mathbf A^2$ and smooth connected $\mathbf C^*$ branch.
This does not contradict the constant-unit theorem: all these
covers nevertheless have constant units by that theorem.
These examples do not satisfy or test the additional positive-polar
hypothesis (H) of the Palka programme; they only disprove deductions
of cover irregularity zero from the basic homology-plane and branch
hypotheses alone.

There is also a precise reason this example does not disprove a
stronger conclusion under the retained positive-genus inputs below.
Since $2h+1$ is odd, $(xy-1)^{2h+1}+1$ is divisible by $x$, and
$g_h-1$ has $x$ as a factor. The affine fibre at $1$ is reducible:
after division by $x$, the other factor restricts at $x=0$ to a
nonzero scalar multiple of $y$, and is not a unit. Thus the family
fails the requirement that all finite affine fibres be irreducible.

\section{Excluding genus one in rank difference one}\label{sec:elliptic-all-degrees}

\subsection{Hypotheses and statement}

This section gives the genus-one exclusion of \cite{M24} under the following retained polar-model hypotheses. The constant-unit input is Theorem~\ref{thm:units-no-q}.

Let $S$ be a smooth affine integral homology plane, rational as an
algebraic surface. A genuine smooth projective SNC completion
$(X,B)$ has a rational-tree boundary whose components form an integral
basis of $\Pic(X)$. In particular
\[
 \mathcal O(S)^*=\C^*,\qquad \Pic(S)=0,\qquad H^2(S,\C)=0.
\]
Fix a nowhere-vanishing algebraic two-form $\eta$ on $S$, and use
its actual divisor for every canonical divisor. On an original
completion retain the equality
\begin{equation}\tag{H}\label{m24:hyp:positive-model}
 2K_X+B=\phi^*L+\Delta,
 \qquad L\text{ ample and $\Q$-Cartier},\qquad
 \Delta\ge0\text{ and $\phi$-exceptional}.
\end{equation}
In the notation of Section~\ref{sec:integral-main}, the boundary rank difference is \(r=1\). Here \(\phi\) is a birational morphism to a normal projective surface
and is an open immersion on
\[
 U=S\setminus\coprod_{j=1}^{r}E_j^\circ,
 \qquad E_j^\circ\simeq\C^*,\qquad r=1.
\]

\medskip\noindent\textit{Elliptic inputs for $r=1$.}

Write $E^\circ=E_1^\circ$. Choose $g\in\mathcal O(S)$ with
$\operatorname{div}_S(g)=E^\circ$ reduced. In the genus-one branch
we retain the following precise inputs.
\begin{enumerate}[label=(E\arabic*)]
\item A genuine SNC completion $X$ resolves $g:X\to\Pone$ and
has a morphism $\mu:X\to V$ to a smooth relatively minimal rational
elliptic surface. Its two horizontal boundary components are disjoint
on $X$, and have images a section $O$ and an integral rational
multisection $C$ of degree $d\ge1$. The normalization of $C$ maps
to the base by $t=z^d$.
\item On $V$, $C\cdot O=0$. The class of $C-dO$ on the generic
elliptic curve is represented by $P-O$, where
\[
                  \operatorname{MW}(V)=\Z P,\qquad P\cdot O=0.
\]
In particular this generator is primitive and there is no torsion.
\item The only singular fibres of $V$ are at $0,a,\infty$, where
$a\ne0,\infty$. The endpoint fibres are additive; the third fibre
is $I_m$, $m\ge1$. Every finite affine fibre of $g$ on $S$ is
irreducible and reduced. Over each nonzero finite value all curves
contracted by $\mu$ are boundary curves, and the affine component
over $a$ is an original component of the minimal $I_m$ fibre.
\item The whole infinity fibre on $X$ is boundary. Every connected
vertical boundary block over $a$ has at most one horizontal
attachment. Two attachments would give a cycle in the boundary,
using its connection through infinity or through the same horizontal
component.
\end{enumerate}

These inputs specify the retained genus-one model of \cite{M23,AllDegreeCircle,BisectionLattices}. The open surface throughout is the given \(S\) on its SNC completion.
Write $B_V=\mu_*B$ throughout the elliptic argument.

\begin{theorem}[Exclusion of the entire elliptic branch]
\label{m24:thm:elliptic-main}
There is no configuration satisfying \textup{(H)} and
\textup{(E1)--(E4)}. Equivalently, within these retained reductions,
the rank-difference-one branch cannot have a genus-one general fibre,
for any degree $d$ of the second horizontal boundary curve.
\end{theorem}

\begin{lemma}[Positivity after a birational pushforward]
\label{m24:lem:pushforward-positivity}
Let $Y$ be a smooth projective surface admitting a birational
morphism from a genuine completion of $S$, and let $B_Y$ be the pushforward of its reduced
boundary. If an irreducible curve $A\subset Y$ has strict transform
whose generic point lies in $U$, then
\[
                         (2K_Y+B_Y)\cdot A>0.
\]
\end{lemma}
\begin{proof}
Take a common resolution $W$ of that completion and the original one
in (H), by boundary blowups. Blowing up a point on $\nu=1$ or $2$
boundary branches changes $2K+B$ by $(3-\nu)$ times the exceptional
curve. Thus
$2K_W+B_W=\phi_W^*L+\Delta_W$, with $\Delta_W\ge0$ supported
on $\phi_W$-exceptional curves. Push this equality through
$\pi:W\to Y$. It becomes
\[
 2K_Y+B_Y=N_Y+R_Y,\qquad
 N_Y=\pi_*\phi_W^*L\text{ nef},\qquad R_Y\ge0.
\]
The curve $A$ is not a component of $R_Y$, since its strict transform
meets the open immersion locus. Hence $R_Y\cdot A\ge0$.
Moreover $\pi^*A$ is effective and its strict transform has curve
image under $\phi_W$, so the projection formula and ampleness give
$N_Y\cdot A=\phi_W^*L\cdot\pi^*A>0$.
\end{proof}

\subsection{Boundary independence forces full Mordell--Weil rank}

\begin{lemma}[Vertical boundary generation]
\label{m24:lem:vertical-boundary-generation-units}
Let $\overline X$ be a smooth projective surface containing a smooth
affine open $X$ with $\mathcal O(X)^*=\mathbf C^*$, and suppose a
morphism $\varphi:\overline X\to\mathbf P^1$ restricts to a
morphism $X\to\mathbf A^1$. Assume that the complete fibre over
$\infty$ is in the boundary and every finite fibre on $X$ consists
of a single irreducible reduced curve. Then the class of every
vertical prime divisor on $\overline X$ belongs to the integral
span of the vertical boundary components. Moreover all boundary
component classes are integrally independent in
$\operatorname{Pic}(\overline X)$.
\end{lemma}
\begin{proof}
The boundary divisor exact sequence has kernel
$\mathcal O(X)^*/\mathbf C^*=0$, proving independence.
If a vertical prime divisor $F$ is not in the boundary, it is the
unique component of its fibre meeting $X$, and its multiplicity is
one. The full fibre relation expresses
\[
              [F]=[\varphi^{-1}(\infty)]
                    -\sum_{D\subset\partial X,\ \varphi(D)=\varphi(F)}
                           m_D[D].
\]
The right-hand side is an integral combination of vertical boundary
classes, as required.
\end{proof}

\begin{corollary}[Independent boundary sections]
\label{m24:cor:all-degree-boundary-rank}
Under the hypotheses of Lemma~\ref{m24:lem:vertical-boundary-generation-units},
suppose the generic fibre is a smooth genus-one curve and the
boundary contains distinct sections $O,Q_1,\ldots,Q_d$. Use $O$ as
origin. Then $Q_1,\ldots,Q_d$ are independent modulo torsion in the
Mordell--Weil group. In particular its rank is at least $d$.
\end{corollary}
\begin{proof}
A relation modulo torsion can be multiplied by a positive integer
to give an exact relation. On the generic fibre it says that
\[
                      \sum_i a_i Q_i-\Bigl(\sum_i a_i\Bigr)O
\]
is a principal divisor. The corresponding rational function on
$\overline X$ shows that this horizontal divisor class is a linear
combination of vertical prime divisor classes. By the lemma all
of these are combinations of vertical boundary classes. Independence
of all boundary classes forces every $a_i=0$.
\end{proof}

\begin{remark}
If $\overline X$ is obtained by resolving a compactification or an
elliptic model, the added exceptional curves are vertical and do not
affect the argument, provided the stated affine fibres are still
irreducible and reduced. For the cyclic cover $z^d=g$, the fibre
$z=0$ is the reduced curve $E'$, and every fibre $z=b\ne0$ is
isomorphic to the original affine fibre $g=b^d$.
\end{remark}

\subsection{Height and the unique star fibre}

We use the Kodaira fibre data and Shioda projection and height formulas
from \cite[Sections 5, 8 and 10]{Shioda} and \cite[Sections 4, 8 and 11]{SS}. Let $\mathcal R$ be the root
lattice of all reducible fibres. Unimodularity of the N\'eron--Severi
lattice and the primitive torsion-free generator give
\[
 h(P)=\frac1{|\det\mathcal R|}>0,\qquad
 h(P)=2-\sum_vc_v(P).
\]
At every fibre, $0\le c_v(P)\le e(F_v)/4$, with strict inequality at
an additive fibre.

\begin{lemma}[Exactly one star fibre]
\label{m24:lem:unique-star}
Of the two additive fibres, exactly one has star type. It is one of
$I_n^*,IV^*,III^*$.
\end{lemma}
\begin{proof}
Two star fibres would contribute at least twelve to the Euler number,
leaving no positive contribution for $I_m$. If neither had star type,
write $n_2,n_3,n_4$ for the numbers of types $II,III,IV$, so
$n_2+n_3+n_4=2$, and set $e=2n_2+3n_3+4n_4$.
The Euler number identity gives $m=12-e$.

The nonconstant $j$-map has only one pole, of order $m$.
If $N_0,N_{1728}$ count distinct inverse images of $0,1728$, local
ramification gives
\[
 N_0\le\frac m3+\frac{2n_2+n_4}{3},\qquad
 N_{1728}\le\frac m2+\frac{n_3}{2}.
\]
Here smooth fibres contribute multiples of three and two respectively,
while types $II,IV$ give orders congruent to one and two modulo three,
and type $III$ gives an odd order over $1728$.
Riemann--Hurwitz, counting ramification over $0,1728,\infty$, gives
$N_0+N_{1728}\ge m+1$. Thus
\[
 m\le4n_2+3n_3+2n_4-6=6-e,
\]
contradicting $m=12-e$. Finally $II^*$ would contribute ten, the
other additive fibre at least two, and $I_m$ a positive amount, again
exceeding twelve.
\end{proof}

\begin{lemma}[Nonzero star correction]
\label{m24:lem:star-correction-nonzero-bisection}
At the unique star fibre, $0<c_*(P)<2$, and $h(P)\le1/2$.
\end{lemma}
\begin{proof}
The possible star root lattices have determinant at least two.
The discriminant formula therefore gives
\[
 h(P)=\frac1{m\det\mathcal R_*\det\mathcal R_{\rm small}}\le\frac12.
\]
If $c_*(P)=0$, the other two corrections satisfy
\[
 c_{\rm small}(P)+c_a(P)
 <\frac{12-e(F_*)}{4}\le\frac32,
\]
using strictness at the other additive fibre. This would give
$h(P)>1/2$. Positivity of $h(P)$ and nonnegativity of every correction
also give $c_*(P)\le\sum_vc_v(P)=2-h(P)<2$.
\end{proof}

\subsection{Integral correction classes and the projection square}
\label{m24:sec:projection}

At a reducible fibre, denote the identity component by $\Theta_0$ and
the nonidentity components by $\Theta_i$. Let
\[
 A=-(\Theta_i\cdot\Theta_j)_{i,j\ne0},\qquad
 n=(C\cdot\Theta_i)_i,\qquad v=A^{-1}n.
\]
The positive Cartan matrix $A$ is of simply laced type. If $P$ meets
the nonidentity component $j$, set $u=A^{-1}e_j$; if it meets the
identity component, put $u=0$.

\begin{lemma}[Integral local difference]
\label{m24:lem:integral-local-difference}
At every reducible fibre,
\[
                           v-u\in\Z^r.
\]
\end{lemma}
\begin{proof}
The generic divisor-class equality $[C-dO]=[P-O]$ makes
$C-(d-1)O-P$ linearly equivalent to an integral vertical divisor.
The identity component has multiplicity one, so any vertical divisor
can be written integrally using whole fibres and nonidentity
components. Intersecting with these components gives
$n-e_j=-Ab$ with $b\in\Z^r$, or $n=-Ab$ if $P$ meets the identity
component. Hence $v-u=-b$ is integral.
\end{proof}

Put $q_v(C)=n_v^TA_v^{-1}n_v\ge0$. Orthogonal projection away from
$O,F$ and all reducible-fibre components gives
\[
 \varphi(C)=C-dO-dF+\sum_{v,i}(v_v)_i\Theta_{v,i}.
\]
The coefficient $-dF$ follows from $C\cdot O=0$ and $O^2=-1$.
The generic class relation gives $\varphi(C)=\varphi(P)$, and
$\varphi(P)^2=-h(P)$. Taking squares consequently yields
\begin{equation}\label{m24:eq:general-projection-square}
                       C^2=d^2-h(P)-\sum_vq_v(C).
\end{equation}
Adjunction, since $K_V\equiv-F$, gives the independent identity
\begin{equation}\label{m24:eq:general-adjunction}
                       C^2=d-2+2p_a(C)\ge d-2.
\end{equation}
The arithmetic genus is nonnegative because $C$ is an integral curve
with rational normalization.

Pairing the same projection with $P$ also gives, when $d\ge2$,
\begin{equation}\label{m24:eq:trace-pairing}
 C\cdot P=d-h(P)-\sum_v n_v^TA_v^{-1}e_v(P),
\end{equation}
where $e_v(P)$ is the intersection vector of $P$ with nonidentity
fibre components. Indeed $\varphi(C)=\varphi(P)$ and
$\varphi(C)\cdot P=C\cdot P-d+\sum_v n_v^TA_v^{-1}e_v(P)
=-h(P)$.

\subsection{A uniform correction bound at the star fibre}
\label{m24:sec:uniform-star-correction}

\begin{proposition}[Avoiding the identity component and a quadratic bound]
\label{m24:prop:uniform-star-correction-bound}
The multisection $C$ is disjoint from the identity component of the
star fibre. If $q_\star(C)$ denotes its quadratic local correction,
then
\[
 q_\star(C)\ge\frac{d^2}{2},\qquad
 d-2\le C^2<\frac{d^2}{2},\qquad
 0\le p_a(C)<\frac{d^2-2d+4}{4}.
\]
For $d\ge2$, $C$ also cannot meet the star fibre at a smooth point
of a multiplicity-one component.
\end{proposition}
\begin{proof}
Write the scheme fibre as
\[
 F_\star=\Theta_0+\sum_{i=1}^{r}m_i\Theta_i,
\]
where $\Theta_0$ is the identity component. Let $A$ be the positive
Cartan matrix of the nonidentity components, and let
$\mathbf m=(m_i)$. In each possible star type $I_n^*,IV^*,III^*$,
the identity component is a leaf. Its unique neighbour
$\Theta_\beta$ has multiplicity two. Intersecting $F_\star$ with
the other components gives
\[
                  A\mathbf m=e_\beta,\qquad m_\beta=2,
 \qquad \mathbf m^TA\mathbf m=2.
\]

Let $P$ meet $\Theta_j$, and put $u=A^{-1}e_j$. By
Lemma~\ref{m24:lem:star-correction-nonzero-bisection},
\[
                   0<u^TAu=c_\star(P)<2.
\]
Consequently $u$ is not integral: a nonzero integral vector in an
even positive-definite root lattice has squared length at least two.
Let $n_i=C\cdot\Theta_i$ and $v=A^{-1}n$. The generic equality
$[C-dO]=[P-O]$ implies that $C-(d-1)O-P$ is linearly equivalent
to an integral vertical divisor. Since every identity component has
multiplicity one, such a divisor can be expressed integrally using
whole fibres and nonidentity components. Intersecting those components
gives
\[
                              v-u\in\Z^r.
\]

Full ramification of the normalization of $C$ over the star value means
that the set-theoretic intersection of $C$ with this fibre is a single
point. Suppose that point lay on $\Theta_0$. At a smooth point of
$\Theta_0$ one has $n=0$, hence $v=0$. At its only node, with
$\Theta_\beta$, one has $n=t e_\beta$ for a positive integer $t$,
hence
\[
                         v=tA^{-1}e_\beta=t\mathbf m.
\]
In both cases $v$ is integral, contradicting the nonintegrality of $u$.
This proves $C\cap\Theta_0=\varnothing$.

It follows that
\[
 d=C\cdot F_\star=\mathbf m^Tn=v^TA\mathbf m.
\]
Cauchy--Schwarz for the positive form $A$ now gives
\[
 d^2\le(v^TAv)(\mathbf m^TA\mathbf m)=2q_\star(C).
\]
For all fibres, the Shioda projection is
\[
 \varphi(C)=C-dO-dF+\sum_{v,i}(v_v)_i\Theta_{v,i},
 \qquad \varphi(C)=\varphi(P).
\]
Squaring gives
\[
                    C^2=d^2-h(P)-\sum_v q_v(C).
\]
Since $h(P)>0$ and all quadratic corrections are nonnegative,
$C^2<d^2/2$. Adjunction and $K_V\equiv-F$ give
\[
                      C^2=d-2+2p_a(C)\ge d-2,
\]
and the asserted arithmetic-genus bound follows.

Finally, suppose $d\ge2$ and $C$ meets a smooth point of a nonidentity
multiplicity-one component $\Theta_i$. The unique-point property gives
$n=d e_i$, so
\[
                        q_\star(C)=d^2(A^{-1})_{ii}\ge d^2.
\]
For these simple components the standard corrections in \cite[Table 4]{SS} are
$1$ or $1+n/4$ in type $I_n^*$, $4/3$ in type $IV^*$,
and $3/2$ in type $III^*$; in particular they are all at least one.
The projection formula would give $C^2<0$, contradicting
$C^2\ge d-2\ge0$. Identity points have already been excluded.
\end{proof}

\begin{corollary}[A rational pencil in degree two]
\label{m24:cor:degree-two-rational-pencil-uniform}
If $d=2$, then $C$ is a smooth rational curve with $C^2=0$,
its complete linear system is a basepoint-free pencil, and
\[
                             F_{\star,\mathrm{red}}\cdot C=1.
\]
\end{corollary}
\begin{proof}
The preceding bounds give $0\le C^2<2$, while adjunction gives
$C^2=2p_a(C)$, so $C^2=p_a(C)=0$.
Thus $C$ is smooth and rational. The exact sequence
\[
0\to\mathcal O_V\to\mathcal O_V(C)\to\mathcal O_C\to0
\]
and $H^1(V,\mathcal O_V)=0$ give $h^0(V,\mathcal O_V(C))=2$.
There is no fixed component because $C$ is irreducible, and no base
point because two members would then have positive intersection,
whereas $C^2=0$. The pencil has connected fibres: in its Stein
factorization, a finite map of degree greater than one would make
the fibre $C$ reducible or nonreduced. A general member is therefore
smooth and connected by Bertini, with arithmetic genus zero.

The star fibre is SNC, and every node has the sum of its two
multiplicities at least three. A degree-two multisection cannot pass
through such a node. Smooth multiplicity-one points were excluded
above. The only remaining possibility is transverse intersection
with a multiplicity-two component at one point, proving the last claim.
\end{proof}

\subsection{Smoothness of the multisection over the punctured base}

\begin{lemma}[Smoothness away from the ramified endpoints]
\label{m24:lem:multisection-smooth-on-cstar}
Under the retained elliptic inputs, the curve $C$ is smooth over
$\mathbf C^*$. It meets the fibre of type $I_m$ over $a$ in $d$
distinct smooth points, transversely. In particular all singularities
of $C$ are unibranch and lie over $0$ or $\infty$, and
\[
 p_a(C)=\delta_0(C)+\delta_\infty(C).
\]
Here an absent singularity has delta invariant zero.
\end{lemma}
\begin{proof}
The map from the normalization of $C$ to the base is $z\mapsto z^d$,
so it is unramified over $\mathbf C^*$. At a point over such a base
value, each local branch of $C$ is smooth: the nonzero differential
of the composite map to the base forces the branch parametrization
into the smooth surface $V$ to be an immersion. If two or more
branches met at a point $p$, their lifts to the smooth horizontal
boundary curve on $X$ would be distinct points in the fibre of
$\mu$ over $p$. All exceptional curves over $p$ are boundary curves.
They form a connected tree, and the horizontal boundary would attach
to this tree at least twice. This creates a cycle in the full SNC
boundary graph, contrary to the rational-tree hypothesis. Thus $C$
has only one branch and is smooth over $\mathbf C^*$.

At a node of an $I_m$ fibre the map to the base has local equation
$t-a=xy$ up to a unit. Any branch through the node has vanishing
order at least two for $t-a$, contrary to unramifiedness. Thus every
intersection lies in the smooth fibre locus and is transverse.
There are $d$ distinct normalization points above $a$, whose images
are distinct by smoothness of $C$.

At each of $0,\infty$ the normalization has only one preimage, so
there can only be a unibranch singularity. The normalization has
genus zero. The normalization exact sequence now gives the displayed
arithmetic-genus identity.
\end{proof}

\begin{corollary}[A uniform bound at the third fibre]
\label{m24:cor:third-fibre-bound-all-degrees}
Let $B_a$ be the part of $\mu_*B$ supported on the fibre over $a$.
Then, in every degree $d$,
\[
                         B_a\cdot C\le1.
\]
\end{corollary}
\begin{proof}
If $m=1$ then the only original fibre component is the unique affine
component, so $B_a=0$. For $m\ge2$, all original fibre components
other than the unique affine one form a connected chain, equal to
$B_a$. Its total boundary preimage on $X$ is connected because all
exceptional curves over $a$ lie in the boundary. If $C$ met this
chain in two distinct points, the horizontal boundary would attach
to that connected vertical boundary at least twice, creating a
cycle. Thus it meets the chain at most once. Each intersection is
transverse by the lemma, so its intersection number is at most one.
\end{proof}

\subsection{Uniform rigidity of the cyclic elliptic cover}
\label{m24:sec:uniform-elliptic-cover-rigidity}

Retain (H) and the elliptic inputs (E1)--(E4), and form the actual
affine cyclic cover
\[
 S_d=\{(s,z)\in S\times\mathbf A^1:z^d=g(s)\}.
\]
It is smooth and connected, since $\operatorname{div}_S(g)=E^\circ$
is a smooth reduced irreducible curve. Let $V_d\to\mathbf P^1_z$
be the smooth relatively minimal elliptic surface of its function
field. Write $\chi_d=\chi(\mathcal O_{V_d})$ and $r_d$ for its
Mordell--Weil rank.

\begin{proposition}[The cover remains rational elliptic]
\label{m24:prop:uniform-elliptic-cover-rigidity}
For every degree $d$ occurring in the retained model,
\[
 \mathcal O(S_d)^*=\mathbf C^*,\qquad
 r_d\ge d,\qquad \chi_d=1.
\]
Both endpoint fibres of $V_d$ are additive, and in fact $r_d=d$.
\end{proposition}
\begin{proof}
The original $I_m$ fibre has $d$ unramified inverse images, all of type
$I_m$. Thus the Euler number of $V_d$ is positive, so $\chi_d>0$.
For the elliptic fibration $f:V_d\to\mathbf P^1$,
\[
 f_*\mathcal O_{V_d}=\mathcal O_{\mathbf P^1},\qquad
 R^1f_*\mathcal O_{V_d}=\mathcal L^{-1},\qquad
 \deg\mathcal L=\chi_d>0.
\]
The Leray sequence gives $H^1(V_d,\mathcal O_{V_d})=0$.
Irregularity is birationally invariant, so a smooth projective
compactification of $S_d$ also has irregularity zero.

The original homology-plane inputs give
$\operatorname{Pic}(S)=0$, $\mathcal O(S)^*=\mathbf C^*$ and
$H^2(S,\mathbf C)=0$. Theorem~\ref{thm:units-no-q}
therefore applies and gives $\mathcal O(S_d)^*=\mathbf C^*$.

Resolve a projective completion of $S_d$ over $\mathbf P^1_z$.
Its finite affine fibres are irreducible and reduced: for $z=b\ne0$
the fibre is the original affine fibre $g=b^d$, and at zero it is
the reduced curve $E'=\{z=0\}$. Its full infinity fibre is boundary.
The section $O$ pulls back to a boundary section. Since the other
horizontal boundary has normalization $t=z^d$, its pullback splits
into $d$ distinct boundary sections $Q_1,\ldots,Q_d$. Consequently
Corollary~\ref{m24:cor:all-degree-boundary-rank} gives $r_d\ge d$.

Only the two ramified endpoints can change Kodaira type. Let $a_d$
count their additive fibres and $b_d$ their multiplicative fibres.
Then $a_d+b_d\le2$ and $b_d\le1$: the nonstar endpoint is potentially
good, while only an $I_n^*$ endpoint can become multiplicative.
An additive fibre contributes root rank equal to its Euler number
minus two, and a multiplicative fibre contributes Euler number minus
one. The $d$ fibres $I_m$ contribute $d(m-1)$. Hence the full vertical
root rank is
\[
                  R_d=12\chi_d-d-2a_d-b_d.
\]
Since $q(V_d)=0$, the usual elliptic surface identities give
$h^{1,1}(V_d)=10\chi_d$. Shioda--Tate therefore yields
\[
 d\le r_d\le h^{1,1}(V_d)-2-R_d
                  =d+2a_d+b_d-2-2\chi_d.
\]
As $\chi_d\ge1$, comparison forces
\[
                 2a_d+b_d\ge4.
\]
The only possibility with $a_d+b_d\le2$ and $b_d\le1$ is
$a_d=2$, $b_d=0$. Equality then forces $\chi_d=1$ and $r_d=d$.
An elliptic surface over $\mathbf P^1$ with a section and $\chi=1$
is rational elliptic, as also follows from its canonical bundle
formula. This proves the proposition.
\end{proof}

\subsubsection{Consequences of the Euler identity}

The standard tame base-change rules \cite{SS} now apply with the
additional requirements that both endpoints remain additive and the
total Euler number remain twelve. The relevant endpoint Euler numbers
are summarized below. Each tuple is indexed by the residue of $d$,
starting at residue zero; a zero entry means good reduction.
\[
\begin{array}{c|c|c}
 \text{original type}&\text{period}&\text{Euler numbers after base change}\\\hline
 II&6&(0,2,4,6,8,10)\\
 III&4&(0,3,6,9)\\
 IV&3&(0,4,8)\\
 IV^*&3&(0,8,4)\\
 III^*&4&(0,9,6,3)
\end{array}
\]
For $I_n^*$, odd $d$ gives $I_{nd}^*$ with Euler number $nd+6$;
even $d$ gives $I_{nd}$ when $n>0$ and good reduction when $n=0$.

\begin{corollary}[The remaining degrees]
\label{m24:cor:uniform-elliptic-remaining-degrees}
Every $I_n^*$ configuration has $d=1$. The other possibilities satisfy
\[
\begin{array}{c|c}
 \text{original singular fibres}&\text{possible degrees}\\\hline
 IV^*,II,I_2&1,2\\
 IV^*,III,I_1&1,2,5\\
 III^*,II,I_1&1,2,3,7.
\end{array}
\]
\end{corollary}
\begin{proof}
The preceding unique-star theorem leaves $I_n^*,IV^*,III^*$ as the
star types, with the other additive fibre of type $II,III$ or $IV$.

First suppose the star is $I_n^*$. The cover proposition forces $d$
odd, since an even cover would make this endpoint multiplicative or
smooth. Let $e$ be the original Euler number of the other additive
fibre. The original Euler identity says $n+m=6-e$. On the cover,
\[
                         12=d(n+m)+6+e_d.
\]
For types $II,III,IV$, respectively, the quantities $n+m$ are
$4,3,2$ and the surviving additive Euler numbers $e_d$ are at least
$2,3,4$. Thus, respectively,
\[
                         12\ge4d+8,\qquad
                         12\ge3d+9,\qquad
                         12\ge2d+10.
\]
Each inequality forces $d\le1$. This includes $I_0^*$ and requires
no separate discriminant or spin-class analysis.

For $IV^*$, the original Euler identity allows only $II,I_2$ or
$III,I_1$ as the other two fibres. In the first configuration the
cover has Euler number at least $2d+4+2$, so $d\le3$. Additivity
at the star excludes $3\mid d$, leaving $1,2$.
In the second configuration the lower bound is $d+4+3$, so $d\le5$.
Additivity excludes $3\mid d$ and $4\mid d$, leaving $1,2,5$.

Finally $III^*$ forces the original other fibres to be $II,I_1$.
The lower Euler bound is $d+3+2$, hence $d\le7$. The star endpoint
excludes $4\mid d$ and the other endpoint excludes $6\mid d$.
Degree five has Euler sum $9+10+5=24$, so is also impossible.
The remaining degrees are $1,2,3,7$.
\end{proof}

The argument applies simultaneously to every positive integer $d$.
It reduces the elliptic branch to degrees one and two, treated next,
together with degree five for $IV^*,III,I_1$ and degrees
three and seven for $III^*,II,I_1$. Its inputs are the actual cyclic
cover, boundary independence, and the standard local Euler identities.

\subsection{The section and bisection cases}

\begin{lemma}[Low height and disjoint sections]
\label{m24:lem:low-height-sections}
Every nonzero section $Q$ of $V$ with $h(Q)\le1$ is disjoint from
$O$. Moreover $m^2h(P)\le1$; if $m=1$, the section $2P$ is
disjoint from $O$.
\end{lemma}
\begin{proof}
The local bound $c_v(Q)\le e(F_v)/4$, strict at additive fibres,
gives $\sum_vc_v(Q)<3$. Thus
\[
       h(Q)=2+2(Q\cdot O)-\sum_vc_v(Q)>2(Q\cdot O)-1.
\]
If $Q\cdot O\ge1$, this is greater than one.

For the unique star fibre, the pairs of Euler number and root
determinant are $(n+6,4)$, $(8,3)$ and $(9,2)$ in types
$I_n^*,IV^*,III^*$. The second additive fibre has Euler number at
least two, so $\det\mathcal R_*\ge m$. Therefore
\[
 h(P)=\frac1{m\det\mathcal R_*\det\mathcal R_{\rm small}}
       \le\frac1{m^2}.
\]
If $m=1$ and $h(P)\le1/4$, apply the first assertion to $2P$.
If $h(P)>1/4$, the same Euler numbers and determinants force
$III^*,II,I_1$, with $h(P)=1/2$. The star component group has
order two and the other fibres are irreducible, so all corrections
of $2P$ vanish. The equality
$2=h(2P)=2+2((2P)\cdot O)$ gives the result.
\end{proof}

\begin{proposition}[Excluding degree one]
The retained model cannot have $d=1$.
\end{proposition}
\begin{proof}
Here $C=P$. If $m\ge2$, the boundary chain complementary to the
unique affine $I_m$ component can contain at most one of the marks
from $O,P$. Hence at least one of these sections meets the affine
component. If it is $O$, set $Q=mP$; otherwise set $Q=(1-m)P$.
The sections $mP$ and $(m-1)P$ have height at most one, so both are
disjoint from $O$. Translation in the smooth group locus shows
that the chosen $Q$ is disjoint from both $O$ and $P$.
Its component class modulo $m$ agrees with that of the indicated
affine section. Thus $Q$ also meets the affine component.

For $m=1$, take $Q=-P$. It is disjoint from $O$, and from $P$
because $2P$ is disjoint from $O$. Torsion-freeness makes $Q$
different from both boundary sections in every case.

On $V$, the pushed boundary consists of $O,P$ and vertical parts
over $0,a,\infty$. The chosen section has no intersection with its
part over $a$, and contributes at most one at each endpoint. Hence
\[
                 (2K_V+\mu_*B)\cdot Q\le-2+2=0.
\]
Its generic lift lies in $U$, contradicting
Lemma~\ref{m24:lem:pushforward-positivity}.
\end{proof}

\begin{proposition}[Excluding degree two]
The retained model cannot have $d=2$.
\end{proposition}
\begin{proof}
By Corollary~\ref{m24:cor:degree-two-rational-pencil-uniform},
$C$ is smooth rational of square zero and $|C|$ is a basepoint-free
pencil. Choose a general member $D\sim C$. It meets neither of the
horizontal boundary curves because $C\cdot O=C^2=0$.
The reduced star fibre has intersection one with $D$, the other
endpoint fibre has intersection at most two, and the third vertical
boundary has intersection at most one by
Corollary~\ref{m24:cor:third-fibre-bound-all-degrees}. Thus
\[
                    (2K_V+\mu_*B)\cdot D\le-4+1+2+1=0.
\]
A general $D$ avoids the finitely many contraction centres if desired,
and its generic lift lies in $U$. Again this contradicts
Lemma~\ref{m24:lem:pushforward-positivity}.
\end{proof}

\subsection{Moving curves in the \texorpdfstring{\(IV^*,III,I_1\)}{IV-star, III, I1} configuration}

In this configuration the root lattice is $E_6\oplus A_1$.
The primitive height and local corrections are
\[
 h(P)=\frac16,\qquad c_{IV^*}(P)=\frac43,
 \qquad c_{III}(P)=\frac12.
\]
The cyclic-cover rigidity theorem leaves only $d=1,2,5$.
The first two degrees have been excluded, so it remains to treat
$d=5$. The following contact identities follow from the $E_6$ root
intersection matrix.

At $IV^*$ the nonzero correction class and the one-point condition
leave the following possibilities. A smooth multiplicity-two component
gives
\[
                              q_\star=\frac{5d^2}{6}.
\]
At a node between a multiplicity-two arm and the multiplicity-three
central component, put $a=C\cdot\Theta_2$ and
$b=C\cdot\Theta_3$. Then
\begin{equation}\label{m24:eq:E6-central-node}
 d=2a+3b,\qquad a,b\ge1,
 \qquad q_\star=\frac{2d^2}{3}+\frac{2a^2}{3}.
\end{equation}
At a node between a multiplicity-one leaf and a multiplicity-two
component, put $a=C\cdot\Theta_1$, $b=C\cdot\Theta_2$. Then
\begin{equation}\label{m24:eq:E6-leaf-node}
 d=a+2b,\qquad a,b\ge1,
 \qquad q_\star=\frac{5d^2}{6}+\frac{a^2}{2}.
\end{equation}
These formulas follow directly from the $E_6$ inverse Cartan matrix.
The central weight and the weight on the arm next to the identity
component are integral, so smooth contacts there, or the node between
them, cannot realize the nonzero discriminant class. The identity
component and smooth multiplicity-one contacts have already been
excluded. This proves completeness of the displayed alternatives.
In particular $q_\star\ge2d^2/3$.

At $III$, a smooth identity contact cannot realize the nonzero class,
and a smooth nonidentity contact gives $q_{III}=d^2/2$, contradicting
the projection identity and $q_\star\ge2d^2/3$. Thus $C$ passes through
the tangency of the two components. Choose local analytic coordinates
in which these are $y=0$ and $y=x^2$. Let their contacts be $n_0,n_1$,
the latter for the nonidentity component. Then
\[
 n_0+n_1=d,\qquad n_1\text{ odd},\qquad q_{III}=\frac{n_1^2}{2}.
\]
If the contacts are unequal, their minimum equals
$\operatorname{ord}(x^2)$ and is therefore even.

\subsubsection{Degree five}

The $III$ contacts must be $(n_0,n_1)=(2,3)$: the alternative
$n_1=1$ gives unequal contacts $(4,1)$ with odd minimum. At the star,
the central-node alternative forces $(a,b)=(1,1)$ and
$q_\star=52/3$. The leaf-node alternative gives
$q_\star\ge64/3$, hence $C^2<d-2$. A smooth multiplicity-two contact
is impossible since $d$ is odd. Consequently
\[
 C^2=25-\frac16-\frac{52}{3}-\frac92=3,
 \qquad p_a(C)=0.
\]
Thus $C$ is smooth rational. Let $B_V^{\max}$ consist of $O,C$ and
the complete reduced endpoint fibres. It contains $\mu_*B$: the
original $I_1$ component at the third value is affine, and its boundary
exceptionals are contracted. The reduced endpoint contacts are two
and five, so
\[
 (2K_V+B_V^{\max})\cdot C=-10+3+2+5=0.
\]

The complete system of a smooth rational curve of nonnegative square
on a rational surface is basepoint-free. Indeed $H^1(\mathcal O_V)=0$
makes its sections surject onto $H^0(\mathcal O_C(C))$, which generates
on $C$; its defining section generates away from $C$.
For a general member $D$, the effective difference
$B_V^{\max}-\mu_*B$ has nonnegative intersection with $D$,
so $(2K_V+\mu_*B)\cdot D\le0$. Its generic lift meets $U$,
contradicting Lemma~\ref{m24:lem:pushforward-positivity}.
This excludes the entire $IV^*,III,I_1$ branch.

\subsection{The terminal degrees on the \texorpdfstring{\(III^*,II,I_1\)}{III-star, II, I1} surface}

We finish the retained $III^*,II,I_1$ case in degrees three and
seven. All intersection numbers in this section are on the smooth
relatively minimal surface $V$.

First, for every $d\ge2$ in this configuration one has
\begin{equation}\label{m24:eq:e7-terminal-positive-trace}
                              C\cdot P>0.
\end{equation}
Indeed $P\cdot O=0$, the original $I_1$ component is affine, and a
section meets the reduced vertical boundary over each of the two
other values at most once. Thus
$B_V\cdot P\le C\cdot P+2$ and
$(2K_V+B_V)\cdot P\le C\cdot P$. The strict transform of $P$
meets $U$: it is horizontal and is different from both horizontal
boundary curves $O,C$. The pushforward positivity lemma therefore
makes the left side strictly positive, proving the assertion.

Label the nonidentity $E_7$ components by $c,s,a,b,j,u,v$, where
$c$ is the centre, $s$ is the short arm, $(a,b,j)$ is the
nonidentity long arm, and $(u,v)$ leads to the deleted identity
component. These are component labels, unrelated to the finite
base value previously denoted by $a$. Their multiplicities are
\[
                         (4,2,3,2,1,3,2),
\]
and the edges are $cs,ca,ab,bj,cu,uv$. For the positive Cartan
matrix $A$, the inverse in this order is
\[
 A^{-1}=\begin{pmatrix}
 12&6&9&6&3&8&4\\
 6&7/2&9/2&3&3/2&4&2\\
 9&9/2&15/2&5&5/2&6&3\\
 6&3&5&4&2&4&2\\
 3&3/2&5/2&2&3/2&2&1\\
 8&4&6&4&2&6&3\\
 4&2&3&2&1&3&2
 \end{pmatrix}.
\]
The nonzero discriminant classes occur precisely in the columns
$s,a,j$. The trace section meets the multiplicity-one component
$j$, and $h(P)=1/2$; the fibres $II,I_1$ have no root corrections.
If $n$ is the vector of intersections of $C$ with these components,
the projection identities read
\begin{equation}\label{m24:eq:e7-terminal-projections}
 C^2=d^2-\frac12-n^TA^{-1}n,
 \qquad C\cdot P=d-\frac12-n^TA^{-1}e_j.
\end{equation}

The unique-point property restricts $n$ to one vertex or two adjacent
vertices. Its discriminant class is nonzero. Smooth contacts on
$c,b,u,v$ and contacts on the edges $cu,uv$ have zero class and
are impossible. A contact on the identity component was already
excluded. A smooth contact on $j$ has correction $3d^2/2$.
For a contact on $bj$, with respective intersection multiplicities
$r,\ell>0$, one has $d=2r+\ell$ and
\[
                  n^TA^{-1}n=d^2+\frac{\ell^2}{2}.
\]
These last possibilities contradict $C^2\ge d-2\ge0$.

For $d=3$, the only remaining possibility is a transverse smooth
contact on $a$. Formula~\eqref{m24:eq:e7-terminal-projections} gives
\[
                         C\cdot P=3-\frac12-\frac52=0,
\]
contrary to \eqref{m24:eq:e7-terminal-positive-trace}.

For $d=7$, the only remaining possibilities are the node $ca$ with
contacts $(1,1)$ and the node $ab$ with contacts $(1,2)$.
The latter gives
\[
                      C\cdot P=7-\frac12-\left(\frac52+4\right)=0
\]
and is excluded. At $ca$, contacts $(1,1)$ give
\[
             q_\star(C)=\frac{75}{2},\qquad C^2=11,
             \qquad p_a(C)=3.
\]
The curve is smooth at that node.

\begin{proposition}[Excluding the terminal degree seven]
The remaining node contact $ca$ in degree seven cannot occur.
\end{proposition}
\begin{proof}
After interchanging the endpoints and rescaling the Weierstrass
coordinates, the surface has equation
\[
                         y^2=x^3+t(x+1),
\]
with $II$ at zero and $III^*$ at infinity. This follows directly
from the endpoint orders: the short Weierstrass coefficients have
the form $a_4=\alpha t$, $a_6=\beta t$, with
$\alpha\beta\ne0$. The normalization of $C$ gives $t=z^7$.
Since $C\cdot O=0$, its finite Weierstrass coordinates $x(z),y(z)$
have no finite poles and hence are polynomials: the nonidentity
components contracted by the minimal Weierstrass map land in its
finite affine $(x,y)$ chart, while its complement is the zero section.

The degrees can be read in an explicit smooth chart at the node
$ca$. Set $s=t^{-1}$, $x'=s^2x$, and $y'=s^3y$, so
\[
                        (y')^2=(x')^3+s^3x'+s^5.
\]
Use the birational chart
\[
 s=\xi^4\upsilon^3,\qquad
 y'=\xi^9\upsilon^7,\qquad
 x'=\xi^6\upsilon^5X,
 \qquad 1=\upsilon X^3+X+\xi^2\upsilon.
\]
The last equation determines $X$ as a holomorphic unit near
$(\xi,\upsilon)=(0,0)$, with $X(0,0)=1$.
On the punctured chart its inverse is
$\xi=s^7/(y')^3$, $\upsilon=(y')^4/s^9$.
The two fibre components have multiplicities four and three, so
this is the stated central--long-arm node. Contacts $(1,1)$ imply
\[
               \operatorname{ord}_{z=\infty}x'=11,
       \qquad  \operatorname{ord}_{z=\infty}y'=16.
\]
Therefore
\[
                          \deg x=3,\qquad\deg y=5.
\]

All of $p_a(C)=3$ must occur at the type $II$ endpoint. Indeed the
star contact is smooth. Over every other finite nonzero value the
normalization is unramified, hence each branch is smooth; an
identification of two branches would, on the genuine completion,
join the same horizontal boundary component twice to the connected
exceptional fibre over that point. By retained input~E3 all its
components belong to the boundary, so these two attachments create
a cycle in the boundary graph. Thus $C$ is smooth there as well.

If $C$ passed through the cusp $(0,0)$ of the type $II$ fibre, put
$r_0=\operatorname{ord}_0x$ and $s_0=\operatorname{ord}_0y$.
The equation
\[
                        y^2-x^3=z^7(x+1)
\]
would force $3r_0=2s_0<7$, hence $(r_0,s_0)=(2,3)$.
That unibranch cusp has delta invariant one, a contradiction.
The point is therefore smooth on the type $II$ fibre, with
$x(0),y(0)\ne0$; $(t,x)$ are local surface coordinates there.
Contact seven and delta three force
$\operatorname{ord}_0(x-x(0))=2$. Order one would make the curve
smooth, order three would give the coprime characteristic $(3,7)$
and delta six, and multiplicity at least four also gives delta at
least six. Consequently
\[
                         x=Az^3+Bz^2+r^2,
                         \qquad ABr\ne0.
\]
Choose $r$ so that $y(0)=r^3$. Matching coefficients below degree
seven in the Weierstrass identity gives the entire degree-five
polynomial
\[
 y=r^3+\frac32rBz^2+\frac32rAz^3
           +\frac38\frac{B^2}{r}z^4
           +\frac34\frac{AB}{r}z^5.
\]
The coefficient of $z^6$ then requires $B^3=6A^2r^2$.
The coefficient of $z^8$ requires $3B^3=16A^2r^2$, since the
coefficient of $z$ in $x$ is zero. These equations contradict
$ABr\ne0$, finishing the exclusion.
\end{proof}

\subsection{Conclusion}

The cyclic-cover theorem applies to every positive integer $d$.
It supplies the uniform rank obstruction before any degree is fixed.
The rigidity theorem then excludes every $I_n^*$ case with $d>1$,
and leaves only $d=1,2$ for $IV^*,II,I_2$, only $d=1,2,5$ for
$IV^*,III,I_1$, and only $d=1,2,3,7$ for $III^*,II,I_1$.
The section and bisection propositions exclude $1,2$ in all types.
The preceding two subsections exclude $5$ and $3,7$, respectively.
This proves Theorem~\ref{m24:thm:elliptic-main}.

Section~\ref{sec:circle-branch} treats the rational-fibre case under
its own retained hypotheses. The two exclusions address rank difference
one when the corresponding rational or elliptic model inputs are
available.

\section{Integral homology in arbitrary dimension}\label{sec:all-dimensions}

For $n\ge1$ let $(\mathrm N_n)$ denote the following assertion. Every smooth connected affine complex $n$-fold $U$ with $H_i(U,\ZZ)=0$ for $i>0$ satisfies
\[
     H^0(X,m(2K_X+D))=0\qquad(m\ge1)
\]
on a smooth projective completion with reduced simple normal crossing boundary $D$. The assertion $(\mathrm N_2)$ is the integral version studied above. We fix the coefficient $1/2$ in every dimension. These spaces of sections are independent of the chosen log smooth completion. In a blowup along a smooth boundary center of codimension $c$ having normal crossings with $D$, the coefficient added to the pullback of $K_X+tD$ is $c-1+t(1-s)$, where $s\le c$ is the number of boundary components containing the center. It is nonnegative for $0\le t\le1$. An effective exceptional addition preserves the section spaces of all cleared multiples by pushforward. Boundary-compatible weak factorization \cite{AKMW} gives the assertion.

\subsection{A divisor-degree obstruction in every dimension}

\begin{theorem}\label{th:all-dimensional-degree}
Suppose $U$ has integral point homology as above and a log smooth completion admitting a birational morphism $\pi:X\to\PP^n$. Let $B=(\pi_*D)_{\rm red}$ have degree $d$. If $(\PP^n,B)$ is log canonical, then $d\le2n$ and $(X,D)$ satisfies negativity.

For arbitrary singularities of $B$ let $\mathcal J^-_B=\mathcal J(\PP^n,(1-\epsilon) B)$ for sufficiently small $\epsilon>0$. Write $\alpha(\mathcal J^-_B)$ for the least nonnegative degree of a nonzero homogeneous form in this ideal sheaf. Then
\begin{equation}\label{eq:all-dimensional-initial}
            \alpha(\mathcal J^-_B)\ \ge\ \lceil d/2\rceil-n .
\end{equation}
If the component degrees are $d_i$, the stronger bound is $\alpha(\mathcal J^-_B)\ge b(d_i)-n$, where
\[
              b(d_i)=\min_I\max\Bigl\{\sum_{i\in I}d_i,\sum_{i\notin I}d_i\Bigr\}.
\]
 These bounds hold for every specified integral marking, independently of half-adjoint nonvanishing.
\end{theorem}

We give the integral and Hodge-theoretic arguments separately. For a log smooth completion of such a $U$, the classes of the components of $D$ are an integral basis of $\Pic(X)$. Indeed $H^1(U,\ZZ)=H^2(U,\ZZ)=0$ identifies $H_D^2(X,\ZZ)$ with $H^2(X,\ZZ)$. By duality the former group is the top homology of $D$, freely generated by its irreducible components. The map on fundamental groups $\pi_1(U)\to\pi_1(X)$ is onto by transversality, so $H^1(X,\CC)=0$ and $H^1(X,\cO_X)=0$. The exponential sequence gives injectivity of the first Chern class, and surjectivity follows from the boundary generators. Also
\begin{equation}\label{eq:no-log-top}
                    H^0(X,K_X+D)=0 .
\end{equation}
In fact degeneration of the logarithmic Hodge--de Rham sequence for $(X,D)$ identifies this group with $\operatorname{Gr}^n_FH^n(U,\CC)$ \cite{DeligneHodgeII}. The integral basis also shows that $\Pic(U)=0$ and that every invertible regular function on $U$ is constant. Such a function has a principal divisor on $X$ supported on this independent set.

\begin{lemma}\label{lem:integral-partition}
More generally let $Y$ be smooth projective and $\pi:X\to Y$ a birational morphism as above. There is a partition $B=B_++B_-$ of the reduced divisorial boundary image such that
\begin{equation}\label{eq:split-adjoints}
       H^0\bigl(Y,\cO_Y(K_Y+B_\pm)\otimes\mathcal J(Y,(1-\epsilon)B)\bigr)=0
\end{equation}
for both signs. The partition depends on the marking, and works for every sufficiently small $\epsilon>0$.
\end{lemma}
\begin{proof}
Let $B_i$ be the components. For each exceptional prime $E$ of $\pi$ omitted from $D$, put $v_{Ei}=\nu_E(B_i)$. The map from $\ZZ^{\#B}$ to the lattice with one coordinate per omitted prime, with rows $v_E$, is onto. To see this, split $\Pic(X)$ as the pullback of $\Pic(Y)$ and the free group of the prime exceptional classes. Pushforward of divisors proves generation and independence: a principal divisor supported over codimension at least two must come from a rational function with zero divisor on $Y$, hence from a constant. Quotient by the retained prime exceptional classes. The strict transforms of the $B_i$ give a basis in this quotient by the integral boundary basis, and their omitted coordinates are $-v_{Ei}$. Projection to these coordinates is onto.

Choose integers $x_i$ solving $\sum_i v_{Ei}x_i=1$ simultaneously for every omitted $E$. Assign $B_i$ to $B_+$ for $x_i\ge1$ and to $B_-$ for $x_i\le0$. If $v_E(B)=\sum_i v_{Ei}\ge2$, at least one positive valuation must occur on each side. Otherwise the scalar product is at least two or at most zero. Consequently $\nu_E(B_\pm)\le\nu_E(B)-1$ for every such omitted prime.

Write $a_E=\nu_E(K_X-\pi^*K_Y)$. It is at least one for an exceptional prime over a smooth variety, by the vanishing of the Jacobian at its generic point. A local coefficient $g$ in $\mathcal J(Y,(1-\epsilon)B)$ satisfies
\[
                   \nu_E(g)+a_E+1\ge\nu_E(B)
\]
on the finitely many exceptional primes of $\pi$. This follows from the resolution definition of multiplier ideals \cite{LazMI}: take a simultaneous log resolution dominating $X$ and choose $\epsilon$ so small that $\epsilon\nu_E(B)<1$ on these primes of positive order. A local section of $K_Y+B_\pm$ with coefficient $g$ has pullback order $\nu_E(g)+a_E-\nu_E(B_\pm)$. This is at least $-1$ on retained primes, and at least zero on omitted primes of total order at least two, by the partition. At an omitted prime of total order zero or one, regularity follows from $a_E\ge1$. The nonexceptional poles are simple and supported on boundary primes. Thus each section in \eqref{eq:split-adjoints} pulls back injectively to the zero space in \eqref{eq:no-log-top}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:all-dimensional-degree}]
Write $d_\pm=\deg B_\pm$ and $e=\alpha(\mathcal J^-_B)$. A nonzero degree-$e$ form in the ideal can be multiplied by a form of any nonnegative degree. Lemma~\ref{lem:integral-partition} therefore forces $d_\pm-n-1<e$ for both signs, proving the component-degree refinement and then \eqref{eq:all-dimensional-initial}, since $b(d_i)\ge\lceil d/2\rceil$. For a log canonical pair the ideal just below one is the structure sheaf: decreasing the coefficient makes the pair klt. Thus $d\le2n$. The pushforward to projective space of $m(2K_X+D)$ for a section would have degree $m(d-2n-2)<0$. This proves negativity.
\end{proof}

The same reasoning works on a smooth Picard-rank-one variety with $\Pic(Y)=\ZZ H$, $H$ ample and effective, and $-K_Y=rH$. For $B\sim dH$ with log canonical boundary image, \eqref{eq:split-adjoints} gives $d_\pm\le r-1$ and $d\le2r-2$, excluding a half-adjoint section. The hypotheses on $H$ ensure that every nonnegative multiple has a section.

There is an intrinsic consequence for the pseudoeffective cone of the completion, even when it has no projective-space model. Write $K_X\sim\sum_i c_i D_i$ in the integral boundary basis. Some $c_j\le-2$, since otherwise $K_X+D$ would be effective, contrary to \eqref{eq:no-log-top}. If the closed effective cone of divisors on $X$ is generated by the boundary classes, $K_X+tD$ is therefore outside it throughout $0\le t\le1$. Here the boundary classes are also a basis up to numerical equivalence over $\mathbb R$, by the first Chern class isomorphism above and the numerical equivalence theorem for divisors. For an irreducible boundary, $D$ is the ample generator of $\Pic(X)$: any ample class is a positive multiple of the effective nonzero $D$. Thus $-K_X\sim rD$ with $r\ge2$ and every such compactification satisfies negativity. In this smooth-boundary case Li and Peternell obtain the stronger classification $X=\PP^n$ with $D$ a hyperplane if $n\not\equiv3\pmod4$ \cite{LiPeternellCell}.

For an explicit singular-boundary consequence, suppose the pair is log canonical away from finitely many ordinary multiple points of multiplicities $s_p>n$, with smooth projectivized tangent cone at each of these points. At such a point the blowup gives a log resolution, with exceptional relative canonical coefficient $n-1$ and boundary order $s_p$. Thus $\mathcal J^-_B$ is locally $\mathfrak m_p^{s_p-n}$ there, of colength $\binom{s_p-1}{n}$. If $k=b(d_i)-n\ge1$, degree-$(k-1)$ forms inject into the restrictions to this zero-dimensional subscheme by \eqref{eq:all-dimensional-initial}. It follows that
\begin{equation}\label{eq:singularity-length}
                  \sum_p\binom{s_p-1}{n}\ \ge\ \binom{n+k-1}{n}.
\end{equation}
For a plane nonic there can be no conic, reducible or otherwise, in $\mathcal J^-_B$. In particular if all its non-log-canonical points are ordinary triples and quadruples, their numbers obey $t_3+3t_4\ge6$. Such a marking is also excluded whenever one conic passes through all of those triples and has multiplicity at least two at every such quadruple. For degree partition $(8,1)$ the stronger value $k=6$ excludes a quintic in that ideal and gives colength at least 21 whenever the defect is zero-dimensional.

\subsection{Raising the dimension while preserving every half-adjoint section}

\begin{theorem}\label{th:dimension-transfer}
Let $U$ be a smooth connected affine complex variety of dimension $r\ge1$ with integral point homology. Given an integer $k\ge1$, there is a smooth affine $(r+1)$-fold $V_k$ with the same integral point homology. If $(X,D)$ completes $U$ and $(X_k,D_k)$ is the completion of $V_k$ constructed below, then for every $m\ge1$
\begin{equation}\label{eq:suspension-half}
 H^0(X_k,m(2K_{X_k}+D_k))\ \simeq H^0(X,m(2K_X+D))\otimes H^0(\PP^1,\cO_{\PP^1}(m(k-3))).
\end{equation}
With three modified fibers the graded rings of half-adjoint sections agree, after choosing a trivialization on the base. With at least four the Iitaka dimension increases by one whenever the original Iitaka dimension is nonnegative. In particular $(\mathrm N_n)$ implies $(\mathrm N_r)$ for every $1\le r\le n$.
\end{theorem}

\begin{proof}
Choose distinct $a_1,\ldots,a_k\in\A^1$, and $u_j\in U$. Blow up the points $(u_j,a_j)$ of $M=U\times\A^1$ and remove the strict transforms of the fibers over $a_j$. This is the point-center construction of Kaliman, also described in \cite[Example 2.29]{McLeanKal}. It is smooth. It is affine: writing $g=\prod(t-a_j)$ and $I$ for the ideal of the union of the centers, the chart of the blowup with denominator $g\in I$ is $\operatorname{Spec}\cO(M)[I/g]$. Locally at each center $g$ vanishes simply. Hence this chart is exactly the complement of the strict transforms of the selected fibers.

Let $W=U\times(\A^1\setminus\{a_1,\ldots,a_k\})$. The deleted fibers in $(M,W)$ are copies of $U$, and the added divisors in $(V_k,W)$ are copies of $\A^r$, the exceptional projective spaces with a hyperplane removed. The relative homology groups of each pair are the direct sums of the homology groups of these divisors shifted up by two, by the Thom isomorphism. The map induced by the modification restricts to the identity on $W$ and to the constant maps $\A^r\to\{u_j\}\subset U$ on the divisors. Its normal multiplicity is one since $t-a_j$ cuts out the new divisor simply. The relative homology maps are therefore isomorphisms, including integrally in degree two. The exact sequences of the two pairs now give $H_*(V_k,\ZZ)\cong H_*(M,\ZZ)$. In fact for any connected $U$ the fundamental group of $V_k$ is $\pi_1(U)$. The new divisors kill just the normal subgroup generated by their meridians in $\pi_1(W)=\pi_1(U)\times\pi_1(\A^1\setminus\{a_j\})$. At $u_j$ the local disk in the $t$-direction gives the ordinary base meridian.

Compactify $M$ by $X\times\PP^1$. On the blowup $\beta:X_k\to X\times\PP^1$, the reduced boundary is the strict transform of
\[
           (D\times\PP^1)\ \cup\ (X\times P),\qquad
           P=\{a_1,\ldots,a_k,\infty\}.
\]
The exceptional divisors $E_j$ meet $V_k$ and are omitted. Each center lies on just one smooth component of the displayed boundary. For $0\le t\le1$ one has
\[
 K_{X_k}+tD_k=\beta^*\bigl(\pr_1^*(K_X+tD)+\pr_2^*(K_{\PP^1}+tP)\bigr)
                          +(r-t)\sum_j E_j
\]
up to real linear equivalence with compatible choices of canonical divisors. Effective exceptional additions preserve all cleared section spaces. At $t=1/2$, exterior products of global sections give \eqref{eq:suspension-half}, compatibly with multiplication. The assertions on Iitaka dimension follow from the product map and the Segre embedding. Taking $k=3$ and iterating proves the implication.
\end{proof}

There is also an exact threshold statement in the range $0\le t\le1$. The new class is pseudoeffective precisely when $K_X+tD$ is pseudoeffective and $(k+1)t\ge2$. Indeed pushforward removes the exceptional addition. The sum of the two exterior pullbacks on the product is pseudoeffective exactly when both factors are: project the numerical class of each effective approximant to the two factors by restriction to general fibers, and take limits. Conversely pullback preserves pseudoeffectivity here. In particular a hypothetical surface counterexample would have lifts in every dimension $n\ge3$ with the same nonzero section ring. The lift with three modified fibers has threshold exactly $1/2$ and Iitaka dimension two. Lifts with four modified fibers at every step have big half-adjoint. The construction also preserves integral first homology in the presence of torsion, by the fundamental group calculation.

\subsection{Finite covers by products of affine curves}

\begin{proposition}\label{prop:product-all-dimensions}
Suppose a smooth affine integral homology $n$-fold $U$ has a finite \'etale cover that is a product of smooth connected affine curves. Then negativity holds if $n$ is odd or $n\le5$. More generally, in any dimension, a counterexample of this kind would have a finite Galois product cover by hyperbolic curves in which every orbit of factors has size at least five. In particular a Galois product cover with factor-preserving deck action always gives negativity.
\end{proposition}
\begin{proof}
If a factor is $\A^1$, the product has no half-adjoint sections: restrict to general fibers of the compactified projection forgetting that factor. A section downstairs pulls back to a section on any log smooth compactification upstairs. Indeed, after resolving the graph on the boundary, both the ordinary and logarithmic Jacobians give effective relative divisors: the generically finite morphism pulls back regular top forms to regular forms, and logarithmic top forms to logarithmic forms because the inverse image of the target boundary is supported on the source boundary. Adding the two inequalities gives the asserted pullback for $2K+D$. For a factor $\mathbb C^*$ the product has Euler characteristic zero, impossible since $e(U)=1$ and the cover has positive finite degree. All other affine curves have negative Euler characteristic. Thus if all factors are hyperbolic, $n$ must be even.

For completeness one can take a Galois product cover when all factors are hyperbolic. By uniformization the universal cover is a polydisc. Its automorphisms act separately on the disks up to a permutation \cite{RudinPolydiscs}. The finite-index subgroup of $\pi_1(U)$ corresponding to the given product is a direct product of the curve groups acting in their respective factors. Each conjugate is such a product as well, so the normal core, a finite intersection of conjugates, is the product of its finite-index factor subgroups. The corresponding curve covers are algebraic by the Riemann existence theorem, giving the claimed connected finite Galois cover $W=\prod C_i$ with group $G$. Automorphisms of the punctured curves in this action extend to isomorphisms of their pointed smooth compactifications.

Suppose one factor $C$ is fixed as a factor, and let $H$ be the induced group on it. Projection induces a morphism $f:U\to C/H$. Pullback on $H^1(C/H,\QQ)$ along the composite $W\to C\to C/H$ is injective: projection to the factor splits and the finite curve map admits transfer on rational cohomology. For the latter assertion one can use transfer off the branch values and the surjection on first homology after filling the punctures. Therefore the smooth affine curve $C/H$ has trivial first rational cohomology and equals $\A^1$. The nontrivial Galois cover $C\to\A^1$ branches at a finite point $b$ since $\A^1$ is simply connected. Let $m\ge2$ be its common ramification index over $b$. The zero divisor of $f-b$ on $U$ is a multiple of $m$, as can be checked on its surjective \'etale cover. By $\Pic(U)=0$ and $\cO(U)^\times=\CC^\times$, we have $f-b=h^m$ on $U$. The pullback of $h$ to $W$ depends only on $C$: evaluating at fixed points of the other factors gives one root on $C$, and two roots of the same nonzero rational function on connected $W$ differ by a constant $m$th root of unity. Invariance under $G$ makes this root descend to $C/H$. A coordinate $t-b$ on $\A^1$ has a simple zero and cannot be an $m$th power. This rules out a fixed factor.

The deck group is a quotient of $\pi_1(U)$, which has trivial abelianization, so every permutation image of $G$ is perfect. Its action on an orbit of size at most four is trivial since all the symmetric groups of those degrees are solvable. Such an orbit would be a fixed factor, just excluded. The assertion follows, including dimensions two and four.
\end{proof}

\subsection{A necessary condition from factorization on the affine variety}

\begin{proposition}\label{prop:affine-factor-discrepancy}
On any log smooth completion $(X,D=\sum_i D_i)$ of a smooth affine integral homology $n$-fold, assume $m(2K_X+D)$ has a nonzero section for some $m\ge1$. Fix a nowhere-vanishing algebraic volume form $\omega$ on $U$. Write the restriction of the section as $f\omega^{\otimes 2m}$. Factor the nonzero regular function $f$ as
\[
                 f=g^{2m}\prod_{j=1}^{s}p_j^{r_j},
          \qquad 1\le r_j<2m ,
\]
where $g$ is regular and the $p_j$ are distinct prime elements up to units. Set $\theta_j=r_j/(2m)$ and $v_{ij}=\operatorname{ord}_{D_i}(p_j)$. Then $s\ge1$ and
\begin{equation}\label{eq:affine-rounding}
 \min_{z\in\{0,1\}^s}\;\max_i\;\sum_{j=1}^{s} v_{ij}(\theta_j-z_j)\ \ge\ \tfrac32 .
\end{equation}
In particular the matrix $(v_{ij})$ has a square minor of absolute value at least two, and some row satisfies $\sum_j|v_{ij}|\ge3$. If $s=1$ there is a boundary zero of $p_1$ of order at least $\lceil 3/(2\theta_1)\rceil$ and a boundary pole of order at least $\lceil 3/(2(1-\theta_1))\rceil$.
\end{proposition}
\begin{proof}
The integral boundary basis gives $\Pic(U)=0$, so the canonical bundle of $U$ is trivial. Its normal affine coordinate ring is factorial because $U$ is smooth with zero divisor class group. Its units are constants, which have $2m$th roots. These facts justify the volume form and the stated factorization. Put $a_i=\operatorname{ord}_{D_i}(g\omega)$. Regularity of the given section of $m(2K_X+D)$ gives
\[
                       a_i+\sum_j v_{ij}\theta_j\ge-\tfrac12
                       \qquad\text{for all }i.
\]
For every $z\in\{0,1\}^s$, the nonzero top form $g\omega\prod_jp_j^{z_j}$ is regular on $U$. By \eqref{eq:no-log-top} it cannot have at most simple poles on all of $D$. Hence for some $i$ its integral order $a_i+\sum_jv_{ij}z_j$ is at most $-2$. Subtraction proves \eqref{eq:affine-rounding}, which is impossible when $s=0$. Rounding each $\theta_j$ to a nearest integer gives the row bound, and the two choices $z=0,1$ give the assertion for a single prime.

If $V=(v_{ij})$ were totally unimodular, the nonempty bounded polytope
\[
          \{z\in[0,1]^s\mid Vz\ge-\mathbf1-a\}
\]
would have an integral vertex. Indeed its right-hand side is integral and the active independent constraints have determinant $\pm1$, since the box constraints only add signed unit rows. This vertex would yield a nonzero logarithmic top form, a contradiction.
\end{proof}

\appendix
\section{The rank-zero one-section theorem}\label{app:m03}
This appendix incorporates the proof text of \cite{One}. Numerical record identifiers retain their original meanings.
\subsection{The model and the result}
All surfaces are over $\mathbb C$. The Negativity Conjecture
\cite[Conjecture 1.1]{PalkaPelka} predicts
$\kappa(K_X+B/2)=-\infty$ for a log smooth completion of a
smooth $\mathbb Q$-acyclic surface. We study a particular
ample model which may occur in an attempted counterexample.
The following are the exact hypotheses for our new bound.

\begin{enumerate}[label=(\roman*)]
\item $T$ is a smooth projective rational surface,
$\Delta=\sum_{i=1}^n B_i$ is reduced and connected, and
the $B_i$ form an integral basis of $\operatorname{Pic}(T)$.
The normalizations are rational. The incidence graph with
a vertex for each point with several branches and an edge
for each local branch is a tree. In particular distinct
branches at a point belong to different components. The
complement has Euler characteristic one.
\item $(T,\Delta/2)$ is klt, with only simple plane curve
singularities of types $A,D,E$ on the boundary.
\item $\tau:T\to Y$ is the minimal resolution of a normal
projective klt surface. Its exceptional curves are boundary
components. There is an ample $\mathbb Q$-Cartier divisor
$L$ with
\[
 \Theta=\tau^*L=2K+\sum\beta_i B_i,
 \qquad 0<\beta_i\le1,\qquad
 \beta_i=1\quad\text{if }\tau(B_i)\text{ is a curve}.
\]
Here $K$ is the representative of $K_T$ in the boundary basis.
All the equalities used in numerical arguments may equally
be taken in $\operatorname{Pic}(T)\otimes\mathbb Q$.
\end{enumerate}
A component mapping to a curve is called surviving. The
rank equality is $n=\rho(T)$. The basis hypothesis is
stronger than this equality. For an integral homology plane
the boundary basis and tree are the usual consequences of
relative homology and duality on a smooth completion.
We make no assumption on the signs of $K$ along surviving curves.

\begin{theorem}\label{m03:thm:one}
Under (i)--(iii) one has
\[
                         h^0(T,2K+\Delta)=1.
\]
\end{theorem}

\begin{corollary}\label{m03:cor:separated}
The separated rank-difference-zero model with mixed surviving
canonical signs of \cite[Section 1]{Mixed} cannot occur, subject
to the inputs and lower bound of that manuscript.
Consequently the separated rank-zero package of \cite{Zeros}
is excluded if its deduction of the two signs is retained.
\end{corollary}
\begin{proof}
The model in \cite{Mixed} has (i)--(iii). Its main theorem
gives $h^0(T,2K+\Delta)\ge2$, contradicting Theorem~\ref{m03:thm:one}.
The final theorem of \cite{Zeros} supplies the sign assumption
under its extra hypotheses.
\end{proof}

\subsubsection{Numerical identities}
Write
\[
 A=2K+\Delta,\quad a=h^0(A),\quad h=h^0(K+A),\quad
 G=p_a(\Delta),\quad V=\Theta^2.
\]
Weights are negatives of self-intersections.
We recall the elementary exceptional-block argument of
\cite[Section 2]{Mixed} to make the new bound independent
of the sign results there. For a connected exceptional block
let $M$ be its negative intersection matrix, $b_i=M_{ii}-2$,
$v_i$ its external contacts and $c_i=1-\beta_i$.
A minimal resolution of a klt surface singularity has a
negative definite tree of smooth rational curves of weights
at least two. The equations on this tree give
\[
 M\beta=v+2b,\qquad
 c^tMc=2-\sum v_i-\sum b_i-c^t(v+2b).
\]
There is at least one external contact. If $c\ne0$, all
weights are two and there is one transverse attachment.
Among the simply laced finite Dynkin trees, a marked column
$M^{-1}v\le\mathbf 1$ is possible only for an end of an $A$
chain, the middle of $A_3$, or the long end of $D$ (up to
symmetry). This follows by the inverse Cartan diagonals
$i(l+1-i)/(l+1)$ on $A_l$, $1,\dots,l-2,l/4,l/4$ on
$D_l$ and diagonals greater than one on the $E$ diagrams.
The last two marked possibilities have two free leaves of
weight two at one vertex. Their rows agree modulo two,
contradicting the integral basis. A fractional chain of length
$b$ therefore has coefficients $b/(b+1),\ldots,1/(b+1)$
from the attachment to its free end. If $c=0$, internal
valence plus external contact at a vertex equals $2-b_i$.
Thus integral blocks are chains of type $[3,2^{q-1}]$ from
the free tip, or weight-two chains with one attachment at
each end, counting the two contacts together for length one.

Let $d_i=AB_i$, $p_i=p_a(B_i)$, $w_i=-B_i^2$ and
$m_i=\sum_{j\ne i}B_iB_j$. Then
\begin{equation}\label{m03:eq:weight}
 w_i=d_i+4-4p_i-m_i.
\end{equation}
On a fractional block $d_i=-1$ at its tip and zero elsewhere.
Integral blocks have degree zero. Surviving curves have $d_i>0$.
If $f_i$ is the list of lengths of fractional chains at a survivor, then
\begin{equation}\label{m03:eq:degrees}
 \theta_i=\Theta B_i=d_i-\sum_{b\in f_i}\frac1{b+1}>0,
 \qquad \phi=\sum_i\sum_{b\in f_i}\frac b{b+1}.
\end{equation}

The fractional support is SNC and meets the remaining
boundary transversely at smooth points. Kawamata--Viehweg
vanishing applies to $K+\lceil\Theta\rceil=K+A$, and to
$A=K+\Theta/2+\sum(1-\beta_i/2)B_i$ with the displayed
klt boundary. Consequently Riemann--Roch gives
\[
 AK=\Theta K=h-a,\qquad A^2=a+h-2,\qquad V=a+h-2+\phi .
\]
The correction follows by squaring $A-\Theta$, supported on
the fractional chains, where $K$ has degree zero.
Using $K^2=10-n$, adjunction for $\Delta$ gives
\begin{equation}\label{m03:eq:rank}
 n+G=10+2a-h,\qquad
 \sum_i d_i=3a-h-2,\qquad \Theta\Delta=3a-h-2+\phi .
\end{equation}

At least one surviving coefficient of $K$ is negative.
Otherwise on every exceptional block its coefficient column
is $M^{-1}(v_K-b)$ with $v_K\ge0$ from the surviving
neighbours. It is at least $-M^{-1}b\ge-\beta/2$,
hence nonnegative by integrality. This would make $K$
effective on a rational surface. At a negative survivor the
coefficient of $\Theta$ is negative as well, so at least
one other survivor is needed by $\Theta^2>0$. Also, if
$K$ and $\Theta$ were proportional, the ratio would be
positive by that same coefficient. This would make $K$ big.
Thus Hodge index gives
\begin{equation}\label{m03:eq:index}
 (a-h)^2> V(10-n),\qquad \theta_i^2\ge -Vw_i .
\end{equation}
If $a=0$, positivity of $\Theta\Delta$ implies $V>2h$
and $10-n=G+h\ge h$. This contradicts \eqref{m03:eq:index},
including when $h=0$.

\subsection{Changing coefficients on branch curves}
Let $\pi:X\to T$ be the minimal embedded resolution with
reduced total divisor $B$. This is an SNC rational tree.
At successive centres the reduced total boundary has multiplicity
two or three. Its arithmetic genus drops by zero or one,
respectively, by adjunction after a blowup. Thus there are
$G$ centres of multiplicity three. Consequently
\[
 (K_X+B)^2=(K+\Delta)^2-G=a-2.
\]
Also $2K_X+B=\pi^*\Theta+R$ with $R\ge0$. Indeed the
crepant coefficient over a centre for $2K$ is the sum of the
coefficients with multiplicities minus two, always at most one.
Thus $K_X+B$ is big. On the strict transform of a surviving
component the divisor $2K_X+B$ is positive in degree, since
$R$ omits it. All other vertices have weight at least two
except the last exceptional fork over each nonnodal point,
which has weight one and valence three. Hence every vertex
of valence at most two has weight at least two, by
$(2K_X+B)C=-C^2+\operatorname{val}(C)-4$.
There must be a vertex of valence at least three, since a chain
of these weights would be negative definite.

\subsubsection{Simultaneous chain contraction}
Contract every string of vertices of valence at most two.
These are terminal twigs or links between branch vertices.
They are disjoint and negative definite. Here and below any
subcollection of such strings, or terminal substrings, can
also be contracted projectively. Indeed for their reduced
union $E$, add positive rational multiples of its components
to an ample divisor $H_0$ to get $P_0$ orthogonal to $E$,
using the nonnegative inverse of each negative intersection
matrix. For sufficiently divisible large $m$,
$mP_0-E-K_X$ is nef and big. Off $E$ it is ample plus
an effective sum supported on $E$, and on a component of
$E$ its degree is two minus its valence in $E$.
Kawamata--Viehweg vanishing makes restriction of $|mP_0|$
to $E$ surjective. A line bundle of multidegree zero on a
rational tree is trivial. Off $E$ the subsystem from $|mH_0|$
separates points, so Stein factorization gives the asserted
contraction to a normal projective surface.

Write $Y'$ for the result of contracting all strings and
$C_i$ for the remaining curves. Put $P=K_{Y'}+\sum C_i$,
and $M$ for the negative intersection matrix of the full tree
on $X$. Index the branch vertices by $I$ and the others by $J$.
Set $b_v=\operatorname{val}(v)-2$ and
\begin{align*}
 N&=M_{JJ}^{-1},& H&=M_{II}-M_{IJ}NM_{JI},\\
 L'&=b_I-M_{IJ}Nb_J,& q&=a-2+b_J^tNb_J .
\end{align*}
By orthogonal projection $H=-(C_i C_j)$, $L'_i=PC_i$,
$q=P^2$, and $b_J^tNb_J$ is the sum of inverse diagonal
entries at the free tips. In particular $q>0$ when $a\ge2$.
A twig of determinant $p$ adds $-1/p$ to the branch entry of
$L'$ in addition to $b_i$, by the inverse corner formula.
A link of determinant $p$ gives $C_i C_j=1/p$,
including $p=1$ for a direct edge.

\begin{lemma}\label{m03:lem:lower}
Suppose $a\ge2$ and let $0\le u_i\le1$ be rational numbers.
Put
\[
 p_0=u^tL',\qquad r_0=-\sum_{i<j}H_{ij}u_i u_j,
 \qquad D_u=P-\sum_i u_i C_i .
\]
If $q-p_0>0$ and $q-2p_0-u^tHu>0$, then
\begin{equation}\label{m03:eq:orb}
              q-2p_0-u^tHu\le3(1-p_0+r_0).
\end{equation}
\end{lemma}
\begin{proof}
The pushforward $P$ is big and of positive square. The two
hypotheses are $PD_u>0$ and $D_u^2>0$. On pulling back to a
resolution, $D_u$ belongs to the same component of the positive
cone as $P$, hence is big by Riemann--Roch.

The marked quotient singularities are cyclic of order $p$
by the Hirzebruch--Jung description. Opposite end curvettes
have local intersection $1/p$, by the same corner formula.
On the local degree-$p$ uniformizing cover, unramified off the
origin, their pullbacks have intersection one by the projection
formula. They are smooth and transverse. For one curvette add
an auxiliary opposite one, meeting the exceptional curve at a
different point when the length is one. This proves log
canonicity and gives local orbifold values $u_i/p$ at a twig
and $u_i u_j/p$ at a link, by
\cite[Theorem 0.1 and Proposition 9.3.1]{Langer}.
A direct edge has the usual product value.
The complement contributes one. The punctured branch curves
give $\sum_i u_i(2-\operatorname{val}(i))$. Adding the twig
and link terms yields $1-p_0+r_0$. The formula extends to
coefficient zero by the same stratification.
Langer's inequality applies since a multiple of $D_u$ is
effective. This proves \eqref{m03:eq:orb}.
\end{proof}

\subsubsection{Bounds usable before the graph is complete}
We record an auxiliary version, valid even before assuming
$a\ge2$. Select disjoint terminal strings with weights at
least two and any subset of the final exceptional forks.
Contract just those strings and lower the selected forks by
$1/2$. The forks are disjoint since they come from different
points. Bigness follows before pushforward from
$2(K_X+B)=\pi^*\Theta+R+B$.
Apply the same orbifold computation, retaining all other
curves with coefficient one. Each selected fork contributes
$1/4$ to the left of the bound below. A selected string
with negative matrix $M_0$ of size $l$, ordered from its tip,
contributes
\[
 (M_0^{-1})_{11}
 +\begin{cases}
 -1/(2\det M_0)+(M_0^{-1})_{ll}/4,
             &\text{if attached to a selected fork},\\
 0,          &\text{otherwise}.
 \end{cases}
\]
Indeed the fork has $b_i=1$ and weight one, giving
$1/2-1/4$ before the string corrections. If the total
contribution is $I_0$, this gives
\begin{equation}\label{m03:eq:cost}
                            a+I_0\le5.
\end{equation}
One tip already gives $a\le4$. The fractional chains give
$\phi\le5-a$, using all of them and no forks. Their contacts
are transverse and disjoint from the nonnodal points.
In particular a single tip of weight $w$ contributes $1/w$
or $3/(4w)$ if incident to a selected fork.

\subsection{A finite calculation on the incidence tree}
\label{m03:sec:catalog}
We now test every possibility with $a\in\{2,3,4\}$.
This section describes the finite proof in \texttt{centroid.cpp},
\texttt{catalog.py}, \texttt{local.py} and \texttt{verify.py}.
In particular an enumeration up to a guessed numerical cutoff
is unnecessary.

\subsubsection{The local data}
Refine the incidence tree by adjoining a leaf at every
unibranch singular point. At a point with $r$ branches give
its vertex weight $z=\delta-r+1$, called its mass below.
For clarity, this weight is unrelated to self-intersection.
The masses of the point vertices sum to $G$ by the genus
formula. A component has mass $1+d_i\ge0$.
The following table lists the nonnodal choices. The third
column gives the genera contributed on the normalizations'
images, with zeros suppressed. Contacts in the last column
refer to different local branches.
\[
\begin{array}{c|c|c|c}
\text{type}& z&\text{intrinsic genera}&\text{contacts}\\\hline
 A_{2j},\ j\ge1 &j&j&-\\
 A_{2j-1},\ j\ge2&j-1&-&j\\
 D_{2j+2},\ j\ge1&j&-&(1,1,j)\\
 D_{2j+3},\ j\ge1&j+1&j&2\\
 E_6&3&3&-\\
 E_7&3&1&3\\
 E_8&4&4&-
\end{array}
\]
For example $D_{2j+3}$ is the union of a cusp of type
$A_{2j}$ and a smooth branch transverse to its tangent.
The ordinary node has $z=0$ and contact one.

For exact reproducibility we describe the SNC replacement.
Each point gives one new trivalent vertex of weight one.
In the table below, increments are added to the original
component weights. A list in brackets runs from the fork
outward. Unless a linking string is indicated, the strict
transform meets the fork directly. A superscript on a
weight gives its repetition count.
\[
\begin{array}{c|l|l|l}
 &\text{increments}&\text{free strings}&\text{link to a branch}\\\hline
 A_{2j}&4j+2 &[2], [3,2^{j-1}] &-\\
 A_{2j-1}&j,j &[2^{j-1}] &-\\
 D_{2j+2}&1,j,j &- &[2^{j-1}]\text{ to transverse}\\
 D_{2j+3}&4j+2,1 &[2] &[3,2^{j-1}]\text{ to smooth}\\
 E_6&12 &[4],[2,2]&-\\
 E_7&6,2 &[3]&[2]\text{ to smooth}\\
 E_8&15 &[3],[2,3]&-
\end{array}
\]
These entries follow by adding the square of each multiplicity
on blowing up. For a type $A$ cusp the multiplicities are
$j$ copies of two followed by two ones. For two tangent
smooth branches there are $j$ common centres. A transverse
third branch leaves after the first blowup. In the odd $D$
case the transverse branch meets the first exceptional curve
of the cusp resolution. For the $E$ cases use respectively
$(3,4)$, the $(2,3)$ cusp with its tangent, and $(3,5)$
as local parametrization exponents. The multiplicities for
the first and last are $(3,1,1,1)$ and $(3,2,1,1)$.
These rules also specify the attaching ends of the strings.

For the preliminary bound \eqref{m03:eq:cost}, choose the final
fork at each nonnodal point. The fork and its free strings
give at least $7/8$ for a unibranch point, $5/8$ for a
tangent pair or odd $D$, $1/2$ for $E_7$, and $1/4$ for even
$D$. For the unibranch $A$ case it suffices to check the
string $[3,2^{j-1}]$ from the fork, whose contribution
is at least $1/4$. For $E_6,E_8$ use the displayed strings
in full. A strict transform with no other incident point
is a tip. We may also charge $1/w$ at an ordinary attachment,
or at least $3/(4w)$ at a nonnodal one, with $w$ its weight
after resolution. Omitting some of these charges only enlarges
the search. Distinct tips in these charges are disjoint, since
the resolved tree has a branch vertex.

\subsubsection{Bounding each side without bounding the valences}
Set
\[
 N=n+G,\quad R=10+2a,\quad c=12-a,\quad
 S=N+\sum_i d_i=2N-c .
\]
We have $N\le R$ and $S$ is the total mass.
A weighted tree has a vertex such that each side remaining
on removal has mass at most $\lfloor S/2\rfloor$. Indeed
walk into a side of mass greater than half whenever one
exists. No edge can be reversed on this walk. If the chosen
vertex is a node of mass zero, either adjacent component
also works. A tip of degree $-1$ cannot be central since
$S>0$. Thus it suffices to use component centres and nonnodal
point centres. No side needs mass greater than
\[
       B_*=R-\lceil c/2\rceil=9,11,14
              \quad\text{for }a=2,3,4\text{ respectively}.
\]

A partial tree stores $N$ locally as the number of
components plus the point masses. Construct open component
trees in increasing order of mass $s$ up to $B_*$. An open
root lacks its incoming point. At mass zero the sole possibility
is the free $(-2)$ tip of degree $-1$, which can only have
an incoming node. For each positive mass choose a multiset
of outgoing point trees, including ordinary nodes, whose
masses sum to $s'\le s-1$. Set $d=s-1-s'$. Before the
incoming point, compute $w$ by \eqref{m03:eq:weight} from the
known contacts and intrinsic genus. An incoming point lowers
this provisional weight by at least one. For $d=0$ require
intrinsic genus zero and final weight at least two.
For $d>0$ require final weight at least $-C d^2$, with
$C=2$ for $a=2$ and $C=1$ otherwise, by \eqref{m03:eq:index}
and $\theta_i\le d$. Indeed $V\ge1/2$ for $a=2$ since
when $h=0$ at least one fractional chain is needed.
For $a\ge3$ we have $V\ge1$.

Once the open component trees of mass $s$ have been built, a
point tree of that mass consists of a node with such a child,
or a nonnodal point of mass $z$ with zero, one or two children
of total mass $s-z$. Insert every orientation of the local
types in the table. One unibranch entry for each $z$ suffices
at this stage because the matrix only remembers the intrinsic
genus. All local types are restored before using a resolution.
The cost budget is $5-a$. Individual preliminary contributions
are rounded down in units of $1/720720$.

At a component centre choose a nonempty multiset of point
trees of total mass $s'$. Use
$d=2N-c-1-s'\ge0$. If the largest side has mass $j$, require
$j\le N-\lceil c/2\rceil$. This explains the last-side loop
in \texttt{center}, where the smallest possible $N$ is
$\max(\lceil(c+1+s')/2\rceil,j+\lceil c/2\rceil)$.
At a point centre take one to three open trees of total
mass $s'$ and sum $N'$ of their local $N$ values. Necessarily
\[
                 z=c+s'-2N',\qquad N=N'+z .
\]
Require $z\ge1$, $N\le R$ and the same largest-side bound.
Use all point types of this mass and arity. Equal-mass sides
may be repeated. Two ordinary bare $(-2)$ tips at one vertex
are impossible by the mod-two argument. This construction
covers every tree by induction, including a central triple
point and the two equal sides of an even total mass.

\subsubsection{Determinants and exact certificates}
Use $M=-(B_iB_j)$ on $T$. For an open component with final
weight $w$ store the determinant as $wP-Q$, starting from
$(P,Q)=(1,0)$. Adding a side with determinant $p$ and
correction $q'$ replaces this pair by
$(Pp,Qp+Pq')$. For one child of determinant $p_1$ with
root-deleted determinant $P_1$ and contact $x$, use
$(p,q')=(p_1,x^2P_1)$. For two children with contacts $x,y$
to the parent and mutual contact $l$, the pair is
\begin{align*}
 p&=p_1p_2-l^2P_1P_2,\\
 q'&=x^2P_1p_2+y^2P_2p_1+2xylP_1P_2 .
\end{align*}
These are cofactor expansions, valid also at zero determinants.
A common prime divisor of $P,p$ forces the resulting
determinant and root-deleted determinant to vanish modulo
that prime, hence forces the same divisibility on the final
determinant. Such a pair can be skipped.

Retain exactly the required determinant signs and canonical
square by imposing
\[
 \det M=-1,\qquad
 \det\begin{pmatrix}M&k\\k^t&n-10\end{pmatrix}=0,
 \qquad k_i=w_i-2+2p_i.
\]
Indeed the canonical column is $-M^{-1}k$.
The second test uses fraction-free elimination with row
interchanges. The table counts generator visits to the final
test loops, including repetitions and with some local tests
still to be applied, then calls passing the determinant, and
then output records.
\begin{center}
\begin{tabular}{crrrr}
\toprule
$a$ & Visits & Determinant & Raw output & After reduction\\
\midrule
2 & 100316686 & 15543 & 1476 & 956\\
3 & 1124537588 & 32951 & 620 & 576\\
4 & 408656984 & 1400 & 1 & 1\\
\bottomrule
\end{tabular}
\end{center}

The last column removes repeats and applies the surviving
component count, the existence of a negative surviving
coefficient, \eqref{m03:eq:degrees}, $0<V\le3+h$ and
\eqref{m03:eq:index}. For isomorphism testing use the minimum
over all roots of the recursively sorted subtrees, recording
weights, genera, edge contacts and the mutual contact
within a triple. Every triangle comes from a single point
since the incidence graph is a tree. In the remaining
double contacts allow all possible allocations of cusp
genus to either branch of odd $D$ or $E_7$ as well as
ordinary tangency. Distribute each residual genus over
all multisets of unibranch $A,E_6,E_8$ points, allowing
repeated exceptional types.

For each graph assigned to Lemma~\ref{m03:lem:lower}, the
file \texttt{certificates.json} supplies a rational vector
for every resolution. The checker forms the full resolved
matrix, recomputes its Schur complement and checks
$0\le u_i\le1$ and the three strict inequalities
\[
       q-p_0>0,\qquad D_u^2>0,\qquad
       D_u^2-3(1-p_0+r_0)>0 .
\]
No completeness of a search for these vectors is needed.
The resulting counts are as follows. The variant column
counts resolutions of the graphs excluded by the inequality.
An omitted value of $h$ has no graph.
\begin{center}
\begin{tabular}{ccrrrr}
\toprule
$a$ & $h$ & Graphs & Excluded by \eqref{m03:eq:orb} & Variants & Left\\
\midrule
2&0&779&714&1126&65\\
2&1&161&143&156&18\\
2&2&16&1&1&15\\
\midrule
3&0&367&367&724&0\\
3&1&136&136&196&0\\
3&2&54&54&73&0\\
3&3&15&15&18&0\\
3&4&4&4&4&0\\
4&1&1&1&1&0\\
\bottomrule
\end{tabular}
\end{center}
The smallest strictly positive excess in the last inequality
for each of $a=2,3,4$ is $67/283920$, $1/1890$ and $265/798$
respectively. For instance the sole $a=4$ graph already has
$q=2659/798>3$ at $u=0$. Hence only $a=2$ remains.

\subsubsection{Seventeen short Riemann--Roch obstructions}
For seventeen of the eighteen graphs with $h=1$ an integral
column $E$ in the same file satisfies
\[
    E^2=KE=-1,\qquad \Theta E\in\{0,-1/2\}.
\]
There are ten of degree zero and seven of degree $-1/2$.
Since $\Theta(K-E)=-1-\Theta E<0$, Riemann--Roch forces
$E$ effective. Negative degree is impossible. At degree
zero every component must be $\tau$-exceptional, with
nonnegative canonical degree, again impossible.
The remaining record is treated in Section~\ref{m03:sec:r13hi116}.

\subsection{A rational ruling obtained by peeling the fixed part}
\label{m03:sec:r13pen}
In this section take $a=2$, $h=0$. On $T$ one has
$A=2K+\Delta$, $A^2=0$, $KA=-2$, $\Theta^2=\phi>0$.
The fixed divisor of $|A|$ is not initially assumed to be
supported on the boundary.

\begin{theorem}\label{m03:thm:r13pen}
The moving part of $|A|$ is a base-point-free rational ruling
with fibre $F$. The fixed part $R$ is nonzero and reduced.
Each connected component of $R$ is a nodal tree of smooth
rational $(-2)$-curves in the boundary. It meets
$B=\Delta-R$ in exactly one point, transversely. Moreover
\[
                       F\sim2K+B,\qquad FB=4.
\]
The component in each such tree at its attachment to $B$
is a section. All the other components are vertical.
\end{theorem}
\begin{proof}
Let $F$ be a general member of the moving part. It is irreducible.
Indeed after resolving the base points, Stein factorization
gives a morphism to a rational curve. If the degree on that
base were $d>1$, pulling back all $d+1$ independent sections
would contradict completeness and dimension one of the
original pencil. Every integral component $C$ of a member of
$|A|$ has arithmetic genus zero, since $h^0(K+C)=p_a(C)$
by adjunction and $h^0(K+A)=0$. In particular $F$ is smooth
rational. Its nonnegative square is zero by Riemann--Roch,
since $2=h^0(F)\ge 2+F^2$ and $h^2(F)=0$.
The moving pencil therefore has no base points.

We subtract irreducible curves $C$ with $LC<0$ one by one,
starting from $L=A$, and write $S=A-L$ for the subtractions
so far. Such curves are fixed components. Throughout the
procedure
\[
 h^0(L)=\chi(L)=2,\qquad h^0(K+L)=0,\qquad L^2=-KS\le0 .
\]
Indeed the initial Euler characteristic is two. For each
subtraction,
$\chi(L-C)=\chi(L)-LC-1\ge2$ by adjunction, whereas
$h^0(L-C)=2$ and $h^2(L-C)=0$. Thus $LC=-1$ and equality
persists. Also $h^0(K+L)=0$ by inclusion, so
$\chi(K+L)\le0$ since $L$ is nonzero effective. This Euler
characteristic equals $L^2$ because $\chi(L)=2$.
Expansion of $L(L-K)=2$ gives $L^2=KL+2=-KS$.

While $S$ is reduced and supported in $\Delta$, it is proper,
since $L=2K$ cannot be effective. Each connected component
of $S$ is a nodal rational tree. Indeed $h^0(K+S)=0$ and
the dualizing sequence gives $h^1(\mathcal O_S)=0$.
Vanishing of the arithmetic genus on a reduced connected
curve of this kind forces its branches to meet in ordinary
nodes, by the genus formula and tree incidence. Set $c$ equal
to the number of connected components. We have
\[
 -2AS+S^2=L^2=-KS,\qquad AS=-c.
\]
Thus $AS=KS-2c+(\Delta-S)S$ gives
$KS=c-(\Delta-S)S\le0$ by connectedness of $\Delta$.
It follows that $KS=0$ and all $c$ attachments are simple.

Inductively each subtraction is of a new boundary $(-2)$-curve.
Suppose this holds so far. An old component has nonnegative
intersection with $L=2K+(\Delta-S)$ since it is $K$-trivial.
An exterior curve with $LC=-1$ must satisfy $KC<0$,
contradicting $K(S+C)\ge0$ and $KS=0$.
Thus $S+C$ is reduced boundary and the preceding calculation
gives $KC=0$, as required.

The process stops since every subtraction decreases the
fixed part. At termination $L$ is nef of square zero and
$LF=0$, since $L-F$ is effective. By Hodge index $L$ is
numerically proportional to $F$ and $KL=KF=-2$ forces
$L=F$ in class. Hence no fixed component remains and $S=R$.
A fractional tail exists since $\phi>0$ and its tip has
$A$-degree $-1$, so $R\ne0$. Finally $F\sim 2K+B$ gives
$FB=4$, and on each component of $R$ the fibre degree equals
the intersection with $B$. This proves the assertions.
\end{proof}

\subsubsection{Completion of the reducible fibres}
\label{m03:sec:r13pencompletion}
Write $M=(\Delta_i\Delta_j)$ for the intersection matrix,
with its actual signs, and use the integral boundary basis
for divisor columns. In particular the column $f$ of $F$
has entry $2k_i+\mathbf1_{\{\Delta_i\subset B\}}$,
where $k_i$ is the coefficient of $K$.
Put $d=Mf$. Here $d_i$ is a fibre degree. No fibre can
be supported entirely in the boundary. In fact $FB=4$
provides a horizontal component of $B$, with odd coefficient
in $f$, while the column of an entirely vertical boundary
cycle has coefficient zero there.

A rational ruling with section on a smooth surface is obtained
by point blowups of a smooth ruled surface in fibres. To see the
relevant facts, every component of a reducible fibre is negative,
and some component has negative canonical degree since
$KF=-2$. Adjunction makes it a smooth rational $(-1)$-curve.
Contracting such components leaves a ruling with section and
only irreducible fibres, necessarily reduced and smooth rational
by the section and adjunction. Reversing the contractions gives
the assertion. In particular the reduced supports of reducible
fibres are SNC trees, and for $n=\rho(T)$
\[
                 \sum_{p}(r_p-1)=n-2,
\]
where $r_p$ is the number of components over $p$.
There is at least one reducible fibre since $n\ge3$ by the
two surviving components and a fractional tail. All components
of all reducible fibres together span $F^\perp$, of dimension
$n-1$. Indeed they span the fibre class and every vertical
exceptional class in the blowup description. In particular
each boundary component of degree zero occurs among them
and has negative square.

\begin{lemma}\label{m03:lem:r13penlist}
Let $E$ be any exterior component of a reducible fibre and
$w=(E\Delta_i)_i$. Then $w$ is a nonnegative integral column
with
\begin{align*}
 s=\sum_{\Delta_i\subset B}w_i &\in\{0,2\},&
 0\le w_i&\le\max(1,d_i),\\
 \sum_{\Delta_i\subset R}w_i &>0,&
 f^tw&=0,\qquad w^tM^{-1}w=s/2-2.
\end{align*}
Its column in the boundary basis is $M^{-1}w$.
\end{lemma}
\begin{proof}
From $0=FE=2KE+BE$ and adjunction we get $BE=4+2E^2$.
Negativity gives the two possibilities for $s$.
A vertical component meets $E$ at most once by the SNC tree
description. A horizontal component meets the entire fibre
with degree $d_i$, bounding its contact with $E$.
Finally $AE=RE$ since $A\sim F+R$ and $FE=0$.
But $AE\ge\Theta E>0$ on exterior curves. The column and
pairing identities now follow directly. In particular the
entries on $R$ are binary.
\end{proof}

Here is the exact test in \texttt{r13pen\_finish.py}.
Adjoin all the candidate columns of Lemma~\ref{m03:lem:r13penlist}
to the basis columns of the vertical boundary components.
If their rank is smaller than $n-1$, discard the record.
Otherwise take every subset of size at least $n-1$ containing
all mandatory boundary columns. No column can be needed
twice since distinct irreducible curves of the same negative
class would have negative intersection. Require every
off-diagonal intersection to be zero or one. Join the pairs
with intersection one. Each connected component must have
at least two vertices, one fewer edge than vertices, and
singular intersection matrix (the fibre multiplicity vector
is in its kernel). Finally the number of vertices minus the
number of connected components must be $n-2$ as proved above.
Failure for every subset excludes the record. This is a
necessary test only and makes no assumption that numerical
candidate columns are represented by actual curves.

Among the 65 remaining records for $a=2$, $h=0$, exactly
49 fail the rank test and the other 16 fail the fibre test.
No such ruling remains.

\subsection{The affine \texorpdfstring{$E_8$}{E8} configuration with a genus-three component}
\label{m03:sec:r13hi116}

We exclude the following configuration on $T$. There is a divisor
$F\sim-K_T$ of type $\widetilde E_8$ with its null multiplicities
and all components of square $-2$. The remaining boundary component
$C$ satisfies
\[
      C^2=5,\qquad CF=1,\qquad p_a(C)=3 .
\]
It meets the unique multiplicity-one component transversely.
This is the sole residual graph in the preceding calculation with
$a=2$, $h=1$. With the vertex order of the checker the
component $C$ is number zero and the multiplicities of $F$
at numbers one to nine are
$(6,1,2,3,4,5,4,3,2)$. The arms from the central vertex
have lengths five, two and one. The genus can be distributed
as three ordinary cusps, as $A_2+A_4$, or as a single $A_6$
or $E_6$. In the first two cases $q$ of Lemma~\ref{m03:lem:lower}
is $11/3$ or $31/10$, respectively, contradicting
\eqref{m03:eq:orb} at $u=0$. It remains to exclude a single
$A_6$ or $E_6$ on $C$.

\subsubsection{The anticanonical pencil}
The divisor $F$ is nef with $F^2=0$. Put $E=C-3F$. Then
$E^2=K_TE=-1$, and $E$ is effective by Riemann--Roch
since $F(K_T-E)=-1$. Write an effective representative
as $Y+V$ with $Y$ integral, $FY=1$, $FV=0$ and $V$ effective.
Then $EV=CV\ge0$ since $C$ is not a component of $V$.
By adjunction and the index theorem
\[
              -1\le Y^2=-1-2EV+V^2\le -1 .
\]
Thus $V$ is numerically proportional to $F$ and $EV=0$, so $V=0$.
Consequently $E$ is a smooth rational $(-1)$-curve with
$EC=2$. It meets only the multiplicity-one component of $F$,
once and transversely.

Contract $E$ by $\pi:T\to S$ to a point $P$. Put $L=-K_S$.
Then $\pi^*L=F+E$ is nef and big, $L^2=1$, and
$\bar C=\pi_*C\sim3L$ has multiplicity two at $P$.
The divisor $\bar F=\pi_*F$ belongs to $|L|$, and $P$ is
a smooth point of its multiplicity-one component. Furthermore
$\bar C$ misses all eight other components.

Vanishing and Riemann--Roch give $h^0(mL)=1+m(m+1)/2$ for $m\ge1$.
If $M$ is the moving class of $|L|$ then $M^2\ge0$ and
$0<LM\le1$ by the index theorem and nefness. Thus $M^2\le1$
and $M^2\equiv LM\pmod2$, proving $M^2=1$. Equality in the
index theorem rules out a fixed part. The pencil has a single
simple base point $q_0$, necessarily at a smooth point of
$\bar F$ on its multiplicity-one component. Blowing up $q_0$
gives a rational elliptic surface with a section, with a fibre
of type $\mathrm{II}^*$ coming from $\bar F$. Indeed the
general member is smooth by Bertini and simplicity of the
base point, and connected since the fibre meets the exceptional
section once. The canonical class is minus a fibre, so the
ruling is relatively minimal. If $P=q_0$ this is $T$ itself
and $CF=1$ makes $C$ a section, contradicting $p_a(C)=3$.

\subsubsection{The Weierstrass coordinates}
Use coordinates $u,v$ on the base, with $v=0$ giving the
$\mathrm{II}^*$ fibre. In weights $1,1,2,3$ the equation is
\[
            y^2=x^3+\alpha v^4x+\lambda uv^5+\beta v^6,
                   \qquad \lambda\ne0 .
\]
Here we use the standard global Weierstrass form for a rational
elliptic surface and the orders at $\mathrm{II}^*$, which are
at least four and exactly five for its two coefficients
by \cite[Table 1 and Section 4.10]{SS}.
The weighted model contracts the section and the eight components
away from the section. There are no other reducible fibres since
these eight components, a fibre and the section already span
the Picard space of rank ten. On $S$ the coordinates $x,y$
are sections of $2L,3L$, respectively. Equivalently, on the
elliptic surface their divisor classes are twice and three times
the sum of the section and a fibre, by their pole orders at the
section and their transition factors at infinity. By the dimension
calculation above the seven monomials
$u^3,u^2v,uv^2,v^3,ux,vx,y$ form a basis for $H^0(S,3L)$.
Their independence also follows from the pole orders on a
general fibre.

On $v=0$ off the contracted $E_8$ point take $x=y=1$.
The coordinate on this chart is $u$, with $q_0$ at $u=0$.
The restriction of the equation of $\bar C$ is a cubic in $u$
with no quadratic term. Its leading coefficient is nonzero
since $\bar C$ misses the contracted point. It has a double
root at $P$, which is nonzero by the preceding argument.
After rescaling it is $(u-1)^2(u+2)$. Thus the only other point
there is simple. Normalize $\lambda=1$ by rescaling $v$.
In the full equation of $\bar C$ the coefficients of $u^2v$
and $vx$ sum to zero, since $\bar C$ is singular at $P$.
Indeed near $P$ one may set $x=1$, and $y=1+O(v^4)$.
A translation of $u$ by a multiple of $v$ kills both coefficients,
changing only the remaining constants. Hence in the affine
chart $v=1$ the equations are
\[
    y^2=x^3+\alpha x+u+\beta,\qquad
    2y+u^3-3ux+\ell u+m=0 .
\]
Eliminating $y$ identifies the curve in this chart with the
plane curve
\[
     P(u,x)=4(x^3+\alpha x+u+\beta)
                        -(u^3-3ux+\ell u+m)^2=0 .
\]

\subsubsection{The cusp cannot lie above infinity}
In the chart at $P$ write $s=1/u$, $X=x/u^2$ in terms of
the affine coordinates. The curve before blowing up satisfies
\[
   4(X^3+\alpha s^4X+s^5+\beta s^6)
                      -(1-3X+\ell s^2+ms^3)^2=0 .
\]
The root $X=1$ at $s=0$ is double with a separate simple root.
Multiplicity cannot increase on blowing up, so an $E_6$ cusp
cannot occur above this point. If an $A_6$ cusp occurs there,
the original double germ is unibranch with delta invariant four,
since the blowup accounts for one and the cusp for three.
Hence the discriminant in $X$ has order nine. Indeed the
simple factor is a unit at the double root, and completing
the square in the quadratic factor gives a germ $w^2=s^j$
up to a unit, with $j$ odd and $(j-1)/2=4$. But the discriminant
through order five is
\[
 -432\big(\ell s^2+ms^3+(\alpha+3\ell^2)s^4
                          +(1+6\ell m)s^5\big)+O(s^6),
\]
and these four coefficients cannot vanish together.

\subsubsection{The finite singularity}
At a singular point $(z,x_0)$ put
\[
 c=z^3-3zx_0+\ell z+m,\qquad k=3z^2-3x_0+\ell,\qquad
 r=12x_0-9z^2 .
\]
The equation $P_u=0$ gives $ck=2$. The tangent cannot be
$u=z$, since its contact would be at least four for either
cusp, and the polynomial has degree three in $x$.
Write $t=u-z$, $w=x-x_0-pt$ so that the tangent is $w=0$.
Then
\[
 P=4w^3+(r+Dt-9t^2)w^2+
          (B_1t+B_2t^2+B_3t^3+6t^4)w+\sum_{i=2}^6 A_i t^i .
\]
All terms of degree at least two are obtained by expanding
\[
 4(w+pt)^3+(r+9z^2)(w+pt)^2
          -\big(c+kt+3zt^2+t^3-3(z+t)(w+pt)\big)^2 .
\]
For $E_6$ the tangent cone is a triple line, so
$r=B_1=A_2=D=B_2=0$. The first four conditions give
$c=-kz$, $k=6z^2$, $p=3z/2$. But then $B_2=27z^2\ne0$.

For $A_6$ one has $r\ne0$, $B_1=A_2=0$.
The critical branch $P_w=0$ is $w=dt^2+O(t^3)$.
On this branch $P$ has order seven by completing the square
analytically in the transverse variable. Comparing coefficients
through order five gives the necessary equations
\[
 B_1=A_2=A_3=0,\quad
 B_2+2rd=0,\quad A_4-rd^2=0,\quad A_5+Dd^2+B_3d=0.
\]
The cubic term of the critical branch cancels by $B_2+2rd=0$.
From $B_1=0$ we get $c=-kz-pr/3$. If $p=0$, then
$A_3=-4kz$ contradicts $ck\ne0$. In the displayed necessary
equations $p,z$ have weight one, $k,r$ weight two, $c$ weight
three and $d$ weight zero. Thus we may scale $p=1$, retaining
only the requirement $ck\ne0$. Now $A_3=0$ gives
\[
          r=-9k+6kz-6+27z-27z^2 .
\]
The last equation factors as $6(d-1)((2d-1)-(3d-1)z)=0$.

If $d=1$, the combination $dB_2+2A_4=0$ gives $k=3-6z$.
Thus $2z-1\ne0$, and $A_2=B_2+2rd=0$ require both
$27z^2-27z+8=0$ and $3z-2=0$, impossible.
Otherwise $d=(1-z)/(2-3z)$ and the same combination gives
\[
      (3z-1)k=-3(2z-1)(4-9z+3z^2) .
\]
Neither $3z-1$ nor $2z-1$ can vanish. Substitution in
$A_2=B_2+2rd=0$ now requires a common root of
\begin{align*}
 f&=108z^5-513z^4+918z^3-756z^2+288z-41,\\
 g&=9z^4-36z^3+48z^2-30z+7 .
\end{align*}
Their resultant is $153999792$. The polynomial calculations
are reproduced in \texttt{r13hi116.py}. This excludes the
last possible cusp and proves the assertion.

\subsection{The fifteen configurations with two adjoint sections}
\label{m03:sec:hi13}

Here $a=h^0(A)=2$ and $h^0(K+A)=2$. The labels in this
section are local. The graphs are numbered $0,\ldots,14$ in
\texttt{r13hi\_graphs.txt}. Write $B_i$ for their boundary
components, also indexed from zero. All have $K^2=-1$. Write $K=Z-Q$ in positive and
negative parts and $D=\Delta-Q_{\mathrm{red}}$.
In the ten records of the first subsection, $D$ is connected
by inspection of the listed contacts. Indeed, except for
record 4 its indices are simply $0,1$. In record 4 it
contains all indices except 2.

\subsubsection{Ten pencils with just one horizontal component}
In records $0,1,2,4,6,8,9,10,11,12$, the positive part of
$K$ is $Z=lF$, with $l$ respectively
\[
                 3,\ 4,\ 7,\ 2,\ 5,\ 6,\ 5,\ 4,\ 3,\ 2 .
\]
Direct multiplication gives $F^2=0$, $FB_0=1$ and $FB_i=0$
otherwise, with $B_0$ neutral. Thus $F$ is nef, $FQ=0$ and
$K=lF-Q$. We recall the argument for this situation, including
the case of a nonreduced $F$.

The cycle $F$ is one-connected. If $F=R+S$ with both parts
nonzero and $RS\le0$, then $FR=0$ and $R^2\ge0$, so $R$
is proportional to $F$ by the index theorem, impossible by
$B_0F=1$. As $p_a(F)=1$ its dualizing sheaf has a section and
has degree zero on each component. This section is nowhere
zero. Indeed removing a maximal proper subcycle $R$ on which
it vanishes gives a generically nonvanishing section on
$S=F-R$ of degree $-RS$, forcing $R=0$ by one-connectedness,
and the remaining degree is zero. Adjunction gives
$\mathcal O_F((l+1)F)\simeq\mathcal O_F$. The exponential
sequence gives torsion-freeness of $\operatorname{Pic}(F)$
because the underlying rational tree has $H^1(F,\mathbb Z)=0$
and free $H^2(F,\mathbb Z)$. Thus the normal bundle is trivial.
Rationality lifts the constant section, giving a genus-one
pencil with sole horizontal boundary member $B_0$, a section.

In a fibre containing a pole there must be a component $Y$
outside the pole meeting it, since an entire fibre supported
on poles contradicts the boundary basis and the fibre $F$.
This $Y$ has negative square and $KY=-QY<0$, so it is a
$(-1)$-curve with $QY=1$. Other vertical components of this
fibre away from the pole have weights one or two. At most one
of them can meet $Y$, and then only once. A double contact
or two neighbours would violate negative definiteness on a
proper subset of the fibre, using coefficients $1,2,1$ in
the latter case. As $Y$ cannot be contracted by $\tau$,
\[
                 0<\Theta Y\le AY\le DY-1 .
\]
If $Y$ lies in $D$ we have $DY\le -1+1+1=1$. Otherwise
$Y$ has to meet both the section and a vertical component
of $D$. Connectedness of $D$ requires that vertical block
also to meet the section, contrary to its degree one.

\subsubsection{A single construction for the other five records}
The remaining labels are given in the following table. Each
entry means a component index. $C$ is the reduced sum of the
listed members, $C_0$ its first member. The letters $X_1,X_2,X_3$
are auxiliaries on the surface used below.
\[
\begin{array}{c|c|rrrrrrr|ccc}
\text{row}& C&Y&L&\alpha&\beta&H&M&B&X_1&X_2&X_3\\\hline
3 &0,1,6&7&2&4&5&3&10&8&1&6&9\\
5 &2&7&0&3&4&6&9&10&1&5&8\\
7 &0,1&6&2&3&5&4&10&7&1&8&9\\
13&2&7&0&1&5&4&10&3&6&8&9\\
14&3&9&2&0&4&6&1&10&5&7&8
\end{array}
\]
Here $C$ is respectively a concurrent triple, a cusp, a
tangent pair, a cusp and a cusp. It is nef, primitive and
has square zero. The adjoint $K+C$ has a section by
adjunction. Its square and canonical degree are $-1$,
and it is orthogonal to $C$. A component of negative
canonical degree in this effective adjoint has negative
square since the radical of $C^\perp$ is spanned by $C$.
It is a $(-1)$-curve disjoint from $C$. Contract it. On
the resulting rational surface the remaining adjoint has
square and $C$-degree zero, hence is proportional to $C$.
A curve of $C$-degree one persists under the contraction.
Thus the multiple is integral and must be zero since the
canonical class is not pseudo-effective. This proves that
$K+C$ is represented by a single $(-1)$-curve $J$.
It is exterior by the boundary basis and a negative coordinate
of $K+C$. Directly,
\[
 JY=JM=1,\qquad JB=2,\qquad JB_i=0\quad
             \text{for every other member}.
\]
Contract $J$, then $Y$. In the first contraction the three
curves $Y,M,B$, previously pairwise disjoint, acquire a
common point. The first two are smooth and transverse there
and the third has multiplicity two. The second contraction
makes $B$ double again at the common point of $M,L,C_0$.
Indeed $Y$ now has square $-1$ and each of $M,L,C_0$ meets
it once at distinct points. The full intersection of $B$ with
$Y$ at this step is concentrated at its point on $M$.

The resulting surface has $K^2=1$. Contract successively
$L,\alpha,\beta$ to a smooth surface $V$. These are successive
smooth $(-1)$-curves. At each contraction $B$ has intersection
two with the contracted curve and $M,C_0,H$ have intersection
one. Each time the new double point is on $M$, since
$M$ and $B$ meet the next exceptional curve at the point just
created. For the first step this follows from their meeting
on $L$ at the image of $Y$, and thereafter from the chain
$L,\alpha,\beta$. The same computation gives on $V$
\[
 H^2=1,\quad HM=HC_0=3,\quad HB=6,\quad
 M^2=2,\quad B^2=17,\quad MC_0=4,\quad MB=10 .
\]
Intersection numbers here and below follow by adding the product
of the two contacts for each contraction. In particular $H$ is
a smooth rational curve of square one. Restriction to $H$ and
rationality give a free system defining a birational morphism
$V\to\mathbb P^2$, with five blowups in reverse. All five
centres are away from $H$. We use the same letters on the plane.

The line $H$ is a common flex tangent of the cubics $C_0,M$
at the image $q$ of the last contraction. Their local
intersection there is four. Indeed the four contacts arise
from $Y,L,\alpha,\beta$ in sequence, the first at their
distinct directions along $Y$, and the last three with both
curves at the previous centre. The sextic $B$ has five
successive double centres along $M$ above and including $q$.
In reverse order these come from $\beta,\alpha,L,Y,J$.
The contacts of $H$ with all three curves are concentrated
at $q$.

\subsubsection{The five centres off the flex line}
Label the centres $a,b,c,d,e$ locally, independently of the
section count. The multiplicities of $B$ sum to $18-9=9$
by the canonical class and have sum of squares $36-17=19$.
Thus they are $3,2,2,1,1$ in the chosen order. The other
vectors are as follows. Each digit is an entry and $*$ means
$-1$ in the multiplicity vector of a contracted root, with
classes written as degree times the line minus the indicated
combination of total exceptionals.
\[
\begin{array}{c|cc|ccc}
\text{row}&M&C_0&X_1&X_2&X_3\\\hline
3&01211&12110&0*010&000*1&21111\\
5&02111&11111&11010&000*1&0*100\\
7&11021&20111&*1000&11110&000*1\\
13&11021&11111&*1000&11110&000*1\\
14&11021&11111&0*100&11110&000*1
\end{array}
\]
For clarity, the elementary check of this table uses only
permutations of five entries. On $V$ the pushforward of $C$ stays
anticanonical from the contraction of $J$ through to $V$. Thus for each
noncontracted curve $R$ of degree $j$ its vector $z$ satisfies
\[
       \sum z_i=3j-CR,\qquad \sum z_i^2=j^2-R^2 .
\]
For cubics of squares $4,2,1$ the respective multisets are
$11111,21110,21111$. For a conic of square zero and a line
of square $-2$ they are $11110$ and $11100$. Each remaining
degree-zero curve of square $-2$ is a difference of two
exceptional classes. For every pair impose
$z_R\cdot z_S=j_Rj_S-RS$, including the given sextic.
For a difference $E_i-E_j$ impose $(z_R)_i\ge(z_R)_j$ on
all noncontracted curves. Up to swapping equal entries of the
sextic these tests give exactly the displayed table. The
script \texttt{r13hi\_exact.py} performs these checks directly.

In rows 5, 13, 14 the cubic $C_0$ retains its cusp. In row 7
the root $E_a-E_b$ is tangent to $C_0$ on $V$. Its contact
is away from the later centre $b$ since $C_0$ misses that
centre. The plane cubic is therefore cuspidal at $a$.
In row 3 the two roots $E_b-E_d,E_d-E_e$ meet $C_0$ in a
concurrent triple. Blowing down the second gives tangency
to the first, hence a cusp at $b$. Here the centre $e$
misses $C_0$, so it does not affect the triple. Equivalently
these assertions follow by resolving a double point with one
tangent on an irreducible cubic. No other blowup can separate
two distinct directions at that double point.

Choose coordinates with $H$ at infinity and
\[
                   C_0:\ (u,v)=(t^2,t^3),\qquad q:\ t=\infty .
\]
This is the standard cuspidal cubic with its smooth flex marked.
For a smooth finite point its additive parameter is $1/t$.
A plane section avoiding the cusp has sum of these additive
parameters zero, including multiplicities, because substitution
has no term linear in $t$. The parameter of $q$ is zero.
The proper images of the five centres have the following
$t$ coordinates after rescaling.
\[
\begin{array}{c|rrrrr}
 \text{row}&a&b&c&d&e\\\hline
 3&2&0&1&0&0\\
 5&1&1/2&1/2&-1/3&-1/3\\
 7&0&0&1/2&1&1\\
 13&-2/3&-2/3&1/2&1&1\\
 14&-1/5&1/2&1/2&1&1
\end{array}
\]
We give details as the infinitely near positions matter.
In row 5 use capital letters for the additive parameters.
The two roots give $B=C$, $D=E$ in this temporary notation.
The line $X_1$ gives $A+B+D=0$ and $M$ gives $3B+2D=0$.
In rows 13 and 14 we have $D=E$. The conic $X_2$ and the
cubic $M$ give $A+B+C+D=0$ and $A+B+3D=0$.
The other root gives $A=B$ or $B=C$, respectively.
Here the line in row 5 meets $H$ away from $q$, while the
conic in rows 7, 13 and 14 has contact two at $q$ as it
passes through the last two contraction centres. All unlisted
contacts are accounted for by the degrees.

For the other two rows, normalize the singular point of $M$
to $t=1$. It is a proper centre since its multiplicity on
$M$ is two. The cusp centre of $C_0$ is proper for the same
reason. They are distinct by the multiplicity vectors.
Put $F=v^2-u^3$. After normalizing the affine equation of $M$,
the polynomial $M-F$ is in the span of $uv,u^2,v,u,1$.
Indeed the common flex gives the same cubic term, and
contact four makes the coefficients of $v^2$ agree.
Its restriction to $C_0$ is a nonzero multiple of the product
of the five factors $t-t_i$, with repetitions given by the
off-line multiplicities of $M$. In row 7 the two units contributed
at the cusp by $a$ come from the multiplicity two of $C_0$.
In row 3 the cusp contributes three, from $b$ and $d$.
The same product rule therefore holds in these rows.
To check the proper centres, an irreducible root
$E_i-E_j$ makes $j$ the only subsequent point proximate
to $i$, by the strict transform formula. Multiplicities
cannot increase at a blowup. In row 3 the unique double
entries for $X_3,C_0,M$ force $a,b,c$ to be distinct
proper centres. In row 7 the centre $c$ cannot be above
$a$ since $b$ is its sole proximate point and $C_0$
misses $b$. The calculation with the conic below also
allows a repeated parameter over the double point of $M$
until the parameter is determined.
The scalar is fixed by $M_v(1,1)=0$.

In row 7 this gives
\[
 M=F-\tfrac12(uv-3u^2+3v-u).
\]
The conic has equation proportional to
$u^2-(1+t_c)v+t_c u$ since it cuts out
$t^2(t-1)(t-t_c)$ on $C_0$. It shares the tangent of $M$
at the origin, namely $v=u/3$, because both pass through
$b$ over $a$. Hence $t_c=1/2$.
In row 3 the equation is
\[
              M=F+2u^2-uv-v .
\]
The centre $d$ is the tangent direction $v=0$ over $b$.
The next one $e$ has direction $v/u=2u$ on that blowup,
since $M$ passes through it. The auxiliary cubic $X_3$
has contact three with $C_0$ at $q$, coming from the three
contractions of $L,\alpha,\beta$. Its restriction to $C_0$
is proportional to $t^3(t-t_a)^2(t-1)$. Thus for some $\lambda$
it has equation
\[
    u^3-(2t_a+1)uv+(t_a^2+2t_a)u^2-t_a^2v+\lambda F=0 .
\]
Passing through $e$ forces $t_a^2+2t_a-2t_a^2=0$.
Since $a$ is off the cusp, $t_a=2$.
In all five rows the distinct proper centres now have distinct
parameters. Each unspecified direction over a smooth point
is fixed by $C_0$, whose slope there is $3t/2$.

\subsubsection{The sextic cannot exist}
At $q$ take local coordinates $(x,y)$ with $x$ along $M$
and $M$ given by $y=0$. The five double centres require that
a sextic equation restricted to $M$ vanish to order at least
ten and that its coefficient of $y$ vanish to order at least
five. Indeed substitution $y=x^j y_j$ and division by $x^{2j}$
give these conditions at the successive blowups. The space of
sextics with these restrictions has dimension thirteen. To
see this, restriction onto the ten jets is surjective by the
restriction sequence for $M$ and vanishing on the integral
genus-one cubic for a bundle of degree $18-10>0$. Among
multiples of $M$, the remaining five jets are independently
prescribed in the same way since $9-5>0$. Thus the codimension
is fifteen in dimension twenty-eight.

A basis, in affine form and in the order used for verification,
is
\[
 M,\ Mu,\ Mv,\ Mu^2,\quad
 1,\ u,\ v,\ u^2,\ uv,\ u^3,\ u^2v,\ u^4,\quad M^2 .
\]
Indeed $u,v$ have pole orders two and three along $M$ at $q$.
For the middle eight monomials the weighted degrees are at
most eight, giving restriction order at least ten. In the
local chart $(X,Z)$ with $u=X/Z$, $v=1/Z$, we have orders
one and three on $M$. Differentiating $X^i Z^{6-i-j}$
in $Z$ lowers its order by at most three. Thus the transverse
conditions also hold. The first four multiples satisfy the
remaining order five by the same pole count. Independence
follows by restriction to $M$, then division by $M$ and
restriction again, using the distinct pole orders.

Finally impose multiplicities $3,2,2,1,1$ at the five centres.
These give fourteen rows of linear conditions on the thirteen
coefficients. The following details fix the minor exactly.
Process proper centres in increasing $t$ order, including
all successive centres above one before the next.
After translation to the origin, at a point of multiplicity
$m$ use the coefficients of $u^{j-l}v^l$ in order
$0\le j<m$, $0\le l\le j$. At a subsequent centre with
direction $\sigma$ replace $v$ by $u(v+\sigma)$ and divide
by $u^m$. Lower terms have already been set to zero.
The slopes are those determined above. Deleting the first
row gives determinants modulo $101$ as follows.
\[
\begin{array}{c|ccccc}
\text{row}&3&5&7&13&14\\\hline
\det\bmod 101&80&25&92&17&89
\end{array}
\]
All denominators are units modulo this prime. The matrices
have full column rank, so the required nonzero sextic equation
does not exist. This excludes all fifteen records.

As a second check, \texttt{plane\_full.py} uses all 28 monomials
$u^i v^j$, ordered by $(i,j)$, and the 15 conditions at infinity
directly. In each affine cluster first straighten the listed
directions in a coordinate $w$. Use the coefficients of
$u^k w^l$ in lexicographic order for which
$k+rl<\sum_{s=1}^r m_s$ for some stage $r$ of that cluster.
Deleting the first affine row from the resulting $29\times28$
matrix gives residues $80,76,9,84,12$ in the same order of
graphs. This calculation bypasses the choice of basis at infinity.

\subsection{Conclusion and verification}
\begin{proof}[Proof of Theorem~\ref{m03:thm:one}]
The numerical identities exclude $a=0$ and the tip inequality
gives $a\le4$. The incidence calculation and
Lemma~\ref{m03:lem:lower} exclude $a=3,4$. For $a=2$ the only
adjoint dimensions requiring more work are $0,1,2$.
Section~\ref{m03:sec:r13pen} excludes all 65 ruling candidates.
The exceptional classes of Section~\ref{m03:sec:catalog} and
the affine $E_8$ calculation of Section~\ref{m03:sec:r13hi116}
exclude the 18 candidates with one adjoint section.
Section~\ref{m03:sec:hi13} deals with the final 15. This leaves
only $a=1$.
\end{proof}

\subsubsection*{Extent of the conclusion}
The theorem is a necessary condition on the model. It gives
no existence statement when $a=1$. For the separated
mixed-sign model the previously obtained lower bound rules
out that value as well. The use of the earlier papers is
confined to Corollary~\ref{m03:cor:separated}. The argument does
not cover a boundary of nontrivial lattice index or a
rank-difference-one model. It does not show that a general
counterexample to the Negativity Conjecture admits the
specified completion and contraction.

\subsubsection*{Reproduction}
The source distribution includes the raw integer records,
the exact rational certificates and the preceding manuscripts.
Running \texttt{python -B verify.py} checks the finite steps from
the raw records. Running \texttt{bash rebuild.sh} first
regenerates all 46 streams with signed overflow checks and
compares the files byte for byte. Polynomial elimination is
independent of any numerical tolerance. The verifiers test
the encoded arithmetic. They do not establish the geometric
classification of the local singularities, the reductions to
the relevant linear systems, or the hypotheses of the earlier
manuscripts.

\subsubsection*{Guide to the source distribution}
The main check is in \texttt{verify.py}. The files named
\texttt{raw/a} contain lower triangular matrices, degrees and genera.
Their companions named \texttt{raw/l} record the sizes at each
mass and the final counts. A negative job number designates
a central singular point of the indicated arity. A nonnegative
one designates the largest side of a component centre.

In the witness file, labels of the form $a.i$ enumerate graphs
with both surviving signs. The word \texttt{extra} before the
index distinguishes graphs without a positive surviving
coefficient. This distinction only indexes the records.
The calculation includes both classes. The separate labels
in Section~\ref{m03:sec:hi13} are matched by graph isomorphism,
independently of this ordering.

The alternative directory contains a second argument for four
sections and a separate test for three sections with at most
two branch vertices. Neither is required by the theorem.
The first two levels under \texttt{dependencies/} contain the
manuscripts used for Corollary~\ref{m03:cor:separated}. Their
own scripts and data are kept separate from this calculation.

\subsection{The upper endpoint on the resolved tree}
\label{m03:sec:r13-upper}
\begin{theorem}\label{m03:thm:r13-upper-four}
In the retained model $a=4$ is impossible, for arbitrary
multiplicities of the poles.
\end{theorem}
\begin{proof}
Assume $a=4$. Resolve the nonnodal points of $(T,\Delta)$
minimally to obtain $(X,B)$ with $B$ the reduced SNC tree.
Write $N=\#B=\rho(X)$ and $L$ for the number of tips. Use
$w_i=-B_i^2$ and let $d_i$ be the valence. A branch vertex has
$d_i\ge3$. Denote their number by $b$ and the number of nonnodal
points on $T$ by $f$. Each of the latter gives one trivalent
exceptional vertex of weight one. All other exceptional vertices
of the embedded resolution have weight at least two.

Let $M=-(B_iB_j)$ and $\ell=(d_i-2)_i$. By the integral basis,
adjunction and the preceding logarithmic and rank formulas,
\begin{equation}\label{m03:eq:r13-upper-tree}
 \det M=-1,\qquad
 -\ell^tM^{-1}\ell=(K_X+B)^2=2,\qquad
 \sum_i w_i=3N-6,\qquad
 \#\Delta+p_a(\Delta)=18-h .
\end{equation}
For example the third equality follows by expanding the square
using $K_X^2=10-N$. All vertices of valence at most two have
weight at least two. Every branch vertex other than the $f$
exceptional forks satisfies $w_i\ge5-d_i$. Indeed the strict
transforms of $\tau$-exceptional curves have valence at most
two by the block descriptions on $T$ and have weight at least
two. For a surviving strict transform $B_i$ one has
\[
    w_i+d_i-4=(2K_X+B)B_i>0.
\]
This follows by writing $2K_X+B$ as the pullback of $\Theta$
plus an effective divisor omitting $B_i$, by the crepant
coefficient bound. A chain would be negative definite in
the intersection pairing, so $L\ge3$.

\medskip
\noindent\emph{Counting tips.}
For reference, the following local table gives the excess
of the number of embedded blowups over the contribution
$\delta-\#\text{branches}+1$ to $p_a(\Delta)$, and the
exceptional terminal strings at the last fork. Strings are
read from the tip.
\[
\begin{array}{c|c|c|l}
\text{type}&\text{blowups}&\text{excess}&\text{strings}\\\hline
 A_{2j}\ (j\ge1)&j+2&2&[2],[2^{j-1},3]\\
 A_{2j-1}\ (j\ge2)&j&1&[2^{j-1}]\\
 D_{2j+2}\ (j\ge1)&j&0&\text{none}\\
 D_{2j+3}\ (j\ge1)&j+2&1&[2]\\
 E_6&4&1&[4],[2,2]\\
 E_7&3&0&[3]\\
 E_8&4&0&[3],[3,2]
\end{array}
\]
These are the simple point resolutions used in the preceding
work. The blowup count for a transverse extra branch in type
$D$ agrees with that for the tangency or cusp being resolved,
except at an ordinary triple where it is one. In particular
$N\le18+2f$. Using
$\sum_{d_i\ge3}(d_i-2)=L-2$ and \eqref{m03:eq:r13-upper-tree} gives
\begin{equation}\label{m03:eq:r13-upper-tip}
      S:=\sum_{\text{tips}}w_i\le N-8+3L-b+f.
\end{equation}

The logarithmic inequality for the embedded tree has budget
$5-a=1$. A tip alone costs $1/w_i$, or $3/(4w_i)$ if incident
to a selected exceptional fork, whose own contribution is $1/4$.
Thus $L^2\le S$ by Cauchy--Schwarz and $f\le3$ by taking
all these forks and a tip. This already gives $L\le5$.
If $L=5$ and $f=0$, then $S\le24$, impossible.
For $L=5$ and $f\ge2$, selecting all forks and all tips gives
at least $f/4+75/(4(25+2f))>1$. For $L=5$ and $f=1$ at most
two tips are incident to the fork, giving at least
$1/4+(3+\sqrt3)^2/27>1$ by weighted Cauchy--Schwarz.

\medskip
\noindent\emph{One branch vertex.}
A terminal string of weights at least two has determinant $p$
in the negative intersection matrix, with $p\ge2$. Write
$q$ for the inverse diagonal at its tip and $r$ for that at
its attachment end. Both are positive and less than one.
The inverse corner entry is $1/p$, and $(pq)(pr)\equiv1\bmod p$,
by the two-by-two continuant identity. Put $I=\sum q_i$ for
all maximal terminal strings. We have $I\le1$, taking no forks.

If there is a single branch vertex, write $P=\prod p_i$.
Its scalar Schur complement in $M$ is $-1/P$. Eliminating
the strings in the quadratic form of \eqref{m03:eq:r13-upper-tree}
then gives
\begin{equation}\label{m03:eq:r13-upper-star}
      P\left(L-2-\sum_i 1/p_i\right)^2=2+I .
\end{equation}
For $L=4$ this is impossible since $\sum1/p_i\le I\le1$ and
$P\ge16$. For $L=3$ the $p_i$ are pairwise coprime by the
modular kernel argument. In increasing order they satisfy
$p_1\le3$, $p_2\le6$, $p_3\le29$. Indeed the respective
violations give lower bounds
$4^3(1-3/4)^2$, $2\cdot7^2(1/2-2/7)^2$,
$6\cdot30(1/6-1/30)^2$ for the left side, all greater than
three. Testing $2<\mathrm{LHS}\le3$ leaves
\[
            (2,3,23),\quad(2,3,25),\quad(3,4,5).
\]
The determinant equation reduced modulo $p_i$ gives
$(p_i r_i)(P/p_i)\equiv1\bmod p_i$, so $p_iq_i$ is the
least positive residue of $P/p_i$ modulo $p_i$.
The sums $I$ are respectively $151/138,211/150,109/60$,
all too large.

\medskip
\noindent\emph{Two trivalent vertices.}
It follows that $L=4$, $b=2$, with both branch vertices
trivalent. Suppose $f=2$. Then $S\le26$. If either defect
is not of even $D$ type, the table supplies a tip of weight
at most three. Even bounding the sum of the other three
weights by $24$, the cost is at least
$1/2+1/4+27/(4\cdot24)>1$.
For two even $D$ defects $N\le18$ and $S\le22$,
so $1/2+12/22>1$ excludes this case as well.

With $f=1$, a unibranch defect costs at least $7/8$ from
its two exceptional strings and fork. The other two tips are
not incident to that fork and give at least $4/24$ in addition.
For a nonnodal two-branch $A$ or odd $D$ point, $N\le19$,
$S\le23$, and one exceptional tip of weight two and the
fork give $5/8$. At most one more tip meets this fork.
The three remaining tips cost at least
$(2+\sqrt3/2)^2/21>3/8$. Hence only even $D$ and $E_7$
can remain when $f=1$, and in particular $N\le18$ throughout.

\medskip
\noindent\emph{The finite calculation.}
We detail the small parameter domain and the integer tests used
in \texttt{r13up.py}. Let $u,v$ be the weights of the two
centres, with $u=1$ if $f=1$ and otherwise $u,v\ge2$.
Always $v\ge2$. Let $w_1,\ldots,w_4$ denote the four tip
weights, two at each centre, and $s=\sum w_i$. There are
$m=N-6$ interior vertices of strings. Write $e$ for the sum of
their weights minus $2m$. Equation~\eqref{m03:eq:r13-upper-tree}
and $N\le18$ give
\[
  16\le s\le20+f,\qquad
  0\le e\le E:=24-u-v-s,\qquad m=12-E+e .
\]
All four tip weights lie between two and fifteen. We take
all possibilities up to swapping equivalent sides and ordering
the two tips at either centre. We mark the strings that have
length at least two. Two bare tips of equal weight at one
centre violate unimodularity.

The following preliminary cost bounds shorten the calculation.
For an extended string with tip weight $w$,
\[
     q\ge\frac{2+E}{w(2+E)-1},\qquad
     p\ge2w-1,\qquad r\ge1/(2+E).
\]
Indeed the next weight is at most $2+E$ and the inverse
diagonal increases upon extension. The determinant increases
with each additional weight at least two. For a bare tip use
$q=r=1/w$, $p=w$. Discard a choice if the resulting lower
bound on $I$ exceeds one. When $f=1$ use also the lower bound
for $I+1/4+\sum(-1/(2p_i)+r_i/4)$, summing the correction
only over the two strings at the weight-one centre.
Distribute $m$ vertices among the marked strings with positive
counts and the middle string with a nonnegative count. Distribute
the excess $e$ in all weak compositions on those vertices.

For each resulting tree use the following notation at the
first centre, with primed letters at the other centre.
\[
  P=p_1p_2,\qquad H=P(u-r_1-r_2),\qquad
  W=P-p_1-p_2,\qquad J=P(q_1+q_2).
\]
Let $d$ be the determinant of the middle string and $l,r$ its
two end cofactors in order, using $(d,l,r)=(1,0,0)$ for
the empty string. Put $c=dH-lP$, $c'=dH'-rP'$.
After eliminating the five strings the two-by-two matrix and
the adjusted vector in \eqref{m03:eq:r13-upper-tree} are
\[
    \begin{pmatrix}c/(dP)&-1/d\\-1/d&c'/(dP')\end{pmatrix},
      \qquad (W/P,W'/P')^t .
\]
The determinant and logarithmic square conditions become
\[
 cc'=PP'-d,\qquad
 2PP'+JP'+J'P=c'P'W^2+2PP'WW'+cP(W')^2.
\]
Both tests use only integer arithmetic. The counts, allowing
duplicates, are given below. Coprimality is tested between the
two twig determinants at each centre.
\[
\begin{array}{c|r|r|r|r|r}
 f&\text{trees}&\text{coprime}&I\le1&\det M=-1&
               (K_X+B)^2=2\\\hline
 0&1923574&1145755&130900&14&0\\
 1&5376&3099&3099&0&0
\end{array}
\]
This excludes the remaining pair of branch vertices and
proves the theorem.
\end{proof}

\subsection{An independent resolved-tree check for three sections}
\label{m03:sec:r13-up3}
\begin{theorem}\label{m03:thm:r13-three-branches}
If $a=3$, the embedded tree has at least three branch vertices
and at most seven tips. Moreover $f\le3$.
\end{theorem}
\begin{proof}
Use the notation and local table of Section~\ref{m03:sec:r13-upper}.
Here
\[
 \det M=-1,\qquad -\ell^t M^{-1}\ell=1,\qquad
 \sum w_i=3N-7,\qquad N=16-h+\sum_{j=1}^f x_j,
\]
where $x_j\in\{0,1,2\}$ is the local excess in the table.
The tip sum and logarithmic inequalities give
\[
 S\le N-9+3L-b+f\le7+3L-b+3f,\qquad
 L^2\le2S,\qquad \frac f4+\frac{3L^2}{4S}\le2.
\]
In particular $f\le7$. In applying these inequalities
one may select all exceptional forks, which are pairwise
disjoint since they lie over different points.

Suppose $L\ge8$. If $f\le1$, then $S\le8+3L$
since a single exceptional fork cannot have eight arms.
The only possibility is $L=8$, $S=32$, with equal tip
weights. All terminal strings are singletons since extending
any one strictly increases its tip cost, whereas $I\le2$.
Two equal tips at a common vertex are then unavoidable since
$b\le L-2$, contradicting unimodularity. For $f=2$ at most
four tips are incident to the exceptional forks, so the
cost is at least
\[
 \frac12+\frac{(L-4+2\sqrt3)^2}{11+3L}>2.
\]
For $3\le f\le7$ the bound
$f/4+3L^2/(4(7+3L+2f))>2$ excludes all cases.

Thus $L\le7$, $f\le b\le L-2$. For $f\ge4$ the same
bound excludes $L=7$, leaving only $f=b=4$ and $L=6$,
with $S\le33$. If any point is unibranch, its fork and two
terminal strings cost at least $7/8$. Adding the other forks
and the remaining tips gives at least
$7/8+3/4+12/29>2$, since those tips have total weight
at most $33-4$. Otherwise $N\le20$ and $S\le29$.
If any excess is one, a tip of weight two is present,
giving cost at least $1+3/8+75/(4\cdot27)>2$.
With all excesses zero, $S\le25$ and the cost is at least
$1+27/25>2$.

\medskip
\noindent\emph{The signs at the branch vertices.}
Let $z=-M^{-1}\ell$ be the integral column of $K_X+B$.
It must have a negative entry since $H^0(X,K_X+B)=0$
by adjunction to the rational tree. If its entries at the
branch vertices were all nonnegative, the other entries
would also be nonnegative by solving on the intervening and
terminal strings. Their negative intersection matrices have
nonnegative inverse, and the right hand sides consist of the
endpoint values from the branch vertices and an additional
one at each tip.

If $b=1$, let $P=\prod p_i$ and
$U=L-2-\sum 1/p_i$ as in~\eqref{m03:eq:r13-upper-star}.
Elimination gives central coefficient $PU$ and
$PU^2=1+I$. Hence $U<0$. The determinants are pairwise
coprime by unimodularity. For $L\ge4$ the estimate
$1/p_i\le1/2$ gives $U\ge0$. With three arms the only
coprime possibility for $U<0$ is $(2,3,5)$, for which
$PU^2=1/30$.

Suppose $b=2$. At the first centre of weight $u$ write
$m\ge2$ for the number of terminal strings and put
\[
 P=\prod p_i,\qquad H=P\left(u-\sum r_i\right),\qquad
 W=P\left(m-1-\sum 1/p_i\right),\qquad J=P\sum q_i .
\]
Use primes at the other centre of weight $v$, so
$m+m'=L$. Both $W,W'$ are positive by pairwise
coprimality on each side. For the middle string use
$d,l,r$ and $c=dH-lP$, $c'=dH'-rP'$ as before.
The same two-by-two elimination gives
\begin{align*}
 cc'&=PP'-d,\\
 PP'+JP'+J'P&=c'P'W^2+2PP'WW'+cP(W')^2 .
\end{align*}
If $c,c'$ are both nonnegative, the negative inverse of
the reduced matrix has nonnegative entries, forcing both
central coefficients of $z$ to be positive. Thus at least
one of $c,c'$ is negative.

\medskip
\noindent\emph{Logarithmic tests.}
After contracting only the terminal strings, lowering the
first centre by $1/2$ gives the necessary inequality
\[
 I+\frac{2W-H}{4P}\le2,\qquad I=J/P+J'/P'.
\]
One may instead use the second centre, or add both correction
terms when the middle string is nonempty. Indeed the log
class is big since $2K_X+B$ dominates the big pullback of
$\Theta$, and remains big after pushforward. These tests are
the terminal-string version of Lemma~\ref{m03:lem:lower} with
the middle chain retained.

Next contract all strings and lower the two central coefficients
by $s,t\in\{0,1/20,\ldots,1\}$. Put
\[
 V_0=1+I,\qquad
 R=\frac WP s+\frac{W'}{P'}t,\qquad
 D_0=\frac c{dP}s^2+\frac{c'}{dP'}t^2.
\]
If $V_0>R$ and $V_0-2R-D_0+2st/d>0$,
Lemma~\ref{m03:lem:lower} requires
\[
                    I+R-D_0-st/d\le2.
\]
The grid is used only for necessary tests.

\medskip
\noindent\emph{Finite verification.}
The code \texttt{r13up3.cpp} uses seven side types, listed
here in index order. The strings in this list are read
\emph{from the centre}. An ordinary centre is any branch
vertex other than an exceptional fork.
\[
\begin{array}{c|c|c|c|l}
 \text{index}&m&\text{centre}&x&\text{required strings}\\\hline
 0&2&\text{ordinary}&0&\\
 1&2&\text{exceptional}&0&\\
 2&2&\text{exceptional}&1&[2^j],\ j\ge1\\
 3&2&\text{exceptional}&2&[2],\ [3,2^j],\ j\ge0\\
 4,5,6&3,4,5&\text{ordinary}&0&
\end{array}
\]
Here $x=0$ for an ordinary centre is a bookkeeping convention.
The local table implies these requirements, and further
restrictions on special types may be ignored. Take all
unordered type pairs with $m+m'\le7$. Set
\[
 N_*=16+x+x',\qquad
 C=u+m-3,\quad C'=v+m'-3,\qquad
 E_*=N_*-9+L-C-C'.
\]
The two central parameters $C,C'$ are positive integers at
ordinary centres and zero at exceptional centres. Take all
such choices with $E_*\ge0$, up to exchange of like sides.
The vertices in all strings together number $N_*-2-h$
and have total weight excess $\sum(w_i-2)=E_*-h$.

For each free terminal string choose the tip weight $z_i\ge2$,
reserving $z_i-2$ units of excess. A required all-two string
uses $z_i=2$. For a required string $[3,2^j]$ use $z_i=3$
even when $j>0$, reserving its exact excess of one.
In all cases $q_i\ge1/z_i$ and $p_i\ge z_i$. Hence
\[
 q_i-1/(2p_i)+r_i/4\ge3/(4z_i)
\]
since $r_i\ge1/p_i$. These estimates allow the ordinary
cost test and the individual half-lowering tests before the
strings have been completed. For each side take the free
strings in nondecreasing tip weight and break ties by strict
order of the binary codes obtained by appending $w-2$ zeros
and a one for each weight $w$ to an initial one. Equal strings
at a common centre are impossible.

Distribute positive lengths and all weight excesses on the
terminal strings, respecting the reservations and the total
bounds $N_*-2,E_*$. Test coprimality within each side and
the preceding costs as soon as available. No side
pair with $H\ge P$ and $H'\ge P'$ can pass the sign
test, since $l,r<d$. The second inequality is automatic for
$v\ge m'+1$. With $n,e$ unused vertices and excess units,
take $0\le h\le\min(n,e)$ and all middle strings of
length $n-h$ and excess $e-h$. Use the joint half-lowering
test for positive length and require $H<0$ or $H'<0$
for zero length. Finally apply the determinant, sign, square
and grid tests in that order.

The preliminary sums of nonnegative costs are rounded down
term by term in units of $10^{-6}$, so rejection remains
rigorous. In particular the preliminary individual lowering
test uses coefficients $3/4$ on the indicated side and one
on the opposite side for the rounded reciprocals. All final
tests are exact. Products of the string determinants are
bounded by the product of the weights, at most
$2^{18}(3/2)^{16}$ since $N_*\le20$ and $E_*\le16$.
A single string has at most fifteen vertices. These bounds
allow signed 32-bit continuants, 64-bit codes and arithmetic
on the side data, with 128-bit products for the determinant
and square identities.

The 24 type pairs give the following totals, counting records
with repetitions. The first column counts calls to
\texttt{finish}, before choosing the middle string.
\[
\begin{array}{r|r|r|r|r|r}
 \text{terminal choices}&\text{completed}&\det M=-1&
 \text{sign}&\text{square}&\text{grid}\\\hline
 350939230&491321760&6649&3178&81&0
\end{array}
\]
The file \texttt{r13up3.txt} gives the same six counts after
the two type indices on each line. This excludes $b=2$.
\end{proof}

\section{Mixed canonical signs and the marked configurations}\label{app:m04}
This appendix incorporates the proof text of \cite{Mixed}. Numerical record identifiers retain their original meanings.
\subsection{Hypotheses and statement}
All surfaces are over $\mathbb C$. The Negativity Conjecture
in \cite[Conjecture~1.1]{PalkaPelka} asks for
$\kappa(K_X+B/2)=-\infty$ on a log smooth completion of a
smooth $\mathbb Q$-acyclic surface. Our setting imposes
additional hypotheses. In particular no reduction of the
full conjecture to this model is asserted.

\subsubsection{The common input}
We retain the separated polar model of
\cite[Sections 1--3]{Zeros} and its cited inputs.
Here $S$ is a smooth affine rational integral homology plane
of log general type, $\eta$ a rational two-form which is
regular and nowhere zero on $S$. The rank difference $r$ is
zero, meaning that the number of components of the full boundary
on $W$ equals $\rho(W)$. We use projective birational morphisms
\[
               W\xrightarrow{h}T\xrightarrow{\tau}Y_0,
               \qquad f:W\longrightarrow\overline V .
\]
The following specifies the input used throughout.
\begin{itemize}
\item $W,T$ are smooth rational completions with boundary
supported over the complement of $S$. On $W$ the reduced
boundary is a simple normal crossings (SNC) rational tree.
All the morphisms are isomorphisms over the given open set.
The boundary classes form an integral Picard basis on each
smooth completion used here, by relative homology and
duality, or by the blowup formula for the Picard group.
The incidence graph with separate vertices for multiple-branch
points is a tree and all component normalizations are rational.
Indeed the first Betti number of the boundary remains zero
under contractions of connected subtrees.
\item $T$ is the minimal resolution of the normal klt ample
model $Y_0$, with boundary $\Delta=\sum\Delta_i$.
The pair $(T,\Delta/2)$ is klt, so that its nonnodal plane
curve singularities are simple. Set $K=\operatorname{div}\eta$
on each model. With $L$ ample and $\mathbb Q$-Cartier,
we use equalities of actual divisors
\[
 \Theta=2K_T+\sum_i\beta_i\Delta_i=\tau^* L,\qquad
 P=h^*\Theta=H-N=2K_W+B^{\rm cr}.
\]
All $\beta_i$ lie in $(0,1]$ and equal one on components
surviving $\tau$. Every coefficient of $B^{\rm cr}$ is at most
one. Both $P$ and $H$ are nef and big. Every curve on which
either has degree zero lies in the boundary.
\item $H,N$ are effective, nonzero and disjoint in support,
$H$ has connected support, and $f$ is the contraction defined
by the semiample $H$ with normal target. On the chosen
separated model the zero components of $P$ consist of one
$(-1)$-bridge for each connected negative block and possible
$(-2)$-chains attached to the bridges. Each bridge meets
the positive support and its negative block once each.
We retain the canonical choice of the separated model, pole
persistence under negative minimization, and the contraction
and exceptional Riemann--Roch hypotheses of the cited work.
\end{itemize}

\subsubsection{Mixed signs as an explicit hypothesis}
We impose that $K=\operatorname{div}_T\eta$ has a positive
and a negative coefficient among components surviving $\tau$.
This is exactly the conclusion used from the final theorem
of \cite{Zeros}. A reader may take it as an additional
hypothesis independently of its derivation there. In particular
this paper does not assume a global generator on $\overline V$.
The proof of Theorem~\ref{m04:thm:main} only requires the data on
$T$, the mixed signs, and the vanishing and logarithmic
inequalities stated at the beginning of Section~\ref{m04:sec:bound}.
We detail the retained model to distinguish these assumptions
from assertions for arbitrary rational homology planes.
\subsection{A rank identity and the exceptional strings}
\label{m04:sec:bound}

Let $n=\rho(T)=\#\Delta$, $G=p_a(\Delta)$, $A=2K+\Delta$,
$a=h^0(A)$, $h_0=h^0(K+A)$ and $V=\Theta^2$.
Count by $k$ the components surviving $\tau$.
Throughout the proof, a weight is the negative of a self-intersection.

\begin{lemma}\label{m04:lem:chains}
A nonintegral block of $\tau$ is a chain of $b$ curves of
weight two with one transverse external attachment at an end.
Its coefficients from the attachment to the tip are
$b/(b+1),\ldots,1/(b+1)$. Integral blocks are
\begin{enumerate}
\item chains with weights $[3,2^{q-1}]$ read from the tip,
with one attachment at the opposite end, or
\item chains of weight two with one external intersection
at each end, counted together when the chain has length one.
\end{enumerate}
\end{lemma}
\begin{proof}
For a connected exceptional block $E$ put $M=-(E_iE_j)$,
$b_i=-E_i^2-2$, $v_i=E_i(\Delta-E_{\rm red})$ and
$c_i=1-\beta_i$. The exceptional intersection equations give
\[
 M\beta=v+2b,\qquad
 c^tMc=2-\sum v_i-\sum b_i-c^t(v+2b).
\]
Here the exceptional tree consists of smooth rational curves
and $\sum v_i\ge1$. For $c\ne0$ this forces $b=0$ and
one transverse attachment. The finite simply laced diagram
with marked column $M^{-1}v\le{\bf1}$ is then an end-marked
$A$, a centrally marked $A_3$, or $D$ marked at the far
end of the long arm (including the symmetric $D_4$ case).
Indeed for $A_l$ the marked diagonal is $i(l+1-i)/(l+1)$,
for $D_l$ the long-arm diagonals are $1,\ldots,l-2$ and the
short tips have $l/4$, and the exceptional $E$ diagrams have
all diagonals greater than one. The last two alternatives
have two free weight-two tips at the same vertex. This violates
unimodularity, as the two corresponding rows agree modulo two.
For $c=0$ the equations say that the internal valence plus $v_i$
equals $2-b_i$. Their sum gives $\sum b_i+\sum v_i=2$.
This proves the integral list as well.
\end{proof}

Let $l$ be the number of fractional chains, and define
$\phi=\sum_{j=1}^l b_j/(b_j+1)$ using their lengths.
We recall two inputs of the preceding paper \cite{Zeros},
its minimal-resolution logarithmic inequality and final mixed-sign
proposition. Vanishing gives
\[
 -KA=a-h_0,\qquad A^2=a+h_0-2,\qquad 0\le a\le4.
\]
On an embedded SNC resolution one has $a+I\le5$.
Here one may take disjoint terminal strings of weights at
least two and disjoint final trivalent exceptional curves over
nonnodal points. Each selected fork gives $1/4$. For a string
with negative matrix $M$, numbered from the tip, its contribution
is $(M^{-1})_{11}$, replaced if it meets a selected fork by
\[
 (M^{-1})_{11}-1/(2\det M)+(M^{-1})_{rr}/4
\]
for length $r$. We use this version of the logarithmic
orbifold bound \cite{Langer} with the hypotheses and proof
of the previous paper. In particular $\phi\le 5-a$.

\begin{proposition}\label{m04:prop:identity}
In the mixed-sign model one has
\begin{align}
 n+G&=10+2a-h_0,\qquad K^2=G+h_0-2a,\\
 V&=a+h_0-2+\phi,\qquad
 \Theta\Delta=3a-h_0-2+\phi,\label{m04:eq:vol}\\
 (a-h_0)^2&>V(G+h_0-2a),\qquad 8\le n+G\le18.
\end{align}
Moreover $a\ne0$. If $a=1$, then $h_0\le2$, with $G=0$
for $h_0=1,2$.
\end{proposition}
\begin{proof}
Expand $A^2=4K^2+3K\Delta+2G-2$ and use
$K\Delta=h_0-a-2K^2$ and $K^2=10-n$.
As $A-\Theta$ is exceptional and $K$-trivial,
$-(A-\Theta)^2=\phi$ by Lemma~\ref{m04:lem:chains}, giving
\eqref{m04:eq:vol}. The classes $K,\Theta$ are independent.
In the boundary basis the ratios of coefficients $\Theta_i/K_i$
on the two surviving signs lie strictly on opposite sides of two.
This proves strict Hodge index. Since $\Theta\Delta>0$ and
$\phi\le5-a$, $h_0<2a+3$.

For $a=0$, \eqref{m04:eq:vol} implies $V>2h_0$ and $K^2\ge h_0$,
contradicting strict Hodge index even for $h_0=0$.
For $a=1$ we have $V>2h_0-2$. If $h_0\ge3$ then
$2(h_0-1)(h_0-2)\ge(h_0-1)^2$, again impossible.
The assertions at $h_0=1,2$ follow by substitution.
\end{proof}

\subsection{The case of one bicanonical boundary section}
\label{m04:sec:profile}
Assume $a=1$. Index the surviving components first, starting at zero.
Put $d_i=AB_i$ on these and let $f_i$ be the multiset of
fractional chain lengths at vertex $i$. Then
\begin{equation}\label{m04:eq:degrees}
 d_i\in\mathbb Z_{>0},\quad \sum_{i<k}d_i=1-h_0+l,\qquad
 \theta_i=\Theta B_i=d_i-\sum_{b\in f_i}\frac1{b+1}>0.
\end{equation}
Indeed each fractional chain has total $A$-degree $-1$
and each integral block has degree zero. The two signs give
$k\ge2$. Since $k+l\le n\le12-h_0$ and $k\le1-h_0+l$,
we have $k\le6$. Also $l\ge2$ by \eqref{m04:eq:degrees} for
$h_0\ge1$ and by $V>0$ for $h_0=0$.

\subsubsection{Exhaustion by incidence and arithmetic genus}
We give the precise finite argument, including the reductions
implemented in \texttt{r12\_profiles.py} and \texttt{verify.py}.
The counts below are counts of records, allowing repetitions.
All tests in these programs are over integers and rationals.

Remove the fractional chains. On the $k$ surviving vertices
use an incidence tree whose edges contain two or three vertices.
One-vertex decorations are also allowed. Each local piece uses
$z$ units of the arithmetic genus $G$, and $m$ extra vertices,
the latter all integral exceptional. The total of $z+m$ is
\[
       12-h_0-k-\sum_i\sum_{b\in f_i} b.
\]
Here $z$ is the local delta invariant minus the number of branches
plus one. The tree condition makes these contributions additive.
In the list below an unspecified branch is smooth. Consecutive
members of a string meet simply.
\begin{enumerate}
\item On one survivor one may put an integral tail of any
length $q\ge1$ as in Lemma~\ref{m04:lem:chains}, costing
$q/(2q+1)$ in the inequality for $I$.
A unibranch singularity of genus $z\ge1$ costs at least $7/8$.
A single weight-two exceptional curve may meet the survivor
with intersection two, the latter having intrinsic local genus
$z-1$ for $z\ge1$. This costs at least $5/8$.
Two exceptional vertices forming a chain can also meet the same
survivor in a concurrent triple, with $z=1$ and cost $1/4$.
\item On two survivors use a node, a connecting integral chain
of any positive length, or one of the following contacts.
A smooth tangency of order $z+1\ge2$ costs at least $5/8$.
A transverse branch meeting a cusp of intrinsic genus $z-1\ge1$
has intersection two and the same bound. Type $E_7$ has
intersection three with the ordinary cusp, $z=3$, cost at
least $1/2$. There may instead be a single exceptional
weight-two curve through both survivors, transverse to each.
The survivors then have intersection $z\ge1$ and the cost is
at least $1/4$.
\item On three survivors choose the transverse one. Pairwise
intersections are $1,1,z$ for $z\ge1$, cost at least $1/4$.
\end{enumerate}
For completeness, the nonnodal list is the simple plane curve
list. The odd $D$ points and the nonnodal two-smooth-branch
$A$ points give the final fork and a weight-two tip or string.
For $E_7$ a weight-three tip suffices. Unibranch $A_{2j}$
gives the strings $[2]$ and $[2^{j-1},3]$ at the fork,
and $E_6,E_8$ give respectively $[2,2],[4]$ and
$[3],[3,2]$ with total $19/20$ for $E_8$.
Only the bound $7/8$ is used. These local exceptional strings
are disjoint from ordinary integral and fractional tails.
The two attachments of a weight-two block are at different
points unless they form one of the stated multiple contacts.
Indeed repeated meetings with the same survivor at distinct
points would give a circuit. At a common point a chain of
length greater than two would have nonadjacent exceptional
members meeting. This also explains why no additional
exceptional block is allowed at such a point.

The generator forms every rooted incidence tree by partitioning
the nonroot vertices into groups and giving each group one
rooted child or a pair of rooted children on a common edge.
Every tree occurs by rooting it and deleting its root.
Isomorphic unmarked trees can be identified by permutations.
The algorithm distributes the lengths and degrees in
\eqref{m04:eq:degrees} in all orders modulo automorphisms,
then takes all decorations just listed with the remaining
rank and genus, respecting the strict index bound and $I\le4$.
Two ordinary tails at the same vertex must have coprime
determinants. Indeed a common prime gives null vectors modulo
that prime on the two chains. A nonzero linear combination
cancels their contributions at their common neighbour, in
contradiction to unimodularity.

\subsubsection{Intersection matrices and integral certificates}
Write $M=-(B_iB_j)$, $p_i=p_a(B_i)$ and $w_i=2p_i-2+M_{ii}$.
Off-diagonal entries and exceptional weights are already known.
For survivors set
\[
 M_{ii}=d_i+4-4p_i+\sum_{j\ne i}M_{ij}.
\]
Test $\theta_i^2\ge -VM_{ii}$, $\det M=-1$ and
\[
 \det\begin{pmatrix}M&w\\w^t&n-10\end{pmatrix}=0.
\]
The last condition says that $K=-M^{-1}w$ in the boundary
basis has square $10-n$. Both signs must occur among the
survivors. The nonpolar support is connected, being the
image in divisorial components of the connected support of $H$.
The final connectivity test removes no records.
\begin{center}
\begin{tabular}{crrrrr}
\toprule
$h_0$ & records & index on $B_i$ & determinant & $K^2$ & signs\\
\midrule
2 &106&106&0&0&0\\
1 &2769&2765&7&0&0\\
0 &412467&171093&157&103&32\\
\bottomrule
\end{tabular}
\end{center}

For 26 of the 32 records, \texttt{witnesses.json} supplies
an integral column $E$ with
\[
                  E^2=KE=-1,\qquad \Theta E=0 .
\]
Each column is checked directly against the generated matrix.
Riemann--Roch gives $\chi(E)=1$. Since
$\Theta(K-E)=-1$, $E$ is effective. It must therefore be
exceptional for $\tau$, whereas all exceptional components
have nonnegative canonical degree. This excludes these records.
The discovery of a column requires no completeness assumption
on a search for short vectors. The proof uses only the indicated
integer identities.

\subsection{Six records and a cuspidal anticanonical curve}
\label{m04:sec:six}
The record numbers are zero based as are the component labels.
The following table specifies the graphs independently of the code.
All weights are two except for the changes in the third column.
Digits denote indices and $a$ in the table denotes index ten.
Juxtaposition in the fourth column denotes a path.
The triangle in rows 20 and 28 is a concurrent ordinary triple.
In row 31 the edge $01$ has multiplicity two and all other
listed edges are simple. Only the indicated curve $C$ has a
cusp, of type $A_2$, except that in row 31 the cusp is created
by contracting $B_0$. All unspecified contacts are nodes.
\begin{center}\small
\begin{tabular}{cccll}
\toprule
Row & $C$ & changed weights $(i,w_i)$ & paths & $J$ contacts\\
\midrule
20 &2&$(0,1),(2,-1),(9,3)$&$310,145,267,0280,09$&$6,8,9$\\
21 &2&$(0,3),(2,0)$&$31,14567,1a9028$&$0,0,8$\\
22 &2&$(2,0),(a,3)$&$431,1567,19028,0a$&$0,8,a$\\
28 &3&$(0,1),(3,-1),(9,3)$&$510,0230,04,26,37,189$&$2,7,9$\\
29 &1&$(1,0),(a,3)$&$41023,25,36,378,09a$&$0,4,a$\\
31 &1&$(0,1),(1,3),(2,3)$&$1025,0a34,36,47,489$&$2,2,a$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{m04:lem:J}
In the five rows with an initial cusp there is an exterior
$(-1)$-curve $J\sim K_T+C$, disjoint from $C$. For row 31
first contract $B_0$ and use the same assertion there,
so the pullback of $J$ has class $K_T+B_0+B_1$.
Contract $J$. In rows 21, 22 and 29 contract also the image
of $B_8,B_8,B_4$, respectively. In every case the resulting
smooth surface $U$ has a cuspidal $C\sim-K_U$ with $C^2=1$.
\end{lemma}
\begin{proof}
In row 31 the simple tangency to the exceptional curve gives
an ordinary cusp after contraction, changing $B_1^2$ from
$-3$ to one. Write $X$ for the surface with cusp before
contracting $J$. In each case $C$ is nef, $C^2=0$ or one,
$K_X^2=C^2-1$ and $K_X+C$ has a section by adjunction.
Its square and its canonical degree are $-1$ and it is
orthogonal to $C$. A component of negative canonical degree
has negative square by Hodge index. Indeed even when $C^2=0$,
a component of square zero would be proportional to $C$
and have canonical degree zero. Thus a $(-1)$-curve disjoint
from $C$ can be contracted. Afterwards the effective residual
adjoint has square and $C$-degree zero. If $C^2=1$ it vanishes.
If $C^2=0$ it is numerically proportional to $C$.
The class $C$ is primitive since a curve of $C$-degree one
remains after the contraction. Hence the multiple is an
integer and must be zero since the canonical class of a rational
surface is not pseudo-effective. Numerical and linear equivalence
agree here. This proves the assertion about the single curve.

The contacts in the last column are obtained by adjunction.
The adjoint cannot be an effective boundary divisor, by the
negative coordinates of the class in the boundary basis
(also after deleting index zero in row 31). In row 31 the
image of $B_0$ is on the cusp, so $J$ avoids that point.
For the three square-zero rows, the indicated last contraction
is of a smooth $(-1)$-curve meeting $C$ simply at a smooth
point. The blowup formula now proves the claim.
\end{proof}
We reuse letters for images when this is unambiguous. The
symbol $U$ in the present geometric argument denotes a surface.

\subsubsection{An orthogonal root and a plane quintic}
\label{m04:sec:r12-twenty}

We exclude rows 20 and 28. Use the row numbering $B_0,B_1,\ldots$
for the components on $T$ and write $C$ for the cuspidal member.
As above, $J\sim K_T+C$ is an exterior $(-1)$-curve disjoint
from $C$. Let $\pi:T\to U$ contract $J$. We keep the same
letters for images, indicating the surface in computations
where necessary. On $U$, $C\sim-K_U$ is nef with $C^2=1$.

\medskip
\noindent\emph{Row 20.}
Here $C=B_2$. On $C$ let $P$ be the common contact with
$B_0,B_8$, let $Q$ denote the contact with $B_6$, and
write $p$ for the degree-one class $C|_C$. These contacts
are smooth points of $C$. Restricting $K_T$ to $C$ on $T$
gives
\[
                  -p=-6P+3p+2Q .
\]
The generalized Jacobian of a rational cuspidal curve is
additive, so it has no two-torsion. Thus $3P-2p-Q=0$
in $\operatorname{Pic}^0(C)$.

Take the following class on $T$, with coefficients in the
order $B_0,\ldots,B_9$.
\[
              R=(3,3,-2,1,2,1,-1,-1,0,1).
\]
Using the row intersections gives
\[
   R^2=-2,\qquad RJ=RC=0,\qquad RB_0=-1,\qquad
   \Theta R=\tfrac16 .
\]
For example the intersection column with the boundary is
$(-1,0,0,1,0,0,-1,1,1,0)^{\mathsf t}$. The class
descends to $U$, where $R|_C=3P-2p-Q=0$. The nef divisor
$\pi_*\Theta$ excludes effectivity of $-R$. Moreover
$\chi(-R)=0$ by Riemann--Roch and $h^2(-R)=0$
since $C(K_U+R)=-1$. Serre duality therefore gives
$h^1(R-C)=h^1(-R)=0$. Hence the constant section on $C$
lifts and $R$ is effective. Its negative intersection with
$B_0$ forces it to contain $B_0$, contrary to $RC=0$
and $CB_0=1$.

\medskip
\noindent\emph{Row 28.}
Now $C=B_3$. Put $L=B_0$, $M=B_2$, $N=B_7$.
The intersections with $J$ are one on $M,N,B_9$ and
zero on the remaining members. Thus on $U$ the three
$(-1)$-curves $L,M,N$ have the following two incidences.
First $L,M,C$ meet at one ordinary triple point $P$.
Second $M,N,B_9$ meet at an ordinary triple point,
since they met $J$ separately on $T$.
The point $Q=N\cap C$ is smooth on $C$ and distinct from $P$.
There is a chain
\[
                    N,\ B_9,\ B_8,\ B_1,\ B_5
\]
with squares $-1,-2,-2,-2,-2$ in this order. The curve
$L$ meets $B_1$ once and misses the rest of the chain.
The curves $B_4,B_6$ miss the chain and have square $-2$.

Contract the displayed chain successively, starting with $N$,
to a smooth surface $V$. At the five contractions the
respective intersections of $C,L,M$ with the contracted
curve are
\[
\begin{array}{c|ccccc}
  &N&B_9&B_8&B_1&B_5\\\hline
 C&1&1&1&1&1\\
 L&0&0&0&1&1\\
 M&1&2&2&2&2 .
\end{array}
\]
In fact after contracting $N$ the images of $M$ and $B_9$
have contact two at a single point, by the triple incidence.
In particular on $V$ we have
\[
 C^2=6,\qquad L^2=1,\qquad M^2=16,\qquad LM=5,\qquad
 L|_C=P+2Q,\quad M|_C=P+9Q .
\]
The curves $C,L$ stay smooth at the successive centres.
In reversing the contractions, the first four centres lie
successively on $C$ above $Q$, with multiplicity two on
$M$. At the fourth blowup the strict transform of $M$ is
smooth and tangent to the new exceptional curve $B_9$
at the next centre. This is the contact two just noted.

The system $|L|$ defines a birational morphism $V\to\mathbb P^2$
by the restriction sequence to the smooth rational $L$.
There are three blowups in the reverse direction, since
$K_V^2=6$. The curve $B_4$ maps to a line because $LB_4=1$.
Its square $-2$ implies that all three centres lie on the
successive strict transforms of this line. None is on the
image of $L$. The images of $C,M$ are a cuspidal cubic and
a quintic respectively. Indeed $C$ already has genus one
on $V$, so all centres on the cubic have multiplicity one,
and the three must lie on it since $CB_4=0$.

The multiplicities of the quintic at these centres sum to
five by $MB_4=0$, and their squares sum to $25-16=9$.
Thus they are $2,2,1$. The curve $B_6$ is exceptional
for this morphism since $LB_6=0$. As it has square $-2$,
it represents a difference of successive total exceptional
classes over one proper centre. The equality $MB_6=1$
shows that a pair of consecutive centres with multiplicities
$2,1$ occurs there. Let $r$ denote that point of the cubic
and $s$ the proper image of the remaining centre, allowing
initially $r=s$. On the cubic, the line $B_4$ and quintic
$M$ cut out
\[
              2r+s,\qquad P+9Q+3r+2s
\]
respectively. The contacts on $L$ are unaffected.

Take coordinates in which the cubic has normalization
$(x,y)=(x,x^3)$, with the cusp at infinity.
We use the same letters for the parameters of its smooth
points. Every line section has parameter sum zero, as does
every quintic section avoiding the cusp, by the missing
coefficients of $x^2$ and $x^{14}$ after substitution.
Here all the section points listed above are smooth.
Since $P+2Q=0$ and $P\ne Q$, rescale so that $Q=1$
and $P=-2$. The two other sums give
\[
                  2r+s=0,\qquad 7+3r+2s=0,
                  \qquad r=7,\quad s=-14 .
\]

Normalize a quintic equation $f$ of $M$ so that
\[
    f(x,x^3)=(x-1)^9(x+2)(x-7)^3(x+14)^2
                    =\sum_{i=0}^{15} c_i x^i .
\]
Its partial derivative $f_y(x,x^3)$ must be divisible by
\[
                     H=(x-1)^5(x-7)(x+14).
\]
The factors at $7,-14$ follow from the two double points.
At $Q$ put $z=x-1$, $w=y-x^3$. In the chart after the
four successive double centres on the cubic the equation
is
\[
        z^{-8} f(1+z,(1+z)^3+z^4 w_4)=0 .
\]
The coefficient of $w_4$ is $z^{-4}f_y(1+z,(1+z)^3)$.
It vanishes at $z=0$ because the transform is tangent to
$B_9=\{z=0\}$ at $w_4=0$. This proves the fifth power.

Finally take the lift of the displayed restriction obtained
by replacing $x^i$ with $x^{i\bmod3}y^{\lfloor i/3\rfloor}$.
This has degree at most five since $c_{14}=0$.
Every other lift differs by $(y-x^3)g(x,y)$ with
$\deg g\le2$. Thus the coefficient of $x^5$ in the remainder
of $f_y(x,x^3)$ modulo $H$ is independent of the lift since
$g(x,x^3)$ has degree at most six and lacks $x^5$.
For the chosen lift ordinary division gives
\[
     [x^5]\operatorname{rem}_{H}
         \Big(\sum_{i=3}^{15}\lfloor i/3\rfloor c_i x^{i-3}\Big)
            =-135594 .
\]
For a smaller check, reduction of the monic division modulo
five gives remainder $x^5+2x^3+x^2-2$.
This contradicts the required divisibility and excludes row 28.

\subsection{Four obstructions from the same elliptic pencil}
\label{m04:sec:ell}
For rows 21, 22 and 29 set $B=B_0$ on $U$.
In row 31 put $B=B_{10}$ and $R=B_2$.
In rows 22 and 29 write $S_0=B_{10}$.
Here and below the statements about contacts concern the actual
curves, not only their numerical classes.

\begin{lemma}\label{m04:lem:config}
The following data hold on $U$. Root diagrams denote curves
of square $-2$ orthogonal to $C$. Only the listed roots meet $B$,
among those specified in the fourth column.
\begin{center}
\begin{tabular}{cccll}
\toprule
Row & $CB$ & $B^2$ & roots with labels & roots met by $B$\\
\midrule
21 &3&5&$E_8$ on $1,3,4,5,6,7,9,10$&$9$\\
22 &2&0&$E_7$ on $1,3,4,5,6,7,9$&$9$\\
29 &2&0&$E_6$ on $2,3,5,6,7,8$ and $A_1$ on $9$&$2,9$\\
31 &2&0&$E_6$ on $3,4,6,7,8,9$ and $A_1$ on $5$&$3$\\
\bottomrule
\end{tabular}
\end{center}
All displayed root contacts are simple.
\begin{enumerate}
\item In row 21, $B$ has multiplicity two at a smooth point
of $C$ and its strict transform is still double at one point
after blowing up there. The intersection with $C$ at the
proper point is two.
\item In rows 22 and 29, $S_0^2=-1$, $CS_0=1$.
The curve $S_0$ misses the $E$ diagram and meets only the
$A_1$ if present, once. One has $BS_0=3,2$, respectively.
At $S_0\cap C$ the intersection of $B$ with $S_0$ has
multiplicity two.
\item In row 31, $B$ and $R$ pass through the cusp of $C$.
Here $R^2=2$, $CR=2$, $BR=3$. The curve $R$ meets the $A_1$
once and misses the $E_6$. It has a double point on $B$,
away from the cusp and the listed roots.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the table of Section~\ref{m04:sec:six} and add the product
of the two contact numbers to each pairing upon contracting
a curve. In row 21 contraction of $J$ makes $B$ double at a
point of the image of $B_8$. There $B_8$ and $B$ have all
their intersection two. The subsequent contraction of $B_8$
therefore gives the two double centres, and the intersection
with $C$ is transverse to the tangent direction of $B$ since
$J$ missed $C$. In rows 22 and 29 the three separate points
on $J$ give an ordinary triple. After contracting the third
branch through this triple the two others have contact two.
In row 22 the additional intersection was already present on $T$.
In row 31 both $B$ and $R$ met $B_0$ away from $B_1$.
The contraction of $J$ gives the required double point because
$JR=2$ and $JB=1$. The listed roots are disjoint from $J$.
\end{proof}

\subsubsection{Determining the pencils}
The restriction sequence to $C$ gives $h^0(C)=2$, with
one smooth simple base point $o$ on $C$. Indeed the degree-one
bundle on the integral genus-one curve has one section, whose
zero has length one and hence is smooth. Blowing up $o$ gives
a rational elliptic surface with section $O$ and a type II
fibre at $t=0$. The fibres are connected since there is a
section, and the canonical divisor is minus a fibre. We use
the standard Kodaira table, Weierstrass form and projection
description of the height pairing \cite{SS}.

The indicated roots are fibre components disjoint from $O$.
In rows 22, 29 and 31, $B$ misses $o$. Indeed in each
displayed diagram the marked $E$ vertex met by $B$ has
fibre multiplicity at least two, even in a possible $E_8$
enlargement, by the Kodaira table. Thus the strict transform
has fibre degree at least two unless it is itself vertical.
The latter is impossible for a curve of square zero on $U$
and $C$-degree two: it would have to be singular of multiplicity
two at $o$, contrary to $p_a(B)=0$. Consequently $B$ is a
bisection.
We check that the table gives the full root system.
The rank is at most eight. An $E_6+A_1$ as in the table
uses at least $8+2$ of the ten Euler units left if the two
parts are in different fibres. An $E_7$ uses nine.
The only possible enlargement is therefore to a single $E_8$
diagram, since the connected finite diagrams containing $E_6$
or $E_7$ can only be of type $E$, and $E_7$ does not contain
an induced $E_6+A_1$. This enlargement is impossible.
Indeed the squared norm of $B-(BC)C$ in the negative of
$C^\perp$ is four. Its projection onto a root configuration
has squared norm $m^tM^{-1}m$ for its contact column $m$ and
positive Cartan matrix $M$. In an $E_8$ enlargement, the
short-arm tip met in row 22 has inverse diagonal eight,
and the inner vertex on a length-two arm met in rows 29 and
31 would have diagonal fourteen or twenty. Other contacts
cannot decrease these numbers. This also proves that no
additional unlisted fibre roots intervene.

Mark the $E$ fibre at infinity. The equations after changes
of scale are
\begin{equation}\label{m04:eq:models}
\begin{array}{c|c|l}
 \text{row}& \text{fibre at infinity}&\text{affine Weierstrass equation}\\\hline
 21&{\rm II}^*& y^2=x^3+t\\
 22&{\rm III}^*& y^2=x^3+t(x-1)\\
 29,31&{\rm IV}^*& y^2=x^3-3tx+t+t^2 .
\end{array}
\end{equation}
In fact the two coefficients of the short form have degrees
at most four and six, and both vanish at zero with the second
having a simple zero. The orders at infinity in the Kodaira
table immediately give the first two equations. In the third
case the coefficients are $a t,b t+c t^2$, with $bc\ne0$.
The other fibre is $I_2$, since there are just two Euler units
left. Thus $4a^3t+27(b+ct)^2$ has a double root. Scaling
$t,x,y$ gives the third equation, with this root at one.

We record the sections of $3C$ in these coordinates. A member
has equation
\begin{equation}\label{m04:eq:linear}
      c y+(a_1t+a_0)x+b_3 t^3+b_2t^2+b_1t+b_0=0
\end{equation}
off the exceptional locus. Indeed $1,t,t^2,t^3,x,tx,y$
are independent sections by the pole orders of Weierstrass
coordinates at $O$ and the change of coordinates at infinity.
They span by restriction successively to $C$, where the
positive degrees have the indicated dimensions. On the chart
$s=1/t$, use $X=s^2x,\ Y=s^3y$ and multiply by $s^3$.
The orders of $(X,Y,s)$ on the central exceptional component are
\[
              (10,15,6),\quad(6,9,4),\quad(4,6,3)
\]
in the three cases. One quick verification is to use these
weights for the blowup of the Weierstrass singularity.
The lowest forms are respectively $Y^2-X^3-s^5$,
$Y^2-X^3-s^3X$ and $Y^2-X^3-s^4$, up to nonzero scalars.
They are irreducible, generically smooth on the torus, and their
weight equals the sum of the three weights minus one. The
exceptional valuation is therefore crepant by adjunction
(the weights are primitive), so appears on the minimal
resolution of the rational double point. Its $s$-order is
the unique maximal multiplicity in the corresponding fibre.
This identifies the component. The centre in the finite
diagram is the trivalent vertex.

\subsubsection{Row 21}
Here $3C-B$ is the integral $E_8$ dual weight corresponding
to the end of the arm of length two. This follows by pairing
with the basis of $C^\perp$ and using $\det E_8=1$.
Its central coefficient is ten, by inversion of the Cartan matrix.
Thus in \eqref{m04:eq:linear} the terms in $t^3,t^2$ vanish since
their respective central orders are zero and six.
The double centre on $C$ is not $o$. Otherwise the strict
transform of $B$ after the base blowup would have degree one
over the pencil and would still be singular, impossible for
a section. Normalize its coordinates to $(x,y,t)=(1,1,0)$
by scaling. On this affine chart $t=y^2-x^3$.
If the coefficient of $y$ vanishes, the double point condition
on $(a x+b)t+c x+d$ forces $c=d=0$ and gives a reducible
equation. Thus we may write
\[
          y+(a x+b)(y^2-x^3)+c x+d=0 .
\]
The point and the two first derivatives give
$b=-a-1/2,\ c=-3/2,\ d=1/2$.
The quadratic coefficient in $y$ is a unit at the centre.
Completing the square shows that two successive double centres
require its discriminant to vanish to order at least four
at $x=1$ (the first blowup removes two powers).
But the coefficients of $(x-1)^2,(x-1)^3$ are
\[
           4a^2-6a+3,\qquad 12a^2-12a+1 .
\]
They have no common zero.

\subsubsection{The other three rows and their sections}
Use the positive scalar product on $C^\perp$ given by minus
intersection. The projection orthogonal to the fibre roots
inside this space has rank one. For a curve $H$ on $U$ let
$\lambda(H)$ denote its projected vector, first subtracting
$(CH)C$. In particular
\[
 \lambda(H)^2=(CH)^2-H^2-m_H^tM^{-1}m_H .
\]
Via the blowup of $o$ this is the usual projection modulo
the fibre, zero section and fibre roots. Addition of sections
on the generic fibre adds their projected vectors, since
a divisor principal on that fibre differs from a principal
divisor by vertical components.

For row 22 take $P=(1,1)$ and for rows 29 and 31 take
$P=(1,1-t)$. These sections are disjoint from $O$ and meet
a nonidentity component at the $E$ fibre, as they go through
the singularity of its Weierstrass model. In the latter two
rows they also meet the nonidentity component at $t=1$.
Thus $\lambda(P)^2$ is $2-3/2=1/2$ for row 22 and
$2-4/3-1/2=1/6$ in the other two rows.
The contacts on the $E$ diagram are at multiplicity-one
tips. The multiples used below also miss $O$, as is seen
from their polynomial coordinates of degrees at most two and
three. For the third model put
\begin{equation}\label{m04:eq:coords}
 2P=(1/4,t+1/8),\qquad
 S=3P=(X_3,Y_3)=
 \left(\frac{64t^2-56t+1}{9},
       \frac{(t-1)(512t^2-160t-1)}{27}\right).
\end{equation}
In particular $2P$ meets a nonidentity tip at infinity, and
$S$ meets the identity component there and the nonidentity
one at $t=1$. On the second model $2P$ has coordinates
$X_2=(3+t)^2/4-2$, $Y_2=(3+t)(1-X_2)/2-1$ and misses
the fibre roots. These formulas follow by the chord law.

By the inverse diagonals $7/2,10/3,10/3$ for the marked $E$
vertices and the additional $1/2$ in row 29,
$\lambda(B)^2$ is respectively $1/2,1/6,2/3$.
Replacing $y$ by $-y$ if necessary, take
$\lambda(B)=-\lambda(P)$ in rows 22 and 29, and
$\lambda(B)=-2\lambda(P)$ in row 31.
Write $P_*=P,P,2P$ respectively.
Then $3C-B-P_*$ is an effective integral sum of fibre roots.
Indeed its projection is zero and the coefficient vector is
$M^{-1}(m_B+m_{P_*})\ge0$. The root lattice is primitive
in the integral lattice since its determinant is two or six,
both squarefree. Its central coefficient is $6+3=9$ in
row 22 and $4+2=6$ in the last two rows. Therefore
\eqref{m04:eq:linear} has no terms in $t^3,t^2,tx$ by the central
orders computed above. Its $y$ coefficient is nonzero.
Otherwise it would contain the fibrewise inverse of $P_*$
as well, incompatible with the irreducible bisection class
$B$ in the specified divisor. Equivalently, a vertical line
through $P_*$ cuts out its inverse and the base section on the
generic cubic. We have obtained the constant-slope equation
\begin{equation}\label{m04:eq:line}
               y-y_{P_*}=b(x-x_{P_*}).
\end{equation}

In rows 22 and 29 the intersection numbers with $B$ fix the
sign of $\lambda(S_0)$. Indeed $S_0$ has squared projected
norm $2,3/2$, respectively. From
\[
  BS_0=2-m_B^tM^{-1}m_{S_0}
                 -\langle\lambda(B),\lambda(S_0)\rangle
\]
and $BS_0=3,2$ we obtain the classes of $2P,3P$,
respectively, including their root projections. Negative square
makes each representative unique. At $t=0$ the corresponding
$x$ coordinate differs from $x_P$. The slopes
$(y_{S_0}-y_P)/(x_{S_0}-x_P)$ must then have zero derivative
there by the double contact in Lemma~\ref{m04:lem:config}.
For row 22 the slope is
$-(3+t)/2-2/(X_2-1)$ with derivative $29/6$.
For row 29 it is $(256t^2-80t+13)/(12(8t+1))$ with
derivative $-46/3$. This excludes both.

\subsubsection{Row 31}
The cusp in \eqref{m04:eq:line} forces $b=1/2$. Substitution gives
$(x-1/4)(x^2-4t)=0$. Thus $B$ has parameter $x$, with
$t=x^2/4,\ y=t+x/2$. Since $R$ has projected squared norm
$3/2$ and $BR=3$, the same pairing calculation gives
$R\sim C+S^-$, where $S^-$ denotes the section inverse to
$S=3P$. The three sections of this system can be represented
by
\[
             1,\qquad t,\qquad q=\frac{y-Y_3}{x-X_3}.
\]
Indeed $q$ has at most simple poles along $O$ and $S^-$ on the
elliptic surface over finite smooth fibres. At the $A_1$
point above $t=1$ the numerator and denominator have order
one along its exceptional curve, as follows by blowing up
$(x-1,y,t-1)$. At infinity $s q$ is regular along the
exceptional configuration since $s^2X_3$ tends to $64/9$.
Together with the ordinary chord calculation at the generic
point of the identity component this proves the required
pole bound after pushing down $O$. The three sections are
independent and restriction to $S^-$ bounds their number by
$h^0(C)+1=3$. An irreducible member through the cusp has
equation $q-1/3+d t=0$.

On $B$ the rational function $q$ becomes
$(x+2)(2x-1)^2/(6(x+1))$. The restriction of this member is
therefore
\[
        \frac{x\big((3d+8)x^2+(3d+8)x-18\big)}{12(x+1)} .
\]
These finite zeros give the actual contacts away from $x=-1$.
Indeed on the normalization the pole divisor of the system
is bounded by the pullback of $C_\infty+S^-$ of degree three,
and the union of the pole divisors of $t,q$ already uses
two at infinity and one at $-1$. There is no common zero.
The required double point cannot lie at infinity because
$B$ tends there to the singular point of the Weierstrass
model, hence to the $E_6$ configuration, disjoint from the
contraction point. It cannot lie at the simple zero $x=0$.
Consequently $x=-1/2$, $d=-80/3$. At this point
$(x,t,y)=(-1/2,1/16,-3/16)$, the denominator $x-X_3$ is
nonzero. The gradients in the order $(x,t,y)$ of the member
and of $y^2-x^3+3tx-t-t^2$ are
\[
                      (8,28,-4),\qquad
                      (-9/16,-21/8,-3/8).
\]
They are independent. The member is smooth there, a
contradiction.

\begin{theorem}\label{m04:thm:main}
In the retained mixed-sign model, $2\le h^0(T,2K_T+\Delta)\le4$.
\end{theorem}
\begin{proof}
Proposition~\ref{m04:prop:identity} excludes zero. The integer
certificates and the six geometric contradictions exclude one.
The upper bound was recalled in Section~\ref{m04:sec:bound}.
\end{proof}

\subsection*{Supplement on reduced poles}
\pdfbookmark[2]{Supplement on reduced poles}{m04-reduced-poles}
Return to $T$. Here the letters $U$ and $C$ from the preceding
elliptic construction are released. We study the positive and
negative parts of the specified canonical divisor.
These arguments use additional information on the connected
positive support in the separated model. They play no role
in the proof of Theorem~\ref{m04:thm:main}.
\subsection{Contacts of the moving canonical zero divisor}
\label{m04:sec:r12-contact}

Use the retained model on $T$ without any further sign condition.
Write
\[
 K=Z-Q,\qquad \Delta=D+Q_{\rm red},\qquad
 U=Q-Q_{\rm red},\qquad A=2K+\Delta,
\]
where $Z,Q$ are effective, nonzero, without common components.
The zero divisor $Z$ is supported on $D$. Put
\[
 a=h^0(T,A),\quad h_0=h^0(T,K+A),\quad
 u=\Theta Z,\quad v=\Theta Q,\quad g=p_a(D),\quad t=ZQ .
\]
The two surviving signs and the vanishing and logarithmic
inequalities of the preceding manuscript give
\[
 u,v>0,\qquad 0\le a=h_0+v-u\le4,\qquad
 A^2=a+h_0-2,\qquad a+I\le5 ,
\]
including the fractional fork version of $I$.
The image of the connected positive support on $W$ is $D$.
In particular $D$ is connected and $g\ge0$. Each connected
component of $Q_{\rm red}$ meets $D$ at exactly one point,
by tree incidence. Genus and intersection numbers below
refer to the full cycles unless a reduced support is indicated.

\begin{lemma}\label{m04:lem:r12-zero-nef}
Both $u=AZ$ and $v=AQ$ are integers. One has
\begin{equation}\label{m04:eq:r12-contact}
       2(a-g)=u+ZD-U(A+D).
\end{equation}
When $t>0$ the linear system $|Z|$ has dimension at least $t/2$.
There is a succession of $r$ point contractions, away from $Q$,
to a smooth rational surface $T'$ such that the image $Z'$ of
$Z$ is nef. If $D'$ denotes the image of $D$, then
\[
 (Z')^2=Z^2+r,\qquad Z'Q=t,\qquad
 ZD=Z'D'+\sum_{i=1}^r(m_i-1),
\]
where $m_i\ge3$ are the multiplicities of the next reduced
positive divisor at the contraction points. If $r>0$ then
$m_1\ge4$. In particular $ZD\ge 2r+\mathbf{1}_{\{r>0\}}$.
\end{lemma}
\begin{proof}
Any component of $A-\Theta$ is $K$-trivial by the
fractional-block calculation of the preceding manuscript.
It misses the opposite sign by the mixed-contact lemma.
Thus its intersections with both $Z$ and $Q$ vanish.
The first assertion follows. Since
$K+\Delta=Z+D-U$ and
\[
 AD=(K+D)D+(Z-U)D=2g-2+(Z-U)D ,
\]
Riemann--Roch gives \eqref{m04:eq:r12-contact}.
For each connected component $Q_j$ of the full pole cycle,
$p_a(Q_j)=1+ZQ_j/2$. The sequence for $K+Q=Z$ and rationality
give
\[
 h^0(Z)=\sum_j h^0(\omega_{Q_j})
       =\sum_j h^0(\mathcal O_{Q_j})+t/2 .
\]
In particular each $ZQ_j$ is even and the dimension bound follows.

If $ZC<0$, then $C$ is a component of $Z$ with $C^2<0$ and
$KC=ZC-QC<0$. Adjunction gives a smooth rational $(-1)$-curve,
$ZC=-1$, $QC=0$. Let $\pi$ contract $C$ and use a subscript
$1$ for images. We have
\[
        Z=\pi^* Z_1+C,\qquad D=\pi^*D_1-(m-1)C,
        \qquad m=(D-C)C .
\]
The nef divisor $\Theta$ pushes forward to a nef divisor
$2K_1+\sum\beta_i(\Delta_i)_1$, keeping the coefficients of all
remaining components. At every stage the inequality
$0\le\Theta C\le -2-\beta_C+m$ in the current notation gives
$m\ge3$. For the very first step, $C$ survives the minimal
resolution onto the ample model, hence $\beta_C=1$ and
$\Theta C>0$, giving $m_1\ge4$. The same adjunction argument
continues to apply without any assumption on the singularities
of the image of $D$. The Picard number decreases at each step.
The formulas follow by intersection, and nefness gives
$Z'D'\ge0$.
\end{proof}

\begin{lemma}[Shape of a reduced pole]\label{m04:lem:r12-bouquet}
Suppose $Q$ is reduced. In each connected pole component
call the curves through its contact with $D$ marked.
There are at most two marked curves. Every remaining curve
is a smooth rational tip. It meets a marked member either
in a simple tangency, transversely to a cusp of multiplicity
two (an odd $D$ point), or at an ordinary triple comprising
a marked member and two tips. No further components occur
there.
\end{lemma}
\begin{proof}
For an unmarked pole component $C$, adjunction gives
\[
                 0=ZC=2p_a(C)-2+(Q-C)C.
\]
The last term is positive since the pole component has a
marked member. Thus $C$ is smooth and the term is two.
An ordinary transverse node with a predecessor would force
one more such node with a successor. The incidence tree,
rooted at the contact, is finite, so no such path can occur.
The possibilities left are an intersection of multiplicity
two with the predecessor, or a transverse triple. In the
first possibility, if the predecessor were singular, its
branch would have multiplicity two and the resulting point
would be an odd $D$ singularity. Its predecessor is necessarily
marked, since an unmarked predecessor is smooth and already
meets another member toward the root. The same argument for
the triple gives two unmarked smooth tips on a marked member.
\end{proof}

\begin{theorem}[A lower bound for the reduced contact case]
\label{m04:thm:r12-gap}
Assume $Q$ reduced and $t>0$. Then
\[
          a\ge g+2,\qquad 0\le g\le2 .
\]
If some component has $ZC<0$, then $a\ge g+3$.
In case $a=g+2$, the divisor $Z$ is nef. With
$N=Z^2$ and $s=ZD$ the possibilities satisfy
\[
\begin{array}{c|c|c|c|l}
 u&s&t&N&\text{additional restriction}\\\hline
 1&3&2&0& \text{$|Z|$ is a rational ruling}\\
 3&1&2N-2&N\ge2& D=Z_{\rm red}
\end{array}
\]
More generally $u=1$ implies the first row, without assuming
equality in the lower bound.
\end{theorem}
\begin{proof}
Under the contractions in Lemma~\ref{m04:lem:r12-zero-nef},
$Q$ is unchanged and
\[
      N'=(Z')^2\ge0,\quad s'=Z'D'\ge0,\qquad
      u'=A'Z'=2N'-t+s'>0 .
\]
Indeed $A'=2K'+D'+Q$ dominates the nef big pushforward
$\Theta'$ and $Z'$ is nonzero nef since $Z'Q=t>0$.
Hodge index gives $\Theta'Z'>0$.
If $N'=0$, we get $s'\ge t+1\ge3$.
If $N'>0$, the support containment $Z'_{\rm red}\le D'$
implies $s'\ge1$. Moreover
\[
       u=u'+\sum_i(m_i-3),\qquad
       2(a-g)=u+ZD=u'+s'+2\sum_i(m_i-2)
\]
by \eqref{m04:eq:r12-contact}. A first contraction thus implies
$a\ge g+3$ and $u\ge2$.

Assume no contraction and drop primes. We record a useful
observation when $N>0$ and $ZD=1$. In this case $D=Z_{\rm red}$.
Indeed $ZZ_{\rm red}\ge1$ and any extra connected attachment
would contribute another positive intersection. Every curve
orthogonal to $Z$ is then in the boundary. Otherwise such a
curve $C$ would be disjoint from $D$, giving
$0<\Theta C\le AC=-QC\le0$.
If $a-g=1$ we would have $u=s=1$, $N>0$, and $t=2N$.
Then $(K+Z)Z=0$ and $\chi(K+Z)=1$ with $h^2(K+Z)=0$.
Any effective representative of $K+Z$ would be supported
on the boundary. But $K+Z=2Z-Q$ has a negative coefficient
there, impossible by the integral boundary basis.
This proves the lower bound.

Put $\delta=\Theta^2-A^2$. By the projection formula and
negative definiteness,
\[
           \delta=-(A-\Theta)^2\ge0.
\]
If $\delta>0$ then $\delta\ge1/2$. Indeed on each fractional
block of the preceding manuscript's mixed-contact calculation
we have $G\beta=v_{\rm ext}$, with $G$ the negative
intersection matrix, diagonal entries two, and $v_{\rm ext}$
a coordinate column at the one exterior attachment. For
$c={\bf1}-\beta$ the contribution is
$c^{\mathsf t}Gc=1-c^{\mathsf t}v_{\rm ext}
=v_{\rm ext}^{\mathsf t}G^{-1}v_{\rm ext}\ge1/2$.
Also whenever $N>0$,
\begin{equation}\label{m04:eq:r12-z-index}
          N(a+h_0-2+\delta)<u^2.
\end{equation}
Indeed equality in Hodge index would make $\Theta$ a positive
multiple of $Z$, contrary to the pole coefficients and independence
of the boundary classes.

\medskip
\noindent\emph{The case $u=1$.}
If $N>0$, inequality \eqref{m04:eq:r12-z-index} forces $a=2$,
$g=h_0=0$, $A^2=0$ and $\delta>0$. It follows that $N=1$.
Then $s=3$, $t=4$, and $h^0(Z)\ge3$. A nef divisor of
square one with three or more sections on this surface
defines a birational morphism to the plane. Here are details.
For the moving part $M$, one has $0<ZM\le1$ and
$0\le M^2\le1$. If the system is composed with a pencil,
a general member of the moving part is numerically at least
two fibres, contradicting $ZM=1$. Otherwise the image is a
surface, so resolving any base points gives square at least
one for the free part. Hence $M^2=1$, there are no base
points, and Hodge equality gives $M\equiv Z$ and no fixed
part. The image has degree one with mapping degree one,
proving the assertion.

In the resulting plane basis with $Z$ the line class
and $F_i$ total exceptional classes, $AZ=1$ and $A^2=0$
give $A=Z\pm F_i$. The plus sign gives at least three sections. For the minus
sign, observe that every plane-exceptional irreducible curve
other than the strict transform of $F_i$ has $A$-degree
nonpositive, by the total-transform basis. It must lie in
the boundary since $AC\ge\Theta C>0$ on every exterior curve.
There are therefore at most two nonexceptional boundary
members by counting the boundary basis. But $Z$ maps to a
line, $D$ has degree three and $Q$ degree four. These require
at least three distinct nonexceptional members, a contradiction.
This argument also covers infinitely near centres.

Thus $N=0$ when $u=1$. The moving part of $|Z|$ is nonzero
and orthogonal to $Z$, hence numerically proportional to $Z$
by Hodge index. The class $Z$ is primitive since $AZ=1$.
Consequently there is no fixed part, and the free system of
square zero gives a ruling with fibre $Z$ by primitivity and
$KZ=-t<0$. Thus $t=2$ and $s=3$. Since $(K+A)Z=-1$, we
have $h_0=0$. In particular the pole cycle is connected,
by $h^0(Z)=2$, and its horizontal degree in this ruling is two.

\medskip
\noindent\emph{The case $u=s=2$.}
We have $t=2N>0$ and $E=K+Z$ has an effective representative
orthogonal to $Z$, as in the gap-one argument. It must
contain an exterior curve, so $\Theta E=4-v>0$. Hence
$h_0=2+a-v\ge g+1$. In particular $K+A$ is effective,
and $(K+A)Z=2-N\ge0$. Also $D\ne Z_{\rm red}$, by the
exterior curve just found. Thus $ZZ_{\rm red}=1$ and
$Z(D-Z_{\rm red})=1$.

We explain the auxiliary contraction used here. As long as
an effective representative of $E$ is nonzero it has negative
square by Hodge index. A component $C$ with $EC<0$ then
has $KC=EC<0$ and is a smooth rational $(-1)$-curve.
Contract it. The divisor $Z$ is the pullback of its image,
and the image of $E$ remains an effective representative of
the sum of the new canonical class and the new $Z$.
Continuing, we obtain a smooth rational surface $U_0$ on
which $Z_*\sim-K_{U_0}$ and $E$ pushes down to zero.
Stars below denote images on this surface.

Suppose $N=2$. Inequality \eqref{m04:eq:r12-z-index} gives
$a+h_0-2<2$, hence $g=0$, $a=2$, $h_0=1$.
Now $W=Z-A$ has $WZ=0$, $W^2=KW=-1$.
Since $(K-W)Z<0$, Riemann--Roch gives an effective
representative of $W$. Its pushforward is $Z_*$-orthogonal,
of square at least $-1$. Every such nonzero effective
divisor has negative even square, by Hodge and adjunction
with $K_{U_0}\sim-Z_*$. Thus $W_*=0$.
From $A=K+Z+D$ it follows that $D_*\sim Z_*$.
But $Z_{\rm red}$ is a subcurve of $D$ of $Z$-degree one.
Subtracting its image on both sides gives two linearly
equivalent effective divisors of $Z_*$-degree one with no
common component. Indeed they come from $D-Z_{\rm red}$
and $Z-Z_{\rm red}$, with disjoint component sets.
Their common self-intersection is nonnegative, odd by
adjunction, and at most $1/2$ by Hodge index, a contradiction.
It remains to consider $N=1$. Let $k$ be the number of
contractions onto $U_0$. The image $Q_*$ is linearly equivalent
to $2Z_*$. At each step $Z$ is a pullback and the canonical
class differs from pullback by the exceptional curve. Thus
the pole cycle is the pullback of its image minus that curve.
In particular
\[
 Q^2=4-k,\qquad
 v=AQ=(K+Z+D)Q=4-Q^2+DQ=k+DQ\le3 .
\]
Set $R=D-Z_{\rm red}$, a connected reduced curve of
$Z$-degree one. Indeed every connected component of $R$
meets $Z_{\rm red}$ by connectedness of $D$, so there
can be only one. Its image $R_*$ is therefore nonzero and
connected.

Some contraction is exterior to the boundary, since the
effective representative of $E$ contains an exterior component.
Its image on $U_0$ is a point outside $Z_*$ because all exceptional
curves over $Z_*$ belong to the support of its full pullback
$Z$. Over this point take the last blowup in the inverse
factorization, and denote its exceptional curve on $T$ by
$Y$. It is a smooth rational $(-1)$-curve, disjoint from
$Z_{\rm red}$. Hence
\[
                  0<\Theta Y\le AY=-1+RY .
\]
For a point blowup, the arithmetic genus of a cycle of
the form $\pi^*R_1-jY$ is $p_a(R_1)-j(j-1)/2$.
This formula is valid also if the exceptional is a component
of the cycle. It gives $p_a(R_*)\ge p_a(R)+1\ge1$ since
the step with $Y$ has $j=RY\ge2$. On $U_0$,
$Z_*R_*=1$ and $K_{U_0}\sim-Z_*$. By adjunction and
Hodge index $1\le R_*^2\le1$, so $R_*\sim Z_*$.

The images of the noncontracted boundary curves span
$\operatorname{NS}(U_0)$, and their number exceeds its rank
by exactly the number of exterior contractions, by the
boundary basis on $T$. But $R_*\sim Z_*$ and $Q_*\sim2Z_*$
are two independent relations, since these three cycles are
nonzero with pairwise disjoint component sets. Hence at
least two contractions are exterior. From $k+DQ\le3$ we
obtain $k=2$, $DQ=1$, and no contraction over $Z_*$.
Only one component $C$ of $Z_*$ has positive $Z_*$-degree,
and that degree and its multiplicity are both one, since
$Z_*^2=1$. All others are orthogonal to $Q_*\sim2Z_*$.
Thus $D Q\ge Z_{\rm red}Q=(Z_*)_{\rm red}Q_*=2$, the final
contradiction in this case.

The only remaining equality case is $u=3$, $s=1$,
so $t=2N-2>0$ and $D=Z_{\rm red}$ as asserted.
\end{proof}

\begin{proposition}\label{m04:prop:r12-contact-E8}
The row $u=3$, $s=1$ in Theorem~\ref{m04:thm:r12-gap} is impossible.
\end{proposition}
\begin{proof}
Let $C$ be the unique member of $D$ with $ZC=1$.
It occurs in $Z$ with coefficient $N=Z^2\ge2$.
The other members have negative definite intersection matrix,
and adjunction using $K=Z-Q$ makes each a smooth rational
curve of square $-2$ or $-1$ according as it meets $Q$ zero
or one times. Suppose $Y$ has square $-1$. Since
$0<\Theta Y\le AY=-1+DY$, one has $(D-Y)Y\ge3$.
In $D-C$, the curve $Y$ has total contact at most one since
one contact of multiplicity two or two neighbours of weights
at most two violate negative definiteness, by the minor on
those vertices. Thus $CY\ge2$. The equality $ZY=0$
makes the coefficient of $Y$ at least $2N$, contradicting
$t=2N-2$ since $YQ=1$.

It follows that $N(CQ)=2N-2$, hence $N=2$, $CQ=1$.
The pole is connected with $p_a(Q)=2$ and there is just
one smooth transverse contact. Write $B$ for the negative
matrix of $D-C$, $p=\det B$, and $x$ for the column of
contacts with $C$. Eliminating the roots in $ZC=1$ gives
\[
       C^2+x^{\mathsf t}B^{-1}x=\tfrac12,\qquad
       \det G_D=-p/2 ,
\]
where $G_D$ is the negative matrix of $D$. Thus $p$ is even.
With $L,J$ the determinants of the negative matrices of $Q$
and the deletion of its marked member, the single contact
and unimodularity give $1=(p/2)(L+2J)$. Therefore $p=2$.
By adjunction $C^2=2p_a(C)-2$, so
\[
              x^{\mathsf t}B^{-1}x=5/2-2p_a(C).
\]

The finite ADE diagrams of determinant two are $A_1,E_7$,
possibly joined in the disjoint union by factors $E_8$
of determinant one. Here are the precise small norm checks.
The inverse diagonals of $E_7$ are
$2,6,12,15/2,4,3/2,7/2$, by deleting one vertex at a time.
No nonnegative integral vector of norm $1/2$ or $5/2$
occurs, since two nonzero entries cost at least $3/2+2$.
On $E_8$ the smallest diagonal is two, attained only at the
long-arm tip, with the next smallest three. Every connected
factor must be met. The following are the only possibilities.
\begin{enumerate}
\item $p_a(C)=1$ and $D-C=A_1$ with contact one.
\item $p_a(C)=0$ and $D-C=A_1+E_8$, each met once, the
latter at the long-arm tip.
\end{enumerate}

Put $m=\#Q$ and $\lambda=KQ$. Then $Q^2=2-\lambda$,
$K^2=-\lambda$, $v=3+\lambda$, and
$\#D+m=10+\lambda$. The first possibility would require
$m\ge6$ since $v>0$. But the single marked curve of a
genus-two pole has at most four other members by
Lemma~\ref{m04:lem:r12-bouquet}: each tangency or odd $D$ point
uses at least one unit of genus, and an ordinary triple uses
one for two tips. In the second possibility we have
$\lambda=m$, $g=0$ and $h_0=2-m$. Thus $m=1$ or $2$.

\medskip
\noindent\emph{Two pole components.}
Consider $M=K+Z$. Here $M^2=0$, $KM=-2$, $MC=1$, and
$h^0(M)\ge2$ by Riemann--Roch. We claim it is nef.
A curve with negative $M$-degree would have negative square
by effectivity, hence be a smooth rational $(-1)$-curve
orthogonal to $Z$ by adjunction. All $Z$-orthogonal curves
belong to the boundary as shown in Theorem~\ref{m04:thm:r12-gap}.
The roots in $D-C$ have square $-2$. The unmarked pole
component $V$ cannot have $V^2=-1$ since then
$0<\Theta V\le AV=KV=-1$. This proves nefness.
The primitive class $M$ gives a ruling by the same square-zero
argument used above.

The $E_8$ configuration lies in a fibre since $M$ is trivial
on it. A component $Y$ of this fibre has negative square
and $KY=-ZY$. If $ZY=0$, it is one of the boundary curves
orthogonal to $Z$ and none outside $E_8$ meets $E_8$.
Otherwise adjunction gives $ZY=1$. But every coefficient
of $Z$ on $E_8$ is at least two because its column there is twice
the positive integral inverse Cartan column at the marked
tip. Thus $Y$ cannot meet $E_8$ either. The entire fibre
would have negative definite support, a contradiction.

\medskip
\noindent\emph{One pole component.}
The irreducible pole has either two ordinary cusps or one
$A_4$ cusp. The available bound for contributions is $5-a=3$.
On $D$ the free $A_1$ and the two unused arms of $E_8$
give $1/2+1/2+2/3=5/3$. Two ordinary cusps already give
$2(7/8)$ in addition, an impossibility.

For a single $A_4$ we make a small change in the
simultaneous fractional inequality. On the embedded resolution
select the strict transform of $C$ as well as the cusp's
final fork $J_0$. Both are smooth rational curves with three
boundary intersections. They are disjoint. Contract the
three strings just used on $D$ and the cusp strings $[2]$,
$[2,3]$. Let $P'$ be the log class on this contraction.
Lower the coefficients of the images of $C,J_0$ by $1/6$
and $19/20$, respectively. The same local Euler calculation
for disjoint selected curves gives, with $F$ running over
the two images and $b_F$ the amount of lowering,
\[
        I+\sum_F\big(b_F P'F+b_F^2F^2\big)\le3 .
\]
Here $I$ uses the unadjusted inverse entries. Indeed the
only change to the proof is that the disjoint coefficient
changes are different. To check bigness, at $C$ the
available coefficient in $K_X+B-\frac12 p^*\Theta$ is at
least $1/2$. At the cusp all crepant coefficients are
bounded above by those for the original coefficient one,
which on successive exceptional curves are $0,0,-1,-2$.
In particular at $J_0$ the available coefficient is at least
two. Thus both decreases are permissible before pushing
forward from the embedded resolution.

The image of $C$ has $P'C=1/2$ and square $-3/2$.
At $J_0$ the corner-entry formulas give $P'J_0=3/10$ and
square $-1+1/2+2/5=-1/10$. Consequently the left side is
\[
      \frac53+\frac12+\frac35+\frac1{24}
             +\frac{19}{20}\frac3{10}
             -\left(\frac{19}{20}\right)^2\frac1{10}
      >3 .
\]
This final contradiction proves the proposition.
\end{proof}

\subsection{The positive support and an adjoint test}
\label{m04:sec:r12-polar}
Retain the notation of Section~\ref{m04:sec:r12-contact}.

\begin{lemma}\label{m04:lem:r12-adjoint}
If $Y$ is an effective integral cycle on the boundary and
$Y\not\ge Q$, then
\[
   h^1(\mathcal O_Y)>0\quad\Longrightarrow\quad
   \Theta Y>v-u .
\]
For a reduced pole $Q$, if $g\ge1$, then
$\Theta^2>u$ and $Z^2<u$.
\end{lemma}
\begin{proof}
By the dualizing sequence and rationality,
$h^0(K+Y)=h^1(\mathcal O_Y)$.
Every effective representative of $K+Y$ must have an exterior
component. Indeed the specified representative $Z-Q+Y$ has
a negative coefficient, and the boundary classes are a basis.
Strict positivity of $\Theta$ outside the boundary gives
$0<\Theta(K+Y)$, as claimed. For $Q$ reduced,
$A=Z+(K+D)$, so if $g\ge1$ the same argument gives
$\Theta^2=\Theta A>\Theta Z=u$. The last assertion follows by
Hodge index since $u>0$.
\end{proof}

\begin{lemma}\label{m04:lem:r12-no-one-section}
It is impossible to have $Z$ nef, $Z^2=0$ and $ZD=1$.
This holds for arbitrary pole multiplicities.
\end{lemma}
\begin{proof}
Since $0<u=AZ=1-(Q+U)Z$, integrality implies $ZQ=0$.
Then $KZ=0$ and $p_a(Z)=1$. The cycle $Z$ is
one-connected. In fact for a decomposition $Z=L+M$ into
nonzero effective cycles, $ZL=ZM=0$. If $LM\le0$,
then $L^2\ge0$, so $L$ is proportional to $Z$ by Hodge
index. This is impossible since $DZ=1$.

We include the argument giving the actual pencil, since $Z$
may be nonreduced. Its dualizing sheaf has degree zero on
each component, and has a nonzero section by duality.
Remove the maximal subcycle $L$ on which the section vanishes
and put $M=Z-L$. Such a subcycle is obtained by taking the
orders of vanishing at the generic points, truncated at the
component multiplicities. Vanishing there implies vanishing
on the subcycle since it has no embedded points.
The residual section of $\omega_Z|_M(-L)$ is nonvanishing
at the generic points of $M$, so its degree $-LM$ is
nonnegative. Thus $L=0$ and degree zero makes the section
nowhere vanishing. By adjunction
$\mathcal O_Z(2Z)\simeq\omega_Z\simeq\mathcal O_Z$.
The group $\operatorname{Pic}(Z)$ has no torsion. Indeed
the underlying topological space is a tree of rational
curves, so $H^1(Z,\mathbb Z)=0$ and $H^2(Z,\mathbb Z)$
is free. The exponential sequence gives the assertion
also for the nonreduced scheme. Therefore
$\mathcal O_Z(Z)$ is trivial.

By rationality the constant section one lifts to a global
section of $\mathcal O_T(Z)$, giving a base-point-free
pencil with $Z$ as a fibre. Since $DZ=1$ exactly one
component of $D$ is horizontal and it is a section $B$.
Thus the fibres are connected by Stein factorization, and
their general member is smooth of genus one.

Every pole component is vertical. No fibre containing a pole
component can have its whole support in $Q$, since its
class would then be a linear combination of pole classes
equal to $Z$, contrary to the boundary basis. Thus there is
a component $Y$ outside $Q$ in such a fibre meeting $Q$.
It has negative square and $KY=-QY<0$, so $Y$ is a smooth
rational $(-1)$-curve, $QY=1$. It meets at most one other
fibre component outside $Q$, and then once. Indeed all such
components have square $-1$ or $-2$ by adjunction. A double
intersection with one would violate negative semidefiniteness.
With two distinct neighbours $Y_1,Y_2$ outside $Q$ the
proper subcycle $Y_1+2Y+Y_2$ would have nonnegative square,
contrary to negative definiteness on a proper subset of
the fibre components.

As $Y$ cannot be exceptional for the minimal resolution
$\tau$ we have $0<\Theta Y\le AY\le DY-1$, using
$A=2Z+D-Q-U$ and $ZY=0$. The middle inequality holds
even for $Y$ in the boundary since then $\beta_Y=1$.
If $Y$ lies in $D$, its own square and the two available
contacts give $DY\le-1+1+1=1$. Otherwise $Y$ has to
meet both $B$ and another vertical member of $D$.
But $B$ must also meet that vertical member or its connected
vertical block, by connectedness of $D$. This contradicts
its degree one.
\end{proof}

\begin{corollary}\label{m04:cor:r12-gap0}
For reduced $Q$ with $t=0$ one has $a\ge g+2$.
If equality holds, either $Z$ is a single $(-1)$-curve
meeting $D-Z$ in four, or $Z$ is nef with $(u,ZD,Z^2)=(2,2,0)$.
\end{corollary}
\begin{proof}
By Lemma~\ref{m04:lem:r12-zero-nef},
$2(a-g)=u+ZD$ and $u=2Z^2+ZD$.
If there is a contraction then $ZD\ge3$ and $u\ge1$.
In case of equality there is just one contraction with
$m_1=4$, and $Z'D'=0$. Since $Z'$ is nef and supported
on $D'$, this gives $(Z')^2=0$. Also
$A'Z'=2(Z')^2+Z'D'=0$. The big nef pushforward of
$\Theta$ is dominated by $A'$, so Hodge index implies
$Z'=0$. The formula for the contraction gives $Z$ equal
to the contracted curve.

Otherwise $Z$ is nef and $u=2Z^2+ZD$.
Here $ZD\ge1$ by support containment and positivity of $u$.
Equality $a-g=1$ would force $u=ZD=1$ and $Z^2=0$,
ruled out by Lemma~\ref{m04:lem:r12-no-one-section}.
If $Z^2>0$ then $Z\cdot Z_{\rm red}\ge1$, and $D$ has
an additional component meeting $Z$ since $ZQ=0$ and $D$
meets $Q$. Thus $ZD\ge2$ and $a-g=Z^2+ZD\ge3$.
This leaves just the stated possibility in case of equality.
\end{proof}

\subsection{The rational ruling of positive degree one}
\label{m04:sec:r12-ruling}

\begin{theorem}\label{m04:thm:r12-ruling}
For a reduced pole with $t>0$ one has $u\ge2$.
\end{theorem}
\begin{proof}
Suppose $u=1$. Use the first row of
Theorem~\ref{m04:thm:r12-gap}. Thus $F=Z$ is a fibre in a
rational ruling, $QF=2$, $DF=3$, $K=F-Q$ and $a=g+2$.
In particular $h_0=0$ since $(K+A)F=-1$.
Use $P$ locally for the sum of the horizontal components of $D$
and $h$ for their number. Thus $1\le h\le3$.
All references to contributions below use the fractional
inequality with upper bound $3-g$.
We will use
\begin{equation}\label{m04:eq:r12-ruling-v}
      v=4+DQ-Q^2=\rho(T)+DQ-10=g+3 .
\end{equation}
Indeed $v=AQ$ and $K^2=Q^2-4$.
\medskip
\noindent\emph{Fibre conventions.}
Fibres have reduced supports which are SNC trees by successive
vertical contractions. A component $Y$ of a reducible fibre
outside $Q$ has square $-1$ or $-2$ since $KY=-QY$.
For a $(-1)$-component one has $QY=1$ and
\begin{equation}\label{m04:eq:r12-ruling-end}
          0<\Theta Y\le AY=DY-1,\qquad DY\ge2 .
\end{equation}
This also holds if $Y$ is a boundary member, since it cannot
be exceptional for $\tau$. The pole is connected. In fact
each connected component has even $F$-degree and arithmetic
genus at least one, so none is vertical. Its only contact
with $D$ is a point of $F$.

Call a reducible fibre away from $F$ ordinary for this proof
if it contains no pole component and its two intersections
with $Q$ as counted on the normalization are unramified.
The $(-1)$-components then have multiplicity one and are
two in number by canonical degree. As usual the intersection
equations from either end force a reduced chain, with these
two exterior ends. Each end needs at least one intersection
with $P$ by \eqref{m04:eq:r12-ruling-end}, and two if its
neighbour is not in $D$. Every connected vertical block of
$D$ in this fibre needs an intersection with $P$, since $D$
is connected. Just three intersections are available.
Consequently the interior is a nonempty chain entirely
in $D$, meeting $P$ once, and $P$ meets each end once.
If its length is $l$ it contributes at least $l/(l+1)$.
For an interior attachment use the two separate arms,
whose contributions sum to at least one.
Write $R$ for the number of these fibres and $e$ for the
combined length of their interiors.

Each horizontal positive member meets $F_{\rm red}$ at
just one point by tree incidence. The genus formula, adding
the horizontal curves one at a time to that connected tree,
gives
\begin{equation}\label{m04:eq:r12-ruling-g}
         g\ge P F_{\rm red}-h .
\end{equation}
In particular $g\ge3-h$ when $F$ is reduced.
Further attached vertical trees cannot decrease this genus.

\medskip
\noindent\emph{Two horizontal pole sections.}
The two sections meet at the mixed point. There is no
vertical pole tip, since the possibilities of
Lemma~\ref{m04:lem:r12-bouquet} would require intersection
at least two with a section in one fibre. Thus $Q$ consists
just of the sections. The fibre $F$ is irreducible, since
a component through the mixed point would meet $Q$ at
least twice and could not be part of a reducible fibre.
The sections have mutual intersection three by $p_a(Q)=2$,
so the mixed point is $D_8$. Write $-b_1,-b_2$ for their
squares. As each meets $D$ just once, $\Theta Q_i=AQ_i=b_i$
by the mixed-contact calculation. The fork and tips give
\[
              \tfrac14+\frac3{4(3+b_1)}+\frac3{4(3+b_2)}
                         >\tfrac12
\]
since $b_1+b_2=v\le5$.

All reducible fibres are ordinary. Counting components by
$\rho(T)=2+R+e=3+h+e$ gives $R=h+1$.
Thus $(h+1)/2+1/2<3-g\le h$, requiring $h=3$, $g=0$.
By \eqref{m04:eq:r12-ruling-v}, $v=e-2\le3$.
There are four chains of combined length at most five.
Two tips of length one on the same section would violate
coprimality. We must therefore have lengths $1,1,1,2$,
with one singleton on each section. Two of the sections
then have just one singleton each. Both have square $-3$
by $K=F-Q$, and they meet $F$ separately since $g=0$.
This gives two terminal strings $[2,3]$ of equal determinant
at the same vertex, impossible.

\medskip
\noindent\emph{One horizontal pole bisection.}
Let $C$ be this bisection. Its normalization has just two
ramification points by Riemann--Hurwitz. One lies over the
mixed point on $F$ since there is a single branch of $C$
there. Denote the other fibre by $G$. Every singularity of
$C$ and every attachment of a vertical pole component
consumes a ramification point. This follows for the latter
from Lemma~\ref{m04:lem:r12-bouquet}, since the two intersections
with $C$ in the fibre then coincide. Hence all vertical
pole members lie in $G$. All other reducible fibres outside
$F,G$ are ordinary. If $j$ is the number of components of
$G$ outside the boundary, then
\begin{equation}\label{m04:eq:r12-ruling-count}
                         R=h+1-j .
\end{equation}
Indeed counting boundary components for $\rho(T)$ counts
$h+1$ horizontal members. In the formula
$\rho(T)=2+\sum_M(\# M_{\rm red}-1)$
the fibre $F$ is entirely boundary, an ordinary fibre has
two exterior ends, and $G$ has $j$ exterior components.

We record two elementary details about $F$. If $C$ is
singular there, $F$ is irreducible by its intersection two
with the branch. If $F$ is reducible, then the mixed point
lies on just one component $Y$ of $F$, since otherwise
$C$ would meet two components there and these would be
intersecting $(-1)$-curves. The fibre would then consist
of those two curves alone, each requiring two intersections
with $P$ by \eqref{m04:eq:r12-ruling-end}, impossible.
Thus $Y$ is a $(-1)$-curve of multiplicity two, and the other
components have square $-2$. There are at most two neighbours
of $Y$, while $PY\le1$. By \eqref{m04:eq:r12-ruling-end}
both bounds must be equalities. The two neighbours have
multiplicity one, hence are terminal by their square.
Write $F=2Y+B_1+B_2$. In particular $h\le2$ and
$g\ge2-h$. Just one of the two tips meets $P$, and the other
is an ordinary tip of weight two.

\medskip
\noindent\emph{Vertical poles in $G$.}
Suppose first there is at least one. The vertical pole
part consists of one tip or a pair meeting at the common
point with $C$. Each has multiplicity one in $G$ by $CG=2$.
Write its members as $V_i$. Each has square $-2-k_i$
with $k_i\ge0$. Indeed a $(-1)$-curve here would have
$0<\Theta V_i\le AV_i=-1$, since $ZV_i=DV_i=0$ and
$(Q-V_i)V_i=2$.

Every $(-1)$-component $J$ of $G$ meets just one $V_i$
once, and is exterior. It has at most one further neighbour
outside the poles and then meets it once, by the negative
definiteness argument of Lemma~\ref{m04:lem:r12-no-one-section}.
Thus $PJ\ge1$ by \eqref{m04:eq:r12-ruling-end}.
The multiplicities of these $J$ sum to $2+\sum k_i$ by
canonical degree. The sum cannot be three, since that
would leave no horizontal contact with any vertical member
of $D$ and each $J$ would require $PJ\ge2$.
Thus every $k_i=0$, and there must be one connected vertical
block of $D$ receiving the single remaining horizontal
intersection. Each $J$ meets that block. Two distinct such
$J$ would give a circuit through the connected vertical
pole part. Hence there is one $J$ of multiplicity two.
The case of two $V_i$ is impossible since each already
meets the other and requires an additional neighbour of
multiplicity one. With one pole tip $V$ we obtain exactly
\[
                        G=V+2J+B
\]
with $B$ an ordinary positive tip of square $-2$.
Indeed the three intersection equations are saturated.

A smooth branch of $C$ at $V$ would give $A_3$ with
bare $[4]$ and $[2]$ on the same fork. Thus $C$ is
cuspidal there and has genus one by $p_a(Q)=2$. The
$D_5$ point contributes at least $1/4+3/8+1/3=23/24$
using the tip $V$ alone besides the fork and exceptional
$[2]$. Here $R=h$ by \eqref{m04:eq:r12-ruling-count}.
For irreducible $F$ the mixed fork, the tip $B$,
the ordinary interiors and the $D_5$ give at least
$1/4+1/2+h/2+23/24>h$, impossible.
For reducible $F$ replace the mixed fork by the remaining
ordinary tip on $F$, giving at least $1+h/2+23/24$.
This exceeds $3-g\le1+h$ for $h=1$.
For $h=2$ the two ordinary interiors must both have length
one. Otherwise the gain of $1/6$ suffices. But these tips
and $B$ give three singletons on two horizontal members,
also impossible by coprimality.

\medskip
\noindent\emph{The irreducible pole $Q=C$.}
The bisection has genus two. If there are two ordinary
cusps, they are on $F,G$ respectively. Both fibres are
irreducible since a cusp intersects its fibre twice at a
single branch. Here $R=h$. The mixed $D_5$ and the other
$A_2$ cost $5/8+7/8$, giving $3/2+h/2\le h$.
Only $h=3$, $g=0$, $e=3$ could fit. But then
$\rho(T)=2+h+e=8$, $DQ=2$, contradicting $v>0$.

Next suppose the single $A_4$ cusp lies on $G$.
Again $G$ is irreducible and $R=h$. The cusp gives
$49/40$. If $F$ is irreducible, $49/40+1/4+h/2\le h$
by the mixed fork. This requires $h=3$, $g=0$, $e=3$.
The mixed point cannot be the tangency alone, whose
contribution $5/8$ exceeds the remaining allowance. Hence it has an additional
transverse branch, so $DQ=3$, $\rho(T)=8$.
Then $v=1$, contrary to \eqref{m04:eq:r12-ruling-v}.

If $F$ is reducible, we have $49/40+1/2+h/2\le1+h$,
giving $h=2$, $g=0$. Name the horizontal members $L,M$
with $LY=1$, $MB_1=1$. They have degrees two and one.
Put $n=LC$, so $DQ=1+n$, $\rho(T)=6+e$,
$v=e+n-3$. If $n=0$, then $e\ge4$. A sum of two lengths
at least five gives ordinary contribution at least
$1/2+4/5>3-49/40-1/2$. Thus $e=4$, giving $v=1$, again impossible.
If $n>0$, the mixed triple gives another $1/4$,
forcing $e=2$. Its two ordinary tips must be on different
horizontal members. Now $Q^2=6$ and $v=n-1=3$, hence $n=4$.
In the order $Y,B_1,B_2,L,M$, the tips on $L,M$, and
$C$, the intersection matrix has diagonal
\[
                  (-1,-2,-2,0,-3,-2,-2,6)
\]
by adjunction. Its nonzero off-diagonal entries above the
diagonal are one at the pairs $12$, $13$, $14$, $18$, $25$,
$46$, $57$ and four at
$48$. This gives determinant four, impossible.

\medskip
\noindent\emph{The cusp on $F$.}
Here $F$ is irreducible and the mixed $D_7$ gives at
least $5/8$. No horizontal positive member passes through
this point since the boundary multiplicity is already three.
Thus $DQ=2$. If $G$ is reducible, the bisection cannot
pass through a node between two $(-1)$-curves since each
would require two horizontal contacts. Thus there is
one exterior $(-1)$-component $J$ of multiplicity two.
All other components have square $-2$. The intersection
equations from $J$ give either two tips of multiplicity
one directly attached to $J$, or a string of $k\ge1$
components of multiplicity two from $J$, ending in two
such tips. In fact each step at multiplicity two with a
predecessor of the same multiplicity leaves total weight
two, and a neighbour of multiplicity one must be terminal.

In the direct case $PJ\le1$. If $PJ=1$, a positive tip
must be adjacent to $J$ and needs the one remaining horizontal
intersection. The other tip would be exterior and disjoint
from $D$, contrary to strict positivity of $\Theta$.
If $PJ=0$, both tips belong to $D$ and together they
receive three horizontal intersections. Each can meet just
one horizontal member at one point, by tree incidence.
Hence $h\le2$ and the extra contact contributes at least
one more unit of genus beyond $3-h$. The tip receiving
one contact gives $1/2$, exceeding the allowance together
with $5/8$.

For $k\ge1$, \eqref{m04:eq:r12-ruling-end} forces $PJ=1$
and the first neighbour of $J$ in $D$. Its vertical block
must receive the one remaining horizontal intersection
at a multiplicity-one tip. Thus this block is exactly
the string of $k$ members and one tip. The opposite tip
is exterior. Here $h\le2$, $j=2$ and $R=h-1$.
This gives $5/8+2/3+(h-1)/2$ before the positive
attachments on $F$. For $h=1$ it exceeds one.
For $h=2$ the degree-two member meets $F$ in a single
point, producing an additional fork worth at least $1/4$,
so the total exceeds two.

Finally suppose $G$ irreducible. Now $R=h$ and
$\rho(T)=2+h+e$, $v=h+e-6\ge1$. For $h=1$ the
mixed point and ordinary tip suffice. For $h=2$ we have
$e\ge5$ and the two ordinary contributions are at least
$1/2+4/5$. Adding $5/8$ and the fork from the degree-two
member exceeds two. For $h=3$ one needs $g=0$, and
$v=e-3=3$. Thus $e=6$, $Q^2=3$. The three sections are disjoint
since each meets $F$ and $g=0$, and their squares are
$-3$ by adjunction.

Reduce the determinant modulo three. The pole has square
three and only meets $F$, so every other block off $F$
must have determinant prime to three. No section can be
without an ordinary attachment, since its square is $-3$.
Thus each carries one string. For a string of length $l$
attached at its $i$-th member the negative determinant of
the section and string is $d=3(l+1)-i(l+1-i)$, by
the chain cofactor formula. Of the partitions of six
into three positive parts, $(1,1,4)$ and $(2,2,2)$
give repeated determinants. For $(1,2,3)$ these determinants
are $5,7$ and either $9$ or $8$, so only $5,7,8$ need
consideration. Eliminating the blocks off $F$ in the
negative boundary matrix gives
\[
    5\cdot7\cdot8\left[
      4-3\left(\frac25+\frac37+\frac48\right)\right]=4 ,
\]
contradicting unimodularity. This completes the proof.
\end{proof}

\subsection{A disjoint zero cannot leave a genus-one pencil}
\label{m04:sec:r12-zero}

Suppose in this section that $Q$ is reduced and $ZQ=0$.
Use the contractions and primes of Lemma~\ref{m04:lem:r12-zero-nef}.
The positive boundary remains connected and the boundary classes
give an integral basis on $T'$. The strict inequalities against
exterior curves persist for the nef pushforward $\Theta'$.
They also hold for any $(-1)$-curve. Indeed every original
$(-1)$-curve has positive degree by minimality of $\tau$.
A contraction of a curve of positive degree increases that
degree pairing strictly on every curve it meets. This proves
the assertion by induction, including curves which only acquire
square $-1$ in the process.

\begin{theorem}\label{m04:thm:r12-zero}
Either $Z'=0$ or $Z$ was already nef and big. In the latter case
there is just one component $B$ of $Z$ with $KB>0$. Its
canonical degree is one, its multiplicity $b$ is one or two,
and
\[
       a=g+b+1+Z(D-Z_{\rm red}),\qquad
       1\le Z(D-Z_{\rm red})\le3-g-b .
\]
The remaining components of $Z$ form a forest of finite ADE
diagrams of $(-2)$-curves.
\end{theorem}
\begin{proof}
The contact identity and $u=2Z^2+ZD$ give
\begin{equation}\label{m04:eq:r12-residue}
      a=g+(Z')^2+Z'D'+\sum_{i=1}^r(m_i-2).
\end{equation}
If $Z'\ne0$, then $Z'(D'-Z'_{\rm red})\ge1$, by
connectedness and the attachment to the disjoint pole.
If $(Z')^2>0$, write $Z'=\sum b_i B_i$. Each
$K' B_i=Z' B_i$ is nonnegative. Therefore
\[
       (Z')^2+Z'D'=\sum_i(b_i+1)K'B_i+
                       Z'(D'-Z'_{\rm red})\ge3 .
\]
The first contraction would cost at least two, impossible.
Since $a\le4$, there is just one positive degree, as stated.
Hodge index on the other components and adjunction give
the finite ADE assertion.

It remains to exclude $Z'\ne0$ with $(Z')^2=0$.
Write $Z'=lF$ with $F$ primitive, dividing the coefficients
by their gcd. Then $F$ is nef, $F^2=K'F=0$, and
$\mathcal O_F((l+1)F)\simeq\omega_F$ since $K'=lF-Q$.
The pencil argument of Lemma~\ref{m04:lem:r12-no-one-section}
applies here with primitivity in place of degree one.
Indeed if $F=L+M$ with $LM\le0$, then $FL=0$, $L^2\ge0$
and $L$ is proportional to $F$. The integral boundary basis
and primitivity rule this out for a proper nonzero subcycle.
Thus $\omega_F$ is trivial by the residual section argument
there. The support still has tree incidence and rational
normalizations after the contractions, so its first integral
cohomology vanishes. The exponential sequence again gives
torsion-freeness of $\operatorname{Pic}(F)$.
It follows that $\mathcal O_F(F)$ is trivial and $|F|$ is
a free genus-one pencil. Its fibres are connected by primitivity
and Stein factorization. In particular
$h^0(Z')=l+1$. The dualizing sequence for $K'+Q=Z'$ gives
\[
       l+1=h^0(\omega_Q)=h^0(\mathcal O_Q)
          =\#\{\text{connected components of }Q\},
\]
since $\omega_Q$ is trivial. All these components are vertical.
Each is a cusp, a tangent pair or a concurrent triple. This
follows from $2p_a(C)-2+(Q-C)C=0$ on each member, tree
incidence and the simple singularities of the unchanged pole.

Let $H$ denote just the reduced horizontal part of $D'$ in
the following argument, and set $d=FH=FD'$. Then
\[
                   4\ge a=g+ld+\sum_i(m_i-2).
\]
We prove $d\ge3$ by examining a fibre $M$ containing poles.
No fibre other than $F$ has its full support in the boundary,
by the basis property. Every member of $M$ outside $Q$ has
negative square, hence by $K'=lF-Q$ and adjunction is a
$(-1)$-curve meeting $Q$ once, or a $(-2)$-curve disjoint
from $Q$. In particular each connected component of $Q$
in $M$ meets some $(-1)$-curve. No two such curves can be
linked outside $Q$, since the reduced path between them
with intermediate $(-2)$-curves would have nonnegative
square on a proper subset of the fibre. Thus $M$ contains
only one connected component of $Q$, denoted by $Q_0$.

At each $(-1)$-curve $X$ in $M$ there is at most one
neighbour outside $Q$, meeting it once. Indeed a double
intersection, or two distinct neighbours $Y_1,Y_2$ with
the subcycle $Y_1+2X+Y_2$, contradicts negative definiteness
on the proper subset. Its multiplicity $\mu_X$ in $M$
is at least two if such a neighbour exists, by $MX=0$.
Let $\epsilon_X$ be one when that neighbour is a boundary
member and zero otherwise. Positivity and the pushforward
coefficient bounds give
\[
         0<\Theta'X\le HX+\epsilon_X-1-
              \begin{cases}\beta_X& X\subset D',\\0& X\not\subset D'.\end{cases}
\]
Here the adjacent pole has coefficient at most $-1$.
In the first case $\beta_X=1$ since $X$ meets $Q$ and
the contractions avoid it. Thus an exterior $X$ uses
at least two units of horizontal degree $\mu_X HX$,
and a boundary $X$ at least three.

If there is a boundary $X$, then any other $(-1)$-curve
would give $d\ge5$. With only one such $X$, some exterior
member remains, so $X$ has a neighbour outside $Q$.
Consequently $\mu_X\ge2$ and $HX\ge2$. Equality throughout
is needed since $d\le4$. Its neighbour must be in $D'$
and has multiplicity one by $MX=0$. Being a $(-2)$-curve,
this neighbour then has no other fibre contacts, so there
is no exterior member after all.

All $X$ are therefore exterior, and $H$ must also meet
$Q_0$ to connect it to the boundary. Hence $d\ge3$ and
there is just one $X$. It follows from \eqref{m04:eq:r12-residue}
that $r=0$ and $l=1$. In particular we are back on $T$,
and there are exactly two connected poles in different
fibres.

\medskip
\noindent\emph{The contribution of either pole fibre.}
If $\epsilon_X=1$, the boundary neighbour belongs to a
vertical block outside $Q$ which must meet $H$. Thus
$d\ge2+1+1=4$, counting $X$, that block and $Q_0$.
Equality gives $\mu_X=2$, and the neighbour has multiplicity
one and no further fibre contacts as above. It meets $H$
once and contributes a weight-two tip, besides the final
fork of the singularity on $Q_0$. The cost is at least $3/4$.

Otherwise $HX\ge2$ and $d\le4$ force $\mu_X=1$. The fibre
has no other members outside $Q_0$. Write it as
$M=X+\sum_j\mu_j C_j$ and put $k_j=K C_j$. Then
\[
                \sum_j\mu_j k_j=1,\qquad
                \sum_j\mu_j HC_j\le2 .
\]
The first equality follows by intersecting with $K$.
For a smooth pole member $k_j\ge-1$. If $k_j=-1$,
then $0<\Theta C_j\le AC_j=k_j+HC_j$, so $HC_j\ge2$
and $\mu_j=1$. Consequently the sum of the positive $k_j$
is at most two. For $d=3$ there are no negative $k_j$ and
exactly one increase of one. In that case $H$ meets $Q_0$
transversely at a single smooth point.

We record the terminal estimates explicitly. A cusp gives
at least $7/8$ except when met at the cusp itself. There
the horizontal intersection limit of two forces a transverse
smooth branch, and the resulting $D_5$ gives at least
$1/4+3/8$. For a tangent pair away from a mixed triple,
the fork and the exceptional tip $[2]$ give $5/8$,
and the unmarked member supplies $[4+k_j]$. At a mixed
triple both tangents are met once. There is no negative
$k_j$, so their two tips $[4+k_j]$ give at least
$3/16+3/20$ in addition to the fork. At a concurrent
triple no horizontal branch passes through the triple point.
The two unmarked members supply weights $3+k_j$ with
sum at most eight, giving at least $3/8$ besides the fork.
Thus each pole fibre costs strictly more than $1/2$.
For $d=3$ the lower bounds in order of increasing number
of members are
\[
                   \frac78,\qquad \frac{31}{40},\qquad
                   \frac{11}{16}.
\]
The choices from the different fibres are disjoint. We
conclude $a\le3$, so $d=3$, $g=0$ and $a=3$.

\medskip
\noindent\emph{The full boundary fibre.}
Since $g=0$, the support of $F$ is a nodal tree of smooth
rational curves. Each has square $-2$ by adjunction, and
their positive kernel vector gives affine type $D$ or $E$.
A tip missed by $H$ contributes $1/2$. Two such tips exceed
the available budget of two after including the pole fibres.

Write $f=\# F_{\rm red}$ and $j=\#H$. Each horizontal
member meets $F_{\rm red}$ at just one transverse point,
by tree incidence and $g=0$. Each pole has square $-1$ by
the degree calculation above, so $K^2=-2$ and $\rho(T)=12$.
If exactly one tip is missed, $f+j\ge8$ since affine $D$
has at least five vertices and four tips, while affine $E$
has at least seven vertices and three tips.
Thus the two poles have at most four members altogether.
Their contributions sum to at least
$\min\{7/8+11/16,\,2(31/40)\}>3/2$, again impossible.

If every tip is met, the three units of horizontal degree
force three tips of multiplicity one and three sections,
hence affine $E_6$. Indeed the tip multiplicities for
affine $E_6,E_7,E_8$ are respectively $(1,1,1)$,
$(1,1,2)$ and $(1,2,3)$. The rank now forces both poles
to be irreducible and leaves no other boundary members.
At least one section misses both poles, since each has
one horizontal contact. That section is a tip meeting $F$
once, with canonical degree one and square $-3$. The cost
$2(7/8)+1/3$ exceeds two. This finishes the proof.
\end{proof}

\subsubsection{Exclusion of the big residue}
\label{m04:sec:r12-zero-big}

\begin{theorem}\label{m04:thm:r12-zero-big}
For $Q$ reduced with $ZQ=0$, the sequence of
Lemma~\ref{m04:lem:r12-zero-nef} contracts all of $Z$. In particular
$Q$ is connected, $Z^2=-r$ and
\[
             a=g+\sum_{i=1}^r(m_i-2),\qquad
             1\le r\le 3-g.
\]
\end{theorem}
\begin{proof}
Suppose instead that $Z$ is nef and big as in
Theorem~\ref{m04:thm:r12-zero}. Write
$R=Z_{\rm red}$ and $w=Z(D-R)$. We have
\[
        a=g+b+1+w,\qquad u=2b+1+w,\qquad
        g\le1,\qquad 1\le w\le3-g-b .
\]
The support $R$ is connected, since any part disjoint from
the part through $B$ would be an isotropic divisor
orthogonal to $Z$. By Hodge index, the pole support is
negative definite.

\medskip
\noindent\emph{A uniform estimate on each pole.}
Every connected pole $Q_0$ is of type II, III or IV, as
in the previous proof. Write $k_i=KC_i$ and $t_i=DC_i$
on its members. Then
\[
   AC_i=k_i+t_i,\qquad 0< v_0=AQ_0=
      \sum_i (k_i+t_i)\le v\le a+u\le10 .
\]
Indeed a negative $k_i$ on a smooth pole member forces
$C_i^2=-1$, hence $AC_i\ge\Theta C_i>0$. Otherwise
$k_i+t_i\ge0$, strictly at the contact. Each unmarked
member has $k_i\ge0$.

Each pole supplies more than $3/8$ to the fractional
inequality. For a cusp or a pair away from a mixed singularity
of the pole, the pole's own fork and exceptional $[2]$
already give $5/8$. At a cusp met by a positive branch,
the type is $D_5$ or $E_7$ and the fork and exceptional tip
give at least $1/2$. For a tangent pair met at its tangency,
the transverse positive branch gives $t_1=t_2=1$.
The two tangent tips have weights $4+k_i$ with sum at most
$6+v_0$. For a concurrent triple the contact is away from
the triple point and the two unmarked tips have weights
$3+k_i$ of sum at most $5+v_0$. In these last two cases
the adjusted cost including the fork is at least
$1/4+3/(6+v_0)>3/8$. The selected strings do not use any
positive component.

\medskip
\noindent\emph{Tips of the zero support.}
Call a tip of $R$ free if it misses $D-R$. In a nodal tree
of smooth members the free tips have weights two, except
that $B$ has weight three. We may count them individually.
Indeed $R$ cannot be a chain of smooth rational curves
with ordinary nodes, as such a chain is negative definite.
In particular a nodal rational $R$ has at least three tips.

If $g=1$, then $a=4$, $b=w=1$. A cusp or an ordinary
tangency in $D$ gives at least $5/8$ from the fork and
exceptional $[2]$, which is too much together with the
pole. Thus the unique defect is an ordinary triple.
It cannot straddle $R$ and $D-R$ since $w=1$. If outside
$R$, at least two of the tips of $R$ are free. If inside
$R$, the incidence tree with a vertex at the triple still
has at least three end components and at least two are free.
Count the fork of the triple. A free end meeting that
fork gives at least $1/4$ except for $B$, which gives
$3/16$. An end meeting only an ordinary node gives at
least $1/3$. Thus even the smaller total
$1/4+1/4+3/16$ exceeds the remaining allowance $1-3/8$.
This excludes $g=1$.

Henceforth $g=0$. If $b=2$ then $a=4$, $w=1$.
Two free tips and a pole again cost more than one.
We are left with $b=1$. We describe the short list of
possible trees $R$ before marking the attachments to $D-R$.
Let $C$ denote the Cartan matrix of $R-B$, $x$ the column
of its contacts with $B$, and $z$ the column of multiplicities
on it. Then
\[
          z=C^{-1}x,\qquad x^{\mathsf t}C^{-1}x=4 .
\]
Indeed $Z$ has intersection zero against the forest and
one against $B$ with $B^2=-3$. On each connected block,
$x$ is one coordinate column, and its contribution to the
last equality is a positive even integer by integrality of
$z$ and evenness of the Cartan lattice.

If there are two blocks, each contributes two. Neither can
be a chain attached at an end, since the corresponding
inverse diagonal is less than one. Thus each has at least
two tips after attachment and $B$ is not a tip.
For a single block the possible markings are as follows.
Number $D_n$ along a chain $1,\ldots,n-2$ ending at the
fork, with two short tips added there. Number $E_n$ along
$1,\ldots,n-1$ with the tip $n$ attached at $3$.
\[
\begin{array}{c|c|c|l}
 \text{block}&\text{mark}&\#\text{tips of }R&
                         \text{multiplicities on the block}\\\hline
 D_n,\ n\ge6 &4&4&(1,2,3,4,\ldots,4,2,2)\\
 E_7&5&4&(2,4,6,5,4,2,3)\\
 E_8&1&3&(4,7,10,8,6,4,2,5)
\end{array}
\]
To check completeness, no column of $A_n^{-1}$ is integral
by the entry at the first vertex. On $D_n$ the diagonal at
$i\le n-2$ is $i$ and the two remaining columns have
entry $1/2$ at the first vertex. For the exceptional diagrams,
the diagonals in the given numbering, obtained by deleting
one vertex and dividing by the full determinant, are
\[
\begin{array}{c|l}
 E_6&4/3,\ 10/3,\ 6,\ 10/3,\ 4/3,\ 2\\
 E_7&2,\ 6,\ 12,\ 15/2,\ 4,\ 3/2,\ 7/2\\
 E_8&4,\ 14,\ 30,\ 20,\ 12,\ 6,\ 2,\ 8 .
\end{array}
\]
The displayed columns can then be checked by multiplication.

If $w=2$, $a=4$. In every row there are at least two free
tips, since in the three-tip case the only unit is $B$.
This again costs too much. We have $w=1$, $a=3$, $u=4$,
and $v\le7$. In the $D_n$ row neither short tip can be
hit, since both have multiplicity two. Their common
determinant two at one fork contradicts unimodularity.
With two blocks or in the $E_7$ row the free tips supply
at least $3/2$, as in $E_7$ the only unit is $B$ itself.
In $E_8$ the attachment is likewise on $B$, and the two
free arms of lengths one and four give $1/2+4/5=13/10$.

\medskip
\noindent\emph{The unique neutral vertex.}
Since $13/10+2(3/8)>2$, there is just one pole.
The nodal tree $D-R$ is attached once to $R$. If it
has more than one vertex, every terminal vertex away
from $R$ has canonical degree $-Q C$ and square $-2+QC$.
It cannot meet $Q$, since otherwise it survives $\tau$, whereas
$AC=-1$ by adjunction and the single contact in $D$.
Hence it gives a further ordinary tip of weight two.
This is impossible since $13/10+1/2+3/8>2$.

Write $D-R=C_0$ for the resulting single curve.
Then $ZC_0=1$, $C_0^2=-3+QC_0$ and $AC_0=0$.
Thus $QC_0=1$, since a larger value forces
$\Theta C_0>0$. All pole members now have $k_i\ge0$.
The pole cost is strictly greater than $1/2$. Indeed
only the concurrent triple needs checking, and its two
free weights have sum at most $5+v\le12$. Equality in the
lower bound $1/4+3/12$ would require equal weights,
contradicting coprimality. Hence only $E_8$ can remain.

Put $L=\det G_Q$ and $J=\det G_{Q-e}$ for the negative
pole matrix and its minor at the contact $e$. The negative
matrix on $R$ has determinant $-1$ and inverse diagonal
$-1$ at $B$, by the unimodular $E_8$ block and the
displayed norm four. Expanding the full determinant at
$C_0$ therefore gives
\[
                          1=3L-J .
\]
Write $\nu=-Q^2=\sum k_i\ge1$. For a cusp the right
side is $3\nu-1$. For a pair $L\ge2\nu$ and
$J\le2+\nu$. For a triple, writing the two free increases
as $x,y$, we have $L\ge3\nu+2xy$ and
$J=3+2x+2y+xy$. In every case $3L-J>1$.
This excludes the big residue.

Thus $Z'=0$. The contraction formula gives $Z^2=-r$ and
$h^0(Z)=1$, since each step adds only a fixed exceptional
curve. The dualizing sequence and triviality of $\omega_Q$
give connectedness of $Q$. Formula~\eqref{m04:eq:r12-residue}
and $m_1\ge4$ give the stated bound.
\end{proof}

\subsection{Eliminating disjoint reduced poles}
\label{m04:sec:disjoint}
\begin{theorem}\label{m04:thm:disjoint}
If $Q$ is reduced, then $ZQ>0$.
\end{theorem}
\begin{proof}
Suppose otherwise. Use Theorem~\ref{m04:thm:r12-zero-big}.
Write $s=DQ$, $m=\#Q$ and let $X$ be the first curve contracted.
In particular $X^2=-1$ and $(D-X)X=m_1\ge4$.
We have
\[
 u=a-g-r,\qquad v=2a-g-r-h_0,\qquad
 G=g+s,\qquad p_a(Q)=1 .
\]
The connected pole has a cusp, a tangent pair or a concurrent
triple, as in Section~\ref{m04:sec:r12-zero}. Its contribution
is at least
\begin{equation}\label{m04:eq:pcost}
      \min\{1/2,\,1/4+3/(6+v)\}.
\end{equation}
For clarity, even without negative definiteness a smooth
member of negative canonical degree must survive $\tau$,
so $k_i+t_i>0$ with $k_i=KQ_i$, $t_i=DQ_i$.
At the common pole singularity a cusp gives at least $1/2$
and a tangent pair gives $5/8$ unless the contact is at
that tangency. In the latter case $t_1=t_2=1$, $k_i\ge0$,
and the two free weights are $4+k_i$. In the triple case
the two free weights sum to at most $5+v$, since the marked
member has $k_i+t_i\ge1$. This gives \eqref{m04:eq:pcost} by
the adjusted inverse entries. We count no positive component
in this estimate. A defect intrinsic to $D$ cannot occur at
the singularity of $Q$ since the total multiplicity would
be at least four.

\medskip
\noindent\emph{The bound when $a=4$.}
Here $v\le7$. After the pole contribution at most $27/52$
is left. In the incidence tree of $D$ an end means an
original component with just one attachment point to the
other components. At most one end can meet $Q$. Indeed if two
did, their common point could have at most two branches
in $D$, forcing $D$ to consist of those two components,
which would leave no place for $X$. Call the other ends free.

All coefficients of $Z$ are at most $2^{r-1}\le4$.
Indeed in the reverse sequence a new coefficient is one
plus the sum of coefficients through the centre, and the
exceptional locus has simple normal crossings. For three
blowups the maximal value four can occur only once.
If $g=0$, there are at least four ends, by the four or more
branches at $X$. Every free end has weight at most six.
For a component of $Z$ this follows from the blowup count
(a weight-one tip is impossible by positivity of $\Theta$),
and for any other end from $K=Z-Q$ and adjunction.
Three free ends of weight six would be attached to the
same component of coefficient four, violating coprimality.
Thus their total is at least $2/6+1/5>27/52$.

Suppose $g>0$. Then $g\le2$ and $r\le2$.
Any defect of $D$ costs at least $1/4$ from its own fork.
A cusp or smooth tangency away from $Q$ costs at least
$5/8$, as does an odd $D$ singularity. An $E_7$ internal
to $D$ is excluded by $g\le2$. Thus all free ends are
smooth, and the only possible nonnodal points on $X$
are ordinary triples or a $D_6$ triple with one tangent pair.
If $X$ is not on a $D_6$, there are at least four ends since
each node accounts for one unit of $m_1$ and each ordinary
triple for two, with distinct outgoing subtrees.
If $X$ is on a $D_6$, there are at least three ends and
$g=2$, $r=1$.

Each free end gives at least $1/8$ on the embedded resolution.
Here are details for this estimate. At a simple node its weight
is at most four. At an ordinary triple the original weight of
a nonexceptional end is $2+ZB$ for that end $B$, with
$ZB\le3$ from the two possible exceptional neighbours of
coefficients at most one and two. One blowup adds one.
For $D_6$ the sole coefficient is one and the contact with
$X$ is at most two, with at most two blowups on the end.
An end in $Z$ itself has starting weight at most two.
These weights are at least two on the resolution, and an
incident tip of weight at most six gives at least $3/24$.
Thus three free ends and one fork suffice. In the $D_6$
case with only two free ends, at most one can have weight six.
In fact only the other tangent branch can have contact two
with $X$, and when $X$ is transverse it has at least four
outgoing ends. Even the bound $1/4+1/8+3/20>27/52$
now suffices. This excludes $a=4$.

\medskip
\noindent\emph{The bound when $a=3$.}
Here the pole supplies at least $1/2$. If $r=2$ then
$g=0$ and $(m_1,m_2)=(4,3)$. The two curves must be
adjacent since otherwise the second would originally have
been a $(-1)$-curve of valence three. The older curve is
a weight-two tip meeting $X$, since its valence after the
first contraction is three and the other three branches
at $X$ all meet its image. The coefficient on $X$ is two.
Of the remaining three branches at least two are free of
the pole. Neither can be a singleton of weight four beside
the weight-two tip. A longer branch supplies strictly more
than $1/2$, either from two tips or from a string starting
at weight two of length at least two. Including the first
tip, this exceeds the available $3/2$.

Hence $r=1$, $Z=X$. A nodal branch at $X$ free of the pole
and of defects is either a single weight-three tip, or gives
at least $3/5$. Indeed in a chain of length $j$ the weights
from its tip are $[2^{j-1},3]$ with contribution
$(2j-1)/(2j+1)$, and a branching tree has at least two
weight-two tips. At most one free singleton can occur.
For $g=0$ we have $m_1=5$ and at least four free branches,
already too much.

Let $g=1$, $m_1=4$. If the defect is away from $X$, there
are four ordinary branches. When the defect lies in the
branch meeting the pole, three other branches give at least
$1/3+2(3/5)>3/2$. Otherwise two ordinary free branches
give $1/3+3/5$ and the branch containing the defect gives
at least $5/8$. This is immediate for a cusp or a tangency.
At a triple, take the fork and a tip in each of the two
outgoing subtrees, each contributing at least $1/4$.
If the defect is a tangency on $X$, its fork and exceptional
string give $5/8$. Either both ordinary branches are free
or the other tangent branch is free of the pole. In the
latter case a bare tangent child has resolved weight six,
impossible beside the exceptional weight two at the fork.
An extension supplies at least $6/11$, from the adjusted
string $[2,6]$, from a longer string obtained by prepending
twos, or from two ordinary tips. There is still an ordinary
free branch. Even $5/8+6/11+1/3>3/2$. Only an ordinary triple on $X$ remains.

\medskip
\noindent\emph{The two four-branch cases.}
For $a=2$, Theorem~\ref{m04:thm:r12-zero-big} gives $g=0$,
$r=1$ and $m_1=4$. The other outstanding case has $a=3$,
$g=1$ and a triple on $X$. In both $Z=X$, $u=1$,
$v=a+1-h_0$, and the number of vertices of $D$ is
\[
             12+a-h_0-s-m.
\]
Here $0\le h_0\le a$, $s\ge1$ and $1\le m\le3$.
We give the small determinant check explicitly. Take every
rooted tree of this size with four children at $X$.
When $a=3$, add one edge between two children to represent
the triple. The weights on the other positive vertices $Y$
are $2+XY-QY$. The attachment to the pole lies away from
$X$. Either one pair meets in $s$, one pole component
meets two adjacent positive components in $1,s-1$ in either
order, or both tangent pole components meet one positive
component simply at their common point. This list follows
from the single attachment, multiplicity at most three
and the simple singularities. Use all integers
\[
     \sum k_i=v-s,\qquad k_i\ge\min(0,1-t_i)
\]
for a reducible pole. For a single cusp just use $k_1=v-s$.
The pole weights are $2+k_i$ on smooth members, $k_1$ on
a cusp. Thus every entry is specified.

The accompanying \texttt{disjoint.py} performs precisely this
recursion by taking unordered partitions at each vertex and
testing the determinant of the full negative matrix for $-1$.
The surviving records, with permutations allowed, are
\[
\begin{array}{c|c|c|c|c}
a&h_0&s&m&\text{count}\\\hline
2&0&2&3&4\\
3&0&1&1&2\\
3&0&3&2&6\\
3&1&1&1&6
\end{array}
\]
In the first row the arms have lengths $1,2,2,3$.
The pole meets the first vertex of one length-two arm in
a simple tangency. The three free arms, the remaining tip,
the mixed tangency and the pole triple give
\[
        1/3+3/5+5/7+1/2+5/8+1/4>3 .
\]
In the two cusp rows the contact is at a smooth point of
the pole. There is a free ordinary singleton, a free
singleton on the triple and a further free weight-two tip
on a longer branch. Thus
$7/8+1/4+1/3+3/16+1/2>2$.
In the pair row the contact of order three is between
smooth branches away from the pole tangency. There is again
a free ordinary singleton and a free weight-two tip.
Already $5/8+5/8+1/4+1/3+1/2>2$.
All four rows violate the logarithmic inequality.
\end{proof}

\subsection{Scope and remaining cases}
\begin{corollary}
In the retained model assume $Q$ reduced. Then $ZQ>0$,
$a\ge g+3$ and $g\le1$.
\end{corollary}
\begin{proof}
For positive contact, Theorem~\ref{m04:thm:r12-gap} reduces
equality at $g+2$ to two rows, ruled out by
Proposition~\ref{m04:prop:r12-contact-E8} and
Theorem~\ref{m04:thm:r12-ruling}. Theorem~\ref{m04:thm:disjoint}
excludes disjoint support.
\end{proof}

In particular at $a=2$ the pole divisor must be nonreduced. Higher multiplicities in the pole
divisor require the correction term in \eqref{m04:eq:r12-contact}.
The possibilities $a=2,3,4$ have not been excluded in general.
No conclusion about rank difference one is drawn here.
The parameter $a$ is the dimension of a space of sections
on $T$, not a covering degree or the degree of a horizontal
component on a different model.

\subsubsection*{Verification and status}
The supplied verifier reconstructs the incidence data and
checks the 26 integral witnesses independently of their
discovery. The six named records and their contraction
matrices are printed for comparison with the tables.
Additional scripts check the disjoint-pole determinant step
and explicit polynomial identities.
The scripts do not verify the geometric hypotheses or the
arguments about linear systems, elliptic pencils or surface
contractions. This is a research manuscript with a
computer-assisted finite step, without external peer review
or a formal proof.

\section{Canonical zeros and the marked quintic}\label{app:m05}
This appendix incorporates the proof text of \cite{Zeros}. Numerical record identifiers retain their original meanings.
\subsection{Hypotheses and statement}
All surfaces are over $\mathbb C$. The Negativity Conjecture
in \cite[Conjecture~1.1]{PalkaPelka} asks for
$\kappa(K_X+B/2)=-\infty$ on a log smooth completion of a
smooth $\mathbb Q$-acyclic surface. Our setting imposes
additional hypotheses. In particular no reduction of the
full conjecture to this model is asserted.

\subsubsection{The common input}
We retain the separated polar model of
\cite[Sections 1--3]{M34} and its cited inputs.
Here $S$ is a smooth affine rational integral homology plane
of log general type, $\eta$ a rational two-form which is
regular and nowhere zero on $S$. The rank difference $r$ is
zero, meaning that the number of components of the full boundary
on $W$ equals $\rho(W)$. We use projective birational morphisms
\[
               W\xrightarrow{h}T\xrightarrow{\tau}Y_0,
               \qquad f:W\longrightarrow\overline V .
\]
The following specifies the input used throughout.
\begin{itemize}
\item $W,T$ are smooth rational completions with boundary
supported over the complement of $S$. On $W$ the reduced
boundary is a simple normal crossings (SNC) rational tree.
All the morphisms are isomorphisms over the given open set.
The boundary classes form an integral Picard basis on each
smooth completion used here, by relative homology and
duality, or by the blowup formula for the Picard group.
The incidence graph with separate vertices for multiple-branch
points is a tree and all component normalizations are rational.
Indeed the first Betti number of the boundary remains zero
under contractions of connected subtrees.
\item $T$ is the minimal resolution of the normal klt ample
model $Y_0$, with boundary $\Delta=\sum\Delta_i$.
The pair $(T,\Delta/2)$ is klt, so that its nonnodal plane
curve singularities are simple. Set $K=\operatorname{div}\eta$
on each model. With $L$ ample and $\mathbb Q$-Cartier,
we use equalities of actual divisors
\[
 \Theta=2K_T+\sum_i\beta_i\Delta_i=\tau^* L,\qquad
 P=h^*\Theta=H-N=2K_W+B^{\rm cr}.
\]
All $\beta_i$ lie in $(0,1]$ and equal one on components
surviving $\tau$. Every coefficient of $B^{\rm cr}$ is at most
one. Both $P$ and $H$ are nef and big. Every curve on which
either has degree zero lies in the boundary.
\item $H,N$ are effective, nonzero and disjoint in support,
$H$ has connected support, and $f$ is the contraction defined
by the semiample $H$ with normal target. On the chosen
separated model the zero components of $P$ consist of one
$(-1)$-bridge for each connected negative block and possible
$(-2)$-chains attached to the bridges. Each bridge meets
the positive support and its negative block once each.
We retain the canonical choice of the separated model, pole
persistence under negative minimization, and the contraction
and exceptional Riemann--Roch hypotheses of the cited work.
\end{itemize}

\subsubsection{Inputs used under generation}
The global generator condition is
\[
             \eta\text{ generates }\omega_{\overline V}
             \text{ at every point of }\overline V .
             \tag{G}
\]
We use the preceding work under its full hypotheses. In
particular, under (G) we use its bridge lemmas, positive and
negative minimizations, strict adjoint bound, and genus
reduction. For transparency, the conclusions needed as inputs
in the first part are the following.
\begin{enumerate}
\item On the common smooth model $Z$ the boundary consists of
a connected positive support $D$, the reduced negative cycle
$Q$, the unchanged $(-1)$-bridge $R$ and an optional chain
of $\ell$ smooth $(-2)$-curves attached only to $R$.
The supports $D,Q$ are disjoint. The bridge meets $D$ at a
smooth transverse point on $u$ and $Q$ similarly on $e$.
We have $K_Z=-Q$, with $Q$ anti-nef on its support, and
$(Z,D/2)$ is klt. The common refinement and crepant bound
above are retained.
\item The pushed-down polar divisor $\widehat H-N_0$ is nef
and strictly positive on every curve outside the boundary.
The positive part $\widehat H$ is nef and big, is supported on
$D$ with coefficients in $(0,1]$, and has coefficient one at $u$.
The negative part $N_0\ge Q$ has support $Q$ and coefficient
one at $e$. We have $\widehat H Y>\nu$ for every effective
integral cycle $Y$ on $D$ with $p_a(Y)>0$.
\item With $g=p_a(D)$ and $\nu=-Q^2$, the previous bounds give
\[
             (g,\nu)\in\{(2,2),(3,2),(3,3)\}.
\]
The reduced $Q$ is a rational cusp, a tangent pair or a
concurrent triple. For $g=2$ we also use the pruned core
proposition \cite[Proposition~25]{M34}, including
its proof that the core has no separating node and that
its dualizing sheaf is generated. The earlier source package
is supplied with this manuscript.
\end{enumerate}
These inputs are deliberately stated so the new elimination
can be checked independently of how the polar model was obtained.

\subsubsection{Statement and use of the sign assumption}
The second condition is
\[
                  \operatorname{div}_{Y_0}\eta\le0 .
                  \tag{S}
\]
It concerns a specified divisor on $Y_0$. Condition (G) concerns
the separate contraction $\overline V$. The first part will use
(G). Starting in Section~\ref{m05:sec:r11-sign} we drop (G)
and will examine (S).
\begin{theorem}\label{m05:thm:r11-main}
Under the retained input package neither \textup{(G)} nor
\textup{(S)} can hold. In particular there are surviving
boundary curves $C_+,C_-$ on $Y_0$ with
\[
   \operatorname{ord}_{C_+}\eta\ge1,\qquad
   \operatorname{ord}_{C_-}\eta\le-1 .
\]
The respective coefficients of $L$ are at least three and
at most minus one.
\end{theorem}
The proof is completed in Theorem~\ref{m05:thm:r11-result}.
The genus $g$ in the first part and the genus $g_T$ in the
second part refer to different models. Neither denotes the
genus of a general fibre in the separate cyclic-cover problem.
\subsection{Lowering the coefficients of the exceptional forks}
\label{m05:sec:r11-three}
We work on the polar model under the global canonical-generator
hypothesis. We use the notation $Z,D,Q,R,A,\ell$ and the embedded
resolution $(X,B)$ of the preceding genus-bounds manuscript.
We recall the input in the case needed here. The reduced boundary
on $Z$ is $D+Q+R+A$, where $Q$ is now reduced by the earlier
exclusion. It has $m$ components, $K_Z=-Q$ and $-Q^2=\nu$.
On the positive side $d=\#D$, $g=p_a(D)$ and $u$ is the component
met by $R$. The negative component met by $R$ is $e$.
We have $D\cdot u\ge0$, $d+m+\ell=9+\nu$ and
\[
 1=(L-(\ell+1)J)b+(\ell+1)Lc,\qquad b>0,
\]
where $L,J$ are the determinants of the negative intersection
matrices of $Q,Q-e$, and $-b,c$ those of $D,D-u$, respectively.
In particular $\gcd(L,J)=1$. The boundary is unimodular both
before and after embedded resolution. Two terminal chains on
the same fork therefore have coprime determinants by the
modular kernel argument of the preceding manuscript.

A fork selected below is the final exceptional $(-1)$-curve
at a nonnodal simple plane curve singularity. It meets three
other components, and all these selected forks are disjoint.
The chains we use are terminal strings, also allowing an initial
segment starting at the tip, as in the preceding logarithmic
inequality. They have weights at least two. Choose them pairwise
disjoint, disjoint as components from the selected forks, and
contract them as in that inequality. For a chain $T$ ordered
from the tip, put
\[
  M_T=-(T_i\cdot T_j),\quad p_T=\det M_T,\quad
  I_T=(M_T^{-1})_{11},\quad I_T'=(M_T^{-1})_{rr},
   \qquad r=\#T .
\]
Set
\[
      \alpha(T)=I_T-\frac1{2p_T}+\frac{I_T'}4 .
\]

\begin{lemma}[A simultaneous fractional inequality]\label{m05:lem:r11-alpha}
When $Q$ is reduced, any selection above satisfies
\[
  \frac{\#\{\text{selected forks}\}}4+
  \sum_{T\ {\rm incident}}\alpha(T)+
  \sum_{T\ {\rm other}}I_T\le 5-g .
\]
Incident means that the chain meets a selected fork.
\end{lemma}
\begin{proof}
Let $(X',B')$ be the contraction, and put $P'=K_{X'}+B'$.
We have $(P')^2=g-2+\sum I_T$ by the earlier log calculation.
For a selected fork with image $C$ one has
\[
        P'C=1-\sum_{T\to C}\frac1{p_T},
       \qquad C^2=-1+\sum_{T\to C} I_T'.
\]
Indeed the corner entry of the inverse chain matrix is $1/p_T$.
The images of distinct selected forks remain disjoint, since
a contracted chain meets the rest in a single point.

Decrease the coefficients of these images by $t=1/2$.
The pair stays log canonical and its log divisor stays big.
As in the preceding fractional-fork argument, on a common
boundary refinement of the separated model and $X$ the log
divisor is the sum of half the big polar class and a boundary
divisor with every coefficient at least $1/2$. This follows
from the crepant coefficient upper bound one and persists
under boundary blowups. Subtracting $t$ times the strict
transforms in question leaves a big divisor, which pushes
forward to the required one.

We use the orbifold inequality and vanishing for coefficient-one
branches \cite[Theorems~0.1 and 7.6]{Langer}.
At a point obtained by contracting $T$ incident to $C$, the
local orbifold Euler number after this change is $t/p_T$.
Here are details concerning the marked germ. In the
Hirzebruch--Jung description of the cyclic quotient, orient the
coordinates to write the quotient as $1/p(1,a)$, $p=p_T$,
$0<a<p$, with $C$ meeting the end adjacent to the coordinate
ray $(0,1)$. The adjacent resolution ray is $(1/p,a/p)$.
The chart there has coordinates $s=x^p,w=y/x^a$, the monomials
dual to these two rays, and contains the end curve away from
its next exceptional neighbour. For a single exceptional
component choose the coordinates so its intersection with
$C$ is in this chart. Transversality gives $w=\phi(s)$, so
the lifted germ $y=x^a\phi(x^p)$ is smooth. The finite-map
formula and smooth local formula of Langer
\cite[Lemma~7.1 and Theorem~8.3]{Langer}
give the stated number. Each of the other boundary crossings
on $C$ has contribution zero, since its other component has
coefficient one. The smooth part away from the three marked
points contributes $-t$. Consequently the new orbifold Euler
number is $1-t\sum_C P'C$. The orbifold inequality gives
\[
         g-2+\sum I_T+\sum_C\big(tP'C+t^2C^2\big)\le3.
\]
Substituting the two intersection formulas proves the claim.
\end{proof}

For an isolated weight $a$ the adjusted contribution is
$\alpha([a])=3/(4a)$. Prepending a weight two strictly increases
$\alpha$. Indeed the determinant increases, the first entry
changes from $I$ to $1/(2-I)>I$, and the last entry increases
by the Schur complement. We shall use
\[
 \begin{array}{c|rrrrrr}
 T &[2,2]&[2,2,2]&[2,3]&[3,2]&[4,2]&[3,2,2]\\ \hline
 \alpha(T)&2/3&13/16&3/5&9/20&5/14&15/28 .
 \end{array}
\]

\begin{theorem}\label{m05:thm:r11-no-three}
In the retained polar model with the global canonical generator
one has $p_a(D)=\nu=2$.
\end{theorem}

\begin{proof}
The preceding genus and negative-degree bounds leave the
possibilities $(2,2)$, $(3,2)$ and $(3,3)$. Assume $g=3$.
Select the final exceptional forks of all nonnodal points
on both sides. By Lemma~\ref{m05:lem:r11-alpha} the total
contribution is at most two.

\medskip
\noindent\emph{Negative side.}
Write $k_i=-QQ_i$ and $k_e=\nu-x-y$, where $x\ge y$ are
the other increases, appending zeros if necessary. For the
cusp, tangent pair and concurrent triple the respective
negative contributions are
\[
        \frac78,\qquad
        \frac58+\frac{3}{4(4+x)},\qquad
        \frac14+\frac3{4(3+x)}+\frac3{4(3+y)}.
\]
The cusp has the tips $[2],[3]$, the pair has $[2],[4+x]$,
and the triple has $[3+x],[3+y]$.
For the pair $L=2\nu+k_ex$, $J=2+x$.
For the triple $J=(2+x)(2+y)-1$ and
$L=(2+k_e)J-6-x-y$. For the cusp $(L,J)=(\nu,1)$.
The following table lists the coprime possibilities. The
number $U$ is two minus the displayed negative contribution,
so it bounds the positive contribution together with the
zero chain contribution $\ell/(\ell+1)$.
\[
\begin{array}{cc|c|rr|c|c}
 \nu&m&(k_e,x,y)&L&J&d+\ell&U\\\hline
 2&1&(2,0,0)&2&1&10&9/8\\
 2&2&(1,1,0)&5&3&9&49/40\\
 2&3&(1,1,0)&8&5&8&21/16\\
 2&3&(0,2,0)&6&7&8&27/20\\
 3&1&(3,0,0)&3&1&11&9/8\\
 3&2&(2,1,0)&8&3&10&49/40\\
 3&2&(0,3,0)&6&5&10&71/56\\
 3&3&(2,1,0)&13&5&9&21/16\\
 3&3&(1,2,0)&13&7&9&27/20\\
 3&3&(0,2,1)&13&11&9&113/80
\end{array}
\]
In particular $U\le113/80$.

\medskip
\noindent\emph{Terminal defects.}
Root the incidence tree at $u$ with the bridge incoming.
All original component normalizations are rational and the
first Betti number vanishes. The defect of a singularity with
$r$ branches is $\delta-r+1$, and the sum of the defects is
three. By the simple singularity restriction the following
table covers all positive defects of size at most three.
At a last defect, all further attachments on the outgoing
branches are ordinary nodal trees. None of these trees may
split. Otherwise a deepest splitting provides two ordinary
terminal strings of weights two, of lengths at least one
and two in some order by coprimality. Together with one
selected fork this costs at least
$1/2+2/3+1/4=17/12>113/80$.

An outgoing branch is bare if it has no further components.
The following lower bounds include the $1/4$ for the fork.
\[
\begin{array}{c|c|l}
 \text{defect}&\text{type}&\text{last contribution at least}\\\hline
 1&A_2&7/8\\
  &A_3&1/4+3/8+4/7\\
  &D_4&1/4+1/4+3/5\\ \hline
 2&A_4&1/4+3/8+3/5\\
  &A_5&1/4+2/3+3/20\\
  &D_5&1/4+3/8+1/3\\
  &D_6&1/4+3/16+9/20\\ \hline
 3&A_6&1/4+3/8+3/4\\
  &A_7&1/4+13/16+1/8\\
  &D_7&1/4+3/8+1/3\\
  &D_8&1/4+3/20+15/28\\
  &E_6&1/4+3/16+2/3\\
  &E_7&1/4+1/4+5/14
\end{array}
\]
We explain the entries to keep track of the direction of
every chain. At $A_{2j}$ the chains are $[2]$ and
$[2^{j-1},3]$ as in the previous embedded calculation.
At $A_{2j-1}$ the exceptional chain is $[2^{j-1}]$ and
the outgoing smooth branch has weight $j+2$. An extension
prepends a string of twos. For $A_3$ the bare child is
impossible by the common determinant factor of $[2]$ and
$[4]$. At $D_{2j+3}$ the exceptional $[2]$ excludes a bare
cusp child of even weight $2j+4$. A smooth transverse child
supplies at least the single initial tip $[3]$ before the
intervening exceptional curve, or an ordinary tip if extended.

At $D_{2j+2}$ the transverse child supplies $[3,2^{j-1}]$
and a tangent child $[j+2]$, with extensions prepending
twos. Two bare tangent children are impossible by equal
determinants. When $j=1$ at least one of the equal children must
be extended. For $j=2,3$, the first extended tangent costs
$4/7,5/9$, respectively, exceeding the bare transverse costs
$9/20,15/28$. At $E_6$ the chains are $[4],[2,2]$.
At $E_7$ the exceptional $[3]$ rules out a bare cusp $[6]$.
An extended cusp costs at least $\alpha([2,6])=6/11$.
A smooth child supplies $[4,2]$ before any extension.

The minimum for a last defect is $6/7$. Thus $\ell\le1$.
If $\ell=1$ the positive allowance is at most $73/80$.
Among size-three last defects only $E_7$ with a bare smooth
child can fit. An earlier defect would cost at least $1/4$
in addition to a last defect, and is impossible. There is
no room for an ordinary side direction costing at least $1/2$.
Since $D\cdot u\ge0$, the root cannot start with a single
ordinary node. The defect is therefore incident to $u$,
and $d=2$, contrary to $d+\ell\ge8$. This proves
$\ell=0$, so $8\le d\le11$.

\medskip
\noindent\emph{More than one defect.}
Two different last defects exceed the allowance. Thus the
defects follow a single path, possibly with ordinary nodes
between them and possibly on the same connecting component.
At an earlier two-branch defect the fork and the exceptional
chain cost at least $1/4+3/8$. At an earlier triple the
free child costs at least $1/4$ for $D_4$ and $3/16$ for
$D_6$ besides the fork. A unibranch defect is always last.
Consequently three defects are impossible, as are any extra
ordinary side directions when two defects occur. The first
defect must again be incident to $u$.

If the first defect has size one, the second costs at least
$71/80$ from the $D_6$ row. The first must be $D_4$ with a
bare child, leaving at most $73/80$. Thus the second must
be $D_6$ with a tangent parent and both children bare.
If the first has size two, the last costs at least $7/8$.
The first must then be $D_6$ with a bare tangent child,
and only $A_2$ fits at the end. Indeed a free transverse
child at $D_6$ already costs $9/20$ and an extended tangent
child costs at least $4/7$.

For clarity let $n$ be the number of ordinary nodes between
the carriers of the two points. Start at the last defect
with determinants $b_0,c_0$ rooted at its parent, and add
$n$ ordinary edges towards the first defect. The chain
recurrence gives
\[
 b_n=b_0+n(b_0+c_0),\qquad c_n=c_0-n(b_0+c_0).
\]
For $D_6$ with tangent parent $(b_0,c_0)=(8,3)$, and for
$A_2$ the pair is $(0,1)$. To add the first triple with
tangency $j=1$ or $2$, let $x$ be its two-vertex minor
after deleting the carrier pointing towards the last
defect. Thus $x=3$ or $4-j^2$. Expansion at that carrier
gives
\[
              b=x b_n+(2x+2(j+2)(j-1))c_n,
\]
since the basic triple with three diagonal entries two
has determinant $-2(j+2)(j-1)$. For $D_4$ followed by
$D_6$ this is $42-33n$ with $n=d-5\ge3$. For $D_6$
followed by $A_2$ it is $xn+(2x+8)(1-n)$ with
$n=d-3\ge5$. Both contradict $b>0$.

\medskip
\noindent\emph{One defect.}
An extra purely nodal direction, originating at a component
on the incoming side of the defect, costs at least $1/2$.
Only $E_7$ with bare smooth child could allow it. In that
case it is a single ordinary tip, since $6/7+2/3>113/80$.
If $u$ is the cusp parent this gives at most three components.
Otherwise the tip must be attached to $u$ because $D\cdot u\ge0$.
Let $n$ count ordinary edges from $u$ to the cusp parent.
The pair for $E_7$ is $(9,2)$, so the chain recurrence gives
\[
            b=9+11(n+1),\qquad c=-2(11n-2).
\]
The cost $6/7+1/2$ fits only the last negative row, with
$d=9$, $n=d-3=6$, $(L,J)=(13,11)$. Then $2b+13c<0$,
impossible.

Without such a side direction, the sole defect is incident
to $u$. The unibranch cases cannot account for $d\ge8$.
At $A_7,D_7,E_7$ we must have an extension by $r=d-2\ge6$
ordinary nodes beyond the outgoing branch. At $A_7$ the fork,
the exceptional chain and an ordinary tip already cost
$1/4+13/16+1/2$. At $D_7$ one can take the first $r$ twos
alone, giving at least $1/4+3/8+6/7$. At $E_7$ a smooth
extension costs at least $\alpha([2^6,4,2])=1$ besides
the fork and $[3]$. A cusp extension gives
\[
         \tfrac12+\alpha([2^r,6])\ \ge\
         \begin{cases}
          1/2+43/48 & r=6,\\
          1/2+75/82 & r\ge7 .
         \end{cases}
\]
For $r=6$ the negative table has $d=8$ and $U\le27/20$.
For $r\ge7$ even $113/80$ is exceeded.

Only $D_8$ remains. Here the two extensions have combined
length $r=d-3\ge5$. They cannot both be nonempty, since one
has length at least three and the other at least one. This
costs at least $1/4+27/34+5/9$ using the tangent chains
$[2^3,5]$ and $[2,5]$ as lower bounds, also valid for the
transverse chains $[2^3,3,2,2]$ and $[2,3,2,2]$.
With a tangent parent and a bare transverse child the cost
is at least $1/4+15/28+22/25$. With a tangent parent and
a bare tangent child the cost is at least
$1/4+3/20+55/54=383/270$. Both exceed $113/80$.

Thus the parent is transverse. For one bare tangent and
the other extended by $r$ nodes one obtains
\[
                b=20+23r,\qquad c=-5-7r
\]
by the same two-term determinant recurrence. The cost is
at least $1/4+3/20+22/25=32/25$, so only the five rows with
$m=3$ need consideration. For $\nu=2$ one has $r=5$, and
$(L-J)b+Lc$ is $85$ or $-375$ in the order of the table.
For $\nu=3$ one has $r=6$, and the same expression is
$653,337,-295$. None is one. This excludes the last
possibility and proves the theorem.
\end{proof}

\subsection{The genus-two core and its adjoint pencil}
\label{m05:sec:r11-core}

Retain the separated rank-zero model with the global generator
and let $g=\nu=2$. Write $C=D_0$ for the core in the double-plane
proposition of the preceding paper. Thus $C^2=2$, the system
$|C|$ is free and $\omega_C$ is generated by its two sections.
The deleted components of $D$ form ordinary nodal trees of smooth
rational $(-2)$-curves, each meeting $C$ at one transverse point.
There is at least one such tree. We call the vertex adjacent to
$C$ in each of these trees its first vertex.

\begin{lemma}\label{m05:lem:r11-root}
The component $u$ of $D$ meeting the bridge belongs to $C$.
\end{lemma}
\begin{proof}
We recall the determinant notation
\[
 b=-\det G_D,\quad c=\det G_{D-u},\qquad
 L=\det G_Q,\quad J=\det G_{Q-e},
\]
where $G$ denotes the negative intersection matrix and $e$
is the vertex of $Q$ meeting $R$. The bridge determinant gives
\[
              1=(L-(\ell+1)J)b+(\ell+1)Lc .
\]
In the positive definite form $G_Q$ the vector with every
entry one has norm squared two since $Q$ is reduced.
Cauchy--Schwarz against the dual of $e$ gives $J/L\ge1/2$.

Suppose $u$ is outside $C$. The double-plane proposition gives
$\ell=0$ and $u$ meets a member $v$ of $C$ directly. The block
of $D-u$ containing $C$ has one positive direction. All the
remaining blocks are negative definite for the intersection
pairing. These facts follow from Hodge index, since $C^2>0$
and the boundary classes are independent. Thus $c=-w<0$.
Let $x_v$ be the diagonal entry at $v$ in the inverse
intersection matrix of the first block. The divisor dual
to $v$ pairs to one with $C$, so $x_v\le1/2$ by Hodge index.
Write $s$ for the sum of the inverse negative intersection
diagonals at the neighbors of $u$ in the remaining blocks.
There is at least one such neighbor, since $u$ has coefficient
one in $\widehat H$, so $D\cdot u\ge\widehat H\cdot u\ge0$.
Each relevant diagonal is at least $1/2$ by Cauchy--Schwarz,
using the square $-2$ of the neighbor.
The Schur complement at $u$ now gives
\[
                 b/w=2+x_v-s\le2 .
\]
But $1=(L-J)b-Lw$ forces $L>J$ and
$b/w>L/(L-J)\ge2$, a contradiction.
\end{proof}

\begin{lemma}\label{m05:lem:r11-no-exterior}
No irreducible curve outside the boundary with $C\cdot E=0$
can have $Q\cdot E>0$.
\end{lemma}
\begin{proof}
Such a curve would have negative square by Hodge index.
Adjunction with $K_Z=-Q$ forces $E^2=-1$, $Q\cdot E=1$
and $p_a(E)=0$. It is disjoint from all deleted vertices
other than first vertices. Indeed if $J_0$ is a deleted
vertex not meeting $C$ and $EJ_0\ge1$, then
\[
                   (Q+2E+J_0)^2\ge0,
       \qquad       C(Q+2E+J_0)=0 ,
\]
contrary to Hodge index.

Consider any first vertex $B$. The vectors $E+Q/2$ and
$B-C/2$ are orthogonal to $C$ and have squares $-1/2$
and $-5/2$. Their intersection is $EB$. Thus $EB\le\sqrt5/2<2$.
For two distinct first vertices $B_1,B_2$, use instead the
vector $B_1+B_2-C$ of square $-6$ to obtain
$E(B_1+B_2)\le\sqrt3<2$. Since all these intersections are
nonnegative integers, their sum is at most one. We conclude
\[
           \widehat H E\le DE\le1\le N_0 E ,
\]
contrary to strict positivity of the polar class outside
the boundary.
\end{proof}

\begin{theorem}\label{m05:thm:r11-ruling}
The adjoint $|K_Z+C|=|C-Q|$ is a free pencil of rational
curves on $Z$. The reduced negative cycle $Q$ has total degree
two over its base, and $R$ is vertical.
\end{theorem}
\begin{proof}
Put $P_0=C-Q$. Then $P_0^2=0$. Rationality and the adjunction
sequence identify its sections with $H^0(C,\omega_C)$.
In particular it has two sections and no base point on $C$.
A fixed part $T>0$ would be disjoint from $C$, hence would
have $T^2<0$. On any component $E$ of $T$ we have
$P_0 E=-QE\ge0$. For exterior components this follows from
Lemma~\ref{m05:lem:r11-no-exterior}. For boundary components it
follows from anti-nefness of $Q$ on its support and disjointness
from the other $C$-orthogonal components, since $R$ meets $C$
by Lemma~\ref{m05:lem:r11-root}. Thus the moving part has
$(P_0-T)^2<0$, impossible. With no fixed components there are
no base points because $P_0^2=0$. A general member is smooth.
It is also connected, since in the Stein factorization the
intermediate base is rational, and any pullback of degree
greater than one from that base would have more than two
sections. Finally $K_ZP_0=-2$, $QP_0=2$ and $RP_0=0$ give
all the stated properties.
\end{proof}

\subsection{Compressing the genus-two boundary to its core}
\label{m05:sec:r11-classify}

The following reduction uses the small number of defects and
the fractional inequality of Lemma~\ref{m05:lem:r11-alpha}.
We give the determinant identities and the finite arithmetic
certificate separately so that the geometric completeness
of the reduction can be checked independently.

\begin{proposition}\label{m05:prop:r11-list}
Use the notation of Theorem~\ref{m05:thm:r11-ruling}.
Write $Q=e+f+h$ in the case of a concurrent triple and put
$k_i=-Q\cdot Q_i$, with $R$ attached to $e$.
The only possibilities are the following four markings.
All tails mentioned below consist of ordinary nodal
$(-2)$-curves. In each description the listed components
and tails exhaust $D$.
\begin{enumerate}
\item $Q$ is a concurrent triple with $(k_e,k_f,k_h)=(0,2,0)$
and $\ell=0$. Either
\begin{enumerate}
\item $C=u+B$ with a single $A_5$ contact between two smooth
members, and a tail of length six attached to $B$, or
\item $C=u+B$ with $u$ cuspidal and the smooth $B$ transverse
to its cusp, giving $D_5$. There is one tip on $u$.
The complement of $u$ and this tip is $E_6$, with $B$ at
the end of a length-two arm.
\end{enumerate}
\item $Q$ is a concurrent triple with $(k_e,k_f,k_h)=(1,1,0)$.
Either
\begin{enumerate}
\item $\ell=2$ and $C$ has a single $D_6$ point, consisting of
two smooth tangent components of contact two and a transverse
component. The root $u$ is one of the tangent pair and carries
the only tail, of length three, or
\item $\ell=0$ and $C$ consists of five smooth components at
two ordinary triples sharing a central component $X$. The root
$u$ belongs to the first outer pair. There is a tail of length
two at $X$ and a tail of length one at one member of the opposite
outer pair.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The negative side.}
Let $m$ be the number of components of $Q$. For each reduced
negative type the following table gives $L,J$ and the contribution
$\beta$ of the selected negative fork and its incident strings to
Lemma~\ref{m05:lem:r11-alpha}. Denote the two alternatives for the triple
by $\mathrm{IV}_1$ and $\mathrm{IV}_0$ according to $k_e$.
\[
\begin{array}{c|c|c|c|c|c}
 Q&(k_i)&L&J&\text{strings}&\beta\\\hline
 \mathrm{II}&2&2&1 &[2],[3]&7/8\\
 \mathrm{III}&1,1&5&3 &[2],[5]&31/40\\
 \mathrm{IV}_1&1,1,0&8&5 &[4],[3]&11/16\\
 \mathrm{IV}_0&0,2,0&6&7 &[5],[3]&13/20
\end{array}
\]
Indeed $\sum k_i=2$, and for the pair or the triple the
diagonals of $G_Q$ are $2+k_i$, with off-diagonal entries
$-2$ or $-1$, respectively. The other markings give
$\gcd(L,J)>1$. The unmarked members in type III pass through
two resolution centres, and in IV through one. For a single
weight $a$ the adjusted contribution is $3/(4a)$.
We take the independent zero-chain contribution $\ell/(\ell+1)$.

\medskip
\noindent\emph{The positive core.}
The pruned $C$ has no separating ordinary node by the
double-plane proposition. Its rational tree incidence implies
that it has no ordinary node at all. Every nonnodal point
contributes its delta invariant minus the number of branches
plus one to the genus. Thus the possibilities are a single point
of defect two, or two points of defect one. In the latter case
they share a single component since there is no ordinary node.
The simple singularities of defect two are $A_4,A_5,D_5,D_6$
and those of defect one are $A_2,A_3,D_4$.
This gives ten core types.

The next table specifies the component numbers $0,\dots,N-1$ by
their contacts. A symbol $ij:m$ means one contact of intersection
$m$, and $(ijk)$ means a triple whose three contacts are one.
For $D_6$ the entry $12:2$ replaces the contact within that triple.
All genera are zero except for the displayed $p_0=p_a(C_0)$.
The column $\gamma$ includes $1/4$ for each nonnodal point
together with the adjusted contributions from the exceptional
strings alone. The last column lists subsets of vertices
that must each receive a tail somewhere on that subset.
\[
\begin{array}{c|c|c|l|c|l}
 \text{type}&N&p_0&\text{contacts}&\gamma&\text{required subsets}\\\hline
 A_4&1&2&-&49/40&-\\
 A_2+A_2&1&2&-&7/4&-\\
 A_5&2&0&01:3&11/12&-\\
 D_5&2&1&01:2&5/8&\{0\}\\
 A_2+A_3&2&1&01:2&3/2&\{0\}\\
 D_6&3&0&(012),12:2&1/4&\{1,2\}\\
 A_2+D_4&3&1&(012)&9/8&\{0\}\\
 A_3+A_3&3&0&01:2,02:2&5/4&\{0,1\},\{0,2\}\\
 A_3+D_4&4&0&(012),03:2&7/8&\{0,1,2\},\{0,3\}\\
 D_4+D_4&5&0&(012),(034)&1/2&\{0,1,2\},\{0,3,4\}
\end{array}
\]
For example the $A_4$ strings $[2],[2,3]$ give $3/8,3/5$,
the $A_2$ strings $[2],[3]$ give $3/8,1/4$, and $A_5$
has $[2,2]$ giving $2/3$. Both $A_3$ and $D_5$ have an
exceptional $[2]$ giving $3/8$. For each listed subset the
reduced sum $F$ of its components has genus one, $F^2=0$,
$F\cdot C_i=0$ on its own members and $F\cdot C=2$.
The strict adjoint inequality of the retained model gives
$2<\widehat H F\le DF$, proving the tail requirement.

Call an outer member of a singularity bare if it belongs to
only that singularity, is smooth, is not $u$ and carries no
tail. Such a component gives an additional contribution
$\delta_i$ as follows.
\begin{itemize}
\item For $A_5$ use $3/20$ from $[5]$, and for the smooth
branch of $D_5$ use the lower bound $1/4$ from its weight
three. At $D_4$ use $1/4$ from $[3]$.
\item At $D_6$ a bare tangent member gives $3/16$ from
$[4]$, and a bare transverse member gives $9/20$ from
$[3,2]$, including the first exceptional curve.
\item A bare outer member at $A_3$ is impossible. Its $[4]$
and the exceptional $[2]$ meet the same fork and violate
coprimality.
\end{itemize}
All strings counted here are disjoint. When a bare member
in type $D_5$ is separated from the final fork by the first
exceptional curve, using its single tip alone gives $1/3$,
so the weaker $1/4$ remains valid.

\medskip
\noindent\emph{Ordinary tails.}
Let $r=11-m-N-\ell\ge1$ count deleted components. For each
outgoing ordinary tip use its full terminal string of length
$a\ge1$ up to the first branch of the deleted tree, stopping
also before reaching any member of $C$. Its contribution is
$a/(a+1)$ since the original member of $C$ is retained.
If $a_j$ are the resulting lengths then
\begin{equation}\label{m05:eq:r11-cost}
 \sum_j\frac{a_j}{a_j+1}+\sum_{\rm bare}\delta_i
 \ \le\ 3-\beta-\gamma-\frac{\ell}{\ell+1}.
\end{equation}
The right side is at most $21/10$. There are at most three
ordinary tips. Indeed four or more would require exactly four
lengths one, since $3/2+2/3>21/10$. Any branching within a
deleted tree would then give two equal terminal determinants
at a last branch. Thus the four tips would have to occur
directly on four distinct members of $C$, but $N\ge4$ implies
$\gamma\ge1/2$, leaving less than two.

There is no internal vertex with three outgoing children.
Otherwise all three child strings must be simple, of lengths
with pairwise coprime successors, so the ordered lengths are
at least $1,2,4$. With the branch itself this gives $r\ge8$,
hence $N\le2$, and their total cost is at least
$1/2+2/3+4/5$. For $N\le2$ the budget is at most
$3-13/20-5/8$, too small.

Consequently we need just the following six expressions for
the forest, allowing the separate trees to be attached to
the same or different vertices of $C$.
\[
\begin{array}{lll}
 a,&a+b,&a+b+c,\\
 t(a,b),&t(a,b)+c,&t(a,h(b,c)).
\end{array}
\]
A letter denotes a string of positive length. In $t(a,b)$ the
stem of length $t$ includes the vertex where the two arms
begin. The sum of all letters in each expression is $r$.
These expressions describe the possibilities even if some of
their intersection matrices are singular.

\medskip
\noindent\emph{The compressed determinant calculation.}
For a tree let $(p,q)$ denote the determinant and first-vertex
cofactor of its negative intersection matrix. A group of trees
meeting one vertex has
\[
      P=\prod_j p_j,\qquad T=\sum_j q_j\prod_{k\ne j}p_k .
\]
For an empty group $(P,T)=(1,0)$. Adding a stem of length $t$
above such a group gives the new pair
\[
           (p,q)=((t+1)P-tT,\ tP-(t-1)T).
\]
This follows from the first step $(2P-T,P)$ and the ordinary
string determinant recurrence. Let $(P_i,T_i)$ be the group
pair at vertex $i$ of $C$, and form the $N$ by $N$ matrix
\[
      M_{ij}=P_i(G_C)_{ij}-\delta_{ij}T_i .
\]
Here $\delta_{ij}$ is the Kronecker delta, and the diagonal
of $G_C$ is $2-2p_a(C_i)$. If the root is vertex $u$, then
\[
                 b=-\det M,\qquad c=P_u\det M_{\widehat u}.
\]
Indeed Schur complementation gives these formulas for nonsingular
tails, and the resulting polynomial identities hold in all
cases by allowing the tail diagonals to vary.

The finite substitution is included explicitly in
\texttt{r11\_core\_cert.py}. We give the exact instructions to
reproduce it. For each row of each of the two tables let
$0\le\ell\le10-m-N$ and $s=\ell+1$. Substitute all
positive compositions of $r$ into the six expressions above.
Attach their separate summands to indices in $\{0,\ldots,N-1\}$
and choose $u$ in this same set by Lemma~\ref{m05:lem:r11-root}.
Require the indicated subsets to receive tails and use
\eqref{m05:eq:r11-cost} and the bare exclusions. Retain just
\[
                 b>0,\qquad (L-sJ)b+sLc=1 .
\]
Up to permutations preserving the core matrix the entire
output consists of the five rows below. Empty positions
mean no tail, and the entries are ordered from vertex zero.
\[
\begin{array}{c|c|c|r|r|c|l}
 C&Q&\ell&b&c&u&\text{ordinary attachments}\\\hline
 A_5&\mathrm{IV}_0&0&47&8&0&(-,6)\\
 D_5&\mathrm{IV}_0&0&35&6&0&(1,2(1,2))\\
 D_6&\mathrm{IV}_0&0&179&30&1&(2,1+2,-)\\
 D_6&\mathrm{IV}_1&2&41&12&1&(-,3,-)\\
 D_4+D_4&\mathrm{IV}_1&0&123&-46&1&(2,-,-,-,1)
\end{array}
\]
For instance the first row has $P_1=7$, $T_1=6$, so
$b=63-2(14-6)=47$ and $c=14-6=8$.

In the third row the transverse component of $D_6$ has an
ordinary chain of length two and is not $u$. The two ordinary
members, that component and the first exceptional curve
therefore form one terminal string $[2,2,3,2]$ incident to
the final fork. Its determinant is eleven and its two diagonal
inverse entries are $8/11$ and $7/11$, so its adjusted cost
is $37/44$. Replacing the former contribution $2/3$ gives
\[
        \frac{701}{240}-\frac23+\frac{37}{44}>3 .
\]
Here $701/240$ is the previous total of $13/20+1/4+3/16$
and the three ordinary contributions $2/3,1/2,2/3$.
Lemma~\ref{m05:lem:r11-alpha} excludes this row, proving the list.
\end{proof}

\subsection{The concurrent negative triple with a horizontal bridge end}
\label{m05:sec:r11-ive}

Use the rational ruling of Theorem~\ref{m05:thm:r11-ruling}, with
fibre class $P_0=C-Q$. Degrees and verticality in this section
refer to this ruling. Write $T=D-C$ for the deleted forest.
Its first vertices are sections, and the other vertices are
vertical. We first record a consequence of strict polar
positivity.

\begin{lemma}\label{m05:lem:r11-exit}
Let $V$ be a vertical component of $C$. If a curve $E$
in its fibre meets $V$ and is outside the boundary, then
\[
           E^2=-1,\qquad CE=QE=1,\qquad TE\ge1 .
\]
\end{lemma}
\begin{proof}
A component of a reducible fibre has negative square.
Here $QE=CE\ge EV\ge1$ by the fibre relation. Adjunction
with $K_Z=-Q$ yields $E^2=-1$, $QE=1$ and $p_a(E)=0$.
The strict positivity outside the boundary gives
\[
     0<(\widehat H-N_0)E\le (D-Q)E=TE .
\]
As $T$ is integral, the last assertion follows.
\end{proof}

We will also use that the reduced support of a fibre in this
ruling is a simple normal crossings tree. Indeed any reducible
fibre has a $(-1)$-curve by adjunction, since the full fibre
has canonical degree $-2$ and each component has negative
square. Successive vertical contractions reduce to a smooth
ruling. An irreducible fibre there is reduced by the section,
and smooth by arithmetic genus zero. Reversing the point
blowups gives the assertion.

\begin{theorem}\label{m05:thm:r11-ive}
Neither of the remaining positive configurations with
$Q=e+f+h$ a concurrent triple and
$(-Qe,-Qf,-Qh)=(1,1,0)$ can occur.
\end{theorem}
\begin{proof}
Here $e,f$ are sections and $h$ is vertical.

\medskip
\noindent\emph{Two ordinary triples.}
The core $C$ consists of a central component $X$ and two
pairs of outer components. Each pair meets $X$ at a single
ordinary triple point. Let $V,W$ denote the pair on the
side opposite to $u$. Thus $X$ has degree two while $V,W$
are vertical. The deleted forest consists of a chain of
length two on $X$ and an isolated vertex on one member
of $V,W$. Denote the first vertices by $B_1,B_2$,
respectively.

The two vertical curves $V,W$ lie in one fibre. They have
multiplicity one there, since $X$ meets both and has degree
two. Both have square $-2$, so each has exactly one other
neighbour in that fibre, of multiplicity one. These neighbours
are distinct by the tree property. They are exterior to the
boundary, as the remaining boundary contacts on $V,W$ are
with $X$ and the section $B_2$. Lemma~\ref{m05:lem:r11-exit}
makes both neighbours $(-1)$-curves. Each is already met
by a multiplicity-one component, so has no further neighbour.
The whole fibre is the reduced chain of four components.
In particular the nonfirst vertex of the deleted chain on
$X$ lies in a different fibre. Section $B_2$ already meets
the pair $V,W$. Thus only $B_1$ is available to meet the
two exterior ends. It cannot meet both, contradicting
Lemma~\ref{m05:lem:r11-exit}.

\medskip
\noindent\emph{The single $D_6$ point.}
Here $C$ consists of two smooth tangent branches, one of them
$u$, and a transverse member $V$. The two tangent members
are sections, $V$ is vertical, and the deleted forest is a
single chain of length three on $u$, with first vertex $B$.
The multiplicity of $V$ in its fibre is one by the section
$u$. Since $V^2=-2$, its other fibre contacts have total
multiplicity two. Every neighbour in this fibre is exterior
to the boundary, hence is a $(-1)$-curve as in
Lemma~\ref{m05:lem:r11-exit}.

If there are two distinct neighbours then both are of
multiplicity one. The full fibre is again determined, with
these two ends and the middle component $V$. Only $B$ among
the deleted vertices could meet it, and it cannot meet both ends.

Otherwise there is a single neighbour $E$ of multiplicity
two. Neither of the sections $e,f$ can meet $E$. Thus
$QE=1$ forces $Eh=1$. The component $h$ has multiplicity
one by its intersection with $e$, and has square $-2$.
The fibre is exactly $V+2E+h$, since these components
already have intersection zero with their indicated sum.
The two vertical deleted vertices do not belong to this fibre,
and the section $B$ cannot meet the multiplicity-two component
$E$. This again contradicts $TE\ge1$.
\end{proof}

\subsection{Two divisor classes on a surface of degree one}
\label{m05:sec:r11-iv0}

\begin{theorem}\label{m05:thm:r11-iv0}
The remaining $A_5$ and $D_5$ configurations with a
concurrent negative triple and vertical bridge end are impossible.
\end{theorem}
\begin{proof}
In these two configurations $\ell=0$. Label the concurrent
negative components $e,h,f$ so that $e$ meets $R$ and
\[
   e^2=h^2=-2,\qquad f^2=-4,\qquad -Qf=2 .
\]
The coefficient of $e$ in $N_0$ is one. Since $N_0e\le0$ and
$N_0\ge Q$, both other coefficients are one as well.
Thus $N_0=Q$.

Contract $R$, then $e$, then $h$, obtaining a smooth rational
surface $\rho:Z\to U$. Indeed $R$ has square $-1$, and $e$
and $h$ successively acquire square $-1$, remaining smooth
since the previous intersection number is one. Under the
first contraction $u$ gains one in square and meets $e$ once.
Under the second it gains one again and meets $h$ once.
It gains one more under the last contraction. No other positive
component passes through these centres. In the final surface
write $A$ for the image of $f$ and keep the positive vertex
names. The canonical divisor formula and the intersection
formula for contractions give
\[
      A\sim-K_U,\qquad A^2=1,\qquad
      Au=3,\qquad u^2=2p_a(u)+1 .
\]
For example $Au=3$ also follows from adjunction since the
genus of $u$ is unchanged. All seven vertices $B_i$ of
$D-u$ are disjoint from $A$. The class $A$ is nef, being an
irreducible curve of positive square.

Put $P=\rho_*(\widehat H-Q)$. It is nef, since its intersection
with an irreducible curve is the intersection of the original
nef class with the effective total transform. This intersection
is strictly positive for every curve outside the image boundary,
since its strict transform is exterior. We have
\[
       P=u+\sum_{i=1}^7\beta_i B_i-A,\qquad
       0<\beta_i\le1,\qquad PA=2 .
\]
In particular an effective divisor $E$ with $AE=1$ must have
$PE>0$. If $PE=0$, each component would have to be in the image
boundary. It cannot contain $A$ by $PA=2$ or $u$ by $Au=3$
and nefness of $A$. The other components all have $A$-degree
zero.

We produce a class contradicting this observation without
having to locate any exceptional curve. In the $A_5$ case
number the chain $B_1,\dots,B_7$ from the member tangent
to $u$. Then $uB_1=3$ and the other contacts vanish.
In the $D_5$ case $B_1$ is transverse to the cusp of $u$,
$B_7$ is the single tip on $u$, and the edges of the
six-vertex block are
\[
                       12,\quad23,\quad34,\quad35,\quad56 .
\]
Here $uB_1=2,\ uB_7=1$. The other contacts vanish.
All $B_i$ have square $-2$.

For each row define the integral class
\[
            E=a u+\sum_i m_iB_i-(3a-1)A .
\]
The two choices are
\[
\begin{array}{c|r|r|c|c}
  &p_a(u)&a&(m_1,m_2,m_3,m_4,m_5,m_6,m_7)&3a-1\\ \hline
 A_5&0&3&(7,6,5,4,3,2,1)&8\\
 D_5&1&2&(4,5,6,3,4,2,1)&5
\end{array}
\]
In both rows $AE=1$, $uE=0$, $B_iE=\delta_{1i}$.
Indeed for $G=-(B_i B_j)$ and $v=(uB_i)$ the coefficients
solve $Gm=av-{\bf e}_1$ and
$a(2p_a(u)+1)+v^{\mathsf t}m=3(3a-1)$.
Consequently
\[
              E^2=m_1-(3a-1)=-1,\qquad
              PE=\beta_1-1\le0 .
\]
Riemann--Roch gives $\chi(\mathcal O_U(E))=1$ and
$A(K_U-E)=-2$ excludes effectivity of $K_U-E$.
Thus $E$ has an effective representative, contradicting
the strict positivity just proved.
\end{proof}

\begin{corollary}\label{m05:cor:r11-generator-eliminated}
In the retained separated rank-difference-zero polar model the
descended two-form cannot generate $\omega_{\overline V}$ at
every point of $\overline V$.
\end{corollary}
\begin{proof}
Under the generator condition the preceding genus bounds
and Theorem~\ref{m05:thm:r11-no-three} force $g=\nu=2$ with
$Q$ reduced. The classification above and
Theorems~\ref{m05:thm:r11-ive} and~\ref{m05:thm:r11-iv0}
exclude all remaining configurations.
\end{proof}

\subsubsection{An independent ruling proof for the vertical bridge end}
We give a second proof of Theorem~\ref{m05:thm:r11-iv0}.
Use the ruling with fibre class $P_0=C-Q$, and put $T=D-C$.
For \emph{every} exterior vertical component $E$,
\[
                  0<(\widehat H-N_0)E\le (D-Q)E=TE .
\]
A component of a reducible fibre outside $Q$ has square
$-1$ or $-2$ by adjunction, with $QE=CE=1$ in the first case
and $QE=CE=0$ in the second. Recall that $e,h$ are vertical,
$f$ is a bisection, and $\ell=0$.

\medskip
\noindent\emph{The $D_5$ case.}
Here $C=u+V$ with $u$ cuspidal and $V$ smooth, $uV=2$.
Thus $u$ is a bisection and $V$ a vertical component of
multiplicity one. There is a single tip $B$ on $u$ and a
deleted tree on $V$ with first vertex $B'$. Both $B,B'$ are
sections. The rest of the latter tree is connected and vertical.
It lies in a different fibre from $V$, since $B'$ meets
both $V$ and this tree. All fibre neighbours of $V$ are
exterior, so each must meet $T$, hence $B$ since $B'$ already
meets $V$. Their multiplicities sum to two by $V^2=-2$,
contradicting the degree one of $B$.

\medskip
\noindent\emph{The $A_5$ case.}
Here $C=u+v$ with $uv=3$ and both $u,v$ sections.
The deleted chain on $v$ consists of a section $B$ followed
by five vertical curves $W_1,\dots,W_5$.
The fibre $M$ containing $R,e,h$ has multiplicity one
along each of them, by the section $u$ and the bisection
$f$. Since $R^2=-1$ and $e^2=h^2=-2$, there is one
additional neighbour $E$ of $h$, of multiplicity one.
It is exterior with $QE\ge1$, so $E^2=-1$.
Thus $M=R+e+h+E$, as the indicated sum has intersection
zero with each member and the fibre is connected.

The $W_i$ lie in another fibre $N$. Any further reducible
fibre would be entirely exterior, so every component
would have to meet the section $B$, an impossibility.
Now $\rho(Z)=12$ since $K_Z^2=-2$. Reduction to a smooth
ruling of rank two therefore contracts ten curves.
The fibre $M$ accounts for three contractions, so $N$
has eight components, five $W_i$ and three exterior ones.
Each exterior member must meet some $W_i$ since $B$ already
meets $W_1$.

Every $(-1)$-component of $N$ meets $C$ once and hence
has multiplicity one, since $C$ consists of two sections.
As $K_Z N=-2$ there are exactly two such components.
Starting at either, there is a unique neighbour of
multiplicity one. At each successive $(-2)$-component
the same intersection equation forces exactly one new
neighbour of multiplicity one. Thus $N$ is a reduced chain.
Its five consecutive $W_i$ can meet at most two exterior
components, which gives the contradiction.

\subsection{A test on the minimal resolution of the ample model}
\label{m05:sec:r11-sign}
Here we return to the retained separated rank-zero model
\emph{without} assuming that the descended form generates
$\omega_{\overline V}$. Denote the latter property by (G).
All curves and numerical invariants in this section, unless
otherwise indicated, are on $T$, the minimal resolution of $Y_0$.
In particular the letter $D$ in this section denotes the
positive support on $T$. The boundary is $\Delta$ and
$K=\operatorname{div}_T\eta$. Write
\[
 A=2K+\Delta,\qquad h_0=h^0(T,3K+\Delta),\qquad
 \gamma=-AK.
\]

\begin{lemma}\label{m05:lem:r11-tlog}
Let $(X,B)$ be the embedded SNC resolution of $(T,\Delta)$
with reduced total boundary. Then
\[
 A^2=2h_0+\gamma-2,\qquad
 (K_X+B)^2=h_0+\gamma-2,\qquad h_0+\gamma+I\le5
\]
for any disjoint terminal strings as above. More generally,
$I$ here can be replaced by the entire left-hand side of
Lemma~\ref{m05:lem:r11-alpha} for the chosen strings and forks
over $\Delta$. In particular, if $\Delta$ has a nonnodal
singular point then $h_0+\gamma\le4$.
\end{lemma}
\begin{proof}
Recall $\Theta=2K+\sum\beta_i\Delta_i=\tau^*L$.
On a connected exceptional block put $G=-(E_iE_j)$,
$b_i=-E_i^2-2$, $v_i=E_i(\Delta-\sum E_j)$ and
$c_i=1-\beta_i$. The mixed-contact lemma in the preceding
manuscript gives
\[
 c^{\mathsf T}Gc=2-\sum v_i-\sum b_i-c^{\mathsf T}(v+2b).
\]
Thus a block containing a fractional coefficient has
$\sum v_i=1$ and $b=0$. In particular $K\Theta=KA$.
The fractional support is SNC, and
$\lceil\Theta\rceil=A$. Kawamata--Viehweg vanishing and
Riemann--Roch give the first formula.

As in the logarithmic inequality of the preceding manuscript,
all centres have multiplicity two or three in the successive
reduced total boundaries. The number of triple centres is
$p_a(\Delta)$ since the final boundary is a rational SNC tree.
Consequently
\[
 (K_X+B)^2=(K+\Delta)^2-p_a(\Delta)
           =\tfrac12 A(K+\Delta)-1=h_0+\gamma-2 .
\]
Contracting the indicated terminal strings and using the same
orbifold inequality gives the third assertion. The calculation
of Lemma~\ref{m05:lem:r11-alpha} applies verbatim with
$(K_X+B)^2$ as just computed. Indeed bigness follows already
from $2(K_X+B)=p^*\Theta+F$, for $p:X\to T$, where the
crepant coefficient bound gives $F\ge B$. The bound persists
at each blowup since at most three coefficients, counted
with multiplicity, are added and two is subtracted.
For the last assertion take one fork and no strings, giving
$h_0+\gamma+1/4\le5$.
\end{proof}

Assume henceforth in this section the sign condition
\[
                 \operatorname{div}_{Y_0}\eta\le0 .
                 \tag{S}
\]
Then $K=-Q$ with $Q>0$. Indeed, on the minimal resolution
$K_T-\tau^*K_{Y_0}$ is exceptional and relatively nef, hence
nonpositive by negative definiteness. The pullback term is
also nonpositive under (S), and $K$ cannot be zero by
rationality. This is the anticanonical criterion used in the
preceding manuscript. Write $Q=\sum q_iQ_i$ and
$D=\Delta-Q_{\rm red}$.
Here $\gamma=\Theta Q>0$ since $\tau_*Q\ne0$. Indeed if
$\tau_*Q=0$ then the descended form generates the reflexive
canonical sheaf of $Y_0$, and the nef big class $\Theta$ has
pushforward equal to the reduced boundary. In this case positivity
of the coefficients on the surviving components forces positivity
on every exceptional block by the equations for the inverse
negative intersection matrix, contrary to pole persistence.

\begin{lemma}\label{m05:lem:r11-heavy}
If (G) fails under (S), then $Q$ is nonreduced, its support is
a smooth rational SNC tree, and $D$ meets $Q_{\rm red}$ at a
single point through which a component of multiplicity at least
two passes. Both $D$ and $Q_{\rm red}$ are connected.
\end{lemma}
\begin{proof}
Connectedness of $Q$ follows from
$H^0(\mathcal O_Q)=\mathbb C$ by rationality and $K=-Q$.
For $0<Y<Q$, the dualizing sheaf
$\omega_Y=\mathcal O_Y(-(Q-Y))$ injects in $\mathcal O_Q$
as the kernel of restriction to $Q-Y$. Hence $H^1(\mathcal O_Y)=0$.
This gives the SNC assertion for nonreduced $Q$, by taking
$Y=Q_{\rm red}$ and using the genus formula.
The image of the connected positive support on $W$ is $D$, since
an exceptional component with positive pullback coefficient
can only lie above a point on $D$. The incidence graph of
components and multiple-branch points of $\Delta$ is a tree,
by contraction from the SNC tree, and each branch at a point
lies on a different component. Thus the two connected supports
meet at a unique point.

Suppose all pole branches at this point have order one.
Every branch there has integral crepant coefficient one on
$T$, by the mixed-contact lemma. Track only centres through
which both signs pass. At each such stage the possible pairs
of polar weight and canonical order are
\[
                       (1,0),\quad(-1,-1),\quad(0,0).
\]
Indeed the weights add with multiplicity and the canonical
orders add with multiplicity plus one. A mixed double centre
produces $(0,0)$, and the three possibilities at a mixed
triple centre give exactly the listed pairs.
A centre without both signs cannot produce a later mixed centre
above it, or a bridge meeting both signs. Thus every bridge has
order zero. Every positive component surviving the morphism
defined by $H$ survives on $Y_0$ and has order zero by (S).
These divisors together with the open surface exhaust codimension
one on $\overline V$. Reflexivity proves (G).
\end{proof}

In the situation of Lemma~\ref{m05:lem:r11-heavy}, put
\[
 m=\#Q_{\rm red},\quad d=\#D,\quad
 v_i=\#\{j\sim i\},\quad k_i=KQ_i=-2-Q_i^2,
\]
\[
 t_i=DQ_i,\quad w=\sum q_it_i,\quad \nu=\sum q_i k_i .
\]
Thus $w\ge2$. Adjunction, Noether's formula and
Lemma~\ref{m05:lem:r11-tlog} give
\begin{align}
 \sum_{j\sim i}q_j&=2q_i+k_i(q_i-1),&
 d&=10+\nu-m,\label{m05:eq:r11-qT}\\
 \gamma&=\sum(2q_i-1)k_i+w,&
 g_T:=p_a(D)&=1+h_0+2\gamma-\nu-\sum t_i .\label{m05:eq:r11-gT}
\end{align}
For the last identity expand $D=A+2Q-Q_{\rm red}$, using
$Q_{\rm red}^2=-2-\sum k_i$. A unit vertex is a leaf
next to a vertex of multiplicity two, since two unit neighbours
would propagate a path of units with no end.

\begin{theorem}\label{m05:thm:r11-T-min}
Under (S), if every pole component on $T$ has nonnegative
canonical degree, then (G) holds.
\end{theorem}
\begin{proof}
Assume failure. We have $k_i\ge0$.
Equation~\eqref{m05:eq:r11-gT} gives $g_T\ge1+\gamma>0$,
so $\Delta$ has a nonnodal point and $h_0+\gamma\le4$.
Since $w\ge2$, any $k_i>0$ occurs at a unit vertex.
Thus the Cartan matrix of the unweighted pole tree has
positive kernel vector $q$ by \eqref{m05:eq:r11-qT}.
The tree is affine $D$ or $E$. Its multiplicities are primitive, since
the boundary is an integral basis of the N\'eron--Severi group,
and the canonical class of this rational surface of Picard
number at least three pairs to $-1$ with a $(-1)$-curve.

We must have $\nu\ge1$. Otherwise $\gamma=w$ and the negative
intersection matrix of the pole support has kernel $q$.
If just one component of $D$ meets $Q$, the pairings of the
primitive vector $Q$ with the entire boundary would have gcd
$w>1$, impossible. If two components of $D$ meet $Q$,
there is only one pole branch at the contact, of multiplicity
at least two, again dividing all these pairings.
Hence $3\le\gamma\le4$. In particular $w\le3$, so $D$ has
one smooth branch at the contact, either transverse to one
pole or transverse to two poles of orders one and two.

For clarity we give the terminal estimates used below.
Root $D$ at the contact. Every component away from the
root has square $2p_a(C)-2$ by adjunction. The terminal
estimates from the positive singularities in the preceding
manuscript apply unchanged, since they only use outgoing
branches. For any $g_T>0$ one gets $I_D\ge1/2$.
Indeed a unibranch defect, a nonnodal $A$ or an odd $D$
already gives this. With just even $D$ and $E_7$ defects,
take a furthest one. An outgoing nodal extension gives a
weight-two tip. For $D_{2j+2}$ two bare tangent children have
equal determinant and are excluded by unimodularity. Otherwise
the transverse child with the intermediate string and the
tangent child give
\[
                   \frac{j}{2j+1}+\frac1{j+2}>\frac12.
\]
For $E_7$ the weight-three exceptional tip and a child of
weight at most six suffice. In genus five one can in fact take
$I_D>4/7$. A nonnodal $A$ with two branches or odd $D$
gives a weight-two tip and a further tip of weight at most
twelve by the resolution strings (the cusp child of
$D_{2j+3}$ has weight $2j+4$, with $j+1\le5$).
Unibranch points give at least $11/15$.
With only even $D$ and $E_7$, two or more defects give at
least three outgoing tips, each of weight at most six, and
in the presence of $E_7$ one has weight three. In the absence
of $E_7$ the furthest even $D$ gives either the displayed
bound with $j\le4$, or a weight-two tip plus a further tip
of weight at most six. A single even $D$ gives the displayed
bound with $j=5$, or a weight-two tip plus a further tip of
weight at most seven. Here and throughout, tip counts follow
by summing valences in the rooted tree, each nonnodal point
producing a trivalent fork.

For $\gamma=4$ we have $\nu\le2$ and $I_Q>1/2$.
For affine $D$ there are at least three free tips. For
$\widetilde E_6$ at least two free tips have weights summing
to at most six. For $\widetilde E_7$ the same is true, and
for $\widetilde E_8$ at most one of two free tips can have
weight greater than two. These free tips are untouched by
the mixed point. Thus $h_0+\gamma+I_D+I_Q>5$.

It remains that $\gamma=3$, $\nu=1$, $w=2$.
The contact marks a single vertex of multiplicity two,
and one unit tip has weight three. In the following table the
arm lengths are measured away from the central vertex.
The entries give available contributions, or exclusions by
the coprimality of terminal determinants at a fork.
\[
\begin{array}{c|l|l}
\text{tree}&\text{marked vertex}& I_Q\text{ or obstruction}\\\hline
\widetilde D_n&\text{any}&\text{two equal free tips at a fork}\\
\widetilde E_6\ (2,2,2)&\text{inner}&
             \ge 1/2+2/3+2/5\\
\widetilde E_7\ (1,3,3)&\text{on a long arm}&
             \ge 1/2+1/2+3/7\\
 &\text{short tip}&3/4+3/7\\
\widetilde E_8\ (1,2,5)&\text{on the long arm}&
             1/2+2/3+1/3\\
 &\text{medium tip}&1/2+5/11
\end{array}
\]
For affine $D$ the marking lies on the multiplicity-two
path, so all four tips remain free. In the long-arm marking
of $\widetilde E_7$ the increase must be on the opposite arm
since otherwise the free arms have determinants two and four.
The other entries follow by taking each free arm up to the
first fork or marking, excluding the latter itself.
Every entry forces $h_0=0$, so $g_T=5$. Now $I_D>4/7$
excludes all rows except the two marked tips.

Let $u$ be the positive component at the contact.
Let $L,J$ be the determinants of the negative matrices of
$Q_{\rm red}$ and its deletion of the marked vertex, and
$-b,c$ the analogous determinants for $D,D-u$.
Here $b>0$ since $D^2=2g_T-2+w>0$, by Hodge index.
The single transverse contact gives
\[
 1=Lb+Jc,\qquad
 \begin{array}{c|ccc}
   &d&L&J\\\hline
 \widetilde E_7&3&2&15\\
 \widetilde E_8&2&1&8
 \end{array}
\]
by expanding the boundary determinant and the arm determinants.
For $\widetilde E_8$ let $a,p$ be the genera of $u$ and the
other component, $x$ their intersection. Then
\[
 a+p+x=6,\qquad 1=x^2-(2a+8)(2p-2).
\]
For $p=0$ the right side exceeds one, and for $p\ge2$ it is
nonpositive. Hence $p=x=1$ and $a=4$. The intersection is
transverse so both components have separate unibranch defects,
giving $I_D\ge22/15$, impossible.

For $\widetilde E_7$ write $a,p,r$ for the genera, with
$a=p_a(u)$ and $p\ge r$, and $z,j,l$ for the other two
components' mutual intersection and their respective
intersections with $u$. Then
\[
 a+p+r+z+j+l=7,\qquad y=-c=z^2-4(1-p)(1-r)>0,
\]
\[
               1=4((1-r)j^2+(1-p)l^2+zjl)-(4a+15)y .
\]
For reproducibility the entire small substitution is
\[
\begin{array}{c|l}
 (a,p,r)&(z,j,l)\\ \hline
 (0,0,0)&(3,1,3),(3,3,1)\\
 (0,1,1)&(1,2,2)\\
 (2,1,0)&(1,2,1)
\end{array}
\]
obtained by taking $a,p,r,z,j$ successively from zero to
the unused part of seven and setting $l$ to the remainder.
All three curves meet pairwise, hence at one point by tree
incidence. A simple triple point with three branches has
at most one tangent pair. This leaves the last row, in which
the three local branches are smooth. Both positive genera
therefore give separate unibranch defects, again impossible.
\end{proof}

\begin{theorem}[The pole graph in any failure of (G) under (S)]
\label{m05:thm:r11-T-ADE}
Suppose (S) holds but (G) fails and $m\ge2$. Exactly one component $u$ of
$D$ meets $Q_{\rm red}$. There is exactly one vertex $e$ with
$q_e>1$ and $k_e\ne0$. It meets $u$ and
\[
    k_e=-s,\qquad 1\le s\le3.
\]
The unweighted graph of $Q_{\rm red}$ is of \emph{finite}
type $A,D,E$. If $C$ denotes its Cartan matrix and
$\mathbf e_e$ the coordinate column at the marked vertex, then
\begin{equation}\label{m05:eq:r11-mark}
   q=s(q_e-1)C^{-1}\mathbf e_e,\qquad
   q_e=\frac{s(C^{-1})_{ee}}{s(C^{-1})_{ee}-1}.
\end{equation}
All other changes in weights occur at unit tips, with
$k_i\ge0$ except possibly for one unit tip in the four-vertex
$D_4$ star. In all cases
\[
     h_0+\gamma\le4,\qquad m\le12,\qquad
     t_e\le6,\qquad
     \sum_{k_i>0}k_i\le5 .
\]
\end{theorem}
\begin{proof}
First suppose there are two branches of $D$ at the mixed
point. There is then one pole branch of order $q\ge2$.
At the first blowup the exceptional weight is $3-2q<0$,
with pole order $q-1$. Until a positive exceptional curve
appears the two branches of $D$ must continue to meet above
the point. Indeed, if they separate with the exceptional
curve negative, their positive inverse images cannot connect
across it, and there is no second connecting path by the tree
property. Thus the two branches must be tangent to one
another and transverse to the pole, for as long as such a
negative exceptional is produced. The same argument at each
successive triple centre decreases the current pole order
by one. Either the branches separate too soon, a contradiction,
or the only mixed germ remaining has pole order one. The
order calculation in Lemma~\ref{m05:lem:r11-heavy} then gives (G).
This proves uniqueness of $u$.

For any $k_i=-s_i<0$, the curve $Q_i$ survives on $Y_0$
by minimality of $\tau$. Its coefficient in $\Theta$ equals
its coefficient in $A$, so
\begin{equation}\label{m05:eq:r11-T-nef}
           0<\Theta Q_i\le AQ_i=-s_i+v_i+t_i-2,
           \qquad t_i\ge 3+s_i-v_i.
\end{equation}
If $q_i=1$ then $v_i=1$. If $q_i>1$ and $s_i\ge2$,
\eqref{m05:eq:r11-qT} gives $s_i\le3$ and $v_i\le2$.
For $s_i=3$ one has $q_i=2$ and a single unit neighbour.
For $s_i=2$ and $v_i=2$ both neighbours are units,
so $q_i=2$ and the graph is $A_3$.
If $s_i=1$, blow down $Q_i$. The image of $Q$ is
anticanonical. Its reduced support has arithmetic genus at
most one, by the same duality argument used above, whereas
the $v_i$ distinct transverse directions give arithmetic
genus $(v_i-1)(v_i-2)/2$. Thus $v_i\le3$, and if $v_i=3$
the image must be reduced. Then $q_i=2$ and the entire
graph is a star with three unit tips.
In particular every negative $k_i$ occurs at the mixed
point. The only case in which such a vertex can have
$t_i=1$ is the centre of this star.

The mixed point, if nodal, therefore has to be at the star
centre by Theorem~\ref{m05:thm:r11-T-min}. In this case
$w=2$, $\nu=-2+\sum_{i\ne e}k_i$, and
$\gamma=-1+\sum_{i\ne e}k_i$. Thus $g_T>0$.
In all cases a nonnodal singularity exists, and
$h_0+\gamma\le4$ by Lemma~\ref{m05:lem:r11-tlog}.

Suppose first that only a unit tip $i$ has negative $k_i=-s_i$.
This tip and its neighbour of multiplicity two must both
meet $D$ at the mixed point. By \eqref{m05:eq:r11-T-nef}
$t_i\ge2+s_i$, so $\gamma\ge4$. Equality forces
$t_i=2+s_i$, $t_j=1$ at its neighbour, and all remaining
$k$'s zero. The tree is again affine $D$ or $E$.
Formula~\eqref{m05:eq:r11-gT} gives $g_T=6$, and the mixed
point is smooth on $D$. As in the preceding proof
$I_D\ge1/2$, while the two or more free tips have weight
two, giving $I_Q\ge1$. This is impossible.

We now have a vertex $e$ of multiplicity $q_e\ge2$ with
$k_e=-s<0$. If another negative $k_i$ occurs, then both
vertices meet $D$ at one point with three smooth branches.
At most one of the two contacts can be tangent, so the
other vertex has contact one and must be the star centre
described above. This is exactly the case $e$ at the star
centre with a negative unit tip.

There cannot be a positive $k_i$ at any other vertex of
multiplicity at least two. Indeed, except for the star with
a negative unit tip, we have
\begin{equation}\label{m05:eq:r11-gam}
 \gamma=(t_e-2s)q_e+s+\sum_{i\ne e}
             \big((2q_i-1)k_i+q_it_i\big).
\end{equation}
In the star, the three-vertex $A_3$ above, and the case
$s=3$, all other vertices are units anyway. In the remaining
cases the first two terms have sum at least one, by
\eqref{m05:eq:r11-T-nef}. A positive increase at a nonunit
would cost at least three. Equality is necessary, forcing
$s=1$, $v_e=2$, $t_e=2$, and a single increase one at a
vertex of multiplicity two. No second pole meets $D$.
There are at least two free tips giving $I_Q\ge1/2+1/3$.
The contact has one branch of $D$, either a smooth branch
tangent to $Q_e$, or a multiplicity-two cusp transverse to
$Q_e$. These singularities are respectively $A_3$ and odd
$D$, both giving an additional exceptional tip of weight
two. This contradicts $\gamma=4$.

Now \eqref{m05:eq:r11-qT} gives $Cq=s(q_e-1)\mathbf e_e$.
The matrix $C$ is positive definite because conjugating by the
diagonal matrix of $q$ gives a connected weighted graph
Laplacian plus a positive entry at $e$. This proves the
finite type assertion and \eqref{m05:eq:r11-mark}. Outside
the star with a negative unit tip,
$(t_e-2s)q_e+s\ge-1$ by the cases above. Thus
$\sum_{k_i>0}k_i\le5$, and
$m\le9+\nu\le9-2+5=12$. Also
$t_e\le2s+(4-s)/q_e\le 13/2$.
In the exceptional star case let $k_i=-b$ at the other
contact. Then $t_i\ge b+2$, $t_e=1$,
$\gamma=-1+t_i-b+\sum_{k_j>0}k_j\le4$ and
$d=4-b+\sum_{k_j>0}k_j\ge1$. Thus
$\sum_{k_j>0}k_j\le3$ and $b\le6$.
\end{proof}

\subsection{The pole support on the ample resolution has at least three members}
\label{m05:sec:r11-planeT}
We keep the notation on $T$ and condition (S). The generator
has already been excluded, so Lemma~\ref{m05:lem:r11-heavy} applies.

\begin{theorem}\label{m05:thm:r11-planeT}
The anticanonical divisor on $T$ cannot have support of size
one or two.
\end{theorem}
\begin{proof}
On a nonminimal rational surface $K$ pairs to $-1$ with
a $(-1)$-curve, excluding a single nonreduced component.
For a minimal rational surface we argue separately.
On $\mathbb P^2$ the boundary has just one member, insufficient
for both signs. On a minimal rational ruled surface of rank two,
a nonreduced single smooth anticanonical support has to be
$Q=2V$ with $V^2=2$, since $K^2=8$. The positive support is
one component $U$. The intersection matrix of $V,U$ is unimodular,
so $z=VU$ is odd. Put $a=p_a(U)$. Then
\[
 U^2=2a-2+2z,\qquad z^2-4z-4a+4=1.
\]
Both coefficients on $T$ are one in the reduced boundary part of
$\Theta$, by the mixed contact. Thus $\Theta=U-3V$ and
$\Theta V=z-6>0$, since $V^2>0$. Hence $z\ge7$.
Now $\gamma=2(z-6)$ and the unique contact is nonnodal.
Lemma~\ref{m05:lem:r11-tlog} leaves only $z=7$.
But $a=6$ and $\Theta^2=U^2-6z+18=0$, impossible.

For two members the Picard number is at least three,
so $K$ is primitive by a $(-1)$-curve.
If both multiplicities are at least two, write them $b\ge c$.
The first equation of \eqref{m05:eq:r11-qT} gives
$b-1\mid c-2$, so $c=2$ and $b\ge3$ is odd.
The member $V$ of multiplicity $b$ has square zero and its
neighbour $E$ has $k_E=b-4$. Thus $\Theta V>0$ by Hodge index,
and $AV=DV-3\ge\Theta V$ since the coefficient of $V$ is integral.
It follows that $DV\ge4$. In particular the contact is nonnodal,
so $\gamma\le4$ by Lemma~\ref{m05:lem:r11-tlog}.
For $b\ge5$ we have $k_E>0$, so $E$ is
integral by the fractional-block calculation and
$\Theta V=DV-3\ge1$. Hence $\gamma\ge b\,\Theta V\ge5$,
impossible.
For $b=3$, $E^2=-1$ implies $\Theta E>0$ and $AE=DE-2>0$.
But $DE\le1$ since the single contact would then contain both
poles and a smooth third branch tangent to $V$. This is impossible.

We are left with $Q=2V+E$, $V^2=VE=1$. Put
\[
        a=-2-E^2,\quad z=DV,\quad n=DE .
\]
The inequality $\Theta V>0$ gives $z\ge5$ by $AV=z-4$.
The one mixed point has at most three branches counted with
multiplicity. If it contains $E$, the positive branch is
smooth and transverse to $E$ since it is tangent to $V$.
Thus $0\le n\le1$. A negative $a$ would give $\Theta E>0$,
$AE=a-1+n\le0$, impossible. Therefore
\[
              a\ge0,\qquad 2z-9+a+n=\gamma\le4 .
\]
In particular $z=5$ or $6$.

\medskip
\noindent\emph{The two lines and the blowup centres.}
The system $|V|$ is free with three sections by the restriction
sequence to the smooth rational $V$ and rationality of $T$.
It defines a birational morphism to the plane, sending $V,E$
to distinct lines. Since $K_T^2=6-a$, there are
$N=3+a$ point blowups. The line with strict transform $E$
loses exactly $N$ in square. Hence every blowup is on its
successive strict transform. None is on $V$. Over each
proper centre there is a chain of exceptional curves, ending
in a $(-1)$-curve $X$ meeting $E$. Each earlier member has
square $-2$ and represents the difference of two successive
total exceptional classes.

Let the moving components here mean the components of $D$ that
map to plane curves. They all meet $V$. The others are among
the preceding $(-2)$-curves, since the ends $X$ meet $E$
away from the unique contact. Let $b_i$ be the combined
multiplicity of the plane curves at the successive blowup
centres, measured on their strict transforms. Then
$\sum b_i=z-n$, and the $b_i$ are nonincreasing along each
chain. At the last centre $b_i$ is the intersection of the
moving components with $X$. It is positive, since
$\Theta X>0$ and the coefficient of $E$ in $\Theta$ is at
most $-1$, whereas there is at most one adjacent exceptional
boundary member of coefficient at most one. In particular
every $b_i\ge1$.

If there are two moving components the contact is a simple
triple singularity. One is a line and the other has degree
$z-1$, with mutual intersection one on $T$. Here $n=0$.
The line passes through just one centre since it is disjoint
from $E$ on $T$. The intersection formula forces the other
component to have multiplicity $z-2$ at that centre. Thus one
$b_i=z-1$ and all other centres together have multiplicity one,
contrary to $N\ge3$.

\medskip
\noindent\emph{The two blocks of exceptional classes.}
There is just one moving member $u$. The boundary classes give
an integral basis. Modulo $V$ and the exceptional members of
$D$, each retained difference identifies two consecutive total
exceptional classes. Exactly two blocks remain, since $E,u$
supply the last two basis elements. If the block lengths are
$p,r$ and their multiplicity sums $s,t$, then
\[
        p+r=N,\qquad s+t=z-n,\qquad |pt-rs|=1 .
\]
This is the determinant of the images of $E,u$ in that
quotient basis. In particular $N$ and $z-n$ are coprime.
A final block of length one must have sum at least two since
the end $X$ has no adjacent exceptional boundary member
and $\Theta X>0$.

Using $3\le N\le z-n$ and the bound on $\gamma$, the only
possibilities up to permutation are
\[
\begin{array}{c|c|c|c}
(z,n,N)&(p,s)&(r,t)&\gamma\\\hline
(5,0,3)&(1,2)&(2,3)&1\\
(5,0,4)&(1,1)&(3,4)&2\\
(5,1,3)&(1,1)&(2,3)&2\\
(6,1,3)&(1,2)&(2,3)&4
\end{array}
\]
In the two middle rows the singleton cannot be final.
Nor can it precede the other block since multiplicities are
nonincreasing. In the outer rows the length-two block must
be final, with multiplicities $2,1$. The retained difference
is a $(-2)$-curve $B$ with $uB=1$. It is a tip disjoint from
the poles. Its coefficient in $\Theta$ is $1/2$ by nefness
and the exceptional equations.

In the first row $E^2=-2$ and $n=0$, so $\Theta E\ge0$
forces its coefficient in $\Theta$ to be $-3/2$
(the equality follows since a nonintegral component is
contracted). This gives $\Theta X=1+1/2-3/2=0$ on the last
$(-1)$-curve, impossible. In the last row the mixed contact
is a tangency of order six with the transverse $E$.
Its last fork and the transverse string $[3,2^5]$ contribute
$1/4+\alpha([3,2^5])>1/2$. Adding the tip $B$ contributes
another $1/2$, contradicting the fractional inequality of
Lemma~\ref{m05:lem:r11-tlog} with $\gamma=4$.
\end{proof}

\subsection{Rulings from pole curves of square zero}
The next two propositions concern marked chains on $T$ under (S).
\subsubsection{A ruling on the three-component pole chain}
\label{m05:sec:r11-rulingT}

\begin{proposition}\label{m05:prop:r11-rulingT}
Under \textup{(S)}, the pole on $T$ cannot be a chain
\[
        Q=E+2V+G,\qquad V^2=0,\qquad
        E^2=-2-a,\quad G^2=-2-b,\qquad a,b\ge0 ,
\]
with the mixed point on $V$.
\end{proposition}
\begin{proof}
Use the notation of Section~\ref{m05:sec:r11-sign}. Put $t=DV$
and $n=D(E+G)$. The system $|V|$ is a free rational ruling
by the divisor sequence of the smooth rational curve $V$ of
square zero, and $E,G$ are sections. In particular
$0<\Theta V\le t-2$, so $t\ge3$. The two supports are
connected and meet at one point. We recall why there can be
only one positive branch $u$ at that point here.
Two positive branches would have to be smooth since
$\Delta$ has multiplicity at most three. They would have
distinct tangents from each other, one tangent to $V$
by $t\ge3$ and the simple singularity condition. In separating
the signs the first blowup here would have polar weight
$1+1-3=-1$, by integrality at the mixed point. The two
positive branches then meet this negative exceptional curve
at distinct points. Their positive inverse images stay
separated, since their only connection in the incidence tree
would be through this negative curve. This contradicts
connectedness of $H$. Hence $t=uV$ and all of $D-u$ is vertical.

If a pole section passes through the mixed point, call it
$E$. The three branches there must be smooth, with $u$ tangent
to $V$ and transverse to $E$, so $n=1$. Otherwise $n=0$.
In the latter case $u$ is either smooth, giving an $A_{2t-1}$
point, or cuspidal, which is possible only at $t=3$ with
type $E_7$. Indeed the odd $D$ types have intersection two
between the smooth and cuspidal branches. By
\eqref{m05:eq:r11-qT} and \eqref{m05:eq:r11-gT},
\[
 \#(D-u)=2+a+b,\quad
 \gamma=2t-6+n+a+b,\quad
 g_T=t-1+\gamma+h_0 .
\]
Use the fractional inequality of Lemma~\ref{m05:lem:r11-alpha}
on $T$ with budget $5-\gamma-h_0$, as in
Lemma~\ref{m05:lem:r11-tlog}. Thus $1\le\gamma\le4$.

\medskip
\noindent\emph{Fibre structure.}
Each component $X$ of a reducible fibre has negative square,
and adjunction with $K=-Q$ gives square $-1$ or $-2$,
with $QX=1$ or $0$ respectively. A $(-1)$-component has
multiplicity one by the sections, so there are exactly two
such components by canonical degree. The intersection
equations, starting at either end, force a reduced chain. Each next $(-2)$-component has one further neighbour of
multiplicity one. The ends are exterior to $\Delta$, since
$D-u$ is disjoint from $Q$. At either end $X$ we have
\[
             0<\Theta X\le DX-1,\qquad DX\ge2 .
\]
Let $s$ be the number of reducible fibres and $z$ the total
number of their interior components outside $D-u$.
Reducing to a smooth ruling takes $s+z+\#(D-u)$
contractions. Since $\rho(T)=4+\#(D-u)$, we have $s+z=2$.

\medskip
\noindent\emph{The case $t=3$.}
Each end needs at least one intersection with $u$, or at least
two if its neighbour does not belong to $D-u$. Every connected
string in $D-u$ meets $u$ at least once. Hence a reducible
fibre must contain a single such string, filling its entire
interior, and $u$ meets each end and the string once. Indeed
an empty interior in $D-u$ would require four intersections
with the ends. A nonempty interior has only one available
intersection with $u$, so it is connected in $D-u$ and must
reach both ends. Thus $s=2$ and there are two ordinary tails
on $u$. Their lengths have coprime successors and give at
least $7/6$ in total. In particular $a+b\ge1$.
Since $p_a(u)=g_T\ge3$ and at most one unit of its genus
occurs at the mixed point, there is a further unibranch
defect. It gives at least $7/8$, using the two exceptional
strings and fork of $A_{2j},E_6$ or $E_8$. For $E_8$ these
strings are $[3],[3,2]$ and the total is $19/20$.
Already $7/6+7/8>2$, so $\gamma\le2$.

If $\gamma=2$ and $n=0$, the two free tips give at least
$2/3$ since $a+b=2$. The mixed point gives at least $1/2$
from its fork and exceptional string, even for $E_7$.
If $\gamma=2$ and $n=1$, then $a+b=1$. The free tip gives
at least $1/3$, and the mixed $D_8$ gives $1/4$ and the
transverse string $[3+a,2,2]$ of adjusted cost at least
$5/12$. In either case the total exceeds three.

It remains that $\gamma=1$, $n=0$, $a+b=1$.
The two tails have lengths one and two. Eliminating their
negative matrices with determinants two and three gives
the determinant of the full negative boundary matrix as
\[
   5\cdot 6\left(10+2h_0+\tfrac12+\tfrac23\right)-54\cdot6
       =11+60h_0 .
\]
Indeed the pole block has determinant $-5$, cofactor six
at $V$, and $u^2=10+2h_0$, $uV=3$. This contradicts
unimodularity.

\medskip
\noindent\emph{The case $t\ge4$.}
Here $u$ is smooth at the mixed point. The positive defects
away from it give at least $3/4$. To see this, there is a
defect since $g_T>0$, and any such defect lies on $u$ by the
fibre description. A unibranch point gives at least $7/8$.
Otherwise use the last-defect estimates of
Theorem~\ref{m05:thm:r11-no-three}. An extended child gives
an ordinary tip besides the fork. For bare children, an
$A_{2j-1}$ point has $j\ge3$ by coprimality, an odd $D$
has $[2]$ and a smooth transverse child, and $E_7$ gives
$6/7$. At $D_{2j+2}$ two bare tangent children are impossible.
The transverse child gives $\alpha([3,2^{j-1}])$
and the tangent child $3/(4(j+2))$. For $j=2$ their sum is
$9/20+3/16$, and for $j\ge3$ the transverse term alone is
at least $15/28$ by the inverse chain formula.

The mixed point gives a further $1/4$ and a free tip remains,
so $\gamma\le3$. Thus $t=4$ and $n+a+b\le1$.
When $n=0$, equality $a=b=0$ would give two equal tips on
$V$. Hence $\gamma=3$ in either case. For $n=0$ the tips
give $5/6$, and the mixed $A_7$ contributes $1/4+13/16$.
For $n=1$ the free tip gives $1/2$ and the mixed $D_{10}$
gives $1/4+\alpha([3,2,2,2])=1/4+7/12$. Both totals,
including $3/4$ on the positive side, exceed two.
\end{proof}

\subsubsection{The pole chain of multiplicities three, two and one}
\begin{proposition}\label{m05:prop:r11-321}
Under \textup{(S)} the pole divisor on $T$ cannot be a chain
$Q=3V+2W+E$ in this order with $V^2=0$, $W^2=-2$ and
$E^2=-2-a$, $a\ge0$.
\end{proposition}
\begin{proof}
Write $t=DV$, $s=DW$. Since $\Theta$ is nef and big,
Hodge index gives $0<\Theta V\le t-3$, using the polar
coefficient of $W$. The unique mixed point lies on $V$,
so $DE=0$. Two positive branches there would be smooth
with one tangent to $V$ and the other transverse, by the
simple singularity condition. The first separating blowup
would have polar weight $1+1-5=-3$. The two branches would
meet that negative exceptional at distinct points, separating
their positive inverse images in the incidence tree, contrary
to connectedness of $H$. Thus there is only one positive
component $u$ through the mixed point and $uV=t$.
Since $t\ge4$ the boundary has a nonnodal point. Thus
\[
                  4\ge\gamma=3t+2s-10+a .
\]
It follows that $t=uV=4$ and $a\le2$.
The negative matrix on the pole chain has determinant
$L=-(2+a)$. Its adjugate evaluated on $(4,s,0)$ gives
$J=16(3+2a)+8s(2+a)$. Expansion at $u$ shows that
$\gcd(L,J)=1$ by unimodularity. Thus $a=1$ and $s=0$.
Now $d=2$, so $D=u+Y$ with $QY=0$.

The smooth rational curve $V$ gives a free ruling by the
divisor sequence. The curve $W$ is a section, while $E,Y$
are vertical. The component $Y$ is not a whole fibre since
$WY=0$, so it has negative square, hence $Y^2=-2$ by
adjunction. In the fibre $M$ of $E$ its multiplicity is one
since $WE=1$. Every reducible fibre has a $(-1)$-component $X$
by adjunction. Such a component is exterior to the boundary,
and $QX=1$ implies $EX=1$. Therefore $M$ is the only reducible
fibre and contains $Y$. Every component of $M$ other than $E$
has square $-1$ or $-2$ by adjunction. Since $KE=1$ and
$KM=-2$, the multiplicities of the $(-1)$-components sum to
three.

The reduced fibre is an SNC tree as for the earlier ruling.
For every $(-1)$-component $X$, strict positivity gives
\[
            0<\Theta X\le uX+YX-1\le uX .
\]
Indeed the polar coefficient of $E$ is at most $-1$, and
$YX\le1$. As $uY\ge1$, the equality $uM=4$ forces
$uX=1$ for each such $X$ and multiplicity one for $Y$.
Consequently every $X$ meets both $Y$ and $E$, so the tree
property permits only one such $X$. It has multiplicity three,
contradicting $0=YM\ge-2+3$.
\end{proof}

\subsection{Eliminating the finite pole trees other than the marked star}
\label{m05:sec:r11-finite}
Retain (S) and assume failure of (G). Use the notation of
Theorem~\ref{m05:thm:r11-T-ADE}. We suppose $m\ge3$, as justified
by Theorem~\ref{m05:thm:r11-planeT}. In this section a contribution
means the left-hand side of the fractional inequality of
Lemma~\ref{m05:lem:r11-alpha}, now with upper bound
$5-h_0-\gamma$ by Lemma~\ref{m05:lem:r11-tlog}.
An ordinary chain not meeting a selected fork still contributes
its original inverse entry. A chain adjacent to a selected
fork contributes $\alpha$.

\begin{lemma}\label{m05:lem:r11-T-cost}
There is a positive defect of $D$ away from the mixed point.
One can obtain a contribution of at least $3/4$ on that side
away from the mixed point. Moreover
\[
                         h_0+\gamma\le3 .
\]
If $u$ has a cusp of type $A_{2j}$ transverse to the pole at
the mixed point, then $j\le q_e-2$.
\end{lemma}
\begin{proof}
Put $t=t_e$. Equations~\eqref{m05:eq:r11-gT} and
\eqref{m05:eq:r11-mark}, using that all other nonzero changes
in weights occur at units, give
\[
        g_T=1+h_0+\gamma+(t-s)(q_e-1)
                         +\sum_{i\ne e}(q_i-1)t_i .
\]
Here $t\ge s$ by \eqref{m05:eq:r11-T-nef}, so $g_T\ge2$.
At a mixed singularity with $u$ singular, there are exactly
two branches, and the only possibilities are a transverse
$A_{2j}$ cusp and pole (type $D_{2j+3}$), or a tangent
ordinary cusp and pole (type $E_7$). The latter accounts for
one unit of the genus of $D$. In the former case, the cusp
has $j$ successive centres of multiplicity two. While the
current pole order is at least two, a blowup produces an
exceptional pole of order one less, still transverse to the
remaining cusp if it is singular. Indeed the old pole meets
the new exceptional away from the strict transform of the cusp.
If $j\ge q_e-1$, we arrive at a mixed point with pole order
one, implying (G) by the proof of Lemma~\ref{m05:lem:r11-heavy}.
Thus $j\le q_e-2$. Since $t=2$ here, $s=1$ by
\eqref{m05:eq:r11-T-nef} and the valence cases in
Theorem~\ref{m05:thm:r11-T-ADE}. It follows that $g_T>j$.
There is a defect away from the mixed point in every case.

Root $D$ at the mixed point and take a furthest positive
defect. Choose its fork and the following outgoing strings.
Any outgoing extension by nodes supplies a terminal weight
two, with contribution $1/2$ if it is not adjacent to the
selected fork. Indeed an extension gives at least one tip
beyond the original child. Together with $1/4$ for the
fork this suffices. For bare children, the following checks
give the bound. A unibranch defect contributes at least $7/8$
by its two exceptional strings. A tangency of order $j\ge2$
has exceptional string $[2^{j-1}]$ and a child of weight $j+2$.
For $j\ge3$ the exceptional string and fork suffice, and
for $j=2$ add the child. An odd $D$ has $[2]$ and either a
bare cusp child of even weight, excluded by coprimality, or a
transverse child starting a string of weight three at the tip.
In the latter case one can take even the single weight three.
For $E_7$ the bare cusp child is similarly excluded by the
weight-three tip, and a smooth child gives $[4,2]$ besides
$[3]$. For $D_{2j+2}$ the children cannot both be bare
tangent branches. A transverse child and a tangent child
give $[3,2^{j-1}]$ and $[j+2]$. For $j=1$ equal tips are
excluded and for $j=2$ their adjusted sum is $9/20+3/16$.
For $j\ge3$ the transverse string alone contributes at least
$15/28$, by the inverse chain formula
\[
 \alpha([3,2^{j-1}])=\frac{j-1/2+(2j-1)/4}{2j+1}.
\]
This proves the positive estimate.

If the mixed point is nonnodal, its final fork supplies
a further $1/4$ and there is a free pole tip since $m\ge3$.
Indeed at most two adjacent pole vertices meet $D$.
The tip has weight at least two, and is disjoint from all
selected positive strings. If the point is nodal, we are
at the centre of the four-vertex star with three free tips
of weights summing to at most eleven. These give at least
$9/11$. The total thus exceeds one in either case.
\end{proof}

\begin{theorem}\label{m05:thm:r11-finite}
Under (S) and failure of (G), the only remaining pole graph
after the three-vertex exclusions is the four-vertex star
with $s=1$ at its centre.
\end{theorem}
\begin{proof}
Write $\lambda=\sum_{i\ne e} k_i$. Outside the stated star
all these summands are nonnegative. By
\eqref{m05:eq:r11-gam} and Lemma~\ref{m05:lem:r11-T-cost},
\begin{equation}\label{m05:eq:r11-T-three}
       (t-2s)q_e+s+\lambda+\sum_{i\ne e}q_it_i+h_0\le3 .
\end{equation}
The case $s=3$ has only two vertices.
When $s=2$, valence two gives the three-vertex chain
of Proposition~\ref{m05:prop:r11-rulingT}. At valence one,
$t\ge4$, the adjacent vertex has multiplicity two,
and \eqref{m05:eq:r11-T-three} gives $t=4$, $\lambda\le1$
and no other pole contact. If the graph is a path, the
successive multiplicities away from $e$ are
$q_e,2,\ldots,1,0$ with the last zero fictitious, since
they form an arithmetic progression and $m\ge3$.
Thus the path is $(3,2,1)$, excluded by
Proposition~\ref{m05:prop:r11-321}. Otherwise at least two free
tips remain. If all $k_i=0$ away from $e$, every pairing of
$Q$ with the boundary is even, since $w=4q_e$. This contradicts
primitivity of $K=-Q$ on a rational surface of Picard number
at least three with integral boundary basis.
Thus $\lambda=1$ and $\gamma=3$. The free tips give at
least $1/2+1/3$. The contact is an order-four tangency
since $t=4$ excludes a cuspidal contact. Its cost is
$1/4+13/16$, already more than allowed after adding the
positive $3/4$.

We may suppose $s=1$. At valence one,
\eqref{m05:eq:r11-T-three} forces $q_e=2$, $t=3$,
$\lambda=0$ and $\gamma=3$. Its neighbour has multiplicity
three, so the graph is not a path, since a path would
increase by one at every step and could not end.
At least two free weight-two tips remain. At the mixed
point we have either the exceptional string of an order-three
tangency, or the exceptional weight three of $E_7$, in
addition to the fork. Hence $1+1/2+3/4>2$, impossible.

It remains that $s=1$ and $v_e=2$. Then $t\ge2$.
First determine the possible unweighted diagrams.
For $E_6,E_7,E_8$ every inverse Cartan diagonal at a
valence-two vertex is greater than two, whereas
\eqref{m05:eq:r11-mark} requires $q_e/(q_e-1)\le2$.
For example the smallest such entries are respectively
$10/3,4,6$, by deleting the vertex and multiplying
the determinants of the remaining arms, divided by the
diagram determinant.

For a path let $L_1,L_2\ge2$ be the two arm lengths plus
one, ordered increasingly, and $a,b$ the integer slopes
toward $e$. Then
\[
     q_e=aL_1=bL_2,\qquad a+b=q_e-1 .
\]
If $L_1\ge3$ then $q_e\le3$ and both lengths plus one are
three. If $L_1=2$ then $b=a-1$ divides $2a$, so $b=1,2$.
The case $b=2$ gives $(3,6,4,2)$, with no units and
$d=10-6-4=0$. The paths remaining up to reversal are
\[
                   (1,2,3,2,1),\qquad (2,4,3,2,1),
\]
both marked at their maximum.
On a diagram $D_n$ the marking is interior to the long arm.
At the fork the two short tips have half the central
multiplicity, so the path from the fork to $e$ is constant.
The slope down the rest of the long arm is then $q_e-1$,
which divides $q_e$. Thus $q_e=2$, with one unit leaf
just beyond $e$ and both short tips also units. Here $n\ge5$.

\medskip
\noindent\emph{The diagrams $D_n$.}
The two short tips are free and cannot have equal weights,
so $\lambda\ge1$. Therefore $t=2$ by
\eqref{m05:eq:r11-T-three}. If a second pole meets $D$, it
must be the unit next to $e$, with $\lambda=1$ and
$\gamma=3$. The short tips cost $5/6$, and the mixed fork
with transverse unit string $[3,2]$ costs $1/4+9/20$.
Adding $3/4$ is impossible. Otherwise the mixed contact is
a tangency since $q_e=2$ excludes a transverse cusp by
Lemma~\ref{m05:lem:r11-T-cost}. Its cost is $5/8$. The three
free tips give at least $9/(6+\lambda)\ge9/8$,
so $\gamma+h_0\le2$. Hence
\[
       \lambda=1,\quad \gamma=2,\quad h_0=0,\quad
       g_T=4,\quad d=9-n .
\]
Write $G$ for the negative matrix of $Q_{\rm red}$ and
$L=\det G$, $J=4\det G_{\widehat e}$, where the factor
four is the square of the contact multiplicity.
Put $b=-\det G_D$ and $c=\det G_{D-u}$ as before. Then
\[
                  1=Lb+Jc,\qquad L=-n,\quad J=8(n+2).
\]
Indeed the portion of the fork side after removing $e$
has determinant $n+2$ and cofactor $n+1$ at its attaching
vertex. Start at the fork with determinants seven and six,
and prepend weights two. The other side is a single weight two.
Since $L<0$, the pole lattice contains a positive direction
for the intersection form, and the orthogonal $D-u$ has
negative definite intersection matrix by Hodge index.
Thus its members are smooth rational $(-2)$-curves by
adjunction, and its components give finite ADE diagrams.

Now $5\le n\le8$ and even $n$ is impossible by the
determinant formula. For $n=7$ we have $c=2$ and
$Jc\not\equiv1\bmod 7$. For $n=5$ the three vertices of
$D-u$ give $c\in\{4,6,8\}$. The congruence $c\equiv1\bmod5$
forces $c=6$, so the diagrams are $A_1$ and $A_2$.
They meet $u$ at separate points. A defect involving one
diagram gives at least $3/4$ as above, and the second gives
at least $1/2$ by its tip or its own defect. If all defects
are unibranch on $u$, both ordinary attachments remain.
This contradicts the remaining allowance
$3-4/3-5/8=25/24$.

\medskip
\noindent\emph{The two paths of length four.}
Here $q_e\ge3$, so $t=2$. If another pole meets $D$ it
has multiplicity two and $\lambda=0$, $\gamma=3$.
For the symmetric path the free arm and isolated free tip
give $2/3+1/2$. For the asymmetric path the long free arm
and the transverse string at the mixed fork give
$3/4+9/20$. In each case adding the mixed fork and the
positive bound gives more than two.

We can therefore assume the contact is confined to $e$.
It gives at least $5/8$, either from $A_3$ or from the last
fork and weight-two tip of the odd $D$ singularity.
The two free arms give more than $5/8$ since their tips have
weight sum at most six. Hence $\gamma+h_0\le2$ and
$\lambda\le1$. If $\lambda=0$, the boundary determinant
fails. For the symmetric path the two free arm
determinants coincide, and for the asymmetric path
$L=-2$, $J=32$. For $\lambda=1$, the symmetric path
has $L=-4$, $J=60$, again impossible. These values follow
from the two arm recurrences as before.

On the asymmetric path $\lambda=1$ gives
\[
 L=-3,\qquad J=56,\qquad d=2,\qquad
 h_0=0,\qquad g_T=6 .
\]
The other component of $D$ is a smooth rational $(-2)$-curve
as $L<0$. Let $x$ be its intersection with $u$ and put
$p=p_a(u)$. We have $p+x=7$ and
$1=-3(x^2+4p+12)+112$, so $(x,p)=(1,6)$ or $(3,4)$.
The remaining allowance after the pole arms and the mixed
point is at most
\[
                  3-\tfrac12-\tfrac37-\tfrac58
                         =\tfrac{81}{56}.
\]
At most two units of genus on $u$ occur at the mixed point
by Lemma~\ref{m05:lem:r11-T-cost}. When $x=1$ there is an ordinary
tip contributing $1/2$ and at least four units of unibranch
genus left. These give at least $19/20$. Two defects give
at least $2(7/8)$, and a single defect is $E_8$ or
$A_{2j}$ with $j\ge4$, with the stated bound by the
exceptional strings. But $1/2+19/20>81/56$.
When $x=3$ the positive contact is an order-three tangency
or $E_7$ with the cusp on $u$. Either costs at least $3/4$
and absorbs at most one unit of genus on $u$. A further
unibranch point gives at least $7/8$, again a contradiction.
This completes the elimination.
\end{proof}

\subsection{The centrally marked star}
\subsubsection{A pole supported on the four-vertex star}
\label{m05:sec:r11-star}

Suppose the marked vertex of the pole is the centre $X$ of
$D_4$. Use Theorem~\ref{m05:thm:r11-T-ADE} and its notation.
Thus $X^2=-1$, $Q=2X+E+V+W$ and $E,V,W$ are the three
unit leaves. Put
\[
  (k_E,k_V,k_W)=(a,b,c),\qquad
  t=uX,\qquad n=uE,
\]
where $V,W$ are free of the mixed contact, $0\le b\le c$.
If $n=0$, take $a\ge0$ as well. If $a<0$ we have $t=1$
and $n\ge2-a$. Write $r=\#(D-u)$. From
\eqref{m05:eq:r11-qT} and \eqref{m05:eq:r11-gT} one gets
\begin{equation}\label{m05:eq:r11-star}
 \gamma=2t-3+n+a+b+c,\qquad r=3+a+b+c,\qquad
 g_T=t+\gamma+h_0 .
\end{equation}
For the free tips we have $\gcd(2+b,2+c)=1$ and in
particular $b+c\ge1$.

\begin{proposition}\label{m05:prop:r11-star}
In this star case $t=1$, $\gamma\le2$, $h_0=0$.
If $\gamma=1$, then $n=1$, $(a,b,c)=(0,0,1)$,
and $D-u$ is a chain $A_4$ meeting $u$ once at an interior
vertex. The only singularity of $u$ is a cusp of type $A_4$.
If $\gamma=2$, then $a=2-n<0$, $n\ge3$, $(b,c)=(0,1)$.
\end{proposition}
\begin{proof}
We use the fractional inequality on $T$ with budget
$5-\gamma-h_0$. Since $t\ge1$, the case $n=0$ requires
three pairwise coprime tip weights, giving $a+b+c\ge4$,
hence $t=1$. For $n>0$ one has $n+a\ge1$ so $t\le2$.
If $t=2$, then $n=1$ and the mixed point is $D_6$.
Thus in every case $u$ is smooth at the mixed point.

The positive defects, all away from the contact, give at
least $3/4$. Indeed the last defect in the rooted description
of Theorem~\ref{m05:thm:r11-no-three} gives this lower bound
in any genus. An extended child provides an ordinary tip
besides the fork. For bare children use the same strings
as there, noting that $\alpha([3,2^{j-1}])=
3(2j-1)/(4(2j+1))$ for even $D$ and that a unibranch $E_8$
gives $1/4+1/4+9/20=19/20$.
The free tips give at least $1/2$ since $b+c\le5$
and $1/(2+b)+1/(2+c)\ge4/(4+b+c)$
(in fact $b+c\le4$ when $n>0$, and for $n=0$ one
counts all three tips). Thus $\gamma+h_0\le3$.

If $t=2$, equality $\gamma=3$ is forced with
$(a,b,c)=(0,0,1)$. The mixed fork and its transverse string
$[3,2]$ give $1/4+9/20$, and the free tips give $5/6$.
Together with $3/4$ this exceeds two. Hence $t=1$.

Assume $\gamma=3$. Then $h_0=0$, $g_T=4$. We record
the sharper lower bound $19/20$ on the positive side.
Two or more defects already cost at least $3/4+1/4$.
For a single point the possibilities are
$A_8,A_9,D_9,D_{10},E_8$. The two $A$ types give
more than one from their exceptional strings and fork.
At $D_9$ the lower bound is $1/4+3/8+1/3$, by the
bare cusp exclusion. At $D_{10}$ one obtains
$1/4+7/12+1/8$, with any ordinary extension only increasing
the cost. For a nonsplitting extension use the increasing
adjusted contribution on prepending twos, while a splitting
extension gives two ordinary tips. Both $D$ bounds are
$23/24$.

If $n>0$, write $A_*=a+n$ and $B_*=b+c$. We have
$A_*+B_*=4$ with both summands positive, and $B_*=2$
is excluded by coprimality. The mixed point consists of
$u,E$ with contact $n$ and the transverse $X$. Hence
the contribution from the mixed fork, $E$ and the free
tips is at least
\[
    \frac14+\frac3{4(2+A_*)}+\frac1{2+b}+\frac1{2+c}
        \ \ge\ \frac{13}{12}.
\]
This exceeds the allowance $2-19/20$.

If $n=0$, the free weights are $2,3,5$ in some order.
The negative matrix of the pole then has determinant
$2\cdot3\cdot5(1-1/2-1/3-1/5)=-1$. By Hodge index
$D-u$ has negative definite intersection matrix, since it
is disjoint from the pole support, which has one positive
direction. Its vertices are smooth rational $(-2)$-curves
by adjunction, and it has only nodal contacts.
The remaining allowance after the free tips is $29/30$,
so there can be just one defect. It must be incident to $u$.
The $A$ types are excluded as above. For $E_8$ an additional
ordinary tip is necessary since $r=7$. At either $D$ type
there are at most two outgoing children, so there must be an
extension by ordinary components. An extra side direction
itself costs at least $1/2$. Without one, a $D_9$ extension
gives at least $1/2$ besides its fork and exceptional $[2]$.
At $D_{10}$ if both children are extended they give at least
one together. If just one is extended there are five ordinary
vertices beyond that child, giving at least $5/6$ even before
the fork. This excludes $\gamma=3$.

Now $n>0$, and $a+n+b+c=\gamma+1$. Coprimality
forces $(b,c)=(0,1)$ and $a+n=\gamma$. For $\gamma=2$,
the pole tips and mixed point contribute
$5/6+1/4+3/16=61/48$. Thus $h_0=0$ since
$61/48+3/4>2$.

\medskip
\noindent\emph{The determinant at the positive root.}
It remains to prove the assertions when $a\ge0$.
Let $G_Q$ be the negative pole matrix, $v$ the column
of contacts with $u$, $L=\det G_Q$ and
$J=v^{\mathsf t}\operatorname{adj}(G_Q)v$.
Writing the first two contacts in the order $X,E$ gives
\[
       L=a-4,\qquad J=6(2+a)+12n+n^2 .
\]
In all cases $L<0$, so $D-u$ is a forest of finite ADE
diagrams as above. Write $B$ for its negative matrix,
$z$ for its contacts with $u$, and $p=\det B$.
The determinants of the separate diagrams are pairwise
coprime since all connect to the remaining boundary only
through $u$. Expanding the unimodular determinant gives
\begin{equation}\label{m05:eq:r11-star-det}
       1=Lp\big(u^2+z^{\mathsf t}B^{-1}z\big)+Jp,
       \qquad u^2=2p_a(u)+n .
\end{equation}

For $\gamma=1$ we have $n=1$, $a=0$, $r=4$ and
$(L,J)=(-4,25)$. The congruence $p\equiv1\pmod4$
and coprimality leave only $A_4$, $p=5$.
Let $y=\sum z_i$. By tree incidence $u$ meets this
chain at one point, with at most two adjacent entries of
$z$ nonzero. Thus $p_a(u)=g_T-y+1$.
The determinant equation becomes
\[
            z^{\mathsf t}B^{-1}z=2y-4/5-2h_0.
\]
Here a ruling avoids any borderline contact calculation.
The divisor $F=2X+E+V$ is a fibre of a rational ruling.
Indeed contract $X$ and then $V$, making the image of $E$
a smooth rational curve of square zero. The divisor sequence
gives a free ruling there, and its pullback fibre is $F$.
Thus $W$ is a bisection and $uF=3$. The connected chain
$D-u$ is disjoint from $F$, so lies in another fibre $N$.
Every component $Y$ of $N$ has square $-1$ or $-2$ by
adjunction, since $K=-F-W$. The $(-1)$-components, counted
with their fibre multiplicities, number two by canonical
degree. Each such $Y$ is exterior, with $WY=1$ and
$0<\Theta Y\le DY-1$. The reduced fibre is an SNC tree
by successive vertical contractions. Thus $Y$ meets the
connected chain $D-u$ at most once, and $uY\ge1$.
Consequently
\[
                      3=uN\ge 2+y .
\]
So $y=1$. The diagonal entries of the inverse $A_4$ matrix
are $4/5,6/5,6/5,4/5$, forcing $h_0=0$ and an interior
attachment. This gives $p_a(u)=2$. Two separate cusps of
type $A_2$ would cost at least $7/4$, besides the two
ordinary arms on the chain costing $7/6$ and the mixed
point and pole tips costing $1/2+5/6$. Their sum exceeds
four. Thus $u$ has a single $A_4$ cusp.

For $\gamma=2$, either $(n,a)=(2,0)$ or $(1,1)$.
The former gives $(L,J)=(-4,40)$, impossible. In the latter
$r=5$ and $(L,J)=(-3,31)$. The requirement $p\equiv1\pmod3$
leaves $D_5$ or $A_4+A_1$.

For $D_5$ put $y=\sum z_i$, so $p_a(u)=4-y$. Equation
\eqref{m05:eq:r11-star-det} gives
$z^{\mathsf t}B^{-1}z=5/4+2y$.
The diagonal entries of $B^{-1}$ are $1,2,3,5/4,5/4$,
and the entries across edges are $1,2,3/2,3/2$ in order
along the long arm and then the two short arms.
Only one or two adjacent vertices can occur in $z$,
so the left side is at least $y^2$, ruling out $y\ge3$.
For $y=1$ no diagonal gives $13/4$, and for $y=2$ neither
four times a diagonal nor the sum of all entries on a
two-vertex edge gives $21/4$.

Finally suppose $D-u=A_1+A_4$. Write $x$ for the contact
with $A_1$, $y$ for the total contact with $A_4$, and
$z'$ for its column on $A_4$. Thus $p_a(u)=5-x-y$.
The same equation gives, with $B_4$ the Cartan matrix,
\[
   (z')^{\mathsf t}B_4^{-1}z'
         =-7/10+2x+2y-x^2/2 .
\]
Its denominator divides five, hence $x=1$ or $3$.
In either case the right side is $4/5+2y$.
If only one vertex is met, the only possibility is $y=2$
on an interior vertex, by the four diagonals above.
If two adjacent vertices are met the entries are $1,y-1$
in some order, with $2\le y\le4$.
Using $(B_4^{-1})_{ij}=i(5-j)/5$ for $i\le j$ gives
only $y=3$ on an end pair with the larger entry on the
end. In the first case the two ordinary arms contribute
$7/6$ besides the fork $1/4$ and the contribution from
$A_1$, at least $1/2$ for either $x=1$ or $3$.
This exceeds the available $3-61/48$. In the second case
$x=1$ and $p_a(u)=1$. The triple consists of smooth
branches, so $u$ has a separate cusp. Its $7/8$ together
with the ordinary tip $A_1$, the two remaining ordinary
members of $A_4$ and the triple fork already exceeds this
same allowance. This proves the proposition.
\end{proof}

\subsubsection{The star with a negative canonical degree at the marked unit}
\label{m05:sec:r11-star-negative}
\begin{proposition}\label{m05:prop:r11-star-negative}
The alternative $\gamma=2$ of Proposition~\ref{m05:prop:r11-star}
does not occur.
\end{proposition}
\begin{proof}
Use its notation. We have $t=1$, $n\ge3$, $a=2-n$,
$(b,c)=(0,1)$, $h_0=0$ and $r=6-n$. The same determinant
calculation \eqref{m05:eq:r11-star-det} has
\[
                 L=-n-2,\qquad J=n^2+6n+24 .
\]
In particular $L<0$, so $D-u$ is a negative definite forest
of smooth rational $(-2)$-curves. Reduction modulo $n+2$
gives $16p\equiv1$, excluding even $n$. For $n=5$ we have
$p=2$ and the congruence fails modulo seven. Thus $n=3$.
In rank three the possible determinants are $4,6,8$.
Only $p=6$ fits, giving $A_1+A_2$.

Let $x$ be the contact of $u$ with the isolated vertex,
and $y,z$ its contacts with the two members of $A_2$.
We first prove
\[
                   1\le x\le2,\qquad 1\le y+z\le2 .
\]
The lower bounds follow from connectedness. Blow down
the $(-1)$-curve $E$. Denote images by primes. We have
\[
          -K'=2X'+V'+W',\qquad (X')^2=0,\qquad u'X'=4 .
\]
The smooth rational member $X'$ gives a free ruling by the
divisor sequence. The curves $V',W'$ are sections, and the
three members of $D-u$ are vertical. They retain their
squares and contacts with $u$ since they miss $E$.

Every reducible fibre is disjoint from the contraction point,
which lies on the smooth fibre $X'$. Its components have
square $-1$ or $-2$ by adjunction. The $(-1)$-components
meet the sum of the sections once, hence have multiplicity
one, and there are exactly two of them by canonical degree.
They are the ends of a reduced chain, by the successive
intersection equations as in the preceding ruling argument.
In particular each is exterior to the boundary. For either
end $Z$ on the original surface,
\[
        0<\Theta Z\le uZ+(D-u)Z-1\le uZ .
\]
Indeed the section met by $Z$ has polar coefficient at most
$-1$, and the end meets at most one vertical neighbour,
transversely. Hence at most two of the four intersections of
$u'$ with the fibre are available to its interior. Each
connected diagram lies in a single fibre. This proves the
two upper bounds.

Equation~\eqref{m05:eq:r11-star-det} becomes
\[
         61=12p_a(u)+18+3x^2+4(y^2+yz+z^2).
\]
Parity gives $x=1$. Up to exchange we have $(y,z)=(1,0)$
with $p_a(u)=3$, or $(2,0)$ with $p_a(u)=2$.

The fractional inequality has budget three. The two free
tips, the mixed fork and its adjacent tip $[4]$ contribute
$61/48$ as above. The isolated member contributes $1/2$.
If there is any unibranch singularity of $u$ away from the
contacts, it costs at least $7/8$ by the unibranch strings
of genus at most three. Including the other end of $A_2$
as a single tip of weight two would then give
\[
          61/48+1/2+7/8+1/2>3 .
\]
Thus all the genus of $u$ occurs at its contact with $A_2$,
since $u$ is smooth at the mixed point and at the isolated
member. We are in the second case with a cusp of genus two
transverse to the first member of $A_2$, giving type $D_7$.

At this point the final fork has adjacent strings $[2]$
and $[2,3,2,3]$. Indeed the transverse member drops from
weight two to self-intersection $-3$ at the first blowup,
its ordinary neighbour stays of weight two, and the first
two exceptional curves end with weights two and three.
The last two centres are a double and a triple, producing
the other tip and the fork. The longer string has determinant
$19$, with diagonal inverse entries $12/19,8/19$ at its
ends. Thus its adjusted contribution is $27/38$.
The total is at least
\[
            \frac{61}{48}+\frac12+\frac14+\frac38+
            \frac{27}{38}>3 ,
\]
a contradiction.
\end{proof}

\subsection{The last star on a product of two projective lines}
\label{m05:sec:r11-short}
\begin{theorem}\label{m05:thm:r11-short}
The case $\gamma=1$ in Proposition~\ref{m05:prop:r11-star} is impossible.
\end{theorem}
\begin{proof}
Return to the ruling with special fibre $F=2X+E+V$.
The bisection $W$ has square $-3$ and the trisection $u$
has square five. Number the $A_4$ chain in the other special
fibre $N$ so that $uB_2=1$. By equality in $uN\ge 2+1$,
$B_2$ has multiplicity one. Its neighbours $B_1,B_3$
have multiplicity one and there are no others. Propagating
the intersection equations makes $B_4$ and the two additional
neighbours beyond the ends of this chain have multiplicity one.
They are distinct by the tree property. Since $\rho(T)=9$,
a smooth ruling is obtained after seven contractions. The fibre
$F$ accounts for two, while $N$ accounts for at least five.
Thus $N$ is exactly a reduced chain with two additional
$(-1)$-ends. Both $u$ and $W$ meet each end once, at distinct
points. There are no further reducible fibres.

Contract $X,V$ in that order. In $N$ contract inwards from
both ends, retaining $B_2$. Each of the seven contractions
is at multiplicity one on each of $W,u$. Indeed on each
side of $B_2$ the point on the outer end follows the
contractions up to $B_2$. The original contact of $u$
with $B_2$ stays separate. We obtain
\[
                    W^2=4,\qquad u^2=12,\qquad uW=7 .
\]
The two images are smooth above $F$ and meet there with
contact two, totally ramified over the base with respective
degrees two and three. Over $N$, on the two sides, they
meet with contacts two and three, the respective numbers
of contractions. The third branch of $u$ over $N$ misses $W$.
All branches there are transverse to the fibre. The cusp
of type $A_4$ is away from both fibres.

Write the smooth ruling as $\mathbb F_j$ with section $S$
of square $-j$ and fibre $f$. The bisection has class
$2S+(1+j)f$ and therefore $j\le1$. Writing $u=3S+lf$
gives $6l-9j=12$, so $j=0$. On the resulting product
the two projection degrees of $u$ are three and two.
Choose a base coordinate $x$ with $F$ over infinity,
and a coordinate $y$ on the other line such that the
common point there is $(\infty,\infty)$. Since $W$ maps
isomorphically to the second line and has just one double
pole of $x$, it is the graph $x=P(y)$ of a quadratic polynomial.

Place the cusp of $u$ at parameter zero and the point
over $F$ at infinity on its normalization. With affine
coordinate changes on the two lines and a parameter scaling,
\[
               x=t^2(t+1),\qquad y=\frac{t^2}{1-t}.
\]
Here is a verification. The degree-three polynomial $x$
has order two at the cusp after translation, since the local
ring $\mathbb C[[s^2,s^5]]$ excludes orders one and three.
This gives the stated normalization for $x$. Smoothness over
$F$ implies a simple pole of $y$ there because $x$ has a triple
pole. The cusp cannot be a second pole of $y$, since only a simple
pole would remain and $1/y$ cannot vanish to order one there.
Translating and scaling $y$ gives $t^2/(1+ct)$.
The order of $y-x$ cannot be three at the cusp, so $c=-1$.

Let $a,b$ be the distinct finite parameters of the two
contacts above $N$, ordered by contact two and three.
Neither is zero or one. The local contacts and the leading
coefficient give the monic polynomial identity
\[
    (1-t)^2\big(x-P(y)\big)=(t-a)^2(t-b)^3
                            =\sum_{i=0}^5 c_i t^i .
\]
The left side satisfies $c_1+2c_0=0$ and
$c_2+c_3-c_0=0$ for every quadratic $P$. The first relation
on the right reads $-ab^2(2ab-3a-2b)=0$. Thus
$a=2b/(2b-3)$. The second relation becomes
\[
                       \frac{b^2(3b-5)}{(2b-3)^2}=0 .
\]
It gives $b=5/3$ and $a=10$. But $x(10)=1100$ and
$x(5/3)=200/27$, whereas the two points lie in one fibre.
\end{proof}

\subsection{The mixed signs and the remaining problem}
\begin{theorem}\label{m05:thm:r11-result}
The conclusion of Theorem~\ref{m05:thm:r11-main} holds.
\end{theorem}
\begin{proof}
Corollary~\ref{m05:cor:r11-generator-eliminated} excludes (G).
If (S) held, Lemma~\ref{m05:lem:r11-heavy} would apply.
Theorem~\ref{m05:thm:r11-planeT} excludes supports with at most
two components. Theorem~\ref{m05:thm:r11-T-ADE} forces the marked
finite diagram. Propositions~\ref{m05:prop:r11-rulingT}
and~\ref{m05:prop:r11-321} and Theorem~\ref{m05:thm:r11-finite}
reduce it to the star. Proposition~\ref{m05:prop:r11-star}
leaves two cases, excluded by Proposition~\ref{m05:prop:r11-star-negative}
and Theorem~\ref{m05:thm:r11-short}. This proves failure of (S)
and hence the claimed zero.

There is also a pole on a surviving component. Otherwise
$L=2\operatorname{div}_{Y_0}\eta+\tau_*\Delta$ would be
effective. Its pullback to $W$ would be effective, contrary
to $P=H-N$ with $N\ne0$ and disjoint supports. Since
the orders are integral and each surviving reduced coefficient
is one, the asserted bounds on the coefficients of $L$ follow.
\end{proof}

\begin{proposition}\label{m05:prop:r11-open}
On $T$, now without either extra condition, put
$K=Z_+-Q_-$ with $Z_+,Q_-$ effective and without common
components. Both are nonzero. With $A,h_0,\gamma$ as in
Section~\ref{m05:sec:r11-sign}, one has
\[
 0\le h^0(T,A)=h_0+\gamma\le4,\qquad
 p_a(Q_-)=1+\frac{Z_+Q_-}{2},\qquad
 h^0(Q_-,\omega_{Q_-})=h^0(T,Z_+).
\]
\end{proposition}
\begin{proof}
The divisor $A$ is $K+\tfrac12\Theta+
\sum(1-\beta_i/2)\Delta_i$.
The final boundary gives a klt pair. Away from fractional
blocks this is the retained half-boundary. On the fractional
blocks it is SNC with coefficients strictly below one, by
the single transverse attachment in Lemma~\ref{m05:lem:r11-tlog}.
Thus Kawamata--Viehweg vanishing and Riemann--Roch give the
equality $h^0(T,A)=h_0+\gamma$. For a nonnodal point the
upper bound follows from Lemma~\ref{m05:lem:r11-tlog}.
Otherwise $\Delta$ is an SNC tree with at least two components.
Every tip $C$ has $C^2\le-2$. Indeed a tip with $C^2\ge-1$
would survive $\tau$, forcing
$0<\Theta C\le AC=-3-C^2$, impossible. The positive
contribution of one tip therefore gives the same integral
upper bound. The remaining formulas are adjunction for
$Q_-$ and its dualizing sequence, since $h^0(K)=h^1(K)=0$.
\end{proof}

The first unresolved question on this branch is whether a
mixed canonical divisor can satisfy all the retained
conditions. In particular $Q_-$ need not be anticanonical,
and the identity for its arithmetic genus explains why the
anticanonical tree argument cannot simply be repeated.
The rank-difference-one pencils remain separate.
No classification of arbitrary $\mathbb Q$-acyclic surfaces
or proof of the original conjecture follows here.

\subsubsection*{Verification}
The accompanying source includes two implementations of
the determinant step in Proposition~\ref{m05:prop:r11-list}.
One uses the six compressed expressions, while the second
constructs all rooted forests for the sizes dictated by
the rank equation and computes the full matrices by integer
elimination. The two share the geometric input tables.
They agree before the final transverse-string correction.
Separate exact checks cover the intersection and coefficient
identities and the appendix calculation.
The finite substitution over six types of forests is part of
the proof. None of the scripts verifies the geometric inputs.
This is a private research manuscript without formal proof
verification or external peer review.

\subsection{The last star and a plane quintic}
\label{m05:sec:r11-quintic}
We give a second proof of Theorem~\ref{m05:thm:r11-short}.
The contraction and the final algebraic obstruction are
independent of the product construction used there.
\begin{theorem}\label{m05:thm:r11-quintic}
The alternative $\gamma=1$ of Proposition~\ref{m05:prop:r11-star}
does not occur.
\end{theorem}
\begin{proof}
In the notation of that proposition, $X^2=-1$, the unit leaves
$E,V,W$ have squares $-2,-2,-3$, and $E,X,u$ meet in an
ordinary triple. Write $B_1,\ldots,B_4$ for the chain $D-u$,
numbered so that $uB_3=1$. Its attachment is an ordinary node.
The only singularity of $u$ is of type $A_4$.

\medskip
\noindent\emph{A degree-four surface.}
Contract $X$, then $V$, then $W$. The last two curves
successively have square $-1$ and are smooth at contraction.
Indeed after contracting $X$ the three leaves have distinct
tangents, with $u$ tangent to $E$. After contracting $V$,
the intersection of $W$ with each of $E,u$ has multiplicity
two at the same point. Write $U$ for the resulting surface,
$A$ for the image of $E$, and $u$ for its own image. Then
\[
 A\sim-K_U,\quad A^2=4,\quad Au=7,\quad
 u^2=11,\quad AB_i=0,\quad uB_i=\delta_{i3}.
\]
The contacts of $A$ with $u$ are concentrated at the new point,
an ordinary cusp on each curve. For example the successive
increments of $Eu$ are $1,1,4$. Each last strict transform was
smooth and tangent to the exceptional curve with contact two,
which gives an ordinary cusp on contraction. The original
$A_4$ cusp of $u$ is elsewhere. Since $A$ is irreducible of
positive square it is nef.

We give the integral basis argument that produces the plane
morphism. For now use an abstract diagonal lattice with basis
$H,F_1,\ldots,F_5$ of squares $1,-1,\ldots,-1$.
We use the following assignment. It reproduces the intersection matrix
of the classes on $U$.
\begin{align*}
 A&=3H-\textstyle\sum_i F_i,\qquad B_i=F_i-F_{i+1},\\
 u&=5H-2F_1-2F_2-2F_3-F_4-F_5 .
\end{align*}
The change of basis has absolute determinant one.
The displayed six geometric classes are a Picard basis since
the original boundary was a basis and only boundary curves
were contracted. Thus $H,F_i$ are integral divisor classes.
Here and below we use rationality to identify linear and
numerical classes.

Every irreducible curve perpendicular to $A$ has square $-2$
by Hodge index and adjunction. We show that only the $B_i$
can occur. Another such curve $R=dH-\sum b_iF_i$ would satisfy
\[
        \sum b_i=3d,\qquad \sum b_i^2=d^2+2,
        \qquad b_1\ge\cdots\ge b_5,
\]
the last condition coming from $RB_i\ge0$.
Cauchy--Schwarz gives $|d|\le1$. For $d=1,0,-1$
the respective lists are
\[
   (1,1,1,0,0),\quad (1,0,0,0,-1),\quad(0,0,-1,-1,-1).
\]
In each case $uR=-1$, impossible.

Now $F_5^2=-1$, $AF_5=1$. Riemann--Roch and
$A(K_U-F_5)<0$ give an effective representative. Write it
as $P+Z$, where $P$ is the unique irreducible member of
$A$-degree one and $Z$ is supported on the $B_i$. If $Z\ne0$,
then $F_5Z\ge0$ and
\[
                P^2=-1-2F_5Z+Z^2<-1 ,
\]
contrary to adjunction. Hence $F_5$ is a smooth rational
$(-1)$-curve. Contracting it and then $B_4,B_3,B_2,B_1$
gives a smooth rational surface of Picard number one, hence
the plane, with line class pulling back to $H$.

\medskip
\noindent\emph{Tracking the branches.}
The images are a cubic and a quintic, still denoted by $A,u$.
The contractions just made are away from their common cusp.
The cubic is smooth at the image of the chain since its
multiplicities at the five successive plane centres are all
one. The quintic multiplicities in blowup order are
$(2,2,2,1,1)$. The two branches here must be distinguished.
Before $B_4$ is contracted, the original contact of $u$
with $B_3$ is away from $B_4$. After contracting $B_4$,
$u$ meets $B_3$ transversely at two distinct points.
Only the new one lies on the cubic. On contracting
$B_3,B_2,B_1$ these give two smooth branches of mutual
intersection three, a point of type $A_5$. Indeed at each
step the next exceptional meets the preceding one at a point
away from the incoming branches, so the images remain smooth.
One branch follows the cubic for all five centres and the
other for three. Their contacts with $A$ are five and three.
Together with seven at the common cusp these exhaust degree
fifteen. The $A_4$ cusp remains separate.

\medskip
\noindent\emph{The plane obstruction.}
On the normalization of the quintic place the $A_4$ cusp at
$0$, the common $A_2$ cusp at $\infty$, and the branches with
cubic contacts five and three at $1$ and $a$, respectively,
where $a\ne0,1$. Their three images are noncollinear by
B\'ezout. Use them in the same order as coordinate points.
Put $F=(t-1)(t-a)$. The three degree-five forms in affine
notation can be normalized as
\[
 X=F(1+lt),\qquad Y=t^2F(1+mt),\qquad Z=t^2(1+nt).
\]
At $0$ a tangent line would have order at least four by
the $A_4$ type, so no secant to another marked point is
tangent there. This permits both normalizations at zero.
We have $m\ne0$ from the value at infinity. Neither secant
through the two-branch point is tangent there, since that
would cost at least four there and two at the other point.
In particular $1+l,1+la,1+m,1+ma$ are nonzero.

At $0$, the ratio $Y/Z$ has zero linear term, since the
orders of the two forms are two and no linear combination
can have order three. Consequently $n=m-1-1/a$.
Write $b$ for the common value of $Y/X$ on the two branches,
put $z=1+m(1+a)$, and compare coefficients in
\[
      t^2(1+mt)-b(1+lt)=F(mt+z).
\]
This gives $b=-az\ne0$ and
$l=(ma-z(1+a))/(az)$. The projected quadratic coefficients
of the two branches coincide because their contact is three.
Thus $(Y-bX)Z/X^2$ has equal limits at $1,a$. Subtracting
these values gives
\[
  0=\frac{a m^3(a-1)(a+1)^2 z^2\big(m(a+1)+2\big)}
               {(m+1)^2(am+1)^2}.
\]
If $a=-1$, then $l=m=n$, a common factor. Thus
$m=-2/(a+1)$.

The cubic pulled back to the normalization is a nonzero
constant times $R=(t-1)^5(t-a)^3$. At zero the cubic does
not vanish, and $Y,Z$ vanish to order two. Consequently
$R'/R=3X'/X$ there, giving $l=-2/3$. Substitution gives
\[
            a^2-2a+3=0,\qquad
            m=a/3-1,\qquad n=(2a-8)/3 .
\]
At infinity the contact seven forces a common tangent
$nX-lZ=0$, as distinct tangents would give intersection four.
The tangent cone of the cubic is a double line. Its pullback
must therefore lie in the span of
\[
                X^3,\quad X^2Z,\quad XZ^2,\quad
                Y(nX-lZ)^2,\quad Z^3 .
\]
The $Z^3$ coefficient vanishes because the cubic passes
through the two-branch point. For an explicit check, take
the first four displayed columns and adjoin $R$ as the fifth.
Take the coefficients of $t^i$ in rows $i=0,2,3,4,5$.
Reducing the determinant modulo $a^2-2a+3$ gives
\[
              \frac{4733184-2026688a}{729}\ne0 .
\]
This contradicts the required linear dependence.
\end{proof}

\section{Nonvanishing implies bigness}\label{app:m06}
The proof of the nonvanishing-to-bigness implication is Theorem~\ref{m06:th:zero-exclusion}. We include the earlier plane, lattice and pencil results of \cite{Nonbig} used in its proof. Cross-references by number inside this appendix to the working manuscript use that manuscript's original numbering.
\subsection{Results and conjectures}\label{m06:intro}
A smooth complex surface $S$ is a rational homology plane if it is connected and $H_i(S,\QQ)=0$ for $i>0$. We use singular homology and algebraic automorphisms over $\CC$. A log smooth completion $(X,D)$ has $X$ smooth and projective, $D$ a reduced simple normal crossing (SNC) divisor, and $S=X\setminus D$. It is minimal if no boundary curve can be blown down with these properties. The logarithmic Kodaira dimension of $S$ is $\kappa(K_X+D)$. We write $T=T_X(-\log D)$.

Three constructions make it possible to compare plane models, rational rulings and logarithmic deformations on the same surfaces. The marked dual Hesse example $\Sh$ is obtained from nine lines (Section~\ref{m06:hesse}). Its automorphism group has order $24$ and the complete volume function $t\mapsto\vol(K_X+tD)$ is given in Proposition~\ref{m06:prop:volume}. The two elliptic quotients $\Sx,\Sy$ are classified in Theorem~\ref{m06:product}. The subscripts denote the degrees of their product covers. The surfaces $U_{a,b}$ built from nodal cubics in Theorem~\ref{m06:thm:cubic}, for integers $a,b\ge2$, have the sharp plane and fiber bounds in Table~\ref{m06:counts}. In particular the orders $2b$ of $H_1(U_{2,b},\ZZ)$ distinguish infinitely many of them.

We use the smooth $\QQ$-homology formulations in \cite[Conjectures 1.1 and 1.2]{Pelka}. A lines-and-conics model is a birational morphism $X\to\PP^2$ under which the image of every boundary component is a point, a line or a conic. Our degree lower bounds apply even to birational maps. The original tom Dieck conjecture was stated for integral homology planes and discussed a rational extension \cite[Conjecture 1.1 and the discussion following it]{TD92}. All the examples in Table~\ref{m06:counts} have nontrivial integral homology. Likewise the Hesse surface lies outside the earlier rational cuspidal plane-curve setting of \cite[Conjecture 4.7]{Palka15preprint}, since its first integral homology is noncyclic and that of the complement of an irreducible plane curve is cyclic. Pe{\l}ka's theorem that negativity implies all four parts of Conjecture~1.1 retains its hypothesis \cite[Theorem 1.3]{Pelka}.

The Hesse example violates rows 1, 3, 6, 7 and 8. The Eisenstein quotient $\Sx$ also violates row 2, bringing the total to six of the eight listed assertions. This count treats rows 7 and 8 separately, although they express the same condition by adjunction. See Tables~\ref{m06:counts} and \ref{m06:audit} for the invariants and the precise scope of each assertion.

\begin{table}[!htb]\centering
\caption{Invariants of the minimal completions. Write $C_n=\ZZ/n\ZZ$. The entry for a rational ruling is an equality when attained. The symbol $\ge$ records the bound for every such ruling. Plane degrees range over all birational maps. A dash denotes an uncomputed group.}\label{m06:counts}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
& $\Sh$ & $\Sx$ & $\Sy$ & $U_{a,b}$\\
\midrule
$H_1(S,\ZZ)$& $C_3^3$ & $C_3^3$ & $C_4\oplus C_8$ & $C_a\oplus C_b$\\
$|\Aut(S)|$ & $24$ & $9$ & $4$ & ---\\
$\kappa(K_X+D/2)$ & $2$ & $2$ & $2$ & $2$\\
$(h^0,h^1,h^2)(X,T)$ & $(0,0,2)$ & $(0,0,1)$ & $(0,0,1)$ & $(0,0,1)$\\
$\chi(X,T)$ & $2$ & $1$ & $1$ & $1$\\
$(K_X+D)^2$ & $0$ & $-1$ & $-1$ & $-1$\\
Lines-and-conics plane model & yes & no & no & no\\
Least maximal plane degree & $1$ & $\ge3$ & $\ge3$ & $3$\\
Punctures in a rational ruling & $6$ & $\ge6$ & $\ge4$ & $5$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!htb]\centering
\caption{Eight assertions for smooth rational homology planes. The entries identify what these constructions decide. The numbering in the first column is local to this table.}\label{m06:audit}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}c >{\raggedright\arraybackslash}p{.43\linewidth} >{\raggedright\arraybackslash}X@{}}
\toprule
& Assertion & Consequence of the constructions\\
\midrule
1 & Palka negativity, $\kappa(K_X+D/2)=-\infty$ & Fails on every example in Table~\ref{m06:counts}.\\
2 & tom Dieck--Petrie lines-and-conics model & Fails on $\Sx,\Sy,U_{a,b}$. The nine Hesse lines give a model of $\Sh$.\\
3 & Flenner--Zaidenberg cohomological rigidity, $H^i(X,T)=0$ for $i>0$ & Fails on every example because $h^2>0$.\\
4 & Infinitesimal rigidity, $H^1(X,T)=0$ & Holds in the classes of Theorems~\ref{m06:thm:double} and \ref{m06:th:lines} and in all four columns. The general case is undecided here.\\
5 & Finiteness of unweighted core graphs & The constructions yield three core graphs. The general case is undecided here.\\
6 & Koras bound, $|\Aut(S)|\le6$ & Fails on $\Sh$ and $\Sx$. The order for $\Sy$ is four.\\
7 & Weak rigidity, $\chi(X,T)=0$ & Fails on every example.\\
8 & Logarithmic Chern equality, \mbox{$(K_X+D)^2=-2$} & Fails on every example. Equivalent to row~7 by \eqref{m06:numerics}.\\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier
The equivalent equalities in rows 7 and 8 have a third formulation. In the terminology of \cite[Rigidity Conjecture I]{Zai} the equality is $3\bar c_2-\bar c_1^2=5$, since $e(S)=1$. The weaker Euler characteristic assertion is discussed in \cite[\S1, Problem 1.4]{Montreal}. A nonzero obstruction space $H^2(X,T)$ does not exhibit an obstructed deformation. The core graph in row~5 contracts each maximal twig to one vertex and retains the chains between branching vertices \cite[\S2A]{Pelka}. This is the stronger form of finiteness in \cite[Conjecture 1.1(c)]{Pelka}.

A further assertion in \cite[\S11(B)]{Palka} asks for a ruling whose general fiber is $\A^1$ minus three points, equivalently $\PP^1$ minus four points. The Hesse surface admits a six-punctured ruling and none with fewer punctures. The bound for $\Sx$ also excludes four, and the cubic family attains five. These conclusions concern a separate assertion outside Table~\ref{m06:audit}.

Two classification results explain how the examples fit together. A reduced boundary subdivisor $L\equiv-qK_X$ on a log general type rational homology plane can only have $q=2$ or $3$ when $q>0$ (Section~\ref{m06:cover}). For $q=3$ a cyclic triple cover gives $\Sh$ or $\Sx$, with $24$ the sharp automorphism bound in this subclass. For $q=2$ a double cover of the blown-up completion gives a K3 surface of Picard rank twenty. This forces finiteness of the marked triples and determines all three logarithmic tangent cohomology dimensions. The cubic family retains its degree obstruction even after the system $|-2K_X|$ becomes empty. Section~\ref{m06:sec:incidence} treats infinitesimal rigidity by first-order incidences of plane curves. Section~\ref{m06:sec:integral} proves negativity for the integral linear cases and gives a K3 obstruction for an entire boundary image in $|-2K|$. Section~\ref{m06:sec:septic} treats integral homology at multibranch points, septic plane divisors and the polar divisor of a hypothetical section. Theorem~\ref{m06:th:pencil-exact} computes the dimension along a fixed pencil and characterizes unrestricted nonvanishing. Section~\ref{m06:sec:mixed-elliptic} completes the smooth-component septic cases and excludes genus-one pencils of Mordell--Weil rank at most one. Sections~\ref{m06:sec:singular-cubic} and~\ref{m06:sec:torus-arrangements} treat the singular cubic with four lines and arrangements of translated subtori. Section~\ref{m06:sec:cubic-partitions} completes every septic partition of maximal degree three and gives a restriction on two-component images in arbitrary degree. Section~\ref{m06:sec:sextic-line} treats the sextic and line partition. Section~\ref{m06:sec:seven-two} completes all two-component septics and treats a locally irreducible quintic with two lines. Theorem~\ref{m06:th:complete-septics} in Section~\ref{m06:sec:complete-septics} proves negativity for integral homology planes with a plane boundary of total degree at most seven, without any restriction on the singularities. Section~\ref{m06:sec:polar-pencils} treats every plane degree. Theorem~\ref{m06:th:hodge-polar-cycles} and Proposition~\ref{m06:prop:pencil-ring-alternative} apply to the full integral problem. Theorem~\ref{m06:th:elliptic-period} excludes all isotrivial genus-one pencils. Theorems~\ref{m06:th:four-ruling} and~\ref{m06:th:trisection-ruling} exhaust the four-punctured rational rulings and exclude Iitaka dimension one. Theorem~\ref{m06:th:zero-exclusion} excludes dimension zero, leaving only the big case. Corollary~\ref{m06:cor:threshold-gap} lowers the coefficient to $4/9$ for a nonvanishing test.
\FloatBarrier

\subsection{Boundary lattices, plane degrees and rational fibers}\label{m06:tools}

We recall two facts and give a criterion for excluding low-degree
plane models. Smooth rational homology planes are rational and affine
(see \cite[Introduction]{Pelka} and the references there). On a log
smooth completion, $D$ is a connected tree of rational curves and its
classes form a rational basis of $H^2(X,\QQ)$. Indeed
$H_i(S)\simeq H^{4-i}(X,D)$ by compactly supported duality.
The sequence of the pair over $\QQ$ gives connectedness, $H^1(D)=0$
and an isomorphism $H^2(X)\to H^2(D)$. Integration on each component
identifies the last map with intersection against the boundary classes.

Let $G_D$ denote their Gram matrix. The integral sequence and
unimodularity of the intersection form of the rational surface give
\begin{equation}\label{m06:det}
 |H_1(S,\ZZ)|^2=|\det G_D|,\qquad H_i(S,\ZZ)=0\quad(i\ge2).
\end{equation}
In fact $H_2(S,\ZZ)$ and $H_1(S,\ZZ)$ are the kernel and cokernel of
the square integral restriction matrix. Its determinant in absolute
value is the index of the lattice generated by the boundary. Transposition preserves Smith factors, so the finite cokernel has the invariant factors of $\Pic(X)/\langle[C]:C\subset D\rangle$. Conversely, on a rational surface a connected rational boundary tree of full rank with exactly $\rho(X)$ components gives a rational homology plane by the same sequence. Every
rational linear combination with strictly positive coefficients on
all components is big. To see this, express an ample class in the
boundary basis and subtract a sufficiently small positive multiple of
it, leaving an effective numerical class.

On a rational surface $\chi(T_X)=2K_X^2-10$ by Riemann--Roch.
The quotient by $T_X(-\log D)$ is the sum of the normal sheaves of
the components. Using $\#D=\rk\NS(X)=10-K_X^2$ and adjunction gives
\[
 \chi(T_X(-\log D))=K_X^2+K_X\cdot D .
\]
Since $D$
is a connected rational tree, $(K_X+D)\cdot D=-2$ by adjunction.
In particular
\begin{equation}\label{m06:numerics}
 \chi(T_X(-\log D))=(K_X+D)^2+2 .
\end{equation}

\begin{lemma}\label{m06:degree}
Let $L$ be a nonempty reduced simple normal crossing divisor on a smooth
projective surface $X$, with $L\equiv-qK_X$ and $q\ge2$. Under any
birational map to $\PP^2$ the sum of the degrees of the images of its
components is at least $3q$, counting a contracted component as zero.
For a morphism the sum is exactly $3q$.
\end{lemma}
\begin{proof}
Under a point blowup $u$ with exceptional divisor $E$, the strict
transform satisfies $L'+qK_{X'}=u^*(L+qK_X)+(q-m)E$ up to linear
equivalence, where the multiplicity $m$ at the center is at most two.
The same holds at every subsequent blowup. On a resolution
$X\leftarrow W\xrightarrow{v}\PP^2$ the strict transform $L_W$ thus
satisfies $L_W+qK_W\equiv F$ with $F\ge0$ exceptional over $X$.
Intersect with $v^*[\mathrm{line}]$, a nef class of canonical degree
$-3$. The projection formula proves the bound, and one can take
$W=X$ for a morphism.
\end{proof}

In particular, if $L$ has $r$ components, some plane image has degree
at least $\lceil 3q/r\rceil$. This criterion applies to each of the
elliptic quotients $\Sx,\Sy$ with $r=q$.

\begin{proposition}\label{m06:ruling}
Under the numerical hypotheses of Lemma~\ref{m06:degree}, suppose $L$
is contained in the boundary $D$ of a smooth completion of $S$.
If $S$ admits a morphism to a smooth curve whose general fiber is
$\PP^1$ minus $k$ distinct points, then $k\ge 2q$.
For the marked dual Hesse surface $\Sh$ the least possible $k$ is six.
\end{proposition}
\begin{proof}
Complete the base and resolve the rational map from $X$ by point
blowups over the boundary. On the resulting surface $W$ a general
complete fiber $F$ is a smooth rational curve of square zero. It is
nef and $K_W\cdot F=-2$ by adjunction. As in Lemma~\ref{m06:degree},
$L_W+qK_W$ is numerically an effective exceptional divisor.
Consequently $L_W\cdot F\ge2q$. A general fiber misses the nodes
and the vertical boundary components, and meets every horizontal
component transversely in characteristic zero. All the $L_W\cdot F$
points thus contribute distinct punctures.

For $\Sh$, the nine strict transforms have sum $L\sim-3K_X$
by Section~\ref{m06:hesse}, giving at least six. The pencil of lines
through a triple point off the marked line realizes six. Its general
line meets the three lines through the center only at that center,
whose exceptional curve belongs to the completion but is not a
boundary component. It meets the other six lines at distinct
unblown points and avoids the four marked exceptional curves.
\end{proof}

In \cite[Section 11, assertion (B)]{Palka} the proposed general
fiber is $\CC$ with three points deleted, hence $\PP^1$ with four
punctures. The lower bound applies to $\Sh$ and $\Sx$ with $q=3$. It concerns
an additional property beyond Conjectures 1.1 and 1.2 of \cite{Pelka}.

\subsubsection{A plane criterion in terms of multiplicities}\label{m06:crem}
Let \(B\) be a reduced plane curve of degree \(e\) with strict-transform multiplicities at all proper and infinitely near points at most \(q\), and assume \(e\ge3q\). Its total image degree under any plane Cremona map is at least \(e\). Indeed for a map of degree \(d\) and base multiplicities \(r_i\), intersecting the pulled-back line class with the canonical class gives \(\sum_i r_i=3d-3\). Thus
\[
\deg(\phi_*B)\ \ge\ ed-q(3d-3)=(e-3q)d+3q\ \ge e .
\]
If \(B\) has \(r\) components and \(e>2r\), retaining their strict transforms in a boundary excludes a lines-and-conics plane model. This numerical test is independent of how the other boundary components are chosen.

\subsection{The marked dual Hesse surface}\label{m06:hesse}
The dual Hesse arrangement and the Hesse pencil are classical \cite{AD}. Constructions of homology planes from plane line arrangements appear in \cite{tD,tDP,Aguilar}. Palka used the dual Hesse arrangement for a singular rational homology plane whose smooth locus has Kodaira dimension zero \cite[Theorem 1.4 and Section 5]{Palka11}. Here marking one line gives a smooth affine surface of log general type. Throughout this section $S=\Sh$.

\begin{theorem}\label{m06:thm:main}
There exists a smooth affine complex surface $S$ with minimal log smooth
completion $(X,D)$ such that
\begin{align*}
H_1(S,\ZZ)&\simeq(\ZZ/3\ZZ)^3,\qquad H_i(S,\ZZ)=0\quad(i\ge2),\\
\overline\kappa(S)&=\kappa(K_X+D/2)=2,\\
\Aut_{\CC}(S)&\simeq\SL_2(\FF),\\
\bigl(h^0(X,\cT),h^1(X,\cT),h^2(X,\cT)\bigr)&=(0,0,2),
\qquad \cT=T_X(-\log D).
\end{align*}
\end{theorem}

\subsubsection{Construction and integral homology}

Fix a primitive cube root of unity $\omega$. In $\PP^2$ with homogeneous
coordinates $[x:y:z]$, put
\[
 A_i=\{x=\omega^i y\},\qquad
 B_j=\{y=\omega^j z\},\qquad
 C_k=\{z=\omega^k x\},
 \qquad i,j,k\in\FF .
\]
The three coordinate vertices and the nine points
$[\omega^{i+j}:\omega^j:1]$ are the twelve ordinary triple points. The latter
lie on $A_i$, $B_j$ and $C_{-i-j}$. These triples account for every pair of
lines, and each line contains four triple points.

Blow up all twelve triple points once, with map $\pi:X\to\PP^2$. Let $H$ be
the pullback of the line class and $E_p$ the exceptional curve over $p$.
Write $C$ for the strict transform of the marked line $B_0$ and $T$ for the
sum of the other eight strict transforms. Put
\[
 E=\sum_{p\in B_0} E_p,\qquad U=\sum_{p\notin B_0} E_p,\qquad
 D=C+T+E,\qquad S=X\setminus D,
\]
where the sums range over the twelve triple points. Every line other than
$B_0$ meets it at exactly one triple point. Thus the nine strict transforms
are disjoint $(-3)$-curves and $D$ has the dual tree shown in
Figure~\ref{m06:fig:tree}. The boundary is simple normal crossing. It has no
contractible boundary $(-1)$-curve whose contraction preserves simple
normal crossings, since each such curve meets three other components at
distinct points. Hence the completion is minimal log smooth.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=1cm, y=1cm,
  v/.style={draw=blue!32!black,fill=blue!4,rounded corners=2pt,
    minimum width=8mm, minimum height=6mm,inner sep=1pt,font=\small},
  edge/.style={draw=black!65,line width=.5pt}]
\node[v,fill=blue!12] (c) at (0,0) {$-3$};
\node[above=1pt of c, font=\small] {$C$};
\foreach \j/\pos in {1/-3.0,2/-1.0,3/1.0,4/3.0} {
  \node[v] (e\j) at (\pos,-1.0) {$-1$};
  \node[v] (l\j) at (\pos-.47,-2.0) {$-3$};
  \node[v] (r\j) at (\pos+.47,-2.0) {$-3$};
  \draw[edge] (c) -- (e\j);
  \draw[edge] (l\j) -- (e\j) -- (r\j);
}
\end{tikzpicture}
\caption{The dual tree of $D$. Vertices are labelled by self-intersection.
The four middle vertices form $E$, and the eight tips form $T$.}
\label{m06:fig:tree}
\end{figure}

In the basis $H,(E_p)_p$, the Gram matrix of $H^2(X,\ZZ)$ is
$J=\operatorname{diag}(1,-1,\ldots,-1)$. Let $B$ be the matrix with rows the
classes of the thirteen boundary components in this basis. The boundary
intersection matrix is $G=BJB^{\mathsf T}$. Taking the Schur complement of
the eight tips changes the diagonal entries of the middle vertices from
$-1$ to $-1+2/3$. Eliminating those four vertices changes the final
diagonal entry from $-3$ to $-3+12$. Hence
\begin{equation}\label{m06:eq:det}
 \det G=(-3)^8(-1/3)^4\cdot 9=729,\qquad |\det B|=27.
\end{equation}

The sequence in Section~\ref{m06:tools} has restriction matrix $BJ$ in the indicated bases. It gives $H_i(S,\ZZ)=0$ for $i\ge2$ and $|H_1(S,\ZZ)|=27$ by \eqref{m06:eq:det}.

To recover the group structure, eliminate the four generators for the
components of $E$ using the corresponding columns of $BJ$. The remaining
generators are the nine lines. Their sum is zero, and the three generators
through each unmarked triple point have sum zero. Give $B_j,A_i,C_k$
the labels $(0,j),(1,i),(-1,k)\in\FF^2$, respectively. Every triple
has label sum zero, including the triples within each family. Mapping the
generator of label $(a,b)$ to $(1,a,b)$ therefore respects the relations
and surjects onto $\FF^3$. This map is an isomorphism by the order
calculation.

\subsubsection{Negativity and the volume function}
\label{m06:sec:negativity}

\begin{theorem}\label{m06:thm:negativity}
For the marked dual Hesse completion $(X,D)$, the divisor
$K_X+\tfrac12D$ is big. In particular
$\kappa(K_X+\tfrac12D)=2$, refuting \cite[Conjecture 1.2]{Pelka}.
\end{theorem}

\begin{proof}
In $\operatorname{Pic}(X)$ one has
\[
 K_X\sim-3H+E+U,\qquad C+T\sim9H-3E-3U,\qquad
 M:=2K_X+D\sim3H-U.
\]
Forms of degree $3m$ in three variables have dimension
$\binom{3m+2}{2}$. Vanishing to order at least $m$ at each of the eight
points off $B_0$ imposes at most $8\binom{m+1}{2}$ linear conditions. Their
pullbacks yield sections of $mM$, so
\[
 h^0(X,mM)\ge\binom{3m+2}{2}-8\binom{m+1}{2}
 =\frac{m^2+m+2}{2}.
\]
The quadratic growth in $m$ proves that $M$ is big. Since $M$ is
twice $K_X+\tfrac12D$, this gives the asserted Iitaka dimension.
\end{proof}

Adding the effective divisor $D$ to $M$ gives $2(K_X+D)$ big, so
$\overline\kappa(S)=2$.

The effective divisor $A=8C+3T+12E$ has intersection numbers $24$, $3$ and
$2$ with $C$, each tip and each component of $E$, respectively. It has square
$360$. Every other irreducible curve meets the boundary since the boundary
classes span the numerical divisor lattice over $\QQ$ by
\eqref{m06:eq:det}, and a curve cannot have zero intersection with every
divisor on a projective surface. Therefore $A$ is ample by the
Nakai--Moishezon criterion, and $S$ is affine.

\begin{proposition}\label{m06:prop:volume}
For rational $0\le t\le1$, the divisor $K_X+tD$ has Iitaka dimension
$-\infty$ for $t<1/3$, dimension $0$ for $t=1/3$, and dimension $2$ for
$t>1/3$. Its volume is
\[
 \vol(K_X+tD)=
 \begin{cases}
 0 & 0\le t\le 1/3,\\[2pt]
 (3t-1)^2 & 1/3\le t\le 1/2,\\[2pt]
 (11t^2-2t-1)/3 & 1/2\le t\le 1 .
 \end{cases}
\]
\end{proposition}

\begin{proof}
We have $K_X+tD\sim_\QQ (t-1/3)(C+T)+tE$. Its intersection with the
nef class $H$ is negative for $t<1/3$. At $t=1/3$, the divisor is
$\QQ$-linearly equivalent to $E/3$, whose integral multiples have only
the fixed exceptional part by intersection with each component of $E$.
For $t>1/3$ the displayed class dominates a positive rational multiple
of $A$, and is big.

For $1/3\le t\le 1/2$ the positive and negative parts of its Zariski
decomposition are numerically
\[
 P=(3t-1)\bigl((C+T)/3+E\bigr),\qquad N=(1-2t)E .
\]
The class in parentheses is nef, has square $1$, and is orthogonal to $E$.
For $1/2\le t\le 1$ the two parts are
\[
 P=(t-1/3)C+(t/3)T+tE,\qquad N=((2t-1)/3)T .
\]
Here $P$ has intersection $1+t$ with $C$, $(2t-1)/3$ with each
component of $E$, and zero with each component of $T$. In both ranges
the positive part has nonnegative coefficients along $D$, hence also
intersects curves outside $D$ nonnegatively. The nonzero negative parts
have negative definite support. The asserted volumes follow from
$\vol(K_X+tD)=P^2$ for the pseudoeffective range.
\end{proof}

\subsubsection{The automorphism group}

Write $F$ and $R$ for the projectivities on column vectors given by
\[
 F=\begin{pmatrix}
  1&1&1\\1&\omega&\omega^2\\1&\omega^2&\omega
 \end{pmatrix},
 \qquad R=\operatorname{diag}(\omega,1,1).
\]
Using the labels above, direct substitution of the line equations gives
$F(a,b)=(-b,a)$ and $R(a,b)=(a,b+a)$. For example, $F$ sends $A_0$ to
$B_1$, $B_1$ to $C_0$ and $C_0$ to $B_2$. Both transformations preserve
the arrangement and fix the label of $B_0$. They lift to $(X,D)$ and
restrict to $S$. Also $F^2$ is the projective interchange of $y$ and $z$,
so $F$ has order four. The products $F^iR^j$ with $0\le i<4$ and
$0\le j<3$ are distinct, since the two cyclic subgroups have trivial
intersection. This already exceeds the conjectured bound. The two label
actions generate $\SL_2(\FF)$ by elementary matrices, since conjugating
the lower transvection by $F$ gives an upper transvection.

For the exact group, every automorphism of $S$ extends to $(X,D)$ by
\cite[Lemma 2.1]{Pelka}. The unique vertex of valence four and the four
vertices of valence three determine $C$ and $E$. Any automorphism preserves
$C+E=\pi^*B_0$, so its complete linear system descends the automorphism
to a projectivity preserving the nine lines and the marked line. Conversely
such projectivities lift to the pair. The action on the labels is faithful,
since fixing the nine lines individually fixes the three coordinate
vertices and $[1:1:1]$, which form a projective frame.

A triple of distinct labels has sum zero exactly when its three lines
are concurrent. A permutation $f$ preserving triples and fixing $0$
therefore satisfies $f(-u)=-f(u)$, by using $(0,u,-u)$ for $u\ne0$.
Applying the rule to $(u,v,-u-v)$ gives $f(u+v)=f(u)+f(v)$ for $u\ne v$.
The equality for $u=v$ follows from $2u=-u$. It follows that the full group embeds
in $\GL_2(\FF)$. The image contains $\SL_2(\FF)$, which has index two.
If the image were larger, it would contain $(a,b)\mapsto(a,-b)$.
A projectivity realizing that permutation would preserve each of the
three families, hence fix the three coordinate vertices. It would also
fix $A_0$ and $B_0$, hence $[1:1:1]$. As it fixes a projective frame it
would act trivially, which is impossible. This completes the group
calculation.

\subsubsection{Logarithmic tangent cohomology}

The differential of the blowup and the normal projections along the
boundary give the following exact sequences on $X$.
\begin{align}
0&\longrightarrow T_X\longrightarrow \pi^*T_{\PP^2}
  \longrightarrow\bigoplus_p \cO_{E_p}(1)\longrightarrow0,
  \label{m06:eq:blowup}\\
0&\longrightarrow \cT\longrightarrow T_X
  \longrightarrow\bigoplus_{\Gamma\subset D} \cO_\Gamma(\Gamma)
  \longrightarrow0.
  \label{m06:eq:normal}
\end{align}
The summands are sheaves supported on the indicated curves, and $\Gamma$
runs over the irreducible components of $D$. At a point of $E_p$ the
quotient of $\pi^*T_{\PP^2}$ is the quotient of $T_p\PP^2$ by the line
represented by that point of $E_p=\PP(T_p\PP^2)$. For \eqref{m06:eq:normal},
normal projections at a crossing are independent in local coordinates.

The Euler sequence gives $h^0(\PP^2,T_{\PP^2})=8$ and vanishing in
higher degrees. Pullback to $X$ preserves those groups because
$R\pi_*\cO_X=\cO_{\PP^2}$. It follows that
\[
 \chi(X,\cT)=8-2\cdot12-9(1-3)-4(1-1)=2.
\]
The map on global sections in \eqref{m06:eq:blowup} is evaluation at the
twelve points, under the isomorphism
$T_p\PP^2\simeq H^0(E_p,\cO_{E_p}(1))$. Its kernel is zero since the
twelve points contain a projective frame. Consequently $H^1(X,T_X)$
is the space of twelve point velocities modulo projective vector fields,
and $H^0(X,\cT)=0$.

We identify the kernel of the map from $H^1(X,T_X)$ to the cohomology of
the normal sheaves in \eqref{m06:eq:normal}. For an arrangement line $L$,
write $Z_L$ for the divisor of its four triple points. Its strict
transform is isomorphic to $L$, with normal bundle
$N_{L/\PP^2}(-Z_L)$. The normal component of a point velocity at $p\in L$
defines an element of $N_{L/\PP^2}|_p$. From \eqref{m06:eq:blowup}, followed by
the normal projection, the induced class is the connecting image in
\[
 0\longrightarrow N_{L/\PP^2}(-Z_L)\longrightarrow N_{L/\PP^2}
 \longrightarrow\bigoplus_{p\in Z_L} N_{L/\PP^2}|_p
 \longrightarrow0.
\]
Indeed, along the strict transform in the chart
$(s,t)\mapsto(s,st)$ with the line given by $t=0$, the normal map
multiplies by $s$. The quotient at $s=0$ is the normal direction to $L$.
Naturality of the connecting map gives the assertion. Its kernel consists
of normal velocities arising from sections of $N_{L/\PP^2}=\cO_L(1)$,
that is, from first-order motions of the line. The exceptional normal
bundles are $\cO_{\PP^1}(-1)$, with zero cohomology. Since all normal
bundles in \eqref{m06:eq:normal} have zero global sections, $H^1(X,\cT)$
is the space of incidence-preserving velocities modulo projectivities.

Use projective vector fields to set the velocities of the three
coordinate vertices to zero. Each family of lines then has a fixed
vertex. Let $\alpha_i,\beta_j,\gamma_k$ be the relative changes in the
slopes of the three families. The incidence at the point where $A_i$,
$B_j$ and $C_{-i-j}$ meet forces
$\alpha_i+\beta_j+\gamma_{-i-j}=0$. Summing over $j$ with $i$ fixed
shows that $\alpha_i$ is constant. The other two families are constant
by summing over the analogous index, so the three constants have sum
zero. These changes are the changes induced by a diagonal projective
vector field. Subtracting it fixes all lines, and their intersections
then have zero velocity. Hence $h^1(X,\cT)=0$ and the Euler characteristic
gives $h^2(X,\cT)=2$. Here $K_X^2=-3$, $K_X\cdot D=5$ and $(K_X+D)^2=0$, in agreement with \eqref{m06:numerics}. Flenner and Zaidenberg compute logarithmic deformations for the particular line configurations in \cite[Proposition 6.12]{FZ}.

\subsubsection{Completions from arrangements without double points}
\label{m06:sec:unique}

\begin{theorem}\label{m06:thm:unique}
Suppose $\rho:Y\to\PP^2$ is a composition of point blowups, $D_Y$ is a
reduced simple normal crossing divisor, and the image of its
nonexceptional components is an arrangement of distinct lines.
Assume that the lines are not all concurrent and that the arrangement
has no ordinary double points. If $Y\setminus D_Y$ is a rational
homology plane, it is isomorphic to the surface in Theorem~\ref{m06:thm:main}.
\end{theorem}

\begin{proof}
Let $n$ count the lines, $t_r$ the points of multiplicity $r$,
and $t=\sum_r t_r$. If $\rho$ consists of $N$ blowups, then
$H^2(Y,\QQ)$ has dimension $N+1$. Compactly supported duality and the
pair sequence show $D_Y$ is connected, $H^1(D_Y,\QQ)=0$, and
$H^2(Y,\QQ)\to H^2(D_Y,\QQ)$ is an isomorphism. Thus its dual graph
is a tree and exactly $n-1$ exceptional components are omitted
from $D_Y$.

Each multiple point must be blown up at least once. Order the initial
blowups at these $t$ distinct points first. Let $s$ be the number of
their exceptional curves whose final strict transforms are omitted
from the boundary, and let $I$ be the set of points whose curves are
retained. At this stage the graph of the retained curves has
$n+|I|$ vertices and $\sum_{p\in I} r_p$ edges, where $r_p$ is the number
of lines through $p$. Its first Betti number is at least
$\sum_{p\in I}(r_p-1)-n+1$. Each subsequent blowup retaining its
exceptional curve either subdivides an edge, adds a leaf, or adds an
isolated vertex. Each blowup omitting its exceptional curve can lower
the first Betti number by at most one. The final graph is a tree and
there are $n-1-s$ later omissions. Therefore
\begin{equation}\label{m06:eq:bound-t}
 2(t-s)\le\sum_{p\in I}(r_p-1)\le 2(n-1)-s,
 \qquad 2t\le 3(n-1).
\end{equation}

There are no points of multiplicity $n$ or $n-1$. The former is excluded
by hypothesis, and in the latter case the remaining line would meet the
pencil in ordinary double points. Thus Hirzebruch's inequality in the
form of \cite[Theorem 2.2]{Liana} gives
\[
 \tfrac34 t_3\ge n+\sum_{r\ge5}(r-4)t_r.
\]
Combining with \eqref{m06:eq:bound-t} and the count
$\sum_r r(r-1)t_r=n(n-1)$ gives
\[
 \sum_{r\ge4}(8r-26)t_r\le n-9,\qquad
 (n-9)(n-1)\le\sum_{r\ge4}(r-3)(r+2)t_r .
\]
For $4\le r\le n$, $(r-3)(r+2)<(n-1)(8r-26)$. Hence $t_r=0$ for
$r\ge4$, and the two inequalities then force $n=9$. It follows that
$t=12$, all points are triple, and \eqref{m06:eq:bound-t} forces $s=8$.
All later exceptional curves belong to the boundary. If one of these
blowups took place off the boundary at that stage, an isolated
component would be added that could never reconnect with the other
components. Thus all later blowups take place on the boundary and
preserve the open complement.

To identify the line arrangement, choose the three lines through a
triple point as the first family. Exactly nine of the other triples
have a line in that family, since each line lies in four triples and
no pair occurs twice. Each remaining line meets those three lines
at three different points. The last two triples therefore partition
the other six lines into two further families. Any two lines from
different families meet on a line of the third family. The three family
vertices are noncollinear. Otherwise their common line could be put at
infinity and, in affine coordinates, the three families would have
equations $x\in A$, $y\in B$, and $x+y\in C'$, for three sets of size
three. The incidence $A+B\subseteq C'$ would make $B$ invariant under a
nonzero translation, which is impossible. Place the family vertices
at the coordinate vertices. The corresponding slope sets
$A,B,C'\subset\CC^*$ now satisfy $AB\subseteq(C')^{-1}$. Diagonal scaling
makes $1\in A\cap B$. It follows that $A=B=(C')^{-1}$, a three-element
set closed under multiplication, hence the cube roots of unity.
This is the dual Hesse arrangement used above.

Finally, in the labelling by $\FF^2$, the twelve triples are the twelve
affine lines, arranged in four parallel classes. If some parallel class
contained no retained point, then the three omitted triples in that
class would give three relations whose sum is the sum of all nine line
generators. This would make the square relation matrix from the homology
presentation singular over $\QQ$. The four retained points thus
correspond to one affine line in each parallel class. The four affine
lines must be concurrent, since three forming a triangle would give a
cycle in the boundary graph. Their common label marks a line of the
original arrangement, and the retained curves are exactly the four
over that line. Coordinate permutations and diagonal transformations
act transitively on the nine lines, yielding the claimed isomorphism.
\end{proof}

\subsection{The two elliptic product quotients}\label{m06:examples}

\begin{theorem}\label{m06:product}
Let $S$ be a smooth rational homology plane of log general type. If
$S$ has a finite \et\ cover isomorphic to a product of two smooth connected
curves, it is isomorphic to exactly one of $\Sx,\Sy$ constructed in
Section~\ref{m06:examples}. Both satisfy
\[
 \kappa(K_X+D/2)=2,\qquad
 (h^0,h^1,h^2)(X,T_X(-\log D))=(0,0,1)
\]
on their minimal completions. Their automorphism groups are
$(\ZZ/3)^2$ and $(\ZZ/2)^2$, respectively. For each surface and every
birational map $X\dashrightarrow\PP^2$, some boundary component has
image of degree at least three.
\end{theorem}

The construction is a version for punctured curves of the projective product-quotient construction studied in \cite{Cat}. We first exhibit the surfaces and calculate their invariants, and then prove that every finite \'etale product cover in the theorem reduces to one of these two models.

Suppose a finite group $G$ acts faithfully on each of two elliptic
curves $E_1,E_2$. Remove one orbit $P_i$ on each factor, writing
$U_i=E_i\setminus P_i$. Assume that both complete quotient curves are
rational and that the action on $U_1\times U_2$ is free. The quotient
$S$ is smooth and affine. It is a rational homology plane precisely if
\begin{equation}\label{m06:eproduct}
 |P_1|\,|P_2|=|G|.
\end{equation}
Indeed $H^1(U_i,\QQ)^G=H^1(U_i/G,\QQ)=0$ since $U_i/G\simeq\A^1$.
For a finite group the rational cohomology of a quotient is the
invariant cohomology, also in the branched case (by equivariant
triangulation and averaging). K\"unneth gives $H^1(S,\QQ)=0$ and
vanishing in degrees above two. Now apply multiplicativity of the
Euler characteristic for the free action.

\subsubsection{The Eisenstein curve}
Let $\omega$ be a primitive cube root of unity, put
$E=\CC/\ZZ[\omega]$, and choose $0\ne p\in\ker(1-\omega)$ on $E$.
On $E^2$ take
\[
 g(x,y)=(\omega x,\omega^{-1}y),\qquad
 b(x,y)=(\omega x+p,\omega y+p).
\]
They commute and generate $G\simeq(\ZZ/3)^2$. Remove
$P_1=\ker(1-\omega)$ from the first factor and
$P_2=\{y:(1-\omega)y=p\}$ from the second. Both sets are orbits of
size three. The four order-three subgroups are generated by $g,b,gb,g^{-1}b$.
The last two act by a nonzero translation on one factor. Any point
fixed by $g$ has first coordinate in $P_1$, and any point fixed by $b$
has second coordinate in $P_2$. The complete factor quotients are
rational by Riemann--Hurwitz. Thus
\[
 \Sx=\big((E\setminus P_1)\times(E\setminus P_2)\big)/G
\]
is a smooth rational homology plane.

\subsubsection{The Gaussian curve}\label{m06:gauss}
Put $E=\CC/\ZZ[i]$, $p=1/2$, $p'=i/2$ and $\epsilon=p+p'$ on $E$.
Write $T_v$ for translation by $v$, $r(z)=iz$, and
\[
 G=E[2]\rtimes\langle r\rangle,\qquad a=T_p,\qquad a'=T_{p'}.
\]
Thus $r$ exchanges $a$ and $a'$ by conjugation. The group has order
$16$. Set $P=\{z:(1-i)z\in\{p,p'\}\}$, a single orbit of size four.
Consider the automorphisms $\phi_\pm$ of $G$ defined by
\begin{equation}\label{m06:phi}
 \phi_\pm(a)=ar^2,\qquad \phi_\pm(r)=ar^{\pm1}.
\end{equation}
They send $a'$ to $a'r^2$ and preserve the defining relations
$a^2=(a')^2=r^4=1$, $[a,a']=1$, $rar^{-1}=a'$ and
$ra'r^{-1}=a$. The identity $\phi_-\phi_+=\operatorname{Ad}(r)$
also verifies invertibility.

The complete factor quotient is rational. Its branch orders are
$4,4,2$, with inertia represented by $r,ar,ar^2$ respectively.
Indeed $T_vr$ has two fixed points for any $v\in E[2]$. The four
order-four stabilizers split into two conjugate pairs according as
$v\in\{0,\epsilon\}$ or $v\in\{p,p'\}$. The second pair belongs
to $P$. The involutions with derivative $-1$ and shifts $p,p'$
give the remaining orbit of size eight. All other nontrivial
stabilizers are subgroups of these cyclic groups.

Use the graph action $h\cdot(x,y)=(h x,\phi_+(h)y)$.
It is free on $(E\setminus P)^2$ since $\phi_+(r)=ar$ and
$\phi_+(ar^2)=a'$ take the two interior inertia classes to a
puncture stabilizer and to a translation. The nontrivial powers of
the puncture stabilizers fix only punctures, as follows from
$(ar)^2=T_\epsilon r^2$ and its four fixed points. By
\eqref{m06:eproduct}, $\Sy=(E\setminus P)^2/G$ is a smooth rational
homology plane.

\subsubsection{Minimal boundaries, negativity and automorphisms}\label{m06:boundary}

Take the minimal resolution $X\to Y=(E\times E)/G$. Include in $D$
all exceptional curves and the strict transforms $V,H$ of the images
of $P_1\times E$ and $E\times P_2$, respectively. The two factor
actions are faithful, so the quotient is unramified in codimension one.
All singularities lie on the two boundary images. The corner set
$P_1\times P_2$ is a single free orbit. In the first example this
uses $\langle g\rangle\cap\langle b\rangle=1$, and in the second it
uses $\phi_+(ar)=r^3$ and the disjointness, away from the identity,
of the two classes of order-four subgroups. Thus $V$ and $H$ meet
once transversely at a smooth point.

The normalizations of the two boundary images are quotients of $E$
by the puncture stabilizers on the opposite factors. They are
rational. Singularities along each arise at the branch points of that
elliptic quotient, with orders $(3,3,3)$ or $(4,4,2)$. Along $V$ the
two local characters are inverse, since the stabilizer is generated,
up to conjugacy, by $g$ or by $(ar,r^3)$. Along $H$ they are equal,
since the generators there are $b$ or $(r,ar)$. At order two the
two types coincide. The Hirzebruch--Jung resolution at order $d$ for
inverse characters is a chain of $d-1$ curves of square $-2$. For
equal characters the resolution is one curve of square $-d$. The
image of a coordinate axis meets the terminal component transversely
on the resolution. These statements also follow from the continued
fractions $d/(d-1)=[2,\ldots,2]$ and $d/1=[d]$.

The boundary images on $Y$ have rational self-intersection zero,
by pullback to disjoint translates in the product. An inverse-character
chain contributes $(d-1)/d$ to the correction from the strict transform
to the rational pullback, and a scalar singularity contributes $1/d$.
These numbers are the first diagonal entries of the inverses of the
negatives of the corresponding chain matrices. Hence $V^2=-2$,
$H^2=-1$ in both cases. They both have valence four, so the pairs
are minimal log smooth. Figure~\ref{m06:fig} depicts the two trees.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.72cm,y=.68cm,
  n/.style={circle,draw=blue!35!black,fill=blue!4,minimum size=5.4mm,
            inner sep=0pt,font=\scriptsize},
  core/.style={n,fill=blue!14},
  t/.style={n,fill=teal!20},
  e/.style={line width=.5pt,black!65}]
\foreach \j/\x/\b/\a in {9/0/2/3,16/10/3/4}{
\begin{scope}[shift={(\x,0)}]
\node[core] (V) at (-.75,0) {$-2$};
\node[core] (H) at (.75,0) {$-1$};
\draw[e] (V)--(H);
\node[above=2pt of V] {$V$};
\node[above=2pt of H] {$H$};
\foreach \k in {-1,0,1}{
\pgfmathtruncatemacro{\len}{\j==16 && \k==0 ? 1 : \b}
\foreach \i in {1,...,\len}{
  \node[n] (V\k-\i) at (-.9-1.1*\i,\k) {$-2$};
  \ifnum\i=1\draw[e] (V)--(V\k-\i);\else
  \pgfmathtruncatemacro{\pre}{\i-1}
  \draw[e] (V\k-\pre)--(V\k-\i);\fi}
\pgfmathtruncatemacro{\val}{\j==16 && \k==0 ? 2 : \a}
\ifnum\val=2\node[n] (h\k) at (2,\k) {$-2$};\else
\node[t] (h\k) at (2,\k) {$-\val$};\fi
\draw[e] (H)--(h\k);}
\node at (-.35,-1.96) {$S_{\j}$};
\end{scope}}
\end{tikzpicture}
\caption{Self-intersections in the minimal boundaries. The tips of
square $-3$ or $-4$ make up the divisor $L$.}\label{m06:fig}
\end{figure}

The canonical class of $Y$ is numerically trivial by finite pullback.
Resolving an inverse-character singularity has discrepancy zero. For a
scalar singularity with exceptional curve $L_i$ of square $-d$, adjunction
gives discrepancy $-(d-2)/d$. Thus for $\Sx$ the sum $L$ of the three
$(-3)$-tips satisfies $L\equiv-3K_X$. For $\Sy$ the sum of the two
$(-4)$-tips satisfies $L\equiv-2K_X$. Lemma~\ref{m06:degree} gives the
plane-degree obstruction. A birational morphism would send the three
tips to curves of total degree $9$ or the two tips to curves of total
degree $6$, respectively. Neither total can be reached using only
points, lines and conics.

For $\Sx$, $2K_X+D\equiv D-2L/3$ is big by the positive coefficient
criterion in Section~\ref{m06:tools}. For $\Sy$, $2K_X+D\equiv D-L$.
Give $V,H$ weight one, the two length-three arms weights
$3/4,1/2,1/4$ outwards from $V$, the two single $(-2)$-tips weight
$1/2$, and the $(-4)$-tips weight zero. This divisor has square
$3/2$ and is nef by direct intersection with the boundary and
effectivity elsewhere. It is big and dominated by $D-L$.
This proves bigness in both cases and also $\overline\kappa=2$.

Eliminating all arms in the Gram matrix leaves the matrix with
diagonal zero and off-diagonal one. Each arm has absolute determinant
its branch order. Hence the two absolute determinants are $27^2$
and $32^2$, respectively. By \eqref{m06:det} these distinguish the surfaces.
For $\Sx,\Sy$, the pairs $(K_X^2,K_X\cdot D)$ are $(-1,2)$ and $(-2,3)$, respectively. Formula~\eqref{m06:numerics} gives $\chi(X,T)=1$ and $(K_X+D)^2=-1$ for both.

By \cite[Lemma 2.1]{Pelka} every automorphism extends to $(X,D)$.
This group is finite. Indeed it preserves an ample class obtained
by summing the orbit of an ample integral class, since the boundary
basis is permuted. Numerical equivalence agrees with linear equivalence
on $X$. Thus the group is algebraic of finite type, by a projective
embedding and preservation of $D$. A nonzero element in its Lie algebra
would give a nonconstant entire curve in $S$ by exponentiation. Every
entire map lifts to the universal cover, a bidisk, so is constant.
In particular $h^0(T_X(-\log D))=0$, and the Euler characteristic
forces $h^2\ge1$.

The group preserves $V,H$ individually. Restriction to them is
faithful, since an element fixing both pointwise has identity derivative
at their transverse intersection and finite order, hence is the
identity by local linearization. On either component the image is a
finite subgroup of the affine group fixing the common node at infinity.
Such a group is cyclic by translating its common finite fixed point to
zero. It permutes the three attaching points faithfully, so has order
at most three. In the Gaussian case one point is distinguished by
its arm type, giving order at most two. Conversely the center of $G$,
acting on just one factor, commutes with the graph action and acts
faithfully on the quotient. Its order is nine or four, with center
$G$ or $\langle T_\epsilon,r^2\rangle$, respectively. Both upper
bounds are attained. This proves all the assertions about the
individual automorphism groups.

It remains to distinguish infinitesimal rigidity from the nonvanishing
of the obstruction space. Put $A=E_1\times E_2$ and
$B=(P_1\times E_2)\cup(E_1\times P_2)$. Pull back sections on $X$
away from the exceptional curves, via the \'etale part of $A\to Y$.
The complement of its domain in $A$ is finite, so sections extend
there since the target sheaf is locally free. By Serre duality this
gives an injection
\[
 H^2(X,T_X(-\log D))^*\lhook\joinrel\longrightarrow
 H^0(A,\Omega_A^1(\log B)\otimes K_A)^G .
\]
Write $\rho_i$ for the character on the invariant differential of
$E_i$ and $\delta_K=\rho_1\rho_2$ for the character on $H^0(K_A)$.
By the product decomposition the space on the right is the
$G$-invariant part of
$\bigoplus_i H^0(E_i,K_{E_i}(P_i))\otimes\delta_K$.
For each summand before twisting, the residue theorem gives an exact
sequence whose subspace is the character $\rho_i$ of the holomorphic
forms and whose quotient is the sum-zero subspace of the permutation
representation on $P_i$. Indeed the residues sum to zero and the
codimension-one image follows from Riemann--Roch. Because
$\delta_K$ is nontrivial, the twisted residue subspace has one
invariant exactly when $\delta_K$ restricts trivially to the
stabilizer of a puncture, by transitivity and Frobenius reciprocity.

For $\Sx$ we have $\delta_K(g)=1$ and $\delta_K(b)=\omega^2$.
The two puncture stabilizers are $\langle g\rangle,\langle b\rangle$.
Neither $\rho_i\delta_K$ is trivial, by evaluation on $g$. For $\Sy$
we have $\delta_K(a)=\delta_K(r)=-1$. The stabilizers in the common
group are conjugate to $\langle ar\rangle,\langle r\rangle$.
Neither $\rho_i\delta_K$ is trivial, by evaluation on $r$. In each
example the upper bound on $h^2$ is therefore one. Together with
$h^0=0$ and $\chi=1$ this gives $h^1=0$, $h^2=1$. No inference of
an actual obstructed deformation is made from the nonzero
obstruction space.

\subsubsection{The integral homology groups}\label{m06:product-hom}

The integral computation gives the
invariant factors of $H_1(\Sx,\ZZ)$ and $H_1(\Sy,\ZZ)$ as $(3,3,3)$
and $(4,8)$, respectively. The following presentation specifies the calculation in \texttt{homology.py}. Each orbifold factor group is the free product of two cyclic
inertia groups, since its quotient is a once-punctured sphere with two
cone points. In their direct product, given by four power relations
and four cross-factor commutation relations, the fundamental group of
$S$ is the inverse image of the diagonal under the two quotient
homomorphisms to $G$, with the second action expressed in the
coordinates of the first. To see this, use the action on the product
of the universal covering disks. This inverse image acts freely
there with quotient $S$. Its cosets are indexed by $G$, with action
$(l,r)\cdot z=lzr^{-1}$. Lifting the presentation complex to these
cosets, collapsing a spanning tree, and taking the Smith form of
the cellular relation matrix computes the claimed factors. Their
products also follow from the boundary intersection determinants
without any group calculation.

\subsection{Classification of finite product covers}\label{m06:productclass}

\subsubsection{Reduction of product covers to branch orders}\label{m06:reduction}

We now prove exhaustiveness. Suppose $U_1\times U_2\to S$ is any
finite \et\ product cover as in Theorem~\ref{m06:product}. Both curves are
affine by affineness of $S$, and $e(U_1)e(U_2)$ equals the cover degree.
The only positive Euler characteristic case would give two affine
lines and degree one, impossible in log general type. Both curves are
therefore hyperbolic. Their analytic universal covers are disks.

We may replace the product cover by a Galois product cover. Indeed
the universal cover of $S$ is a bidisk, and its holomorphic
automorphisms preserve the factors up to permutation. The normal
core of the finite-index subgroup $\pi_1(U_1)\times\pi_1(U_2)$ in the
deck group is an intersection of finitely many conjugates, each a
product subgroup. The core is therefore a product of finite-index
subgroups of the two curve groups. The corresponding finite
coverings are algebraic by Riemann existence. This gives a product
on which the finite deck group $\Gamma$ acts freely, possibly
interchanging the two factors. The algebraic action respects the
analytic splitting by the bidisk automorphism description.

Denote the factor-preserving subgroup by $G$ and put
$\delta=[\Gamma:G]\in\{1,2\}$. The kernels on the two factors act
freely on the opposite factors and commute. Their product is normal
in $\Gamma$ and quotienting by it again gives a product of affine
curves with a free action of the residual group. The two residual
factor actions of its factor-preserving subgroup are faithful.
Indeed a map inducing the identity on a curve quotient belongs to
the corresponding curve deck group. Reuse the letters $G,\Gamma,U_i$
after this reduction. The reduced curves are still hyperbolic.

Write $n=|G|$. Since $H^1(S,\QQ)=0$, each $H^1(U_i,\QQ)^G=0$.
For $\delta=2$ this follows because the residual involution exchanges
the two invariant summands, whose diagonal gives the full invariants.
Thus $U_i/G\simeq\A^1$, so the removed set in the completion of
each $U_i$ is a single orbit. Let $s=(m_1,\ldots,m_k)$ list the
interior branch orders of the first quotient in nondecreasing order,
and let $t$ be the list for the second. Set
\[
 w(s)=k-1-\sum_j 1/m_j,\qquad M_s=\max_j m_j .
\]
Riemann--Hurwitz gives $e(U_1)=-n w(s)$ and similarly for $U_2$.
Freeness on the product implies
\begin{equation}\label{m06:arith}
 n w(s)w(t)=\delta,\qquad ab\mid n\quad(a\in s,\ b\in t).
\end{equation}
Indeed for every two interior orbits of sizes $n/a,n/b$, the
product orbit set has size divisible by $n$. Equivalently for
freeness, the unions of all conjugates of the interior inertia
subgroups on the two sides intersect only in the identity.
On each side $G$ is generated by the branch monodromies of the
interior points, with puncture monodromy the inverse of their product
in a suitable order.

One has $w(s)>0$, $w(s)\ge1/6$ and $w(s)M_s\ge1/2$, by considering
$k=2$ and $k\ge3$ separately. Thus $n\le36\delta$. If $\delta=1$,
\eqref{m06:arith} gives $w(s)M_s\le2$ and likewise for $t$.
If $\delta=2$, then $s=t$ and $w(s)M_s\le\sqrt2$.
In particular $k\le4$ and $M_s\le6$ in either case, by
$w(s)\ge k/2-1$ and $w(s)\ge 1/2-1/M_s$.
The full list with $0<w(s)M_s\le2$ is
\[
 23,\ 24,\ 25,\ 26,\ 33,\ 34,\ 44,\ 222,\ 223,\ 2222 ,
\]
where consecutive digits give the entries. Substituting in
\eqref{m06:arith} gives Table~\ref{m06:table}, up to interchanging factors.
\begin{table}[htbp]
\centering
\caption{Possible orders and interior signatures. Mixed means that
some elements exchange the factors.}\label{m06:table}
\small
\begin{tabular}{rrr@{\qquad}rrr@{\qquad}rr}
\toprule
\multicolumn{6}{c}{Factor preserving, $\delta=1$}
 &\multicolumn{2}{c}{Mixed, $\delta=2$}\\
\cmidrule(lr){1-6}\cmidrule(lr){7-8}
$n$&$s$&$t$&$n$&$s$&$t$&$n$&$s=t$\\
\midrule
4&222&222&12&24&33&8&222\\
6&33&222&16&24&24&18&33\\
8&24&222&18&23&33&32&24\\
9&33&33&24&23&24&72&23\\
12&23&222&36&23&23&&\\
\bottomrule
\end{tabular}
\end{table}

\subsubsection{Groups and elliptic curve actions}\label{m06:groups}

\begin{lemma}\label{m06:36}
A group of order $36$ cannot be generated by two elements of orders
dividing $2,3$, respectively.
\end{lemma}
\begin{proof}
If the Sylow $3$-subgroup is normal, the quotient of order four
would be generated by a single involution. Otherwise there are four
Sylow $3$-subgroups. Conjugation on them has transitive image
containing an element of order three, since an involution alone
cannot act transitively. Its order divides $36$ and $24$ and is
a multiple of $12$, hence the image is $A_4$. The kernel has order
three and is central, as $A_4$ has no quotient of order two. The
preimage of the normal Klein four group is a direct product of this
kernel with a Sylow $2$-subgroup, so the latter is characteristic
in that preimage and normal in the whole group. The quotient of
order nine would then be generated by a single element of order
dividing three.
\end{proof}

\paragraph{Exclusions for factor-preserving actions}
For $n=4$, each generating system of involutions must use at least
two distinct ones, and there are at most three. For $n=6,18$, the
Sylow $3$-subgroup is normal, precluding generation by elements of
order three. For $n=8$, generation by involutions and the presence
of order four require the dihedral group of order eight. Generation
by involutions requires both reflection classes, and generation by
elements of orders two and four requires one reflection. These
requirements violate disjointness of interior inertia.

For $n=12$, a normal Sylow $3$-subgroup precludes generation by
orders $2,3$ or $3,3$. Otherwise the conjugation action on the
four Sylow $3$-subgroups gives $A_4$ (the kernel has order dividing
three and cannot contain all four subgroups). This group has no
element of order four and is not generated by involutions.
For $n=24$, normality of the Sylow $3$-subgroup again contradicts
generation by orders $2,3$. Otherwise the transitive action on four
such subgroups has image $A_4$ or $S_4$ by the generation condition.
The image $A_4$ cannot be generated by elements of orders dividing
two and four. In $S_4$ the involution paired with a $3$-cycle is a
transposition by parity. The disjoint involution paired with a
$4$-cycle must therefore be a double transposition. Such a pair
does not generate $S_4$ since its image modulo the normal Klein
four group is cyclic. Lemma~\ref{m06:36} excludes $n=36$.

\paragraph{Order nine}
Each generating pair has two elements of order three, so $G\simeq
(\ZZ/3)^2$. The two generators on either side are independent.
Their product has order three, giving three punctures and a curve of
genus one, since $e(U_i)=-3$. The presence of a fixed-point
automorphism of order three gives the Eisenstein elliptic curve.
There are four subgroups of order three. On either side two are
interior inertia, one is puncture inertia and one is the kernel
of the derivative character, acting by translations. The interior
sets are complementary by freeness. Thus the two puncture subgroups
are distinct, as are the two translation subgroups. On each puncture
subgroup both derivative characters are nontrivial.
The characters are independent, so on one puncture subgroup they
are equal and on the other inverse. Exchange factors if necessary
so the first puncture subgroup has inverse characters.

Choose a generator $g$ of this subgroup and place its fixed points
at the origins on the two factors, obtaining derivatives
$(\omega,\omega^{-1})$. Choose the generator $b$ of the other
puncture subgroup with derivatives $(\omega,\omega)$. Commutation
forces its two shifts to be in $\ker(1-\omega)$ and faithfulness
forces both to be nonzero. Changing signs independently on the
curves makes them both $p$. The punctures on each factor are
exactly the fixed points of its puncture subgroup. This gives $\Sx$.

\paragraph{Order sixteen}\label{m06:sixteen}
An element of order eight in $G$ would generate an index-two
cyclic subgroup. All elements of order four would then square to
its unique involution, contradicting disjointness. This also rules
out order sixteen. If $d$ is the puncture order, Riemann--Hurwitz
gives $2g-2=4-16/d$ for the complete factor, hence $d=4$ and
$g=1$. The interior order-four element has a fixed point and
identifies the curve with the Gaussian elliptic curve. Normalize
its stabilizer to $\langle r\rangle$ by a choice of origin and
generator. The translation kernel has order four and is $i$-stable.
It cannot be cyclic since no unit modulo four squares to $-1$.
Thus it is $E[2]$. The remaining order-four orbit is the deleted one,
exactly as in Section~\ref{m06:gauss}.

It remains to identify the graph between two copies of $G$. For an
isomorphism $\theta$ defining a free graph action, $\theta(r)$ belongs
to the puncture class, hence equals $T_v r^{\pm1}$ with $v=p,p'$.
The noncentral involution $ar^2$ belongs to interior inertia.
Its image must be a noncentral translation since the puncture squares
are central and all other nontranslation involutions belong to
interior inertia. Thus $\theta(a)$ is $T_w r^2$ with $w=p,p'$.
Conjugating in the second factor by $r$ can set $w=p$.
Conjugation by $a$ then switches the shifts $p,p'$ of
$\theta(r)$ without changing $\theta(a)$. We obtain $\phi_+$ or
$\phi_-$ of \eqref{m06:phi}. Interchanging the factors inverts the
isomorphism and $\phi_-\phi_+=\operatorname{Ad}(r)$, so both
give $\Sy$.

\subsubsection{Exclusion of mixed actions}\label{m06:mixed}

Suppose $\delta=2$ and let $\alpha$ be conjugation on $G$ by an
element exchanging the factors. The two actions are related by
$\alpha$ up to identifications of the curves. In particular
$\alpha^2$ is inner. A mixed involution on a product has a fixed
graph and is impossible here.

\begin{lemma}\label{m06:involution}
In the mixed case $G$ has a central involution $u$ fixed by
$\alpha$. On either curve its fixed set equals the puncture set.
\end{lemma}
\begin{proof}
Compactify both curves, then take the quotient of their product
by $\Gamma$. All vertical and horizontal puncture curves have a
single irreducible image, since punctures form one orbit on each
side. At every pair of punctures the stabilizer must contain an
element exchanging the axes. Otherwise the stabilizer is
factor-preserving, cyclic and faithful on both tangent lines.
The two local branches of the same global boundary curve are
then distinct. On a log resolution they are joined by a chain
of exceptional curves, giving a cycle in the dual graph. This
follows from the cyclic quotient resolution with its two coordinate
axes. In the smooth case one simply blows up the node. The cycle
contradicts the tree property in Section~\ref{m06:tools}.

A stabilizing mixed element has even order, and its square must
have even order as well, since otherwise an odd power is a mixed
involution. Thus the two puncture stabilizers in $G$ share an
involution. They are cyclic. Varying one puncture at a time
shows that the same involution $u$ lies in all the puncture
stabilizers on both sides. This characterization gives centrality
and $\alpha(u)=u$. If it fixed an interior point on one side,
the exchange would give an interior fixed point on the other,
contradicting freeness.
\end{proof}

Order $18$ again fails because the Sylow $3$-subgroup is normal.
Order $72$ fails by applying Lemma~\ref{m06:36} to $G/\langle u\rangle$.
For order $8$ the only groups generated by involutions are
the dihedral and elementary abelian groups. The dihedral case
would require both actions to use both reflection classes.
In the elementary abelian case each interior triple is a basis.
Since $(\alpha-1)^2=0$ on $\mathbb F_2^3$, the fixed space has
dimension at least two. Two disjoint bases interchanged by
$\alpha$ would require six nonfixed elements, but there are
at most four.

It remains to treat order $32$. Write the interior generators
as $x,y$ of orders $2,4$ and let $d$ be the order of $xy$.
Then $2g-2=8-32/d$, so $d\ge4$. An element of order $16$ would
force all order-four squares to coincide by the index-two
argument of Section~\ref{m06:sixteen}. Order $32$ would also give
an element of order $16$. Thus $d=4$ or $8$.

If $d=4$, the curve has genus one. The derivative group has order
four, since $y$ has order four and fixes a point. The translation
kernel therefore has order eight. Since $u$ fixes a point,
its derivative is $-1$. Centrality would force every translation
in the group to have order dividing two, an impossibility.

If $d=8$, the curve has genus three, with four punctures. Taking
the quotient by $u$ gives an elliptic curve by Riemann--Hurwitz
and Lemma~\ref{m06:involution}. The group $\bar G=G/\langle u\rangle$
acts faithfully on this curve. The interior inertia orders remain
$2,4$ since $u$ fixes no interior points. Puncture inertia now
has order four. As in Section~\ref{m06:sixteen}, this elliptic action
identifies $\bar G$ with $E[2]\rtimes\langle r\rangle$ on the
Gaussian curve. Every order-four element of $\bar G$ is conjugate
to $\bar y^{\pm1}$ or to $(\overline{xy})^{\pm1}$. All lifts of
the first type have order four, and all lifts of the second have
order eight, since two lifts differ by the central involution.
As $\alpha$ preserves $u$, the image of $\alpha(y)$ in $\bar G$
must have order four and be of the first type. Thus $\alpha(y)^2$
is conjugate to $y^2$ in $G$, again contradicting disjoint
interior inertia. This completes Theorem~\ref{m06:product}.

\subsection{Two nodal cubics and an infinite family}\label{m06:cubics}

\begin{theorem}\label{m06:thm:cubic}
For every \(a,b\ge2\) there is a smooth rational homology plane \(U_{a,b}\) with minimal log smooth completion \((X,D)\). It satisfies
\[
H_1(U_{a,b},\ZZ)\simeq\ZZ/a\oplus\ZZ/b,\qquad H_i(U_{a,b},\ZZ)=0\quad (i\ge2).
\]
Two specified boundary curves have plane images of total degree at least six under every birational map \(X\dashrightarrow\PP^2\), with a point counted as degree zero. One birational morphism has boundary images consisting of a line and two cubics. Every rational ruling has at least five punctures on its general fiber, and one has exactly five. Moreover
\[
\kk(K_X+D/2)=2,\qquad (h^0,h^1,h^2)(T_X(-\log D))=(0,0,1).
\]
The unweighted core graph is independent of \(a,b\).
\end{theorem}

Fixing $a=2$ and letting $b$ vary gives infinitely many pairwise nonisomorphic surfaces. Towers obtained by changes along a boundary already appear in \cite{TD92,Pelka}. Here the same two curves continue to obstruct a lines-and-conics model at every stage.

\subsubsection{The two cubics and the boundary at infinity}
In coordinates \([x:y:z]\), put
\[
G=y^2z-x^3+3xz^2,\qquad C_t=\{G=t z^3\},\qquad \ell=\{z=0\}.
\]
The fibers \(C_+=C_2\), \(C_-=C_{-2}\) have affine equations \(y^2=(x-1)^2(x+2)\) and \(y^2=(x+1)^2(x-2)\). Each is an irreducible rational cubic with a single ordinary node at \((1,0)\), respectively \((-1,0)\). Their only intersection is \(P=[0:1:0]\). In the chart \(y=1\), with coordinates \(u=x,v=z\), their branches are smooth, transverse to the \(v\)-axis, and satisfy
\[
v-u^3+3uv^2-tv^3=0,\qquad v=u^3-3u^7+tu^9+O(u^{10}).
\]
In particular they have contact three with \(\ell\) and mutual contact nine. Equivalently the local intersection ideal for the pencil is \((G,z^3)\) of colength nine.

\begin{lemma}\label{m06:lem:uniqueness}
Up to an affine change of coordinates, \(C_+,C_-\) are the only unordered pair of irreducible nodal plane cubics that are disjoint on the affine plane, each with its node in the affine plane and only one point on the line at infinity.
\end{lemma}
\begin{proof}
Bézout forces the two points at infinity to coincide, say at \(P\). It is smooth on both cubics. The second cubic and the cube of the line at infinity cut out the same Cartier divisor \(9P\) on the first cubic. Their sections are proportional there since their ratio is a global unit on an integral projective curve. Their cubic equations therefore span a pencil containing \(z^3\). Put \(P=[0:1:0]\). The equation at \(z=0\) is a nonzero multiple of \(x^3\), and smoothness at \(P\) forces a nonzero \(y^2z\) term. Completing the square in \(y\), translating \(x\) and rescaling put the entire pencil in the form \(y^2=x^3+A x+t\). Having two nodal fibers forces \(A\ne0\), and a further scaling sets \(A=-3\). The two critical values are then exactly \(t=\pm2\).
\end{proof}

Blow up their successive common points nine times to obtain \(R\to\PP^2\). Both cubics have multiplicity one at each center. The fiber class is \(F=3h-e_1-\cdots-e_9=-K_R\), where \(h\) and the \(e_i\) denote total pullback classes. The reduced inverse image \(I\) of \(\ell\) has components \(\ell',E_1,\ldots,E_9\). The first three centers lie on the strict transforms of \(\ell\). After the third blowup the branch meets \(E_3\) away from its two intersections with older components. Each subsequent center is a smooth point of the most recent exceptional curve. Hence \((\ell')^2=E_1^2=\cdots=E_8^2=-2\) and \(E_9^2=-1\). The two cubics now meet \(E_9\) transversely in distinct smooth points of \(I\), and miss its other components.

Next blow up each affine node once, obtaining \(X_0\), and leave the two new exceptional curves outside the boundary. Denote the strict cubics by \(L_+,L_-\), the resulting boundary by \(D_0=I+L_++L_-\), and \(L=L_++L_-\). The two curves are disjoint \((-4)\)-curves. Multiplicity two at each node gives the key identity
\begin{equation}\label{m06:eq:seed}
L\sim-2K_{X_0}.
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.67cm,every node/.style={font=\small},dot/.style={circle,fill=ink,inner sep=1.9pt},special/.style={circle,fill=accent,inner sep=2.3pt}]
\draw[ink,semithick] (0,0)--(8,0) (2,0)--(2,1.25) (8,0)--(9,0.95) (8,0)--(9,-0.95);
\foreach \i in {0,1,2,3,4,5,6,7}{\node[dot] at (\i,0){};}
\node[special] at (8,0){};\node[dot] at (2,1.25){};\node[special] at (9,0.95){};\node[special] at (9,-0.95){};
\foreach \i/\s in {0/1,1/2,2/3,3/4,4/5,5/6,6/7,7/8,8/9}{\node[below] at (\i,-0.07){$E_{\s}$};}
\node[above] at (2,1.25){$\ell'$};\node[right] at (9.05,0.95){$L_+$};\node[right] at (9.05,-0.95){$L_-$};
\end{tikzpicture}
\caption{\label{m06:fig:cubics}The boundary of \(U_{2,2}\). The only boundary \((-1)\)-curve is \(E_9\), which has three neighbours. Each \(L_\pm\) has square \(-4\). Every other component has square \(-2\).}
\end{figure}

\paragraph*{The two parameters}
At the positive node make \(a-2\) further blowups. Choose one of the two points where the strict cubic meets the first exceptional curve. Blow up there, and each time thereafter blow up the intersection of the cubic with the newest exceptional curve. Include every exceptional curve over this node except the last in the boundary. If \(a=2\) only the initial node blowup is made and its exceptional curve is omitted. Make the same construction at the negative node with \(b-2\) further blowups. Either branch choice works in the assertions. Call the result \((X,D)\), and set \(U_{a,b}=X\setminus D\).

On the positive side a chain of \(a-2\) curves of square \(-2\) attaches to \(L_+\), whose square is now \(-(a+2)\). The first retained curve meets the cubic at the unchosen branch. Later blowups occur away from earlier exceptional curves. The negative side has the analogous chain. Thus \(D\) is a connected rational SNC tree. Its only \((-1)\)-curve, \(E_9\), has valence three, proving minimality. On either side the entire twig ending beyond the cubic becomes one vertex in the core graph. All other vertices and edges are unchanged. This uses the core graph of \cite[\S2A]{Pelka}, which retains the internal chain between branching vertices.

\subsubsection{Homology, plane models and rational rulings}
To apply the integral criterion of Section~\ref{m06:tools}, compute the boundary lattice in a blowup basis. The ten components of \(I\) give an integral basis of the pullback of \(\Pic(R)\), with classes \(h-e_1-e_2-e_3,\ e_i-e_{i+1}\ (1\le i\le8),\ e_9\). Write \(s_0,\ldots,s_{a-2}\) for the total exceptional classes over the positive node. The retained exceptionals have classes \(s_j-s_{j+1}\). The cubic has class \(F-2s_0-\sum_{j=1}^{a-2}s_j\). Thus the only surviving generator from that node has relation \(a s_0=0\). The negative node contributes an independent generator of order \(b\). These are all generators and relations. There are as many boundary components as the Picard rank, so the kernel vanishes. This proves the integral and rational homology claims.

\paragraph*{The plane degree bound}
Let \(W\to X_0\) be any sequence of point blowups and \(L_W\) the strict transform of \(L\). Equation~\eqref{m06:eq:seed} implies
\begin{equation}\label{m06:eq:effective}
L_W+2K_W\sim A,\qquad A\ge0\ \text{exceptional over }X_0 .
\end{equation}
Indeed a blowup of a point of multiplicity \(d\) on the current strict transform changes the left hand side into its pullback plus \((2-d)E\). Here even \(d\le1\), since the two components are smooth and disjoint on \(X_0\). Resolving a birational map \(X\dashrightarrow\PP^2\) gives such a \(W\) with a morphism \(v:W\to\PP^2\). For the nef pullback \(M=v^*[\mathrm{line}]\), the canonical intersection is \(K_W\cdot M=-3\). Hence
\[
\deg v_*L_W=L_W\cdot M=6+A\cdot M\ \ge6 .
\]
Noncontracted prime curves have degree one over their images under a birational morphism. The original blowdown to \(\PP^2\) maps the two distinguished components to the original cubics, and the only other image curve is \(\ell\). The minimum possible maximal degree is therefore three, including if arbitrary birational maps are allowed.

The multiplicity criterion of Section~\ref{m06:crem} gives a second proof. The union of the two cubics has degree six and strict-transform multiplicities at most two, including at all infinitely near base points.

On \(X_0\), the complete system \(|-2K_{X_0}|\) consists only of \(L\), since negative intersection forces each of its two disjoint \((-4)\)-components to be fixed. At the first further blowup the center has multiplicity one on this unique divisor, whereas a section of \(-2K\) on the blowup would require multiplicity at least two. Later blowups cannot restore such a section, by pushforward. Thus \(|-2K_X|=\varnothing\) throughout the family except at \(a=b=2\).

\paragraph*{Bigness and the fiber bound}
On \(X\), \(2K_X+D\) is equivalent to an effective divisor containing \(I\), by \eqref{m06:eq:effective}. Some positive integral multiple of \(I\) dominates the total pullback of \(\ell\), a big divisor. This proves that \(K_X+D/2\), and consequently \(K_X+D\), are big.

For a rational ruling of \(U_{a,b}\), complete the base and resolve its map by blowups over \(D\). A general complete fiber \(B\) is nef, smooth rational and has \(B^2=0\). Adjunction gives \(K_W\cdot B=-2\), so \eqref{m06:eq:effective} gives \(L_W\cdot B\ge4\). The full inverse image of \(\ell\) is boundary and meets \(B\), since the moving curve \(B\) has a positive-degree image in the original plane. Its support shares no component with \(L_W\). A general fiber avoids boundary nodes and meets horizontal components transversely in characteristic zero. These give at least five distinct punctures. Conversely the affine coordinate \(x\) on \(U_{a,b}\) gives a ruling. A general affine vertical line meets each cubic at two distinct points, misses both nodes and has one point at infinity. Its fiber is exactly five-punctured.

\subsubsection{Cohomology along the cubic family}
On \(X_0\), \eqref{m06:eq:seed} gives \((0,0,1)\) by Theorem~\ref{m06:thm:double}. At a further blowup center let \(A\) be the newest exceptional curve outside the boundary. It is a \((-1)\)-curve and \(D+A\) is SNC, also when \(A\) meets a single component twice. The quotient of \(T_X(-\log D)\) by \(T_X(-\log(D+A))\) is \(N_{A/X}=\mathcal O_{\PP^1}(-1)\), which has no cohomology. Now blow up the chosen node of \(D+A\) with full boundary and then remove the newest \((-1)\)-curve from that boundary. The two operations preserve logarithmic tangent cohomology by the logarithmic pullback and normal sequence proved in Section~\ref{m06:logrig}. Induction proves the last cohomology assertion in Theorem~\ref{m06:thm:cubic}.

\subsection{Reduced anticanonical multiples and the triple cover}\label{m06:cover}
The divisor that gave the plane-degree obstruction in Section~\ref{m06:tools} imposes strong restrictions on the completion. We first determine which positive multiples can occur. We then classify the triple-cover case.

\begin{proposition}\label{m06:pos}
Let $(X,D)$ complete a smooth rational homology plane of log general type. If $0<J\le D$ is reduced and $J\equiv-qK_X$ for a real $q>0$, then $q=2$ or $q=3$.
\end{proposition}
\begin{proof}
Write $c$ for the number of connected components of the forest $J$. Then $(K_X+J)\cdot J=-2c$, so $q(q-1)K_X^2=-2c$. The value $q=1$ is impossible. If $q>1$, we have $K_X^2<0$. A rational surface with negative canonical square cannot be minimal, so contains a $(-1)$-curve $E$. Consequently $q=J\cdot E$ is an integer. For a component $C\subset J$ of valence $v$ in $J$, adjunction yields
\begin{equation}\label{m06:adj}
 C^2=-2+\frac{v-2}{q-1}.
\end{equation}
A tree of more than one vertex has a tip of valence one, forcing $q=2$. If all vertices are isolated, integrality in \eqref{m06:adj} gives $q=2$ or $3$.

Suppose $0<q<1$. Since $q(1-q)\le1/4$ and $K_X^2\le9$, we must have $c=1$ and $K_X^2\in\{8,9\}$. If $J=D$, then $K_X+D\equiv-(1-q)J/q$ cannot be big. Otherwise $\rho(X)=10-K_X^2$ and the boundary basis property force $\rho(X)=2$, $K_X^2=8$, $q=1/2$, and $D=J+B$ with its two components meeting once. Now $K_X\cdot B=-2$, so $B^2=0$ by adjunction. The nef curve $B$ satisfies $(K_X+D)\cdot B=-1$, excluding log general type.
\end{proof}

\begin{theorem}\label{m06:anti}
Let $(X,D)$ be a minimal log smooth completion of a smooth rational
homology plane. If a nonzero reduced subdivisor $L\le D$ satisfies
$L\equiv -qK_X$ numerically for a real number $q>2$, then $q=3$.
There are exactly two isomorphism classes of such open surfaces.
Three components of $L$ give $\Sx$ and nine give the marked dual Hesse
surface $\Sh$. In this class the sharp upper bound on the automorphism
group order is $24$.
\end{theorem}

For Theorem~\ref{m06:anti} no assumption on the log Kodaira dimension is needed. Write $m=\#L$. Formula~\eqref{m06:adj} is valid for every $q>2$. A tip of valence one would have nonintegral self-intersection. Thus the $m$ components are disjoint, and substituting $v=0$ forces $q=3$ and $C^2=-3$. On a rational surface we now have $L\sim-3K_X$. Also
$K_X+D/2\equiv (D-L)/2+L/6$ is big by Section~\ref{m06:tools}.
The same positive coefficient argument works for $K_X+tD$ when
$t>1/3$.

Take the cyclic triple cover $f:W\to X$ defined by the cube root
$\cO_X(-K_X)$ of $\cO_X(L)$. It is connected and smooth, since
branching is simple in the equation $z^3=s_L$ along disjoint
smooth curves. The reduced ramification divisor $R$ has $m$
disjoint $(-1)$-curves, by $f^*L=3R$. The tautological root
section gives $R\sim-f^*K_X$, so $K_W\sim R$. Contract $R$ to
get a smooth projective surface $Z$ with $K_Z\sim0$. The deck
transformation $\tau$ on $Z$ has precisely $m$ fixed points.
Using $K_X^2=-m/3$ and $e(X)=12+m/3$ gives
\[
 e(Z)=3e(X)-2e(L)-m=36-4m.
\]
By the Enriques--Kodaira classification, $Z$ is an abelian surface
or a K3 surface. Thus $m=9$ or $3$. The number of components of
$D-L$ is $10-2m/3$. For such a component $B$, adjunction gives
\begin{equation}\label{m06:meet}
 L\cdot B=3(B^2+2).
\end{equation}
Whenever $B$ meets $L$ three times, its preimage defines a smooth
elliptic curve on $Z$. Indeed the preimage on $W$ is a connected
cyclic triple cover branched at three points, and meets the
three different ramification curves transversely. Smoothness is
preserved under their contraction.

\subsubsection{The abelian case}\label{m06:abelian}
No rational boundary curve $B$ can be disjoint from $L$, since
its preimage would give rational curves on an abelian surface.
The four curves of $D-L$ therefore have at least twelve edges to
the nine curves of $L$. The tree has exactly twelve edges, so
each of the four has three neighbours in $L$, square $-1$ and
no other neighbours.

Project the four classes orthogonally off the span of $L$ in
$\NS(X)_\QQ$. They remain independent, and each has square
$-1+3/3=0$. By the Hodge index theorem two independent isotropic
vectors in a space of signature $(1,3)$ cannot be orthogonal.
Hence every two of the four curves share a neighbour in $L$.
They all share one such neighbour, since otherwise the dual
graph contains a cycle. Their four elliptic lifts on $Z$ pass
through its contracted point and meet pairwise transversely
there, with no other intersections.

Use the common point as origin. Elliptic curves through it are
subgroups, and addition from the product of any two of them to
$Z$ is an isomorphism, since their intersection has order one.
The other two curves are graphs of isomorphisms by the same
intersection calculation. Normalize one graph to the diagonal.
The deck transformation acts by a scalar primitive cube root
on both factors, since it preserves the axes and the diagonal
and has order three. Thus both factors are isomorphic to the
Eisenstein curve. The last graph has slope a unit $\lambda$ of
$\ZZ[\omega]$ with $1-\lambda$ a unit too. The only choices are
$-\omega$ and $-\omega^2$, interchanged by swapping factors.
This uniquely determines the open quotient, obtained by
deleting the four elliptic curves and dividing by the scalar
order-three group. Indeed every contracted point lies on the
deleted union by connectedness of the boundary.

Conversely, Section~\ref{m06:hesse} constructs a surface with nine disjoint $(-3)$-curves whose sum is $-3K_X$. Its uniqueness in the abelian case therefore identifies the open surface above with $\Sh$. The group and cohomology calculations there apply without further choices.

\subsubsection{The K3 case}\label{m06:k3}
There are three curves in $L$ and eight further components.
By \eqref{m06:meet} a further component either meets all three or
is a $(-2)$-curve disjoint from them. The tree property forces
exactly one component $B$ meeting all three. The seven $(-2)$-curves
form a forest, each connected piece of which attaches once to
$B$. On $Z$ the lift of $B$ is a smooth elliptic curve $B^*$
through all three fixed points. The forest lifts to three
disjoint copies since each piece is simply connected and avoids
the branch locus.

The forest matrix is negative semidefinite and singular. Indeed,
a positive direction would give three orthogonal positive
directions on $Z$. Negative definiteness would give 21
independent negative directions, impossible on a projective
K3 surface of Picard rank at most 20. Thus some connected
piece has singular matrix. In each copy its kernel contains a
strictly positive integral vector by Perron--Frobenius applied
to the adjacency matrix. The corresponding divisors are nef
of square zero, since their intersections with their own
components are zero and all remaining intersections are
nonnegative. They are numerically proportional by the Hodge
index theorem.

A nonzero nef isotropic class on a K3 surface gives a genus-one
fibration by taking its primitive part \cite[Chapter 2,
Proposition 3.10]{Huy}. All three divisors define the same
fibration $h:Z\to\PP^1$. Each connected support is a full
fiber support since no other vertical component can meet it.
Every curve of the forest is vertical. The fibration has no
multiple fibers by primitivity of the fiber class, and $\tau$
permutes the three indicated fibers.

We spell out the Euler characteristic restriction. In a singular
fiber containing $l\ge1$ of the 21 selected components, the Euler
number is at least $l+1$. For a Kodaira additive fiber its Euler
number exceeds the number of components by one. In a multiplicative
fiber the Euler number equals the number of components and a
forest of smooth rational curves with simple crossings cannot
include the full cycle. These are the usual Kodaira fiber counts
\cite{SS}. Since $e(Z)=24$, exactly three fibers contain all 21
curves, and there are no other singular fibers. Each of the
three pieces is therefore the whole seven-vertex forest. The
Kodaira types with these full tree supports are $IV^*$ and
$I_2^*$, with affine diagrams $E_6$ and $D_6$, respectively.

The action on the base has order three and permutes the singular
fibers transitively. The two fixed base points thus have smooth
fibers. An order-three automorphism of a smooth elliptic curve
with isolated fixed points has exactly three of them, and a
nontrivial translation has none. Since $\tau$ has precisely
three fixed points in total, they lie on the same smooth fiber.
Hence $B^*$ has degree at least three over the base. In each
singular fiber it meets a single component transversely once,
because the forest is connected and the original boundary is
a tree. Its degree thus equals the multiplicity of that
component. The maximum for $I_2^*$ is two, and for $IV^*$
it is three, attained only by the central component. This
forces three $IV^*$ fibers with $B^*$ meeting their centers.

Contract the nine disjoint pairs of outer components of these
fibers, producing a normal surface $\bar Z$ with nine $A_2$
points. By Barth's theorem \cite{Barth}, there is a torus $T$
with a cyclic quotient map of degree three to $\bar Z$, branched
exactly over the nine points. The torus is projective by finite
pullback. The inverse image of each central rational curve is
a single elliptic curve. Indeed on its normalization the
cover has degree three and branches over at most three points,
so its genus is at most one if connected. A disconnected
cyclic cover would have a rational component, impossible
on a torus. Genus zero is excluded for the same reason.
The image of its elliptic normalization is a translate of
an elliptic subgroup, hence is smooth.

On the other hand $B^*$ avoids the contracted pairs, and its
inverse image is three disjoint elliptic curves. If connected,
it would be an invariant elliptic translate with a free
order-three deck transformation. The latter would be a
translation on that curve, giving eigenvalue one in the
linear part on the torus. This is impossible because the
deck transformation has nonempty isolated fixed locus.

The three elliptic lifts of the central components are disjoint
and hence parallel. The three lifts of $B^*$ are likewise
parallel. Any two from opposite families meet once
transversely, by the unramified covering near the intersection
and the degree-one maps of the lifts of $B^*$. Their
subgroups therefore give product coordinates on $T$. Removing
the six curves gives a product of two thrice-punctured elliptic
curves. The triple cover of $\bar Z$ and the original triple
cover of $X$ restrict in succession to finite \et\ covers
over $S$. All modifications are over the boundary, including
the three contractions to points on $B^*$. Theorem~\ref{m06:product}
now applies. The dual graph of $D$ is the one for $\Sx$ in
Figure~\ref{m06:fig}, with absolute determinant $729$, so the
order of $H_1$ distinguishes $\Sx$ from $\Sy$. This finishes
Theorem~\ref{m06:anti}.

\subsection{Bicanonical boundaries and K3 double covers}\label{m06:doubleclassification}
The double cover of a rational surface branched along a smooth antibicanonical divisor occurs in the theory of Coble surfaces \cite{coble}. In the presence of the remaining rational-tree boundary, the Picard rank of the covering K3 becomes maximal. This also determines the tangent cohomology and bounds the number of isomorphism classes.

\begin{theorem}\label{m06:thm:double}
Let \((X,D)\) be a log smooth completion of a smooth rational homology plane. Suppose \(0<L\le D\) is reduced and \(L\equiv-2K_X\). The number \(m\) of irreducible components of \(L\) satisfies \(2\le m\le6\). Blowing up the nodes of \(L\) and taking the double cover branched along its strict transform gives a smooth K3 surface of Picard rank \(20\). Furthermore
\[
\kk(K_X+D/2)=2,\qquad (h^0,h^1,h^2)(T_X(-\log D))=(0,0,1).
\]
There are finitely many isomorphism classes of triples \((X,D,L)\) with this property.
\end{theorem}

We use the rational-tree and basis properties of Section~\ref{m06:tools}. On a smooth projective rational surface, numerical and linear equivalence of integral divisors agree.

Blow up all nodes of \(L\), using the full reduced transform of \(D\) as boundary \(\Delta\) on \(Y\). The strict transform \(M\) of \(L\) still satisfies \(M\sim-2K_Y\), because every center has multiplicity two on \(L\). Its \(m\) components are disjoint rational curves, each of square \(-4\) by adjunction. Consequently \(K_Y^2=-m\) and \(\rho(Y)=10+m\). There are exactly ten components of \(\Delta-M\). For any such component \(B\), set
\begin{equation}\label{m06:eq:s}
s(B)=M\cdot B=2(B^2+2).
\end{equation}
It is even and nonnegative. Write \(k\) for the number with \(s=0\) and \(p=10-k\) for those meeting \(M\). Connectivity implies \(p\ge1\).

Let \(\pi:Z\to Y\) be the double cover defined by the square root \(\mathcal O_Y(-K_Y)\) of \(\mathcal O_Y(M)\). It is smooth and connected because its branch divisor is nonempty, reduced and smooth. The double cover formulas give \(K_Z\sim0\) and \(\pi_*\mathcal O_Z=\mathcal O_Y\oplus\mathcal O_Y(K_Y)\), so \(H^1(\mathcal O_Z)=0\). It is a projective K3 surface, of Picard rank at most \(h^{1,1}=20\) \cite{Huy}.

\subsubsection{The number of edges}
The tree \(\Delta\) has \(m+9\) edges. The \(p\) positive values of \(s\) account for at least \(2p\) distinct edges to \(M\). The \(k\) zero components form a forest. A piece with \(r\) vertices has \(r-1\) internal edges and attaches at least once to a positive component. These account for at least \(k\) further edges. Thus
\begin{equation}\label{m06:eq:edge}
m+9\ \ge\ 2p+k=10+p,\qquad k\ge11-m.
\end{equation}

\subsubsection{Independent divisor classes}
Each connected piece of the zero forest is simply connected and avoids the branch locus. It lifts to two disjoint copies. For each vertex \(i\) write \(\delta_i=[B_i^+]-[B_i^-]\), labelling the two copies consistently on each piece. Its Gram matrix with the other differences is twice the Gram matrix of the zero forest. Each \(\delta_i\) is anti-invariant, hence orthogonal to the pullback of an ample class from \(Y\). Their span is negative definite by the Hodge index theorem and is orthogonal to \(\pi^*\NS(Y)\). The rank of the forest matrix is therefore at most \(20-(10+m)=10-m\).

Each connected block of that matrix is its adjacency matrix minus \(2I\), by \eqref{m06:eq:s}. A singular block has corank one because its top adjacency eigenvalue is two and is simple by Perron--Frobenius. It has at least five vertices, since every tree on at most four vertices is a path or the three-armed star on four vertices and has spectral radius below two. As \(p\ge1\), there are at most nine zero vertices, allowing at most one singular block. Hence
\[
k-1\ \le\ \operatorname{rank}(\delta_i\cdot\delta_j)\ \le\ 10-m .
\]
Both inequalities and \eqref{m06:eq:edge} are equalities. Exactly one singular block occurs, \(k=11-m\), \(p=m-1\), and \(2\le m\le6\). Equality in the edge count gives \(s=2\) on each positive component, with each zero piece attached exactly once. Together the pullback classes and the differences span rank twenty. In particular \(\rho(Z)=20\).

\subsubsection{Infinitesimal rigidity}\label{m06:logrig}
Put \(\Gamma=(\pi^{-1}\Delta)_{\rm red}\). Its components are smooth rational \((-2)\)-curves. Indeed each branch component lifts to a single ramification curve. A positive component is a \((-1)\)-curve by \eqref{m06:eq:s} and lifts to a double cover branched at two distinct points. Each zero component splits into two \((-2)\)-curves. The crossings are simple also upstairs. There are \(m+p+2k=21\) curves. Their classes contain the pullbacks and differences just exhibited in their rational span. Consequently they span \(H^1(Z,\Omega_Z^1)\) over \(\CC\).

Use the residue sequence
\[
0\to\Omega_Z^1\to\Omega_Z^1(\log\Gamma)\to\bigoplus_{C\subset\Gamma}\mathcal O_C\to0 .
\]
The connecting map on global sections sends \(1_C\) to \(c_1(\mathcal O_Z(C))\), as seen from the logarithmic derivatives of local defining equations. It is onto \(H^1(\Omega_Z^1)\). Since \(H^1(\mathcal O_C)=0\) for each \(C\), this gives \(H^1(\Omega_Z^1(\log\Gamma))=0\). Serre duality and \(K_Z\sim0\) give \(H^1(T_Z(-\log\Gamma))=0\). Also \(H^0(T_Z)=0\).

In local coordinates \(x=z^2,y=w\) at a branch component, \(z\partial_z\) maps to \(2x\partial_x\), and the second coordinate is unchanged, with its logarithmic vector field if another boundary component is present. Thus \(T_Y(-\log\Delta)=(\pi_*T_Z(-\log\Gamma))^{\iota}\) for the deck involution. Finite pushforward and the invariant direct summand give \(h^0=h^1=0\) downstairs. Blowing up a boundary node with full reduced boundary pulls back the logarithmic tangent bundle, as follows in the two blowup charts. Since a point blowup has no higher direct images of its structure sheaf, all logarithmic tangent cohomology groups are unchanged on passing between \(X\) and \(Y\).

By \eqref{m06:numerics}, or directly by the normal sequence and Riemann--Roch, \(\chi(T_Y(-\log\Delta))=K_Y\cdot(K_Y+\Delta)\), also \cite[Lemma~10.1(c)]{Pelka}. Here \(K_Y\cdot\Delta=2m-p=m+1\) and \(K_Y^2=-m\). Hence \(h^2=1\). To see bigness, choose a positive integral kernel vector on the unique singular zero piece, giving an effective divisor \(Z_0\) of square zero. It meets its attaching \((-1)\)-curve \(B\) positively. For small positive rational \(\epsilon\), \(Z_0+\epsilon B\) is effective with positive square, and therefore big by Riemann--Roch. A sufficiently small positive multiple is dominated by \(\Delta-M\sim2K_Y+\Delta\). Pushing down through the node blowups preserves this bigness on \(X\).

\subsubsection{Finiteness of the marked triples}
The weighted graph on \(Y\) has \(10+m\le16\) vertices and weights in \(\{-4,-2,-1\}\), so only finitely many such labelled graphs arise. Fix one which occurs and let \(G_\Delta\) be its Gram matrix. It has one positive eigenvalue by the boundary basis property and Hodge index. Its off-diagonal entries are nonnegative and its graph is connected. By applying Perron--Frobenius after a scalar diagonal shift, there is a positive vector with \(G_\Delta v>0\) entrywise. Approximation and scaling yield positive integer coefficients for a divisor \(H=\sum v_i\Delta_i\) with \(H\cdot\Delta_i>0\) for all \(i\). Any other curve has nonnegative intersection with every boundary component and positive intersection with at least one, since the boundary spans the numerical classes. Thus \(H\) is ample by the surface Nakai criterion, and \(H^2,K_Y\cdot H,H\cdot\Delta_i\) depend only on the graph and the chosen coefficients.

The polarized surfaces have a fixed Hilbert polynomial. Matsusaka's boundedness theorem \cite{matsusaka} gives a common very ample multiple and a finite-type family of complete projective embeddings. Marking the finitely many boundary curves of fixed degree and genus uses Hilbert schemes of fixed polynomials in the same projective space. Smoothness and the relative SNC condition give the corresponding locally closed incidence strata. At a point under consideration the tangent space to abstract locally trivial deformations of the marked pair is \(H^1(T_Y(-\log\Delta))=0\) \cite{FZ}. Smooth boundary components with transverse intersections form a locally trivial pair to first order in these strata (local crossing coordinates lift). Since \(H^1(\mathcal O_Y)=0\), a trivial first-order deformation of the pair has no choice of infinitesimal polarization. Varying its complete embedding amounts to a projective change of basis. The smooth projective-linear orbit has the entire Zariski tangent space of the stratum there. The dimension of this orbit bounds the local dimension below, and the tangent dimension bounds it above. Equality makes the local ring regular and the orbit open in a neighbourhood of the point. There are only finitely many disjoint open orbits in a finite-type stratum. This proves finiteness on \(Y\). Recovering \(X\) amounts to contracting a subset of boundary components introduced at nodes. There are finitely many choices. This completes Theorem~\ref{m06:thm:double}.

\subsection{Infinitesimal rigidity for plane line arrangements}\label{m06:sec:incidence}
We now address the $H^1$ assertion by a different method. Throughout this section $S$ is a smooth rational homology plane of log general type, $(X,D)$ its minimal log smooth completion, and $\pi:X\to\PP^2$ a birational morphism. The hypotheses on this morphism are essential. Write $B=(\pi_*D)_{\rm red}$. A point of multiplicity $r$ in an ordinary arrangement has $r$ smooth branches with distinct tangents.

\begin{theorem}\label{m06:th:lines}
Suppose $B$ is a union of $n$ distinct lines. Then $H^1(X,T_X(-\log D))=0$ if any one of the following conditions holds.
\begin{enumerate}
\item No point is on four of the lines.
\item There are at most four lines outside a pencil of concurrent lines.
\item $n\le 9$.
\end{enumerate}
\end{theorem}

The theorem applies without a hypothesis on the sign of $K_X+D/2$. The nine-line dual Hesse example has $h^1=0$ and $h^2=2$. It illustrates why a proof for the first group need not give vanishing for the second. For the moduli spaces of the underlying nine-line arrangements, see Ye \cite{Ye}. The incidence count below imposes the additional topology of the open surface. The cohomology comparison also applies to smooth conics when all intersections are ordinary.

\subsubsection{From the boundary to first-order incidences}
\begin{proposition}\label{m06:prop:line-transfer}
Suppose the $n$ components of $B$ are smooth rational plane curves and all their intersections are ordinary. Let $W\to\PP^2$ blow up every point where at least three components meet, and let $\Delta$ be the full reduced inverse image of $B$. Then
\[
 H^i(X,T_X(-\log D))\simeq H^i(W,T_W(-\log\Delta))\quad (i=0,1,2).
\]
For every intersection point $p$ of $B$, let $r_p$ be its multiplicity. Let $O$ consist of the points with $r_p\ge3$ whose first exceptional curve is absent from $D$. Then
\begin{equation}\label{m06:eq:rig-count}
 \sum_p(r_p-1)=2(n-1)+\sum_{p\in O}(r_p-2).
\end{equation}
The first cohomology group is the space of simultaneous first-order motions of the curves and their multiple points preserving those incidences, modulo infinitesimal projectivities.
\end{proposition}
\begin{proof}
Every proper multiple point with $r_p\ge3$ must be blown up to get an SNC boundary. These first blowups can be ordered first because they are over distinct points. The morphism therefore factors through $W$. There is no blowup over $\PP^2\setminus B$. Any boundary there would be disconnected from the rest of $D$, and otherwise a complete exceptional curve would be contained in the affine surface $S$.

On $W$ the full transform is SNC. A later blowup at a smooth point of the full transform would start a tree of exceptional curves meeting the rest of the full graph along just one edge. Subsequent subdivisions or blowups at smooth points preserve this property over that center. Connectedness of $D$ implies that any omitted vertex in this tree meets $D$ in at most one point. Its part in $S$ would be a complete rational curve or a closed affine line. Affineness excludes the former, and the theorem of Miyanishi and Tsunoda excludes the latter \cite{MT}. If every vertex over the center is retained, the last blowup over it gives a boundary $(-1)$-curve of valence at most two, contradicting minimality. Its two neighbours, when present, are distinct branches arising in an SNC blowup. It follows that every blowup after $W$ subdivides an edge of the full graph.

Over each edge of $\Delta$ the new vertices form a chain. An omitted interior vertex must have both neighbours in $D$, by the same affine-line argument. If two vertices of the chain were omitted, the retained segment between successive omissions would be disconnected from the rest of $D$. This argument includes an omitted original endpoint adjacent to a chain with an interior omission. Where blowups do occur the last exceptional is a $(-1)$-curve of valence two in the full graph, so minimality forces it to be omitted. Hence exactly one interior vertex is omitted on each subdivided edge, and both original endpoints are retained. An omitted exceptional over an original multiple point consequently remains a $(-1)$-curve. All omitted exceptionals are disjoint.

Let $\Delta_X$ be the full reduced transform on $X$. Restoring an omitted curve $E$ to the boundary gives a logarithmic normal sequence with quotient $N_{E/X}=\mathcal O_{\PP^1}(-1)$, by normal projection. This sheaf has no cohomology. Blowing up a boundary node with the full reduced transform pulls back the logarithmic tangent bundle. The two local charts verify this directly, and $R\pi_*\mathcal O=\mathcal O$ for a point blowup. These operations give the asserted isomorphisms.

The full graph on $W$ has first Betti number $\sum_p(r_p-1)-n+1$, unchanged by subdivision. There are exactly $n-1$ omitted exceptionals because $D$ has $\rho(X)$ components. Removing the disjoint omitted vertices leaves a connected tree, decreasing the first Betti number by the sum of their valences minus one per vertex. Those valences are two or, for $p\in O$, precisely $r_p$. This proves \eqref{m06:eq:rig-count}.

For the tangent-space interpretation, write $N_i=N_{B_i/\PP^2}$ and let $Z_i$ be the reduced divisor of the blown-up points on $B_i$. The normal bundle of its strict transform is $N_i(-Z_i)$, and the marked exceptional normal bundles are $\mathcal O(-1)$. The blowup tangent sequence identifies motions of the centers with their tangent vectors modulo projective vector fields, since $H^1(T_{\PP^2})=0$. The logarithmic normal sequence, together with $0\to N_i(-Z_i)\to N_i\to N_i|_{Z_i}\to0$, identifies the motions of the pair with vectors $v_p\in T_p\PP^2$ and curve velocities $u_i\in H^0(N_i)$ satisfying $u_i(p)=v_p\bmod T_p B_i$ for all incidences, modulo the diagonal action of projective vector fields. The local normal comparison is the multiplication by a local point parameter in the blowup chart, as in Section~\ref{m06:hesse}. This description includes lines with nonnegative self-intersection after blowing up.
\end{proof}

We use a second test. If $H^0(X,k(2K_X+D))\ne0$ for some $k>0$, its pushforward divisor on the plane has degree $k(n-6)$ for a line arrangement. At each point with $r_p\ge3$ its multiplicity is at least
\begin{equation}\label{m06:eq:rig-adjoint}
 k(r_p-3+\mathbf{1}_{p\in O}).
\end{equation}
Indeed on the first blowup the class of $2K+D$ is $(n-6)H-\sum_p(r_p-3+\mathbf{1}_{p\in O})E_p$ after pushing down from $X$. An effective exceptional component in the pushforward to this blowup can only raise the required plane multiplicity. In degree zero the effective plane divisor is zero and cannot meet a positive demand in \eqref{m06:eq:rig-adjoint}. If the test excludes all positive $k$, then $\kappa(K_X+D/2)=-\infty$. Pe{\l}ka's Theorem~1.3 \cite{Pelka} then gives $H^1(X,T_X(-\log D))=0$.

\subsubsection{Only double and triple points}
Write $t_j$ for the number of $j$-fold points. In the absence of quadruple and higher points,
\begin{equation}\label{m06:eq:rig-triples}
 t_2+3t_3=\binom n2,\qquad |O|=\frac{(n-1)(n-4)}2-t_3,\qquad
 0\le |O|\le\min(t_3,n-1).
\end{equation}
Also $n(n-1)=\sum_p r_p(r_p-1)\le3\sum_p(r_p-1)\le9(n-1)$. Thus $n\le9$ if $n>1$. Equality forces every intersection to be triple. Theorem~\ref{m06:thm:unique} identifies the surface in that case, and Section~\ref{m06:hesse} gives $h^1=0$.

For $n<6$ the adjoint test has negative degree. For $n=6$ a section would have degree zero and force $O$ to be empty. Formula~\eqref{m06:eq:rig-triples} then requires five triples, but each of six lines can contain at most two, allowing at most four. Thus the negativity theorem applies.

For $n=7$ there are five, six or seven triples. In the five-triple case four must be omitted. The four points cannot all be collinear. An arrangement line through four triples would need at least eight other lines. A line outside the arrangement through four triples would require twelve distinct arrangement lines. By \eqref{m06:eq:rig-adjoint}, a degree $k$ divisor would have multiplicity $k$ at four points including three noncollinear ones. This is impossible, since a degree $k$ curve of multiplicity $k$ at two distinct points is their joining line with multiplicity $k$. With seven triples there are no double points, excluded for $n=7$ by the counting proof of Theorem~\ref{m06:thm:unique}.

With six triples the three double points represent a triangle in the graph on the seven line labels. Indeed the double degrees are even, and a simple graph with three edges and even degrees is a triangle. Its three line labels are distinguished. Each belongs to two triples and no triple can contain two distinguished labels. The remaining four lines are therefore in general position, and each distinguished line joins two opposite intersections of those four. An ordered quadruple in general position is a projective frame in the dual plane. The frame and the three joins are rigid to first order by Proposition~\ref{m06:prop:line-transfer}.

For $n=8$, \eqref{m06:eq:rig-triples} and the bound of three triples per line give $t_3=7$ or $8$. With seven triples all seven omitted exceptionals are the first ones over the triples. The tree on the eight line vertices consists of the seven ordinary double intersections. Every vertex has odd degree $7-2s$, where $s$ is its number of triples. Since the sum of the tree degrees is $14$, at least five vertices are leaves. Each corresponding line passes through three omitted triples. Suppose that a plane divisor of degree $2k$ satisfied \eqref{m06:eq:rig-adjoint}. If the coefficient of such a leaf line is $x<k$, intersecting the remaining divisor with the line gives $2k-x\ge3(k-x)$, so $x\ge k/2$. The same lower bound holds for $x\ge k$. Five distinct lines would already use degree at least $5k/2>2k$. This proves negativity in this case.

With eight triples the four doubles form a perfect matching. Every line is in three triples. Adjoin a ninth formal label and complete each matched pair to a triple using that label. This gives a Steiner triple system on nine labels. To see its form, fix a triple. The two triples disjoint from it partition the six remaining labels, since each outside label belongs to exactly three triples meeting the given triple. Disjointness thus partitions the triples into parallel classes of three. Choosing two classes as rows and columns identifies the labels with a $3\times3$ grid, and the six remaining triples are precisely the six permutation transversals. This is the affine plane on $\mathbb F_3^2$.

Label the eight dual points row by row with $0,\ldots,7$, omitting $(2,2)$. The triples are $012$, $036$, $057$, $147$, $156$, $237$, $246$, and $345$. Put the four frame points $P_0,P_1,P_3,P_4$ at $(1,0,0)$, $(0,1,0)$, $(0,0,1)$, and $(1,1,1)$. Put $P_2=(1,t,0)$. The two prescribed joins for each successive point give
\[
 P_6=(1-t,0,-t),\quad P_5=(1-t,1-t,-t),\quad P_7=(1,t,1).
\]
The remaining incidence $057$ gives $t^2-t+1=0$. Both roots are simple over $\CC$. The same equations hold over $\CC[\varepsilon]/(\varepsilon^2)$ in the indicated frame, forcing the velocity of $t$ to vanish. Proposition~\ref{m06:prop:line-transfer} proves the assertion for all line arrangements with at most triple points.

\subsubsection{At most four lines outside a pencil}
Choose a point $P$ of maximum multiplicity $m$, with $k=n-m$ exterior lines. We may assume $m\ge4$. In this subsection $N>0$ denotes the multiple of $2K_X+D$ used in the adjoint test, reserving $k$ for the number of lines. A putative effective plane divisor has degree $N(m+k-6)$ and multiplicity at least $N(m-3+\mathbf{1}_{P\in O})$ at $P$. This proves negativity for $k\le2$. For $k=3$ the point $P$ must be retained and every component of the adjoint divisor must be a line through $P$. For $k=4$ the same conclusion about the components holds if $P$ is omitted. Here we use that a plane curve of degree equal to its multiplicity at one point is a union of lines through that point.

For clarity, the incidence count in these small pencils can be recovered as follows. Let $Q$ run over the intersection points of just the exterior lines, let $j_Q$ be their exterior multiplicity, and call $Q$ hit if it lies on a pencil line. Formula~\eqref{m06:eq:rig-count} requires total contribution
\begin{equation}\label{m06:eq:rig-pencil}
 R=(m-1)+mk+\sum_Q(j_Q-1)-\sum_{Q\ {\rm hit}}(j_Q-1)-2(n-1)
   =\sum_{p\in O}(r_p-2).
\end{equation}
A hit merges $j_Q$ intersections with one pencil line at $Q$, explaining the subtraction.

For $k=3$, suppose first that the exterior lines form a triangle with $s$ hit vertices. Then $R=2m-2-s$. Only the $s$ triples can contribute because $P$ is retained. Thus $m=4$, $s=3$, and all three are omitted. The adjoint has degree $N$ and needs multiplicity $N$ at the three noncollinear vertices, which is impossible. If the exterior lines are concurrent at $Q$, put $u=1$ when $Q$ is hit and $0$ otherwise. Then $R=2m-3-2u>1+u$, the maximum contribution at $Q$. This exhausts the three-line case.

Suppose $k=4$ and the exterior lines are in general position, with $s$ of their six vertices hit. Then $R=3m-1-s$. If $P$ is retained the available contribution is at most $s$, so $m=4$, $s=6$. To cover six vertices with four pencil lines, $P$ must lie on at least two of the three lines joining opposite vertices. No three of these joining lines are concurrent over $\CC$. For instance, fix the four exterior lines at $x=0,y=0,z=0,x+y+z=0$. The three joining lines have coefficient rows $(-1,-1,0),(1,0,1),(0,1,1)$ of determinant $2$. Thus $P$ is fixed by two joins, two pairs of vertices are covered, and the two remaining pencil lines are fixed by the remaining singleton vertices. This construction from the four-line frame works over the dual numbers and gives $H^1=0$.

If $P$ is omitted, $a=2m+1-s$ hit triples must also be omitted. Two of these cannot lie on a single pencil line. They would use all four exterior lines on that pencil line, and its only other intersection point would be $P$. All its neighbours in the fully resolved graph would be omitted original exceptionals. The chain description in Proposition~\ref{m06:prop:line-transfer} then disconnects the strict line from $D$. Hence the $a$ required points lie in distinct directions through $P$. Since $a\ge2m-5>m-2$, the adjoint divisor, a union of lines through $P$ of degree $N(m-2)$, cannot supply multiplicity $N$ in each direction.

Next suppose three exterior lines meet at $Q$ and the fourth meets them at three distinct points $T_1,T_2,T_3$. Let $s$ count hit points among the $T_i$ and let $u$ indicate whether $Q$ is hit. Now $R=3m-2-2u-s$. If $u=0$, the available contribution is at most $(m-2)+1+s$, which is insufficient for $m\ge4$ and $s\le3$. For $u=1$ and $P$ retained, the bound $R\le2+s$ forces $m=4$, $s=3$, with $Q$ and all three $T_i$ omitted. The putative degree $2N$ divisor has multiplicity $2N$ at $Q$ and must supply multiplicity $N$ in each of three distinct directions from $Q$, again impossible.

If $u=1$ and $P$ is omitted, the adjoint is a union of lines through $P$. When $Q$ is retained, the number of omitted $T_i$ is $2m-2-s\le s$, forcing $m=4$, $s=3$. These three points are in distinct directions from $P$, exceeding the available degree $2N$. When $Q$ is omitted, its quadruple point consumes at least $2N$ on $PQ$ and $2m-4-s$ omitted $T_i$ each consume $N$ in distinct other directions. The required degree is at least $N(2m-2-s)>N(m-2)$. Here no line $QT_i$ contains $P$, and the $T_i$ are collinear on a line avoiding $P$.

Finally, if all four exterior lines are concurrent at $Q$, then $R=3m-4-3u$, while the contributions at $P,Q$ total at most $m+u$. For $u=0$ this is impossible. For $u=1$ the inequality requires $m\le4$ while $Q$ is five-fold, contradicting the maximality of $m$. This finishes the pencil assertion. If $n\le8$, either all points have multiplicity at most three or a maximum pencil leaves at most four exterior lines. For the third assertion it remains to consider $n=9$ and maximum multiplicity four.

\subsubsection{A nine-line test beyond the preceding bounds}
Assume now that four lines pass through $P$ and the other five lines are in general position. Let $s$ of the ten exterior vertices be hit. Each pencil line covers at most two such vertices, and any two on the same pencil line use disjoint exterior pairs, so $s\le8$. In \eqref{m06:eq:rig-pencil} we have $R=17-s$. The maximum available contribution is $2+s$, or only $s$ if $P$ is retained. It follows that $P$ is omitted and $s=8$. The four pencil lines are therefore four distinct joins of pairs of disjoint exterior intersections, using eight different vertices in total.

Label the exterior lines from zero to four and normalize their coefficient rows to $(1,0,0)$, $(0,1,0)$, $(0,0,1)$, $(1,1,1)$, and $(a,b,1)$. Let $ij|kl$ denote the line joining the intersections $ij$ and $kl$. There are fifteen choices. Up to relabelling, the possible four joins and necessary concurrence equations are
\[
\begin{array}{ll}
 01|23,\ 02|13,\ 03|14,\ 04|12 & a=2,\quad b=-1,\\
 01|23,\ 02|14,\ 03|24,\ 04|13 & a+b=1,\quad b^2-3b+1=0 .
\end{array}
\]
Here is a reproducible enumeration. Form all four-element subsets of the fifteen joins, retaining those using eight distinct exterior pairs. There are $90$. For each subset apply the $120$ permutations of the five labels and take the lexicographically least sorted representation. The two rows above have $60$ and $30$ labelled members. For each row take the $3\times3$ minors of the four join coordinates obtained by cross products. Two of the first-row minors are $2-a$ and $b+1$. In the second row they include $a+b-1$ and $-a-b^2+2b$, giving the displayed quadratic. All roots are simple. Thus the exterior configuration has no tangent velocity once the frame is fixed, and intersecting two joins fixes $P$. Proposition~\ref{m06:prop:line-transfer} gives infinitesimal rigidity in this case.

\subsubsection{Completion of the nine-line argument}
Only maximum multiplicity four remains for $n=9$, by the preceding subsections. Write $h=t_4\ge1$ and let $a_j$ count omitted original $j$-fold points. The pair count and \eqref{m06:eq:rig-count} give
\begin{equation}\label{m06:eq:nine-budget}
 a_3+2a_4=20-t_3-3h,\qquad 2t_3+5h\ge20.
\end{equation}

If $h=1$, the five exterior lines have only double points and possibly $e$ ordinary triples. No exterior triple is hit by a pencil line, as it would become a second quadruple point. Thus $8\le t_3\le e+(10-3e)$, which forces $e\le1$. The case $e=0$ was treated just above. With $e=1$, label the concurrent exterior lines $0,1,2$. All seven exterior double points must be hit. The point $34$ cannot share a pencil line with another exterior double point, because each other one lies on $3$ or $4$. The other six must be covered in three pairs, matching $i3$ to $j4$ with $i\ne j$. There are just the two derangements of three indices. Fix coefficient rows of the exterior lines in order at
\[
 (1,0,0),\ (0,1,0),\ (1,t,0),\ (0,0,1),\ (1,1,1).
\]
The determinants of the three required join rows are respectively $-(t^2-t+1)$ and $t^2-t+1$, using the orderings in the source check. Both have simple roots. Two of the joins fix $P$ and the singleton $34$ determines the last pencil line. The tangent space modulo projectivities vanishes.

Consider two quadruple points $P,Q$. Their joining line must belong to the arrangement. Otherwise their two sets of four lines are disjoint, leaving one line. In affine coordinates with $PQ$ at infinity the eight lines form a $4\times4$ grid. A further triple occurs only if the ninth line crosses a grid vertex, at most four times. There is no third quadruple point. This contradicts \eqref{m06:eq:nine-budget} for $h=2$.

First take $h=2$. Put the arrangement line $PQ$ at infinity. In the affine plane there are three vertical lines, three horizontal lines and two additional nonvertical, nonhorizontal lines $B,C$. Their sets of grid vertices are disjoint, since a common grid vertex would be a third quadruple point. Every triple occurs on $B$ or $C$, including their intersection if it lies on another arrangement line. Equation~\eqref{m06:eq:nine-budget} gives $t_3\ge5$.

If $t_3=5$, both quadruples and all five triples are omitted. All five triples are finite. Indeed, if $B$ and $C$ were parallel, the line $PQ$ would meet the rest only at $P,Q$ and the omitted point $B\cap C$ on $PQ$. Its strict transform would be disconnected by Proposition~\ref{m06:prop:line-transfer}. An adjoint divisor of degree $3N$ would have multiplicity $2N$ at both $P$ and $Q$, forcing $PQ$ with coefficient at least $N$ by B\'ezout. After subtracting $N\cdot PQ$ and passing through the two pencils to $\PP^1\times\PP^1$, one obtains an effective divisor of bidegree $(N,N)$ with multiplicity at least $N$ at the five finite triples. More explicitly, on the blowup of $P,Q$ the effective residual class is $2NH-NE_P-NE_Q$, with any excess exceptional multiplicities included. This is the pullback of $(N,N)$, and the contraction affects none of those five points. The images of $B,C$ have bidegree $(1,1)$. At least three of the five points belong to one of them, say $B$. If the residual divisor contained $B$ with coefficient $x<N$, its remainder would meet $B$ in degree $2(N-x)$ while requiring multiplicity at least $N-x$ at three points there. Thus it consists entirely of $NB$. But an arrangement line cannot contain five triple points among nine lines, since that would require ten other lines. This excludes the adjoint, and Pe{\l}ka's result applies.

If $t_3\ge6$, at least five distinct grid vertices lie on $B\cup C$, since only $B\cap C$ can supply a triple off the grid. One of the two lines, say $B$, contains a complete matching of three vertices. Choose separate affine coordinates in the two directions so that $B$ is $y=x$ and the two sets of grid coordinates both equal $A=\{0,1,t\}$. The other line is the graph $y=f(x)$ of an invertible affine map. If it contains three grid vertices, it permutes $A$ without a fixed element and hence acts as a three-cycle. Relabel so $0\mapsto1\mapsto t\mapsto0$. Then $f(x)=(t-1)x+1$ and $t^2-t+1=0$. If it contains exactly two grid vertices, at least one more triple is required from $B\cap C$. A finite point of $y=x$ on a grid line is a grid vertex, which would give a quadruple point. So $B,C$ are parallel and $f$ is a nonzero translation. Two arrows $x\mapsto x+d$ inside a three-element set in characteristic zero form a path of two edges. The set is an arithmetic progression, with normalized third coordinate in $\{-1,\tfrac12,2\}$. The progression is imposed by a linear equation on its labelled points. Both cases have zero first-order motion in the chosen frame.

If $h\ge3$, choose three quadruple points. They are not collinear, since even an arrangement line through three would use at least nine other lines. Each joining line belongs to the arrangement, as proved above. The three sides of the resulting triangle, together with two further lines through each vertex, exhaust all nine lines. Thus $h=3$, and all other triples are interior intersections of one further line from each of the three families. There are at most four, and \eqref{m06:eq:nine-budget} requires at least three. With three such triples all three quadruples and two interior triples must be omitted. A degree $3N$ divisor with multiplicity $2N$ at each triangle vertex contains each side with multiplicity at least $N$. This uses its entire degree and supplies no multiplicity at the two omitted interior points. Negativity follows.

With four interior triples, use slopes $a_i,b_j,c_k\in\CC^*$ in coordinates with the three vertices at the coordinate points. The concurrency rule is $a_i b_j c_k=1$. The four matches form the order-two Latin square. Relabel the slopes so that the matched index triples are $000,011,101,110$. Dividing by the $000$ equation shows that the ratios $A=a_1/a_0,B=b_1/b_0,C=c_1/c_0$ satisfy $BC=AC=AB=1$. They are all $-1$, the simple nontrivial root of $A^2=1$. A diagonal projectivity fixes the two initial slope normalizations, and $a_0 b_0 c_0=1$ determines the third. This proves infinitesimal rigidity in the last case and completes Theorem~\ref{m06:th:lines}.

\subsection{Negativity for integral homology planes with a linear plane divisor}\label{m06:sec:integral}
A smooth integral homology plane satisfies $H_i(S,\ZZ)=0$ for every $i>0$. In this section a plane model is a birational morphism from a log smooth completion to $\PP^2$. The degree of its plane divisor is the \emph{sum} of the degrees of the noncontracted boundary components. This differs from the largest individual degree in Table~\ref{m06:counts}.

\begin{theorem}\label{m06:th:integral-lines}
Let $S$ be a smooth complex integral homology plane. If some plane model has a reduced plane divisor consisting of lines, then for every log smooth completion $(X,D)$ and every $m\ge1$,
\[
 H^0\!\left(X,\mathcal O_X\bigl(m(2K_X+D)\bigr)\right)=0 .
\]
\end{theorem}
The classification input is tom Dieck's list of linear plane divisors of \emph{integral} homology planes \cite{tD}, also described in \cite[\S5]{Aguilar}. We give the half-canonical calculation for every marking and every expansion weight. We first record two facts about the scope of the calculation.

\begin{proposition}\label{m06:prop:integral-section}
On an integral homology plane the classes of the boundary components form a $\ZZ$-basis of $\Pic(X)$. Every effective member of $|m(2K_X+D)|$, $m>0$, must have a component meeting $S$. If a nonzero section exists, there is a nonconstant regular function $f$ on $S$ whose general fiber has positive genus on each connected component after smooth completion.
\end{proposition}
\begin{proof}
The basis assertion follows from \eqref{m06:det} and the integral restriction matrix. Write $K_X\sim\sum a_iD_i$ with $a_i\in\ZZ$. Some $a_i<0$ because $X$ is rational and $h^0(K_X)=0$. A boundary-supported member of the indicated system would have coefficients $m(2a_i+1)$, including a negative one. Choose a rational two-form $\omega$ with divisor $\sum a_iD_i$. It trivializes the canonical bundle on $S$. A section restricts there to $f\omega^{\otimes 2m}$ for a regular function $f$, which must be nonconstant by the preceding assertion.

Resolve the map $f:X\dashrightarrow\PP^1$ by point blowups over $D$ and take the reduced inverse image as boundary. Over a boundary point on $r=1$ or $2$ branches, the new $2K+D$ equals the pullback plus $(3-r)E$. Thus the section extends. Along a boundary component horizontal for $f$, the order of $f$ is zero. The section inequality gives $2\operatorname{ord}_E(\omega)+1\ge0$, hence $\operatorname{ord}_E(\omega)\ge0$. On a general smooth fiber the differential $df$ is a local generator in the base direction. Dividing $\omega$ by $df$ in relative differentials therefore gives a regular one-form, also at each horizontal puncture. It is nonzero on each component because $\omega$ is nowhere zero on $S$. This proves the genus claim.
\end{proof}

\subsubsection{A bound on the total plane degree}
We also obtain a sign test which allows singular plane curves and uses only rational homology.

\begin{theorem}\label{m06:th:sextic}
Let $(X,D)$ complete a smooth complex rational homology plane. Suppose $\pi:X\to Y$ is a birational morphism to a smooth projective rational surface and its reduced boundary image $B=(\pi_*D)_{\rm red}$ is linearly equivalent to $-2K_Y$. Then $\kappa(K_X+D/2)=-\infty$. In particular this negativity holds for every plane model of total boundary degree at most six. The threshold is sharp among rational homology planes.
\end{theorem}
\begin{proof}
Suppose a positive multiple of $2K_X+D$ has a section. We may arrange that the strict transforms of $B$ together with the full exceptional divisor are SNC. The exceptional divisor alone is already SNC. Any further resolution centers needed lie on the boundary, where the blowup formula in Proposition~\ref{m06:prop:integral-section} preserves the section and the open surface.

For an exceptional prime $E$, write $a_E=\operatorname{ord}_E(K_X-\pi^*K_Y)$, $m_E=\operatorname{ord}_E\pi^*B$, and $b_E=\mathbf1_{E\subset D}$. There is an exceptional representative
\[
  2K_X+D\ \sim\ \sum_E (2a_E-m_E+b_E)E .
\]
Every effective member of a multiple pushes down to an effective divisor linearly equivalent to zero, hence is exceptional. The exceptional prime classes are independent. It follows that $2a_E-m_E+b_E\ge0$ for all $E$ and that $2a_E-m_E=-1$ forces $E\subset D$.

The discrepancies of $(Y,B/2)$ on this log resolution are at least $-1/2$ and its branch coefficients are $1/2$, so the pair is klt. Form the double cover $V\to Y$ with branch $B$ and root bundle $\mathcal O_Y(-K_Y)$. It is connected because $B$ is nonempty and reduced. It is normal and Gorenstein, with trivial canonical bundle. The discrepancy formula under a finite cover \cite[Proposition 5.20]{KM} gives klt singularities on $V$, hence Du Val singularities. Its minimal resolution $Z$ has $K_Z\sim0$ and $h^1(\mathcal O_Z)=0$, by rationality of the singularities and $\mathcal O_Y\oplus\mathcal O_Y(K_Y)$ for the direct image of $\mathcal O_V$. Thus $Z$ is a K3 surface.

Put $r=\rho(Y)$, let $n$ be the number of irreducible components of $B$, and let $r_p$ denote the number of analytic branches at a singular point $p$ of $B$. The double-plane germs $w^2=f(x,y)$ are Du Val, so $B$ has simple plane curve singularities. The rank of the exceptional root lattice is their total Milnor number $\mu$, since suspension by $w^2$ preserves the Milnor number. This lattice is orthogonal to the pullback of $\NS(Y)$, which has rank $r$ and nondegenerate intersection form. The complex K3 bound gives
\begin{equation}\label{m06:eq:six-upper}
  \mu+r\le20 .
\end{equation}
For the double-plane lattice description see also \cite[\S2]{AkyolD}.

We now count cycles in the resolved boundary image. Its components downstairs have rational normalizations. Over each singular point join the branch ends through the exceptional tree, pruning all twigs which lead to no branch. For an unblown ordinary node just connect its two ends. Attach all ends to the vertices of the corresponding irreducible curves, allowing two ends with the same label. Each local tree on $r_p$ ends contributes $r_p-1$ to the edge count after contracting interior edges. The resulting connected graph has cycle rank
\[
  \beta=1-n+\sum_p(r_p-1).
\]
For a one-branch germ the local tree contributes no cycles.

We claim every exceptional vertex of degree three in a pruned tree is retained in $D$. Among the simple plane curve germs only $D_{2j}$, $j\ge2$, has three branches, and none has more. In coordinates its equation is $x(y^2-x^{2j-2})=0$. Blowing up the common point separates the transverse branch from the other two when $j>2$. Following the two branches $y=\pm x^{j-1}$ takes $j-1$ blowups in all. Along these successive exceptional primes the pairs $(a_E,m_E)$ are $(i,2i+1)$ for $1\le i\le j-1$. The first pair is $(1,3)$ and each later center lies on one exceptional and the two strict branches. The last exceptional is the vertex joining the three branch directions, also when $j=2$. It has $2a_E-m_E=-1$, so it is retained. Extra blowups subdivide edges or add pruned twigs and preserve this vertex.

There are exactly $n-r$ omitted exceptional primes: $D$ has $\rho(X)$ components, of which $n$ are nonexceptional, while $\pi$ has $\rho(X)-r$ exceptional primes. Deleting all omissions leaves the pruned graph inside the boundary tree, hence acyclic. Deleting a vertex of degree at most two decreases cycle rank by at most one, even when the deletion disconnects the graph. The claim now yields $\beta\le n-r$.

Adjunction gives $p_a(B)=1+K_Y^2$. The normalization formula gives $\sum\delta_p=p_a(B)+n-1$. Using $\mu_p=2\delta_p-r_p+1$ we obtain
\[
  \mu=2K_Y^2+2n-\sum_p(r_p-1)
       \ \ge\ 2K_Y^2+r+1=21-r,
\]
where $K_Y^2+r=10$ on a smooth rational surface. This contradicts \eqref{m06:eq:six-upper}.

On the plane a sextic is antibicanonical. Below degree six the pushforward of $m(2K_X+D)$ has negative degree. Finally the plane divisor in Theorem~\ref{m06:thm:cubic} consists of the line at infinity and two cubics, of total degree seven, and its half-boundary divisor is big.
\end{proof}

\subsubsection{The linear plane divisors}
We prove Theorem~\ref{m06:th:integral-lines}. It suffices to consider log general type, since $D$ is big by Section~\ref{m06:tools} and $2(K_X+D)=(2K_X+D)+D$. We can contract superfluous boundary $(-1)$-curves exceptional over the plane until there are none. These contractions preserve the plane model and the section spaces by the blowup formula and pushforward. Proposition~\ref{m06:prop:line-transfer} and \eqref{m06:eq:rig-adjoint} apply on this relatively minimal model: the only superfluous curves excluded in their proofs are exceptional over the plane. A hypothetical member on the plane has degree $m(n-6)$ and prescribed multiplicities at the omitted original multiple points. Later expansions can only strengthen these necessary conditions. In particular they cannot reconnect pieces separated by omissions.

Use the arrangements $L(1,k+1)$ and $L(2),\ldots,L(7)$ in \cite[\S5.2]{Aguilar}. A pencil of $k$ lines with one transverse line, $L(1,k+1)$, has degree below six or multiplicity demand at least $m(k-3)$ at the pencil point, greater than the available $m(k-5)$. For $L(2),L(3)$ there are respectively four and five lines. In $L(4)$ there are seven lines, three doubles and six triples. Formula~\eqref{m06:eq:rig-count} requires three omitted triples. An effective divisor of degree $m$ and multiplicity $m$ at these three points forces them onto one line. If this were an external line, it would require nine different arrangement lines. An arrangement line through all three meets its other six lines only at the omitted triples. Its strict transform would be isolated from the boundary. This excludes $L(4)$.

The two nine-line arrangements $L(5),L(6)$ have the line at infinity, three verticals and three horizontals, together with two oblique lines. Let $P,Q$ be the vertical and horizontal points at infinity. For $L(5)$ the grid coordinates are $\{0,1,2\}$ on both axes and the obliques are $y=x,\ y=x+1$. For $L(6)$ the grid coordinates on both axes are $\{0,1,t\}$ with $t^2-t+1=0$. The obliques are $y=x$ and $y=(t-1)x+1$. The latter map permutes $0,1,t$ cyclically. These incidences also give the two grids in Section~\ref{m06:sec:incidence}. Both planes have six doubles, six triples and two quadruples. Thus $a_3+2a_4=8$, where $a_i$ counts omitted $i$-fold points.

If only one quadruple is omitted, all six triples are omitted. In $L(5)$ the line $y=x$ meets all other lines at omitted triples, including the point at infinity of the obliques, disconnecting the boundary. For $L(6)$ all six triples are finite. In a meridian presentation, the row of an omitted triple is the sum of its three line meridians. Summing the three rows on each oblique and subtracting gives $3(e_8-e_9)$, with $e_8,e_9$ the oblique meridians. The six distinct rows are dependent modulo three. To see that the dependence survives all expansions, start with $n$ line meridians and the single projective relation that their sum is zero. Reinstating an omitted exceptional in the open surface kills its meridian, giving one further row per omission. This follows also from the relative homology sequence for adjoining smooth divisors, or from \cite[\S5.1]{Aguilar}. The resulting matrix has $n$ rows and $n$ columns. Hence its cokernel modulo three is nonzero, contradicting integral acyclicity.

If both quadruples are omitted, four triples are omitted. They are all finite because otherwise the line at infinity in $L(5)$ would be isolated. A plane member of degree $3m$ with multiplicity $2m$ at $P,Q$ must contain at least $m$ copies of $PQ$ by B\'ezout. After subtracting them, the pencils through $P,Q$ give an effective divisor of bidegree $(m,m)$ on $\PP^1\times\PP^1$ with multiplicity at least $m$ at the four selected grid points. Indeed $2H-E_P-E_Q$ on the blowup of $P,Q$ is the pullback of $(1,1)$ and all four points are away from the contracted line.

View the four grid points as edges between their row and column labels. If three are disjoint edges, the three corresponding pairs determine the graph of a projectivity of $\PP^1$, a smooth $(1,1)$-curve $C$. The fourth point repeats an $x$-coordinate and does not lie on $C$. If $C$ occurs with coefficient $u<m$, its residue meets $C$ in $2(m-u)$ but requires at least $3(m-u)$. Thus the whole divisor must be $mC$, which misses the fourth point.

Otherwise the four edges are covered by two vertices, by the bipartite matching theorem. Every grid row and column contains at most two selected points. If the cover uses a row and a column, each contains two selected points away from their mutual intersection. In the full arrangement those two grid lines then meet the rest only at the omitted quadruples and omitted triples. Their one common ordinary intersection cannot connect them to the rest. If the cover uses two rows, their four points occupy at least three columns: the finite triples on the two obliques form a six-edge cycle for $L(6)$ and a five-edge path for $L(5)$, neither containing a four-cycle. Each of the two row fibers must occur with coefficient at least $m/2$, by intersecting its residue with that fiber at the two required points. They exhaust the entire row degree, with coefficient exactly $m/2$ each. At least three column fibers would now be needed with coefficient $m/2$ each, exceeding the column degree. The column case follows by interchanging factors.

Finally, $L(7)$ has the line at infinity, four vertical lines $V_i$ at $x=i$ for $0\le i\le3$, three horizontal lines $H_j$ at $y=j$ for $0\le j\le2$, and $y=x,\ y=x-1$. There are eight doubles, seven triples, a quadruple $Q$ and a quintuple $P$. Equation~\eqref{m06:eq:rig-count} reads $a_3+2a_4+3a_5=11$. It forces omission of $P,Q$ and six triples. The seventh triple must be the oblique point at infinity to keep $PQ$ connected. Blow up $P,Q$ and the six finite triples. The required class on this model is
\[
 A=4H-3E_P-2E_Q-\sum_{s} E_s .
\]
Consider the following effective divisor on that blowup, with tildes denoting strict transforms:
\[
 N=3\widetilde V_0+\widetilde V_1+\widetilde V_2+3\widetilde V_3
       +2\widetilde H_0+\widetilde H_1+2\widetilde H_2 .
\]
It has degree $13$ and multiplicities $8,5$ at $P,Q$. In the order $(0,0)$, $(1,0)$, $(1,1)$, $(2,1)$, $(2,2)$, $(3,2)$ its six multiplicities are $(5,3,2,2,3,5)$. Its intersections with the four vertical strict transforms are all zero, and with the three horizontal strict transforms they are $0,4,0$. All other irreducible curves have nonnegative intersection with the displayed effective divisor. Thus $N$ is nef and
\[
    N\cdot A=13\cdot4-8\cdot3-5\cdot2-(5+3+2+2+3+5)=-2 .
\]
No positive multiple of $A$ is effective. This finishes the proof of Theorem~\ref{m06:th:integral-lines}.\hfill$\square$

The two theorems place independent restrictions on an integral counterexample. Every plane model would have total degree at least seven and would contain a nonlinear component. The rational examples of total degree seven have $H_1(U_{a,b},\ZZ)=\ZZ/a\oplus\ZZ/b$, with both factors nontrivial. There are integral homology planes without a linear plane divisor, including a surface of tom Dieck discussed in \cite[\S11]{Palka}. The existence of an unrestricted integral example with a nonzero section, or a proof of vanishing for all such surfaces, remains open in this work.

\subsection{Integral homology and plane boundaries of degree seven}\label{m06:sec:septic}

We continue to use the total degree of the reduced plane image. The two cubics of Section~\ref{m06:cubics} attain degree seven with a nonzero half-adjoint section. First we show that every resolution and marking of their plane divisor has integral torsion. Then we prove vanishing for ordinary septic boundaries and for a smooth conic with five lines, allowing tangencies. We also bound the degree of a plane model with only simple singularities. Finally we characterize nonvanishing without a degree bound by a numerical inequality on the fibers of a primitive regular function.

\subsubsection{Meridians at a singularity of one component}

Let $\pi:X\to\PP^2$ be a plane model of a smooth rational homology plane, and write $B=B_1+\cdots+B_n$ for the reduced plane divisor, with $d_i=\deg B_i$. We call an exceptional prime \emph{omitted} if it is not a component of $D$. We may resolve the full transform of $B$ by further blowing up boundary points. The count of omitted primes stays equal to $n-1$. Indeed, $D$ has $\rho(X)$ components and $\pi$ has $\rho(X)-1$ exceptional primes. Every exceptional prime lies over $B$: the image of the connected boundary has no isolated point, and a complete exceptional curve disjoint from $D$ would lie in the affine surface $S$.

\begin{proposition}\label{m06:prop:private-node}
Form a square integer matrix $M$ with first row $(d_1,\ldots,d_n)$ and one row $(\operatorname{ord}_E\pi^*B_i)_{i=1}^n$ for each omitted exceptional prime $E$. Then
\[
 H_1(S,\ZZ)\cong\ZZ^n/\langle\text{rows of }M\rangle .
\]
If $S$ is an integral homology plane, any point where one $B_j$ has two or more analytic branches lies on another component of $B$.
\end{proposition}
\begin{proof}
The plane complement has meridian generators $e_i$ and one relation $\sum d_i e_i=0$, by the relative homology sequence of the plane and the complement. Adding the open parts of the omitted curves kills their meridians. One can first remove their finitely many intersections, which leaves $H_1$ unchanged on a smooth complex surface, and then apply the relative sequence with disjoint smooth divisors. A small transverse disk to $E$ gives its meridian $\sum_i(\operatorname{ord}_E\pi^*B_i)e_i$. This is also the meridian calculation in \cite[\S5.1]{Aguilar}.

Suppose $p$ belongs only to $B_j$ and has at least two branches. After embedded resolution, the path over $p$ joining two branch ends closes to a cycle on the vertex representing the strict transform of $B_j$. This includes the case of two edges between the same vertices. A boundary tree must omit an exceptional prime over $p$. Its row has only one nonzero entry $u=\operatorname{ord}_E\pi^*B_j\ge\operatorname{mult}_pB_j\ge2$. The first inequality follows since the valuation of the maximal ideal of $p$ is at least one. A square unimodular matrix cannot have such a row.
\end{proof}

For $B=\ell+C_++C_-$ from Section~\ref{m06:cubics}, the two affine nodes lie solely on their respective cubic. Each requires an omission, and $n-1=2$ exhausts the omissions. In the indicated order the rows are $(1,3,3),(0,u,0),(0,0,v)$ with $u,v\ge2$. Consequently every marking that gives a rational homology plane with this fixed plane image has
\[
 H_1(S,\ZZ)\cong \ZZ/u\ZZ\oplus\ZZ/v\ZZ .
\]
This also rules out changing the expansion weights at these nodes to get an integral example.

\subsubsection{Ordinary multiple points and the degree of a section}

For $p\in\operatorname{Sing}B$ let $r_p$ be the number of analytic branches. Denote by $\delta_p$ the delta invariant. An ordinary multiple point has smooth branches with distinct tangents. On a resolution, prune the exceptional tree over each $p$ down to the paths between its branch ends. Keep the vertices of the strict transforms. As in the proof of Theorem~\ref{m06:th:sextic}, the cycle rank of the connected graph so obtained is $1-n+\sum_p(r_p-1)$. A vertex of degree $v\ge1$ can destroy at most $v-1$ cycles when deleted. In particular, if every omitted vertex on these paths has degree at most three and $a$ omissions have degree three, then
\begin{equation}\label{m06:eq:septic-tree}
 W:=\sum_p(r_p-1)\ \le\ 2(n-1)+a .
\end{equation}
We may blow up double points when necessary so that a cut is represented by a vertex. Additional blowups subdivide edges or add twigs. Removing the omitted vertices leaves a subgraph of the boundary tree.

Suppose $0\ne s\in H^0(X,m(2K_X+D))$, $m>0$, and $\deg B=7$. Its effective divisor pushes down to a degree $m$ plane divisor $P$. For every exceptional valuation occurring on the resolution, effectiveness gives
\begin{equation}\label{m06:eq:septic-valuation}
 \operatorname{ord}_E\pi^*P\ \ge\ m\big(\operatorname{ord}_E\pi^*B-2a_E-b_E\big),\qquad
 a_E=\operatorname{ord}_E(K_X-\pi^*K_{\PP^2}),\quad b_E=\mathbf1_{E\subset D}.
\end{equation}
This follows by comparing the divisor with the pullback of its pushforward in the independent exceptional prime classes. At the first blowup of a point of multiplicity $j$ it reads $\operatorname{mult}_pP\ge m(j-3+\mathbf1_{E\not\subset D})$. In particular, $j\le4$, every first exceptional at a quadruple point is retained, and such a point demands multiplicity $m$ on $P$. An ordinary triple whose first exceptional is omitted makes the same demand. Two distinct points of multiplicity $m$ on a degree $m$ effective divisor force it to be $m$ times their joining line, by B\'ezout after successively removing that line.

\begin{theorem}\label{m06:th:ordinary-septic}
A smooth integral homology plane with an ordinary septic plane divisor satisfies $\kappa(K_X+D/2)=-\infty$. More generally, for a smooth rational homology plane with a nonlinear septic plane divisor, suppose every point with at least three analytic branches is ordinary. If some positive multiple of $2K_X+D$ has a section, then
\[
 c:=\sum_p\left(\delta_p-\binom{r_p}{2}\right)\ \ge\ 14-2n .
\]
In particular, only ordinary singularities, or a single unit of excess $c$, are impossible in this nonlinear case.
\end{theorem}
\begin{proof}
Write $b,t,h$ for the numbers of points with two, three and four branches, and $a$ for the number of omitted first exceptionals at triples. A one-branch point contributes zero to $W$. The multiplicity bound in \eqref{m06:eq:septic-valuation} excludes higher branch numbers. For two branches the pruned local graph is a path. For ordinary triples and quadruples it is a star, whose middle vertex is the first exceptional. Thus \eqref{m06:eq:septic-tree} gives $b+2t+3h\le2(n-1)+a$. Rationality of the normalizations gives $b+3t+6h=14+n-c$ since $p_a(B)=15$. Hence
\[
 t+3h+a\ge16-n-c,\qquad 3t+6h\le14+n-c,\qquad
 34\le4n+3(h+a)+2c .
\]
There are $h+a$ points demanding multiplicity $m$ on $P$. If there are at least three, their common line must be a component of $B$, as $3+3+3>7$. Its residual sextic meets it with multiplicity at least two at each such point. Consequently there are exactly three points, all are triples and they account for every intersection with the residual curve. Their three first exceptionals are omitted. At each the cut separates the strict line from the other branches. It has no other route to the remaining strict components, contradicting the connectedness of $D$. Thus $h+a\le2$. Substitution yields $c\ge14-2n$. A nonlinear septic has $n\le6$ and $c=0$ when all singularities are ordinary. For seven lines in the integral case use Theorem~\ref{m06:th:integral-lines}.
\end{proof}

\subsubsection{A smooth conic and five lines}

Neusel studied tree resolutions of arrangements consisting of lines and one conic, as recorded in \cite[discussion of earlier examples, p.~14, and reference Neu92]{Pelka}. Here we compute the sign for every marking of the degree-seven arrangements.

\begin{lemma}\label{m06:lem:conic-cremona}
Suppose an integral homology plane has a plane divisor consisting of a smooth conic $Q$ and lines. If three distinct points on $Q$ meet every line of the arrangement, then the surface has a linear plane divisor and satisfies negativity.
\end{lemma}
\begin{proof}
The three noncollinear points define a quadratic Cremona transformation. On their blowup the transform of a degree $d$ curve maps to degree $2d-\sum_{i=1}^3m_i$, where $m_i$ are its multiplicities there. The conic maps to a line. Each original line maps to a line or a point. The new exceptional components map to lines, and components exceptional away from these three centers map to points. To obtain the map from a completion of the same open surface, blow up a center on the boundary if the given model is still an isomorphism above it. Otherwise it already factors through the first blowup there. Theorem~\ref{m06:th:integral-lines} applies.
\end{proof}

\begin{theorem}\label{m06:th:one-conic}
Suppose a smooth complex integral homology plane has a plane divisor consisting of a smooth conic and five distinct lines. On every log smooth completion $(X,D)$ and for every $m\ge1$,
\[
 H^0\bigl(X,\mathcal O_X(m(2K_X+D))\bigr)=0 .
\]
Arbitrary tangencies and concurrences are allowed. The same conclusion for fewer lines follows from Theorem~\ref{m06:th:sextic}.
\end{theorem}
\begin{proof}
Assume a nonzero section and exclude the three-point cover of Lemma~\ref{m06:lem:conic-cremona}. Write $h$ for the number of points on $Q$ containing at least two lines, and $t$ for the number of tangent lines. No point on $Q$ contains three lines, since two further points would cover the two remaining lines. Encode each of the $h$ points by its pair of line labels. Two disjoint pairs would give a three-point cover with the fifth line. Hence these pairs are pairwise intersecting. They form a star or a triangle. In a star the common line meets $Q$ in at most two distinct points. Thus $h\le3$, and for $h=3$ the three lines form an inscribed triangle.

A point common to all five lines violates \eqref{m06:eq:septic-valuation}. For the remaining line arrangements put $u=10-\sum_p(j_p-1)$, with $j_p$ the number of lines at a line intersection, and let $s$ be the number of ordinary triple points of the line arrangement. All points with $j_p\ge3$ are off $Q$. The possibilities are
\[
\begin{array}{c|cccc}
 &\text{only doubles}&\text{one triple}&\text{two triples}&\text{one quadruple}\\
 (u,s)&(0,0)&(1,1)&(2,2)&(3,0).
\end{array}
\]
Indeed two triples share one line and exhaust the five lines. A third triple is impossible because the remaining four double points form a two-by-two grid. A quadruple leaves only one line outside its pencil.

Adding $Q$ increases $W$ by its number of distinct intersections with the lines, namely $10-t-h$. Consequently $W=20-u-t-h$. A quadruple off $Q$ retains its middle vertex. At each of the $s+h$ three-branch points there is exactly one trivalent vertex in the pruned tree. If $o$ of these vertices are omitted, \eqref{m06:eq:septic-tree} gives
\begin{equation}\label{m06:eq:conic-budget}
 o\ge10-u-t-h,\qquad o\le s+h,\qquad t+2h+u+s\ge10 .
\end{equation}
An omitted ordinary trivalent vertex demands multiplicity $m$ on $P$. At a point of $Q$ with two lines, one tangent, the transverse line separates after the first blowup. The trivalent vertex is the second exceptional. It has $a_E=2$ and $\operatorname{ord}_E\pi^*B=5$, with multiplicities $(2,2,1)$ for the conic, tangent and transverse line. If it is omitted, \eqref{m06:eq:septic-valuation} forces $P$ to pass through the point. Deleting it separates all three branch ends.

For $h=0$, inequality \eqref{m06:eq:conic-budget} fails even with five tangents. For $h=1$ at least one line through the marked point is a secant, so $t\le4$. Equality in the budget forces $t=4$ and $u=s=2$. The two triple centers share an axis. Through any point off a smooth conic there are at most two tangents, as is seen by intersecting the dual conic with the pencil of lines through the point. If the axis were tangent, at most three of the five lines could be tangent. Thus all four other lines are tangent. Two distinct tangents cannot meet on $Q$, and the axis meets them only at the two centers off $Q$. This contradicts $h=1$.

For $h=3$, the three sides of the inscribed triangle are secants, so $t\le2$. A multiple point off $Q$ would have to consist of the two remaining lines and one side, so $u=s\le1$. The budget forces $t=2$, $u=s=1$, and omission of the trivalent vertices at all three triangle vertices. These are ordinary triples. They cannot all have multiplicity $m$ on $P$ since they are noncollinear.

It remains to consider $h=2$. Denote the common secant by $A$, its two points on $Q$ by $p,q$, and their companion lines by $B_p,B_q$. Now $t\le4$. The budget excludes $u=0$. If $u=3$, $A$ must be the fifth line outside the quadruple pencil: a pencil line can meet other lines away from its center in only one point. At most two pencil lines are tangent, whereas the budget requires at least three tangents. If $u=1$, then $t=4$, and the four lines other than $A$ are tangent. The off-conic triple lies on $A$ and the two tangents other than $B_p,B_q$. The trivalent vertices there and at $p,q$ must all be omitted. These are all the points where $A$ meets the other components. Cutting all three separates $A$ from them, contrary to connectedness.

Finally $u=s=2$. Write $R_1,R_2$ for the triple centers and $Z$ for the axis. The line $A$ is off the axis. Relabel so that $A$ and a fourth grid line pass through $R_1$, while $B_p,B_q$ pass through $R_2$. The three lines $Z,B_p,B_q$ through $R_2$ include at most two tangents. Hence $t\le3$, and at least $6-t\ge3$ of the four trivalent vertices over $R_1,R_2,p,q$ are omitted. If both centers are omitted, then $P=mZ$, which misses $p,q$, one of whose trivalent vertices is omitted. Otherwise $t=3$ and the omitted vertices are those over $p,q$ and one center. If that center is $R_1$, the cuts disconnect $A$. If it is $R_2$ and the triple at $p$ is ordinary, then $P=m B_p$ misses $q$. The same argument applies with $p,q$ exchanged. This leaves tangency at both $p$ and $q$. In the presentation of Proposition~\ref{m06:prop:private-node}, the two omitted rows are
\[
 2e_Q+2e_{B_p}+e_A,\qquad 2e_Q+2e_{B_q}+e_A .
\]
They coincide modulo two. The square presentation cannot be unimodular, contradicting integral homology. This exhausts the possibilities.
\end{proof}

\subsubsection{Simple singularities and canonical poles}

\begin{proposition}\label{m06:prop:ade-plane}
If the reduced plane divisor of a smooth rational homology plane has only simple (ADE) singularities, its degree $d$ is at most nine. In degrees $7,8,9$ at least $2,5,7$, respectively, of the three-branch joining vertices must be omitted. In particular the number of plane components in those degrees is at least $3,6,8$, respectively.
\end{proposition}
\begin{proof}
A simple plane singularity has at most three branches. Only type $D_{2j}$ ($j\ge2$) has three, with one trivalent vertex in the pruned tree. Let $a$ be the number of these vertices omitted, so $a\le n-1\le d-1$. The normalization formula and $\mu_p=2\delta_p-r_p+1$ yield
\[
 \mu(B)=(d-1)(d-2)+2(n-1)-W\ \ge\ (d-1)(d-2)-a
\]
by \eqref{m06:eq:septic-tree}, which is independent of degree. Simple singularities are weighted homogeneous, so $\mu$ equals the total Tjurina number. The bounds for reduced simply singular curves are $3j(j-1)+1$ in degree $2j$ and $3j^2+1$ in degree $2j+1$ for the degrees under consideration \cite[Remark~2.2, proof of Theorem~2.9, and Proposition~5.1]{DimcaPokora}. Subtraction gives $a\ge j^2-3j+1$ and $a\ge j^2-2j-1$, respectively. For $j\ge5$ these bounds exceed $d-1$ in both parities. Substitution at $d=7,8,9$ gives the stated numbers.
\end{proof}

The degree bound is attained by the nine lines of Section~\ref{m06:hesse}, with twelve ordinary triples of type $D_4$. In particular a degree-nine ADE model can contain at most one conic and no higher-degree component.

\begin{proposition}\label{m06:prop:polar-nef}
Let $(X,D)$ complete a smooth integral homology plane, and write $K_X\sim\sum_i a_iD_i$ in its integral boundary basis. At least one $a_i\le-2$. If the intersection matrix of the components with $a_i\ge0$ is negative definite, then $H^0(X,m(2K_X+D))=0$ for every $m\ge1$. This includes an empty set of such components. More generally, a nonzero section forces a nonzero effective nef divisor supported on these components.
\end{proposition}
\begin{proof}
Choose the two-form $\omega$ with $\operatorname{div}\omega=\sum a_iD_i$ as in Proposition~\ref{m06:prop:integral-section}. Adjunction gives $0\to\omega_X\to\omega_X(D)\to\omega_D\to0$. Both end sheaves have zero global sections, since $X$ is rational and the nodal rational tree $D$ has $H^1(D,\mathcal O_D)=0$. Thus $\omega$ cannot have only simple poles. A nonzero section gives $f\omega^{\otimes 2m}$ and along every polar component
\[
 \operatorname{ord}_{D_i}(f)\ \ge\ m(-2a_i-1)>0 .
\]
Along a component with $a_i\le-2$ the function has a zero of order at least $3m$. The function is regular on $S$ and nonconstant. Its divisor of poles $T$ is therefore nonempty and supported on components with $a_i\ge0$. Its zero divisor is effective, linearly equivalent to $T$ and shares no component with $T$. For a curve in $T$ intersect the zero divisor; for any other curve intersect $T$ itself. This proves that $T$ is nef, hence $T^2\ge0$, which is impossible on a negative definite support.
\end{proof}

The support test alone cannot settle log general type: if $K_X+D$ is big then $\sum_{a_i\ge0}(a_i+1)D_i$ is big, since it differs from $K_X+D$ by an effective divisor. The orders of $f$ impose a further restriction on the polar components.

\begin{proposition}\label{m06:prop:polar-fiber}
If an integral homology plane admits a nonzero half-adjoint section, there is a boundary blowup on which the divisor of poles $P_\omega$ of its canonical trivialization has negative definite support and satisfies
\[
 p_a(P_\omega)=1+\tfrac12 P_\omega\cdot Z_\omega\ge1 ,
\]
where $Z_\omega$ is the divisor of zeros of the same form. On this model at least one polar component meets three other polar components.
\end{proposition}
\begin{proof}
Resolve the function in Proposition~\ref{m06:prop:integral-section} and take its Stein factorization $f=\eta\circ h$ with $h$ having connected fibers. The base of $h$ is $\PP^1$, since it is a smooth projective curve dominated by a rational surface, and $\eta$ is finite. At least one point of this base is omitted by $h(S)$, since $f$ is regular on $S$. At most one point can be omitted. Indeed, the ratio of two distinct omitted points would pull back to a nonconstant invertible regular function on $S$, and the boundary basis forces the divisor of any unit to be zero on the completion. Thus every fiber above a zero of $\eta$ meets $S$. The boundary valuation inequality still holds after resolution, by the blowup formula in Proposition~\ref{m06:prop:integral-section}. Every polar component lies in such a fiber, since $\operatorname{ord}_{D_i}f>0$ there. Its union with all the other polar components misses at least one component of that fiber. The intersection matrix of a proper subset of the components of a connected fiber is negative definite, by the fiber intersection lemma. Different fibers are disjoint. Adjunction applied to the effective divisor $P_\omega$, using $K_X\sim Z_\omega-P_\omega$ on the resolved model, gives the asserted identity.

For completeness, every nonzero effective cycle on a negative definite chain of smooth rational curves has arithmetic genus at most zero. When all weights are $-b_i\le-2$, write $V=\sum v_iD_i$ and take the two end values outside the chain to be zero. Then
\[
 V^2+K_X\cdot V
 =-\sum_i(v_{i+1}-v_i)^2-\sum_i(b_i-2)v_i(v_i-1)\le-2 .
\]
A $(-1)$-curve in the chain can be contracted to give a shorter negative definite chain. For $V=\sigma^*\bar V-kE$, arithmetic genus drops by $k(k-1)/2$ under passage from $\bar V$ to $V$. If $\bar V=0$ then $p_a(vE)=1-v(v+1)/2\le0$. This proves the claim by induction. A disjoint union of such nonzero cycles has arithmetic genus at most zero as well. The polar support is a subgraph of a tree and its pole cycle has arithmetic genus at least one. Some vertex must therefore have at least three neighbours in the polar support.
\end{proof}

\subsubsection{An exact test on a pencil of arbitrary degree}

Call a nonconstant regular function $h:S\to\A^1$ primitive if its general fiber is connected. Resolve the map to give $h:X\to\PP^1$ by boundary blowups, and let $D=X\setminus S$ with the reduced structure. Fix the canonical two-form $\omega$ on $S$, unique up to scalar. For each irreducible component $C$ of a fiber put $a_C=\operatorname{ord}_C\omega$, $b_C=\mathbf1_{C\subset D}$, and $l_C=\operatorname{mult}_C(h^*t)$ if $C$ lies over $t$. In particular $a_C=b_C=0$ if $C$ meets $S$. Set
\begin{equation}\label{m06:eq:pencil-cost}
 d_t=\max_{C\subset h^{-1}(t)}\frac{-2a_C-b_C}{l_C}
 \quad(t\in\A^1),\qquad
 d_\infty=\min_{C\subset h^{-1}(\infty)}\frac{2a_C+b_C}{l_C}.
\end{equation}
Every finite fiber meets $S$: otherwise $h-t$ would be a nonconstant unit. Hence $d_t\ge0$, and only the finitely many fibers containing poles of $\omega$ can have $d_t>0$. The integer $l_C$ can exceed one even on a reduced boundary.

For finite $t$, the multiplicities of the components that meet $S$ have greatest common divisor one. Indeed $\Pic(S)=0$ since the boundary generates $\Pic(X)$. If $\operatorname{div}_S(h-t)=kV$ with $k>1$, the effective divisor $V$ is principal, say $V=\operatorname{div}_S(g)$. Then $h-t=cg^k$ because all units on $S$ are constant. A general fiber of this expression splits into $k$ nonempty disjoint fibers of $g$, contradicting primitivity.

\begin{theorem}\label{m06:th:pencil-exact}
Suppose $S$ is a smooth integral homology plane, and fix a primitive $h$ as above. If $\omega$ has a pole on a horizontal boundary component, no nonzero section of $m(2K_X+D)$ restricts on $S$ to $F(h)\omega^{\otimes 2m}$ with $F$ a polynomial, for any $m\ge1$. If $\omega$ is regular along all horizontal components, the dimension of the space of these sections is exactly
\begin{equation}\label{m06:eq:pencil-dimension}
 \max\left\{0,\,1+\lfloor m d_\infty\rfloor
                    -\sum_{t\in\A^1}\lceil m d_t\rceil\right\}.
\end{equation}
Consequently a nonzero half-adjoint section exists on $S$ for some positive multiple if and only if there is a primitive $h$ regular on $S$, with $\omega$ regular on its horizontal boundary, such that
\begin{equation}\label{m06:eq:pencil-sum}
 \sum_{t\in\A^1}d_t\ \le\ d_\infty .
\end{equation}
Any $h$ satisfying these conditions has general fiber of positive geometric genus.
\end{theorem}
\begin{proof}
For a polynomial $F(T)\ne0$, the order of $F(h)$ along $C$ over a finite $t$ is $l_C\operatorname{ord}_t(F)$. Over $\infty$ it is $-l_C\deg F$. Along horizontal curves the order is zero. Membership in the section space is the prime-by-prime condition
\[
  \operatorname{ord}_C(F(h))+m(2a_C+b_C)\ge0 .
\]
At a horizontal boundary it is exactly $a_C\ge0$, since $a_C$ is integral. At a finite fiber it requires $F$ to be divisible by $(T-t)^{\lceil m d_t\rceil}$. At infinity it requires $\deg F\le\lfloor m d_\infty\rfloor$. Multiplying the required factors and counting the remaining polynomial coefficients proves \eqref{m06:eq:pencil-dimension}. Evaluation at the nonconstant $h$ is injective. Taking $m$ divisible by the denominators proves sufficiency in \eqref{m06:eq:pencil-sum}, including equality, and the dimension formula proves necessity for this pencil.

For an arbitrary nonzero section write its restriction as $f\omega^{\otimes 2m}$ by Proposition~\ref{m06:prop:integral-section}. The Stein factorization of the resolved $f$ in Proposition~\ref{m06:prop:polar-fiber} has base $\PP^1$. All points above $\infty$ are omitted by the image of $S$, which omits exactly one point. Choose this point as the infinity of the intermediate base. The map $h$ then restricts to a primitive regular function on $S$, and the finite map from this base to the original target is a polynomial $F$. This proves necessity for an arbitrary section. Conversely the polynomial constructed by clearing denominators gives an effective section on the resolution, hence also on any log smooth completion by the boundary blowup formula. On a general smooth fiber of $h$, division of $\omega$ by $dh$ gives a nonzero regular differential as in Proposition~\ref{m06:prop:integral-section}, proving the last assertion.
\end{proof}

For $S=\A^2$, take $\omega=dx\wedge dy$. If $h$ is any nonconstant polynomial of total degree $e$, the strict transform of the line at infinity occurs in its pole fiber with multiplicity $e$, and $\omega$ has order $-3$ there. Hence $d_\infty\le-5/e<0$, whereas every $d_t\ge0$. This checks the signs on all polynomial pencils of the affine plane.

The remaining smooth-component septic partitions are two conics with three lines and three conics with one line. Section~\ref{m06:sec:mixed-elliptic} handles their tangencies and concurrences. Proposition~\ref{m06:prop:polar-nef} gives a test on a completion without assuming a plane model. Theorem~\ref{m06:th:pencil-exact} gives a degree-independent target. General negativity would follow if every primitive positive-genus pencil with regular horizontal two-form satisfied the strict reverse of \eqref{m06:eq:pencil-sum}. This universal inequality remains open here.

\subsection{Smooth septic components and genus-one pencils}\label{m06:sec:mixed-elliptic}

A smooth rational plane curve is a line or a conic, by adjunction. Thus only two degree partitions remain after the linear and one-conic cases in total degree seven. We treat both by exact elimination. We also exclude two binomial curves on a toric model in arbitrary degree. Independently, we derive a restriction on every genus-one pencil in the section criterion of Theorem~\ref{m06:th:pencil-exact}.

\begin{theorem}\label{m06:th:all-smooth-septics}
Let $S$ be a smooth complex integral homology plane. Suppose it has a plane model whose reduced plane divisor has total degree at most seven and whose irreducible plane components are all smooth. Then on every log smooth completion $(X,D)$ and for all $m\ge1$,
\[
 H^0(X,\mathcal O_X(m(2K_X+D)))=0 .
\]
There is no transversality assumption. In particular this treats two smooth conics with three lines and three smooth conics with one line.
\end{theorem}

\subsubsection{Finite contact and homology tests}

Assume a section exists on a model with $n$ smooth components of degrees $d_i$. The boundary is big, hence $2(K_X+D)=(2K_X+D)+D$ is big. The open surface is affine of log general type. Each omitted exceptional curve meets $D$ in at least two distinct points, by affineness and the absence of closed affine lines \cite{MT}.

At a proper point where two or more strict branches meet, record their labels in a set $I$. After the first blowup, partition $I$ by tangent direction and follow just the parts of size at least two. Repeat until the strict branches are separated. These are free infinitely near points: a strict smooth branch is transverse to the exceptional created by blowing up its point, and the following center lies on that exceptional alone. For labels $i,j$, the number of common centers above a point is their local intersection multiplicity. Consequently the budget for the total number of their common centers is $d_i d_j$. A multiset of rooted trees constructed by exhausting these budgets includes every possible complex contact configuration. Ordinary double points fill any residual pair budget.

Let $W$ be the surface obtained by blowing up all the recorded centers, including ordinary doubles. A completion of the given $S$ can be chosen to dominate $W$. Any further separation required on the given completion is at a point on a strict boundary branch. Boundary blowups preserve the open surface and the half-adjoint sections. Let $G$ be the full dual graph on $W$ of the strict curves and all exceptionals. A new exceptional is joined to its parent and to each strict branch that separates there and has no further recorded center there. This constructs the graph with one vertex per strict curve and per center, including exceptional twigs where tangency separates late.

Write $O$ for the set of original exceptional vertices whose strict transforms are omitted, and $e(O)$ for the number of edges internal to $O$. By Proposition~\ref{m06:prop:private-node} there are $n-1$ omissions in all. We use the following necessary graph conditions:
\begin{align}
 &G\setminus O\text{ is connected},\qquad |O|\le n-1,\qquad
 |N_G(v)\setminus O|\ge2\quad(v\in O),\label{m06:eq:mixed-connected}\\
 &\sum_{v\in O}(\deg_G(v)-2)-e(O)=b_1(G)-(n-1).\label{m06:eq:mixed-budget}
\end{align}
Indeed, additional blowups subdivide edges or start trees attached at a single vertex. In a newly attached tree an omitted vertex meeting the connected $D$ in two directions is impossible: deleting that vertex disconnects those directions. An interior omission on an original edge needs two retained sides. There can be only one such omission, and both endpoints must be retained, since a retained segment between two omissions would be disconnected from the rest of $D$. A retained piece of a new twig meeting an omitted vertex could only be connected to $D$ through that vertex. This proves the neighbor condition and shows that every further omission cuts one edge between vertices of $G\setminus O$. Deleting the resulting $n-1-|O|$ edges leaves a tree. Computing its edge count gives \eqref{m06:eq:mixed-budget}, including the internal-edge term when two original omissions are adjacent.

The first meridian row is $d=(d_i)$. For the exceptional indexed by a center $j$ with label set $I_j$ and exceptional parent $p$, its valuation row is
\[
 v_j=\mathbf1_{I_j}+v_p,\qquad v_p=0\text{ at a proper center}.
\]
The rows $d$ and $v_j$ for $j\in O$ must be independent over every prime field, since they belong to the square unimodular presentation. Failure for any tested prime is sufficient to discard a marking.

For a further exclusion write classes on $W$ as $(d;m_1,\ldots,m_k)$, meaning $dH-\sum m_je_j$ in the total-transform basis. Let $b_j=1$ for a retained original exceptional and zero otherwise, and put $b_p=0$ at a proper center. The pushforward of $2K_X+D$ to $W$ has class
\begin{equation}\label{m06:eq:mixed-adjoint}
 A=(1;\ |I_j|-2-b_j+b_{p(j)}\ (1\le j\le k)).
\end{equation}
Indeed a strict curve has multiplicity one at every center containing its label, and a strict exceptional has class $e_j-\sum_{p(i)=j}e_i$. If a nonnegative integral combination $N$ of these prime curves meets each of them nonnegatively, then $N$ is nef: every other irreducible curve meets all the summands nonnegatively. A certificate $N\cdot A<0$ excludes every positive multiple. The stored certificates give the coefficients of $N$, which are checked directly in this diagonal intersection form.

\subsubsection{Exact elimination over the complex numbers}

For clarity we describe the entire enumeration behind Theorem~\ref{m06:th:all-smooth-septics}. Labels can be permuted among equal degrees. At each cluster take each partition of its labels into tangent groups, subtract one from the remaining budget of every pair in the cluster, and recurse on the nonsingleton groups. At the level of proper points take multisets of clusters other than ordinary doubles in nondecreasing order; fill the remaining budgets with doubles. This terminates since each charged center consumes at least one unit of a pair budget. Enumerate all subsets $O$ of at most $n-1$ eligible exceptional vertices and impose \eqref{m06:eq:mixed-connected}--\eqref{m06:eq:mixed-budget}. For the meridians we test every prime from 2 to 31. Table~\ref{m06:tab:mixed-census} gives the counts from the exact checker. Its nef tests verify integer witnesses, and its last step computes ideals over $\QQ$.
\begin{table}[htbp]\centering
\caption{Necessary conditions for a nonzero half-adjoint on a smooth-component septic. Markings with the same contact trees share the final geometry test.}\label{m06:tab:mixed-census}
\small\begin{tabular}{lrr}\toprule
 & Two conics, three lines & Three conics, one line\\\midrule
Contact configurations & 2720 & 3470\\
Markings satisfying the graph conditions & 4964 & 1283\\
Discarded by meridian dependence & 2043 & 791\\
Discarded by an integral nef certificate & 2638 & 373\\
Markings sent to the plane geometry test & 283 & 119\\
Distinct configurations among these markings & 52 & 46\\
Configurations surviving the plane equations & 0 & 0\\\bottomrule
\end{tabular}
\end{table}

For each of the 98 remaining configurations choose the conic $Q$ incident with the fewest distinct proper sites. The checker verifies that this number is at most four for two conics and at most three for three conics. Parametrize $Q$ by $[s^2:st:t^2]$. Its automorphisms let us fix the first three marked parameters at $[1:0],[0:1],[1:1]$, using only as many as are present. A fourth is $[1:u]$ with $u\ne0,1$. The restriction of any curve of degree $e$ to $Q$ is the binary form of degree $2e$ whose roots are these prescribed parameters with their contact multiplicities. Its nonzero scalar can be absorbed into its equation. Thus every line is determined, while another conic is a lift of its binary quartic plus a scalar multiple of $xw-y^2$. Explicitly a quartic with coefficients $a,b,c,d,e$ lifts to $a x^2+bxy+cxw+dyw+ew^2$. There are at most two free scalars in total.

For two conics let $M$ be the symmetric matrix of the second one. It must be nonsingular. The three computed line equations have zero determinant exactly in the concurrent cases. Each pair of lines has intersection vector $p=L_i\times L_j$. Prescribe the vanishing or nonvanishing of $p^tMp$ from the labels. Tangency to a line $L$ is the equation $L^t\operatorname{adj}(M)L=0$. At a specified tangency point $p$ the vectors $Mp$ and $L$ are proportional. Pairs of identically coincident lines are discarded.

For three conics call the other matrices $R,T$ and the line $L$. Impose nonsingularity, distinctness, and the same line-tangency tests. On $L$ the restrictions of $R,T$ are binary quadratics. Their common divisor has degree $\sum_p\min\{i_p(L,R),i_p(L,T)\}$, prescribed by the contact trees. Degree zero requires a nonzero resultant, degree one requires its vanishing, and degree two requires proportionality. To test $R\cap T$, choose a marked point $p\in R\cap Q$, extend it to a frame $(p,U,V)$ and set $B=sU+tV$. Projection from $p$ gives the parametrization
\[
 \psi=(B^tRB)p-2(p^tRB)B,\qquad G=\psi^t T\psi .
\]
The required orders of the roots of this binary quartic are prescribed. At a marked base point of order $k$, all partial derivatives of $G$ of order below $k$ must vanish at its parameter. For the center of projection use the tangent direction $p^tRB=0$.

Here are the remaining necessary quartic tests, with $a,b,c,d,e$ again the ordinary monomial coefficients. Set
\[
 I=12ae-3bd+c^2,\qquad
 J=72ace+9bcd-27ad^2-27b^2e-2c^3 .
\]
The discriminant is proportional to $4I^3-J^2$. A quadruple root makes the first partial derivatives proportional. A triple root gives $I=J=0$. A double root without a triple root gives $I\ne0$: on $(As+Bt)^2(Cs+Dt)(Es+Ft)$ the value of $I$ is $(AD-BC)^2(AF-BE)^2$. Two distinct double roots make the quartic a square and consequently
\[
 b^2e=d^2a,\qquad 8a^2d=b(4ac-b^2),\qquad 8e^2b=d(4ec-d^2).
\]
These identities follow by expanding a square. Each test is necessary; sufficiency of the tests is unnecessary for an exclusion.

One of the two-conic configurations admits a short direct exclusion. Its conics $Q,R$ meet at a single point with contact four. Send their common tangent to the line at infinity and this point to the vertical direction. Both affine equations now express $y$ as a quadratic in $x$. Their difference has no finite root, so it is a nonzero constant. The marked line through the contact point is transverse there and may be taken as $x=0$. Affine changes preserving its direction put the conics in the form $Q:y=x^2$, $R:y=x^2+1$, still with the marked line $x=0$. The two other lines prescribed by the configuration are the tangent to $R$ at $(0,1)$ and a tangent to $R$ through $(0,0)$. They are $y=1$ and $y=\pm2x$. Their intersection has $x^2=1/4$, whereas the configuration requires it to lie on $Q$ with $y=1$. The same normalization also gives realizable controls for the checker by using $x=0$, $x=1$ and the line at infinity with these two parabolas, or by taking three distinct translates $y=x^2+c$ and the line at infinity.

Given equations $f_i=0$ and inequations $g_j\ne0$, an identically zero $g_j$ is impossible. Otherwise divide the equations by factors already required to be nonzero. For each such factor $g$, saturate the ideal using the elimination variable $z$ and $zg-1$. The resulting rational Gr\"obner bases give the unit ideal, or a required nonzero factor already vanishes modulo the ideal. Thus the complex parameter set is empty in every remaining case. The file \texttt{verify\_mixed.py} reproduces Table~\ref{m06:tab:mixed-census} from the degree lists and the integer certificates. This is the computer-assisted step of the proof. It handles arbitrarily many subsequent blowups by the preceding graph and pushforward arguments.

Theorem~\ref{m06:th:sextic} treats degrees at most six. In degree seven Theorems~\ref{m06:th:integral-lines} and \ref{m06:th:one-conic} cover zero or one conic. The two columns of Table~\ref{m06:tab:mixed-census} exhaust the other smooth-component cases, proving Theorem~\ref{m06:th:all-smooth-septics}.\hfill$\square$

\subsubsection{Two binomial boundary curves in arbitrary degree}

\begin{theorem}\label{m06:th:two-characters}
Suppose a smooth integral homology plane has a birational morphism from a log smooth completion to a smooth projective toric surface $Y$. Assume the reduced boundary image consists of torus-invariant curves together with at most two other curves, each the closure of $\chi^u=c$ in the dense torus, for a primitive character $u\in\ZZ^2$ and $c\in\CC^*$. Then $\kappa(K_X+D/2)=-\infty$. The closures may be singular on the original model.
\end{theorem}
\begin{proof}
Refine the fan by ordinary toric blowups until it contains the two opposite primitive rays perpendicular to each character. A cone containing a needed ray in its interior has the binomial strict curve through its fixed point: the two boundary orders of the character have opposite signs. Subdivision by the sum of the adjacent primitive generators reaches the required ray in finitely many steps by the Euclidean algorithm. At each such center the given completion either already factors through its blowup or can be blown up on the boundary. We can therefore work over this refined toric surface without changing $S$. Each binomial closure is now a smooth rational curve meeting precisely the two indicated invariant divisors, transversely at smooth points of the toric boundary.

When there are no binomial curves, $2K_Y+B$ is the negative of a nonempty effective combination of invariant divisors and has negative intersection with an ample class. With one character, or with two parallel characters, a general fiber of their common ruling is a smooth rational curve meeting the pushed-forward boundary only at the two toric ends that are retained. The half-adjoint thus has negative degree on this moving fiber.

For independent characters $u,v$ put $\delta=|\det(u,v)|$. Their closures $C_1,C_2$ have $\delta$ distinct transverse intersections in the torus: the corresponding torus isogeny has degree $\delta$. The generic fiber of $\chi^u$ on the refined surface is rational, meets the two toric ends of $C_1$ once each, avoids $C_1$, and meets $C_2$ in $\delta$ points. This gives a negative half-adjoint intersection when $\delta=1$.

Consider the full graph made of the entire toric boundary and $C_1,C_2$. A toric $k$-gon has Picard number $k-2$, hence exactly four components from this full divisor and its subsequent exceptionals must be omitted. Indeed the original full divisor has $k+2$ components and every further blowup adds one component and one Picard generator. The graph has cycle rank $3+\delta$: it starts with a cycle, each binomial attaches to it twice, and there are $\delta$ additional edges between the two binomials. Only the four original toric vertices at their ends can give an omitted vertex of valence three. All other original toric vertices have valence two. The two binomial strict curves are retained. An extra omitted vertex on a subdivided edge destroys at most one cycle, and a new pendant tree cannot contribute an omitted vertex by the affine-line argument above. Thus at least $\delta-1$ of the four special toric vertices must be omitted. At least $\delta-1$ of the $\delta$ edges directly joining $C_1,C_2$ must also be cut, since two surviving edges give a cycle. These two kinds of omissions are disjoint. This proves $2(\delta-1)\le4$.

For $\delta=2$ choose the character whose toric end is omitted. Its rational ruling meets the pushed-down boundary in at most one toric end and two points of the other binomial. The intersection of $2K_Y+B$ with a general fiber is at most $-4+3<0$.

For $\delta=3$ the four omissions consist of two special toric vertices and two cuts over torus intersections. The inclusion of the complement of the full divisor into the torus induces a surjection on $H_1$ onto the cocharacter lattice $\ZZ^2$ by general position. Reinstating the omitted curves kills their meridians, as in Proposition~\ref{m06:prop:private-node}. A meridian over a torus intersection has zero torus winding. A meridian of a toric curve has winding equal to its primitive fan generator. The two remaining windings thus have determinant either zero or $\pm3$, being chosen from the two pairs of perpendicular primitive rays. Their quotient in $\ZZ^2$ is nonzero and is a quotient of $H_1(S,\ZZ)$. This contradicts integral acyclicity.
\end{proof}

For example the plane cubics and conics $y^2z=x^3$ and $yz=x^2$ give the two characters $(-3,2)$ and $(-2,1)$ on $z=1$. Their determinant is one. With any subset of the coordinate lines the theorem applies to every integral homology plane marking, even though the cubic is singular.

\subsubsection{Additive fibers of a genus-one pencil}

Fix a primitive regular function $h:S\to\A^1$ as in Theorem~\ref{m06:th:pencil-exact}, now with general fiber of genus one. Resolve it on $(X,D)$ and contract vertical $(-1)$-curves to the smooth relatively minimal genus-one surface $Y$. Write $F_t$ for its scheme-theoretic fiber. We first record consequences that apply even before imposing the section inequality.

\begin{lemma}\label{m06:lem:elliptic-model}
The surface $Y$ is rational elliptic with a section, $K_Y\sim-F_t$, and its fiber at infinity has additive Kodaira type. If $R$ is the Mordell--Weil rank and $r$ is the number of irreducible horizontal boundary components on $X$, then
\begin{equation}\label{m06:eq:horizontal-MW}
 r=1+R+\sum_{t\in\A^1}(s_t-1),
\end{equation}
where $s_t$ is the number of irreducible fiber components on $X$ meeting $S$.
\end{lemma}
\begin{proof}
Finite fibers have no common multiplicity by the factoriality argument preceding Theorem~\ref{m06:th:pencil-exact}. A multiple fiber on $Y$ would have all scheme multiplicities divisible by its multiplicity also after pullback to $X$. The full fiber over infinity lies in the rational tree $D$. A smooth elliptic support would leave a positive-genus component; a multiplicative support would leave a cycle in its resolved graph, also for a nodal fiber. Neither is possible. Over $\CC$ an additive fiber of a relatively minimal genus-one fibration cannot be multiple, by the characteristic-zero multiple-fiber theorem (see \cite[proof of Corollary~2.4]{DKell} for the general restriction). Thus the rational relatively minimal surface has no multiple fibers. The rational genus-one surface criterion gives a section and $K_Y\sim-F_t$ \cite[p.~87]{DZell}.

Let $v_t$ be the number of components of $F_t$ on $Y$. The Shioda--Tate formula on a rational elliptic surface gives $\sum(v_t-1)=8-R$ and $\rho(Y)=10$ \cite[\S\S6,8]{SS}. With $k$ vertical blowups from $Y$ to $X$, the analogous component sum on $X$ is $8-R+k$. The number of vertical boundary components is one plus this sum minus $\sum_{t\in\A^1}(s_t-1)$, since the fiber at infinity lies entirely in $D$. Adding $r$ gives $\#D=\rho(X)=10+k$, proving \eqref{m06:eq:horizontal-MW}.
\end{proof}

\begin{theorem}\label{m06:th:elliptic-rank}
If a genus-one pencil yields a nonzero section in Theorem~\ref{m06:th:pencil-exact}, then
\begin{equation}\label{m06:eq:elliptic-cost}
 \sum_{t\text{ additive on }Y}\frac1{M_t}\ \ge\ 2,
 \qquad M_t=\max_{C\subset F_t}\operatorname{mult}_C F_t .
\end{equation}
Moreover $R\ge2$ and $r\ge3$. In particular no genus-one pencil of Mordell--Weil rank zero or one carries a nonzero section of the stated pencil form, regardless of its plane degree.
\end{theorem}
\begin{proof}
Horizontal regularity implies that $\omega/dh$ is a nonzero regular differential on a general compact genus-one fiber. Such a differential has no zeros. Since $\omega$ trivializes $K_S$, its divisor on $Y$ is vertical. By $K_Y\sim-F_\infty$ it can be written
\[
 \operatorname{div}_Y\omega=\sum_t k_t F_t,\qquad k_t\in\ZZ,\qquad\sum_t k_t=-1 .
\]
Indeed, after adding $F_\infty$ a principal vertical divisor remains, and its defining function is constant on the complete generic fiber and hence belongs to $\CC(h)^*$. At every finite $t$ we have $k_t\le0$. If $k_t>0$ the form vanishes on all its components and on all exceptionals over them, by the blowup formula for a two-form. This contradicts the existence of a point of $S$ on that fiber.

Every finite $t$ with $k_t<0$ has additive type. The strict transforms of all its minimal components are polar and must lie in $D$. A smooth elliptic fiber is therefore impossible. In type $I_n$, the branches at an ordinary node have negative orders $a,b$, and the joining exceptional has order $a+b+1\le-1$. The same holds along every subdivision of that edge. For $I_1$ the first blowup of the node of the single component has order $2k_t+1\le-1$ and joins its two branches. Thus the full circuit survives in the polar support on a resolution, contradicting the boundary tree.

Write a candidate section as $F(h)\omega^{\otimes 2m}$ and put $e=\deg F$. Applying its valuation inequalities just to the strict transforms of the minimal components gives
\[
 \frac{e}{m}\le 2k_\infty+\frac1{M_\infty},\qquad
 \frac{\operatorname{ord}_tF}{m}\ge -2k_t-\frac1{M_t}
 \quad (k_t<0,\ t\ne\infty).
\]
Summing, using $\sum k_t=-1$, gives \eqref{m06:eq:elliptic-cost}. The unstarred additive types $II,III,IV$ have $M_t=1$; every starred type has $M_t\ge2$.

Let $A,N$ count the additive and multiplicative singular fibers of $Y$. A multiplicative fiber has Euler number $v_t$ and an additive fiber has Euler number $v_t+1$. Since $e(Y)=12$, the preceding rank formula gives
\[
 2A+N=4+R .
\]
The Kodaira data used here are recalled in \cite[\S\S4,8]{SS}. If $R\le1$, the weight bound forces exactly two additive fibers, both of type $II,III$ or $IV$. Their combined Euler number is at most eight. Thus at least one multiplicative fiber is needed, and the identity forces exactly one.

These three singular fibers cannot occur together. In an oriented symplectic basis the positive local monodromies of $II,III,IV$ have representatives
\[
 \begin{pmatrix}1&1\\-1&0\end{pmatrix},\quad
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 \begin{pmatrix}0&1\\-1&-1\end{pmatrix}
\]
respectively \cite[Table~1]{EFY}. Over $\mathrm{SL}_2(\mathbb R)$ they are conjugate to rotations with angles $-\alpha$ for $\alpha=\pi/3,\pi/2,2\pi/3$. The signs agree, as is also seen from the negative lower-left entry and the elliptic trace. For two of these conjugates, write their relative conjugating matrix as $k_1\operatorname{diag}(a,a^{-1})k_2$ with $k_i$ rotations and $a>0$. Their product has trace
\[
 2\cos\alpha\cos\beta-(a^2+a^{-2})\sin\alpha\sin\beta
 \le 2\cos(\alpha+\beta)<2 .
\]
The third monodromy, that of $I_n$, has trace two, as does its inverse. The product relation around the three punctures gives a contradiction. Hence $R\ge2$, and \eqref{m06:eq:horizontal-MW} implies $r\ge3$.
\end{proof}

\begin{proposition}\label{m06:prop:elliptic-collision}
For a contributing genus-one pencil there is a finite fiber with $k_t<0$. At every such fiber let $q_t$ count the distinct points where the images on $Y$ of the horizontal boundary curves meet the reduced fiber. Then
\begin{equation}\label{m06:eq:elliptic-collision}
 q_t\le s_t+1=r-R+1-\sum_{t'\in\A^1,\ t'\ne t}(s_{t'}-1).
\end{equation}
In particular $q_t\le r-1$. The finite polar fibers on $Y$ are exactly the finite fibers on which two distinct horizontal boundary images meet. If $r=R+1$, there are at most two such points on each finite polar fiber, and at least $r-1$ distinct horizontal curves pass through a single smooth point of its scheme-theoretic fiber on $Y$.
\end{proposition}
\begin{proof}
If every finite $k_t$ were zero, then $k_\infty=-1$. The upper bound for $\deg(F)/m$ in the preceding proof would be at most $-1$. Fix a finite $t$ with $k_t<0$ and let $\nu:X\to Y$ be the vertical contraction. Every strict transform of a component of $F_t$ is polar. They lie in a connected vertical subgraph $P$ of $D$. Indeed, in resolving the reduced fiber a blowup where two or more polar branches meet, counted with their multiplicities, again introduces a pole: its order is one plus the sum of the branch orders with multiplicity. This applies successively to the non-SNC centers of the additive fiber, so its log resolution connects the strict components by polar curves. Subdividing any subsequent SNC crossing of two polar curves preserves that connection. Blowups at other points preserve the strict components of this connected subgraph and its connecting edges.

The fiber at infinity together with all the horizontal boundary curves forms a connected subgraph $B$ of the dual tree of $D$, vertex-disjoint from $P$. Consider a point $y$ counted by $q_t$. If no component over $y$ meets $S$, the exceptional curves over $y$, if any, are all in $D$. The connected inverse image of $y$ then joins a horizontal curve to a strict component of $F_t$. At a point where $\nu$ is an isomorphism there is simply a direct edge. This gives a path from $B$ to $P$ whose intermediate vertices outside $P$ and $B$ lie over $y$. For two distinct such points these paths have distinct edges and disjoint interiors. The tree of $D$ admits only one such path between the connected subgraphs. Thus at least $q_t-1$ distinct points require a vertical component meeting $S$. All strict components of $F_t$ are in $P$, so these open components are exceptional and each lies over just one point. Hence $s_t\ge q_t-1$.

The equality in \eqref{m06:eq:elliptic-collision} follows from \eqref{m06:eq:horizontal-MW}. Every finite $s_{t'}$ is at least one. Theorem~\ref{m06:th:elliptic-rank} gives $R\ge2$, proving $q_t\le r-1$. At least two of the $r$ curves must therefore meet at some one of these points. Conversely, if $k_t=0$ the two-form on $Y$ has neither poles nor zeros in a neighborhood of $F_t$. Every exceptional divisor over this fiber acquires strictly positive order by the blowup formula, so it is in $D$. If two distinct horizontal images met at a point on this fiber, its connected inverse image would give a path between them in $D$ over a finite point, as well as the path through infinity. This contradicts the tree condition and identifies the finite polar fibers with the intersection fibers.

For $r=R+1$, \eqref{m06:eq:horizontal-MW} forces every $s_t=1$, giving $q_t\le2$. The unique component meeting $S$ is exceptional over a point $y$ and has fiber multiplicity one by primitivity. The multiplicity of the fiber on $Y$ at $y$ is at most that of this exceptional, by the point blowup rule. Hence $F_t$ is smooth at $y$. If two horizontal curves both avoided $y$, each would join the polar subgraph above a point with its full inverse image in $D$. For distinct points this was just excluded. At the same point the full inverse image would connect the two horizontals, which are already connected through infinity. Thus at most one horizontal curve avoids $y$.
\end{proof}

These results leave open the unrestricted strict inequality in Theorem~\ref{m06:th:pencil-exact}. A septic plane divisor of an integral counterexample must have a singular irreducible component of degree at least three, and must also evade Theorem~\ref{m06:th:ordinary-septic}. In a genus-one search the additive-fiber weight, Mordell--Weil rank and horizontal specializations on every finite polar fiber are necessary tests. Pencils of genus at least two remain possible inputs to the general criterion.

\subsection{A singular cubic and four lines}\label{m06:sec:singular-cubic}

\begin{theorem}\label{m06:th:cubic-four-lines}
Let $S$ be a smooth complex integral homology plane. Suppose that the reduced boundary image in a plane model is an irreducible cubic and at most four distinct lines. Then on every log smooth completion $(X,D)$,
\[
 H^0\bigl(X,\mathcal O_X(m(2K_X+D))\bigr)=0\qquad(m\ge1).
\]
\end{theorem}

The cubic has rational normalization, so its unique singularity $o$ is a node or an ordinary cusp. At most three lines give total degree at most six, covered by Theorem~\ref{m06:th:sextic}. Assume there are four lines and a section. Its effective divisor pushes forward to a plane divisor $P$ of degree $m$. Write $k$ for the number of lines through $o$ and $h$ for the number of these tangent to a branch of the cubic there. At the first blowup of $o$, \eqref{m06:eq:septic-valuation} gives
\[
 m\ge \operatorname{mult}_oP\ge m(2+k-2-b)=m(k-b),\qquad b\in\{0,1\}.
\]
Consequently $k\le2$. At a node at least one line passes through $o$ by Proposition~\ref{m06:prop:private-node}. The integral hypothesis enters here. Cutting a cycle joining the two branches of a lone node would give an omitted meridian with only one nonzero entry, of absolute value at least two.

\subsubsection{The resolution over the singular point}
Label the four lines $0,1,2,3$, with the first $k$ through $o$ and the first $h$ tangent. At a node a tangent line meets its branch with multiplicity two and the other with multiplicity one. Blow up $o$ and then both points where the cubic meets the first exceptional. The resulting two exceptionals each meet the strict cubic and the first exceptional. A tangent line attaches at the corresponding one of the two. The remaining lines through $o$ attach to the first exceptional. At the initial center the cubic multiplicity is two, and at both later centers it is one. This construction also handles the nontangent branch points where just two components meet before the blowup.

At a cusp take local coordinates with $y^2=x^3$. In the chart $y=xv$ the strict cubic has equation $v^2=x$ and is tangent to the first exceptional $x=0$. Blow up their intersection and then the ordinary triple of the two exceptional curves and the cubic. The third exceptional joins the first two and the cubic. The tangent line, if present, attaches to the second exceptional, and every other line through $o$ attaches to the first. The line tangent to the cusp has contact three, as also follows from the cubic degree. The last center is proximate to both previous centers. These dual graphs and multiplicities depend only on the analytic cusp and the tangent direction. In the coordinates straightening the cusp the tangent line may be a smooth germ with higher order terms. Its contact three gives exactly the same resolution.

Away from $o$ all branches are smooth. For a line through $o$, deduct $2$ from its intersection budget with the cubic, and deduct one more when it is tangent. Deduct the unique intersection of each pair of lines through $o$. Exhaust all remaining pair budgets by the rooted contact trees of Section~\ref{m06:sec:mixed-elliptic}. Each common center charges one unit to each pair that passes through it. The children partition the branches according to their tangents. Listing multisets of proper sites and identifying permutations preserving the line labels' three roles exhausts the possibilities. Here the three roles are tangent at $o$, nontangent through $o$, and missing $o$.

On the resulting surface $W$, let $m_{ij}$ be the multiplicity of component $i$ at center $j$, and let $Q_j$ be the set of older exceptionals through that center. The full graph $G$ also includes the exceptional components. For each set of original omissions $O$, impose \eqref{m06:eq:mixed-connected} and \eqref{m06:eq:mixed-budget}. Their proofs use only that the full graph on $W$ is SNC, the final boundary is a tree, and each omitted curve must meet the boundary at least twice. The last property follows from affineness and the absence of affine lines in log general type \cite{MT}. Further blowups only subdivide edges or add twigs. In particular the tests cover all later blowups. If $v_j$ is the meridian row and $b_j=1_{j\notin O}$, the formulas in the total-transform basis are
\[
 (v_j)_i=m_{ij}+\sum_{p\in Q_j}(v_p)_i,\qquad
 A=H-\sum_j\left(\sum_i m_{ij}-2-b_j+\sum_{p\in Q_j} b_p\right)e_j .
\]
Here $A$ is the pushforward to $W$ of the half-adjoint in the integral normalization $2K_X+D$. The expression follows by adding the classes of the strict plane curves and the retained exceptionals to $2K_W$. A dependence among the degree row and the rows $(v_j)_{j\in O}$ over any prime field contradicts unimodularity. A nonnegative integer combination of full-graph components which meets each full-graph component nonnegatively is nef. If its intersection with $A$ is negative, no multiple of $A$ is effective.

\begin{table}[htb]\centering
\caption{Singular cubic and four lines. A marking here records the omitted original vertices. The last column counts distinct contact configurations among the markings in the preceding column.}\label{m06:tab:cubic-four}
\small\begin{tabular}{@{}lrrrrrr@{}}\toprule
Cubic & Contacts & Markings & Meridian & Nef & To geometry & Distinct\\\midrule
Nodal & 793 & 1761 & 873 & 794 & 94 & 14\\
Cuspidal & 1352 & 4783 & 1993 & 1912 & 878 & 105\\\midrule
Total & 2145 & 6544 & 2866 & 2706 & 972 & 119\\\bottomrule
\end{tabular}
\end{table}

\subsubsection{The normalization test over the complex numbers}
At each distinct smooth site on the cubic introduce a parameter $z_j$, and let $e_{ij}$ be the contact of the $i$th line there, zero off that line. All cuspidal plane cubics are projectively equivalent to the closure of $[1:z:z^3]$, with the cusp at infinity. All nodal plane cubics are equivalent to the closure of $[z:z^2:z^3-1]$, with preimages $0,\infty$ of the node. One can see these normalizations directly from the plane cubic linear series. At a cusp its pullback is a hyperplane in the binary cubics with a first-jet relation at one point. After moving that point to infinity and translating the affine parameter the quadratic coefficient vanishes. At a node the hyperplane identifies the two endpoint values up to a nonzero scalar. Moving the endpoints to $0,\infty$ and scaling the parameter gives the displayed basis.

For a line missing $o$, the monic polynomial for its intersection with the cubic has degree three. In the cusp and node cases, respectively, it gives
\[
 \sum_j e_{ij}z_j=0,\qquad \prod_j z_j^{e_{ij}}=1.
\]
In the node case all parameters are nonzero. If the three roots with repetitions are $a,b,c$, the coefficient row of the corresponding line is $(-abc,ab+ac+bc,1)$ at a cusp and $(ab+ac+bc,-a-b-c,1)$ at a node. A nontangent line through $o$ is $(-z_j,1,0)$ for its third intersection. The cusp tangent is $(1,0,0)$. The two node tangents are $(0,1,0)$ and $(1,0,0)$, interchangeable under an automorphism of the normalization preserving the cubic. For any triple of line labels the determinant of its three rows vanishes exactly when the incidence data prescribe concurrency, including concurrency away from the cubic. Parameters at distinct smooth sites must differ.

For each of the 105 remaining cuspidal configurations the linear equations have nullity zero or one and at least two distinct sites are prescribed. In nullity one it suffices to test one nonzero rational basis vector, since simultaneous scaling is a projectivity. Each configuration fails a required equality or inequality. For the 14 nodal configurations the verifier constructs the binomial and determinant equations over $\QQ$. It saturates the resulting ideal successively by the factors required to be nonzero, using elimination with $zf-1$ for a factor $f$. The unit ideal or a zero residue of such a factor excludes the configuration over $\CC$. All fourteen are excluded. As independent positive controls, the same tests accept the four cuspidal line divisors with smooth root lists $(-2,0,2),(-1,0,1),(0,0,0),(-2,1,1)$, and the two node tangents together with the lines having root lists $(1,1,1)$ and $(-1,-1,1)$.

The checker \texttt{verify\_cubic\_septic.py} rebuilds Table~\ref{m06:tab:cubic-four}, checks the graph against the complete pairwise intersection matrix, verifies every integral nef witness and performs both normalization tests. Thus every marking fails a necessary condition for a section. The SNC boundary blowup formula transfers the vanishing to every log smooth completion, proving Theorem~\ref{m06:th:cubic-four-lines}.\hfill$\square$

\subsection{Arrangements on a two-dimensional torus}\label{m06:sec:torus-arrangements}

Let $Y$ be a smooth projective toric surface with dense torus $T=(\CC^*)^2$. Suppose the reduced image of the boundary of an integral homology plane consists of some invariant curves and the closures of $n$ distinct curves
\[
 C_i=\{\chi^{u_i}=c_i\}\subset T,\qquad u_i\in\ZZ^2\text{ primitive},\quad c_i\in\CC^*.
\]
A direction means the character $u_i$ up to sign. Denote its number of translates by $a_i$ when $i$ indexes directions. These hypotheses also describe rational curves whose normalizations have exactly two points outside $T$. In fact each torus coordinate on the twice-punctured normalization is a constant times an integer power of its parameter. The image is therefore a translated subtorus.

\begin{theorem}\label{m06:th:torus-arrangements}
Every positive multiple of $2K_X+D$ has zero space of sections on every log smooth completion of $S$ if any of the following holds.
\begin{enumerate}
\item There are at most two directions, with any number of translates.
\item There are at most three curves $C_i$.
\item No point in $T$ lies on three of the $C_i$.
\item In some torus coordinates the curves are $x=a_1,\ldots,x=a_k$, $y=1$, $y=x^d$, where the $a_i\in\CC^*$ are distinct and $d\ge1$. Intersections of three curves in $T$ are allowed.
\end{enumerate}
There is no bound on the degree in a plane compactification.
\end{theorem}

\subsubsection{Torus winding and the boundary graph}
Use the fan refinement of Section~\ref{m06:sec:mixed-elliptic} to include the two rays perpendicular to each character. On this surface each translate meets each of its two invariant end curves once. Distinct translates of one direction meet an end curve at distinct smooth points. Curves of different directions meet transversely in $|\det(u_i,u_j)|$ points in $T$. Indeed the corresponding map of tori has that degree and is \'etale. These intersection counts concern arrangements of character level sets in the sense of \cite{ToricOrlik}.

Include the entire toric boundary when forming the full divisor and blow up all torus sites of multiplicity at least three. A site is an intersection of two or more of the $C_i$ in $T$. Write $k_p$ for its multiplicity, $W=\sum_p(k_p-1)$, and $U_0=\sum_p(k_p-2)$ over the sites where the first exceptional curve is omitted. Double sites contribute zero to $U_0$. We may use a common resolution preserving $S$, since every center needed for these operations belongs to a strict boundary branch or its blowup has already been performed. Extra blowups over the full divisor subdivide edges or attach trees at one vertex. No blowup over its complement is necessary. An original exceptional fiber there could neither meet the connected boundary nor consist of complete curves in the affine $S$.

\begin{lemma}\label{m06:lem:torus-count}
Assume there are at least two directions. Let $j$ count omitted components with center in $T$ on $Y$, and let $s_i\in\{0,1,2\}$ count omitted original end curves of direction $i$. Then
\begin{align}
 j&\le n, &j+\sum_i s_i&\le n+2,\label{m06:eq:t-num}\\
 1-n+W&\le j+U_0, & W-1&\le\sum_i a_i s_i+U_0.\label{m06:eq:t-graph}
\end{align}
Two first exceptionals over different sites with the same set of labels cannot both be omitted. If a section exists, every direction $i$ satisfies
\begin{equation}\label{m06:eq:t-pencil}
 2-s_i+\sum_{h\ne i}a_h|\det(u_i,u_h)|\ \ge\ 4.
\end{equation}
\end{lemma}
\begin{proof}
An invariant $l$-gon has Picard number $l-2$. Before further blowups the full divisor has $l+n$ components. Each blowup adds one Picard generator and one component, so exactly $n+2$ primes are omitted on the final resolution. On the complement of the full divisor take the winding numbers of the two torus coordinates and of the $n$ functions $\chi^{u_i}-c_i$. These give a surjection on $H_1$ onto $\ZZ^{n+2}$. A meridian of $C_i$ gives the $i$th standard vector in the last $n$ coordinates. General position lifts generators of $H_1(T)$ to the complement, and the meridians correct their last coordinates. Reinstating the open parts of all omitted primes kills their meridians, by the relative sequence as in Proposition~\ref{m06:prop:private-node}. Triviality of $H_1(S,\ZZ)$ therefore forces their $n+2$ vectors to generate $\ZZ^{n+2}$. At least two have independent torus windings. Every meridian centered inside $T$ has zero torus winding. The first exceptional over an ordinary torus site gives the sum of the meridians of its labels. This proves \eqref{m06:eq:t-num} and the assertion about repeated rows.

The graph inside $T$ is connected because there are at least two directions. Its cycle rank is $1-n+W$. Including the toric polygon and the $2n$ end attachments gives cycle rank $1+n+W$. On the graph pruned of later twigs, deleting a vertex of valence $v$ lowers cycle rank by at most $v-1$. The extra amount beyond one is $k_p-2$ at a deleted multiple-site center and $a_i$ at a deleted invariant end of direction $i$. All other deletions lower the rank by at most one. The remaining graph is contained in the final boundary tree. Applying these bounds to both graphs gives \eqref{m06:eq:t-graph}. Finally the general complete fiber of $\chi^{u_i}$ is a nef rational curve of square zero. Its intersection with the reduced boundary on the refined surface is the left side of \eqref{m06:eq:t-pencil}. Pushing a section down and intersecting with this fiber proves the bound.
\end{proof}

\subsubsection{Two directions and three translates}
For one direction the common ruling has at most two boundary punctures. With no translates the toric formula for $K_Y$ gives negative intersection with an ample class. Suppose there are two directions of multiplicities $a\le b$ and determinant $\delta$. The torus graph has $ab\delta$ edges and no triple sites. Thus
\[
 ab\delta\le 2(a+b)-1,\qquad ab\delta-1\le a s_1+b s_2.
\]
If $\delta=1$, the two characters give coordinates on $T$ and a morphism of the adapted fan to $\PP^1\times\PP^1$. The pushed-down boundary is a grid of $p$ and $q$ fibers, including whichever invariant fibers are retained. A section requires both $p,q\ge4$. The graph of the grid has $(p-1)(q-1)$ cycles. Only $p+q-2$ components can be omitted on a resolution, and each omission cuts at most one cycle of this nodal grid. For $p,q\ge4$ these bounds contradict one another. For $\delta\ge2$ the first displayed inequality excludes $a,b\ge2$. If $a=1$, $b\ge2$, then $\delta\le2$. At $\delta=2$ the second inequality forces $s_2\ge1$, contrary to \eqref{m06:eq:t-pencil} for that family. For $a=b=1$ the remaining case is already proved in Section~\ref{m06:sec:mixed-elliptic}: at $\delta=3$ two torus cuts and two omitted ends exhaust the four omissions, whose projected windings cannot generate $\ZZ^2$. This proves part (1).

For part (2) it remains to consider three different directions and one curve in each. Put $a,b,c$ equal to their three pair determinants in any order, $P=a+b+c$, and $g=\gcd(a,b,c)$. The number $t$ of triple sites is zero or $g$. If a common point exists, its translates by the common kernel are exactly all common points. The character lattice generated by the three vectors has index $g$, by the Smith form. Write $u$ for the number of omitted first exceptionals at triple sites and $v$ for the number of omitted original ends. Lemma~\ref{m06:lem:torus-count} gives $u\le1$, $j+v\le5$ and
\[
 j\ge P-t-2-u,\qquad v\ge P-t-1-u,\qquad P-t\le4+u.
\]
If $t=0$, $P\le4$. If $t=g>0$, then $3g-g\le5$, so $g\le2$. For $g=2$ the only possible determinants are $(2,2,2)$. The primitive integer relation of the three characters then has coefficients $\pm1$. Modulo two all three vectors are equal and nonzero, contradicting the relation. Hence $g=1$ and $P\le6$. The ordered possibilities, up to permutation, are $(1,1,b)$ with $1\le b\le4$ and $(1,2,3)$. Indeed $(1,2,2)$ would give a nonprimitive third character relative to a unimodular pair.

For $(1,1,4)$ the bounds force $t=u=1$, $j=2$ and $v=3$. The pair with determinant four still has three ordinary double sites outside the triple. At least two of these must be cut, in addition to omitting the triple center. This contradicts $j=2$.

We describe the plane reduction for the others. Take two characters forming a basis $x,y$ of the torus, inverting coordinates and the third character so that the third family has equation $x^p=\lambda y^q$, $p,q>0$. Simultaneous inversion of $x,y$ preserves this form. The adapted fan maps to the projective plane with coordinate rays $(1,0),(0,1),(-1,-1)$. In fact it contains both signed coordinate axes and the rays $\pm(q,p)$ of the third direction. A nontrivial smooth subdivision of the cone between two lattice basis vectors contains their sum. To see this, two rays strictly on opposite sides of the diagonal, neither on it, cannot be adjacent with determinant one unless they are the original two axes. Applying this in the negative quadrant supplies $(-1,-1)$. Thus no extra center in $S$ is needed. Only the two coordinate level lines, the binomial of degree $\max(p,q)$ and at most three coordinate lines survive in the plane.

For $(1,1,1)$ or $(1,1,2)$ this has degree at most seven and all components are smooth. Apply Theorem~\ref{m06:th:all-smooth-septics}. For $(1,1,3)$ at least one original end is omitted since $v\ge P-t-1-u\ge2$. Every direction belongs to some basis pair. Choose a basis containing the direction of an omitted end, and use simultaneous inversion to make that end a coordinate divisor of the plane. For $(1,2,3)$ there is a unique basis pair and $v\ge3$, so an omission again belongs to it. In both cases the resulting cubic is accompanied by at most four lines, and Theorem~\ref{m06:th:cubic-four-lines} applies. This proves part (2). The plane construction also shows that arbitrarily many translates in three pairwise unimodular directions have a linear plane divisor. Their vanishing follows from Theorem~\ref{m06:th:integral-lines}.

\subsubsection{Arrangements without triple sites in the torus}
Let $I=\sum_{i<h}a_i a_h |\det(u_i,u_h)|$. With no triple site, \eqref{m06:eq:t-num}--\eqref{m06:eq:t-graph} yield $I\le2n-1$ and $I-1\le\sum_i a_i s_i$. With four or more directions, counting just one intersection per nonparallel pair gives $I\ge 3n-6$. Indeed the number of such pairs is smallest with three singleton families and the rest in one family. Hence $n\le5$. With four distinct directions and $n=4$, $j\ge I-3$, $\sum s_i\ge I-1$ and $j+\sum s_i\le6$ force $I\le5$, although there are six pairs. For $n=5$, five directions require at least ten intersections. Four directions have sizes $(2,1,1,1)$ and require at least nine intersections, with equality only if all pair determinants are one. Four primitive lattice vectors cannot have all their pair determinants odd, since $\mathbb F_2^2$ has only three nonzero vectors.

It remains to treat three families of sizes $a\le b\le c$. If $a\ge2$, the bound $ab+ac+bc\le2(a+b+c)-1$ already fails at $(2,2,2)$ and the left side grows faster in each coordinate. For $a=1$ and $b\ge2$, any determinant greater than one gives $I\ge b+c+bc+b$, again exceeding $2n-1$. The pairwise unimodular case has a linear model as above. Thus consider $(1,1,k)$ with $k\ge2$. Write $d$ for the singleton pair determinant and $w$ for the sum of their determinants with the repeated direction. Now $I=d+kw\le2k+3$. If $w\ge3$, this forces $(d,k,w)=(1,2,3)$. Then $j\ge4$, so at most two end curves can be omitted, contributing at most four to $\sum_i a_i s_i$, whereas $I-1=6$. If $w=2$, a section forces both ends of the repeated direction to be retained by \eqref{m06:eq:t-pencil}. The four other ends give $I-1=2k+d-1\le4$, which forces $k=2$, $d=1$. The resulting directions are pairwise unimodular. This proves part (3).

\subsubsection{Two sections and a family of fibers}
For part (4) the cases $k\le1$ or $d=1$ follow from parts (1), (2) and the linear plane model. Assume $k,d\ge2$ and a nonzero section. The general $x$-fiber meets $y=1$ and $y=x^d$ once each. Its two toric ends must both be retained by \eqref{m06:eq:t-pencil}. Let $t$ be the number of selected $a_i$ satisfying $a_i^d=1$, and $u\le t$ the number of omitted original triple centers. Among the other four ends let $v$ count omissions. Their rays are $(1,0),(1,d),(-1,0),(-1,-d)$.

At most one of the two positive-side ends can be omitted, and likewise on the negative side. Indeed the sector between $(1,0)$ and $(1,d)$ contains at least one interior ray on every smooth adapted fan, since its determinant is $d>1$. No translate ends in this sector. If both endpoints were omitted, any retained interior segment would be disconnected from the other boundary curves. If all its interior curves were omitted, an interior curve could not meet the connected boundary in two points. Extra subdivisions and pendant trees do not change this conclusion, by the argument for \eqref{m06:eq:mixed-connected}. The same argument applies on the opposite side. Hence $v\le2$. Since $I=d+2k$ and $W=I-t$, the full-graph count yields
\[
 d+2k-t-1\le v+u\le2+t,\qquad d+2k-2t\le3.
\]
Here $t\le\min(k,d)$. This rules out every $d\ge4$. For $d=2$ it forces $k=t=2$ and $v\ge1$. Choose $x$ and the character of a singleton with an omitted end as the basis in the plane construction. The other singleton becomes a smooth conic, and at most five lines remain, including the two $x$-levels. Theorem~\ref{m06:th:all-smooth-septics} applies.

For $d=3$ we have $t=k$, $u=k$, $v=2$, with one omission on each side. On the generic complete $x$-fiber a candidate section has the form $F(x)\sigma^m$, where
\[
 \sigma=\frac{(dx\wedge dy)^{\otimes2}}{y(y-1)(y-x^d)},\qquad F\in\CC(x).
\]
In fact $\sigma$ has simple poles at the four horizontal boundary points and no other horizontal zero or pole. Their sum has degree four, so the quotient by $\sigma^m$ is regular on the complete generic fiber and belongs to $\CC(x)$. Along the toric prime with primitive ray $(r,s)$ its order is
\[
 -2+2r+s-\min(0,s)-\min(s,dr).
\]
This follows by writing $dx\wedge dy=xy\,d\log x\wedge d\log y$, whose logarithmic factor has a simple pole on every invariant divisor. At either positive-side candidate the order is zero, and at either negative-side candidate it is $d-4=-1$. The omitted ends therefore require $\operatorname{ord}_0F\ge0$ and $\operatorname{ord}_\infty F\ge m$. At each selected fiber two simple horizontal poles cross transversely at the original triple center. The pullback of $\sigma$ has order $2-1-1=0$ on its first exceptional, which is omitted. Thus $\operatorname{ord}_{a_i}F\ge0$. All other nonzero finite fibers have generic point off the boundary and also require nonnegative order. A rational function on $\PP^1$ with no poles and a zero at infinity must be zero. This proves part (4) and finishes the theorem.\hfill$\square$

\subsection{Septic boundaries with components of degree at most three}\label{m06:sec:cubic-partitions}

\begin{theorem}\label{m06:th:all-cubic-septics}
Let $S$ be a smooth complex integral homology plane. Suppose a log smooth completion admits a birational morphism to $\PP^2$ for which the reduced one-dimensional image of the boundary has total degree at most seven, and every irreducible component of that image has degree at most three. For every log smooth completion $(X,D)$ of $S$ and every integer $m\ge1$,
\[
 H^0(X,\cO_X(m(2K_X+D)))=0.
\]
\end{theorem}

The new partitions are $(3,2,1,1)$, $(3,2,2)$ and $(3,3,1)$. Theorems~\ref{m06:th:sextic}, \ref{m06:th:all-smooth-septics} and~\ref{m06:th:cubic-four-lines} cover the others. Each cubic is rational because its strict transform is a boundary component. The genus formula for a cubic leaves one ordinary node or one ordinary cusp. We prove the result by an exhaustive contact computation and exact tests for projective realizability. The final polynomial calculations concern 831 labelled contact configurations.

\subsubsection{Resolving the singular proper sites}

Assume a nonzero section. Every proper point of the plane divisor has multiplicity at most four by \eqref{m06:eq:septic-valuation}, and a node of a cubic must lie on another component by Proposition~\ref{m06:prop:private-node}. If there are two cubics, record whether their singular points coincide. At each singular proper site, include any allowed subset of the other components as smooth branches. Use two separate tokens for the two branches of a node and one token of initial multiplicity two for a cusp. The node tokens belong to distinct tangent groups. Blow up the point and then the point on the first exceptional belonging to each nonempty tangent group, including singletons. At the latter blowup every strict branch has multiplicity one.

A smooth branch of the original group is transverse to the first exceptional. A cusp, with local parametrization $(u^2,u^3)$ in suitable analytic coordinates, becomes smooth with contact two with the first exceptional. Consequently, after the group blowup all cusp tokens of the group are at the intersection of the first and second exceptionals. Blow up this intersection. The strict cusp branches then meet only the new exceptional transversely. The original smooth branches have already left the old exceptional intersection. The remaining contacts are ordinary contact trees amongst the smooth tokens of the group or amongst the cusp tokens after this last blowup. In particular two cusps of the same tangent contribute $4+1+1$ before any further contact. Subsequent free points, including arbitrary contact between two smooth branches of the same tangent, are enumerated by partitions of the surviving tokens. Smooth proper sites away from the singular points use the trees of Section~\ref{m06:sec:mixed-elliptic}.

At every center $j$ let $m_{ij}$ be the total multiplicity of the tokens of component $i$. Charge $m_{ij}m_{hj}$ to the B\'ezout budget $d_id_h$ for each pair $i\ne h$. All budgets must be exhausted. After the bounded list of initial and satellite blowups, every further common center consumes a positive pair budget. This gives a finite list containing every actual arrangement, with the usual freedom to label equal-degree components and branches. The resolution separates the strict transforms. If $Q_j$ is the set of older exceptionals through $j$, the number of intersections of the strict transform of component $i$ with the exceptional at $j$ is
\[
 m_{ij}-\sum_{k:\,j\in Q_k}m_{ik}.
\]
Exceptional edges are added at creation and removed when blown up. This constructs the full SNC graph $G$. A common refinement with the given completion preserves $S$: if a required center has not already been blown up, it lies on a strict boundary branch. Every later exceptional over the full divisor lies over this graph.

\subsubsection{Quadratic plane models and determinants of cuts}

Write $O$ for the exceptional vertices of $G$ absent from the final boundary. We impose \eqref{m06:eq:mixed-connected}--\eqref{m06:eq:mixed-budget} and the prime rank tests of Proposition~\ref{m06:prop:private-node}. Under the section hypothesis the surface is of log general type, and every omitted exceptional meets the boundary in at least two points, by affineness and the absence of affine lines \cite{MT}. The graph arguments of Section~\ref{m06:sec:mixed-elliptic} apply. On the resolved surface $W$ put $A=2K_W+D_W$, where $D_W$ is the sum of the retained curves. At a further blowup write $r$ for the number of retained local branches through the center and $b\in\{0,1\}$ for retention of the new exceptional $E$. Then
\[
 2K_{W'}+D_{W'}=\pi^* A+(2+b-r)E.
\]
Since $r\le2$, the additional divisor is effective and exceptional. Pushing its positive multiples down gives the full equality of section spaces. Thus testing $A$ on $W$ suffices for every later cut. The intersection tests use the class and meridian recursions of Section~\ref{m06:sec:singular-cubic}. An integer certificate is a nonnegative combination of full-divisor components pairing nonnegatively with every such component and negatively with $A$. It is nef because every other irreducible curve meets its effective support nonnegatively.

We may also change the plane model. Select three centers $T$ closed under predecessors, with each predecessor appearing in the proximity lists of at most one selected child. This excludes a satellite and a fork. We certify that the centers are not on a single line in either of two ways. An irreducible curve of degree at least two has total multiplicity there greater than its degree, or a boundary line has total multiplicity exactly two there. In the second case a line through all three would meet the indicated line at least twice in the cluster and would have to coincide with it. These arguments use the intersection formula on a blowup and apply to infinitely near points.

The conic net $2H-\sum_{j\in T} e_j$ gives the quadratic plane transformation. The possibilities are three proper points, two proper points and one free point over the first, or a free chain of three. These are the three normal forms of a quadratic map \cite[Remark~2.2]{Zimmermann}. The degrees of the images of the original curves are $2d_i-\sum_{j\in T}m_{ij}$. A retained exceptional at a selected center gives one additional line exactly when it has no selected proximate child. All remaining exceptionals are contracted. We use an alternative plane image only when it satisfies an already established vanishing theorem. We finish the two one-cubic partitions first, so they are also available as targets for the two-cubic partition.

There are $n-1-|O|$ further omitted vertices, where $n$ is the number of plane components. They cut distinct edges between retained original vertices, and deleting these edges leaves a spanning tree of $G\setminus O$. This is the edge description proved following \eqref{m06:eq:mixed-budget}. Give a strict component meridian row $e_i$ and each exceptional its valuation row. At the crossing of two components with rows $v,w$, successive blowups insert the sum of the neighboring rows. An omitted vertex in the interior therefore has row $p v+q w$ with positive coprime $p,q$. This holds however far along that edge the subdivision extends.

Fix a choice of cut edges. With the degree row and original omitted rows fixed, expand the full determinant in the two weights on each cut. Its corner coefficients are the determinants obtained by choosing one endpoint of every cut. Unimodularity requires that their gcd be one. If all have the same weak sign, positivity of all weights also requires that the sum of their absolute values be at most one. These are necessary conditions and are used only to exclude cuts. If all spanning-tree choices fail, no later refinement gives the required integral homology.

\subsubsection{Projective realizability on the normalized cubic}

Choose a base cubic and write its normalization, on the finite parameter chart, as
\[
 [X:Y:Z]=[1:u:u^3]\quad\text{(cusp)},\qquad
 [X:Y:Z]=[u:u^2:u^3-1]\quad\text{(node)}.
\]
The singular point in both cases is $[0:0:1]$. Its preimage is $\infty$, or $0$ and $\infty$, respectively. Give each smooth marked proper site on the cubic its own parameter $z_j$, with the $z_j$ pairwise distinct and nonzero in the nodal case. A plane form of degree $e$ restricts to a binary form of degree $3e$. On the finite chart its image is the codimension-one space defined by
\[
 [u^{3e-1}]f=0\quad\text{(cusp)},\qquad
 f(0)=(-1)^e[u^{3e}]f\quad\text{(node)}.
\]
Indeed the parametrizations give the respective conditions, and restriction has rank $3e$ for $e=1,2,3$ by the cubic ideal sequence. All prescribed roots on the normalization, including both local branch orders at a node, are supplied by the common-center formula for intersection multiplicity. The finite polynomial is scaled to be monic in its actual degree. For a component missing the singular point with smooth intersection orders $h_j$, the conditions become $\sum h_jz_j=0$ or $\prod z_j^{h_j}=1$. For one through the singularity the required highest cusp coefficient or both node evaluations vanish automatically. The cusp intersection at that point has order at least two.

In the cuspidal case the projective action $u\mapsto a u$ allows $z_2-z_1=1$ when at least two smooth sites occur. The remaining constraints are linear. For a node the exponent matrix of the product equations is reduced to Smith normal form. The unimodular changes of coordinates give a union of tori times finite groups of roots of unity. The program enumerates the finite factors up to simultaneous Galois conjugacy and works modulo the corresponding cyclotomic polynomial. Inverting the restriction matrix now gives a unique line or conic for its intersection data. A second cubic varies in a pencil $F_0+\lambda C$, with $C$ the equation of the base cubic. These charts cover all actual possibilities.

For two lines and a conic impose nonsingularity of the conic, the incidence of the lines' intersection with it, and the prescribed tangencies, including the polar line at each specified contact point. For two conics impose both determinants nonzero. Projection of the first conic from a marked point $P$ gives the quadratic parametrization
\[
 B\longmapsto (B^{\tr}QB)P-2(P^{\tr}QB)B,
\]
where $B$ runs over a complementary projective pencil of directions. The restriction of the other conic is binary quartic. Impose the required jets at specified points and the binary-quartic conditions for the multiplicity partition of its four zeros, as in Section~\ref{m06:sec:mixed-elliptic}.

For two cubics, restriction of $F$ to the line gives a binary cubic. Its discriminant, the coefficients of its Hessian at a triple root, and its jets at marked points test the prescribed pattern. A singular point on this line also makes the two first binary partials and a normal derivative have a common zero. We impose the corresponding necessary binary resultants. At a specified singular point $P$ impose $\nabla F(P)=0$ and the correct rank condition on the affine quadratic term. In coordinates centered there write $F=xQ_2(s,t)+R_3(s,t)$. Irreducibility requires
\[
                 \operatorname{Res}(Q_2,R_3)\ne0.
\]
Any common zero otherwise gives a line component through $P$. At a smooth marked point of contact at least two with the base cubic the two gradients are proportional. The base $Z$-partial is nonzero in the displayed chart, so the second cubic must have $F_Z(P)\ne0$. These inequalities remove degeneracies of the singularity equations.

If the prescribed cusp of $F$ is off the base, project from a known point $P$ of $F$. In a frame with $P=[1:0:0]$, write $F=x^2L+xQ+R$. The binary quartic $Q^2-4LR$ must have vanishing invariants $I,J$ of Section~\ref{m06:sec:mixed-elliptic}. To see this, take the cusp model $X^2Z=Y^3$. At a smooth point $[1:p:p^3]$ the substitution $(X,Y,Z)=(x,px+s,p^3x+t)$ gives the discriminant $s^3(4t-3p^2s)$. At the cusp it is a fourth power. A change of frame through $P$ preserves this multiple-root criterion. Either cubic may serve as base. A single orientation ruling out all its parameter families suffices.

For each family the checker tests inconsistency over $\CC$. Univariate equations are combined by a gcd and their squarefree common factors supported on forbidden zeros are removed. In several variables the checker saturates the equations successively by each required nonzero factor, eliminating an inverse variable in lexicographic order. Emptiness is asserted only for a unit ideal or an identically inconsistent equality or inequality. No numerical root tolerance enters.

\begin{table}[htb]\centering\small
\caption{Septic cubic census. N denotes a node and C a cusp. The four middle exclusion tests and the algebra column count markings. The final column counts labelled contact configurations sent to algebra.}\label{m06:tab:allcubs}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr r@{}}
\toprule
Degrees, type & Contacts & Markings & Rank & Nef & Quadratic & Cuts & Algebra & Configs.\\
\midrule
$1123$, C &17101&13152&7079&3579&1157&178&1159&448\\
$1123$, N &17369&9708&5434&3334&550&122&268&142\\
$223$, C  &6756&773&505&162&31&14&61&39\\
$223$, N  &8758&893&609&172&24&28&60&36\\
$133$, CC &6063&1358&882&156&95&8&217&125\\
$133$, NC &7296&1404&821&320&164&34&65&41\\
$133$, NN &8706&887&699&168&12&8&0&0\\
\bottomrule
\end{tabular}
\end{table}

The program reconstructs the contact lists and their markings from the three input degree partitions. It verifies all 7,891 nef certificates by integer pairings, handles all spanning-tree choices whenever the cut test is reached and excludes all 831 configurations of the last column. It also retains explicit realizable arrangements before application of the homology tests. For example $Q_\pm=XZ\pm Y^2$ have two double contacts with each other and meet the cubic $X^2Z=Y^3$ at its cusp and at smooth points. For the two-cubic tests take that same base and the line $Z=0$, together with $X^2Z=2Y^3$ or $X(X+Y)Z=Y^3$. They test a shared pair of cusps and a shared cusp and node. The complete counts appear in Table~\ref{m06:tab:allcubs}; the source archive gives all controls and checks. This concludes the proof of Theorem~\ref{m06:th:all-cubic-septics}.\hfill$\square$

\subsubsection{Intersection sites in arbitrary degree}

\begin{lemma}\label{m06:lem:uncut-sites}
Let $B=\sum_{i=1}^n B_i$ be the reduced plane image of a smooth rational homology plane. There is a single set $P$ of at most $n-1$ proper points such that, for every nonempty subset $I\subseteq\{1,\ldots,n\}$,
\[
  \sum_{q\notin P}\max\{r_q(I)-1,0\}\le |I|-1,
\]
where $r_q(I)$ is the number of local analytic branches of $\sum_{i\in I}B_i$ at $q$. In particular any two of the $n$ components meet in at most $n$ distinct proper points.
\end{lemma}
\begin{proof}
On a completion resolving all the branches, take $P$ to be the images of the $n-1$ omitted exceptional primes. For a fixed $I$ retain the strict vertices in $I$ and the local trees over the finitely many sites $q\notin P$ with $r_q(I)\ge2$. A transverse double site can first be blown up. Every such local tree is entirely in the boundary. The graph with these trees and their attachments to the chosen strict curves is a subgraph of the boundary tree and hence a forest. Contract each local tree to one site vertex. There are $|I|$ curve vertices and one vertex per site, with $r_q(I)$ incident edges there, one for each branch. The forest edge bound gives the inequality. For two components there is at most one common point outside $P$.
\end{proof}

For example, in the remaining septic partition $(4,2,1)$ the quartic and conic must account for eight units of intersection at at most three distinct points. In $(5,1,1)$ each line must account for five units at at most three points.

\begin{proposition}\label{m06:prop:two-image}
Suppose a smooth integral homology plane $S$ has reduced plane image $B_1+B_2$ with degrees $d_1,d_2$. Put $k=\#(B_1\cap B_2)$, counting distinct proper points, and let $b$ be the sum of $r_{i,p}-1$ over the multibranch germs of each individual $B_i$. Then $1\le k\le2$, and all multibranch germs lie over a single common point if there are any. Up to inversion the plane rational function $h=B_1^{d_2}/B_2^{d_1}$ restricts to a primitive regular function on $S$. Its zero fiber is smooth, reduced and isomorphic to $\PP^1$ minus exactly $k+b$ points. If $S$ is of log general type, then $k+b\ge2$. In particular, if both plane curves are everywhere locally irreducible and $S$ is of log general type, they meet at exactly two proper points and the zero fiber is $\CC^*$.
\end{proposition}
\begin{proof}
Resolve the full divisor on a completion preserving $S$. There is exactly one omitted exceptional $E$, lying over a proper point $p$. Lemma~\ref{m06:lem:uncut-sites} gives $k\le2$ and shows that a multibranch germ of either component must lie at $p$, by taking $I$ to consist of that component alone. Proposition~\ref{m06:prop:private-node} also requires that any multibranch point is common to both curves. B\'ezout gives $k\ge1$.

The morphism to the plane identifies $S\setminus E$ with the plane complement: every exceptional prime lies over the plane image, and $E$ is the only exceptional prime meeting $S$. Write $t=\#(D\cap E)$. By additivity of the compactly supported Euler characteristic, using the rational normalizations of the two plane curves,
\[
 1=\chi_c(S)=\{3-(4-b-k)\}+(2-t).
\]
Thus $t=k+b$. If $S$ is of log general type, affineness and the absence of affine lines give $t\ge2$. The order of the displayed rational function on $E$ is $d_2\nu_E(B_1)-d_1\nu_E(B_2)$, equal to $\pm1$ by Proposition~\ref{m06:prop:private-node}. After inversion if needed, it has a simple zero along $E\cap S$ and has no divisorial pole on the smooth surface $S$. It is regular there, with the asserted zero scheme. For primitivity take the Stein factorization after resolution on the boundary. As in Theorem~\ref{m06:th:pencil-exact}, the intermediate base is a projective line with exactly one point omitted by $S$ because every invertible regular function on $S$ is constant. The finite map of bases is therefore a polynomial. Each finite root has a nonempty inverse image in $S$, and the zero fiber of $h$ is irreducible and reduced. The polynomial has precisely one simple root, hence degree one.
\end{proof}

\subsection{An irreducible sextic and a line}\label{m06:sec:sextic-line}

\begin{theorem}\label{m06:th:sextic-line}
Let $S$ be a smooth complex integral homology plane admitting a plane model whose reduced boundary image is an irreducible sextic $C$ and a line $L$. Then for every log smooth completion $(X,D)$ and every $m\ge1$,
\[
 H^0(X,\cO_X(m(2K_X+D)))=0 .
\]
There is no restriction on the singularities of $C$ or on its contact with $L$.
\end{theorem}

We argue by contradiction. Write $P$ for the effective plane divisor of degree $m$ obtained from a section. For a divisorial valuation $v$ above the plane let $a_v$ be its relative canonical coefficient. The necessary inequality from \eqref{m06:eq:septic-valuation} is
\begin{equation}\label{m06:eq:line6-v}
 v(P)\ge m\{v(C)+v(L)-2a_v-b_v\},\qquad  b_v\le1 .
\end{equation}
We use $b_v=0$ only for an actual omitted exceptional. All other tests use $b_v=1$, which is valid after common refinement. A nonzero section forces log general type. By Proposition~\ref{m06:prop:two-image}, $k=\#(C\cap L)$ is one or two. There is a unique omitted exceptional $E$ and
\begin{equation}\label{m06:eq:line6-unit}
                |v_E(C)-6v_E(L)|=1.
\end{equation}
The rational normalization of $C$ has total delta invariant ten. Every multibranch point lies on $L$, and at most one such point exists. The total multiplicity of $C+L$ at any proper point is at most four. At a point of multiplicity four, $P$ has multiplicity $m$ and therefore consists of lines through that point.

\subsubsection{Local separation and valuation bounds}
We first exclude a multibranch point when $k=2$. The following local observation also applies in other degrees. Suppose $C_d$ and a line meet at two proper points and the only omitted exceptional is over their multibranch point $o$. If the local tree retained a path between any two branch ends there, it would give a cycle: two ends of $C_d$ already belong to the same strict component, and the other proper site still joins $C_d$ to the line. Thus deleting $E$ must separate all the local ends. Suppose one branch $B$ of $C_d$ at $o$ is smooth and the total multiplicity of $C_d$ there is $M$. Then either
\begin{equation}\label{m06:eq:line6-median}
 v_E(C_d)\le M v_E(L),\qquad\text{or}\qquad v_E(C_d)=M v_E(B).
\end{equation}

Here are details of the valuation calculation. Choose a smooth parameter $x$ transverse to all branches, write $L$ as $y=0$ and $B$ as $y=g(x)$, and put $s=\operatorname{ord} g$. On separating $L$ and $B$ the vertex between their two strict ends is the weight $(1,s)$ valuation on $(x,y)$. Further vertices on the path between the ends are on its $L$ side or its $B$ side. On the $L$ side they are monomial in $(x,y)$, with $v(y)/v(x)>s$; on the $B$ side they are monomial in $(x,y-g)$, with $v(y-g)/v(x)>s$. Indeed after the $s$ free blowups the local charts at the two ends use $(x,y/x^s)$ and $(x,(y-g)/x^s)$, and a blowup subdividing an edge adds its two endpoint weight vectors. Blowups of smooth points away from these paths attach twigs. At the middle vertex or on the $L$ side, the Weierstrass equation in $y$ of a branch of multiplicity $e$ has the term $y^e$, so its valuation is at most $e v(L)$. On the $B$ side, write $v(x)=p$ and $v(y-g)=q$. Since deletion separates all ends, each branch other than $B,L$ leaves the path at this vertex. In a chart at the interior of the exceptional, its leading ratio $(y-g)^p/x^q$ is finite and nonzero. If its multiplicity is $e$, its parametrization has $x$-order $e$ and $(y-g)$-order $eq/p$. The $e$ Puiseux conjugates therefore all have that same leading order, and the Weierstrass equation has weight $eq$. The same identity for $B$ contributes $q$ itself. This proves \eqref{m06:eq:line6-median}. For $d=6$, the possibilities are $M=2,3$ and there is a smooth branch. The first inequality gives $6v_E(L)-v_E(C)\ge3$, and the second makes the difference a multiple of $M$. Both contradict \eqref{m06:eq:line6-unit}. Consequently
\[
 k=2\ \Longrightarrow\ C\ \text{is everywhere locally irreducible}.
\]
If $k=1$, the common site must have two or three branches of $C$ by Proposition~\ref{m06:prop:two-image} and the multiplicity bound.

For a line $T$ through $p$, denote by $v_{j,T,p}$ the valuation of the $j$th free blowup along $T$ starting at $p$. Its discrepancy is $j$, its value on $T$ is $j$, and on an effective curve without $T$ its value is at most the local intersection with $T$, hence at most its degree. If $p$ is a triple cusp with tangent contact six, then the first two strict multiplicities are both three. If $p\notin L$, \eqref{m06:eq:line6-v} gives $v_{2,T,p}(P)\ge m$. If $p\in L$ and $L\ne T$, the bound is $2m$, forcing $P=mT$ by B\'ezout. If a second point $o\notin T$ forces $P$ to consist of lines through $o$, the former bound forces $P$ to be $m$ times the joining line $po$.

We will also use a two-point consequence. Suppose that $p\notin L$ is such a cusp and that at $o\in L$ two smooth branches of $C$ both meet $L$ with order at least three. Then $v_{3,L,o}(P)\ge2m$. Write $P=xT+yL+P_0$ with $P_0$ containing neither line. The line $T$ meets $C$ only at $p$, so $o\notin T$. Applying the preceding B\'ezout bound to $P_0$ at the two sites gives
\[
             m\le m+x-y,\qquad 2m\le m+2y-x.
\]
These inequalities are incompatible with $x+y\le m$ and $x,y\ge0$.

\subsubsection{Projection from a quadruple cusp}
If $C$ has a quadruple point $p$, it is off $L$ and has only one analytic branch. Projection from $p$ has degree two on the normalization. After changes of coordinates on the base and the normalization it is $u\mapsto u^2$. Take $p=[0:0:1]$ and $L=(Z=0)$. In homogeneous parameters $[s:t]$ the plane map is
\[
       [s^2 U:t^2 U:V],\qquad \deg U=4,\quad\deg V=6 .
\]
The form $U$ is a fourth power because the inverse image of $p$ is one point. Use $u=t/s$. At the two ramification parameters $0,\infty$ the individual fibers are singletons. Elsewhere collisions occur precisely when
\[
                   D(u)=\{V(u)U(-u)-V(-u)U(u)\}/2=0
\]
for the two parameters $u,-u$. The polynomial $D$ is nonzero by birationality. All collisions must be on $L$.

For $k=2$, the two inverse images of $L$ are distinct and have different plane images, so $D$ is a monomial. Move the zero of $U$ to $\infty$ if it is a ramification parameter and to $1$ otherwise, using the transformations preserving the involution. In the former chart $U=1$ and the two finite roots of $V$ can be scaled to $b,b+1$. In the latter $U=(u-1)^4$ and the roots of $V$ can both be finite or one can be infinite. For $k=1$ there are exactly two inverse images of $L$: the projection fiber through $p$ and the common point has degree two. Normalize them to $1,-1$ and write $U=1$ or $(u-a)^4$ with $a\ne0,1,-1$. Then $D$ is a nonzero scalar multiple of $u^e(u^2-1)^h$, $e$ odd, $h\ge1$.

Comparing coefficients gives precisely the following necessary parameter forms, up to the choices of labels in these charts. The powers in the last column are given up to a nonzero constant.
\[
\begin{array}{c|c|l|l}
 k&U&V&D\\\hline
 2&1&(u+1)u^5&u^5\\
 2&1&(u+1)^2u^4&u^5\\
 1&1&(u-1)^2(u+1)^4&u(u^2-1)^2\\
 1&(u-a)^4,\ a^2=-1&(u^2-1)^3&u(u^2-1)^4
\end{array}
\]
For reproducibility, the checker takes $V=(u-b)^j(u-c)^{6-j}$, $1\le j\le3$, or $V=(u-b)^j$, $1\le j\le5$, when the second root is infinite. It inverts differences of distinct roots and the leading coefficient of the candidate monomial. In the joined case it tests every $e+2h\le9$, and in the unjoined case every odd exponent at most nine. These are the full ranges since $D$ is odd and has degree at most nine. All ideal computations are over $\QQ$.

In the first three rows $T=(X=0)$ is the tangent at $p$. In the chart $Z=1$ the orders of $x=X/Z,y=Y/Z$ on the branch are six and four. At weights $(3,2)$ on $(x,y)$ the initial quartic-branch equation is a nonzero scalar multiple of $(x^2-\alpha y^3)^2$, $\alpha\ne0$, by taking the four conjugate Puiseux roots over $y$. Thus $v(C)=12$, $a_v=4$, and $v(P)\ge3m$. All the lines of $P$ pass through $p$, and only $T$ attains weight three. Hence $P=mT$.

In the first two rows there is a finite $(2,5)$ cusp at $u=0$. In the chart $X=1$ write $y=u^2,z=V(u)$. Subtracting the even terms of $z$ gives a coordinate $z'=c u^5$, $c\ne0$. The weights $(2,5)$ on $(y,z')$ give $v(C)=10$, $v(L)\ge4$ and $2a_v+1=13$. They require a zero at this finite point, which $T$ misses. In the third row the two smooth branches at the common point have contacts two and four with $L$. At the second blowup along $L$, $v(C)+v(L)=6$ and $2a_v+1=5$, again requiring a zero there. In the last row the two branches are smooth with contact three each with $L$. The third blowup along $L$ requires $v(P)\ge2m$, while each line through $p\notin L$ has value at most one by B\'ezout. This settles all quadruple points.

\subsubsection{Three smooth branches at the unique common point}
Suppose $k=1$ and three branches of $C$ meet at $o$. They are smooth, and $P$ consists of lines through $o$. The omitted exceptional must be the middle vertex of the three branch ends of $C$: every path between two of these ends must be cut. If all three have distinct tangents, this vertex is the first exceptional and its determinant in \eqref{m06:eq:line6-unit} has absolute value three. If they have a common tangent, $L$ has to be that tangent, because $I_o(C,L)=6$. Two successive centers then each have strict boundary multiplicity four. At the second center $v(C+L)=8$, $2a_v+1=5$, whereas $v(P)\le2m$.

It remains that two branches have contact $h\ge2$ and the third is transverse to them. The middle vertex is the $h$th free blowup along either of the first two, with $v(C)=2h+1$. If $L$ is tangent to the pair, its two contacts must sum to five. Hence it follows them to their separation (two equal integer contacts cannot sum to five), giving $v(L)=h$. The determinant fails. The only remaining choice is that $L$ is tangent to the third branch with contact four. Then $v(L)=1$ and \eqref{m06:eq:line6-unit} requires $h=2$ or $3$.

Take $L$ as infinity and $o=[0:1:0]$. Write $x=X/Z,y=Y/Z$. The common tangent of the pair is a line $x=x_0$ for a finite $x_0$. On the normalization, take the third branch to be $t=\infty$. The function $x=q(t)$ is a cubic polynomial: it has a pole of order three at the third branch and is finite at the pair. The function $y$ has two simple finite poles $t_1,t_2$ and one pole of order four at infinity. Consequently $R(t)=(q(t)-x_0)y(t)$ is a polynomial of degree seven.

The two values $R(t_1),R(t_2)$ differ when $h=2$, and coincide when $h=3$. Indeed $1/y=\zeta$ is a parameter at both branches, and these values are the coefficients of $\zeta^2$ in $(x-x_0)/y$. When $h=3$ the common coefficient is nonzero (otherwise $q-x_0$ would have two double zeros). The next coefficients differ. In coordinates $(q,R)$ this gives two transverse branches since $q-x_0$ is a parameter on both. No other pair of finite parameters has the same polynomial image. Away from $q=x_0$ this follows from injectivity of the original affine map. Over $q=x_0$ any third distinct parameter gives $R=0$ while the two pole values are nonzero if both roots are simple. If one pole value vanishes, its zero of $q-x_0$ is already double.

After affine changes the cubic $q$ is $t^3-3t$ or $t^3$. In the first case distinct parameters $u,v$ with equal $q$ satisfy $uv=s^2-3$ with $s=u+v$. The diagonal corresponds to $s=\pm2$. The degree-six polynomial $H(s)=(R(u)-R(v))/(u-v)$ lies in the span of
\[
  1,\ s,\ -s^3+6s,\ -s^4+3s^2+9,\ s^6-12s^4+27s^2+27.
\]
These come from powers $1,2,4,5,7$ of the parameter; the kernel is spanned by $1,q,q^2$. At $h=2$ the monic target must be $(s-2)^i(s+2)^{6-i}$. At $h=3$ there is one additional simple nondiagonal root $z$, and the target is $(s-z)(s-2)^i(s+2)^{5-i}$. The root is simple since the intersection in $(q,R)$ is transverse and the third root of the cubic is a simple root, equal to $-s$. The coefficient of $s^5$ gives $z=10-4i$. None of the seven and six respective targets lies in the displayed span, by exact coefficient comparison.

For $q=t^3$ the diagonal is $s=0$ and the span is generated by $1,s,s^3,s^4,s^6$. A single simple root away from zero gives a nonzero coefficient of $s^5$. With no such root we have $R=\alpha t^7+G(q)$ with $\alpha\ne0$. At $t=0$ this gives a $(3,7)$ cusp in the original affine plane, since $q(0)\ne x_0$. At $h=2$ the omitted vertex has $v(C+L)=6$, $a_v=2$, $b_v=0$; hence $v(P)\ge2m$ and $P=m(x=x_0)$. This line misses the cusp. In analytic coordinates on that cusp the weights $(3,7)$ give $v(C)=21>2a_v+1=19$, a contradiction.

\subsubsection{Triple cusps of tangent contact six}
A unibranch point of multiplicity three has tangent contact four, five or six. In the first two cases the germ has simple type $E_6$ or $E_8$, by its Puiseux pair. Consider tangent contact six at $p$, and take $T=(X=0)$, $p=[0:0:1]$. All six intersections with $T$ occur at $p$. In the chart $X=1$ the normalization therefore has the polynomial parametrization $(y,z)=(q(u),r(u))$ of degrees three and six, with $u=\infty$ over $p$. This follows from the respective pole orders of $Y/X,Z/X$.

First let $p\in L$. Necessarily $k=2$ and the curve is everywhere locally irreducible in this case: the case of three smooth branches at the unique common site is finished, and a triple cusp cannot share its site with a second branch since $C+L$ would have multiplicity at least five. The alternative $k=1$ would give only a single branch over the unique common point. The line $L\ne T$ cuts $p$ transversely to the cusp tangent, leaving three intersections at a single finite parameter. Set $L=(y=0)$ and normalize $q=u^3$. The difference $r(u)-r(\zeta u)$, for a primitive cube root $\zeta$, can have no nonzero root because that would identify two parameters. It is a monomial, and subtracting a constant and a multiple of $y$ from $z$ gives, after rescaling,
\[
                (y,z)=(u^3,u^6+u^e),\qquad e=1,2,4,5 .
\]
The scalings follow from $e\ne6$ and do not change $T$ or $L$. The second blowup along $T$ already forces $P=mT$. For $e=4,5$ the finite point $u=0$ has boundary multiplicity four and demands a zero. For $e=1,2$, in the chart $Z=1$ put $y=Y/Z$, $x'=X/Z-y^2$. The equation of $C$ is $x'^3-(x'+y^2)^{6-e}y^e=0$. At weights $(3,12-e)$ on $(y,x')$, the necessary right-hand coefficient in \eqref{m06:eq:line6-v} with $b_v=1$ is $10-e$, while $v(T)=6$. This rules out both cases.

Now suppose $p\notin L$, and take $L=(z=0)$ while preserving $T,p$. After the preceding cases, $L$ has two distinct inverse images, normalized to $u=0,1$: they are single branches at two sites, or two branches at the sole site. Scaling coordinates and translating $y$ gives
\[
  q=u^3+A u^2+B u,\qquad r=u^j(u-1)^{6-j},\qquad j=1,2,3 .
\]
Let $a,b$ be twice the roots of $q'$, so $A=-3(a+b)/4$, $B=3ab/4$. On the locus $q(u)=q(v)$ off the diagonal one has $uv=s^2+As+B$, $s=u+v$. Use this expression to form $H(s)=(r(u)-r(v))/(u-v)$ as a polynomial of degree at most four. The term of degree five cancels because six is divisible by three. The polynomial is nonzero by birationality. Its diagonal roots can occur only at $a,b$, because the quadratic for $u,v$ has discriminant $-3(s-a)(s-b)$. If the images of $0,1$ coincide there is also the root $s=1$ and $1+A+B=0$. Every other root would give an additional multibranch site or an additional pair over the given one.

For distinct images, coefficient comparison gives only $j=1,a=b=2$. For coincident images and $j=1,2$, it gives only $j=1$, $\{a,b\}=\{2/3,2\}$. The program tests all products $(s-a)^i(s-b)^l(s-1)^h$ of degree at most four with $h=0$ or $h\ge1$, respectively, and inverts their candidate leading coefficient. This includes repeated critical points and every drop in degree.

With distinct images, put $v=u-1$ and translate $y$; the parametrization becomes $(v^3,(v+1)v^5)$. The point $v=0$ is a $(3,5)$ cusp on $L$, giving total multiplicity four. The bound at the second blowup of the private cusp forces $P$ to be the joining line to $p$ with multiplicity $m$, namely $(y=0)$ in these translated coordinates. At the finite cusp put $z'=z-y^2$. The weights $(3,5)$ on $(y,z')$ give $v(C)=15$, $v(L)=5$, $2a_v+1=15$. The joining line has value three, a contradiction.

With coincident images and $j=1$ we have $q=u(u-1)^2$ and $r=u(u-1)^5$. At the finite point, $u=1$ gives a $(2,5)$ branch tangent to $L$ and $u=0$ a smooth branch transverse to it. Again the quadruple point forces $P=m(y=0)$. At weights $(2,5)$ on $(y,z)$ the two branches of $C$ have values ten and two, and $L$ has value five. Here $2a_v+1=13$, so the joining line of value two fails.

For coincident images and $j=3$ both branches have contact three with $L$. If both are smooth, the two-point inequalities already exclude them. If one is singular it has multiplicity two, since the total boundary multiplicity is at most four. It is tangent to $L$ and has multiplicity one at the first infinitely near point. Along $L$ the second blowup then gives $v(C+L)=3+2+2=7$, requiring $v(P)\ge2m$. B\'ezout forces $P=mL$, which misses $p$. This completes the case of a triple cusp with tangent contact six.

\subsubsection{The simple sextic and its splitting line}
It remains to account for all singularities outside the preceding cases. At a locally irreducible point the remaining possibilities are multiplicity two, which gives an $A$-singularity, and a triple cusp of type $E_6$ or $E_8$. Thus if $k=2$ the entire sextic has simple singularities. If $k=1$ there are now exactly two branches over the common point. Two smooth branches have type $A_{2h-1}$, where $h$ is their intersection multiplicity. Otherwise there is a double cusp and a smooth branch. Their individual orders of contact with $L$, cusp first, must be $(2,4),(3,3),(4,2)$ or $(5,1)$, since their sum is six. In the first and last cases the two branches are transverse to each other's tangent and their union has type $D_{2l+3}$ for a cusp of type $A_{2l}$. Indeed one can straighten the smooth branch to $x=0$ and complete the square in the Weierstrass cusp equation over $x$. In the $(3,3)$ case the cusp is ordinary and its union with a tangent smooth branch has type $E_7$. To see the latter directly, straighten the smooth branch to $y=0$; the cusp equation is analytically a unit times $x^3+y^2$ after changes preserving this branch (equivalently use the simple plane-curve normal forms). In the $(4,2)$ case the first strict cusp still has multiplicity two after the blowup along $L$: in a transverse parameter its two chart orders are $2,4-2$. The other branch and $L$ also pass through this center. Two consecutive centers of total multiplicity four violate \eqref{m06:eq:line6-v} as above. Thus in every outstanding case the entire sextic is simple.

The double plane branched along a simple sextic has a K3 minimal resolution $Z$, by the argument of Theorem~\ref{m06:th:sextic}. Let $H$ be the pullback of a line, $H^2=2$. The exceptional roots, orthogonal to $H$, have total rank $\mu=20-b$, where $b$ is the total excess of branch numbers on $C$. This is the genus formula $\sum\delta=10$ and the Milnor formula $\mu_p=2\delta_p-r_p+1$. For $k=2$ we have $b=0$, impossible since the Picard number is at most twenty. For $k=1$ we have $b=1$. Thus $H$ and the exceptional roots span $\NS(Z)\otimes\QQ$.

The branch polynomial on $L$ vanishes to order six at its sole intersection $o$, so its restriction is a square. Either component of its inverse image has strict transform $J$ mapping isomorphically to the line. Indeed each component before resolution is the graph of a section of $\cO_L(3)$, and its strict transform is finite birational over the smooth line. Hence $J^2=-2$ by adjunction and $H\cdot J=1$. The curve meets only the exceptional lattice over $o$. Taking the pullback of a general line through $o$ shows that $J$ meets precisely one of its exceptional curves once. In fact each exceptional over $o$ occurs with a positive integral coefficient in the pullback; $J$ must meet the exceptional fiber and its entire intersection with the pullback is one. Let $A$ be the positive Cartan matrix there and $j$ the index of the component met. Projection to $\QQ H$ and the exceptional lattice gives
\begin{equation}\label{m06:eq:line6-cartan}
                   -2=J^2=\tfrac12-(A^{-1})_{jj}.
\end{equation}
For $D_n$ of odd index the diagonal entries are integers or $n/4$. For $E_7$ none is $5/2$, as is also checked by inverting its Cartan matrix. This eliminates the two-branch triple types.

For $A_{2h-1}$ the diagonal entry is $j(2h-j)/(2h)$. In local analytic coordinates the cover is $UV=x^{2h}$, with $U,V$ the sum and difference of a plane coordinate and the double-cover variable $w$, up to units and nonzero constants. Choose $x$ transverse to both branches and to $L$. This form follows by writing the branches as graphs over $x$, subtracting their average, and absorbing units. The local double-cover variable restricts to order three on $J$. In the standard chain resolution the orders of $U,V$ on $J$ are $j,2h-j$, up to interchange. Indeed $x$ has order one on $J$; the exceptional with weights $(v(x),v(U))=(1,j)$ is met away from the crossings of the total divisor of $x$, so $U/x^j$ is a unit there. Since $w$ is a unit multiple of $U-V$, up to a nonzero constant, $j'=\min(j,2h-j)\le3$. Equation~\ref{m06:eq:line6-cartan} now gives
\[
            j'-(j')^2/(2h)=5/2,\qquad j'=3,\quad h=9 .
\]
The only possible type is therefore $A_{17}+A_2$: after the two smooth branches of contact nine there remains exactly one unit of delta, at a locally irreducible point.

The two smooth branches with contact nine have the same jets through order eight in a common transverse parameter. Since their intersection orders with $L$ add to six, each has contact three with $L$. Following either branch for nine blowups gives nine successive centers of multiplicity two of the strict sextic. The following lemma with $n=2$ excludes such a curve, completing the proof of Theorem~\ref{m06:th:sextic-line}.\hfill$\square$

\begin{lemma}\label{m06:lem:nine-flex}
Follow a smooth local plane branch through nine successive blowup centers, starting at its proper point. Suppose a line $T$ has contact exactly three with the branch there. For $n\ge2$ there is no reduced irreducible plane curve of degree $3n$ whose successive strict transforms have multiplicity $n$ at all nine centers.
\end{lemma}
\begin{proof}
Write $Y$ for the blown-up plane, $H$ for the pullback of a line, $E_i$ for the strict exceptional curves on $Y$, and $E_i^*$ for their total-transform classes. Put $F=3H-\sum E_i^*=-K_Y$, so $F^2=0$. The line $T$ passes through the first three centers, and subsequent centers follow the chosen smooth branch away from $T$. All nine centers are free. Starting with $3T$, take its pullback at each step and subtract the new exceptional once. The resulting effective member of $|F|$ is
\[
 A=3\widetilde T+2E_1+4E_2+6E_3+5E_4+4E_5+3E_6+2E_7+E_8 .
\]
In fact the new coefficients are $2,4,6,5,4,3,2,1,0$: the strict line contributes three at the first three centers, and at each later step the previous coefficient drops by one. The reduced support is the chain $E_1,\ldots,E_8$ with $\widetilde T$ attached to $E_3$. Also $A\cdot E_9=1$.

If the claimed curve existed, its strict transform $C'$ would lie in $|nF|$ and would share no component with $A$. Since $A\cdot C'=0$, their supports are disjoint. Hence $\cO_A(nA)\cong\cO_A$. We show $\Pic(A)$ has no torsion. A line bundle on the reduced rational tree $A_{\rm red}$ is determined by its multidegree, by successively removing leaves. For the nilradical $\mathcal N$ of $A$, the logarithm identifies the sheaf $1+\mathcal N$ with the additive sheaf $\mathcal N$ over $\CC$. Every global unit of $A_{\rm red}$ is constant and lifts to $A$. The exact sequence of unit sheaves therefore identifies the kernel of $\Pic(A)\to\Pic(A_{\rm red})$ with the complex vector space $H^1(A,\mathcal N)$. This proves the assertion and gives $\cO_A(A)\cong\cO_A$.

Since $H^1(Y,\cO_Y)=0$, the sequence
$0\to\cO_Y\to\cO_Y(A)\to\cO_A(A)\to0$ lifts a trivializing section on $A$. Together with the section defining $A$ this gives a base-point-free pencil $f:Y\to\PP^1$ with $\cO_Y(A)=f^*\cO_{\PP^1}(1)$. Its restriction to $E_9$ has degree one. In the Stein factorization the degree of the finite map thus divides one, giving $f_*\cO_Y=\cO_{\PP^1}$. By the projection formula every member of $|nF|$ is the pullback of an effective divisor of degree $n$ on $\PP^1$. For $n\ge2$ such a member has multiple components or a component with multiplicity at least two. This contradicts the hypotheses on $C'$.
\end{proof}

The relation between the order of the anticanonical normal bundle and the index of a Halphen pencil is given in \cite[Proposition~2.2]{CantatDolg}. Orevkov's parametrization gives an independent check for $A_{17}+A_2$ (entry 3 of \cite{OrevSextic}). In his coordinates the tangent at $A_{17}$ is $X=0$ with pullback $(u^2+9)(u^2-3)^2$. The branches over $o$ correspond to the roots of $u^2-3$. The other factor has two additional roots, so this tangent meets the sextic only four times at $o$, counted with multiplicity.

\subsubsection{An integral marking in the three-branch case}

There is an actual integral homology plane among the three-branch configurations in the proof. Take $L$ at infinity. In affine coordinates the sextic has parametrization and equation
\[
 x=t^3,\qquad y=\frac{t^7-1}{t^3-1},\qquad
 \frac{((x-1)y+1)^3-x^7}{x-1}=0 ,
\]
where the expression for $y$ is extended at $t=1$ and the displayed equation is polynomial. Away from $x=1$ the coordinate change $(x,y)\mapsto(x,(x-1)y+1)$ identifies it with $(t^3,t^7)$. The polynomial specializes to $3y-7$ at $x=1$. These facts give irreducibility and the finite cusp $(0,1)$; $t=1$ is smooth. At infinity the poles are the two nontrivial cube roots of unity and $\infty$, all mapping to $o=[0:1:0]$. The last branch is smooth and has contact four with $L$. The first two are smooth, tangent to $T=(x=1)$, and have mutual contact exactly two. Indeed in the parameter $1/y$ the coefficients of $(x-1)/y$ at order two are $t_i^7-1=t_i-1$ for the two roots $t_i$.

Resolve the full plane divisor, omitting just the exceptional of the second blowup in the $T$ direction at $o$. Its meridian row in order $(C,L)$ is $(5,1)$ and the degree row is $(6,1)$, of determinant one. Deleting this exceptional breaks the two paths from the first two branch ends to the rest of the local tree. Both ends belong to the same strict $C$, and its third end still joins it to $L$ and to the other exceptional vertices. The private cusp attaches a tree to $C$. The retained boundary is therefore a connected rational tree. Equivalently, the local middle vertex has degree three and its deletion removes both cycles without disconnecting the global graph. On the minimal separating resolution its two separated branches meet that vertex directly. Extra blowups, if desired, can be made on the resulting boundary.

The meridian presentation gives $H_1(S,\ZZ)=0$. The boundary has $\rho(X)$ components, so the map $H^2(X,\ZZ)\to H^2(D,\ZZ)$ is a surjection between free groups of equal rank by the pair sequence and duality. Hence it is an isomorphism, and the remaining terms of the same sequence give $H_i(S,\ZZ)=0$ for every $i>0$. For this marking \eqref{m06:eq:line6-v} at the omitted exceptional forces $P=mT$. The cusp at $x=0$ requires a zero there. This gives a direct vanishing proof on the example.

\subsubsection{Polynomial graphs and the two quintic partitions}

\begin{proposition}\label{m06:prop:graph-conic-lines}
Let $C$ be the plane closure of $z=f(u)$ with $f\in\CC[u]$ of degree $d\ge2$. Let $p$ be its point at infinity. A smooth conic $Q$ missing $p$ meets $C$ at at least $d-1$ distinct proper points. If $d\ge5$, the union of $C$ and two distinct lines missing $p$ cannot be the complete reduced plane image of a smooth rational homology plane.
\end{proposition}
\begin{proof}
Use homogeneous coordinates $[1:u:z]$, with $p=[0:0:1]$. The coefficient of $z^2$ in the conic is nonzero, so completing the square writes its equation as $(z-\ell(u))^2=H(u)$, $\ell$ affine linear and $H$ a squarefree polynomial of degree one or two. Otherwise the conic splits. All intersections are finite. Put $g=f-\ell$, $G=g^2-H$ and $k=\#\{G=0\}$. The nonzero polynomial
\[
                 gG'-2g'G=2Hg'-gH'
\]
has degree at most $d+\deg H-1$, but has at least $2d-k$ zeros counted with multiplicity by differentiation at the roots of $G$. It is nonzero since $g^2/H$ is nonconstant. Hence $k\ge d+1-\deg H\ge d-1$. A common root of $g,H$ gives one additional zero beyond this count, since it is a simple root of $G$.

For two lines $z=\ell_i(u)$ set $F_i=f-\ell_i$ and let $k_i$ count their distinct roots. If there is no triple point of the arrangement, all joining sites have just two branch ends. The full graph pruned to the paths between those ends has cycle rank $k_1+k_2-1$. The private cusp at infinity is unibranch. Only two exceptional curves can be omitted, each cutting at most one cycle, so $k_1+k_2\le3$. On the other hand $F'_1F_2-F_1F'_2$ is nonzero, has degree at most $d$ since $F_1-F_2$ is affine linear, and vanishes to total order at least $2d-k_1-k_2$ at the disjoint roots. This gives $k_1+k_2\ge d$.

In the presence of a triple point, it occurs at the intersection of the two lines, at a finite parameter $u_0$. The lone three-ended local tree, after suppression of twigs, has a single trivalent vertex. The cycle rank is $k_1+k_2-2$, and two omissions can cut at most three cycles. Hence $k_1+k_2\le5$. But $F_1/(u-u_0)$ and $F_2/(u-u_0)$ differ by a nonzero constant. These degree $d-1$ polynomials have disjoint roots and the same derivative of degree $d-2$. Their total number of distinct roots is at least $d$. At least one $F_i$ has a simple root at $u_0$, because the two line slopes differ. Restoring the factor $u-u_0$ gives $k_1+k_2\ge d+1$. This proves the claim.
\end{proof}

\begin{proposition}\label{m06:prop:quadruple-quintic}
For a smooth integral homology plane with plane partition $(5,2)$ or $(5,1,1)$, negativity holds whenever the quintic has a proper point of multiplicity four.
\end{proposition}
\begin{proof}
Under the section hypothesis no other component can pass through that point, by \eqref{m06:eq:line6-v} with the full septic divisor in place of $C+L$. Proposition~\ref{m06:prop:private-node} makes the quintic locally irreducible there. Its tangent has contact exactly five, since it has contact greater than four and the curve has degree five. Take this tangent as infinity and the point as $[0:0:1]$. On the normalization the only point at infinity has pole orders one for $u=Y/X$ and five for $z=Z/X$. The quintic is therefore a polynomial graph of degree five. Two additional lines are ruled out by Proposition~\ref{m06:prop:graph-conic-lines}. An additional conic must have at least four distinct intersections, contradicting the two-component bound of Lemma~\ref{m06:lem:uncut-sites}.
\end{proof}

\subsection{Two-component plane boundaries of degree seven}\label{m06:sec:seven-two}

\begin{theorem}\label{m06:th:seven-two}
Let $S$ be a smooth complex integral homology plane with a plane model whose reduced boundary image has total degree seven and exactly two irreducible components. For every log smooth completion $(X,D)$ of $S$ and every positive integer $m$,
\[
                  H^0(X,\cO_X(m(2K_X+D)))=0 .
\]
\end{theorem}

Theorem~\ref{m06:th:sextic-line} handles degrees $(6,1)$. We prove the other two partitions $(5,2)$ and $(4,3)$. We first establish a projection inequality that applies in arbitrary degree.

\subsubsection{A bound from a double projection}
Let $G$ be an irreducible rational plane curve of degree $d\ge3$ with a point $o$ of multiplicity $d-2$. Projection from $o$ on the normalization $N\simeq\PP^1$ has degree two with involution $\iota$. Let $B\ne G$ be irreducible of degree $e\ge2$ and multiplicity $e-1$ at $o$. For $t\in N$ let $i_t$ be the vanishing order of $B$ on the parametrization of $G$, and $m_t$ the multiplicity of the branch of $G$ when $t$ lies over $o$, or zero elsewhere. Put
\[
                 w_t=i_t-e m_t,\qquad
                 M=\sum_{\{t,\iota t\}} |w_t-w_{\iota t}|.
\]
Each nonfixed orbit is counted once. Let $n$ count the orbits with unequal weights. Let $a$ count the nonfixed orbits with equal weights for which either the projection direction is tangent to $B$ at $o$, or the two parameters have the same plane image on $G$.

\begin{lemma}\label{m06:lem:double-projection-ramification}
With these definitions, $M\le 2n+2a$.
\end{lemma}
\begin{proof}
Move $o$ to $[0:0:1]$. Choose coordinates so that the double projection is $[s:t]\mapsto[s^2:t^2]$. The map of $G$ then has the form $[s^2U:t^2U:V]$ with $\deg U=d-2$ and $\deg V=d$. The multiplicities of the zeros of $U$ are exactly the branch multiplicities at $o$. Write the equation of $B$ as $Z A(X,Y)+J(X,Y)=0$, where $A,J$ are relatively prime binary forms of degrees $e-1,e$. Substituting the parametrization and dividing by $U^e$ gives the rational binary form
\[
                  W=A(s^2,t^2)V/U+J(s^2,t^2)
\]
of degree $2e$. The ratio $f(s,t)=W(s,t)/W(s,-t)$ is a rational function on $N$. Its divisor is the difference of the weight divisor and its involutive image. Thus a nonconstant $f$ has degree $M$, with precisely $n$ distinct zeros and $n$ distinct poles. If $n=0$ the inequality is immediate.

Away from the two fixed parameters, a preimage of $1$ must have equal weights at the two parameters. Suppose its projection direction is not a zero of $A$. If exactly one parameter is over $o$, its weight is $-m_t<0$ and the other has nonnegative weight. If both are away from $o$, equality of nonzero values of $W$ implies equality of $V/U$ in the same affine frame, hence equality of the plane images. If $W$ vanishes at both, the two points lie on $B$ on the same ray through $o$. That ray has just one residual intersection with $B$. The same argument works at infinity by using the other invariant local frame. This gives at most $2+2a$ distinct preimages of $1$. For a degree $M$ rational function, the fibers over three distinct values have at least $M+2$ distinct parameters altogether because their ramification is at most $2M-2$ by Riemann--Hurwitz. The three values $0,\infty,1$ give the result.
\end{proof}

Equality for $M>0$ forces all ramification of $f$ to occur over $0,1,\infty$. It also forces the two fixed parameters and the $2a$ parameters of the exceptional equal-weight orbits to constitute the entire fiber of $1$. Both assertions follow from equality in the two counting bounds in the proof.

The constants are sharp already with the source cubic $G=[s^3:s t^2:t^3]$ and $o=[0:0:1]$. In the affine parameter $u=t/s$ the normalization is injective, the involution is $u\mapsto-u$, and $W=u^3 A(1,u^2)+J(1,u^2)$. To obtain the auxiliary curves, homogenize $A(1,z),J(1,z)$ in $(X,Y)$ to degrees $e-1,e$ and take $ZA+J=0$. Coprimality gives irreducibility and the nonzero initial term $A$ gives multiplicity $e-1$ at $o$.

First let $q\ge3$ be odd, set $e=q$, and take $A(1,z)=2z^{(q-3)/2}$ and $J(1,z)=1+z^q$. They have no common projective zero, and $A$ vanishes only in directions of fixed parameters. Then
\[
           f(u)=\left(\frac{1+u^q}{1-u^q}\right)^2,\qquad
           (n,a,M)=(q,0,2q).
\]
For the second family choose $h\ge1$, $e=h+1$, and prescribe $W=u^2(u-1)^{2h}$. Its even and odd parts give
\[
 A(1,u^2)=\frac{(u-1)^{2h}-(u+1)^{2h}}{2u},\qquad
 J(1,u^2)=\frac{u^2}{2}\big((u-1)^{2h}+(u+1)^{2h}\big).
\]
Both expressions are polynomials in $u^2$. At zero $A(1,0)=-2h$, and $J$ is nonzero at infinity. All other roots of $A$ are paired parameters with $((u-1)/(u+1))^{2h}=1$ and $J\ne0$. The M\"obius function $(u-1)/(u+1)$ takes the values $-1,1$ at $0,\infty$, respectively. The other $2h-2$ preimages of the $2h$th roots of unity give precisely $h-1$ nonfixed tangent orbits. Thus $f=((u-1)/(u+1))^{2h}$ has $(n,a,M)=(1,h-1,2h)$. These pairs establish sharpness in the class of the lemma.

\subsubsection{Resolution tests}
Assume that a section as in Theorem~\ref{m06:th:seven-two} is nonzero. It pushes down to an effective plane divisor $P$ of degree $m$ and implies log general type. Proposition~\ref{m06:prop:two-image} gives $k=1$ or $2$ distinct proper intersections, and all multibranch germs are at a single common point if any occur. For $k=1$ at least one curve is multibranch there. Proposition~\ref{m06:prop:ade-plane} requires at least three plane components if the boundary has only simple singularities. At a quadruple point $P$ consists of lines through the point, and the first exceptional is retained, by \eqref{m06:eq:septic-valuation}.

There is exactly one omitted exceptional $E$. Its valuation row satisfies $|d_2v_E(C_1)-d_1v_E(C_2)|=1$ for components of degrees $d_1,d_2$, by Proposition~\ref{m06:prop:private-node}. The local resolution graph before identifying strict ends on the same global component is a tree. Deleting $E$ must break the path between any two branches of a single plane component. For $k=2$, at a multibranch site it must also break the path between every pair of local ends because the other site still connects the two strict components. These statements hold after arbitrary further blowups. For three smooth ends the vertex on all three pairwise paths is the exceptional at which the closest two branches separate. If their contact is $h$, it is the $h$th free blowup along either branch. The third branch contributes its contact with this pair, at most $h$. This follows by writing the branches as graphs over a common transverse parameter and following their Taylor coefficients one at a time. A later subdivision or twig does not change this vertex.

We will use a quadratic transformation at the first three centers following a smooth local branch $H$ starting at $p$. For a plane curve $C$ distinct from $H$ locally, the sum of its three strict multiplicities is
\begin{equation}\label{m06:eq:three-centers-sum}
  M_C=\sum_{\gamma\text{ branch of }C\text{ at }p}
                \min\{I_p(\gamma,H),3\operatorname{mult}_p\gamma\}.
\end{equation}
Indeed, take $H=(y=0)$ and a transverse coordinate $x$ of branch order $v$. If $y$ has order $i$, the successive charts use $y/x^j$ and contribute $\min(v,i-jv)$ while $i>jv$, for $0\le j\le2$. A branch identical to $H$ contributes three. When the centers are not collinear they give a quadratic map by the conic net. A degree $d_i$ component maps to degree $2d_i-M_i$, and at most one additional boundary line occurs, from the last exceptional. All centers used below are on a strict boundary branch. The factorization on a completion preserving $S$ is the one in Section~\ref{m06:sec:cubic-partitions}. Equivalently the net has pullback class $2H_0-e_1-e_2-e_3$ in total-transform coordinates, where $H_0$ denotes the plane line class. It has zero intersection with the first two strict exceptionals and intersection one with the last.

For a quintic $C$ and conic $Q$, three centers on $Q$ are noncollinear by B\'ezout. If $M_C\ge6$, the new total degree is at most $10-M_C+1+1\le6$, contrary to Theorem~\ref{m06:th:sextic}. For a quartic $C$ and cubic $B$, $M_C\ge5$ already certifies noncollinearity by B\'ezout with $C$. If also $M_B\ge3$, both transformed degrees are at most three and their sum with the extra line is at most seven. Theorems~\ref{m06:th:sextic} and \ref{m06:th:all-cubic-septics} exclude this model.

\subsubsection{An irreducible quintic and a smooth conic}
Write $C$ for the quintic and $Q$ for the conic. Proposition~\ref{m06:prop:quadruple-quintic} and the multiplicity bound allow us to assume that the quintic has multiplicity at most three. Every locally irreducible singularity of $C$ is simple. In multiplicity two it has type $A_{2j}$. For multiplicity three the tangent has contact four or five by B\'ezout, giving $E_6$ or $E_8$.

First suppose $C$ is everywhere locally irreducible. Then $k=2$. At least one of the two intersection points is a cusp of $C$, since otherwise all singularities of $C+Q$ are simple. We use Namba's projective classification and the parametrizations in Moe's Table 6.1 and Section 6.3 \cite[Theorem 2.3.10]{Namba}, \cite{Moe}. In the chart $u=t/s$, the following are all the quintics under the multiplicity bound. The last column lists the divisor of the conic on the normalization, with a parameter in square brackets. Each entry determines a unique conic.
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}\toprule
Model & Parametrization (homogenize to degree five) & Conic divisors\\\midrule
$C_2$ & $(u,u^3-1,u^5-2u^2)$ & none\\
$C_{3A}$ & $(1,u^2,u^5)$ & none\\
$C_{3B}$ & $(1,u^2,u^5+u^4)$ & $5[0]+5[\infty]$\\
$C_4$ & $(u-\tfrac12,u^2,u^5+\tfrac12u^4)$ & $j[0]+(10-j)[\infty]$, $j=6,7$\\
$C_5$ & $(u-1,u^3-\tfrac5{32},u^5+u^4+\tfrac{11}{16}u^2-\tfrac{47}{128})$ & $j[\tfrac14]+(10-j)[\infty]$, $j=2,4$\\
 & & $[\tfrac58]+9[\infty]$\\
$C_6$ & $(u-\tfrac12,u^2,u^5-\tfrac32u^4)$ & none\\
$C_7$ & $(u-1,u^3-\tfrac5{32},u^5-5u^4-\tfrac{25}{16}u^2-\tfrac{125}{128})$ & none\\
$C_8$ & $(u,u^3-1,u^5+2u^2)$ & none\\\bottomrule
\end{tabular}
\end{center}

Here is the exact computation of the column. Form the $11$ by $6$ coefficient matrix of the quadratic monomials restricted to the parametrization. It is injective since the quintic is irreducible. A cusp parameter $a$ is obtained from the common zeros of the projective derivative minors, including a test in the reciprocal chart. For each $2\le j\le9$ multiply the coefficient vector of $\ell_a^j\ell_b^{10-j}$ by a basis of the left kernel, where $\ell_b$ is a linear form vanishing at $b$. For finite $b$ take the univariate gcd of the results over the field of $a$, remove $b=a$, reconstruct the conic by an invertible row minor and remove the roots of its determinant. Test $b=\infty$ separately. The checker verifies each residual polynomial over its exact number field. Thus a root with nonrational coordinates would also be detected.

In rows $C_4,C_5$, one of the contacts of order at least six is at a double cusp ($0$ in $C_4$, $\infty$ in $C_5$). Equation~\ref{m06:eq:three-centers-sum} eliminates them. In row $C_{3B}$ the conic is $XZ-Y^2=0$. At $u=\infty$, the local coordinates $x=X/Z,y=Y/Z$ have orders five and three. The weights $v(x)=5,v(y)=3$ give $v(C)=15$ (the initial equation is of type $(3,5)$), $v(Q)=5$, and $2a_v+1=15$. Hence $v(P)\ge5m$. As this is a quadruple point, $P$ consists of lines through it and only $X=0$ has weight five. At $u=0$ put $y=Y/X$, $w=Z/X-y^2$. The parametrization is $(y,w)=(u^2,u^5)$. Weights $(2,5)$ give $v(C)=10$, $v(Q)=5$ and $2a_v+1=13$, forcing $P$ to pass through this point, which $X=0$ misses.

It remains that $C$ has a multibranch point $p$. With three branches they are smooth and $E$ must be their common median. Three distinct tangents give the first exceptional, which cannot be omitted at a quadruple point. Otherwise take two closest branches, of contact $h\ge2$. Their median with the third has $v_E(C)\ge2h+1$. If $Q$ is transverse to the pair, $v_E(Q)=1$ and the determinant fails. If $Q$ shares their tangent, their contacts with it are both at least two. A contact at least three on either, or tangency of the third, gives $M_C\ge6$. Otherwise both contacts equal two and $v_E(Q)=2$, making $2v_E(C)-5v_E(Q)$ even.

Suppose $C$ has two smooth branches at $p$. For $k=2$, $E$ must be the median of these branches and $Q$. If the two quintic branches are the closest pair, put $h$ for their contact and $l\le h$ for their contact with $Q$. The determinant requires $|4h-5l|=1$. For $l\ge3$ the three-center test applies, $l=2$ fails parity, and $l=1$ forces $h=1$. If $Q$ is in a closest pair, its contact $h$ with that branch and the third contact $l\le h$ give $|2l-3h|=1$, so again $h=1$. The resulting ordinary triple is simple. The second site accounts for eight intersections. A smooth quintic branch there would leave the entire boundary simple. A triple cusp has contact at most five with a smooth branch, by its characteristic orders $(3,4)$ or $(3,5)$. A double cusp of contact eight gives $M_C=6$.

For $k=1$ the two contacts sum to ten. If both are at least three, $M_C=6$. With contacts $(1,9)$ the three-ended germ is a transverse smooth branch and a pair of smooth branches of contact nine, a simple $D$-singularity. With contacts $(2,8)$ the quintic ends have mutual contact two. At the separation vertex $v_E(Q)=2$. Farther along the short-contact branch, $v_E(Q)=2p_0$ where $p_0$ is the value of a transverse coordinate. Along the long-contact branch use monomial weights $(p_0,q)$ in that coordinate and the equation of this smooth branch, with $q>2p_0$. Then $v_E(C)=2p_0+q$ and $v_E(Q)=\min(q,8p_0)$. These are precisely the valuations on the path between the two ends, including all subdivisions, as proved in Section~\ref{m06:sec:sextic-line}. An even value on $Q$ fails parity. For $2p_0<q<8p_0$ the absolute determinant is $3q-4p_0>1$.

The last branch type at $p$ consists of a double cusp and a smooth branch. Denote their respective contacts with $Q$ by $c,s$. Equation~\ref{m06:eq:three-centers-sum} reduces us to
\[
        c=2; \qquad c=3,\ s\le2; \qquad c=4,\ s=1 .
\]
For $k=1$ the sum is ten, leaving only $(c,s)=(2,8)$. For $k=2$ the three ends must separate at $E$. When $c=2$, the cusp is transverse to $Q$. If $s\ge2$, the median of the other two ends and the transverse cusp is the $s$th blowup along $Q$, with $v_E(Q)=s$, $v_E(C)=s+2$, giving absolute determinant $3s-4\ge2$. If $s=1$ three distinct tangents give the prohibited first exceptional. If the cusp shares the smooth quintic tangent, the median is on that side of the first exceptional. There the smooth branch has value strictly greater than $v_E(\mathfrak m_p)=v_E(Q)$ and the cusp has value at least $2v_E(\mathfrak m_p)$. Thus $2v_E(C)-5v_E(Q)>1$. In the cases $(c,s)=(3,2),(4,1)$ the median has $v_E(Q)=2$. For $(3,2)$ the cusp has exponent $3/2$ in a transverse parameter and leaves toward the first exceptional while the smooth branches separate on the second. For $(4,1)$ the cusp meets the second exceptional at a nonzero finite value of $y/x^2$, with $Q=(y=0)$, while the smooth branch is transverse. Both fail parity.

It remains to exclude $(2,8)$ for $k=1$ and $(3,1)$ for $k=2$. Apply Lemma~\ref{m06:lem:double-projection-ramification} with $G=C$, $B=Q$, $o=p$. The tangent directions of the two quintic branches are distinct, and the only multibranch site is $p$. No nonfixed orbit consists of two parameters with the same plane image. For $(2,8)$ the two weights are $-2,6$. The smooth branch of contact eight is unramified for projection. Its tangent line has contact two since the branch agrees with the smooth conic to order at least three. The two weights lie on distinct rays. The tangent direction of $Q$ already has unequal weights, so $a=0$. Now $M\ge6>2n$, since $n\le2$.

For $(3,1)$ the weights at $p$ are both $-1$, and the remaining proper site accounts for six intersections. There a double cusp would give $M_C=6$ and a triple cusp cannot give contact six. Thus the quintic is smooth there and tangent to $Q$. Projection from $p$ maps $Q$ isomorphically onto its pencil of directions, so this parameter of weight six is unramified. The cusp at $p$ is ordinary, with tangent contact three and multiplicity two, hence its projection is also unramified. Its orbit is distinct from the orbit of weight six because the tangent to $Q$ has no other intersection with $Q$. The cusp orbit contributes one to $M$, and the orbit of weight six contributes at least six even if paired with the other negative weight. Again $a=0$. This gives $M\ge7>2n$ for $n\le3$. The quintic and conic case is proved.

\subsubsection{An irreducible quartic and a rational cubic}
Write $C$ for the quartic and $B$ for the cubic. A rational cubic has one ordinary cusp or one node. An irreducible quartic has multiplicity at most three since an equation with a quadruple point would split into four lines through it. If a quartic branch through that singularity is smooth, their union is simple. Indeed a node has two transverse branches, so its union with a smooth germ is an ordinary triple or a smooth transverse branch together with a tangent pair. For an ordinary cusp, a transverse smooth germ gives $D_5$ and a tangent one gives $E_7$. In the cases below we use the genus budget $\sum\delta(C)=3$. In particular a double cusp of delta at most two is $A_2$ or $A_4$ and has intersection at most five with any smooth branch.

\paragraph{A triple point of the quartic.}
If $p$ is such a point, projecting $C$ from $p$ has degree one, and the first blowup exhausts its genus budget. The local branches are either one $(3,4)$ cusp, a $(2,3)$ cusp and a transverse smooth branch, or three smooth branches with distinct tangents. These alternatives also follow from the fact that the strict quartic after one blowup is a smooth section. A multibranch $p$ lies on $B$. If $p$ were a private cusp, all singularities of the union would be simple, which is impossible. The multiplicity bound makes $B$ smooth at $p$. With three quartic branches their mandatory median is the prohibited first exceptional. In the remaining cases apply Lemma~\ref{m06:lem:double-projection-ramification} with source $G=B$ (projection from its smooth point $p$) and with the quartic as auxiliary curve.

Let $i=I_p(C,B)$, $b=12-i$ and let $t_0$ be the cubic parameter over $p$, of weight $i-4=8-b$. There is at most one other proper intersection $r$. Off $p$ the quartic is a smooth section of the projection. If $r$ is a smooth point of $B$ with $b\ge2$, its parameter is unramified since the two curves are tangent there. A cusp of $B$ at $r$ would give $b\le3$.

For the $(3,4)$ quartic cusp one has $i=3$ or $4$. The same alternatives hold for a cusp and a smooth branch if the cubic is transverse to the smooth branch, and $i=4$ if its contact with the smooth branch is exactly two. First suppose $B$ has no node. Then $r$ is smooth, with weight $b=9$ or $8$. The only possible equal-weight exceptional orbits in Lemma~\ref{m06:lem:double-projection-ramification} come from at most two quartic tangent directions. For $b=8$ the weight at $p$ vanishes, so $M=8$, $n=1$ and $a\le2$. For $b=9$ the weight at $p$ is $-1$ and $M\ge9$, $n\le2$, $a\le2$, including the possibility that $p$ and $r$ are paired. Both violate the bound.

If $B$ has a node it must be at $r$ and the quartic is unibranch at $p$, since two different multibranch sites are impossible. The quartic is smooth at $r$. The two node parameters lie in the same nonfixed orbit, and their weights are $1,b-1$ because at most one smooth branch of an ordinary node can be tangent to $C$. This orbit is excluded from the count $a$ by its unequal weights and the quartic has only one tangent direction at $p$. For $b=8$ we get $M=6$, $n=1$, $a\le1$. For $b=9$ we get $M\ge7$, $n\le2$, $a\le1$. This is again impossible.

It remains that the cubic meets the smooth branch at the triple point with contact $s\ge3$, and the transverse double cusp with contact two. The cubic is cuspidal. The common tangent $T$ to the two smooth branches has contact exactly two with the smooth quartic branch, since it also meets the other quartic branch with multiplicity two. Its contact with the cubic is therefore two. The parameter $t_0$ is unramified, has positive weight $s-2=8-b$, and its orbit cannot meet a parameter over $r$ because $T$ meets the quartic only at $p$. This tangent direction has unequal weights, leaving $a\le1$. When $b=0$ or the parameter over $r$ is fixed, we have $n=1$ and $M=8-b\ge5$. Indeed, a fixed parameter over $r$ requires $b\le3$ by the preceding smooth-section and cusp observations. Otherwise $M=8$ and $n=2$. Both violate Lemma~\ref{m06:lem:double-projection-ramification}.

\paragraph{A quartic with only double cusps.}
We now assume the quartic has multiplicity at most two and is everywhere locally irreducible. At least one of its cusps is on $B$, since a smooth quartic branch at the singular point of the cubic gives only the simple germs described above. Namba's three models of this type \cite{Namba}, \cite[Table 3.2]{Moe} are listed below. We restrict cubic monomials to the normalization, now using an injective $13$ by $10$ coefficient matrix. As above, test the binary forms $\ell_a^j\ell_b^{12-j}$ at each cusp parameter $a$ and include $j=12$ for a single intersection. Factorization discards reducible cubics. In the last row the high contacts at $a=0$ admit a direct quadratic transformation.
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}\toprule
Quartic type & Parametrization in $u$ & Surviving cubic equations\\\midrule
$3A_2$ & $(u-\tfrac12,u^2,u^4-2u^3)$ & none\\
$A_4+A_2$ & $(1+u,u^2,u^4)$ & $-X^2 Z+2XY^2+Y^3$, $X^2 Z-XY^2-Y^3$\\
$A_6$ & $(1+u^3,u^2,u^4)$ & $-X^2 Z+2XY^2+YZ^2$ for $j<6$\\\bottomrule
\end{tabular}
\end{center}

For the $A_6$ cusp choose analytic coordinates $x,y$ of orders two and seven. Following $y=0$ for three blowups gives $M_C=6$. If the cubic has valuation less than three at weights $(1,3)$, its lowest term is a constant, $x$ or $x^2$, so its intersection with the cusp is less than six. Thus $j\ge6$ gives $M_B\ge3$ and the quadratic test applies. For $j<6$ the displayed cubic is smooth (its three partial derivatives have no common projective zero), hence cannot be a boundary component of a homology plane.

In the middle row both cubics are singular at $p=[0:0:1]$, the image of $u=\infty$. The local quartic coordinates $X/Z,Y/Z$ have orders three and two there, and the cubic equation has terms of least weight six at weights $(3,2)$. The quartic also has value six, and $2a_v+1=9$. Thus $P$ consists of lines through the quadruple point and must be $m(X=0)$. At $u=0$, or $[1:0:0]$, the coordinates $y=Y/X,z=Z/X$ have orders two and four. For weights $(1,2)$ on $(y,z)$ the quartic has value four (its initial equation is proportional to $(z-y^2)^2$) and both cubics have value two. Consequently $v(P)\ge m(6-5)=m$, but $X=0$ misses this point.

\paragraph{A double point of the quartic with two smooth branches.}
The remaining quartic has exactly one multibranch point $p$, with two smooth branches of contact $1\le h\le3$. Every other quartic germ is locally irreducible, and any private cusp has delta at most $3-h$. The cubic passes through $p$.

Suppose first that the cubic is smooth at $p$. It is then cuspidal, since a node elsewhere would give a second multibranch site. For $k=1$ the two contacts with the cubic sum to twelve. If both are at least two, one is at least three, so $M_C\ge5$ and $M_B=3$ along the cubic. Otherwise the contacts are $1,11$, giving a simple three-branch germ and only simple singularities elsewhere. For $k=2$ the median must be omitted. If the two quartic branches are a closest pair, their summed value is $2h$, so the determinant $3v_E(C)-4v_E(B)$ is even. If a closest pair consists of a cubic and a quartic branch of contact $H$, the third contact is $h$ and the absolute determinant is $|3h-H|=1$. For $h\ge2$ the same three-center test applies. For $h=1$, $H=2$ or $4$. The germ at $p$ is simple and the other site $r$ has contact nine or seven. A smooth quartic at $r$ would leave only simple singularities. A double quartic cusp there has delta at most two, and so cannot meet a smooth cubic with this contact. The two curves must therefore have double cusps at $r$ with a common tangent, since transverse cusp tangents would give intersection four.

In coordinates with common tangent $y=0$ and transverse coordinate $x$, weights $(2,3)$ give each cusp value at least six. Indeed the quadratic term is proportional to $y^2$ and all higher terms have weight at least six. Then $v(P)\ge3m$ at $r$ and only the common tangent can occur in its pencil of lines. On the other hand $v_E(C)=H+1$, $v_E(B)=H$, $a_E=H$ and $E$ is omitted, forcing $v_E(P)\ge m$. Hence this tangent also passes through $p$. The tangent to an ordinary cuspidal cubic at its cusp already has contact three there and misses $p$.

Next let the cubic have its ordinary cusp at $p$. Apply Lemma~\ref{m06:lem:double-projection-ramification} to the quartic projected from $p$, with the cubic as auxiliary. The two quartic branches meet the cubic with orders $2$ or $3$, and have weights $-1$ or zero, respectively. Let $l$ be the number of negative weights. There must be another site, with weight $b=6+l$. The quartic is smooth there because any remaining cusp has delta at most two and cannot have such contact with a smooth branch. Its parameter is unramified, by projection of the smooth cubic branch from the cubic double point. If the quartic branch tangents at $p$ are distinct, then $a\le1$. The orbit of weight $b$ contributes at least $b-2$ to $M-2n$. Each remaining negative weight reduces that difference by at most one, so $M-2n\ge b-2-l=4$. If the tangents coincide, the two parameters over $p$ form one nonfixed orbit of equal weights, distinct from the orbit of weight $b$, and $n=1$. When they follow the cusp tangent we get $b=6$ and $a\le1$. Otherwise $b=8$ and $a\le2$. In both cases $M=b>2n+2a$.

Finally let the cubic have a node at $p$. If $k=2$, deletion of $E$ must separate all four local ends. The first exceptional cannot be omitted. Beyond the first exceptional, at least three ends must have followed its selected tangent, since all ends outside that tangent still connect to one another. The cubic branches have distinct tangents, so these three are the two quartic branches and one cubic branch. To separate all four at one vertex the three must split in three distinct directions there because any earlier departure would remain connected to the fourth end. Thus $v_E(C)=2h$ and the determinant is even.

For $k=1$, let $r_i$ be the greater of the two intersections of the $i$th quartic branch with the two local cubic branches. Its total intersection with the cubic is $1+r_i$, including the case of two transverse intersections of order one. We have $r_1+r_2=10$. Apply the projection bound with quartic source and cubic auxiliary. The two weights are $r_i-2$. If $r_i\ge3$, its parameter is unramified. The tangent to that nodal cubic branch has contact exactly two there by B\'ezout with the other local branch, and the quartic branch shares its quadratic jet. For distinct quartic tangents the two parameters lie on different rays. If both $r_i\ge3$, both cubic tangent directions are used by unequal-weight orbits, so $M=6$, $n=2$, $a=0$. If the smaller $r_i$ is two, $M=6$, $n=1$, $a\le1$. If it is one, $M\ge7$, $n\le2$, $a\le1$. All fail.

For a shared quartic tangent the two branches must follow the same cubic branch, since their total contact is twelve. Equality $r_1=r_2$ would give $r_1=r_2=5$ and $h\ge5$, contrary to the genus bound. The lesser order is $h$. If $h\ge3$, three blowups along that smooth cubic branch give $M_C=6$, $M_B\ge3$. Otherwise $h=2$ and the contacts with this branch are two and eight. The two parameters over $p$ are paired, with weight difference six. This tangent direction has unequal weights and at most the second cubic tangent contributes to $a$. The bound $6\le2+2a$ fails. This exhausts the quartics and proves Theorem~\ref{m06:th:seven-two}.\hfill$\square$

\subsubsection{A locally irreducible quintic and two lines}

\begin{proposition}\label{m06:prop:cuspidal-quintic-lines}
Let $S$ be a smooth complex integral homology plane. Suppose a plane model has reduced boundary image $C+L_1+L_2$, where $C$ is an irreducible quintic, $L_1,L_2$ are distinct lines, and $C$ has only one analytic branch at each of its points. Then $H^0(X,\cO_X(m(2K_X+D)))=0$ on every log smooth completion for every $m\ge1$.
\end{proposition}
\begin{proof}
Write $k_i=\#(C\cap L_i)$. Assume a section exists. Lemma~\ref{m06:lem:uncut-sites} gives $k_i\le3$. When $L_1\cap L_2\notin C$, the graph of the three components joined at their intersection sites has cycle rank $k_1+k_2-1$. When $L_1\cap L_2\in C$, the cycle rank is $k_1+k_2-2$. Indeed a site of $r$ local branches contributes $r-1$ connections. In a resolution prune, at each proper site, the twigs outside the minimal tree joining its strict ends. At a two-ended site all interior vertices of the pruned tree have valence two. A three-ended site has one vertex of valence three. Subdividing edges preserves these bounds. The two omissions can destroy at most two cycles in the first case and three in the second. The surviving graph is a forest, so $k_1+k_2\le3$ or $k_1+k_2\le5$, respectively. Thus at least one line cuts $C$ at no more than two distinct points. If the other line cuts three, it shares one parameter with the first.

By Proposition~\ref{m06:prop:quadruple-quintic} the eight quintics listed above suffice. For each, the restrictions of lines span the three-dimensional space of the parametrizing quintic forms. We first find every line whose restriction has at most two distinct roots on $\PP^1$. For two distinct finite roots the possible restrictions up to a scalar are $(u-a)^j(u-b)^{5-j}$ for $j=1,2$. Multiply the coefficient vector by a basis of the left kernel of the line restriction matrix. The common zeros of these three equations with $a\ne b$ are found by adjoining an inverse of $a-b$. In the chart with a root at infinity the equations are univariate, and pure fifth powers are included on both charts. The companion checker verifies the finite supports by rational Gr\"obner bases and exact substitutions. Distinct supports here count distinct weighted divisors, with each divisor defining one line.

We can now take two of the lines just found, or append a second line with three distinct intersection points sharing exactly one with the first. For this second line enumerate at each cusp the three possible orders of contact, namely zero, the branch multiplicity, or the tangent-line contact of the cusp. The first two derivative orders at which the parametrization jet matrix attains ranks two and three give the multiplicity and tangent contact, respectively. The cusp types also follow from the classified multiplicity sequences. On the remaining smooth sites use all partitions of the unused intersection number. A shared site must have total multiplicity at most four. At most one of the two lines can be tangent to the quintic branch there. At this step we allow every contact list satisfying the tests, even when the second line has yet to be realized.

For completeness, the local resolution used in this enumeration is specified as follows. For an $A_{2j}$ cusp record $j$ successive double centers, then two simple centers. The first $j+1$ lie on a free chain, and the last is proximate to centers $j$ and $j+1$ (indices start at one). The multiplicities at an $E_6$ cusp are $(3,1,1,1)$ and the proximity lists after the first center are $(1),(1,2),(1,3)$. For an $E_8$ cusp they are $(3,2,1,1)$ with lists $(1),(1,2),(2,3)$. These follow by blowing up the respective branch types $(2,2j+1)$, $(3,4)$ and $(3,5)$. At a smooth site use the free chain of length the largest contact. A line with contact $i$ follows the marked branch until its contact is exhausted, subtracting the current branch multiplicity at each common center. If their crossing lies off $C$, also resolve the lines' crossing. These lists separate all strict transforms. Permuting sites with the same local cusp type, tangent contact and two line orders gives isomorphic labelled resolution data.

For each resulting list use the connected-graph and cycle tests of Section~\ref{m06:sec:mixed-elliptic} to enumerate the original omitted vertices. Apply the meridian rank tests of Proposition~\ref{m06:prop:private-node}, then the quadratic transformations of Section~\ref{m06:sec:cubic-partitions}. A transformed total degree at most six, a septic whose components all have degree at most three, or a two-component septic is covered respectively by Theorem~\ref{m06:th:sextic}, \ref{m06:th:all-cubic-septics}, or \ref{m06:th:seven-two}. The table gives the counts in this order. Each row counts line divisors on its one fixed quintic representative. The middle two columns count contact lists up to the stated site relabelling and all their candidate original markings, before the meridian test.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Quintic & Line divisors & Lists & Markings & Rank fails & Quadratic & Left\\\midrule
$C_2$    & 1 & 5  & 10 & 8  & 2  & 0\\
$C_{3A}$ & 3 & 4  & 8  & 5  & 3  & 0\\
$C_{3B}$ & 3 & 9  & 30 & 19 & 11 & 0\\
$C_4$    & 4 & 17 & 49 & 36 & 11 & 2\\
$C_5$    & 2 & 16 & 48 & 40 & 8  & 0\\
$C_6$    & 4 & 26 & 71 & 59 & 12 & 0\\
$C_7$    & 3 & 9  & 26 & 22 & 4  & 0\\
$C_8$    & 1 & 10 & 24 & 20 & 4  & 0\\\midrule
Total    & 21 & 96 & 266 & 209 & 55 & 2\\\bottomrule
\end{tabular}
\end{center}

In both outstanding lists the first line on $C_4$ cuts out $2[1]+3[\infty]$ and the second passes simply through $[1]$. The residual four intersections must have multiplicities $(3,1)$ or $(2,2)$. In the stated parametrization the first line is $Y-2X=0$. The other members of the pencil through the image of $[1]$ are $Z-3X+k(Y-2X)=0$ for $k\in\CC$. Removing the factor $u-1$ and multiplying by two gives
\[
 F_k(u)=2u^4+3u^3+3u^2+3u-3+2k(u-1).
\]
Its discriminant in $u$ is
\[
 -32(2k+3)(27k^3+841k^2+2109k+1413).
\]
This polynomial is squarefree over $\QQ$. Either prescribed root pattern gives $\deg\gcd(F_k,F'_k)\ge2$, so the Sylvester matrix has corank at least two. All its cofactors vanish, forcing the derivative in $k$ of its determinant to vanish as well. The leading coefficient of $F_k$ is the constant two, hence the discriminant would have a multiple zero. This excludes both lists.
\end{proof}

\subsection{Integral homology planes with boundary of total degree at most seven}
\label{m06:sec:complete-septics}

\begin{theorem}\label{m06:th:complete-septics}
Let $S$ be a smooth complex integral homology plane. Suppose that some log smooth completion admits a birational morphism to $\PP^2$ under which the reduced one-dimensional image of the boundary has total degree at most seven. For every log smooth completion $(X,D)$ of $S$ and every integer $m\ge1$ one has
\[
                     H^0(X,\cO_X(m(2K_X+D)))=0.
\]
\end{theorem}

Theorem~\ref{m06:th:sextic} gives the assertion through degree six.
A single irreducible septic yields the meridian presentation $(7)$ and is incompatible with integral homology. Theorems~\ref{m06:th:all-cubic-septics} and~\ref{m06:th:seven-two} cover all partitions of maximal degree at most three and all two-component septics. We prove the remaining partitions in the order $(4,1,1,1)$, $(5,1,1)$, $(4,2,1)$. In each there is one component $C$ of degree $d\ge4$. Its normalization is $\PP^1$, since its strict transform is a boundary component. The other components, denoted $B_j$, are smooth. A possible nonzero section gives log general type and pushes down to a plane divisor $P$ of degree $m$, as in Section~\ref{m06:sec:sextic-line}. Under this assumption the full plane multiplicity at any proper point is at most four by \eqref{m06:eq:septic-valuation}. Propositions~\ref{m06:prop:quadruple-quintic} and~\ref{m06:prop:cuspidal-quintic-lines} allow us to require a multibranch quintic of multiplicity at most three in the second partition. An irreducible quartic has multiplicity at most three.

\subsubsection{Residue equations from prescribed intersections}
We first give the algebraic obstruction used to decide whether a list of contacts can occur. The degree in this construction is arbitrary. Write $z_i$ for the marked parameters on the normalization of $C$. They include all branches at singular points and all intersections with the auxiliary curves under consideration. Write $p(i)$ for the plane image, $\gamma_i$ for the branch, $\delta_i$ for its individual delta invariant, and put
\[
 c_i=2\delta_i+\sum_{j\ne i,\ p(j)=p(i)}I(\gamma_i,\gamma_j),\qquad
 e_j=\deg B_j,\qquad h_{ij}=I(\gamma_i,B_j).
\]
The last intersection is zero if $p(i)\notin B_j$. The conductor divisor is $\Delta=\sum c_i[z_i]$ and $\deg\Delta=(d-1)(d-2)$. The formula for its individual coefficients follows from the branch conductor formula \cite[Theorem 17.12]{KunzPlane}, together with the conductor degree $2\delta_i$ of a plane branch. Let $\ell_i$ be a binary linear form with root $z_i$.

\begin{proposition}\label{m06:prop:adjunction-residues}
Fix a proper point $p$ and integers $w_j$ such that $\sum e_jw_j=d-3$. Assume that $w_j\ge0$ whenever $p\in B_j$. Set $b_i=\sum_j w_j h_{ij}-c_i$. In an affine parameter $u$ with the usual choice $\ell_i=u-z_i$ at finite roots, the differential
\[
          \eta=\prod_{z_i\ne\infty}(u-z_i)^{b_i}\,du
\]
satisfies $\sum_{p(i)=p}\operatorname{Res}_{z_i}\eta=0$. The exponent at infinity is included in $\sum_i b_i=-2$, assigning exponent zero if infinity is unmarked.
\end{proposition}
\begin{proof}
Adjunction identifies $\omega_C$ with $\cO_C(d-3)$. For the normalization $\nu$, the natural rational pullback identifies $\nu^*\omega_C$ with $\omega_{\PP^1}(\Delta)$. Locally this is the conductor formula for a generator of the dualizing module. Equivalently, in an affine plane chart with a transverse coordinate $x$ and reduced equation $F(x,y)$, the generator $dx/F_y$ has order $-c_i$ on branch $i$. These are the standard adjunction and conductor formulas for plane curves \cite{KunzPlane,GattoRicolfi}. After fixing the plane parametrization, the identification with binary forms on $\PP^1$ is unique up to one constant. In the affine chart, the homogeneous section with all its zeros at infinity is represented by $du/\prod_{z_i\ne\infty}(u-z_i)^{c_i}$. The equality of degrees verifies this also in the reciprocal chart. The restriction of an equation of $B_j$ is a nonzero scalar times $\prod_i\ell_i^{h_{ij}}$. Their weighted product is regular as a section of $\omega_C$ at $p$, since every denominator is a unit in a local trivialization there. Rosenlicht's description of regular differentials gives zero for the sum of residues on the branches over $p$ \cite[Section 4]{GattoRicolfi}. The common nonzero scalar cancels.
\end{proof}

There are also equations from regular functions. If $B_j$ and $B_k$ miss $p$, then $B_j^{e_k}/B_k^{e_j}$ has equal values on all branches over $p$. On a branch of multiplicity $v$, its positive Taylor coefficients of orders less than $v$ vanish. Both its values and its jets are computable from the intersection divisors.

Extra lines give further equations without finding their plane coordinates. For the joining line of two distinct proper points, each branch there contributes at least its multiplicity. For the tangent of a prescribed group of branches, use the tangent lower bounds below in that group and the multiplicity on each remaining branch at that point. Let $K$ be the binary product supplied by these lower bounds. If $\deg K=d$, the line restricts to $K$ up to scalar, so it can be used as another auxiliary line in Proposition~\ref{m06:prop:adjunction-residues}. If $\deg K=d-1$, its restriction is $K(As+Bt)$ in homogeneous parameters $[s:t]$, with $(A,B)\ne(0,0)$. Use this line once in the numerator, together with the original auxiliaries of total weighted degree $d-4$. Each residue sum is a homogeneous linear equation in $A,B$. All two-row minors of the coefficient matrix must vanish. These tests use only necessary conditions for the plane image.

\subsubsection{Enumeration of the branch contacts}
At each proper site record the individual branches of $C$ and the subset of the smooth auxiliaries passing through it. At most one branch can be singular, since the multiplicity of $C$ is at most three. A double branch has type $A_{2j}$ for $1\le j\le(d-1)(d-2)/2$. For a triple branch the tangent contact is four or five by B\'ezout, giving $E_6$ or $E_8$, respectively. Degree four permits only the former. A multibranch point of $C$ lies on an auxiliary by Proposition~\ref{m06:prop:private-node}.

Use the free and satellite centers of each cusp listed in the proof of Proposition~\ref{m06:prop:cuspidal-quintic-lines}. For two smooth germs record their intersection as the number of common free centers. For a smooth germ and a cusp record the number $h$ of common centers on the initial free chain of the cusp. Their intersection is the sum of the cusp multiplicities at these $h$ centers. Indeed a smooth plane germ passes once through each of its own centers, and it cannot follow a satellite center. The free chain has length $j+1$ for $A_{2j}$ and two for $E_6,E_8$. Between every three distinct germs the minimum of the three common-chain lengths occurs at least twice. These rules include every actual germ, since common prefixes of blowup paths have exactly this property. Branches of $C$ that are smooth are interchangeable as labels at a single site.

For explicit enumeration, choose zero to three smooth branches of $C$, one optional cusp and a subset of auxiliary labels, subject to both multiplicity bounds. Record every shared site and every singular site of $C$. For two smooth branches of $C$ the contact is at most the total delta budget. For smooth branches of different components it is at most their product of degrees. The contact with a cusp uses the free-chain bound just described. Charge $\delta_i$ for each individual singular branch and $I(\gamma_i,\gamma_j)$ for each pair of branches of $C$ over the same point. Charge intersections between different components to their pairwise B\'ezout budgets. Take multisets of sites exhausting every budget, with
\[
       \sum_p\delta_p(C)=(d-1)(d-2)/2,\qquad
       \sum_p I_p(B_i,B_j)=d_i d_j
\]
in the notation including $B_0=C$. The program fills the intersections between auxiliaries first, then those with $C$ for each auxiliary separately, and finally the private singularities of $C$. It identifies permutations of equal-degree auxiliary labels.

We include a few details of the graph bounds used during enumeration. Write $n$ for the number of plane components and $r_p$ for the total number of analytic ends at a site. Put $\beta=1-n+\sum_p(r_p-1)$. Lemma~\ref{m06:lem:uncut-sites} allows at most $n$ common proper points for a pair of components and at most $n-1$ distinct multibranch points of $C$. Prune the local trees to the paths joining their strict ends. Deleting a vertex of valence $v$ destroys at most $v-1$ cycles. In a tree with $r\ge2$ ends, the sum of the positive excesses $v-2$ is $r-2$. Consequently
\[
 n-1\le\beta\le n-1+
 \text{the sum of the largest at most $n-1$ numbers $(r_p-2)_+$.}
\]
For the lower bound, each omitted vertex must meet the connected retained tree in at least two directions. Adding these vertices and their incident edges restores at least one cycle per omission. This also follows directly from \eqref{m06:eq:mixed-connected}--\eqref{m06:eq:mixed-budget}.

Partition each site's germs into common-prefix groups at each successive depth and append the satellite tail of its cusp. If several ends of the same global curve meet one exceptional at different points, blow up each such point once more. This produces an ordinary dual graph and preserves the open surface because the centers lie on its boundary. For every enumerated list the verifier checks the genus and all pair budgets a second time from the strict multiplicities at these individual centers.

\subsubsection{Degree and marking tests}
For any subarrangement of degree six or seven with simple singularities, its total Milnor number is at most $19$ or $28$, respectively \cite{DimcaPokora}. It is computed as $(d'-1)(d'-2)+2(n'-1)-\sum(r'_p-1)$ on a subarrangement with degree $d'$, $n'$ rational components and $r'_p$ ends at each of its sites. In the multiplicity-three test, three smooth branches with a transverse branch have type $D$. A double cusp and a transverse smooth germ also have type $D$, and an ordinary cusp together with its smooth tangent germ has type $E_7$. These assertions follow by straightening the transverse germ and taking the usual local equations. The single triple branches above are simple. The test uses this bound only for subarrangements all of whose singularities have been recognized as simple.

For a branch of multiplicity $v$, let $t$ denote its tangent-line contact. A smooth branch has $t\ge2$, a double cusp $A_{2j}$ has $t\ge\min(4,2j+1)$, and the triple cusps have $t=4,5$. If the tangent is an auxiliary line its contact is specified. If a tangent auxiliary conic has contact $h>v$, the line tangent to that conic has contact at least $\min(h,2v)$, with equality when $h\ne2v$. In local coordinates the conic differs from its tangent by a term of order two in a transverse parameter, which proves the assertion. Test B\'ezout with each tangent line, including the other branches of $C$ at that point.

For $1\le k<d$, the plane forms of degree $k$ restrict to a linear series of dimension $r=\binom{k+2}{2}-1$ and degree $kd$ on the normalization. In a local affine frame their monomials have orders $av+bt$ for $a+b\le k$. Use lower bounds for $t$, sort the orders and round each upward to the next available order strictly larger than its predecessor. The four value semigroups used in this rounding are $\mathbb N_0$, $\langle2,2j+1\rangle$, $\langle3,4\rangle$, $\langle3,5\rangle$, respectively. This gives lower bounds $a_0,\ldots,a_r$ for the vanishing sequence, since all monomials above any given order span a subspace of at least their number. The forms are independent for $k<d$. Necessarily $a_r\le kd$ and the sum of $\sum_{i=0}^r(a_i-i)$ over the marked branches is at most $(r+1)(kd-r)$ by the degree of the Wronskian on $\PP^1$.

The dual curve has degree $2d-2-\sum(v-1)$. This follows by differentiating the parametrization and removing the common factors of the derivative minors. Its branch at the marked tangent has multiplicity $t-v$, by taking the slope and intercept as dual coordinates. For each group of branches with a common known tangent, charge the binomial coefficient $\binom{\sum(t-v)}2$ to the genus budget of the dual. If two unrecognized directions in different groups coincide, this charge is still a lower bound. Finally use projection from every marked proper site of multiplicity $M$ on $C$, setting $M=0$ off $C$. At branches over the center the ramification contribution is $t-v-1$. At any other branch it is at least $v-1$ and equals $h-1$ if the ray is a marked line with contact $h$. The sum is at most $2(d-M)-2$.

For every contact list passing these tests, enumerate the original omitted vertices by \eqref{m06:eq:mixed-connected}--\eqref{m06:eq:mixed-budget}. Their meridian rows together with the degree row must extend to a unimodular square matrix, so the gcd of the maximal minors must be one. If two distinct proper centers in \eqref{m06:eq:septic-valuation} force multiplicity $m$ on $P$, then $P$ is $m$ times their joining line. When that line is a known boundary line, its valuations are specified at every center. Next try the quadratic plane transformations of Section~\ref{m06:sec:cubic-partitions}, using the earlier partitions in the order stated above. For the remaining markings test every possible cut by the corner determinants of that same section. One marking in $(4,1,1,1)$ is excluded by an integral nef divisor as in Section~\ref{m06:sec:cubic-partitions}. The source includes its nonnegative integer coefficients and checks all its intersections.

\subsubsection{Finite elimination on the normalization}
The first table counts contact lists before the projective tests and original markings after those tests. The geometric column counts lists excluded by the degree, singularity, dual or ramification tests. Each subsequent exclusion column counts markings at the indicated stage. All counts identify permutations of equal-degree auxiliary components.
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Partition& Lists & Geometric & Markings & Meridian & Line & Quadratic & Cuts & Nef\\
\midrule
$(4,1,1,1)$&2921&1403&3840&2229&1001&512&22&1\\
$(5,1,1)$&4025&1546&3205&2393&203&545&10&0\\
$(4,2,1)$&2554&679&2662&1812&215&613&5&0\\
\bottomrule
\end{tabular}
\end{center}
All markings on a fixed contact list impose the same restriction equations on $C$. The second table groups the surviving markings accordingly. The last column is treated explicitly below.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Partition & Remaining markings & Distinct lists & Residue and jet exclusions & Explicit cases\\
\midrule
$(4,1,1,1)$&75&49&49&0\\
$(5,1,1)$&54&44&43&1\\
$(4,2,1)$&17&14&9&5\\
\bottomrule
\end{tabular}
\end{center}

Fix three distinct marked parameters at $\infty,0,1$. For each remaining list there are at least three marked parameters. Work over $\QQ$ in the other parameters, inverting their pairwise differences and their differences from $0,1$. At a finite parameter $z_i$ with $b_i<0$, the residue in Proposition~\ref{m06:prop:adjunction-residues} is the coefficient of $v^{-1-b_i}$ in
\[
             \prod_{j\ne i,\ z_j\ne\infty}(z_i-z_j+v)^{b_j}.
\]
At infinity it is the negative of the coefficient of $v^{-1-b_\infty}$ in $\prod_{z_j\ne\infty}(1-z_jv)^{b_j}$. A nonnegative $b_i$ contributes zero. Truncated binomial expansions suffice. Taylor coefficients for the function tests are computed by the same expansion without the differential. The first residue tests use $|w_j|\le3$ and pole order at most eleven. For each additional fixed line or line with one unknown root, use auxiliary weights of absolute value at most two and pole order at most ten. For a line with an unknown root, clear the same denominator in both entries of each row before forming the minors. These bounds select necessary equations, so their use requires no sufficiency assertion.

At each step divide only by nonzero constants and products of differences of distinct marked parameters. Compute a Gr\"obner basis over $\QQ$. A constant in the ideal, or a difference in the ideal that is invertible on the configuration space, excludes a list. In the final saturation test adjoin an indeterminate $w$ and the equation $w\prod (z_i-z_j)-1=0$, where the product ranges over all finite pairs. The input generator, changes of coordinates, and eliminations for the two tables are in \texttt{checks/septic\_remaining}. As controls, the program also tests realizable restrictions for each partition. With affine parameter $u$, the three parametrizations are
\[
 [u^2:u^2(u-1)^2:(u-1)^2],\qquad
 [1:u^2:u^5-u^3],\qquad [1:u^3:u^4].
\]
For the first use the three coordinate lines, for the second use $X=0$ and $Z=0$, and for the third use $XZ-Y^2=0$ and $X=0$. Homogenize each parametrization to its indicated degree. The marked contacts exhaust the genus and degree budgets, and all the tested residue and secant equations vanish at the indicated distinct parameters.

\subsubsection{The quintic with two lines}
The remaining quintic has two smooth branches with intersection four at a point $r$ and an $A_4$ cusp at another point. The line $L_2$ meets each branch at $r$ to order two. At a smooth point $p$ the orders with $L_1,L_2$ are four and one. A further smooth point $q$ accounts for the remaining intersection with $L_1$. Take the parameters over $r$ to be $\infty,0$, the cusp to be $1$, and those of $p,q$ to be $x,y$. Up to scalars the restrictions of $L_1,L_2$, represented in the degree-five binary system, are
\[
             X=(u-x)^4(u-y),\qquad Y=u^2(u-x).
\]
Both forms are nonzero at the cusp. Since $Y/X$ has zero first derivative there,
\[
       2-\frac{3}{1-x}-\frac{1}{1-y}=0,\qquad
       x=\frac{2-y}{2y-1}.
\]
The value $y=1/2$ is incompatible with the first equality. The conductor vector in the order $\infty,0,1,x,y$ is $(4,4,4,0,0)$. Use the section $XY$ of $\omega_C\simeq\cO_C(2)$. By Proposition~\ref{m06:prop:adjunction-residues}, the residue at the single cusp branch is zero. Its expression is
\[
 \frac1{3!}\left.\frac{d^3}{du^3}\frac{(u-x)^5(u-y)}{u^2}\right|_{u=1}
    =-\frac{18(y-1)^3(y+1)(y^2-7y+1)}{(2y-1)^5}.
\]
Here $y=1$ is excluded, and $y=-1$ would give $x=y$. Consequently
\begin{equation}\label{m06:eq:last-septic-parameters}
                 y^2-7y+1=0,\qquad x=(y-8)/3 .
\end{equation}
The second equality follows by substituting the first into the expression for $x$.

The line joining $r$ and the cusp has restriction $T=(au+b)u(u-1)^2$. The common tangent at $r$ is $L_2$ and misses the cusp, so this joining line is transverse to both branches at $r$. Consequently $a,b\ne0$, and we can set $a=1$. The chart $X\ne0$ contains $r$ and the cusp. Set $F=Y/X$ and $G=T/X$. At the cusp all regular functions have zero first derivative. If their order-two and order-three coefficient vectors were independent, a linear combination after subtraction of constants would have order three. This order is absent from the value semigroup $\langle2,5\rangle$. Thus $F_2G_3-F_3G_2=0$ there. At $r$, $G$ is a local parameter on both branches. Contact four implies that the quadratic coefficients of $F$ as a function of $G$ agree, so
\[
 (F_2)_0(G_1)_\infty^2-(F_2)_\infty(G_1)_0^2=0 .
\]
Here subscripts denote Taylor coefficients in $u$, $u-1$ or $1/u$ as appropriate. Substitute $x=(y-8)/3$ and reduce the two left hand sides modulo $y^2-7y+1$. Multiplying the first by $-46875$ and the second by $-3$ gives the necessary equalities
\[
        3ay-(y+1)b=0,\qquad (y+1)a^2+(21y-3)b^2=0.
\]
To check these expansions one can divide the Taylor polynomials for $Y,T$ by the Taylor polynomial for $X$ through the indicated orders. Setting $a=1$ and using the first equality gives $(y+1)^3+9y^2(21y-3)=0$. Its remainder modulo the quadratic is $45(199y-29)$. Yet $199^2((29/199)^2-7(29/199)+1)=45$. This excludes the last quintic.

\subsubsection{The five quartics with a conic and a line}
Write $Q$ for the conic and $L$ for the line. In the first case, $C$ has an ordinary cusp and a smooth branch at the same proper point $p$, with different tangents. There $Q$ meets them to orders three and one. Its other contact with $C$ is of order four at a smooth point. The line $L$ meets $C$ to order four at another smooth point and is tangent to $Q$ off $C$. Give the cusp parameter $\infty$, the other branch at $p$ parameter zero, the remaining $Q$ contact parameter one, and the $L$ contact parameter $x$. The pencil of lines through $p$ cuts a fixed divisor $2[\infty]+[0]$ and a base-point-free pencil of degree one, which is complete. Choose coordinates
\[
                       X=u,\qquad Y=u^2,\qquad Z=(u-x)^4
\]
in the binary quartic system, with $Z=0$ representing $L$. At the cusp the local orders of $X/Z,Y/Z$ are three and two. The equation of $Q$ therefore has the form $XZ+A X^2+BXY+C'Y^2=0$. Indeed $Q$ passes through $p$, its $YZ$ coefficient vanishes by the cusp contact, and its $XZ$ coefficient is nonzero by smoothness. Its restriction is monic in $u$ of degree five, hence equals $u(u-1)^4$. Comparison gives
\[
 x^4=1,\qquad A=4(x^3-1),\quad B=6(1-x^2),\quad C'=4(x-1).
\]
Tangency to $Z=0$ requires $B^2-4AC'=0$. Its values at the admissible roots $x=-1,i,-i$ are $-256,16,16$.

In the next three cases the quartic has an $E_6$ cusp at infinity. The line $L$ there is transverse to the tangent, with contact three, and meets $C$ once more at $u=x$. The conic misses the cusp, is tangent to $L$ at the smooth point over $x$, and has intersection divisor $(7-k)[0]+k[1]+[x]$ on $C$, for $k=1,2,3$. The cusp tangent cuts $4[\infty]$. Take this line as the line at infinity. Lines through the cusp have restrictions spanned by $1,u$ after affine trivialization of the binary quartics. Their ratio gives the affine coordinate $u$ on the normalization. The curve therefore has affine parametrization $(u,V(u))$ with $V$ quartic, and $L$ is $u=x$. Since $Q$ misses the common point at infinity of the vertical lines, its coefficient of the square of the vertical coordinate is nonzero. Completing the square gives an equation $(z+au+b)^2-W_2(u)=0$, with $\deg W_2\le2$. Tangency to $u=x$ at the marked point implies $V(x)+ax+b=0$. Dividing $V+au+b$ by its leading coefficient gives a monic quartic $F$ such that
\[
 F(x)=0,\qquad \deg(P-F^2)\le2,\qquad P=u^{7-k}(u-1)^k(u-x).
\]
Starting from $F=u^4$, successively add $\tfrac12[u^{j+4}](P-F^2)u^j$ for $j=3,2,1,0$. This uniquely matches coefficients down to order four. In $\QQ[x]$ the monic gcd of $F(x)$ and $[u^3](P-F^2)$, for the three values of $k$ in order, is
\[
                          x-1,\qquad x^3,\qquad (x-1)^2.
\]
Distinctness excludes each possibility.

In the last case $C$ has an $A_6$ cusp at $\infty$ and $L$ cuts $4[0]$. The conic cuts $2[0]+3[1]+3[x]$ and is tangent to $L$ at zero. The cusp tangent cuts $4[\infty]$ by the tangent bound and B\'ezout. Thus two coordinate sections can be chosen as $1,u^4$. After subtracting multiples of these two, a third coordinate has degree at most two, since a cubic term would give a linear term on the branch at infinity. Its degree is two by multiplicity two. Scale it to $Z=u^2+\lambda u$, where $\lambda\ne0$ by birationality. With $u^4$ defining $L$, the tangent condition forces the conic's restriction, up to nonzero scalar, to have the form
\[
                  Z^2+u^4(A+BZ+C'u^4).
\]
Its $Z^2$ coefficient is nonzero since the conic is irreducible. Comparing with a nonzero multiple of $u^2(u-1)^3(u-x)^3$, the $u^7$ coefficient gives $x=-1$. The $u^3$ coefficient then gives $2\lambda=0$, a contradiction. This excludes the five quartic lists and finishes the proof of Theorem~\ref{m06:th:complete-septics}.\hfill$\square$

\subsubsection{A three-point bound in higher degree}
\begin{corollary}\label{m06:cor:three-point-degree}
Suppose a smooth integral homology plane admits a nonzero section of $m(2K_X+D)$ for some $m\ge1$. Let $B$ be the reduced boundary of any plane model, of total degree $d$. Then $d\ge8$. For any three distinct proper points $p_1,p_2,p_3$ on $B$,
\[
          \operatorname{mult}_{p_1}B+\operatorname{mult}_{p_2}B+
          \operatorname{mult}_{p_3}B\le 2d-5.
\]
In particular an octic model has at most two proper points of multiplicity at least four.
\end{corollary}
\begin{proof}
The first assertion is Theorem~\ref{m06:th:complete-septics}. Let $s$ be the sum of the three multiplicities. If the points are collinear, their line meets $B$ with total intersection degree $d$ unless it is a component. In the latter case its removal gives intersection degree $d-1$ and the three residual multiplicities sum to $s-3$. Thus $s\le d+2\le2d-5$ in either case.

For three noncollinear points, resolve the standard quadratic transformation based there. The given completion can be refined along the boundary to dominate their blowup, since each center lies on $B$. On the target plane the images of the original components have total degree $2d-s$. This follows by intersecting each strict transform with the net of conics through the three points and includes a contracted joining line with degree zero. Only the first exceptional at each center can give an additional boundary line. Write $r\le3$ for the number of these three prime divisors that are retained on the common refinement. The resulting plane model therefore has reduced boundary degree $2d-s+r$, which is at least eight by Theorem~\ref{m06:th:complete-septics}. Thus $s\le2d+r-8\le2d-5$. For $d=8$ the bound is eleven.
\end{proof}

\subsection{Primitive pencils without a bound on the plane degree}
\label{m06:sec:polar-pencils}

Theorem~\ref{m06:th:pencil-exact} attaches a primitive regular function to any putative nonzero half-adjoint section on a smooth integral homology plane $S$. We study all such functions at once. Resolve $h:S\to\A^1$ on a smooth projective rational surface $f:X\to\PP^1$ with SNC boundary $D$. The general complete fiber has genus $g>0$. Fix the two-form $\omega$ trivializing $K_S$. In this section a pencil \emph{contributes} if $P(h)\omega^{\otimes 2m}$ gives a nonzero section of $m(2K_X+D)$ for some polynomial $P$ and $m\ge1$. Sections on the same surface can induce different pencils.

\subsubsection{The pole orders of a differential in any fiber genus}
Write $F_t=\sum_C l_C C$ for the scheme fiber, $a_C=\operatorname{ord}_C\omega$ and $b_C=\mathbf1_{C\subset D}$. Assume $\omega$ has no horizontal pole, as is necessary by Theorem~\ref{m06:th:pencil-exact}. Put
\[
 k_t=\min_{C\subset F_t}\left\lfloor\frac{a_C}{l_C}\right\rfloor,\qquad
 \lambda_t=\min_{C\subset F_t}\frac{a_C+b_C/2}{l_C},\qquad
 \epsilon_t=\lambda_t-k_t .
\]
Only finitely many of these numbers are nonzero. In particular $k_t$ is defined on the compact fiber and includes every component meeting $S$. Let $J$ be the set of $t$ for which $\epsilon_t>0$.

\begin{theorem}\label{m06:th:hodge-polar-cycles}
There is a morphism $\phi_\omega:\PP^1\to\PP^{g-1}$, defined up to a constant projective change of coordinates, of degree $\delta=\deg\phi_\omega^*\cO(1)$, such that $-\sum k_t=1+\delta$. The pencil contributes if and only if
\[
                       \sum_t\epsilon_t\ \ge\ 1+\delta .
\]
Every $0\le\epsilon_t<1$. Consequently a contributing pencil has $|J|\ge 2+\delta$.

For every $t\in J$ the boundary contains a nonreduced effective cycle in $F_t$ with nonzero $H^1$ of its structure sheaf. The same holds at infinity and at every finite $t$ with $k_t<0$, even when $\epsilon_t=0$. None of these fibers has a reduced nodal fiber on a smooth relatively minimal model. Writing $M_t^D=\max_{C\subset D\cap F_t} l_C$ over vertical boundary components, one has, for $t\in J$,
\[
 M_t^D\ge2,\qquad
           \epsilon_t\le1-\frac{3}{2M_t^D}.
\]
Thus a fibration of positive genus with at most one nonsemistable fiber on its relatively minimal smooth model contributes no section.
\end{theorem}
\begin{proof}
On $X$ the classes $F_t$ are linearly equivalent to $F$. The exact sequence
\[
 0\longrightarrow\omega_X\longrightarrow\omega_X(F)
 \longrightarrow\omega_{F_t}\longrightarrow0
\]
uses the identification of the twist with $\omega_X(F_t)$ and adjunction. Both $H^0(X,\omega_X)$ and $H^1(X,\omega_X)$ vanish by rationality. A basis of $H^0(X,\omega_X(F))$ therefore restricts to a basis of $H^0(F_t,\omega_{F_t})$ at every $t$, after choosing a base trivialization. Its dimension is $g$ by a smooth fiber. The fibration is flat over the smooth curve. Cohomology and base change, or evaluation of this basis on every fiber, gives
\[
               f_*\omega_X(F)\simeq\cO_{\PP^1}^{\,g},\qquad
               f_*\omega_X\simeq\cO_{\PP^1}(-1)^{\,g}.
\]
Over the generic point $\omega$ belongs to the resulting $g$-dimensional space since it has no horizontal poles. Its projective direction extends uniquely to the morphism $\phi_\omega$ from the smooth complete base. The saturated line of this direction in $f_*\omega_X$ is $\cO(-1)\otimes\phi_\omega^*\cO(-1)$. In a local base coordinate $u$ at $t$, $k_t$ is precisely the order of the vector $\omega$ in this saturated line. Indeed $u^{-k}\omega$ is regular near the fiber exactly when its order along each prime divisor is nonnegative. The sum of the orders of a rational section of the line is its degree. This gives $\sum k_t=-1-\delta$.

Theorem~\ref{m06:th:pencil-exact} says exactly that $\sum\lambda_t\ge0$. We have $\lambda_t\ge k_t$. On a component attaining the minimum floor the integer $a_C-k_t l_C$ is at most $l_C-1$, so $\epsilon_t<1$. At every finite $t$ some component meets $S$ and has $a_C=b_C=0$. Hence $k_t\le0$, and $k_t=0$ forces $\epsilon_t=0$. At infinity all $b_C=1$, hence $\epsilon_\infty>0$. These facts give the equivalence and the cardinality bound. In particular at least $1+\delta$ finite fibers have positive correction.

For the cycle assertion, work at infinity or at a finite $t$ with $k_t<0$. The two-form $\alpha=u^{-k_t}\omega$ is regular near $F_t$. Divide by the base trivialization to identify its restriction with a section of $\omega_{F_t}$. This section is nonzero by maximality of $k_t$. Set $v_C=\operatorname{ord}_C\alpha$ and
\[
                         Z=\sum_{C\subset F_t}\max(0,l_C-v_C)C .
\]
At a finite fiber the components meeting $S$ have $v_C=-k_tl_C\ge l_C$. The fiber at infinity is entirely in $D$. Thus $Z$ is supported on $D$ in both cases. The section vanishes along $F_t-Z$. For effective Cartier subcycles on a smooth surface there is an exact sequence
\[
 0\longrightarrow\omega_Z\longrightarrow \omega_{F_t}
       \longrightarrow\omega_{F_t}|_{F_t-Z}\longrightarrow0 ,
\]
obtained by tensoring the ideal of $F_t-Z$ in $F_t$ with $\omega_{F_t}$. The nonzero section comes from $H^0(Z,\omega_Z)$, hence $H^1(Z,\cO_Z)\ne0$ by duality. Every reduced subcurve of the rational tree $D$ has vanishing $H^1(\cO)$. Some $C$ therefore has $l_C-v_C\ge2$. Since it is in $D$, $\epsilon_t\le(v_C+1/2)/l_C\le1-3/(2l_C)$, proving the bound.

There is a further bound at a finite pole. If $k_t=-j<0$ and $P_t=\sum_{C\subset F_t}(-a_C)_+C$ is the pole cycle on that fiber, then
\[
                        h^1(P_t,\cO_{P_t})\ge j .
\]
Indeed $P_t=\sum(jl_C-v_C)_+C$. The $j$ forms $\alpha,u\alpha,\ldots,u^{j-1}\alpha$ restrict to sections of $\omega_{jF_t}$ in a base trivialization and vanish on $jF_t-P_t$. They are linearly independent there as sections on $jF_t$: on a component with $v_C<l_C$ the first nonzero term of a linear combination has order strictly less than $jl_C$. The same ideal sequence and duality place these $j$ independent sections in $H^0(P_t,\omega_{P_t})$.

For the statement on relative minimal models, let $\nu:X\to Y$ contract vertical $(-1)$-curves. Regularity of $u^{-k}\omega$ near a fiber on $Y$ is equivalent to its regularity near its inverse image on $X$. Regular forms pull back, and forms regular away from finitely many smooth points extend across them. Thus the same $k_t$ applies on $Y$ and $\operatorname{div}_X\alpha\ge K_{X/Y}$ near $F_t$. If $F_t^Y$ is reduced nodal, every coefficient of $\nu^*F_t^Y-K_{X/Y}$ is at most one. Indeed blowing up a smooth point of a reduced component creates coefficient zero and blowing up a node creates coefficient one. At later crossings the new coefficient is the sum of at most two existing coefficients minus one. The positive support stays nodal after each blowup. This also covers a node on an irreducible component. It would give $l_C-v_C\le1$ on $X$, contradicting the preceding paragraph.
\end{proof}

\subsubsection{A dichotomy for the entire section ring}
Let $W_m$ be the space of coefficients $u\in\cO(S)$ such that $u\omega^{\otimes2m}$ extends as a section of $m(2K_X+D)$. Products satisfy $W_mW_n\subseteq W_{m+n}$. Write $A_\omega=\CC[\bigcup_{m\ge1} W_m]\subseteq\cO(S)$, with the grading forgotten. This definition does not require finite generation.
\begin{proposition}\label{m06:prop:pencil-ring-alternative}
Suppose some $W_m$ is nonzero. If $\operatorname{trdeg}_{\CC} A_\omega=1$, there is one primitive regular $h:S\to\A^1$ with $W_m\subseteq\CC[h]$ for every $m$. Thus \eqref{m06:eq:pencil-dimension} gives the full dimension for every $m$.

If $\operatorname{trdeg}_{\CC} A_\omega=2$, some $W_N$ contains a primitive regular function $h$. This alternative always occurs when $\kappa(2K_X+D)=2$. For this witness the only positive corrections in Theorem~\ref{m06:th:hodge-polar-cycles} occur at $0,\infty$, and
\[
 k_0=-1,\qquad k_\infty=0,\qquad \delta=0,\qquad
 \frac1{M_0^D}+\frac1{M_\infty^D}\le\frac23 .
\]
Both distinguished fibers are nonsemistable on the relatively minimal smooth model. Other singular fibers may still occur.

More precisely, $2K_X+D$ is big if and only if at least one pencil has $\sum_t\epsilon_t>1+\delta$. In that case a primitive witness as above can be chosen with strict inequality and $\frac1{M_0^D}+\frac1{M_\infty^D}<2/3$. In the transcendence-degree-one case the Iitaka dimension is zero. If the Iitaka dimension is one, the Iitaka fibration has general fiber on $S$ isomorphic to a projective line minus four points.
\end{proposition}
\begin{proof}
Every nonzero coefficient in positive degree is nonconstant by Proposition~\ref{m06:prop:integral-section}, so the two transcendence degrees exhaust the possibilities. In the first case choose such a coefficient $u$. Its Stein factorization gives $u=P(h)$ with $P$ a polynomial and $h$ primitive, as in Theorem~\ref{m06:th:pencil-exact}. Every other coefficient is algebraic over $\CC(h)$. This field is relatively algebraically closed in $\CC(S)$ because $h$ has geometrically connected smooth general fiber. The coefficient is a rational function of $h$ with no finite pole since each finite fiber meets $S$. This proves the first case.

In the second case choose algebraically independent coefficients and raise them to suitable powers to obtain $u,v$ in the same $W_N$. The system spanned by $1,u,v$ on $S$ is base-point-free and its image has dimension two. By Bertini's irreducibility theorem a general member $au+bv=c$ is irreducible. More explicitly the bad lines lie in a proper closed subset after passing to a dense open in the dual plane. For a general direction $[a:b]$, a general $c$ therefore gives an irreducible member, so $h=au+bv\in W_N$ is primitive. If the Iitaka dimension is two, two algebraically independent rational functions given by equal-degree section ratios belong to the fraction field of $A_\omega$.

The section is now $h\omega^{\otimes2N}$. Its horizontal inequalities give horizontal regularity. On a finite fiber different from zero, $h$ is a unit so each $a_C\ge0$. Over infinity its negative valuation also forces $a_C\ge0$. On the zero fiber, $l_C+N(2a_C+b_C)\ge0$ implies $a_C\ge-l_C$. There must be a pole there, since $H^0(X,\omega_X)=0$. Thus $k_0=-1$ and all other finite $k_t=0$. Since $k_\infty\ge0$, the degree formula $k_0+k_\infty=-1-\delta$ forces $k_\infty=\delta=0$. The two corrections at $0,\infty$ must sum to at least one and each is strictly less than one. Applying both upper bounds in Theorem~\ref{m06:th:hodge-polar-cycles} gives the stated reciprocal inequality.

For the strict inequality, use $d_t,d_\infty$ from \eqref{m06:eq:pencil-cost}. Strictness is $d_\infty>\sum d_t$. At the finite set of finite fibers containing a vertical boundary component take a polynomial with orders $\lceil m d_t\rceil+1$ and no further zeros. For sufficiently large $m$ its total degree is at most $m d_\infty-1$. The section it defines has positive coefficient along every vertical boundary component and along every horizontal one, the latter coefficient being $m(2a_H+1)$. Hence $m(2K_X+D)-D$ is effective. The boundary $D$ is big since two algebraically independent regular functions on the affine surface $S$, together with one, belong to $H^0(X,nD)$ for some $n$. Thus $2K_X+D$ is big.

Conversely suppose $L=2K_X+D$ is big. For some $N$ the system $|NL-D|$ has two-dimensional image: one can take $NL-D-A$ effective for a very ample $A$ and use its translated system. Viewed in $W_N$, this gives two algebraically independent coefficients. As above choose a general combination $h$ of two of them with connected general fiber. The associated section vanishes along all of $D$. This persists on resolving $h$ by boundary blowups, by the positive exceptional coefficient $3-r$ in the half-adjoint blowup formula. On each boundary component over $0$ or $\infty$ the section inequality is now strict. It is also strict on every component over $0$ meeting $S$, since $h$ vanishes there; the entire infinity fiber is in the boundary. We obtain $\lambda_0>-1/(2N)$ and $\lambda_\infty>1/(2N)$, with all other $\lambda_t=0$. The reciprocal inequality is consequently strict. In the transcendence-degree-one alternative the single pencil cannot have strict inequality since bigness requires transcendence degree two. Equality in the dimension formula bounds every $W_m$ by one, giving Iitaka dimension zero.

Finally suppose the Iitaka dimension is one. Apply the surface log minimal model and abundance theorems to the klt pair $(X,D/2)$ \cite[Theorem 1.1]{FujinoLog}. On its minimal model $Y$ the semiample divisor $K_Y+(\pi_*D)/2$ defines a pencil. A general fiber $B$ avoids the finitely many singular points and contraction images, has square zero, and meets the horizontal components of $\pi_*D$ at distinct transverse points. Thus $0=2g(B)-2+\tfrac12(\pi_*D)\cdot B$. The genus-one alternative would give a complete general fiber inside the affine surface $S$. Hence $g(B)=0$ and there are exactly four punctures. This Iitaka fibration and the primitive positive-genus witness above have different general fibers.
\end{proof}

\subsubsection{Restriction of line bundles to a finite boundary block}
\begin{lemma}\label{m06:lem:cyclic-block}
Let $V=\bigcup_{i=1}^n V_i$ be a connected component of the reduced vertical boundary over a finite $t$. It attaches to exactly one horizontal boundary component $H$, at exactly one transverse point on $V_j$ for some $j$. Its negative intersection matrix $Q=(-V_i\cdot V_j)$ is positive definite and $\operatorname{coker}Q$ is cyclic of order $d=\det Q$, generated by the class of the $j$th coordinate vector $e_j$.

For every effective cycle $Z$ supported on $V$, the restrictions to $Z$ of all line bundles $L\in\Pic(X)$ satisfying $L\cdot V_i=0$ form a cyclic group. The same single generator works for all thickenings. It is the restriction of
\[
          \cO_X\left(dH+\sum_{i=1}^n (dQ^{-1}e_j)_i V_i\right).
\]
\end{lemma}
\begin{proof}
The entire fiber at infinity is connected and belongs to $D$. Each horizontal curve meets it and therefore their union with that fiber is connected. Any two attachments from $V$ to this union would give a cycle in the boundary tree, including two different intersections with the same horizontal curve. Connectedness of $D$ supplies at least one attachment. Every finite fiber meets $S$, so $V$ is a proper subset of a connected fiber's components. The fiber intersection lemma gives the definiteness of $Q$.

The classes of the components of $D$ are an integral basis of $\Pic(X)$ and its intersection form is unimodular. Pairing with the subset $V_1,\ldots,V_n$ is consequently onto $\ZZ^n$. Only $V_1,\ldots,V_n$ and $H$ contribute to those pairings. Its matrix in these columns is $[-Q\ \ e_j]$, so $\operatorname{coker}Q$ is generated by $e_j$ and has order $d$. The integer kernel is generated by $(dQ^{-1}e_j,d)$. Represent $L$ in the boundary basis. All boundary components outside these columns are disjoint from $V$ and their line bundles are trivial on $Z$. This proves the assertion including nonreduced cycles.
\end{proof}

\subsubsection{Specialization on an elliptic surface}
For a genus-one pencil let $f_Y:Y\to\PP^1$ be its relatively minimal model, with fibers $F_t^Y$. By Lemma~\ref{m06:lem:elliptic-model} this is a rational elliptic surface with section and $K_Y\sim-F_t^Y$. For a scheme fiber $F$ on $Y$ and $l\ge1$ define the subgroup
\[
 \Gamma_l(F)=\{L|_{lF}: L\in\Pic(Y),\
                     L\cdot A=0\text{ for every irreducible }A\subset F\}.
\]
The target here is the Picard group of the scheme $lF$, so restriction at $l=1$ still sees nonreduced components.

\begin{theorem}\label{m06:th:elliptic-period}
Suppose a genus-one pencil contributes. Its $j$-invariant is nonconstant. At every finite pole fiber of $\omega$ on $Y$, write $\operatorname{ord}_{F}\omega=-l$, meaning that its vertical divisor there is $-lF$, with $l\ge1$. The image $\Gamma_l(F)$ is infinite cyclic. In particular $\Gamma_1(F)$ is a nonzero cyclic subgroup of the additive group $\operatorname{Pic}^0(F)\simeq(\CC,+)$. These conclusions allow arbitrary degrees and arbitrary horizontal multisections.
\end{theorem}
\begin{proof}
Theorem~\ref{m06:th:elliptic-rank} and Proposition~\ref{m06:prop:elliptic-collision} give a finite polar fiber, additive Kodaira type at every such fiber, and Mordell--Weil rank $R\ge2$. On $Y$ the canonical form has a vertical divisor since a regular nonzero differential on a complete genus-one curve has no zeros. Its divisor is $\sum k_tF_t^Y$, as in the proof of Theorem~\ref{m06:th:elliptic-rank}.

We first lift $lF$ over the sequence $\nu:X\to Y$ of point blowups. At a blowup $\sigma$ with center on the current effective cycle $Z_0$, replace it by $Z_1=\sigma^*Z_0-E$, where $E$ is the new exceptional. At a center off its support take the ordinary inverse image. The support remains connected. At a point of multiplicity at least two the new exceptional occurs and joins the strict branches. At a smooth point of multiplicity one the strict transform alone suffices. The resulting cycle $Z$ is polar on $X$. Indeed, initially the local pole cycle of $\omega$ is $lF$ and there are no zero curves. When a center is on the pole cycle of multiplicity $q$, the new exceptional has order $1-q$. A center off that cycle introduces no pole, and any positive-order component stays disjoint from the pole support. This inductively gives precisely the stated cycle. Its support therefore lies in one finite boundary block $V$.

Moreover $\nu_*\cO_Z=\cO_{lF}$. At a center on the cycle the ideal of $Z_1$ is $\sigma^*\cO(-Z_0)\otimes\cO(E)$. Both $\cO$ and $\cO(E)$ push forward to $\cO$ with zero $R^1$ on a point blowup, using $\cO_E(E)=\cO_{\PP^1}(-1)$. The ideal sequence gives $\sigma_*\cO_{Z_1}=\cO_{Z_0}$. The identity away from the support is immediate. Each step maps the new cycle into the old one as schemes. The projection formula now makes $\Pic(lF)\to\Pic(Z)$ injective. The pullback of each $L$ defining $\Gamma_l(F)$ has degree zero on every component over $F$, whether it maps onto a component or contracts. Lemma~\ref{m06:lem:cyclic-block} proves cyclicity.

We next show that $\Gamma_1(F)\ne0$ on \emph{any} rational elliptic surface of rank $R\ge2$ at an additive fiber. Fix a zero section $O$ and write $F$ also for the fiber class. The orthogonal complement of $\langle O,F\rangle$ in $\Pic(Y)$ is $E_8(-1)$. Let $T$ be the root lattice of the components disjoint from $O$ in this one fiber. On a rational elliptic surface all such reducible-fiber root lattices together have rank $8-R$ \cite[Sections 6, 8 and 11]{SS}. The additive Kodaira possibilities with $\operatorname{rk}T\le6$ and their perpendicular roots are as follows. Lengths in this table use positive $E_8$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$T$ & $0$ & $A_1$ & $A_2$ & $D_4$ & $D_5$ & $D_6$ & $E_6$\\
\midrule
Number of perpendicular roots &240&126&72&24&12&4&6\\
Rank of their span &8&7&6&4&3&2&2\\
\bottomrule
\end{tabular}
\end{center}
For these types the embedding is unique up to the Weyl group by Dynkin's classification \cite[Theorems 11.6--11.7]{SS}. The table may therefore be computed in one embedding of each type, enumerating the roots $\pm e_i\pm e_j$ and the half-integral sign vectors with an even number of minus signs. The companion check gives the simple-root coordinates and integer computations.

The perpendicular roots span all of $T^\perp$ over $\QQ$. Roots of the other fibers span at most $8-R-\operatorname{rk}T$ dimensions there. Choose a perpendicular root $\alpha$ outside the span of all fiber roots. The class $A=O+F+\alpha$ has $A^2=K_Y\cdot A=-1$, $A\cdot F=1$ and $A\cdot O=0$. Riemann--Roch gives an effective divisor in this class, since $(K_Y-A)\cdot F=-1$. It cannot contain $O$, because the residual divisor would be vertical and $\alpha$ would belong to the fiber-root span modulo $F$. It is consequently disjoint from $O$. The line bundle $\cO_Y(\alpha)$ has degree zero on each component of $F$. If its restriction to $F$ were trivial, $A|_F$ as a line bundle would be $\cO_F(O)$. This sheaf has exactly one independent global section and it vanishes at the point $O\cap F$. Indeed $\omega_F\simeq\cO_F$, $H^0(\cO_F)=\CC$, and $O$ cuts one reduced smooth point. Duality gives $H^1(\cO_F(O))=H^0(\cO_F(-O))^\vee=0$ and the degree-one exact sequence gives $\chi(\cO_F(O))=1$. The effective divisor disjoint from $O$ provides a section nonzero at this very point, a contradiction.

A Kodaira fiber of additive type has multidegree-zero Picard group $\mathbb G_a$. One can see this from the normalization and the nilpotent ideal of its reduced support. The projective rational components contribute no abelian variety, the incidence of the branches has no circuit giving a torus, and $h^1(\cO_F)=1$. Thus the nonzero cyclic subgroup $\Gamma_1(F)$ is infinite. The restriction $\Gamma_l(F)\to\Gamma_1(F)$ is surjective by their definitions. It follows that $\Gamma_l(F)$ is infinite cyclic as well.

Suppose now that $j$ is constantly $0$ or $1728$. In characteristic zero the short Weierstrass equation has, respectively, the automorphism $(x,y)\mapsto(\zeta_3x,y)$ or $(x,y)\mapsto(-x,iy)$. This acts over the base, extending to the relatively minimal smooth model by minimality. The induced action on $\Pic^0(F)\simeq\mathbb G_a$ is multiplication by a nonreal root of unity. To check this also for a reducible or nonreduced fiber, a local generator of the relative dualizing sheaf is the invariant differential $dx/(2y)$ on the Weierstrass model. It extends as a generator upon resolving its rational double points. Its restriction spans $H^0(F,\omega_F)$, and the automorphism multiplies it by $\zeta_3$ or $i$. Duality on $H^1(F,\cO_F)$ gives the reciprocal action on the tangent space to the Picard group. The multidegree-zero image of the entire $\Pic(Y)$ is preserved by this automorphism even if the boundary marking is moved. A nonzero cyclic subgroup of $\CC$ cannot be preserved by such a multiplier, since the only automorphisms of an infinite cyclic group are $1$ and $-1$.

For all other constant values of $j$, the Weierstrass coefficients satisfy $A^3=cB^2$ with $c\ne0$. They are sections of $\cO(4)$ and $\cO(6)$ on the rational elliptic base. Hence $A=aP^2$, $B=bP^3$ for a section $P$ of $\cO(2)$ with distinct zeros by minimality. The constant $4a^3+27b^2$ is nonzero. The two zeros give exactly two $I_0^*$ fibers, with root ranks four and four, so $R=0$. This final case contradicts $R\ge2$.
\end{proof}

\subsubsection{A polar cuspidal cubic and an arithmetic obstruction for grids}
\begin{corollary}\label{m06:cor:polar-cusp}
If a contributing elliptic pencil has a finite polar fiber of type $II$, its relatively minimal surface has a cubic pencil model over $\QQ$ with the cusp fiber and all nine successive base points defined over $\QQ$. This concerns the compact pencil and its chosen cuspidal member. In the resulting real structure there are exactly two additive fibers, both real and of type $II$, $III$ or $IV$. Every remaining singular fiber is real and split multiplicative.
\end{corollary}
\begin{proof}
Use the plane cubic pencil presentation of a rational elliptic surface with section \cite[Section 8]{SS}. In the blowup basis its fiber class is $3H-\sum_{i=1}^9 E_i^*$, with total exceptional classes. The type $II$ fiber is irreducible. Its plane image is a cuspidal cubic, and its multiplicity at each successive base point is one since it contains no exceptional components. Thus every center is a smooth point of the successive strict transforms of the cubic. A repeated center on the image is uniquely determined by continuing along that smooth branch.

Choose the standard cubic $[1:u:u^3]$ and its smooth flex at $u=0$. On the smooth locus the additive coordinate on the generalized Jacobian sends $[u]-[0]$ to $u$. For example a hyperplane section away from the cusp has degree three and the sum of its three $u$-coordinates, with repetitions, is zero. If $u_i$ is the parameter under a base center, $E_i^*$ restricts to the single smooth point $[u_i]$. The restrictions of $H-3E_i^*$ thus have coordinates $-3u_i$. By Theorem~\ref{m06:th:elliptic-period} they all belong to $c\ZZ$ for some $c\ne0$. The plane automorphism scaling $u$ by $1/c$ makes every $u_i$ rational. The successive blowups and their anticanonical pencil are defined over $\QQ$.

The Euler characteristic of the real blowup is $1-9=-8$, whereas the complex surface has Euler characteristic $12$. The sum is four. Smooth real elliptic fibers have Euler characteristic zero. All components of a reducible fiber over a real value are real, since conjugation fixes the blowup basis and each component has a negative square determining its curve in that class. In a real additive fiber of $v$ components the complex Euler number is $v+1$ and the real Euler number is $1-v$. Indeed its real rational components are circles meeting in a tree, with the cusp, tacnode and triple point of $II,III,IV$ giving the same count. The unique intersections in the tree and the real zero section ensure nonempty real components. A real multiplicative fiber has sum of the two Euler numbers at least zero, with equality precisely when all nodes and their branches are real. This follows by normalizing each component: a real split node subtracts one from the real Euler number and a solitary node adds one on an irreducible component. Nonreal nodes contribute zero to the real count. Nonreal conjugate singular fibers together contribute twice the positive complex Euler number of one fiber.

The given real cusp uses two of the available four units. Any nonreal additive pair would use at least four more. The weight inequality \eqref{m06:eq:elliptic-cost} requires at least two additive fibers. There must therefore be exactly two real additive fibers, and both must have maximal component multiplicity one for their weights to sum to at least two. All the other singular fibers give zero in the preceding real-plus-complex count.
\end{proof}

\begin{corollary}\label{m06:cor:grid-period}
Let the compact pencil be
\[
  \prod_{i=0}^2(x-a_i)=t\prod_{j=0}^2(y-b_j)
\]
with distinct complex parameters in each triple. If this pencil contributes for an integral homology plane with base infinity as indicated, then
\[
                A=\frac{a_2-a_0}{a_1-a_0}\in\QQ,\qquad
                B=\frac{b_2-b_0}{b_1-b_0}\in\QQ .
\]
There is no restriction on the classes, numbers or degrees of the horizontal boundary curves in this statement. For the symmetric grid with both triples $(-1,0,1)$ the cyclic period condition is satisfied.
\end{corollary}
\begin{proof}
Normalize the triples to $(0,1,A)$ and $(0,1,B)$ by affine coordinate changes and rescale $t$. The nine transverse base points give the rational elliptic surface after one blowup each. The axes of the pencil $t=0,\infty$ are type $IV$. If either cubic polynomial has a repeated derivative root it is, after translation, a cube plus a constant. Multiplication of that translated variable by $\zeta_3$ gives an order-three automorphism on the smooth geometric generic curve, with fixed points where the variable vanishes. Taking one fixed point as origin shows that $j=0$. Theorem~\ref{m06:th:elliptic-period} excludes this case. Otherwise every finite nonzero singular member has only ordinary nodes. Indeed on the affine chart a singularity requires both first derivatives to vanish and its diagonal Hessian is nonsingular. The three points at plane infinity are smooth because the top binary cubic has simple roots. Resolving the transverse base points adds no fiber components there. Thus the only possible finite polar fiber is $F_0$.

Blowing up the nine base points leaves $F_0$ isomorphic, as a curve, to the three plane lines concurrent at $[0:1:0]$. Use $v=z/y$ on each branch at this point. Their equations in the plane chart are $x/y=a_i v$. A tuple of units on the branches descends to a local unit if its constant terms agree and its three linear coefficients are values of an affine function of $a_i$ after normalizing the common constant to one. There are no higher conditions: independent quadratic coefficients can be interpolated by a quadratic in the three distinct $a_i$, and the same holds at each higher order. Equivalently the branch conductors are two.

To compute the restriction of a divisor of multidegree zero supported on the smooth locus, write its coefficients on the $i$th line as $n_{ij}$ at finite ordinates $b_j$, with sum zero on each line. The local expansions of the normalized branch functions $\prod_j(y-b_j)^{n_{ij}}$ have linear coefficients $-\sum_j n_{ij}b_j$ in $v$. Up to one common nonzero scalar the additive obstruction to gluing is therefore
\[
          \sum_i w_i\sum_j n_{ij}b_j,\qquad
                 w=(1-A,A,-1).
\]
Here $\sum w_i=\sum w_i a_i=0$. The plane line class restricts as a point with the same ordinate on each component; each exceptional restricts as its particular grid point. Taking differences within each row and using a horizontal line of one common ordinate accounts for all multidegree-zero classes in the plane blowup basis. The resulting group is exactly
\[
               \langle\,1,A,B,AB\,\rangle_\ZZ\ \subseteq\ \CC
\]
in this choice of scale. Since it contains one, this finitely generated group is cyclic precisely when $A,B$ are both rational. The symmetric case gives $A=B=2$ and the group is $\ZZ$.
\end{proof}

\subsubsection{Horizontal components of a four-punctured rational ruling}
\begin{theorem}\label{m06:th:four-ruling}
Let $S$ be a smooth integral homology plane with a rational ruling extending on a smooth completion, whose general fiber on $S$ is a projective line minus four points. If its horizontal boundary consists of four sections, or of two sections and a bisection, then $H^0(X,m(2K_X+D))=0$ for every $m\ge1$. Consequently, if $\kappa(2K_X+D)=1$, the horizontal boundary of its Iitaka ruling consists of a section and an irreducible trisection.
\end{theorem}
\begin{proof}
Contract components in fibers to reach a relatively minimal ruled surface $Y\to\PP^1$, using rationality of $X$ for the base. Let $F$ be a fiber. The class of $F$ is primitive and has a section on $Y$, whose strict transform also has fiber degree one on $X$. Pairing the integral boundary basis on $X$ with $F$ thus shows that the greatest common divisor of the horizontal degrees is one. The only partitions of four left are $(1,1,1,1),(2,1,1),(3,1)$.

We record two facts about any ruled model used below. Write $B$ for its reduced boundary image, with $n$ components, including $k$ vertical fibers. We may pass to a common refinement preserving $S$ when performing an elementary transformation centered on a horizontal boundary component. Indeed if the morphism from the completion has already blown up the center, it factors through that blowup. Otherwise the center has one preimage there, on the boundary. The number of omitted exceptional primes on the refinement is $n-2$, since $\rho(Y)=2$ and each blowup adds one to the Picard number. In the graph of the resolved total image, prune local twigs not belonging to a path between analytic branch ends. Its cycle rank is
\[
                   \beta=1-n+\sum_p(r_p-1),
\]
where $r_p$ is the number of analytic branches at each site. This is the incidence graph with local sites replaced by trees. Each original component is rational and the graph is connected since it contains the image of the connected boundary and every exceptional piece attaches. Deleting the omitted vertices must kill every cycle. If $r_p\le3$, a three-ended local tree has just one degree-three vertex, its median. When $u$ such medians are omitted, deletion reduces the cycle rank by at most $n-2+u$. Subdivisions and twigs from further blowups do not increase this bound. These counts allow blowups over points mapping outside the curve image as well, since these do not create cycles. Finally the meridian presentation in Proposition~\ref{m06:prop:private-node} works on $Y$: use the two intersection rows of a basis of $H_2(Y,\ZZ)$ in place of the plane degree row. The other $n-2$ rows give the orders of the $n$ boundary equations at each omitted exceptional. Indeed the relative homology sequence first presents the complement of $B$ by the meridians modulo the two intersection rows, and adjoining an omitted prime kills its meridian. Thus the resulting $n$-by-$n$ matrix is unimodular.

Whenever $2K_Y+B\sim pF$, a nonzero section on $X$ pushes down to an effective divisor $\sum_t c_t F_t$ of degree $mp$ on the base. At an omitted exceptional $E$ we then have
\[
     c_t\nu_E(F_t)\ \ge\ m\bigl(\nu_E(B)-2a_E\bigr),
        \qquad a_E=\operatorname{ord}_E K_{X/Y}.
\]
At two smooth branches transverse to the fibration with mutual contact $q\ge1$, and with the fiber included as a third end, the median is the $q$th free blowup along the pair. Its values $(a_E,\nu_E(B),\nu_E(F_t))$ are $(q,2q+1,1)$. Its omission costs at least $m$ of the vertical coefficient.

First suppose there are four sections. Make the first three disjoint by elementary transformations at collisions. At a colliding pair the mutual contact falls by one. If the third also passes through the point, its contacts fall by one as well. If it does not, its new position is distinct from the two transformed sections, since sections are transverse to the fiber being contracted. The sum of pair contacts therefore strictly decreases. Three disjoint sections trivialize the bundle, by choosing their values as $0,1,\infty$ in every fiber. The fourth section is $z=\lambda(t)$, for a map of degree $d$ to $\PP^1$. With $k$ selected vertical fibers the adjoint class on this model is $(d+k-4)F$.

For constant $\lambda$ a section would force $k\ge4$, whereas the incidence graph has $\beta=3k-3\le k+2$, an impossibility. For nonconstant $\lambda$, set $s=\#\lambda^{-1}\{0,1,\infty\}$, and let $v\le k$ of those fibers be selected. Riemann--Hurwitz gives $s\ge d+2$. The sum of branch excesses is $s+4k-v$. Thus $\beta=s+3k-v-3\le k+2+u$, and the cost of the $u$ omitted medians gives $u\le d+k-4$. Together they give $s+k-v\le d+1$, contradicting the preceding lower bound.

Now take two sections and an irreducible bisection $C$. Make the sections disjoint as above and write them as zero and infinity. On the normalized bisection the ruling is a double cover $\pi:\PP^1\to\PP^1$ with involution $\iota$ and exactly two ramification points. Its fiber coordinate is an element $g$ of the quadratic function field in a rational base frame. By scaling this frame locally we can work on the compactification of a line bundle $M$ in which $g$ is a regular section of $\pi^*M$, is nonzero at at least one point of each unramified pair, and has order zero or one at a ramification point. Explicitly take $M=\cO(-\sum A_t[t])$ in this frame with $A_t=\lfloor\min_{v\mid t}(\operatorname{ord}_v g/e(v/t))\rfloor$. The new orders are $\operatorname{ord}_v g-e(v/t)A_t$. Each change by one in a local base exponent is an elementary transformation at zero or infinity. Thus the models admit the refinements already described. Put $e=\deg M\ge0$, let $H$ denote the zero section and $\Sigma$ the infinity section. We have $\Sigma^2=-e$, $H\sim\Sigma+eF$, $C\sim 2(\Sigma+eF)$, since $C$ avoids infinity, and $K_Y\sim-2\Sigma-(e+2)F$. The adjoint class with $k$ selected fibers is $(e+k-4)F$.

Let $a\le2$ be the number of fixed zeros of $g$, $n_0$ the number of unramified pairs containing a zero, and $b$ the number of unramified pairs with equal values. An equal pair has nonzero value. Use $n_s,b_s,r_s$ for the numbers of selected fibers of these first unramified types and of either ramification type, respectively. Write $a_s$ for the selected fixed zeros and $k_o=k-n_s-b_s-r_s\ge0$. The horizontal branches alone have total excess $n_0+a+b$. A selected fiber adds as many incidences as there are distinct horizontal points on it, giving total additional excess $4k-n_s-b_s-r_s-a_s$. It follows that
\[
 \beta=n_0+a+b+3k-n_s-b_s-r_s-a_s-2\ \le\ k+1+u.
\]
Let $u_f\le a_s$ of the omitted medians occur at fixed zeros. At each such point $C$ is smooth, with fiber contact two and with $H$ transverse to both. The second blowup has $(a_E,\nu_E(C),\nu_E(F_t),\nu_E(H))=(2,2,2,1)$. Its omission costs at least $m/2$. Every other omitted median costs at least $m$, by the contact calculation above. Hence $u-u_f/2\le e+k-4$. Combining with the cycle inequality gives
\[
                 n_0+b+(a-a_s)+k_o\ \le\ e-1+u_f/2.             \tag{*}
\]

The function $R=g/\iota^*g$ is independent of the choice of the base frame. If nonconstant its degree is $2e-a$, since poles and zeros away from the fixed points are disjoint and $\deg\pi^*M=2e$. It has $n_0$ distinct zeros and $n_0$ poles. The preimage of one contains exactly $2b+2-a$ distinct parameters. At fixed zeros its limiting value is $-1$, by choosing an odd uniformizer at the simple zero. Riemann--Hurwitz applied to $0,1,\infty$ now gives $n_0+b\ge e$. Equation (*) implies $2+2(a-a_s)+2k_o\le u_f\le a_s\le a\le2$. In particular both fixed-zero medians must be omitted. Their meridian rows are equal modulo two, each having its only odd coefficient in the column of $H$. This contradicts unimodularity.

For constant $R$ we have $R^2=1$. The value $+1$ would make the normalization map to $C$ generically two-to-one. For $R=-1$, $g$ is an anti-invariant section. It is nonzero on every unramified pair and vanishes simply at both fixed points. Thus $e=1$. In coordinates $t=u^2$ taking the branch values to zero and infinity, the anti-invariant subspace in $H^0(\PP^1,\pi^*\cO(1))$ consists of the multiples of $u$ in the affine polynomial frame. Hence $C$ has equation $z^2=c t$ on the dense torus of this ruled surface, for $c\ne0$. The remaining noninvariant boundary curves are fibers $t=c_i$. These translates have at most two character directions, so Theorem~\ref{m06:th:torus-arrangements} applies. Adding invariant primes to the auxiliary toric divisor in that theorem accommodates any omitted invariant fibers. This finishes the two-section case. The last assertion follows from Proposition~\ref{m06:prop:pencil-ring-alternative}.
\end{proof}

\begin{theorem}\label{m06:th:trisection-ruling}
A section and an irreducible trisection as the entire horizontal boundary of a rational ruling on a smooth integral homology plane also force $H^0(X,m(2K_X+D))=0$ for all $m\ge1$. In particular every four-punctured rational ruling forces negativity. For an arbitrary smooth integral homology plane,
\[
                   \kappa(2K_X+D)\in\{-\infty,0,2\}.
\]
In the nonvanishing cases the coefficient algebra of Proposition~\ref{m06:prop:pencil-ring-alternative} has transcendence degree one in Iitaka dimension zero and two in Iitaka dimension two.
\end{theorem}
\begin{proof}
Write $\Sigma$ for the section, $C$ for the trisection, and designate $\Sigma$ as infinity. First choose a smooth ruled model on which they are disjoint. Whenever a branch of $C$ meets infinity, an elementary transformation centered there multiplies its affine coordinate by a local base parameter $t$. This decreases every positive pole order over that fiber by at least one until no pole remains. The affine coordinate bundle away from infinity then has a canonical origin: the mean of the three values on the finite flat curve $C$ (trace divided by three). It is regular at all base points and transforms compatibly under affine changes of coordinate. In this centered line bundle $M$, the cubic equation and its discriminant, up to nonzero constant, are
\[
                  z^3+pz+q=0,\qquad \Delta=4p^3+27q^2,
\]
with $p,q$ sections of $M^2,M^3$. At a point with $\operatorname{ord}p\ge2$, $\operatorname{ord}q\ge3$, all three values coincide at zero. An elementary transformation centered at this point replaces $z$ locally by $z/t$, and $p,q$ by $p/t^2,q/t^3$. The new cubic is finite and still avoids infinity. The degree of the discriminant falls by six at each step, so this gives a model with no such common high orders. All the centers used lie on $C$ or $\Sigma$. Thus we can use the common refinement and both the graph and meridian tests from Theorem~\ref{m06:th:four-ruling}. On this model $e=\deg M\ge0$, $C\sim 3(\Sigma+eF)$ and $\Sigma^2=-e$. With $k$ selected vertical fibers and $B$ the entire boundary image we have $2K_Y+B\sim(e+k-4)F$. The normalization of $C$ has genus zero, since it is a boundary component.

First assume the rational function $J=4p^3/\Delta$ is nonconstant. We describe the local cubic above every zero of $\Delta$. If $p,q$ are units there, precisely two roots coincide and the third is a separate simple root. The quadratic factor, after a translation, has equation $v^2=t^h$ up to rescaling by a local unit square, where $h=\operatorname{ord}\Delta$. For even $h$ there are two distinct smooth branches transverse to the fiber. For odd $h$ there is a single branch of ramification degree two. Denote the numbers of these two kinds of fibers by $N_e,N_o$, respectively.

If $p,q$ both vanish, minimality leaves exactly the following possibilities. The last column counts ramification in the normalized degree-three cover.
\[
\begin{array}{c|c|c|c|c}
\text{number of fibers}&\operatorname{ord}p&\operatorname{ord}q&
      \operatorname{ord}\Delta&\text{ramification excess}\\ \hline
 x&\ge1&1&2&2\\
 y&1&\ge2&3&1\\
 w&\ge2&2&4&2
\end{array}
\]
In the first and third rows all roots have valuations $1/3$ and $2/3$ respectively, by the Newton polygon, so the cover is totally ramified. In the middle row one root has integral order $\operatorname{ord}q-1\ge1$ and the other two have order $1/2$. This follows also by writing $p=tP$, $q=t^2Q$ and solving for the first root $z=t v$ by the implicit function theorem, since $P(0)\ne0$. The remaining quadratic gives a smooth branch tangent to the fiber with contact two. It meets the unramified branch transversely. Riemann--Hurwitz for the normalization therefore gives
\begin{equation}\label{m06:eq:trirh}
                       N_o+y+2x+2w=4 .
\end{equation}

The degree of $J$ is $d=6e-2x-3y-4w$, since the common factors are exactly the listed powers. Its poles are the $N_e+N_o$ zeros of $\Delta$ at which $p$ is a unit. For its distinct zeros, counting zeros of $p$ of total multiplicity $2e$ gives the upper bound $2e-y-w$. Indeed the $y$ sites are not zeros of $J$, while each $w$ site uses at least two units of vanishing for a single zero. Similarly $J-1=-27q^2/\Delta$ has at most $3e-x-y-2w$ distinct zeros. A nonconstant map of degree $d$ from $\PP^1$ has at least $d+2$ distinct preimages over any three values, by Riemann--Hurwitz. Combining the three bounds yields
\begin{equation}\label{m06:eq:triabc}
                      e\le N_e+N_o+x+y+w-2.
\end{equation}

Every fiber of the $N_e$ type or the $y$ type must be selected. Each has two distinct local branches of the same global $C$ at one point, away from $\Sigma$. With no selected fiber there, breaking the cycle between the branches would require an omitted meridian row supported only in the $C$ column, whose coefficient is at least two. Unimodularity forbids it. These are the only sites where different normalization points of $C$ coincide. For each selected fiber put $r_t=\#\pi^{-1}(t)$ on the normalization and $b_t=3-r_t$, and let $v_t$ be the number of distinct image points on $C$ in that fiber. The horizontal branch excess there is $r_t-v_t$, and adding the fiber increases it by $1+v_t$, including the point on $\Sigma$. There is no horizontal branch excess on unselected fibers. Thus with $k+2$ components the full graph has
\[
                     \beta=3k-1-\sum_{t\ {\rm selected}}b_t .
\]
All sites have at most three analytic ends. A three-ended site can occur only over the $N_e$ or $y$ fibers and there is at most one there. Let $i$ and $j$ count the omitted medians of these two kinds. Since there are just $k$ omissions, $\beta\le k+i+j$.

Suppose a section in degree $m\ge1$ exists. The median of the $N_e$ type costs at least $m$ by the two smooth branches calculation in Theorem~\ref{m06:th:four-ruling}. At a $y$ site the fiber and the smooth ramified branch have contact two, while the unramified branch is transverse to them. The second exceptional has $a_E=2$, $\nu_E(F_t)=2$ and $\nu_E(C)=2+1=3$. Its omission costs at least $m/2$. Consequently $i+j/2\le e+k-4$. Together the graph and cost bounds give
\[
              3\le e-k+\sum_{t\ {\rm selected}} b_t+j/2.
\]
The $N_e$ selected fibers have $b_t=0$. All others contribute at most zero to $-k+\sum b_t$ except totally ramified selected fibers, which contribute one each. Hence $-k+\sum b_t\le -N_e+x+w$. Substituting \eqref{m06:eq:triabc}, then \eqref{m06:eq:trirh}, gives
\[
             3\le N_o+2x+y+2w-2+j/2=2+j/2 .
\]
At least two $y$ medians must be omitted. Their meridian rows each have only one odd entry, in the common $C$ column. The two rows are equal modulo two, contrary to integral homology.

Finally $q\equiv0$ would make the cubic reducible. If $p,q$ are both nonzero and $J$ is constant, the ratio $p^3/q^2$ is constant and nonzero in a generic frame. Setting $r=q/p$ expresses $p$ as a constant times $r^2$ and $q$ as a constant times $r^3$. The constant-coefficient cubic in $z/r$ splits over $\CC$, again impossible. It remains that $p\equiv0$. The irreducible cubic $z^3=-q$ is a cyclic cover and its zeros of $q$ have order one or two by minimality. Every such point is totally ramified, and there are exactly two by Riemann--Hurwitz. Choose them as zero and infinity of the base. In the polynomial frame of $M\simeq\cO(e)$ on the affine base, $q=c t^a$ with $a=1$ or $2$. On the dense torus this is the single translate $z^3/t^a=-c$. The remaining noninvariant curves are selected fibers, hence there are at most two directions and Theorem~\ref{m06:th:torus-arrangements} applies.

This excludes the last partition. Proposition~\ref{m06:prop:pencil-ring-alternative} now rules out Iitaka dimension one. In transcendence degree two the two independent coefficients in a common degree give a nonconstant ratio, so the Iitaka dimension is positive and hence two. The other implications were proved in that proposition.
\end{proof}

\subsubsection{Exclusion of Iitaka dimension zero}
\begin{theorem}\label{m06:th:zero-exclusion}
For a smooth complex integral homology plane and any log smooth completion,
\[
                 \kappa(2K_X+D)\in\{-\infty,2\}.
\]
In particular any nonzero section in any positive degree forces $2K_X+D$ to be big. Equivalently nonvanishing on the surface is equivalent to a strict inequality in Theorem~\ref{m06:th:hodge-polar-cycles} for at least one primitive pencil.
\end{theorem}
\begin{proof}
It remains to exclude dimension zero. Assume it occurs. The log minimal model of $(X,D/2)$ has $\QQ$-linearly trivial log canonical class by surface abundance \cite{FujinoLog}. Write $B$ for the reduced boundary image on any successive surface model. Its components generate the Weil class group by pushforward of the integral boundary basis of $X$, so $B$ cannot be empty on a projective surface. Every further birational step of the canonical minimal model program is crepant for the half-boundary pair: its log canonical class is numerically trivial and the exceptional intersection matrix is negative definite. The canonical class is not pseudoeffective since it has negative intersection with an ample divisor. Thus the canonical program ends at a Mori fiber space. A curve base gives a general smooth projective line with four punctures, avoiding the singularities and contraction images, which is excluded by Theorems~\ref{m06:th:four-ruling} and~\ref{m06:th:trisection-ruling}. We obtain a rank-one klt log del Pezzo surface $Y$ with $K_Y+B/2\sim_{\QQ}0$. The original map $X\to Y$ is a morphism, and log discrepancies weakly increase from $(X,D/2)$ to $(Y,B/2)$.

\smallskip\noindent\emph{Removing noncanonical singularities from the model.}
Every singularity of $Y$ lies on $B$. The connected image of $D$ has no isolated point besides its curve image. A singularity off $B$ would have a positive-dimensional complete fiber inside the affine surface $S$. Let $T\to Y$ be the minimal resolution, through which $X\to Y$ factors. Over one singular point let $E_i$ be its exceptional curves, $Q=(-E_i\cdot E_j)$, $b_i=-E_i^2$, and $v_i=\widetilde B\cdot E_i$, with $\widetilde B$ the strict transform. A klt surface singularity is a quotient singularity. Its minimal exceptional curves form an SNC rational tree and $b_i\ge2$. We have $v_i\ge0$ and $\sum v_i\ge1$ in every connected block. Write
\[
 K_T+\widetilde B/2-\pi^*(K_Y+B/2)=\sum d_i E_i .
\]
The left hand side has nonnegative pairing $b_i-2+v_i/2$ with $E_i$, positive for at least one $i$ per block. The inverse of the negative definite connected intersection matrix has strictly negative entries, so all $d_i<0$. Since the log discrepancies $1+d_i$ lie below one, all $E_i$ are images of boundary primes on $X$. A prime outside $D$ on $X$ has log discrepancy one there. The log discrepancies on $Y$ are at least $1/2$, again by comparison. Hence the reduced boundary image on $T$ is $B_T=\widetilde B+\sum E_i$, and
\[
    L_T=2K_T+B_T\ \sim_{\QQ}\ \sum c_iE_i,\qquad
               c_i=1+2d_i\in[0,1),\qquad u_i=1-c_i\in(0,1].
\]
The vector $u$ satisfies $Qu=2(b_i-2)_i+v$. Put $s=\sum(b_i-2)$ in one connected block. Since the graph is a tree, $\mathbf1^tQ\mathbf1=2+s$. Positive definiteness gives
\[
 0\le c^tQc=2+s-2\mathbf1^tQu+u^tQu
               \le 2-s-\sum v_i.
\]
If $s\ge1$ this forces $c=0$ throughout that block. All blocks with any nonzero coefficient therefore consist solely of $(-2)$-curves. Contract just the all-$(-2)$ blocks on $T$; these give Du Val singularities, and retain the resolutions of the other points of $Y$. This partial resolution is projective: the resolutions over the disjoint singular points of the projective $Y$ are projective locally, with a relatively ample exceptional divisor on each retained block (take an integral divisible solution of the intersection equations with positive pairings). The resulting surface has canonical singularities, and its log class is $\QQ$-linearly trivial because every retained block has $c=0$. The map from $X$ to this partial resolution still increases log discrepancies weakly: the map from the partial resolution to $Y$ is crepant for the half-boundary pair.

Run the canonical program once more. Birational $K$-negative contractions preserve canonical surface singularities by the discrepancy inequality, hence preserve the Du Val property. They are crepant for the log class as before. The four-punctured alternative again excludes a curve base. We may now assume $Y$ is a rank-one \emph{Gorenstein} del Pezzo surface. Its minimal resolution $T$ is a weak del Pezzo surface, with $-K_T=\pi^*(-K_Y)$ nef and big. Repeating the preceding block formula gives $Qu=v$ and $c=\mathbf1-u$. If $c\ne0$ on a block, then $c^tQc>0$ forces $\sum v_i=1$. On that block the only possibilities are therefore
\[
            c=\mathbf1-Q^{-1}e_j,\qquad 0<Q^{-1}e_j\le\mathbf1
\]
entrywise. We allow $c=0$ on any block. The direct sum of these local vectors must represent an integral class of $\Pic(T)$, since it equals $L_T$ in $\Pic(T)\otimes\QQ$. If every $c$ is zero then $B_T\sim-2K_T$ by torsion-freeness and Theorem~\ref{m06:th:sextic} contradicts nonvanishing.

\smallskip\noindent\emph{Recognizing a plane contraction.}
Put $d=K_T^2$. A rational weak del Pezzo surface is a plane blown up at $n=9-d\le8$ successive points or is the minimal ruled surface $\mathbb F_0$ or $\mathbb F_2$. Indeed in any contraction to a minimal ruled model the negative section cannot have square below $-2$, by nefness of the anticanonical divisor on its strict transform. For $\mathbb F_2$ the first blown-up point has to be off its negative section; a transformation there gives $\mathbb F_1$. A blowup of $\mathbb F_0$ also dominates $\mathbb F_1$. This gives a plane contraction in the nonminimal cases. On $\mathbb F_2$ its only exceptional root is a primitive section, so an integral multiple $cE$ with $0\le c<1$ vanishes. On $\mathbb F_0$ there is no exceptional root. In the plane models $n=0,1,2$ the same conclusion holds: the only possible root for $n=2$ is $\pm(E_1-E_2)$ and there are none for $n\le1$.

For $3\le n\le8$ mark $\Pic(T)$ by $H,E_1,\ldots,E_n$, the pullback of a line and the total exceptional classes, with diagonal pairing $(1,-1,\ldots,-1)$. The roots of square $-2$ orthogonal to $K_T$ have simple system $E_i-E_{i+1}$ ($1\le i<n$) together with $H-E_1-E_2-E_3$; these are the usual weak del Pezzo lattices of types $A_2+A_1,A_4,D_5,E_6,E_7,E_8$ \cite{DolgClassical}. The effective exceptional curves form a simple system of a full-rank root subsystem, since $\rho(Y)=1$. They are all the irreducible $(-2)$-curves on $T$ by nefness and ampleness downstairs. Let $W$ be the ambient Weyl group. Any $h\in W H$ pairing nonnegatively with these curves defines a birational morphism to $\PP^2$.

Here are details of the last assertion. Such $h$ has square one, $(-K_T)\cdot h=3$ and belongs to the positive cone of an ample class. It pairs nonnegatively with every irreducible curve of nonnegative square. By adjunction the only other curves to test are $(-2)$- and $(-1)$-curves. Every numerical exceptional class $e=aH-\sum b_iE_i$, with $e^2=e\cdot K_T=-1$, has $a\ge0$. Otherwise writing $a=-l$ gives $(3l+1)^2\le n(l^2+1)$ by Cauchy--Schwarz. For $n\le8$ the only possibility is $n=8,l=1$ with equality and every $b_i=-1/2$, impossible. Weyl invariance now gives $h\cdot e\ge0$. Thus $h$ is nef. Riemann--Roch gives $h^0(h)\ge3$ since $K_T-h$ has negative pairing with $-K_T$.

Decompose $|h|$ into its fixed and moving parts, with moving class $M$. It is nef with $0<h\cdot M\le1$ and $0\le M^2\le1$ by the index theorem. If $M^2=0$, there are no base points and the system is composed with a pencil, with $M\equiv aF$ for $a\ge2$ by its dimension. This contradicts $h\cdot M=1$. Hence $M^2=1$, equality in the index theorem gives $M\equiv h$, and the fixed part is zero. If there is a base point, two general members have exactly one simple intersection there; blowing up produces a system of square zero, still of dimension at least two. Its moving class has pairing one with the new exceptional, again contradicting divisibility by $a\ge2$. Finally the base-point-free system of square one maps birationally to a nondegenerate surface of degree one, hence a plane. The reduced plane boundary then has total degree $6+h\cdot L_T$. We need only find $h\cdot L_T\le1$ to apply Theorem~\ref{m06:th:complete-septics}.

\smallskip\noindent\emph{The finite lattice calculation.}
The following table exhausts the full-rank root subsystems up to the recursive choices specified below. The last two columns count the nonzero integral coefficient vectors on the retained representatives, by the minimum of $h\cdot L_T$ over all allowed $h$. Counts of representatives need not be counts of Weyl orbits.
\begin{center}
\begin{tabular}{rrrrr}\toprule
$n$&$|WH|$&systems visited&minimum one&minimum four\\\midrule
3&2&1&0&0\\
4&5&1&0&0\\
5&16&3&2&0\\
6&72&5&2&0\\
7&576&12&22&0\\
8&17280&28&96&1\\\bottomrule
\end{tabular}
\end{center}
For reproducibility, start with the indicated simple roots and generate reflection orbits by $v\mapsto v+(v\cdot a)a$. For each connected factor find its highest root $\theta$ in the root orbit by $(\theta\cdot a)\le0$ for every simple root. For each prime coefficient of $a$ in $\theta$, replace $a$ by $-\theta$ and recurse. This is exhaustive up to Weyl conjugacy by the Borel--de Siebenthal maximal closed subsystem theorem \cite[Theorem 13.12]{MalleTesterman}: rank-preserving maximal steps suffice, and in the simply laced system any root subsystem is closed since the sum of two roots, when a root, is a reflection of one in the other. The irreducible factors of a product can be treated separately. Duplicated embedded root sets may be discarded because their choices of simple system are conjugate inside the subsystem, preserving the integrality and all the orbit tests.

On each block enumerate $0$ and all the vectors $\mathbf1-Q^{-1}e_j$ above. For each nonzero tuple evaluate its linear combination in the marked integral coordinates and discard it if any coordinate is nonintegral. Filter $WH$ by $h\cdot a\ge0$ for every simple root of this candidate subsystem. Taking the minimum of $h\cdot L_T$ on the survivors gives the table. The included program \texttt{verify\_root\_models.py} performs each operation with integer coordinates and rational Gaussian elimination. It checks that the single exception consists of eight $A_1$ factors with every coefficient $1/2$. An additional pass allowing all nonunit highest-root marks gives the same exceptional type.

The exceptional type cannot be realized over $\CC$. For $n=8$ the anticanonical system of the degree-one weak del Pezzo surface is an elliptic pencil with one simple base point. Blowing it up gives a rational elliptic surface with exceptional section \cite{DolgClassical,SS}. Each of the eight disjoint $(-2)$-curves is vertical and misses this section, since a general anticanonical curve avoids it. Conversely every component of a reducible fiber missing the section descends to such a curve on $T$. In each reducible Kodaira fiber the components other than the identity component have connected finite Dynkin diagram. Consequently the eight disjoint roots require eight distinct reducible fibers, each of Euler number at least two, while the rational elliptic surface has Euler number twelve. This contradiction eliminates the last possibility and proves the theorem. The strict inequality characterization follows from Proposition~\ref{m06:prop:pencil-ring-alternative}.
\end{proof}

Thus the unrestricted conjecture is equivalent to the assertion $\operatorname{vol}(2K_X+D)=0$ for every smooth integral homology plane. In the surviving big case a primitive witness can be chosen with exactly the two positive corrections in Proposition~\ref{m06:prop:pencil-ring-alternative}, on two nonsemistable fibers, and with strict reciprocal inequality. In fact this primitive witness has genus at least two. If it is chosen by the system $|N(2K_X+D)-D|$ as in Proposition~\ref{m06:prop:pencil-ring-alternative}, then
\[
                  \epsilon_0>1-\frac{1}{2N},\qquad M_0^D>3N .
\]
The first inequality is $\lambda_0>-1/(2N)$ and $k_0=-1$; the second follows from Theorem~\ref{m06:th:hodge-polar-cycles}. In particular the normalized adjoint $h\omega$ vanishes on every component of the reduced zero fiber, even on the relatively minimal smooth model. Otherwise its order on some strict component would be zero, bounding $\epsilon_0$ by $1/(2l_C)\le1/2$. On a genus-one relatively minimal model the form has a divisor equal to $\sum_t k_t F_t$, so $h\omega$ has order zero on every component over zero. This excludes genus one for this strict primitive witness. Other pencils on the same surface need not satisfy the stronger inequalities.

The uniform birationality theorem of Hacon--McKernan--Xu \cite[Theorem C]{HMXthreshold} also gives a single integer $N$, independent of $S$, such that a counterexample exists on $S$ if and only if $H^0(X,N(2K_X+D))\ne0$. Indeed big pairs with the single coefficient $1/2$ have a common birationality degree, which may be taken even. We do not compute that degree or rule out bigness for all surfaces.

\begin{corollary}\label{m06:cor:threshold-gap}
Let $S$ be a smooth complex integral homology plane. If $K_X+D/2$ is big, then $K_X+4D/9$ is pseudoeffective. Conversely, pseudoeffectivity of $K_X+4D/9$ implies bigness of $K_X+D/2$. Consequently nonvanishing in the original problem is equivalent to nonvanishing of a positive multiple of $9K_X+4D$.
\end{corollary}
\begin{proof}
The converse uses bigness of $D$. For the forward implication write $t$ for the pseudoeffective threshold of $D$ against $K_X$. It is positive since $X$ is rational, and $t<1/2$ by openness of bigness. Suppose $4/9<t<1/2$ and put $a=1/t$, so $2<a<9/4$. The class $K_X+tD$ is pseudoeffective and not big. The surface minimal model and abundance theorem for real boundaries \cite[Theorem 1.1]{FujinoLog} gives a semiample real log class on its minimal model. Its contraction has image dimension zero or one. If the image is a curve, a general fiber avoids the contracted points and satisfies $2g-2+t k=0$ for its number $k$ of punctures. A complete elliptic fiber inside $S$ is impossible and hence $k=2a$, strictly between four and $9/2$, which contains no integer.

If the image is a point, the log class is numerically trivial. Run the canonical program as in Theorem~\ref{m06:th:zero-exclusion}; every birational step is log crepant by negative definiteness. A curve base is excluded by the same fiber degree, so the final surface $Y$ is rank-one log del Pezzo. The minimal resolution calculation in that theorem now reads
\[
  B_T\equiv-aK_T+\sum c_iE_i,\qquad
  0\le c_i<1,\qquad Q(\mathbf1-c)=a(b_i-2)_i+v .
\]
Indeed log discrepancies on $Y$ are at least $1-t$, and along every minimal exceptional they are strictly below one since the boundary meets its block. Writing $s=\sum(b_i-2)$ again gives $c^tQc\le2+(1-a)s-\sum v_i$. If $s\ge1$ the right side is negative since $a>2$. Thus all singularities are Du Val, and each block has the same coefficient alternatives $c=0$ or $c=\mathbf1-Q^{-1}e_j$ as above. In particular $d a=(-K_T)\cdot B_T$ is integral, where $d=K_T^2$.

For $d\le4$ there is no integer strictly between $2d$ and $9d/4$. For $d=7$ the plane lattice on two blowups has exceptional root rank at most one and cannot give Picard rank one downstairs. For $d=8$ the singular rank-one case has $T=\mathbb F_2$, where $-K_T$ is twice an integral class. Thus $8a$ must be even, but the only integer in the interval is 17. For $d=9$ the plane degree $3a$ cannot be integral in this interval. Finally for $d=5$ only $a=11/5$ is possible, and for $d=6$ only $a=13/6$. On the $A_4$ and $A_2+A_1$ lattices of Theorem~\ref{m06:th:zero-exclusion}, apply the same local list, now requiring $-aK_T+\sum c_iE_i$ to be integral. In degree five no class survives. In degree six precisely one class survives and its least plane boundary degree is seven. These two small checks are included in \texttt{verify\_root\_models.py}. Theorem~\ref{m06:th:complete-septics} excludes that plane model since the original half-boundary divisor is big. This proves $t\le4/9$. For the final assertion apply surface nonvanishing to the rational klt pair with coefficient $4/9$ and use Theorem~\ref{m06:th:zero-exclusion}.
\end{proof}

These tests leave an explicit gap in the unrestricted conjecture. At a non-isotrivial elliptic pencil a nonzero cyclic specialization is possible on the relatively minimal surface, as the symmetric grid computation shows. A surviving specialization alone supplies neither an integral boundary marking nor a section. In higher genus Theorem~\ref{m06:th:hodge-polar-cycles} restricts the number and multiplicities of the nonsemistable fibers, but the strict inequality $\sum_t\epsilon_t<1+\delta$ has not been proved for all such pencils.

\subsection{Comparison and remaining questions}\label{m06:limits}
The classification of product covers and the classification for $q>2$ intersect in just $\Sx$. Indeed the alternatives are $\Sx,\Sy$ in the first case and $\Sh,\Sx$ in the second, with the three surfaces distinguished by Table~\ref{m06:counts}. The bound $24$ in Theorem~\ref{m06:anti} is sharp for the $q>2$ class. A uniform upper bound on $|\Aut(S)|$ for all smooth rational homology planes of log general type, if it exists, must be at least $24$. The argument gives no global upper bound of $24$.

The bicanonical triples include the Gaussian quotient $\Sy$ and the cubic member $U_{2,2}$. Their first homology groups have orders $32$ and $4$, respectively. The three types of unweighted core graph in Table~\ref{m06:counts} can be read directly from Figures~\ref{m06:fig:tree}, \ref{m06:fig} and \ref{m06:fig:cubics}. The Hesse graph has a four-valent component with four trivalent neighbours. The two elliptic models have adjacent four-valent components. The nodal cubic family has two trivalent components joined by a chain of five internal vertices and has four terminal twigs. The weights and lengths along the terminal twigs can change with $a,b$ while their contracted core is fixed. Thus infinitely many nonisomorphic cubic surfaces coexist with one core graph. They also coexist with the finiteness in Theorem~\ref{m06:thm:double}, since $|-2K_X|$ is empty on the displayed minimal completion as soon as $(a,b)\ne(2,2)$.

It remains to determine the actual isomorphism classes of all bicanonical triples from Theorem~\ref{m06:thm:double}. The bounds $2\le m\le6$ do not assert that all five values occur. Unrestricted infinitesimal rigidity and finiteness of unweighted core graphs are still separate questions. Theorem~\ref{m06:th:lines} settles the first question under explicit incidence hypotheses. Within plane line models, a counterexample outside these hypotheses would require at least ten lines, a point of multiplicity at least four, and at least five lines outside every pencil of maximum multiplicity. Surfaces without a plane line model also remain. Every explicit surface in Table~\ref{m06:counts} satisfies $H^1(X,T)=0$ even though $H^2(X,T)$ is nonzero.

Theorem~\ref{m06:th:complete-septics} excludes every plane boundary of total degree at most seven for an integral counterexample. Any plane model of such a counterexample would have reduced boundary degree at least eight. In arbitrary degree Theorem~\ref{m06:th:torus-arrangements} shows that a toric counterexample of the stated kind would need at least four translates in at least three directions and a point of the dense torus on at least three of them. Theorems~\ref{m06:th:hodge-polar-cycles} and~\ref{m06:th:elliptic-period} apply without a degree ceiling. Individual contributing elliptic pencils must be non-isotrivial, and the strict primitive witness of a counterexample has genus at least two. Theorem~\ref{m06:th:zero-exclusion} excludes Iitaka dimensions zero and one. Any counterexample has big half-log canonical divisor. The unrestricted strict inequality required by Theorem~\ref{m06:th:pencil-exact} remains open here.

\subsection{Reproducible finite checks}\label{m06:appendix}
The source archive contains one LaTeX manuscript and sixteen computational checks with their outputs. All lattice computations use integer or rational arithmetic. The following checks supplement the proofs.

\begin{itemize}
\item For the marked dual Hesse arrangement, \texttt{verify\_hesse.py} constructs the divisor classes, intersection matrix and projective actions. It checks the incidence tangent rank and enumerates the $\binom{12}{4}=495$ choices of four exceptional curves. Of these choices $45$ produce a tree and $9$ produce both a tree and a nonsingular boundary matrix. The archive includes the class matrix, Gram matrix and permutations of the nine lines.
\item For the two products, \texttt{checks.py} enumerates the possible branch signatures in Table~\ref{m06:table}, checks the Gaussian actions and computes boundary intersections and determinants. The Smith form computation in \texttt{homology.py} uses the presentation in Section~\ref{m06:product-hom}. It yields $(3,3,3)$ and $(4,8)$.
\item For the cubics, \texttt{check\_cubics.py} verifies the two nodes and their contact at infinity, computes the boundary lattices for all $81$ pairs $2\le a,b\le10$, and checks the rank of the $21$-curve intersection matrix on the double cover of the initial example. Its rank is $20$. The proofs of the infinite-family and K3 statements cover the full parameter ranges.
\item For plane arrangements, \texttt{line\_rigidity.py} checks the integer incidence counts, the eight-point dual coordinates, and the nine-line concurrence and grid tests in Section~\ref{m06:sec:incidence}. It computes the constraints over $\QQ$ and tests separability of the two parameter quadratics.
\item For the integral case, \texttt{negativity.py} enumerates the connected markings of the two nine-line arrangements and the ten-line arrangement. It checks the matching and fiber alternatives, the dependence modulo three and the nef intersection $-2$. The sextic and general antibicanonical bounds are proved for all singularities in Theorem~\ref{m06:th:sextic}.
\item For a conic and five lines, \texttt{check\_septics.py} lists the $31$ labelled line incidences without a fivefold point. After the covering, tangency and cycle conditions it checks $1320$ labelled choices of tangents, marked points and cuts. Degree eliminates $1050$, disconnectedness eliminates $210$ and meridian parity eliminates $60$. The proof of Theorem~\ref{m06:th:one-conic} also treats all cases directly. On sample rational fiber data the program checks the ceilings and floors in Theorem~\ref{m06:th:pencil-exact} against polynomial jet equations.
\item The mixed-septic check \texttt{verify\_mixed.py} rebuilds all pair-contact budgets and boundary markings, verifies 3011 integer nef certificates and checks 98 rational polynomial systems. No floating-point optimization is used by the verifier. The two-character and elliptic-pencil theorems have direct proofs in Section~\ref{m06:sec:mixed-elliptic}.
\item The singular-cubic checker \texttt{verify\_cubic\_septic.py} verifies 2706 integral nef witnesses and excludes 119 contact configurations over $\CC$. The complete enumeration, both positive controls and the two proximity relations at the cusp are included. The toric counts and the four-section calculation have direct proofs in Section~\ref{m06:sec:torus-arrangements}.
\item The checker \texttt{verify\_cubic\_partitions.py} generates all 72,049 contact lists in Table~\ref{m06:tab:allcubs} and 28,175 admissible original markings. It checks the degree and genus budgets, all 7,891 integer nef certificates, quadratic transformations and the cut determinants. The final 1,830 markings give 831 distinct labelled contact lists. Each fails the necessary projective equations over $\CC$. Five explicit positive controls pass the projective tests.
\item For a sextic and a line, \texttt{verify\_sextic\_line.py} checks the normalized two-sheet and three-sheet collision equations, including drops in degree, marked points at infinity and repeated critical points. It checks thirteen span exclusions for degree $(3,7)$ polynomial maps, the inverse Cartan diagonals, the nine-blowup divisor, Orevkov's tangent polynomial, and the explicit integral marking.
\item For $(5,2)$ and $(4,3)$, \texttt{verify\_restrictions.py} solves the exact linear restriction conditions on eight cuspidal quintics and three cuspidal quartics. It checks the six conics, the two singular residual cubics and the smooth cubic.
\item For a locally irreducible quintic and two lines, \texttt{verify\_line\_markings.py} generates the 21 line divisors supported on at most two points on the eight normalizations, enumerates 96 contact lists and 266 original markings, and verifies the discriminant excluding both remaining lists. All root and rank tests are exact.
\item For the three partitions in Section~\ref{m06:sec:complete-septics}, \texttt{verify\_remaining.py} constructs the 9500 contact lists from the genus and pair-intersection budgets. It regenerates both tables, the conductor equations, the secant minors and each terminal polynomial calculation. The three parametrized positive controls test all three kinds of auxiliary arrangement.
\item For Section~\ref{m06:sec:polar-pencils}, \texttt{verify\_polar\_fibers.py} enumerates all 240 roots of $E_8$ and checks the rank of each required perpendicular root system. It verifies the four grid period generators and the repeated-critical-point discriminant. It also tests the nodal blowup and fiber weight inequalities on integer examples. The geometric proofs of those inequalities apply to every multiplicity. The checker also verifies the four-puncture graph inequalities, the trisection discriminant accounting and the repeated meridian rows modulo two.
\item For Theorem~\ref{m06:th:zero-exclusion}, \texttt{verify\_root\_models.py} enumerates the ambient line classes, full-rank root subsystems and allowed boundary coefficients in ranks three through eight. It checks the exact minimum-degree table and the sole exceptional graph, including a second run with extra extended-diagram replacements. The degree-five and degree-six threshold tests use the same root systems with the integrality condition on the boundary class.
\end{itemize}

\section{The volume endpoints at seven fourths and nine fifths}\label{app:volume}
We incorporate the endpoint argument of \cite{Volume186}. It is a separate numerical and geometric refinement of the preliminary bounds in Section~\ref{sec:effective-tests}. Its hypotheses are those of the marked low-volume reductions below.
\subsection{The endpoint and the conditional bound}\label{sec:volume-endpoints}
Let $S=X\setminus D$ be a smooth complex integral homology plane with minimal log smooth completion. Write $A=2K_X+D$, $P_m=h^0(X,mA)$, and $V=\vol(A)$. Palka's conjecture asserts $P_m=0$ for every $m\ge1$, also for rational homology planes \cite{Pelka}. We assume the half-boundary birational contraction, bigness in the nonvanishing case, critical-threshold conclusions and numerical and integral boundary reductions specified in \cite[Section 1]{DoublePlanes} and \cite{NineQuartic}. In particular these inputs and the previous endpoint calculations give $7/4\le V<12$ if some $P_m>0$. At $7/4$ the minimal resolution $T$ of the ample model is rational, $H=-K_T$ is nef and big, $H^2=2$, the marked contracted roots are complete, and the marked principal curves have rational normalization. The original record numbers and the necessary graph expansions are those of \cite{NineQuartic}. The companion data provide those matrices and their generators.
\begin{theorem}\label{thm:volume-186}
Under the stated inputs none of records $2,4,7,9,12,17,18,22,27$ is geometrically realizable. These are all the remaining records at $V=7/4$. The four numerical profiles at $V=9/5$ are also impossible. Consequently
\[
      \bigl(\exists m\ge1:\ P_m>0\bigr)\quad\Longrightarrow\quad
                        \frac{11}{6}\le V<12 .
\]
\end{theorem}
The matrix identifiers respectively refer to the following branch quartics of the anticanonical double plane \cite[Section 8.7]{DolgClassical}. Our later plane contractions generally differ from this double-plane map.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Branch quartic of the ample anticanonical model & Remaining original records\\\midrule
Conic and two tangents & $2,4$\\
Conic, tangent and secant & $7,9,12$\\
Cuspidal cubic and its ordinary tangent & $17,18,22$\\
Nodal cubic and its ordinary tangent & $27$\\\bottomrule
\end{tabular}
\end{center}

\subsection{Branches of a marked curve and a quotient surface}
Let $G$ be the full marked intersection matrix and $m_0=\dim\ker G$. The boundary calculation in \cite{DoublePlanes} gives cycle rank $m_0$ for the normal crossings graph before the omitted exceptionals cut it to a tree. We first extract a consequence that allows singularities of a marked curve without choosing a resolution for each one.

\begin{lemma}
Suppose that removing a marked irreducible curve $W$ leaves a forest of smooth rational curves with $c$ connected components, all adjacent pairs meeting once. Suppose also that the curves met by $W$ are pairwise disjoint. Let $t$ be the total number of distinct points at which $W$ meets the forest, and let $r_p$ be the number of local branches of $W$ at $p$. Then
\[
                      m_0=\sum_{p\in W}(r_p-1)+t-c.
\]
\end{lemma}
\begin{proof}
The normalization of $W$ is rational. Replacing $r_p$ preimages of an isolated singular point by one point adds $r_p-1$ cycles. Gluing this connected curve to the $c$ trees along $t$ mutual points adds $t-c$ cycles, since the full marked support is connected. The same count applies if a mutual point is singular on $W$. Resolving any nonnodal point with its exceptionals retained replaces the point by a tree, with one attachment for each original local branch. It preserves the cycle count. An ordinary self-node similarly gives a loop.
\end{proof}

\paragraph{Record 2.} Take $W=C_4$. The forest is connected, $m_0=2$, and $W$ meets precisely the disjoint curves $C_2,C_3$, each with total intersection two. Thus $t\ge2$ and $\sum(r_p-1)\le1$. Also $HW=4$, $W^2=8$, $\pa(W)=3$, and $W$ misses every contracted root. The anticanonical model $Z$ is the double plane $w^2=xz(y^2-xz)$. It is a quotient of $U_0=\PP^1\times\PP^1$ by the order-four automorphism $g(a,b)=(b,-a)$. In affine coordinates the map is
\[
   x=a^2b^2,\qquad y=(a^2+b^2)/2,\qquad z=1,\qquad
   w=ab(a^2-b^2)/2 .
\]
Globally the map to the plane squares the two coordinates on $\PP^1$ separately and takes their unordered pair, pulling back a line to bidegree $(2,2)$. The displayed section $w$ homogenizes to bidegree $(4,4)$ and distinguishes the two generic orbits over the plane. The induced finite birational map from the quotient to the normal double plane is therefore an isomorphism. Nontrivial stabilizers occur only when both $a,b$ belong to $\{0,\infty\}$. Their images are the two tacnodes and the intersection of the branch lines. The quotient is thus étale along $W$.

Pulling the cover back to the normalization $\PP^1$ of $W$ gives four degree-one components. Their images are distinct irreducible curves on $U_0$, each of bidegree $(i,j)$ with $2(i+j)=HW=4$. An irreducible reduced curve supported in a ruling fiber has fiber degree one, so each image has bidegree $(1,1)$ and is smooth. Locally over any point of $W$ its branches are consequently smooth. Two different branches at one point lift, in a common étale chart, to two different $(1,1)$ curves. Their local intersection multiplicity is at most their global intersection number two. Since $\sum(r_p-1)\le1$, there is at most one two-branch point and there are no points with more branches. The total genus defect is at most two, whereas $\pa(W)=3$ and its normalization is rational. This excludes record 2.

\subsection{Two maximal-rank K3 obstructions}
Here $W,L$ are marked curves with $L\cong\PP^1$ and $L^2=-1$. In record 4 let $(W,L)=(C_3,C_2)$. Removing $W$ gives $c=2$ trees. It meets two of their components once each and $L$ twice, with all three components disjoint. As $m_0=1$, the lemma forces a single point of contact with $L$ and every germ of $W$ is unibranch. In record 18 take $(W,L)=(C_4,C_1)$. The remaining graph is one tree, $m_0=1$, and $W$ meets the disjoint curves $C_1,C_3$ twice each. The same argument gives one point on each and only unibranch germs of $W$.

In record 18 take $U=T$. Hodge equality ($HW=4$, $W^2=8$) and rationality give $W\sim2H$. In record 4, $HW=5$ and $W^2=11$. The class $\ell=W-2H$ has $H\ell=1$, $\ell^2=-1$ and nonnegative intersection with every contracted root. It is represented by a smooth rational $(-1)$-curve. Indeed Riemann--Roch gives an effective divisor, since $(K_T-\ell)H<0$. Its degree-one component $E$ has $E^2=-1$ by Hodge index and adjunction. The rest $Z_0$ is supported on contracted roots. If $Z_0\ne0$, equality of the squares gives $\ell Z_0=Z_0^2/2<0$, a contradiction. Contract $\ell$ by $\beta:T\to U$. Since $W\ell=1$, its image remains smooth at the contracted point; $L\ell=0$. Writing $W$ for its image gives $W\sim -2K_U$ because $W_T+\ell=2(H+\ell)$. The following smooth rational configurations on $U$ are disjoint from $W$. In each row $L$ meets an end of one $A_2$ and the $A_1$ once and misses the other listed roots.
\begin{center}\small
\begin{tabular}{@{}rcccl@{}}\toprule
Record & $K_U^2$ & $g=\pa(W)$ & $\operatorname{rk}\Pic(U)$ & Roots used\\\midrule
4 & 3 & 4 & 7 & $A_2+A_2+A_1$\\
18 & 2 & 3 & 8 & $A_3+A_2+A_1$\\\bottomrule
\end{tabular}
\end{center}
These intersections follow directly from $G$. In record 4 discard the end met by $\ell$ in each original $A_3$. Only roots disjoint from $\ell$ enter the table.

Let $p:Y\to U$ denote the resolved double cover with branch $W$. A unibranch plane singularity of delta invariant $d\le4$ has multiplicity at most three. For multiplicity two it is $A_{2d}$. For multiplicity three the first Puiseux exponent relatively to a parameter $x=t^3$ is $4$ or $5$ after integral powers of $x$ are removed. Indeed an exponent $\ge7$ gives genus defect at least six; equivalently after one blowup a further triple point alone contributes three more. Both possible exponents are coprime to three and give the simple branches $E_6,E_8$. The classification of the simple plane singularities gives the respective double-cover Du Val diagrams and ranks $2d$ \cite[Section 0.4]{CDL}. Thus the exceptional lattice over the branch has total rank $2g$. The cover has trivial canonical bundle by the double-cover formula and crepant resolution. Its irregularity is zero by $p_{0*}\mathcal O=\mathcal O_U\oplus K_U$ for the finite double cover $p_0$ and rationality of the Du Val points. Hence $Y$ is a complex projective K3 and $\operatorname{rk}\NS(Y)\le20$ \cite[Ch.~17, \S1]{Huy}.

The following three subspaces of $\NS(Y)_{\QQ}$ are orthogonal and nondegenerate. First take $p^*\Pic(U)_{\QQ}$. Each tree in the table is disjoint from the branch, so its inverse image consists of two disjoint copies. Choose signs consistently on each tree and take the differences $R_i^+-R_i^-$ as the second subspace. Their Gram matrix is twice the negative Cartan matrix. The branch exceptional curves form the third subspace. The sum of ranks is $7+5+8=20$ in record 4 and $8+6+6=20$ in record 18. They therefore span over $\QQ$.

The branch meets $L$ with multiplicity two at one point. Its double cover splits on $L\cong\PP^1$. The strict lifts $L^\pm$ are smooth rational curves. Put $\xi=L^+-L^-$. It is orthogonal to $p^*\Pic(U)$. Its pairings with the root differences vanish except for $\pm2$ at an $A_2$ end and at the $A_1$. The square of its projection to the second subspace is
\[
                  -2\left(\frac23+\frac12\right)=-\frac73.
\]
If the contact point is smooth on $W$, the two lifts meet transversely once, giving $\xi^2=-6$ by adjunction. Its third projection is zero, an impossibility.

If the point is singular on $W$, the total intersection two forces a multiplicity-two cusp transverse to $L$. Write it as $y^2=x^{2d+1}$. In the covering surface $uv=x^{2d+1}$ the two lifts meet opposite ends of the $A_{2d}$ chain, once transversely, and are disjoint on the resolution. Indeed $y$ parametrizes $L$. With $u,v$ proportional up to signs to $w-y,w+y$, one of them has order one on each lift, with opposite choices. In the first blowup the corresponding $u$- or $v$-chart is smooth there, and the exceptional is cut out by that order-one coordinate. The two end covectors therefore enter with opposite signs. The inverse $A_{2d}$ matrix gives squared projection $-2(2d-1)/(2d+1)$ on the third subspace. The actual $\xi^2=-4$ would require
\[
                4=\frac73+\frac{2(2d-1)}{2d+1}.
\]
For $d\le g\le4$ the right hand side is at most $35/9<4$. This excludes both records.

\subsection{Six contractions to the plane}
Write $C_i$ for principal components in the original marking and $E_j$ for the exceptional components there. Additional curves $L_i$ in the next table are represented by explicit integral vectors in the marked generators, supplied in \texttt{checks/plane\_classes.json}. The line criterion proved for $\ell$ above applies to each one. Direct products with $G$ verify that in each listed chain the last member has square $-1$, its predecessors square $-2$, and consecutive intersections are one. Distinct chains are disjoint. Contracting from the right gives seven smooth contractions and a smooth rational surface of Picard rank one and degree nine, hence $\PP^2$. A chain consists of free successive centers: a second blowup on the same exceptional strict transform would leave square at most $-3$. The proper centers in each row are called $A,B,C,\ldots$ in the displayed order.
\begin{center}\small
\begin{tabular}{@{}rl@{}}\toprule
Record & Ordered exceptional chains over the proper centers\\\midrule
7  & $(E_1,L_2);\ (L_3);\ (C_2);\ (E_3,E_4,L_5)$\\
9  & $(E_1,L_7);\ (E_2,L_5);\ (E_4,E_5,L_2)$\\
12 & $(L_1);\ (E_3,E_2,E_1,C_1);\ (E_5,L_6)$\\
17 & $(E_4,E_5,L_2);\ (E_2,L_4);\ (C_1,L_5)$\\
22 & $(E_1,C_1,L_3);\ (E_4,E_3,E_2,L_6)$\\
27 & $(E_3,L_4);\ (E_1,L_5);\ (L_7);\ (L_8);\ (L_9)$\\\bottomrule
\end{tabular}
\end{center}
For a noncontracted curve $J$, let $a_i$ be its intersection with the $i$th member of one chain. Its plane multiplicities at the successive centers are $m_i=\sum_{j\ge i}a_j$. Its plane degree is $(HJ+\sum m_i)/3$, summing over all centers. The table gives the degree and the multiplicity strings for the curves used. Digits in the same string belong to one proper center and its successors. A string of zeroes is abbreviated by a dash.
\begin{center}\small
\begin{tabular}{@{}rl p{0.69\linewidth}@{}}\toprule
No. & & Curve, plane degree, and multiplicity strings\\\midrule
7 && $C_1:2(10,1,-,111)$, $C_3:4(11,1,2,111)$, $E_2:1(-,1,1,100)$, $E_5:1(11,1,-,-)$, $E_6:2(11,-,1,111)$.\\
9 && $C_1:3(21,11,111)$, $C_2:4(22,21,111)$, $C_3:1(-,-,-)$, $E_3:1(-,11,100)$, $E_6:1(-,-,111)$, $L_4:1(11,-,-)$.\\
12 && $C_2:2(1,1111,-)$, $C_3:4(1,1111,21)$, $E_4:1(1,-,11)$, $E_6:2(-,1111,11)$.\\
17 && $C_3:2(111,11,-)$, $C_4:4(111,11,21)$, $E_1:1(-,11,10)$, $E_3:1(100,-,11)$.\\
22 && $C_2:2(110,1110)$, $C_3:5(221,2222)$, $C_4:1(-,-)$, $E_5:1(111,-)$.\\
27 && $C_1:1(-,10,1,-,-)$, $C_2:2(11,-,-,1,1)$, $C_3:2(-,11,1,1,-)$, $C_4:2(11,11,-,-,1)$, $E_2:1(10,10,-,1,-)$, $E_4:1(11,-,1,-,-)$, $E_5:1(-,-,1,1,1)$.\\\bottomrule
\end{tabular}
\end{center}
Intersection divisors on a smooth plane conic can be read directly on its parameter line. Removing the common center contributions from the plane intersection divisor gives the residual divisor on its strict transform, which is isomorphic to the original conic. This also accounts for residual contacts infinitely near a proper center.

\subsection{Three incompatible plane contacts}
The prior graph tests give respectively four, one and one passing site expansions for records 9, 22 and 27. The script regenerates these and verifies each of the contact alternatives used here. All displayed plane equations are homogeneous unless an affine chart is specified.

\paragraph{Record 27.} Use $A=[1:0:0]$, $B=[0:1:0]$, $C=[0:0:1]$, $D=[1:1:0]$, $E=[1:1:1]$. These choices use the lines $ABD$, $AC$ and $CDE$ in the table. The direction over $A$ is $AC$; over $B$ it is $x=kz$. The direction $AB$ is impossible for $C_4$ by Bézout since $C_4$ also passes through $A$. The direction $BC$ is similarly impossible for $C_3$. Write $F=C_2$, $G=C_3$, $U=C_4$ for the smooth plane conics. The required contact of $C_1=\{x=0\}$ and $F$ is two, at a point on $U$, and $F,G$ have residual contact three. The incidence and tangents at the assigned centers give
\[
 F=xy-y^2+bz(y-z),\qquad U=xy-kyz+(k-1)z^2 .
\]
The first conic has discriminant $b(b-4)$ on $x=0$ and $b=0$ makes it reducible. At $b=4$ the contact is $[0:2:1]$, which on $U$ gives $k=-1$. Hence $G=-x^2+xy+yz+gxz$. Parametrize $F$ by $[(u-2)^2:u^2:u]$. Removing the required common center at $D$ leaves the homogeneous cubic whose affine form is
\[
      (g+5)u^3-4(g+5)u^2+(4g+32)u-16 .
\]
A triple contact, including one above $D$, requires a cube of a linear form. For its four coefficients $a,b',c,d$ one needs $b'^2-3ac=c^2-3b'd=0$. They equal $4(g-4)(g+5)$ and $16(g+2)^2$, which have no common zero. These homogeneous conditions include a root at infinity.

\paragraph{Record 22.} Write $Q=C_2=\{xz=y^2\}$, $W=C_3$, $\ell=C_4$, and take $A=[1:0:0]$, $B=[0:0:1]$. The line $E_5$ carries all three centers above $A$; as $Q$ passes the first two, it is the tangent $z=0$. At $B$ the four free centers follow $x=y^2+d y^3$ in $z=1$ to the specified order, with $d\ne0$ since $Q$ misses the fourth. A diagonal scaling preserving $Q,A,B$ sets $d=1$. The quintic multiplicities give a pencil spanned by
\begin{align*}
 P&=z(xy-xz+y^2)^2,\\
 Q_5&=x^3z^2-3x^2yz^2+x^2z^3+4xy^3z-2xy^2z^2-y^5+y^4z .
\end{align*}
The irreducible quintic can be scaled to $W=-(Q_5+\lambda P)$. The line $\ell$ misses the two centers, is tangent to $Q$ and has contact five with $W$. It has equation $x=2uy-u^2z$ with $u\ne0$ finite. Substitution at $z=1$ gives a monic quintic in $y$. Its coefficients must equal those of $(y-h)^5$. The five coefficient differences together with $vu-1$ generate the unit ideal in $\QQ[v,\lambda,h,u]$, as verified by a Gröbner basis in the source. The first and last differences are $5h-(2u+1)^2\lambda-8u-1$ and $h^5-\lambda u^4+u^6-u^4$. This excludes the unique site expansion.

\paragraph{Record 9.} Take $A,B,C$ to be the coordinate vertices in that order. They are noncollinear because the line $E_3=BC$ misses $A$. Scale the direction over $A$ to $y=z$ (line $L_4$), those over $C$ to the line $x=y$ ($E_6$), and use $BC$ at $B$. The marked $C_1$ is the cubic $U=xy^2-xz^2+yz^2$. The marked $C_2$ belongs to the pencil
\[
                    Q_4+\lambda zU,\qquad
 Q_4=x^2(y-z)^2-xyz^2+xz^3-yz^3.
\]
The omitted member $zU$ is reducible. These bases and that for 22 follow by linear equations: in local coordinates $t,v$, with $v=0$ following the given free centers, keep only monomials $t^iv^j$ satisfying $i+sj\ge m_1+\cdots+m_s$ for every initial segment of length $s$.

The line $C_3$ has triple contact with $U$ and misses the centers, so it is a smooth flex tangent. Parametrize $U$ by $[-u:u(u^2-1):u^2-1]$. Its Hessian restricts to $-8u(u-1)^3(u+1)^3(u^2+3)$. The two preimages $u=\pm1$ give the node, and the flex at $u=0$ is $C$. Thus $u=t$ with $t^2=-3$, and the tangent is $x=-y/8+3tz/8$. The remaining alternatives require either contact four on this line, or that $E_6\cap C_3$ belongs to the quartic and the restriction has a multiple zero. The restricted quartic $R(y)=(Q_4+\lambda zU)|_{x=(-y+3tz)/8,z=1}$ has leading coefficient $1/64$. The equations for $R=(y-h)^4/64$ have unit ideal over $\QQ(t)$. The second alternative requires $R(t/3)=0$, giving $\lambda=2-t/3$; the resulting quartic has gcd one with its derivative. The conjugate choice of $t$ gives the conjugate contradiction.

\subsection{Projection from a double point}
In records 7, 12 and 17 a smooth marked plane conic $Q$ and a marked integral plane quartic $W$ meet at several assigned centers. On $T$, $\pa(W)=2$ and its normalization is rational. In 12 and 17 the earlier ramification obstruction forces a single $A_4$ cusp \cite{NineQuartic}. In 7 the thirteen passing expansions give either two ordinary cusps or one $A_4$. Indeed there are two multiplicity-two centers for the genus defect. When distinct, the strict curve is tangent to each first exceptional. When successive, the strict transform at the second blowup is tangent to its exceptional, so the double branch is unibranch of defect two. These assertions, and the incidence statements used in this section, are checked against every passing expansion.

The plane quartic has multiplicity two at $C$ and at most one at every other center including any later one above $C$. Blowing up once at $C$ therefore gives a curve isomorphic to the marked $W$ on $T$: all further blowups occur off it or at its smooth points. Projection from $C$ on this first blowup is finite of degree two on the strict quartic, since the quartic is integral and contains no fiber. After translating $C$ to the origin, write its equation
\[
             A_2(X,Y)z^2+A_3(X,Y)z+A_4(X,Y)=0,\qquad
             \Delta=A_3^2-4A_2A_4 .
\]
The subscripts here give polynomial degrees. Each fiber is a nonzero binary quadratic, so the binary sextic $\Delta$ gives its discriminant even where the affine leading coefficient vanishes. Locally at a ramified fiber, completing the square gives $v^2=\Delta$ up to units. A cusp $A_{2d}$ on $W$ thus requires a zero of order $2d+1$ on the direction line. Two cusps have distinct images, because each uses an entire degree-two fiber. It follows that a single $A_4$ requires a quintuple root and two $A_2$ cusps require $\Delta$ to be a scalar multiple of a cube of a binary quadratic.

Set $Q=xz-y^2$ and $r(u)=[u^2:u:1]$. To specify each quartic use its trace on $r(u)$ and add $Q S$ for a general quadratic
\[
 S=ax^2+bxy+cxz+dy^2+eyz+fz^2.
\]
A fixed lift $T(s)$ of a trace $s=\sum_{i=0}^5 s_i u^i$ is obtained by taking its coefficients against $z^4,yz^3,xz^3,xyz^2,x^2z^2,x^2yz$. Trace scalars can be normalized since $W$ does not contain $Q$.

\paragraph{Record 12.} Put $B=r(\infty)$, $A=r(0)$. All four centers over $B$ lie on $Q=C_2$. The conic $E_6$ follows these four centers and passes through $C$ tangent to $AC=E_4$. It has equation $Q+\lambda z^2$. Since $C$ is off $Q$ it has $z\ne0$. At $C=(x_0,y_0,1)$, requiring the tangent to contain $A$ gives $x_0=2y_0^2$, $y_0\ne0$. Scale to $C=(2,1,1)$. All three remaining intersections of $Q$ and $W=C_3$ lie on the terminal exceptional $C_1$ over $B$. Therefore their plane intersection has order seven at $B$ and one at $A$. We can write $W=yz^3+QS$. Translate by $X=x-2z$, $Y=y-z$. Impose double multiplicity at $C$ and $A_2(2,1)=0$ for the direction $CA$. These are four linear equations with $a,b$ free.

In the chart $Y=1$ the first five Taylor equations $\partial_u^i\Delta(u,1)=0$ for $0\le i\le4$ generate the unit ideal in $\QQ[a,b,u]$. In the chart at $[1:0]$ the five equations $\partial_Y^i\Delta(1,0)=0$ generate $(a,b)$. At $a=b=0$ the discriminant is $Y^6$, which is a square and cannot give the required integral covering with a quintuple root. This exhausts the direction line.

\paragraph{Record 17.} Now $Q=C_3$, $W=C_4$, $A=r(\infty)$, $B=r(0)$. The line $BC=E_1$ is tangent at $B$; $AC=E_3$ gives the direction of the second center over $C$ and is not the tangent of $Q$ at $A$. Hence $C=(0,1,1)$ after scaling: it is on $x=0$ away from $B$ and the intersection of the two conic tangents. For the $A_4$ expansions all three residual intersections of $W$ with $Q$ coincide. The trace is $s=u^2(u-h)^3$ for finite $h$, and $s=u^2$ for $h=\infty$. Write $W=T(s)+QS$. Translate by $X=x$, $Y=y-z$, impose the double point and $A_2(1,0)=0$. These four equations leave parameters $c,f$.

On the fiber $BC$ the quartic has multiplicity two at $C$ and tangency at the smooth point $B$. Bézout implies these contributions are exact. After blowing up $C$, $B$ is therefore a smooth point of simple ramification. Its direction is $X=0$. Thus $\Delta=XR_5$, and the quintuple root must come from a fifth power $R_5$. The coefficient of $X^5$ in $R_5$ is $(h-1)^6$ for finite $h$, or one for $h=\infty$. If it is nonzero, write $R_5=\alpha(X+kY)^5$. The next two coefficients determine $c$ and $f$ successively, with only constant factors and powers of $h-1$ in denominators for the finite chart. For finite $h\ne1$, the three pairwise resultants in $k$ of the last three equations, after clearing those denominators and removing powers of $h-1$, have monic gcd $(h-1)^8$. At $h=\infty$ the last three univariate equations have gcd one. At $h=1$ the only possible nonzero pure power is a multiple of $Y^5$. Its coefficient equations force $4c-f^2-12=f^3=0$. The resulting quartic is $x(y-z)^3$. This excludes 17.

\subsection{Two possible cusp configurations in record 7}
Let $Q=C_1$, $W=C_3$, $D=r(\infty)$, $B=r(0)$ and $A=r(1)$. The lines $BCD$ and $AB$ are $E_2,E_5$ respectively. The conic $E_6$ meets $Q$ at $D$ to order three and at $A$ once. It lies in $yz-z^2+\lambda Q$; its tangency to $AB$ at $A$ gives $\lambda=1$. The second intersection with $BD=\{y=0\}$ is $C=(1,0,1)$. The conic $Q$ and $W$ have one residual triple intersection, including the possibility that the triple is at a cusp. At the simple exceptional $C_2$ over $C$, either all of $W\cdot C_2=2$ lies at one point or one of the two points lies on $E_6$. To see these statements directly from the site descriptions, a multiplicity-two branch on the conic that still meets it after blowup contributes at least three; a multiplicity-two point on $C_2$ already uses its total intersection. The script tests these alternatives on all thirteen expansions.

The trace of $W$ is $s=u(u-1)(u-h)^3$, or $s=u(u-1)$ for infinite $h$. The finite value $h=1$ is impossible because $W$ is smooth at $A$ with tangent $AB$, transverse to $Q$ there. Impose a double point at $C$ and tangency to $AB$ at $A$ on $T(s)+QS$. The resulting four linear equations leave $e,f$ free. In the coordinates $X=x-z$, $Y=y$ at $C$ the tangent direction of $E_6$ is $X+Y=0$. Write the cone of $W$ as $A_0X^2+B_0XY+qY^2$. Its coefficients with trace normalized to one are
\[
\begin{array}{c|lll}
 & A_0 & B_0 & q\\\hline
h\text{ finite}& f-h^3-3h^2&-e-2h^3-3h^2-3h&-h^3-3h\\
h=\infty&f+1&2-e&1 .
\end{array}
\]
The restriction to $y=0$ is $A_0xz(x-z)^2$, hence $A_0\ne0$ by irreducibility. Renormalize to $A_0=1$, allowing the trace to acquire a scalar $\kappa$. The cone then has the form $(X+\rho Y)(X+jY)$, with $\rho=1$ if it contains the $E_6$ direction and $\rho=j$ if it is repeated. When $q\ne0$, $\kappa=\rho j/q$ and $j\ne0$. The other two coefficients in the table give the rescaled $e,f$ linearly. For example, at finite $h$ these become
\[
 e=-(\rho+j)-(2h^3+3h^2+3h)\kappa,\qquad f=1+(h^3+3h^2)\kappa.
\]
When $q=0$, we must have $j=0$ and allow $\kappa$ arbitrary. This covers all cones. With this normalization the leading $X^6$ coefficient of $\Delta$ is one before clearing denominators.

For a quintuple root of a binary sextic the self-transvectants of orders four and six vanish. Indeed a change of variables puts the sextic in the span of $X^6,X^5Y$. Applying $(\partial_X\partial_{Y'}-\partial_Y\partial_{X'})^m$ to the product of the two copies gives zero for $m\ge3$ on the diagonal, since the total degree in $Y,Y'$ is at most two. This condition is preserved under invertible linear changes of coordinates. For two cusps use the coefficient equations for a cube. If $\Delta=\sum a_i X^{6-i}Y^i$, then the first three coefficients give the putative quadratic $X^2+lXY+vY^2$ uniquely, with $l=a_1/(3a_0)$ and $v=a_2/(3a_0)-l^2$. Compare the remaining four coefficients.

For finite $h$ with $h(h-1)(h^2+3)\ne0$, take the corresponding equations after substitution and clear denominators. Remove only nonzero monomial factors in $j,h,h-1,h^2+3$ and nonzero constants. In each row take resultants in $j$ of the equation of least $(\deg_j,\deg_h)$ with all the others. Their monic gcds are
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Tangent cone at $C$ & One $A_4$ & Two $A_2$\\\midrule
Contains $X+Y$ & $(h^2+3)^{12}$ & $h^3(h^2+3)^{12}$\\
Repeated & $h^7(h^2+3)^{10}$ & $h^{33}(h^2+3)^{20}$\\\bottomrule
\end{tabular}
\end{center}
None vanishes in this chart. At $h=\infty$ the gcd in $j$ is one in all four cases after dropping unit factors. At $h=0$ or $h^2=-3$ use $j=0$ and the independent variable $\kappa$; the four univariate gcds are one at each value, over $\QQ$ or $\QQ(\sqrt{-3})$. All these tests are necessary identities over exact fields; a repeated or higher order branch at infinity is included by homogeneity. This excludes record 7 and completes the proof at $7/4$.

\subsection{The interval and the second endpoint}
For this section $T$ again denotes the minimal resolution of the ample model in the general reduction, of unrestricted degree. Let $P=\pi^*L$ be the nef pullback of the ample divisor $L=2K_Y+B$, $P^2=V$, $k=K_TP$. The fractional exceptional blocks have types $A_{r-1}$, with index multiset $\calR$. Set $\sigma=\sum 1/r$, $R_0=\sum(r-1)$, $C_0=10+P_1-k$. The previous inputs give \cite[Sections 1 and 5]{DoublePlanes}
\begin{gather*}
 V=k-2+2P_1+\sum_{r\in\calR}(1-1/r),\quad
 -4V/3\le k<V/2,\quad k\ge-P_1,\quad 1\le P_1\le4,\\
 R_0< C_0,\qquad \#\{r:p\mid r\}\le\min(C_0-R_0,V+\sigma-2k)
 \quad(p\text{ prime}),\qquad n=\operatorname{rk}\Pic(T)\le C_0 .
\end{gather*}
In particular the primitive fractional lattice in the unimodular $\Pic(T)$ has $p$-length at most $n-R_0$.

Here is the short finite enumeration. For $7/4<V\le11/6$ the only possibilities for $(k,P_1)$ are $(-2,2),(-1,1),(-1,2),(0,1)$: $k$ is $-2,-1,0$ and the integer term in the volume formula cannot exceed one. For each pair form every nondecreasing partition $d_1+\cdots+d_s<C_0$ and substitute $r_i=1+d_i$. In $(7/4,9/5)$ the only result even before the prime test is
\[
            (V,k,P_1,\calR)=(53/30,-1,1,(2,3,5,5)).
\]
Here $R_0=11$ and $C_0=12$, but the $5$-part needs two generators. At $9/5$ the prime test leaves the four profiles below; it discards $(2,4,4,5)$ and $(3,3,3,5)$ at $(-1,1)$. In $(9/5,11/6)$ the partition enumeration is empty even before the prime test.
\begin{center}\small
\begin{tabular}{@{}ccll@{}}\toprule
$k$ & $P_1$ & $\calR$ at $9/5$ & Obstruction\\\midrule
$-2$ & 2 & $(2,2,5)$ & Full rational Gram determinant $-8$\\
$-1$ & 1 & $(2,2,2,2,5)$ & No unimodular marked lattice\\
$-1$ & 2 & $(5)$ & No unimodular cut on the unique surviving cycle\\
0 & 1 & $(2,2,5)$ & Only disconnected boundary survives the Smith test\\\bottomrule
\end{tabular}
\end{center}

\paragraph{The critical divisor when $k=-2$.}
Here $L(K_Y+L)=V-2<0$, so the threshold input supplies an effective $F_T\sim(q-1)K_T+q\lceil P\rceil$, $q=4$ or $6$. Its image $F$ satisfies $F\equiv(q-1)K_Y+qL$ and $LF=6/5$ or $4/5$ respectively. Hodge gives $K_T^2\le\lfloor 4/V\rfloor=2$, so $K_TF_T=(q-1)K_T^2-2q\le-2$. Exceptional components have nonnegative canonical intersection. We prove $K_T^2=2$ by controlling the others.

For a nonexceptional irreducible component $C'$ with $K_TC'<0$ put $C=\pi_*C'$, $z=LC>0$. Adjunction gives $C'^2\ge-1$. The correction $C^2-C'^2$ is the sum of positive inverse intersection forms of the exceptional blocks on their contact columns, and $C^2\le z^2/V$. For $z<1$ its fractional-block contribution is at least $z$: a contact at the $j$th vertex of $A_{r-1}$ costs at least $j(r-j)/r$, and the sum of the residues $(r-j)/r$, with multiplicity, is congruent to $z$ modulo $\mathbb Z$. Hence $C'^2=K_TC'=-1$ for $z<1$.

Suppose $z<1/2$. Its correction budget is $1+z^2/V<41/36$. The two $A_1$ blocks alone yield only residues zero or $1/2$. On the $A_4$ block an interior contact costs at least $6/5$; an end costs $4/5$ and cannot occur together with an $A_1$ contact. Two contacts on $A_4$ exceed the budget. The only residue in $(0,1/2)$ is therefore $z=1/5$ from one end of $A_4$. At that degree the total budget drops to $46/45$, excluding any further integral contact, which costs at least $1/3$. Consequently $C^2=-1/5$, $K_YC=-1$. If $C$ occurs with coefficient $a$ in $F$, then $FC\ge -a/5$ by positivity of intersections of distinct curves on this quotient surface. But $FC=q/5-(q-1)$, giving $a z\ge(q-1)-q/5>LF$ for both $q$. This is impossible.

Thus each contribution $-1$ of degree below one costs at least $1/2$. For $1\le z\le6/5$ we have $C'^2\le z^2/V\le4/5$, so its canonical contribution is at least $-2$. At $q=6$ the total degree $4/5$ cannot supply $-2$. At $q=4$ the degree $6/5$ allows at most two contributions of size one or one component of degree at least one. It follows that $K_TF_T\ge-2$, hence $K_T^2=2$.

Now $\Pic(T)$ has rank eight. The six fractional roots have determinant $20$ and are orthogonal to both $K_T$ and $P$. The Gram determinant of these eight rational vectors is
\[
         20\det\begin{pmatrix}2&-2\\-2&9/5\end{pmatrix}=-8 .
\]
The ambient integral Picard lattice has determinant $-1$. Two rational bases have determinants differing by a rational square, whereas $8$ is not one. This excludes the first profile.

\paragraph{The boundary lattice in the other three profiles.}
We apply the full boundary Gram enumeration from \cite[Section 5]{DoublePlanes}. For clarity the principal curves are labeled by positive integers $j_i$ summing to $V+\sigma-2k$, with degrees $j_i-\sum_{r\text{ at }i}1/r>0$. Distribute indices and integral exceptional chains, arithmetic genera, and nonnegative pair intersections under the genus and rank budget. The Hodge test on the Schur complement and the unit Smith factors of the full Gram matrix are necessary. Next require connected support, and at most $b-\rho(Y)$ forced cycles, where $b$ counts principal curves. The supplied implementation is the original enumerator, with the rational volume, profiles and rank limits for this endpoint; it applies the same intersection and rank identities. See \cite{DoublePlanes} for their derivations.

If $k=0$, Hodge on $P^\perp$ gives $K_T^2<0$ because a smooth rational surface has numerically nontrivial canonical class. Hence $n\ge11$, and $C_0=11$. For the four index-two blocks with $k=-1$, the $2$-length is four and $R_0=8$, giving $12\le n\le C_0=12$. For the singleton index five, $K_T^2\le 5/9$ gives $10\le n\le13$. The entries in the table respectively count labeled Smith passes, connected labeled passes, distinct remaining records after the enumerator's numerical filters, and records after the forced-cycle test.
\begin{center}\small
\begin{tabular}{@{}llrrrrr@{}}\toprule
$k$ & $\calR$ & $n$ & Smith & Connected & Distinct & After cycles\\\midrule
0 & $(2,2,5)$ & 11 & 1 & 0 & 0 & 0\\
$-1$ & $(2,2,2,2,5)$ & 12 & 0 & 0 & 0 & 0\\
$-1$ & $(5)$ & 10 & 39 & 39 & 10 & 1\\
$-1$ & $(5)$ & 11 & 6 & 0 & 0 & 0\\
$-1$ & $(5)$ & 12 or 13 & 0 & 0 & 0 & 0\\\bottomrule
\end{tabular}
\end{center}
In the last remaining record there are four principal curves $C_1,C_2,C_3,C_4$ and $\rho(Y)=3$. The only direct intersections are $C_1C_2=C_1C_3=1$. Two integral canonical chains of lengths one and two connect $C_1$ to $C_4$; a fractional $A_4$ chain attaches to $C_4$. Thus there is exactly one cycle. All intersections are simple and the graph contains no triangle, so there are no coincident triple points. Only $C_2,C_3$ have positive arithmetic genus, each one. Either would add a cycle if it had two branches anywhere. Since $m_0=1$ already, both are unibranch; resolving a cusp adds a tree. The five vertices on the existing cycle consequently remain the sole route on which the mandatory cut can occur.

The primitive relation in the ordered generators is $(0,-1,1,0,0,0,0,0,0,0,0)$. Every component of the cycle has coefficient zero. Subdividing its edges at retained nodes preserves the zero labels. Any cut therefore has relation coefficient zero. For an integral homology plane the one deleted edge must yield a relation coefficient of absolute value one \cite[cut and determinant lemmas]{DoublePlanes}. As a separate check, resolving the possible sites for all ten rank-ten records directly, before applying the preliminary cycle filter, yields exactly one graph and zero admissible cuts. This final contradiction excludes the singleton index profile and completes the exclusion of $9/5$.

\paragraph{Next arithmetic endpoint and scope.}
After the two exclusions the first volume passing the displayed partition and prime tests is $11/6$. At that volume these tests give
\[
\begin{array}{ccl}
 k & P_1 & \calR\\\hline
 -2&2&(2,2,6),\ (2,3,3)\\
 -1&1&(2,2,2,3,3),\ (3,3,4,4)\\
 -1&2&(6)\\
 0&1&(2,2,6),\ (2,3,3).
\end{array}
\]
These seven entries are numerical possibilities before new geometric restrictions at $11/6$. Their realizability is unresolved here. The vanishing consequence for $V<11/6$ depends on the earlier reductions, in particular the passage from any nonzero multiple to a big adjoint divisor. The result does not settle the general negativity conjecture.

\section*{Source and verification material}
The ancillary material includes the individual working versions of the integrated proofs, the extended plane-model work, the shorter non-big proof, the low-volume series, the rational-fibre obstruction, the orbit estimates, and the earlier results cited in Sections~\ref{sec:effective-tests} and~\ref{sec:alternate}. The files identified in the supplementary index preserve their local numbering. Separate exact checks cover the marked dual Hesse lattice, the rational-model computations and the integral ample-model records. The explicit assumptions of the polar calculations and the source of each finite classification are recorded in the corresponding sections.


\begin{thebibliography}{99}
\bibitem{AKMW} D. Abramovich, K. Karu, K. Matsuki and J. W{\l}odarczyk, \emph{Torification and factorization of birational maps}, J. Amer. Math. Soc. \textbf{15} (2002), 531--572. \href{https://doi.org/10.1090/S0894-0347-02-00396-X}{doi:10.1090/S0894-0347-02-00396-X}.

\bibitem{DeligneHodgeII} P. Deligne, \emph{Th\'eorie de Hodge. II}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{40} (1971), 5--57. \href{https://doi.org/10.1007/BF02684692}{doi:10.1007/BF02684692}.

\bibitem{LazMI} R. Lazarsfeld, \emph{A short course on multiplier ideals}, 2009. \href{https://arxiv.org/abs/0901.0651}{arXiv:0901.0651}.

\bibitem{LiPeternellCell} P. Li and T. Peternell, \emph{Compactification of homology cells, Fujita's conjectures and the complex projective space}, Math. Ann. (2026). \href{https://doi.org/10.1007/s00208-026-03354-3}{doi:10.1007/s00208-026-03354-3}.

\bibitem{McLeanKal} M. McLean, \emph{Lefschetz fibrations and symplectic homology}, Geom. Topol. \textbf{13} (2009), 1877--1944. \href{https://doi.org/10.2140/gt.2009.13.1877}{doi:10.2140/gt.2009.13.1877}.

\bibitem{RudinPolydiscs} W. Rudin, \emph{Function Theory in Polydiscs}, W. A. Benjamin, New York, 1969.

\bibitem{Aguilar} R. Aguilar Aguilar, \emph{Arrangements, homology planes
and fundamental groups}, Osaka J. Math. \textbf{62} (2025), no.~2, 233--279.
\href{https://doi.org/10.18910/101128}{doi:10.18910/101128}.

\bibitem{AkyolD} A. Akyol and A. Degtyarev, \emph{Geography of irreducible plane sextics}, Proc. Lond. Math. Soc. (3) \textbf{111} (2015), 1307--1337. \href{https://doi.org/10.1112/plms/pdv053}{doi:10.1112/plms/pdv053}.

\bibitem{AD} M. Artebani and I. Dolgachev, \emph{The Hesse pencil of plane
cubic curves}, Enseign. Math. (2) \textbf{55} (2009), no.~3--4, 235--273.
\href{https://arxiv.org/abs/math/0611590}{arXiv:math/0611590}.

\bibitem{Barth} W. Barth, \emph{K3 surfaces with nine cusps},
Geom. Dedicata \textbf{72} (1998), 171--178.
\href{https://arxiv.org/abs/alg-geom/9709031}{arXiv:alg-geom/9709031}.

\bibitem{Cat} F. Catanese, \emph{Fibred surfaces, varieties isogenous
to a product and related moduli spaces}, Amer. J. Math.
\textbf{122} (2000), 1--44.

\bibitem{coble} I. Dolgachev and S. Kond\=o, \emph{Enriques Surfaces II}, Springer, 2025, Chapter 4, Rational Coble Surfaces, 283--366. \href{https://doi.org/10.1007/978-981-96-1513-1_4}{doi:10.1007/978-981-96-1513-1\_4}.

\bibitem{FZ} H. Flenner and M. Zaidenberg, \emph{$\QQ$-acyclic surfaces
and their deformations}, Contemp. Math. \textbf{162} (1994), 143--208.

\bibitem{Huy} D. Huybrechts, \emph{Lectures on K3 Surfaces},
Cambridge University Press, 2016.

\bibitem{KM} J. Koll\'ar and S. Mori, \emph{Birational Geometry of Algebraic Varieties}, Cambridge Tracts in Mathematics \textbf{134}, Cambridge University Press, 1998.

\bibitem{Liana} P. Liana, \emph{On maximizing line arrangements in the complex plane},
Ann. Univ. Paedagog. Crac. Stud. Math. \textbf{23} (2024), 13--17.
\href{https://doi.org/10.2478/aupcsm-2024-0002}{doi:10.2478/aupcsm-2024-0002}.

\bibitem{matsusaka} T. Matsusaka, \emph{Polarized varieties with a given Hilbert polynomial}, Amer. J. Math. \textbf{94} (1972), 1027--1077. \href{https://doi.org/10.2307/2373563}{doi:10.2307/2373563}.

\bibitem{MT} M. Miyanishi and S. Tsunoda, \emph{Absence of the affine lines on the homology planes of general type}, J. Math. Kyoto Univ. \textbf{32} (1992), no.~3, 443--450. \href{https://doi.org/10.1215/kjm/1250519486}{doi:10.1215/kjm/1250519486}.

\bibitem{Palka11} K. Palka, \emph{Exceptional singular $\QQ$-homology planes},
Ann. Inst. Fourier (Grenoble) \textbf{61} (2011), no.~2, 745--774.
\href{https://doi.org/10.5802/aif.2628}{doi:10.5802/aif.2628}.

\bibitem{Palka} K. Palka, \emph{Recent progress in the geometry of
$\QQ$-acyclic surfaces}, CRM Proc. Lecture Notes \textbf{54} (2011),
271--287. \href{https://arxiv.org/abs/1003.2395}{arXiv:1003.2395}.

\bibitem{Palka15preprint} K. Palka, \emph{Cuspidal curves, minimal models
and Zaidenberg's finiteness conjecture},
\href{https://arxiv.org/abs/1405.5346v2}{arXiv:1405.5346v2} (2015).
The reference to Conjecture 4.7 uses this preprint version.

\bibitem{Pelka} T. Pe{\l}ka, \emph{Smooth $\QQ$-homology planes
satisfying the negativity conjecture}, J. Lond. Math. Soc.
\textbf{108} (2023), 1193--1274.
\href{https://doi.org/10.1112/jlms.12779}{doi:10.1112/jlms.12779}.
Numbering follows \href{https://arxiv.org/abs/2111.09778v2}{arXiv:2111.09778v2}.

\bibitem{SS} M. Sch\"utt and T. Shioda, \emph{Elliptic surfaces},
Adv. Stud. Pure Math. \textbf{60} (2010), 51--160.
\href{https://arxiv.org/abs/0907.0298}{arXiv:0907.0298}.

\bibitem{tD} T. tom Dieck, \emph{Linear plane divisors of homology planes},
J. Fac. Sci. Univ. Tokyo Sect. IA Math. \textbf{37} (1990), no.~1, 33--69.

\bibitem{TD92} T. tom Dieck, \emph{Optimal rational curves and homotopy planes}, Bol. Soc. Mat. Mexicana (2) \textbf{37} (1992), 115--138. See Conjecture 1.1 and the distinction between integral and rational homology following it.

\bibitem{tDP} T. tom Dieck and T. Petrie, \emph{Arrangements of lines with
tree resolutions}, Arch. Math. (Basel) \textbf{56} (1991), no.~2, 189--196.
\href{https://doi.org/10.1007/BF01200350}{doi:10.1007/BF01200350}.

\bibitem{Ye} F. Ye, \emph{Classification of moduli spaces of arrangements of nine projective lines}, Pacific J. Math. \textbf{265} (2013), 243--256. \href{https://doi.org/10.2140/pjm.2013.265.243}{doi:10.2140/pjm.2013.265.243}.

\bibitem{Fujino} O. Fujino, \emph{Minimal model theory for log
surfaces}, Publ. Res. Inst. Math. Sci. \textbf{48} (2012), 339--371.
\url{https://arxiv.org/abs/1001.3902}.

\bibitem{GM} R. V. Gurjar and M. Miyanishi, \emph{Affine lines on
logarithmic $\mathbb Q$-homology planes}, Math. Ann. \textbf{294}
(1992), 463--482.

\bibitem{Langer} A. Langer, \emph{Logarithmic orbifold Euler
numbers of surfaces with applications}, Proc. London Math. Soc.
(3) \textbf{86} (2003), 358--396.
\url{https://arxiv.org/abs/math/0012180}.

\bibitem{PalkaPelka} K. Palka and T. Pe\l ka, \emph{Classification
of planar rational cuspidal curves II. Log del Pezzo models},
Conjecture 1.1. \url{https://arxiv.org/abs/1810.08180}.

\bibitem{Pe} T. Pe\l ka, \emph{Smooth $\mathbb Q$-homology planes
satisfying the Negativity Conjecture}, J. London Math. Soc.
\textbf{108} (2023), 1193--1274.
\url{https://arxiv.org/abs/2111.09778}.

\bibitem{Nonbig} Ma Yicen, \emph{Plane models, automorphisms,
negativity and rigidity of homology planes}, 92-page working
version, Section 19, December 2026.

\bibitem{Zeros} Ma Yicen, \emph{Canonical zeros in a separated
polar model for the Palka Negativity Conjecture}, working
manuscript, 10 December 2026.

\bibitem{Mixed} Ma Yicen, \emph{Mixed canonical signs and two
sections of the half-boundary adjoint}, working manuscript,
10 December 2026.

\bibitem{One} Ma Yicen, \emph{One section and a rank-difference-zero
model in the Palka Negativity Conjecture}, working manuscript,
10 December 2026.

\bibitem[M07]{Extended} Ma Yicen, \emph{Plane models, automorphisms, negativity and rigidity of homology planes}, 192-page working version, December 2026.

\bibitem[M02]{MainRecord} Ma Yicen, \emph{Cyclic covers and the integral case of Palka negativity}, 19-page working version, December 2026.

\bibitem[M08]{M08} Ma Yicen, \emph{A sixth-multiple test for Palka negativity on integral homology planes}, working manuscript, December 2026.

\bibitem[M09]{M09} Ma Yicen, \emph{The second multiple in Palka's negativity conjecture for integral homology planes}, working manuscript, December 2026.

\bibitem[M10]{M10} Ma Yicen, \emph{A third-multiple test for integral homology planes and an exclusion for nonic plane boundaries}, working manuscript, December 2026.

\bibitem[M11]{M11} Ma Yicen, \emph{Excluding volumes below one in Palka's negativity conjecture for integral homology planes}, working manuscript, December 2026.

\bibitem[M12]{M12} Ma Yicen, \emph{The first multiple and a volume gap in Palka's negativity conjecture for integral homology planes}, working manuscript, December 2026.

\bibitem[M13]{M13} Ma Yicen, \emph{The half-boundary adjoint on the plane and on ruled surfaces}, working manuscript, December 2026.

\bibitem[M14]{M14} Ma Yicen, \emph{Boundary residues on integral homology planes}, working manuscript, December 2026.

\bibitem[M15]{M15} Ma Yicen, \emph{Anticanonical completions and normal orders on homology planes}, working manuscript, December 2026.

\bibitem[M16]{M16} Ma Yicen, \emph{Pole pencils and the half-boundary adjoint on integral homology planes}, working manuscript, December 2026.

\bibitem[M17]{M17} Ma Yicen, \emph{Disjoint punctured lines and the half-boundary adjoint}, working manuscript, December 2026.

\bibitem[M18]{M18} Ma Yicen, \emph{Three disjoint punctured lines on a rational homology plane}, working manuscript, December 2026.

\bibitem[M19]{M19} Ma Yicen, \emph{Two punctured lines on a homology plane: Monodromy and the locus of nonproperness}, working manuscript, December 2026.

\bibitem[M20]{M20} Ma Yicen, \emph{Pencils from two disjoint punctured lines on an integral homology plane}, working manuscript, December 2026.

\bibitem[M21]{M21} Ma Yicen, \emph{Two disjoint punctured lines and half-boundary vanishing on an integral homology plane}, working manuscript, December 2026.

\bibitem[M22]{M22} Ma Yicen, \emph{Cycle localization and cohomological obstructions in the polar model}, working manuscript, December 2026.

\bibitem[M23]{M23} Ma Yicen, \emph{Canonical cycles and boundary sections for integral homology planes}, working manuscript, December 2026.

\bibitem[M24]{M24} Ma Yicen, \emph{Cyclic-cover units and exclusion of the elliptic polar branch}, working manuscript, December 2026.

\bibitem[M25]{M25} Ma Yicen, \emph{Cyclic-cover units without irregularity assumptions and higher-genus constraints in the Palka programme}, working manuscript, December 2026.

\bibitem[M26]{M26} Ma Yicen, \emph{Prime-power cyclic covers and degree bounds in the Palka programme}, working manuscript, December 2026.

\bibitem[M27]{M27} Ma Yicen, \emph{Picard maximality and cyclic Albanese quotients in the Palka programme: General-type exclusions, invariant line bundles, and the positive ADE boundary}, working manuscript, December 2026.

\bibitem[M28]{M28} Ma Yicen, \emph{Intermediate cyclic covers and Albanese obstructions in the Palka programme: Elimination of Kodaira dimension zero and irregularity two}, working manuscript, December 2026.

\bibitem[M29]{M29} Ma Yicen, \emph{Trace-zero covers and E$_8$ boundary rigidity in the Palka programme: Albanese boundary independence and properly elliptic obstructions}, working manuscript, December 2026.

\bibitem[M30]{M30} Ma Yicen, \emph{Elliptic covering degrees and boundary periods in the Palka programme: Minimal pencils, marked Jacobians, and actual root lattices}, working manuscript, December 2026.

\bibitem[M31]{M31} Ma Yicen, \emph{Cusps and section collisions in the Palka programme: Exclusions from deck actions and integral height lattices}, working manuscript, December 2026.

\bibitem[M32]{M32} Ma Yicen, \emph{Fixed fibres and additive periods in the Palka programme: Cyclic actions and primitive specialization periods}, working manuscript, December 2026.

\bibitem[M33]{M33} Ma Yicen, \emph{The genus-one boundary obstruction in the Palka programme: Actual boundary markings, additive periods, and cyclic-cover refinements}, working manuscript, December 2026.

\bibitem[M34]{M34} Ma Yicen, \emph{Genus bounds and simply connected covers in the Palka programme: Logarithmic inequalities, elliptic pencils and the genus-two case}, working manuscript, December 2026.

\bibitem{Dimca}
A. Dimca, \emph{Characteristic varieties and logarithmic differential
1-forms}, Compositio Math. \textbf{146} (2010), 129--144.
Theorem~4.1 and Proposition~4.5.
\url{https://arxiv.org/abs/0805.4377}.

\bibitem{Ford}
T. J. Ford, \emph{The group of units on an affine variety},
J. Algebra Appl. \textbf{13}(8) (2014), 1450065.
Conjecture~2.9 and Theorems~2.10, 2.12.
\url{https://doi.org/10.1142/S0219498814500650};
\url{https://arxiv.org/abs/1303.5687}.

\bibitem{StacksRH}
The Stacks Project Authors, \emph{Riemann--Hurwitz},
Tag~0C1B, Section~53.12.
\url{https://stacks.math.columbia.edu/tag/0C1B}.

\bibitem{Hatcher}
A. Hatcher, \emph{Algebraic Topology}, Cambridge University Press,
2002, Section~3.3 (duality).
\url{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}.

\bibitem{Ulmer}
D. Ulmer, \emph{On Mordell--Weil groups of Jacobians over function
fields}, J. Inst. Math. Jussieu \textbf{12} (2013), 1--29.
\href{https://doi.org/10.1017/S1474748012000618}{doi:10.1017/S1474748012000618}.

\bibitem{PT}
A. J. Parameswaran and M. Tib\u ar,
\emph{On the geometry of regular maps from a quasi-projective
surface to a curve}, Oberwolfach Preprints OWP~2013-03, 2013.
\url{https://publications.mfo.de/handle/mfo/1053}.

\bibitem{FreudenburgNagamine}
G. Freudenburg and T. Nagamine, \emph{Factorial rational varieties
which admit or fail to admit an elliptic $\mathbb G_m$-action}, 2018.
\href{https://arxiv.org/abs/1812.04979}{arXiv:1812.04979}.

\bibitem{NeumannWahl}
W. D. Neumann and J. Wahl, \emph{Orbifold splice quotients and log
covers of surface pairs}, J. Singularities \textbf{23} (2021), 151--169.
\href{https://doi.org/10.5427/jsing.2021.23i}{doi:10.5427/jsing.2021.23i}.

\bibitem{CDL} F. Cossec, I. Dolgachev and C. Liedtke, \emph{Enriques Surfaces I}, \S0.4, especially Prop.~0.4.16. \href{https://dept.math.lsa.umich.edu/~idolga/EnriquesOne.pdf}{Author's text}.

\bibitem{DolgClassical} I. Dolgachev, \emph{Classical Algebraic Geometry. A Modern View}, Cambridge University Press, 2012, \S8.7. \href{https://sites.lsa.umich.edu/idolga/wp-content/uploads/sites/1334/2024/08/CAG.21.pdf}{Author's text}.

\bibitem{BFmulti} A. B\"ottcher and L. Fukshansky, \emph{Representing integers by multilinear polynomials}, Res. Number Theory \textbf{6} (2020), article 38. \href{https://doi.org/10.1007/s40993-020-00218-w}{doi:10.1007/s40993-020-00218-w}.

\bibitem{CriticalPencils} Ma Yicen, \emph{Vanishing at the critical degree of a boundary pencil}, working manuscript, December 2026.

\bibitem{MarkedCurves} Ma Yicen, \emph{Marked curves and the three-halves volume bound for integral homology planes}, working manuscript, December 2026.

\bibitem{DoublePlanes} Ma Yicen, \emph{Double planes, cubic surfaces and the seven-fourths volume bound for integral homology planes}, working manuscript, December 2026.

\bibitem{NineQuartic} Ma Yicen, \emph{Nine remaining quartic markings at volume seven fourths in Palka's negativity conjecture}, working manuscript, December 2026.

\bibitem{Volume186} Ma Yicen, \emph{Excluding volumes seven fourths and nine fifths for integral homology planes}, working manuscript, December 2026.

\bibitem{AllDegreeCircle} Ma Yicen, \emph{A circle obstruction in every degree for the polar model of a homology plane}, working manuscript, December 2026.

\bibitem{ContactTrees} Ma Yicen, \emph{Monodromy and contact trees in the polar model of a homology plane}, working manuscript, December 2026.

\bibitem{BisectionLattices} Ma Yicen, \emph{Rational pencils and boundary discriminants in the polar model of a homology plane}, working manuscript, December 2026.

\bibitem{OrbitBounds} Ma Yicen, \emph{Boundary multidifferentials and automorphism-group bounds in the Koras problem}, working manuscript, December 2026.
\bibitem{Shioda}
T. Shioda, \emph{On the Mordell--Weil lattices},
Comment. Math. Univ. St. Pauli \textbf{39} (1990), 211--240.
\url{https://doi.org/10.14992/00009994}.

\bibitem{Mumford}
D. Mumford, \emph{The topology of normal singularities of an algebraic
surface and a criterion for simplicity},
Publ. Math. IH\'ES \textbf{9} (1961), 5--22.
\url{https://www.numdam.org/item/PMIHES_1961__9__5_0/}.

\bibitem{FujinoLog} O. Fujino, \emph{Minimal model theory for log surfaces}, Publ. Res. Inst. Math. Sci. \textbf{48} (2012), no.~2, 339--371. \href{https://doi.org/10.2977/prims/71}{doi:10.2977/prims/71}.

\bibitem{GattoRicolfi} L. Gatto and A. T. Ricolfi, \emph{Jet bundles on Gorenstein curves and applications}, J. Singul. \textbf{21} (2020), 50--83. \href{https://doi.org/10.5427/jsing.2020.21d}{doi:10.5427/jsing.2020.21d}.

\bibitem{KunzPlane} E. Kunz, \emph{Introduction to Plane Algebraic Curves}, translated by R. G. Belshoff, Birkh\"auser Boston, Boston, 2005.

\bibitem{Namba} M. Namba, \emph{Geometry of Projective Algebraic Curves}, Monographs and Textbooks in Pure and Applied Mathematics, vol.~88, Marcel Dekker, New York, 1984.

\bibitem{Moe} T. K. Moe, \emph{Rational Cuspidal Curves}, Master's thesis, University of Oslo, 2008. \href{https://arxiv.org/abs/1511.02691}{arXiv:1511.02691}.

\bibitem{OrevSextic} S. Yu. Orevkov, \emph{Parametric equations of plane sextic curves with a maximal set of double points}, J. Algebra Appl. \textbf{14} (2015), 1540013. \href{https://doi.org/10.1142/S0219498815400137}{doi:10.1142/S0219498815400137}.

\bibitem{Zimmermann} S. Zimmermann, \emph{The Cremona group of the plane is compactly presented}, J. Lond. Math. Soc. (2) \textbf{93} (2016), 25--46. \href{https://doi.org/10.1112/jlms/jdv054}{doi:10.1112/jlms/jdv054}.

\bibitem{DKell} I. Dolgachev and J. Keum, \emph{K3 surfaces with a symplectic automorphism of order 11}, J. Eur. Math. Soc. \textbf{11} (2009), 799--818. \href{https://doi.org/10.4171/JEMS/167}{doi:10.4171/JEMS/167}.

\bibitem{DZell} I. V. Dolgachev and D.-Q. Zhang, \emph{Coble rational surfaces}, Amer. J. Math. \textbf{123} (2001), 79--114.

\bibitem{EFY} M. Esole, J. Fullwood and S.-T. Yau, \emph{$D_5$ elliptic fibrations: non-Kodaira fibers and new orientifold limits of F-theory}, Commun. Number Theory Phys. \textbf{9} (2015), no.~3. \href{https://arxiv.org/abs/1110.6177}{arXiv:1110.6177}.

\bibitem{DimcaPokora} A. Dimca and P. Pokora, \emph{Maximizing curves viewed as free curves}, Int. Math. Res. Not. IMRN \textbf{2023} (2023), no.~22, 19156--19183. \href{https://doi.org/10.1093/imrn/rnad042}{doi:10.1093/imrn/rnad042}.

\bibitem{Montreal} R. V. Gurjar, S. Kaliman, N. Mohan Kumar, M. Miyanishi, P. Russell, F. Sakai, D. Wright and M. Zaidenberg, \emph{Open problems on open algebraic varieties}, Montreal 1994 problems (1995), \S1, Problem 1.4. \href{https://arxiv.org/abs/alg-geom/9506006}{arXiv:alg-geom/9506006}.

\bibitem{Zai} M. Zaidenberg, \emph{Selected problems}, 2005.
\href{https://arxiv.org/abs/math/0501457}{arXiv:math/0501457}.

\bibitem{ToricOrlik} F. Callegaro, M. D'Adderio, E. Delucchi, L. Migliorini and R. Pagaria, \emph{Orlik--Solomon-type presentations for the cohomology algebra of toric arrangements}, Trans. Amer. Math. Soc. \textbf{373} (2020), no.~3. \href{https://doi.org/10.1090/tran/7952}{doi:10.1090/tran/7952}.

\bibitem{MalleTesterman} G. Malle and D. Testerman, \emph{Linear Algebraic Groups and Finite Groups of Lie Type}, Cambridge Studies in Advanced Mathematics 133, Cambridge University Press, 2011, Theorem 13.12.

\bibitem{HMXthreshold} C. D. Hacon, J. McKernan and C. Xu, \emph{ACC for log canonical thresholds}, Ann. of Math. (2) \textbf{180} (2014), 523--571. \href{https://doi.org/10.4007/annals.2014.180.2.3}{doi:10.4007/annals.2014.180.2.3}.

\bibitem{CantatDolg} S. Cantat and I. Dolgachev, \emph{Rational surfaces with a large group of automorphisms}, J. Amer. Math. Soc. \textbf{25} (2012), 863--905. \href{https://doi.org/10.1090/S0894-0347-2012-00732-2}{doi:10.1090/S0894-0347-2012-00732-2}.

\end{thebibliography}
\end{document}